\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[OT2,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{iftex}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{pdflscape}
\usepackage{adjustbox}
\usepackage{diagbox}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}
\pdfglyphtounicode{tfm:wncyr10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyr10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyr10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyr10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyr10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyr10/J}{0408}
\pdfglyphtounicode{tfm:wncyr10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyr10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyr10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyr10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyr10/A}{0410}
\pdfglyphtounicode{tfm:wncyr10/B}{0411}
\pdfglyphtounicode{tfm:wncyr10/V}{0412}
\pdfglyphtounicode{tfm:wncyr10/G}{0413}
\pdfglyphtounicode{tfm:wncyr10/D}{0414}
\pdfglyphtounicode{tfm:wncyr10/E}{0415}
\pdfglyphtounicode{tfm:wncyr10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyr10/Z}{0417}
\pdfglyphtounicode{tfm:wncyr10/I}{0418}
\pdfglyphtounicode{tfm:wncyr10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyr10/K}{041A}
\pdfglyphtounicode{tfm:wncyr10/L}{041B}
\pdfglyphtounicode{tfm:wncyr10/M}{041C}
\pdfglyphtounicode{tfm:wncyr10/N}{041D}
\pdfglyphtounicode{tfm:wncyr10/O}{041E}
\pdfglyphtounicode{tfm:wncyr10/P}{041F}
\pdfglyphtounicode{tfm:wncyr10/R}{0420}
\pdfglyphtounicode{tfm:wncyr10/S}{0421}
\pdfglyphtounicode{tfm:wncyr10/T}{0422}
\pdfglyphtounicode{tfm:wncyr10/U}{0423}
\pdfglyphtounicode{tfm:wncyr10/F}{0424}
\pdfglyphtounicode{tfm:wncyr10/H}{0425}
\pdfglyphtounicode{tfm:wncyr10/C}{0426}
\pdfglyphtounicode{tfm:wncyr10/Q}{0427}
\pdfglyphtounicode{tfm:wncyr10/X}{0428}
\pdfglyphtounicode{tfm:wncyr10/W}{0429}
\pdfglyphtounicode{tfm:wncyr10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyr10/Y}{042B}
\pdfglyphtounicode{tfm:wncyr10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyr10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyr10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyr10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyr10/a}{0430}
\pdfglyphtounicode{tfm:wncyr10/b}{0431}
\pdfglyphtounicode{tfm:wncyr10/v}{0432}
\pdfglyphtounicode{tfm:wncyr10/g}{0433}
\pdfglyphtounicode{tfm:wncyr10/d}{0434}
\pdfglyphtounicode{tfm:wncyr10/e}{0435}
\pdfglyphtounicode{tfm:wncyr10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyr10/z}{0437}
\pdfglyphtounicode{tfm:wncyr10/i}{0438}
\pdfglyphtounicode{tfm:wncyr10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyr10/k}{043A}
\pdfglyphtounicode{tfm:wncyr10/l}{043B}
\pdfglyphtounicode{tfm:wncyr10/m}{043C}
\pdfglyphtounicode{tfm:wncyr10/n}{043D}
\pdfglyphtounicode{tfm:wncyr10/o}{043E}
\pdfglyphtounicode{tfm:wncyr10/p}{043F}
\pdfglyphtounicode{tfm:wncyr10/r}{0440}
\pdfglyphtounicode{tfm:wncyr10/s}{0441}
\pdfglyphtounicode{tfm:wncyr10/t}{0442}
\pdfglyphtounicode{tfm:wncyr10/u}{0443}
\pdfglyphtounicode{tfm:wncyr10/f}{0444}
\pdfglyphtounicode{tfm:wncyr10/h}{0445}
\pdfglyphtounicode{tfm:wncyr10/c}{0446}
\pdfglyphtounicode{tfm:wncyr10/q}{0447}
\pdfglyphtounicode{tfm:wncyr10/x}{0448}
\pdfglyphtounicode{tfm:wncyr10/w}{0449}
\pdfglyphtounicode{tfm:wncyr10/hard}{044A}
\pdfglyphtounicode{tfm:wncyr10/y}{044B}
\pdfglyphtounicode{tfm:wncyr10/soft}{044C}
\pdfglyphtounicode{tfm:wncyr10/ze}{044D}
\pdfglyphtounicode{tfm:wncyr10/yu}{044E}
\pdfglyphtounicode{tfm:wncyr10/ya}{044F}
\pdfglyphtounicode{tfm:wncyr10/yo}{0451}
\pdfglyphtounicode{tfm:wncyr10/dj}{0452}
\pdfglyphtounicode{tfm:wncyr10/ye}{0454}
\pdfglyphtounicode{tfm:wncyr10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyr10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyr10/j}{0458}
\pdfglyphtounicode{tfm:wncyr10/lj}{0459}
\pdfglyphtounicode{tfm:wncyr10/nj}{045A}
\pdfglyphtounicode{tfm:wncyr10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyr10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyr10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyr10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyr10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyr10/fita}{0473}
\pdfglyphtounicode{tfm:wncyr10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyr10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyi10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyi10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyi10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyi10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyi10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyi10/J}{0408}
\pdfglyphtounicode{tfm:wncyi10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyi10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyi10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyi10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyi10/A}{0410}
\pdfglyphtounicode{tfm:wncyi10/B}{0411}
\pdfglyphtounicode{tfm:wncyi10/V}{0412}
\pdfglyphtounicode{tfm:wncyi10/G}{0413}
\pdfglyphtounicode{tfm:wncyi10/D}{0414}
\pdfglyphtounicode{tfm:wncyi10/E}{0415}
\pdfglyphtounicode{tfm:wncyi10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyi10/Z}{0417}
\pdfglyphtounicode{tfm:wncyi10/I}{0418}
\pdfglyphtounicode{tfm:wncyi10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyi10/K}{041A}
\pdfglyphtounicode{tfm:wncyi10/L}{041B}
\pdfglyphtounicode{tfm:wncyi10/M}{041C}
\pdfglyphtounicode{tfm:wncyi10/N}{041D}
\pdfglyphtounicode{tfm:wncyi10/O}{041E}
\pdfglyphtounicode{tfm:wncyi10/P}{041F}
\pdfglyphtounicode{tfm:wncyi10/R}{0420}
\pdfglyphtounicode{tfm:wncyi10/S}{0421}
\pdfglyphtounicode{tfm:wncyi10/T}{0422}
\pdfglyphtounicode{tfm:wncyi10/U}{0423}
\pdfglyphtounicode{tfm:wncyi10/F}{0424}
\pdfglyphtounicode{tfm:wncyi10/H}{0425}
\pdfglyphtounicode{tfm:wncyi10/C}{0426}
\pdfglyphtounicode{tfm:wncyi10/Q}{0427}
\pdfglyphtounicode{tfm:wncyi10/X}{0428}
\pdfglyphtounicode{tfm:wncyi10/W}{0429}
\pdfglyphtounicode{tfm:wncyi10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyi10/Y}{042B}
\pdfglyphtounicode{tfm:wncyi10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyi10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyi10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyi10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyi10/a}{0430}
\pdfglyphtounicode{tfm:wncyi10/b}{0431}
\pdfglyphtounicode{tfm:wncyi10/v}{0432}
\pdfglyphtounicode{tfm:wncyi10/g}{0433}
\pdfglyphtounicode{tfm:wncyi10/d}{0434}
\pdfglyphtounicode{tfm:wncyi10/e}{0435}
\pdfglyphtounicode{tfm:wncyi10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyi10/z}{0437}
\pdfglyphtounicode{tfm:wncyi10/i}{0438}
\pdfglyphtounicode{tfm:wncyi10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyi10/k}{043A}
\pdfglyphtounicode{tfm:wncyi10/l}{043B}
\pdfglyphtounicode{tfm:wncyi10/m}{043C}
\pdfglyphtounicode{tfm:wncyi10/n}{043D}
\pdfglyphtounicode{tfm:wncyi10/o}{043E}
\pdfglyphtounicode{tfm:wncyi10/p}{043F}
\pdfglyphtounicode{tfm:wncyi10/r}{0440}
\pdfglyphtounicode{tfm:wncyi10/s}{0441}
\pdfglyphtounicode{tfm:wncyi10/t}{0442}
\pdfglyphtounicode{tfm:wncyi10/u}{0443}
\pdfglyphtounicode{tfm:wncyi10/f}{0444}
\pdfglyphtounicode{tfm:wncyi10/h}{0445}
\pdfglyphtounicode{tfm:wncyi10/c}{0446}
\pdfglyphtounicode{tfm:wncyi10/q}{0447}
\pdfglyphtounicode{tfm:wncyi10/x}{0448}
\pdfglyphtounicode{tfm:wncyi10/w}{0449}
\pdfglyphtounicode{tfm:wncyi10/hard}{044A}
\pdfglyphtounicode{tfm:wncyi10/y}{044B}
\pdfglyphtounicode{tfm:wncyi10/soft}{044C}
\pdfglyphtounicode{tfm:wncyi10/ze}{044D}
\pdfglyphtounicode{tfm:wncyi10/yu}{044E}
\pdfglyphtounicode{tfm:wncyi10/ya}{044F}
\pdfglyphtounicode{tfm:wncyi10/yo}{0451}
\pdfglyphtounicode{tfm:wncyi10/dj}{0452}
\pdfglyphtounicode{tfm:wncyi10/ye}{0454}
\pdfglyphtounicode{tfm:wncyi10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyi10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyi10/j}{0458}
\pdfglyphtounicode{tfm:wncyi10/lj}{0459}
\pdfglyphtounicode{tfm:wncyi10/nj}{045A}
\pdfglyphtounicode{tfm:wncyi10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyi10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyi10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyi10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyi10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyi10/fita}{0473}
\pdfglyphtounicode{tfm:wncyi10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyi10/izhitsa}{0475}
\pdfglyphtounicode{tfm:wncyb10/Yo}{0401}
\pdfglyphtounicode{tfm:wncyb10/Dj}{0402}
\pdfglyphtounicode{tfm:wncyb10/Ye}{0404}
\pdfglyphtounicode{tfm:wncyb10/Zelo}{0405}
\pdfglyphtounicode{tfm:wncyb10/Iroman}{0406}
\pdfglyphtounicode{tfm:wncyb10/J}{0408}
\pdfglyphtounicode{tfm:wncyb10/Lj}{0409}
\pdfglyphtounicode{tfm:wncyb10/Nj}{040A}
\pdfglyphtounicode{tfm:wncyb10/Tsoft}{040B}
\pdfglyphtounicode{tfm:wncyb10/Dzh}{040F}
\pdfglyphtounicode{tfm:wncyb10/A}{0410}
\pdfglyphtounicode{tfm:wncyb10/B}{0411}
\pdfglyphtounicode{tfm:wncyb10/V}{0412}
\pdfglyphtounicode{tfm:wncyb10/G}{0413}
\pdfglyphtounicode{tfm:wncyb10/D}{0414}
\pdfglyphtounicode{tfm:wncyb10/E}{0415}
\pdfglyphtounicode{tfm:wncyb10/Zhe}{0416}
\pdfglyphtounicode{tfm:wncyb10/Z}{0417}
\pdfglyphtounicode{tfm:wncyb10/I}{0418}
\pdfglyphtounicode{tfm:wncyb10/Ishort}{0419}
\pdfglyphtounicode{tfm:wncyb10/K}{041A}
\pdfglyphtounicode{tfm:wncyb10/L}{041B}
\pdfglyphtounicode{tfm:wncyb10/M}{041C}
\pdfglyphtounicode{tfm:wncyb10/N}{041D}
\pdfglyphtounicode{tfm:wncyb10/O}{041E}
\pdfglyphtounicode{tfm:wncyb10/P}{041F}
\pdfglyphtounicode{tfm:wncyb10/R}{0420}
\pdfglyphtounicode{tfm:wncyb10/S}{0421}
\pdfglyphtounicode{tfm:wncyb10/T}{0422}
\pdfglyphtounicode{tfm:wncyb10/U}{0423}
\pdfglyphtounicode{tfm:wncyb10/F}{0424}
\pdfglyphtounicode{tfm:wncyb10/H}{0425}
\pdfglyphtounicode{tfm:wncyb10/C}{0426}
\pdfglyphtounicode{tfm:wncyb10/Q}{0427}
\pdfglyphtounicode{tfm:wncyb10/X}{0428}
\pdfglyphtounicode{tfm:wncyb10/W}{0429}
\pdfglyphtounicode{tfm:wncyb10/Hard}{042A}
\pdfglyphtounicode{tfm:wncyb10/Y}{042B}
\pdfglyphtounicode{tfm:wncyb10/Soft}{042C}
\pdfglyphtounicode{tfm:wncyb10/Ze}{042D}
\pdfglyphtounicode{tfm:wncyb10/Yu}{042E}
\pdfglyphtounicode{tfm:wncyb10/Ya}{042F}
\pdfglyphtounicode{tfm:wncyb10/a}{0430}
\pdfglyphtounicode{tfm:wncyb10/b}{0431}
\pdfglyphtounicode{tfm:wncyb10/v}{0432}
\pdfglyphtounicode{tfm:wncyb10/g}{0433}
\pdfglyphtounicode{tfm:wncyb10/d}{0434}
\pdfglyphtounicode{tfm:wncyb10/e}{0435}
\pdfglyphtounicode{tfm:wncyb10/zhe}{0436}
\pdfglyphtounicode{tfm:wncyb10/z}{0437}
\pdfglyphtounicode{tfm:wncyb10/i}{0438}
\pdfglyphtounicode{tfm:wncyb10/ishort}{0439}
\pdfglyphtounicode{tfm:wncyb10/k}{043A}
\pdfglyphtounicode{tfm:wncyb10/l}{043B}
\pdfglyphtounicode{tfm:wncyb10/m}{043C}
\pdfglyphtounicode{tfm:wncyb10/n}{043D}
\pdfglyphtounicode{tfm:wncyb10/o}{043E}
\pdfglyphtounicode{tfm:wncyb10/p}{043F}
\pdfglyphtounicode{tfm:wncyb10/r}{0440}
\pdfglyphtounicode{tfm:wncyb10/s}{0441}
\pdfglyphtounicode{tfm:wncyb10/t}{0442}
\pdfglyphtounicode{tfm:wncyb10/u}{0443}
\pdfglyphtounicode{tfm:wncyb10/f}{0444}
\pdfglyphtounicode{tfm:wncyb10/h}{0445}
\pdfglyphtounicode{tfm:wncyb10/c}{0446}
\pdfglyphtounicode{tfm:wncyb10/q}{0447}
\pdfglyphtounicode{tfm:wncyb10/x}{0448}
\pdfglyphtounicode{tfm:wncyb10/w}{0449}
\pdfglyphtounicode{tfm:wncyb10/hard}{044A}
\pdfglyphtounicode{tfm:wncyb10/y}{044B}
\pdfglyphtounicode{tfm:wncyb10/soft}{044C}
\pdfglyphtounicode{tfm:wncyb10/ze}{044D}
\pdfglyphtounicode{tfm:wncyb10/yu}{044E}
\pdfglyphtounicode{tfm:wncyb10/ya}{044F}
\pdfglyphtounicode{tfm:wncyb10/yo}{0451}
\pdfglyphtounicode{tfm:wncyb10/dj}{0452}
\pdfglyphtounicode{tfm:wncyb10/ye}{0454}
\pdfglyphtounicode{tfm:wncyb10/zelo}{0455}
\pdfglyphtounicode{tfm:wncyb10/iroman}{0456}
\pdfglyphtounicode{tfm:wncyb10/j}{0458}
\pdfglyphtounicode{tfm:wncyb10/lj}{0459}
\pdfglyphtounicode{tfm:wncyb10/nj}{045A}
\pdfglyphtounicode{tfm:wncyb10/tsoft}{045B}
\pdfglyphtounicode{tfm:wncyb10/dzh}{045F}
\pdfglyphtounicode{tfm:wncyb10/Yatz}{0462}
\pdfglyphtounicode{tfm:wncyb10/yatz}{0463}
\pdfglyphtounicode{tfm:wncyb10/Fita}{0472}
\pdfglyphtounicode{tfm:wncyb10/fita}{0473}
\pdfglyphtounicode{tfm:wncyb10/Izhitsa}{0474}
\pdfglyphtounicode{tfm:wncyb10/izhitsa}{0475}
\DeclareRobustCommand{\textcyr}[1]{{\fontencoding{OT2}\fontfamily{wncyr}\selectfont\pdfnoligatures\font #1}}

\makeatletter\newcommand{\NoetherNewcommand}{\@ifstar{\Noether@nc{*}}{\Noether@nc{}}}\def\Noether@nc#1#2{\let#2\@undefined\newcommand#1{#2}}\makeatother
\newcommand{\NoetherRosetteGlyph}{%
  \begin{tikzpicture}[x=0.1363584905660377pt,y=-0.1363584905660377pt,baseline=(current bounding box.south)]
    \path[use as bounding box] (0,0) rectangle (108,108);
    \fill[even odd rule]
    (33.5,84) -- (32.5,83) -- (30.5,83) -- (29,81.5) -- (29,76.5) -- (30.5,75) -- (31.5,75) -- (32.5,74) -- (34.5,74) -- (36,72.5) -- (36,71.5) -- (35.5,71) -- (33.5,71) -- (33,70.5) -- (33,69.5) -- (30.5,67) -- (28.5,69) -- (26.5,69) -- (24.5,71) -- (23.5,71) -- (22.5,72) -- (21.5,72) -- (20.5,73) -- (18.5,73) -- (17.5,72) -- (16.5,73) -- (16,72.5) -- (16,68.5) -- (18.5,66) -- (19.5,66) -- (20,65.5) -- (20,64.5) -- (26,58.5) -- (26,56.5) -- (24,54.5) -- (24,53.5) -- (17,46.5) -- (17,45.5) -- (16.5,45) -- (15.5,45) -- (15,44.5) -- (15,42.5) -- (15.5,42) -- (17.5,42) -- (19.5,44) -- (20.5,44) -- (21,44.5) -- (20,45.5) -- (21,46.5) -- (21,47.5) -- (22,48.5) -- (22,49.5) -- (29,56.5) -- (29,57.5) -- (27,59.5) -- (27,60.5) -- (26,61.5) -- (26,62.5) -- (24,64.5) -- (24,65.5) -- (22,67.5) -- (22.5,68) -- (24.5,68) -- (25.5,67) -- (28.5,67) -- (29.5,66) -- (31.5,66) -- (32.5,65) -- (33.5,65) -- (34.5,64) -- (36.5,64) -- (37.5,63) -- (38.5,63) -- (39.5,62) -- (41.5,62) -- (42.5,61) -- (44.5,61) -- (45.5,60) -- (46.5,60) -- (47.5,59) -- (48.5,59) -- (49,58.5) -- (49,57.5) -- (49.5,57) -- (51.5,57) -- (52,56.5) -- (50.5,55) -- (49.5,55) -- (48.5,54) -- (47.5,54) -- (46.5,53) -- (45.5,53) -- (43,50.5) -- (43,49.5) -- (42,48.5) -- (42,47.5) -- (41.5,47) -- (40.5,47) -- (39.5,48) -- (33.5,48) -- (32,46.5) -- (32,44.5) -- (34,42.5) -- (34,40.5) -- (33.5,40) -- (32.5,40) -- (31.5,39) -- (26.5,39) -- (26,38.5) -- (26,35.5) -- (27.5,34) -- (31.5,34) -- (33,35.5) -- (33,36.5) -- (34.5,38) -- (37.5,38) -- (38,37.5) -- (38,36.5) -- (41,33.5) -- (41,31.5) -- (40,30.5) -- (40,27.5) -- (39,26.5) -- (39,25.5) -- (38,24.5) -- (38,23.5) -- (37,22.5) -- (37,19.5) -- (37.5,19) -- (38.5,20) -- (39.5,20) -- (41,21.5) -- (41,24.5) -- (42,25.5) -- (42,27.5) -- (43,28.5) -- (43,30.5) -- (44,31.5) -- (44,35.5) -- (45,36.5) -- (45,37.5) -- (45.5,38) -- (46.5,38) -- (47,38.5) -- (47,40.5) -- (48,41.5) -- (48,42.5) -- (49,43.5) -- (49,44.5) -- (50,45.5) -- (50,48.5) -- (53,51.5) -- (52,52.5) -- (52,55.5) -- (53.5,57) -- (56.5,57) -- (58.5,59) -- (59.5,59) -- (60.5,60) -- (61.5,60) -- (62,60.5) -- (62,61.5) -- (63,62.5) -- (63,64.5) -- (63.5,65) -- (64.5,65) -- (65.5,64) -- (68.5,64) -- (69.5,65) -- (73.5,65) -- (74,65.5) -- (74,66.5) -- (75,67.5) -- (75,68.5) -- (75.5,69) -- (76,68.5) -- (76,66.5) -- (76.5,66) -- (78.5,68) -- (80.5,68) -- (81.5,69) -- (84.5,69) -- (85,68.5) -- (84,67.5) -- (84,65.5) -- (83.5,65) -- (82.5,65) -- (82,64.5) -- (82.5,64) -- (84.5,64) -- (86,65.5) -- (86,66.5) -- (88.5,69) -- (89.5,69) -- (90,69.5) -- (90,70.5) -- (91,71.5) -- (91,72.5) -- (93,74.5) -- (91.5,76) -- (90.5,76) -- (88.5,74) -- (87.5,74) -- (86.5,73) -- (85.5,73) -- (83.5,71) -- (82.5,71) -- (81.5,70) -- (80.5,70) -- (79.5,69) -- (77.5,69) -- (74.5,72) -- (73.5,72) -- (73,72.5) -- (73,74.5) -- (73.5,75) -- (78.5,75) -- (79.5,74) -- (80.5,74) -- (81,74.5) -- (81,78.5) -- (80,79.5) -- (80,80.5) -- (78.5,82) -- (73.5,82) -- (73,81.5) -- (73,79.5) -- (72,78.5) -- (72,77.5) -- (71.5,77) -- (70.5,77) -- (69.5,76) -- (68.5,76) -- (68,76.5) -- (68,77.5) -- (67,78.5) -- (67,79.5) -- (66.5,80) -- (65.5,80) -- (65,80.5) -- (66,81.5) -- (64.5,83) -- (63,81.5) -- (63,79.5) -- (62,78.5) -- (62,77.5) -- (61,76.5) -- (61,74.5) -- (60,73.5) -- (60,72.5) -- (59,71.5) -- (59,68.5) -- (58,67.5) -- (58,64.5) -- (56,62.5) -- (56,61.5) -- (55.5,61) -- (54.5,62) -- (53.5,62) -- (52,63.5) -- (52,64.5) -- (51,65.5) -- (51,66.5) -- (50,67.5) -- (50,68.5) -- (49,69.5) -- (49,70.5) -- (48,71.5) -- (48,75.5) -- (46,77.5) -- (46,79.5) -- (44.5,81) -- (42.5,81) -- (42,80.5) -- (44,78.5) -- (44,77.5) -- (43.5,77) -- (41.5,77) -- (39.5,75) -- (38.5,76) -- (37.5,76) -- (37,76.5) -- (37,78.5) -- (36,79.5) -- (38,81.5) -- (38,82.5) -- (37.5,83) -- (34.5,83) -- cycle
    (65.5,22) -- (63.5,22) -- (63,21.5) -- (63.5,21) -- (65.5,21) -- (66,21.5) -- cycle
    (55.5,28) -- (53.5,28) -- (53,27.5) -- (53.5,27) -- (54.5,27) -- (57.5,24) -- (59.5,24) -- (60,24.5) -- (57.5,27) -- (56.5,27) -- cycle
    (64.5,26) -- (64,25.5) -- (64.5,25) -- (65,25.5) -- cycle
    (63.5,29) -- (63,28.5) -- (63,27.5) -- (63.5,27) -- (64.5,27) -- (65,27.5) -- cycle
    (58.5,55) -- (57,53.5) -- (57,52.5) -- (56,51.5) -- (56,49.5) -- (57,48.5) -- (57,46.5) -- (60,43.5) -- (60,42.5) -- (59.5,42) -- (58.5,42) -- (58,41.5) -- (59,40.5) -- (59,39.5) -- (61.5,37) -- (62.5,37) -- (63.5,36) -- (65.5,36) -- (66.5,37) -- (68.5,37) -- (70,35.5) -- (69,34.5) -- (69,32.5) -- (68,31.5) -- (68.5,31) -- (74.5,31) -- (75,31.5) -- (75,32.5) -- (76,33.5) -- (76,35.5) -- (75,36.5) -- (75,37.5) -- (72,40.5) -- (72,41.5) -- (71,42.5) -- (72,43.5) -- (72,44.5) -- (72.5,45) -- (73.5,45) -- (74.5,46) -- (75.5,46) -- (76.5,45) -- (78.5,45) -- (79.5,44) -- (80,44.5) -- (80,47.5) -- (79.5,48) -- (77.5,48) -- (76.5,49) -- (74.5,49) -- (73.5,50) -- (71.5,50) -- (70.5,51) -- (68.5,51) -- (67.5,52) -- (65.5,52) -- (64.5,53) -- (63.5,53) -- (62.5,54) -- (59.5,54) -- cycle
    (86.5,50) -- (85.5,50) -- (85,49.5) -- (86,48.5) -- (86,46.5) -- (85.5,46) -- (82.5,46) -- (81.5,47) -- (81,46.5) -- (82,45.5) -- (82,44.5) -- (82.5,44) -- (84.5,44) -- (86.5,42) -- (88.5,42) -- (89.5,41) -- (92.5,41) -- (93,41.5) -- (93,42.5) -- (94,43.5) -- (94,44.5) -- (93.5,45) -- (92.5,45) -- (88.5,49) -- (87.5,49) -- cycle
    (44,42.5) -- (43.5,42) -- (43,42.5) -- (43.5,43) -- cycle
    (45,43.5) -- (44.5,43) -- (44,43.5) -- (44.5,44) -- cycle
    (80.5,60) -- (79.5,60) -- (79,59.5) -- (79,56.5) -- (81,54.5) -- (81,53.5) -- (82.5,52) -- (83,52.5) -- (83,53.5) -- (82,54.5) -- (82,55.5) -- (81.5,56) -- (80.5,56) -- (80,56.5) -- (80,57.5) -- (81,58.5) -- (81,59.5) -- cycle
    (55.5,54) -- (55,53.5) -- (55.5,53) -- (56,53.5) -- cycle
    (43,65.5) -- (42.5,65) -- (42,65.5) -- (42.5,66) -- cycle
    (61,67.5) -- (60.5,67) -- (60,67.5) -- (60.5,68) -- cycle
    (47,69.5) -- (47,68.5) -- (46.5,68) -- (46,68.5) -- (46,69.5) -- (46.5,70) -- cycle
    (62,68.5) -- (61.5,68) -- (61,68.5) -- (61.5,69) -- cycle
    (67.5,97) -- (65.5,97) -- (64,95.5) -- (64,94.5) -- (61.5,92) -- (60.5,92) -- (54.5,86) -- (53.5,86) -- (49.5,90) -- (48.5,90) -- (47.5,91) -- (46.5,91) -- (45.5,92) -- (45,91.5) -- (45,90.5) -- (45.5,90) -- (46.5,90) -- (48.5,88) -- (49.5,88) -- (54.5,83) -- (55.5,83) -- (60.5,88) -- (61.5,88) -- (62.5,89) -- (63.5,89) -- (64,89.5) -- (64,90.5) -- (64.5,91) -- (66.5,91) -- (67,90.5) -- (66,89.5) -- (67,88.5) -- (65,86.5) -- (65,85.5) -- (65.5,85) -- (66.5,85) -- (67,85.5) -- (67,86.5) -- (68,87.5) -- (68,90.5) -- (69,91.5) -- (69,94.5) -- (70,95.5) -- (69.5,96) -- (68.5,96) -- cycle
    (40.5,96) -- (36.5,96) -- (36,95.5) -- (37,94.5) -- (37,91.5) -- (40.5,88) -- (41.5,88) -- (42,88.5) -- (41,89.5) -- (41,92.5) -- (42,93.5) -- (42,94.5) -- cycle;
  \end{tikzpicture}%
}
\newunicodechar{§}{\S{}}
\newunicodechar{—}{---}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Emmy Noether, Selected Mathematical Papers, 1907–1930. AI-transcribed original texts and English AI translations},
pdfsubject={Thirty-three papers in German, with the Russian summary of paper 35. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Emmy Noether, with the work of Kurt Hentzelt edited by Emmy Noether},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\PanelTarget}[1]{\pdfdest name {Noether-1907-1930-bi-#1} fit\relax\zref@labelbyprops{#1}{abspage}}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\makeatletter
\newcounter{PrintedNote}
\newcommand{\RecordNote}{\stepcounter{PrintedNote}\begingroup
 \edef\NoteKey{\Here-note-\number\inputlineno-\arabic{PrintedNote}}%
 \zref@labelbyprops{\NoteKey}{abspage}\endgroup}
\newcounter{PrintedMark}
\newcommand{\RecordCall}{\stepcounter{PrintedMark}\begingroup
 \edef\CallKey{\Here-call-\number\inputlineno-\arabic{PrintedMark}}%
 \zref@labelbyprops{\CallKey}{abspage}\endgroup}
\AtBeginDocument{%
 \pretocmd{\@makefntext}{\noindent\RecordNote}{}{}%
 \apptocmd{\@footnotemark}{\RecordCall}{}{}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Noether-1907-1930-bi-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}

\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}\makebox[.099\linewidth][l]{NO.}TITLE\hfill\makebox[.109\linewidth][r]{ORIGINAL}\makebox[.109\linewidth][r]{ENGLISH}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.099\linewidth\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{.678\linewidth}{\raggedright\Go{de-#1}{\strut#3}\par\vskip 1pt\Go{en-#1}{\itshape\strut#4}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{de-#1}{\PageFor{de-#1}}}\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{en-#1}{\PageFor{en-#1}}}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{1–11}\qquad\Go{list-2}{12–23}\qquad\Go{list-3}{24–36}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\OtherName}{English}
\newcommand{\HereName}{German}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Emmy Noether}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\Current%
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad
 \Go{\Other-\Current}{\OtherName\enspace\(\rightarrow\)}}\kern4pt\Rule}\endgroup}
\makeatletter
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Emmy Noether}\quad\textcolor{Ink}{Editorial appendix}\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\PaperStart}[3]{%
 \par\addvspace{21pt plus 2pt minus 3pt}\Needspace{13\baselineskip}%
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#1. #3}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries
 \ifnum\pdfstrcmp{\Here}{de}=0 ARBEIT\else PAPER\fi\enspace #1\quad\textcolor{Hairline}{/}\quad #2\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\makeatletter
\newcommand{\PlacePrint}[5]{\csgappto{NoeSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname NoeSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\newcommand{\Historic}[2]{\Go{\Here-s-#1}{#2}}
\newcommand{\HistoryTarget}[1]{\leavevmode\AtKey{\Here-s-#1}}
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\PairedNote}[3]{\hyperlink{#1}{\srcfnmark{#2}}\srcfntext{#2}{\hypertarget{#1}{}#3}}
\newcommand{\TableHead}[2]{\PanelTarget{\Here-table-#1}\noindent{\sffamily\small\color{Ink}\Go{cover}{\bfseries Emmy Noether}\quad\HereName\quad 2\hfill #2\hfill\Go{list-1}{Contents}\quad\Go{\Here-f-2-90}{90}\quad\Go{\Other-table-#1}{\OtherName\enspace\(\rightarrow\)}\quad\thepage}\par\vskip4pt\Rule}
\newcommand{\SummaryStart}{\clearpage\marks\PaperMarks{35}%
 \AtKey{\Here-summary-35}\noindent{\small\sffamily\color{Ochre}35\quad
 \ifnum\pdfstrcmp{\Here}{de}=0 Russian summary\else English translation of the Russian summary\fi
 \hfill\Go{\Other-summary-35}{\ifnum\pdfstrcmp{\Here}{de}=0 English\else Russian\fi\enspace\(\rightarrow\)}}\par\nobreak}

\newcommand{\Ring}{\textcolor{Ochre}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}
\newcommand{\Sic}[1]{\mbox{\raisebox{14pt}[0pt][0pt]{\hypertarget{\Here-sic-#1}{}}\hyperlink{sic-#1}{\Ring}}}

\begin{document}
\Drop{cover}{0}{Emmy Noether}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1907\enspace–\enspace1930}\par
\vspace*{15mm}
\noindent{\LARGE\color{Ink}Emmy Noether}\par
\vskip 6mm
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Selected Mathematical Papers\par}
\vskip 5mm
\noindent{\Large\color{Ink}1907–1930}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Thirty-three papers on invariants, the calculus of variations, ideal theory and representations, including Kurt Hentzelt's theory of polynomial ideals, reworked by Noether.\par}
\vskip 12mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 12pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{AI-transcribed original texts}{German, with the Russian summary of paper 35}
\ReadingChoice{en-1}{English translations}{AI translations of the selected texts}
\endgroup
\vskip 11mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Papers 1–11}\par\smallskip
\Go{list-2}{Papers 12–23}\par\smallskip
\Go{list-3}{Papers 24–36}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation in the papers}\par\smallskip
\Go{misprints}{Misprints of the print}\par\smallskip
\Go{edition}{Texts, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small Paper numbers follow the collected edition. The selection comprises 1–16, 18–31, 33, 35 and 36. Select either title or page number in the contents to open the corresponding text.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Papers 1–11}
\Banner{CONTENTS\quad / \quad 1}{Papers 1–11}
\THead
\TRow{1}{1907}{Über die Bildung des Formensystems der ternären biquadratischen Form}{On the construction of the system of forms of the ternary quartic form}
\TRow{2}{1908}{Über die Bildung des Formensystems der ternären biquadratischen Form}{On the construction of the system of forms of the ternary quartic form}
\TRow{3}{1910}{Zur Invariantentheorie der Formen von \(n\) Variabeln}{On the invariant theory of forms in \(n\) variables}
\TRow{4}{1911}{Zur Invariantentheorie der Formen von \(n\) Variabeln}{On the invariant theory of forms in \(n\) variables}
\TRow{5}{1913}{Rationale Funktionenkörper}{Rational function fields}
\TRow{6}{1915}{Körper und Systeme rationaler Funktionen}{Fields and systems of rational functions}
\TRow{7}{1916}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}{The finiteness theorem for the invariants of finite groups}
\TRow{8}{1916}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}{On the polynomial representation of the invariants of a system of arbitrarily many ground forms}
\TRow{9}{1916}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}{The most general domains of integral transcendental numbers}
\TRow{10}{1916}{Die Funktionalgleichungen der isomorphen Abbildung}{The functional equations of the isomorphic mapping}
\TRow{11}{1918}{Gleichungen mit vorgeschriebener Gruppe}{Equations with a prescribed group}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Papers 12–23}
\Banner{CONTENTS\quad / \quad 2}{Papers 12–23}
\THead
\TRow{12}{1918}{Invarianten beliebiger Differentialausdrücke}{Invariants of arbitrary differential expressions}
\TRow{13}{1918}{Invariante Variationsprobleme}{Invariant variational problems}
\TRow{14}{1919}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}{The arithmetic theory of algebraic functions of one variable in its relation to the other theories and to the theory of number fields}
\TRow{15}{1919}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}{The finiteness of the system of integral invariants of binary forms}
\TRow{16}{1920}{Zur Reihenentwicklung in der Formentheorie}{On the series expansion in the theory of forms}
\TRow{18}{1921}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}{On a work on elimination theory by K. Hentzelt, who fell in the war}
\TRow{19}{1921}{Idealtheorie in Ringbereichen}{Ideal theory in rings}
\TRow{20}{1922}{Ein algebraisches Kriterium für absolute Irreduzibilität}{An algebraic criterion for absolute irreducibility}
\TRow{21}{1922}{Formale Variationsrechnung und Differentialinvarianten}{Formal calculus of variations and differential invariants}
\TRow{22}{1923}{Bearbeitung von K. Hentzelt \(\dagger\): Zur Theorie der Polynomideale und Resultanten}{Kurt Hentzelt, On the theory of polynomial ideals and resultants, reworked by Emmy Noether}
\TRow{23}{1923}{Algebraische und Differentialinvarianten}{Algebraic and differential invariants}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Papers 24–36}
\Banner{CONTENTS\quad / \quad 3}{Papers 24–36}
\THead
\TRow{24}{1923}{Eliminationstheorie und allgemeine Idealtheorie}{Elimination theory and general ideal theory}
\TRow{25}{1924}{Eliminationstheorie und Idealtheorie}{Elimination theory and ideal theory}
\TRow{26}{1924}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}{Abstract construction of ideal theory in an algebraic number field}
\TRow{27}{1925}{Hilbertsche Anzahlen in der Idealtheorie}{Hilbert numbers in ideal theory}
\TRow{28}{1925}{Gruppencharaktere und Idealtheorie}{Group characters and ideal theory}
\TRow{29}{1926}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik \(p\)}{The finiteness theorem for the invariants of finite linear groups of characteristic \(p\)}
\TRow{30}{1927}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}{Abstract construction of ideal theory in algebraic number fields and function fields}
\TRow{31}{1927}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}{The discriminant theorem for the orders of an algebraic number field or function field}
\TRow{33}{1930}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}{Hypercomplex quantities and representation theory from an arithmetic point of view}
\TRow{35}{1929}{Über Maximalbereiche aus ganzzahligen Funktionen}{On maximal domains of functions with integer coefficients}
\TRow{36}{1930}{Idealdifferentiation und Differente}{Ideal differentiation and the different}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{de}\renewcommand{\Other}{en}\renewcommand{\HereName}{German}\renewcommand{\OtherName}{English}
\bookmark[dest=Noether-1907-1930-bi-de-1,level=0]{AI-transcribed original texts}
\setcounter{footnote}{0}\selectlanguage{ngerman}
\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\providecommand{\srcdisplay}[2]{%
  \par\smallskip\noindent
  \makebox[3.2em][l]{#1}%
  \makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2$}%
  \par\smallskip}
\providecommand{\srcdisplaytwo}[3]{%
  \par\smallskip\noindent
  \makebox[3.2em][l]{#1}%
  \makebox[\dimexpr\linewidth-3.2em\relax][c]{$\displaystyle #2\qquad #3$}%
  \par\smallskip}
\providecommand{\srcdisplayblock}[2]{%
  \par\smallskip\noindent
  \begin{minipage}[c]{3.2em}\raggedright #1\end{minipage}%
  \begin{minipage}[c]{\dimexpr\linewidth-3.2em\relax}\centering
    \(\displaystyle\begin{aligned}#2\end{aligned}\)%
  \end{minipage}%
  \par\smallskip}
\makeatother
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\makeatletter
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\rcdots}{\,\cdots\,}
\providecommand{\srcfn}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnote{#2}%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfnmark}[1]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotemark%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfntext}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotetext{#2}%
  \endgroup}
\makeatother
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\srcnumdisplay}[3][3.4em]{%
  \par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}%
  \begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\srcspaced}[1]{\leavevmode{\lsstyle\hyphenchar\font=-1 #1}}\providecommand{\srcspacedit}[1]{\leavevmode{\itshape\lsstyle\hyphenchar\font=-1 #1}}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mRprime}{\mathfrak{R}'}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{Mat}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\texorpdfstring}[2]{#1}
\PaperStart{1}{1907}{Über die Bildung des Formensystems der ternären biquadratischen Form}\NFolio{1}{176}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\begin{center}
{\Large\bfseries Über die Bildung des Formensystems der ternären\ biquadratischen Form.\par}
\vspace{1.2em}
Von \srcspaced{Emmy Noether}.\par
\vspace{0.8em}
(Auszug aus der Dissertation der Verfasserin.)\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907), S. 176--179
\end{center}

Mit dem Formensystem der ternären biquadratischen Form beschäftigen sich Arbeiten von \srcspaced{Gordan}, \srcspaced{Maisano} und \srcspaced{Pascal}\srcfn{1)}{\srcspaced{P. Gordan}, Über das volle Formensystem der ternären biquadratischen Form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ (Math. Annalen Bd. XVII, S. 217 bis 233. 1880); \srcspaced{G. Maisano}, 1. Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado (Giorn. di Battaglini XIX). 2. Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria (Rend. Circ. Mat. di Palermo I. 1887); \srcspaced{E. Pascal}, Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905).}. Herr \srcspaced{Gordan} stellt das vollständige, aus 54 Bildungen bestehende, Formensystem der speziellen automorphen Form: $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ unter Zugrundelegung ähnlicher Prinzipien auf, wie er sie für die Formensysteme im binären Gebiet gegeben hat.

Bei Herrn \srcspaced{Maisano} sind für die allgemeine biquadratische \protect\Example{24}Form die Formen bis zur 5. Ordnung\srcfn{2)}{Unter \glqq{}Ordnung\grqq{} soll die Dimension in den Koeffizienten, unter \glqq{}Grad\grqq{} die in den Variablen verstanden werden.} einschließlich aufgestellt, sowie einige Invarianten, Kovarianten und Kontravarianten höherer Ordnung, nach der von Herrn \srcspaced{Gordan} in Band I der Math. Annalen für die ternäre kubische Form angewandten Methode. Herr \srcspaced{Pascal} beschäftigt sich, unter Benützung der \NFolio{1}{177}Maisanoschen Resultate hauptsächlich mit der Frage nach dem Zerfallen der biquadratischen Form in Faktoren\srcfn{1)}{In der zweiten kurzen Note versucht Herr \srcspaced{Maisano} eine lineare Abhängigkeit der 3 Kovarianten 6. Ordnung und 6. Grades nachzuweisen. Im Gegensatz zu diesem nicht ganz vollständigen Beweis glaubt Herr \srcspaced{Pascal} die lineare Unabhängigkeit der 3 Kovarianten 6. Ordnung, ebenso wie diejenige der 3 Invarianten 9. Ordnung bewiesen zu haben. Daß aber in der Tat eine lineare Relation zwischen den 3 Kovarianten einerseits, den 3 Invarianten andererseits existiert, hat sich im Laufe meiner Rechnungen ergeben; und zwar lauten die expliziten Formeln in der Bezeichnungsweise \srcspaced{Pascal}'s:
\[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta.
\]
\[
0=4A^3-15A\cdot B+30C-90D+9E.
\]}.

\srcspaced{Das Ziel meiner Untersuchungen ist die Aufstellung des Formensystems für die allgemeine ternäre biquadratische Form; und zwar werden zunächst nur die Hauptgrundlagen gegeben, ein sogenanntes \glqq{}relativ vollständiges System\grqq{}}\srcfn{2)}{Für die Bezeichnung vgl. \srcspaced{Gordan-Kerschensteiner}, Vorlesungen über Invariantentheorie, Bd. II, S. 227.}\srcspaced{ aufgestellt.}

Der Grundgedanke der Systembildung ternärer Formen ist derselbe wie im binären Gebiet. Ausgehend von einem ersten relativ vollständigen System --- dem System der aus dem Binären übernommenen Formen --- gelangt man nach bestimmter Gesetzmäßigkeit zu Systemen mit immer höherem Modul, solange bis das System eines Moduls --- der Modul als Grundform genommen --- endlich und bekannt wird, oder auch bis ein Modul sich reduzieren läßt auf Formen, die Invarianten zum Faktor haben. Durch Überschiebung des relativ vollständigen Systems über das System des Moduls entsteht im ersten Fall das absolut vollständige System, während im zweiten Fall relativ vollständiges und absolut vollständiges System identisch werden. Infolge der durch Herrn \srcspaced{Hilbert} allgemein bewiesenen Endlichkeit der Formensysteme muß dies Verfahren notwendig zu einem Abschluß führen.

In unserm Fall läßt sich der Modul $(abc)$ des ersten relativ vollständigen Systems zurückführen auf die Moduln
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{und}\quad \nu=(abu)^4;
\]
daraus ergibt sich leicht das relativ vollständige System mod $\nu$. Als Reihe der Moduln wählen wir nun die Formen:
\[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\]
\[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots
\]
und adjungieren als weitere Moduln zwei bei der Bildung des relativ vollständigen Systems mod $s$ auftretende quadratische Formen, $u_\varrho^2$ und $t_x^2$. Es läßt sich dann zeigen, daß der auf $s$ folgende Modul $(ss'u)^4$ reduzibel ist auf den Modul $(\varrho,t)$. Da aber das simultane System zweier quadratischer Formen endlich und bekannt ist, ist damit der oben gekennzeichnete Abschluß erreicht. Als relativ vollständiges System mod $(\varrho,t)$ ergeben sich 331 Bildungen. ---

Noch mache ich einige Angaben bezüglich der angewandten Methode.

Der Grundprozeß zur Erzeugung von Formen, der \srcspaced{Faltungsprozeß}, läßt sich im ternären Gebiet folgendermaßen definieren:

Ersetzt man in einem symbolischen Produkt
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
\]
die Faktorenpaare
\[
\begin{array}{@{}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{oder}\ s_xu_\tau & t_xu_\tau\ \text{oder}\ t_xu_\sigma\\[0.45em]
\text{resp. durch} & (stu) & (\sigma\tau x) & s_\sigma\ \text{oder}\ s_\tau & t_\tau\ \text{oder}\ t_\sigma\\[0.45em]
\text{Faltung} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV}
\end{array}
\]
so sind die entstehenden Formen durch Faltung aus der ursprünglichen hervorgegangen\srcfn{1)}{\srcspaced{Gordan}. Math. Annalen, Bd. XVII, S. 219.}.

Dabei kann noch stets: $s_\sigma=0;\ t_\tau=0$ gesetzt werden. Für den Zusammenhang der einzelnen Faltungen gilt dabei der Satz:

\srcspaced{Die Faltungen I und II sind Grundfaltungen, aus denen sich, unabhängig von der Reihenfolge der Zusammensetzung, die Faltungen III und IV zusammensetzen lassen. In anderen Worten: Um alle aus einem gegebenen Ausdruck durch Faltung entstehenden Formen zu bilden, hat man nur die Faltungen I und II anzuwenden}\srcfn{2)}{Eine Ausnahme erleidet der Satz in dem Fall, wo $n$ und $\mu$, resp. $m$ und $\nu$ gleichzeitig verschwinden; die \glqq{}Formenreihe\grqq{} reduziert sich dann auf das Diagonalglied.}.

Als \glqq{}Formenreihe\grqq{} definieren wir eine Anfangsform mit allen durch Faltung in sich aus dieser hervorgehenden Formen. Nach dem Satze läßt sich eine Formenreihe $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ in ein rechteckiges Schema anordnen. Man erhält beim Fortschreiten:
\begin{enumerate}
\item \NFolio{1}{179}um eine Kolonne nach rechts, alle durch Faltung I aus den nebenstehenden Formen entstehenden Formen,
\item um eine Zeile nach unten, alle durch Faltung II aus den obenstehenden Formen entstehenden Formen, und somit alle durch Faltung entstehenden Formen.
\end{enumerate}

Unter diesen Voraussetzungen lassen sich die Sätze über Reduzenten in ihrer allgemeinsten Form und unter der Definition
\begin{center}
\glqq{}Ein Reduzent ist eine reduzible Formenreihe\grqq{}
\end{center}
so aussprechen:

\begin{center}
\srcspaced{Ist die Anfangsform einer Formenreihe reduzibel dadurch, daß eines ihrer Glieder durch Faltung mit einem Reduzenten hervorgegangen ist, und ist die Schlußform der Formenreihe aus eben diesem Glied durch Faltung entstanden, so ist die Gesamtformenreihe reduzibel.}
\end{center}

Als weitere Reduktionsmethoden sind zu nennen:
\begin{enumerate}
\item Die sogenannte \glqq{}doppelte Reduktion\grqq{}; d. h. die Reduktion einer Form auf doppelte Art zur Erzielung einer Relation zwischen den höheren Formen,
\item die \glqq{}Faltung mit zerfallenden Formen\grqq{}, die teilweise den Charakter der Reduktion durch Reduzenten, teilweise den der \glqq{}doppelten Reduktion\grqq{} zeigt.
\end{enumerate}

\PaperStart{2}{1908}{Über die Bildung des Formensystems der ternären biquadratischen Form}\NFolio{2}{23}
\setcounter{footnote}{0}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}
\providecommand{\qtext}[1]{\glqq #1\grqq{}}
\begin{center}
{\Large\bfseries Über die Bildung des Formensystems der ternären\ biquadratischen Form\srcfn{*)}{Ein kurzer Auszug aus Einleitung und Kapitel I ist in den \glqq{}Sitzungsber. der phys.-med. Sozietät Erlangen 1907\grqq{}, S. 176 bis 179, erschienen.}.\par}
\vspace{0.8em}
Von Fräulein \emph{Emmy Noether} in Erlangen.\par
\vspace{1.2em}
Journal f. d. reine u. angew. Math. 134 (1908), S. 23--90 u. zwei Tabellen
\end{center}

\vspace{3em}

\begin{center}
\textbf{Einleitung.}
\end{center}

Mit dem Formensystem der \protect\Example{102}ternären biquadratischen Form beschäftigen sich Arbeiten von \emph{Gordan}, \emph{Maisano} und \emph{Pascal}\srcfn{**)}{\emph{P. Gordan}, über das volle Formensystem der ternären biquadratischen Form
\[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\]
(Math. Annalen, Bd. XVII (1880), S. 217--233.)
\emph{G. Maisano}, 1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}. (Giorn. di Battaglini XIX.)
2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}. (Rend. Circ. Mat. di Palermo I, 1887.)
\emph{E. Pascal}, \emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}. (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905.)}. Herr \emph{Gordan} stellt das vollständige, aus 54 Bildungen bestehende, \protect\Example{27}Formensystem der speziellen automorphen Form: \(f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1\) unter Zugrundelegung ähnlicher Prinzipien auf, wie er sie für die Formensysteme im binären Gebiet gegeben hat.

Bei Herrn \emph{Maisano} sind für die allgemeine biquadratische Form die Formen bis zur 5. \protect\Example{71}Ordnung\srcfn{***)}{Unter \glqq{}Ordnung\grqq{} soll die Dimension in den Koeffizienten, unter \glqq{}\protect\Example{36}Grad\grqq{} die in den Variablen verstanden werden.} einschließlich aufgestellt, sowie einige \protect\Example{51}Invarianten, \protect\Example{61}Kovarianten und \protect\Example{60}Kontravarianten höherer Ordnung, nach der von Herrn \emph{Gordan} in Band I der Math. Annalen für die ternäre kubische Form angewandten Methode. Herr \emph{Pascal} beschäftigt sich, unter Benutzung der \emph{Maisanoschen} Resultate, hauptsächlich mit der Frage nach dem Zerfallen der biquadratischen Form in Faktoren\srcfn{*)}{In der zweiten kurzen Note versucht Herr \emph{Maisano} eine lineare Abhängigkeit der drei Kovarianten 6. Ordnung und 6. Grades nachzuweisen. Im Gegensatz zu diesem nicht ganz vollständigen Beweis glaubt Herr \emph{Pascal} die lineare Unabhängigkeit der drei Kovarianten 6. Ordnung, ebenso wie diejenige der drei Invarianten 9. Ordnung bewiesen zu haben. Daß aber in der Tat eine lineare Relation zwischen den drei Kovarianten einerseits, den drei Invarianten andererseits existiert, zeigen die Formeln (13), \S~11 und (22), \S~17 Anmerkung, der vorliegenden Arbeit, wo diese Relationen explizit gegeben sind. Nach einer Mitteilung des Herrn \emph{Pascal} erklärt sich der Widerspruch durch einen numerischen Fehler im Ausdruck seiner Kontravariante $p$ (hier $\varrho$ genannt) S. 46 seiner Abhandlung.}.

\emph{Das Ziel der folgenden Untersuchungen ist die Aufstellung des Formensystems für die allgemeine ternäre biquadratische Form; und zwar werden in dieser Arbeit nur die Hauptgrundlagen gegeben, ein sogenanntes \glqq{}\protect\Example{88}relativ vollständiges System\grqq{}}\srcfn{**)}{Für die Bezeichnung vgl. \S~3a.}\emph{ aufgestellt.}

Die Arbeit schließt sich eng an die \emph{Gordansche} \NFolio{2}{24}Arbeit an; doch waren die dort nur ganz im allgemeinen gegebenen Prinzipien erst im einzelnen auszuarbeiten. Mit Hilfe eines Satzes über den Zusammenhang der Faltungen und durch Einführung der \glqq{}Formenreihe\grqq{} (\S~1) werden die Reduktionssätze scharf formuliert und vervollständigt (\S~3), während die rekurrierende Aufstellung spezieller Reihenentwicklungen (\S~2) das rechnerische Mittel zur wirklichen Durchführung der Reduktionen gibt.

Der Grundgedanke der Systembildung ternärer Formen ist derselbe wie im binären Gebiet. Ausgehend von einem ersten relativ vollständigen System --- dem System der aus dem Binären übernommenen Formen ---, gelangt man nach bestimmter Gesetzmäßigkeit zu Systemen mit immer höherem \protect\Example{65}Modul, solange bis das System eines Moduls --- der Modul als Grundform genommen --- endlich und bekannt wird, oder auch bis ein Modul sich reduzieren läßt auf Formen, die Invarianten zum Faktor haben. Durch \protect\Example{104}Überschiebung des relativ vollständigen Systems über das System des Moduls entsteht im ersten Fall das absolut vollständige System, während im zweiten Fall relativ vollständiges und \protect\Example{2}absolut vollständiges System identisch werden. Infolge der durch Herrn \emph{Hilbert} allgemein bewiesenen Endlichkeit der Formensysteme muß dies Verfahren notwendig zu einem Abschluß führen.

In unserm Fall wird der Modul $(abc)$ des ersten relativ vollständigen Systems (\S~4) zurückgeführt auf die Moduln
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{und}\quad \nu=(abu)^4
\]
(\S~5), und sodann das relativ vollständige System mod $\nu$ gefunden (\S~6). Diese Resultate sind schon in der \emph{Gordanschen} Arbeit für \NFolio{2}{25}die allgemeine biquadratische Form gegeben; unsere Art der Ableitung läßt sich jedoch leichter auf Formen höheren Grades übertragen.

Als Reihe der Moduln wählen wir nun die Formen (\S~7):
\[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

Bei der Bildung des relativ vollständigen Systems mod $s$ werden zwei im System auftretende quadratische Formen, $u_\varrho^2$ und $t_x^2$, als Moduln adjungiert (\S~9 und 10) und demzufolge das relativ vollständige System mod $(s,\varrho,t)$ gebildet; es wird sodann gezeigt (\S~17), daß der Modul $(ss'u)^4$ reduzibel ist auf die Moduln $\varrho$ und $t$. Dadurch geht das nächsthöhere System über in ein relativ vollständiges System mod $(\varrho,t)$. Da aber das \protect\Example{94}simultane System zweier quadratischen Formen endlich und bekannt ist, im allgemeinen Fall aus 20 Bildungen besteht\srcfn{*)}{Vgl. \emph{Clebsch-Lindemann}, Vorlesungen über Geometrie. (Bd. I, S. 288 ff.). System zweier kogredienter Formen. \emph{Gordan}, Über Büschel von Kegelschnitten. (Math. Ann. Bd. XIX. S. 530). System zweier kontragredienter Formen.}, ist mit der Aufstellung des relativ vollständigen Systems mod $(\varrho,t)$ der oben gekennzeichnete Abschluß erreicht. Die Überschiebung dieses Systems über das System von $(\varrho,t)$ zur Bildung des absolut vollständigen Systems bleibt vorbehalten.

Als relativ vollständiges System mod $(\varrho,t)$ werden 331 Bildungen gefunden, die in der beigefügten Tabelle nach ihrem Grad in den Variablen $x$ und $u$ geordnet sind.

Zum Schluß geben wir noch eine Übersicht über die eingeführten Symbole:
\begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel I. \quad Allgemeine Sätze über ternäre Formen.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~1.}\quad \emph{Faltungsprozeß. Formenreihen.}
\end{center}\nopagebreak[4]

Der Grundprozeß zur Erzeugung von Formen ist der \emph{\protect\Example{23}Faltungsprozeß}, der sich im ternären Gebiet folgendermaßen definieren läßt. Gegeben sei ein symbolisches Produkt:
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\]
\NFolio{2}{26}Ersetzt man die Faktorenpaare
\[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{oder}\ s_xu_\tau
\qquad t_xu_\tau\ \text{oder}\ t_xu_\sigma
\]
bzw. durch
\[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{oder}\ s_\tau
\qquad t_\tau\ \text{oder}\ t_\sigma,
\]
Faltung
\[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\]
so sind die entstehenden Formen durch Faltung aus der ursprünglichen hervorgegangen\srcfn{*)}{\emph{Gordan}, Math. Annalen Bd. XVII S. 219.}.

Dabei läßt sich der Ausdruck $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ entweder als wirkliches Produkt zweier Formen $S\cdot T$ auffassen, oder auch als einzige Form mit mehreren Reihen von Symbolen:
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\]
Im ersten Fall sprechen wir von der Faltung der Form $S$ mit $T$, im zweiten Fall von der \glqq{}Faltung der Form $\Lambda$ in sich\grqq{}. Der Kürze halber nehmen wir im folgenden immer an (was in der Tat bei allen später zu betrachtenden Formen der Fall ist)
\srcnumdisplay{(a)}{\begin{gathered}
s_\sigma^\lambda=0,\\
t_\tau^\varkappa=0
\end{gathered}}
\noindent für beliebiges von 0 verschiedenes $\lambda$ und $\varkappa$ und vereinigt mit beliebigen anderen Faltungen. Es sagt dies aus, daß die Form $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$ eine sogenannte \glqq{}Normalform\grqq{} ist, d. h. bei Anwendung des $\Omega$-Prozesses, sowohl nach den Variablen $x$ und $u$, wie nach den Variablen $y$ und $v$, verschwindet.

Die Bedingung (a) stellt also keine Einschränkung dar, sondern läßt sich stets erreichen\srcfn{*)}{Vgl. \emph{Gordan}, Math. Annalen Bd. V S. 104.}.

Für \NFolio{2}{27}den Zusammenhang der einzelnen Faltungen gilt nun folgender Satz:

\emph{Satz I. Die Faltungen I und II sind Grundfaltungen, aus denen sich, unabhängig von der Reihenfolge der Zusammensetzung, die Faltungen III und IV zusammensetzen lassen. In anderen Worten: Um alle aus einem gegebenen Ausdruck durch Faltung entstehenden Formen zu bilden, hat man nur die Faltung I und II anzuwenden.}

\textbf{Beweis:} Nach dem Identitätssatz, bzw. Produktsatz für Matrizen, folgt unter Berücksichtigung von (a):
\[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\]
\[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\]
\[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\]
Durch Zusammensetzung von Faltung I und II entstehen also Faltung III und IV, und zwar ebenso bei Anwendung von Faltung II auf Faltung I, d. h. auf die Faktoren $(stu)u_\sigma u_\tau$, wie bei Anwendung von Faltung I auf Faltung II, auf die Faktoren $(\sigma\tau x)s_xt_x$.

Als \emph{\protect\Example{26}Formenreihe}\srcfn{**)}{Vgl. \emph{Clebsch}, Über eine Fundamentalaufgabe der Invariantentheorie (Abh. der Gött. Ges. d. Wiss. Bd. XVII): \S~17 und \S~18 Schluß. Die \glqq{}Formenreihe\grqq{} unterscheidet sich von dem dort eingeführten \glqq{}eigentlich reduzierten äquivalenten System\grqq{} durch das Prinzip der Anordnung nach höheren Formen.} definieren wir eine Anfangsform mit allen durch Faltung in sich aus dieser hervorgegangenen Formen und bezeichnen die Formenreihe durch die Anfangsform. Als \glqq{}höhere Form\grqq{} soll hierbei jede Form mit mehr Faltung in sich gelten, während unter den gleichberechtigten Faltungen $s_\tau$ und $t_\sigma$ eine als höher normiert werden muß. Nach dem Bildungsgesetz der Formenreihe folgt:

1) Jede Form der Formenreihe ist linear in den Symbolen der Anfangsform.

2) Die Formenreihe ist bei Anfangsformen mit je zwei Reihen kontragredienter Symbole eindeutig bestimmt; bei Anfangsformen mit mehr Symbolreihen ist sie eindeutig zu normieren durch Auszeichnung spezieller unter den durch den Identitätssatz verbundenen Faltungen.

Nach Satz I. läßt sich eine Formenreihe $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ ($m>n;\ \mu>\nu$) \NFolio{2}{28}nach folgendem rechteckigen Schema anordnen:
\begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup
\begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup
\srcfntext{*)}{Hier, und ähnlich im folgenden, ist der mit \noethpIIrosette bezeichnete unten stehende Teil an die ebenso bezeichnete rechts oben befindliche Stelle des Schemas anzusetzen.}

Man erhält hier, wenn man

1) um eine Kolonne nach rechts fortschreitet, alle durch Faltung I aus den nebenstehenden Formen entstehenden Formen,

2) um eine Zeile nach unten fortschreitet, alle durch Faltung II aus den obenstehenden Formen entstehenden Formen,

und somit alle durch Faltung entstehenden Formen.

Eine beliebige Form der Gesamtformenreihe: $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ oder $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ bildet den Anfang einer neuen Formenreihe, die aus all denjenigen Formen des rechteckigen Schemas mit der Form $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ oder $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$ als linkem oberem Eckpunkt besteht, die den Faktor $t_\sigma^\varkappa s_\tau^\lambda$ haben.

Nachbemerkung. Eine Ausnahme erleidet Satz I in dem Fall, wo die Zahlen $n$ und $\mu$ (bzw. $m$ und $\nu$) gleich Null werden, Faltung I, II und IV also nicht mehr existieren, wohl aber Faltung III (bzw. IV). Als Formenreihe bezeichnen wir in diesem Fall das Diagonalglied des Schemas:
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{bzw.}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu
\end{array}
\end{array}
\]
In \NFolio{2}{29}Übereinstimmung mit dem Fehlen von Faltung I und II reduziert sich in diesem Fall die Reihenentwicklung nach Polaren der Formenreihe stets auf das Anfangsglied; es gelten aber die Sätze über Reduzenten.

\begin{center}
\textbf{\S~2.}\quad \emph{Reihenentwicklungen nach Polaren der Formenreihe}\srcfn{*)}{Vgl. Study, Methoden zur Theorie der ternären Formen (Teubner 1889) II. \S~7. Unsere Ableitung gibt im Unterschied von der dortigen die Methode zur raschen rechnerischen Bestimmung der numerischen Koeffizienten $C_{pr\varrho}$. Die Clebsch-Studysche Entwicklung würde bei Spezialisierung a), a') lauten:
\[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\]
läßt also nicht die Vereinfachung zu, die bei unserer Entwicklung schon im Laufe der Rechnung eintritt, wenn man weiß, daß alle Glieder mit dem Faktor $u_x$ auszulassen sind.}.
\end{center}

Für Formen mit $n$ Variablen sind zwei Arten von Reihenentwicklungen explizit aufgestellt\srcfn{**)}{Vgl. Gordan, Über Kombinanten. \S~2 und 5 (Math. Ann. Bd. V).}:

1) für Formen mit je einer Reihe kontragredienter Variablen: $s_x^m u_\tau^\nu$ eine nach Potenzen von $u_x$ fortschreitende Reihe, deren Koeffizienten \glqq{}Normalformen\grqq{} sind;

2) für Formen mit zwei Reihen kogredienter Variablen $s_x^m t_x^{n-\lambda}t_y^\lambda$ eine Entwicklung nach \protect\Example{74}Polaren der Elementarkovarianten (Polaren der Formenreihe $s_x^m t_x^n$), die ternär folgendermaßen lautet:
\[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
 {\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

Wir kombinieren beide Entwicklungen, indem wir für Formen mit je zwei Reihen kontragredienter Variablen:
\[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
\]
Entwicklungen nach Potenzen von $u_x$ \NFolio{2}{30}aufstellen, deren Koeffizienten zusammengesetzte Polaren der Formenreihe $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ sind, genommen nach den Variablen $x$ und $u$.

Es genügt, die Reihe für je zwei kontragrediente Symbol- (bzw. Variablen-) reihen aufzustellen, da sich durch Zusammenfassen von je zwei Symbol- (Variablen-) reihen zu einer einzigen neuen Reihe Formen mit mehr Symbol- (Variablen-) reihen auf diesen Fall zurückführen lassen.

Um zu erreichen, daß alle Formen der Formenreihe nur je zwei Symbol- bzw. Variablenreihen enthalten, spezialisieren wir:
\[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy}
\end{array}
\]
und führen die Entwicklung für die Spezialisierung a), a') durch.

Durch direkte Übertragung der Entwicklung I erhält man zusammengesetzte Polaren für Formen $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$, während für Formen $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$ anstatt zusammengesetzter Polaren Glieder solcher entstehen, deren Auswertung die Einführung immer neuer, erst am Schlusse gleichzusetzender Hilfsvariablen nötig macht, wodurch die Rechnung unnötig kompliziert wird.

Wir schlagen deshalb einen indirekten Weg ein, indem wir die zusammengesetzten Polaren aller Formen der Formenreihe, also Ausdrücke
\[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa}
\]
darstellen durch die Anfangsglieder dieser Polaren und durch Umkehrung des entstehenden rekurrierenden Gleichungssystems die gewünschte Entwicklung nach Polaren erhalten.

Nach dem Übertragungsprinzip gilt für die $\lambda$-te Polare einer Form $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$ ($\lambda\le n$) folgende Entwicklung\srcfn{*)}{Gordan, Die Resultante binärer Formen (Kap. I, \S~5). Rend. Circ. Mat. di Palermo XXII. 1906.} (der Fall $\lambda>n$ führt durch die Entwicklung von $[s_y^m t_y^n]_{x^{m+n-\lambda}}$ auf den ersten zurück):
\[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\]
und entsprechend für die $\varkappa$-te Polare von $u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$
\[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

Durch Multiplikation folgt, unter Einführung von Spezialisierung a) und a')
\[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho},
\end{aligned}
\]
und daraus, durch Entwicklung nach Potenzen von $u_x$ unter Auszeichnung des ersten Gliedes ($\sum'_{r,\varrho}$ bedeutet, daß das Glied $r=0$, $\varrho=0$ auszulassen ist) und Berücksichtigung von (a) S. 26
\[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} c_{r\varrho}\Sic{1}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho,
\end{aligned}
\]
\[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\text{für }\lambda\le n,\\
\varkappa\le\nu.
\end{array}
\]
und entsprechend für die übrigen Zusammenstellungen der Zahlen
\[\lambda,n;\varkappa,\nu.\]
Der Ausdruck
\[s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\]
ist also zurückgeführt auf eine zusammengesetzte Polare, und, unter Anwendung der Identität
\[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\]
auf eine Summe von analog gebildeten Ausdrücken, die höheren Formen der Formenreihe entsprechen.

Durch Iteration gelangt man zu der Entwicklung:
\[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\]
\NFolio{2}{32}Die numerischen Koeffizienten $C_{pr\varrho}$ berechnen sich eindeutig und rekurrierend aus den Koeffizienten $c_{r\varrho}$, $c'_{r\varrho}$ des durch Iteration von (II.) entstehenden Gleichungssystems (vgl. das Beispiel S. 42). Analoge Entwicklungen ergeben sich bei den übrigen Spezialisierungen.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~3.}\quad \emph{Reduktionssätze.}
\end{center}\nopagebreak[4]

Die bekannten Sätze über die Reduktion von Formen und Formensystemen sollen nun mit den Paragraphen 1 und 2 in Zusammenhang gebracht werden, wozu einige aus der Theorie der binären Formen übernommene Definitionen nötig sind.

a) Wir bezeichnen als \emph{relativ vollständiges System} modulo einer vorgegebenen Reihe von Formen, ein System von Formen von der Eigenschaft, daß alle durch Faltung eines beliebigen Produktes dieser Formen entstehenden Bildungen sich ausdrücken lassen als ganze rationale Funktionen der Formen des Systems, bis auf ein additives Glied von Ausdrücken, die durch Faltung der Systemformen mit dem System des Moduls entstanden sind\srcfn{*)}{Gordan-Kerschensteiner, Vorlesungen über Invariantentheorie. Bd. II. S. 227.}.

b) Wir nennen eine Form dann \emph{reduzibel}, wenn sie sich ausdrücken läßt durch Formen, die Invarianten zum Faktor haben oder durch \glqq{}höhere Formen\grqq{}; d. h. durch höhere Formen der Gesamtformenreihe, der die Form angehört, oder durch Formen, die die Symbole des Moduls in höherer Ordnung enthalten.

Die Sätze über Reduzenten\srcfn{**)}{Gordan, Math. Annalen Bd. XVII. S. 222.} lassen sich nun in ihrer allgemeinsten Form in folgender Weise aussprechen:

\textbf{Definition:} \emph{Ein \protect\Example{86}Reduzent ist eine \protect\Example{87}reduzible Formenreihe.}

\textbf{Satz II.} \emph{Ist die Anfangsform einer Formenreihe reduzibel dadurch, daß eines ihrer Glieder durch Faltung mit einem Reduzenten hervorgegangen ist (einen Reduzenten zum Faktor hat), und ist die Schlußform der Formenreihe aus eben diesem Glied durch Faltung entstanden, so ist die Gesamtformenreihe reduzibel}\srcfn{*)}{Die Vereinfachung, die durch Satz II eintritt, läßt sich an folgendem Beispiel zeigen: Für die spezielle Form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ ist $a_\nu^2a_x^2u_\nu^2$ Reduzent. Daraus folgt nach Satz II die Reduktion der Formenreihe
\[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\]
da $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$ aus dem Glied $a_\nu^2(abu)$ durch Faltung entstanden. Bei Gordan, a. a. O. S. 231, wird hingegen die Reduktion der Formen
\[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\]
einzeln durchgeführt.}.

\textbf{Beweis:} Die Formenreihe entsteht aus dem Anfangsglied durch Faltung in sich, also durch höhere Faltung mit dem Reduzenten einerseits, durch Faltung des Reduzenten in sich andererseits. In beiden Fällen lassen sich, nach \S~2, alle Formen der Formenreihe darstellen als Polaren (Überschiebungen) über die Formenreihe des Reduzenten.

Der Schluß \NFolio{2}{33}von der Anfangsform auf die Gesamtformenreihe hat nicht mehr statt bei den übrigen Reduktionsmethoden. Es sind dies

1) die sogenannte \emph{\glqq{}doppelte Reduktion\grqq{}}.

Wir verstehen darunter die Reduktion eines Ausdrucks, der zwei voneinander unabhängige Reduzenten zum Faktor hat, auf doppelte Art, wodurch Relationen zwischen den höheren Formen entstehen, auf die reduziert wurde.

Durch systematische Anwendung der \glqq{}doppelten Reduktion\grqq{} muß man einerseits alle Relationen erhalten\srcfn{**)}{So wurden beispielsweise durch \glqq{}doppelte Reduktion\grqq{} gefunden: die Reduktion der Form $a_\eta^3$ (\S~10), der einzigen bei Maisano überflüssig ins System aufgenommenen Form; sodann die in der Anmerkung zur Einleitung erwähnten Relationen zwischen den 3 Kovarianten und den 3 Invarianten.}, andrerseits hat man, wenn die \glqq{}doppelte Reduktion\grqq{}, auf verschiedene Ausdrücke angewandt, keine neuen Relationen liefert, sowohl ein Kriterium für die Unabhängigkeit der höheren Formen wie eine Kontrolle der Rechnung.

2) \emph{Faltung mit zerfallenden Formen.}

Unter \glqq{}zerfallenden Formen\grqq{} sollen --- mit geringer Verallgemeinerung des gebräuchlichen Begriffs --- Formen verstanden werden, die sich ausdrücken lassen durch Produkte von Formen niedrigeren Grades und durch \glqq{}höhere\grqq{} Formen. Produkte von Formen gehen bei einmaliger Faltung in Produkte über; ebenso Produkte von \emph{nichtlinearen} \NFolio{2}{34}Formen bei zweimaliger Faltung bei den Spezialisierungen a') und b') (\S~2) nach dem Produktsatz:
\[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\]
Erste Polaren (Überschiebungen) und gewisse zweite Polaren zerfallender Formen sind also wieder zerfallende Formen. Es folgt:

Ein durch einmalige (bzw. zweimalige) Faltung mit einer zerfallenden Form entstandenes \emph{Glied} einer einmaligen (zweimaligen) Überschiebung über eine zerfallende Form wird selbst eine zerfallende Form:

a) wenn die nächsthöheren Formen in der Formenreihe der zerfallenden Form zerfallen oder reduzibel werden, oder auch wenn bei einmaliger Faltung die Spezialisierungen $y=\widehat{uv}$ oder $v=\widehat{xy}$ eintreten;

b) wenn die übrigen einmaligen Faltungen auf höhere Formen führen (vgl. \S~12, B. $H_k$ und $H_k(k\eta x)$).

Ein solches Glied einer Überschiebung kann auch zerfallen:

c) wenn die übrigen einmaligen Faltungen auf niedrigere Formen führen, die unabhängig von der Faltung mit der zerfallenden Form zerfallen, d. h. sich ausdrücken lassen durch Produkte und durch die zu reduzierende Form, wobei man sich aber jeweils erst durch Rechnung überzeugen muß, daß der numerische Koeffizient des betreffenden Gliedes nicht identisch verschwindet. Es ist dies nichts weiter als \glqq{}doppelte Reduktion\grqq{} der niederen Form (vgl. \S~23, C. $H_\vartheta(\theta H u)(\theta s u)$).

Zerfallende Formen entstehen durch alle einmaligen Faltungen mit Funktionalindetermanten\Sic{2}\srcfn{*)}{vgl. Gordan, a. a. O. \S~3.}, außerdem durch gewisse höhere Faltungen. Es wird
\[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2,
\]
\[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\]
Analoge Formeln gelten für die dualistischen Formen
\[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{und}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\]

Nach den Sätzen dieses Paragraphen ergibt sich für \NFolio{2}{35}die Aufstellung aller irreduziblen Formen, die aus der Faltung von $S$ mit $T$ entstehen, folgende Regel:

Man gehe, bei den niedrigsten Faltungen beginnend, auf beliebigem, vorher festgelegtem Wege (z. B. zeilenweise oder symmetrisch zum Diagonalglied) so weit in der Bildung der Formenreihe $ST$ voran, bis man an eine Form gelangt, die einen Reduzenten zum Faktor hat. Die durch diese Form definierte Formenreihe ist auszulassen, sobald die Schlußform die in Satz II aufgestellte Bedingung erfüllt. Nach Ausscheidung aller reduziblen Formenreihen sind durch Anwendung der doppelten Reduktion alle übrigen reduziblen, ebenso alle zerfallenden Formen zu entfernen. Stellen der Gesamtformenreihe, die durch unabhängig voneinander reduzible Formenreihen doppelt überdeckt sind, geben Anlaß zur Reduktion von höheren Formen (vgl. \S~11, D).

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel II. \quad Relativ vollständige Grundsysteme.}

\textbf{\S~4.}\quad\emph{Erstes relativ vollständiges System.}
\end{center}\nopagebreak[4]

Wir beschränken uns im folgenden auf die biquadratische Form, mit Ausnahme des ersten Satzes. Doch lassen sich, bei passender Wahl der Moduln, die Resultate der \S\S~5 und 6 leicht auf Formen höheren Grades übertragen, ebenso wie sie für die kubische Form gelten\srcfn{*)}{Für die kubische Form lauten die entsprechenden, analog abgeleiteten Formeln:
\[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\]
\[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3.
\end{gathered}
\]
\[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\]
\[ a_s^2a_xu_s=\frac13a_s^3\cdot u_x=\frac13S\cdot u_x. \tag{2.} \] \[ \left. \begin{aligned} (a\Delta u)^2&=a_s-\frac{S}{6}u_x^2,\\ (a\Delta u)^3&=0. \end{aligned} \right\} \tag{3.} \] \[ \left. \begin{aligned} \theta(s)=(ss_1x)^2&=2a_t+\frac13S\cdot\theta-\frac13Tu_x^2,\\ \theta(t)=(tt_1x)^2&=-\frac13S\cdot a_t+\frac23T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T. \end{aligned} \right\} \tag{4.} \] Reihe der Moduln: $(abc)$; $\Delta$; $s$; $t$ (das System des Moduls $t$ besteht aus der einzigen Form $t$).}.

Man erhält ein erstes relativ vollständiges System für Formen beliebigen Grades nach dem bekannten Satze:

\noindent\NFolio{2}{36}\textbf{Satz III.}
\emph{Die aus dem binären Gebiet übernommenen Formen, d. h. diejenigen Formen, die aus den Systemformen der entsprechenden binären Form nach dem Clebschschen Übertragungsprinzip durch Ränderung entstehen, bilden ein relativ vollständiges System mod $(abc)$.}

\noindent\textbf{Beweis:}
Einer binären Relation, die aussagt, daß die Formen $Q'_1,\ldots Q'_n$ ein vollständiges System einer binären Grundform bilden:
\[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda\srcfnmark{*)}
\]
\srcfntext{*)}{Gordan--Kerschensteiner, a. a. O. S. 134.}
entspricht durch Ränderung die ternäre Relation:
\[
Q-F(Q_i)=\sum_\lambda u_x\cdot(abc)\varphi_\lambda .
\]
Dies ist aber die Definitionsgleichung für ein relativ vollständiges System mod $(abc)$. Für die biquadratische Form besteht das System der übernommenen Formen aus folgenden Formen:
\[
\begin{gathered}
f=a_x^4;\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,
\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\]
unter denen die vier ersten ein relativ vollständiges System mod $((abc),\nu)$ bilden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~5.}\quad\emph{Zurückführung des Moduls $(abc)$ auf die Moduln $\Delta$ und $\nu$.}
\end{center}\nopagebreak[4]

Der nur durch einen Klammerfaktor gegebene Modul $(abc)$ ist in Übereinstimmung mit der Definition (\S~3, a) auf Formen des Systems zurückzuführen. In anderen Worten: die Formenreihe $(abc)$ ist eindeutig zu normieren (vgl. \S~1).

Es wird sich zeigen, daß die Formen:
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\]
als Modul genügen, d. h. daß die Formen
\[
\begin{gathered}
\Delta=(abc)^2a_x^2b_x^2c_x^2,
\qquad a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,
\qquad i=a_\nu^4=(abc)^4
\end{gathered}
\]
die Formenreihe $(abc)$ \NFolio{2}{37}definieren. In der Formenreihe $a_\nu$ fehlt die Form $a_\nu^3$ nach der Identität:
\[
a_\nu^3=(abc)^3a_x(bcu)=\frac13u_x\cdot(abc)^4=\frac13i\cdot u_x.
\]

Zur Zurückführung eines Moduls auf einen höheren haben wir nach der Definition die allgemeinsten Faltungen oder auch alle speziellen in Betracht kommenden Faltungen mit dem Modul auf Faltungen mit dem höheren Modul zurückzuführen.

Die allgemeinsten Faltungen entstehen in unserm Fall aus den Ausdrücken:
\[
(abc)a_x^3b_y^3c_z^3,
\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\]
(aus den kubischen Formen übernommen),
\[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\]
(aus den quadratischen Formen übernommen) und durch Polarisation dieser Ausdrücke.

Zur Berechnung dieser Ausdrücke durch die Polaren von $\Delta$ und der Formenreihe $a_\nu$, bzw. deren Anfangsglieder, schlagen wir, wie in \S~2, den indirekten Weg ein. Wir entwickeln die Polarenglieder
\[
(abc)^2a_x^2b_y^2c_z^2,
\qquad
 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{usw.}
\]
als lineare Aggregate von Ausdrücken mit dem symbolischen Faktor $(abc)$ und erhalten durch Umkehrung des Gleichungssystems die gesuchten Relationen, sowie eine Relation zwischen den nach verschiedenen Kombinationen \NFolio{2}{38}der Variablen genommenen Polaren. Zur Auswertung dient der Identitätssatz und der Produktsatz für Determinanten.

Das Gleichungssystem lautet für $(abc)a_x^3b_y^3c^3\Sic{3}$:
\begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)-\frac12\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3a_\nu(\nu yz)^3a_x^3-\frac32\sum_3a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)+\frac16i\cdot(xyz)^3\Sic{4}
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup
\srcfntext{*)}{$\sum_3$ bezieht sich auf die durch zyklische Vertauschung der Variablen aus dem Anfangsglied entstehende Summe über drei Glieder. Die Gleichungen gelten auch einzeln für jedes Glied der Summe.}

Daraus folgt für $(abc)a_x^3b_y^3c_z^3$, und durch analoge Rechnung für $(abc)a_x^2b_y^2c_z^2a_xb_xc_x$, $(abc)a_xb_yc_za_x^2b_x^2c_x^2$:
\[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)
+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3\\
&\quad-\frac16a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

Wir haben somit ein relativ vollständiges System mod $(\Delta,\nu)$ erhalten, bestehend aus den vier Formen: $f,\theta,K,j$.

Es folgt daraus: Alle nicht aus dem binären Gebiet übernommenen Überschiebungen von $f$ über $\theta$, ebenso wie die im Binären auf $(ab)^4$ reduzible Überschiebung $(a\theta u)^2$ lassen sich ausdrücken durch Symbole $\Delta$ und $\nu$.

Wir erhalten die für \NFolio{2}{39}das Folgende grundlegenden Reduktionsformeln, durch Spezialisierung von Entwicklung IV, oder kürzer durch direkte Rechnung (Vertauschen der Symbole), für $a_\vartheta(a\theta u)^2$, $a_\vartheta^2(a\theta u)^2$, $(a\theta u)^2$ nach folgendem Ansatz:
\[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2
\end{aligned}
\]
für $(a\theta u)^2$\srcfn{*)}{Gordan--Kerschensteiner, a. a. O. S. 92.}:
\[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2
\end{array}
\]
\endgroup

Wir nehmen dazu die ebenfalls aus der Reduktion des Moduls $(abc)$ entstandene Formel:
\[
\begin{array}{r@{\qquad}l}
(2.) & a_\nu^3a_xu_\nu=\frac13i\cdot u_x.
\end{array}
\]

\emph{Aus den Formeln (1.) und (2.) und den für die Grundform $\nu$ analog gebildeten Formeln leiten sich alle späteren Reduktionsformeln durch Polarisation ab}, ausgenommen die Relationen für die zerfallenden Formen. Aus den Formeln (1.) sehen wir:

Es führt die Formenreihe:
\[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\text{auf}& \text{Symbole }\nu\text{ allein},\\[0.2em]
a_\vartheta &\text{auf}& \text{Symbole }\Delta\text{ und }\nu,\\[0.2em]
(a\theta u)^2 &\text{auf}& \text{Symbole }j,\Delta\text{ und }\nu,\\[0.2em]
(a\theta u)^2\text{ bei Faltung I} &\text{auf}& \text{Symbole }j\text{ und }\nu,\\[0.2em]
(a\theta u)^2\text{ bei Faltung II} &\text{auf}& \text{Symbole }\Delta\text{ und }\nu.
\end{array}
\]

Wir können also ersetzen:
\begingroup
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\begin{enumerate}
\item mod $(\Delta,\nu)$: Faltungen mit $j$ durch entsprechende mit $(a\theta u)^2$ oder $(a\theta u)^3$;
\item \NFolio{2}{40}mod $(\nu)$: Faltungen mit $\Delta$ durch entsprechende mit $a_\vartheta$ oder $a_\vartheta(a\theta u)$ oder auch durch spezielle mit $(a\theta u)^2$ (die nur zu einmaliger Faltung I führen).
\end{enumerate}
\endgroup
Es wird insbesondere:
\[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~6.}\quad\emph{Zurückführung des Moduls $(\Delta,\nu)$ auf den Modul $(\nu)$.}
\end{center}\nopagebreak[4]

Die Reduktionsformeln des letzten Paragraphen geben uns das Mittel, direkt das relativ vollständige System mod $\nu$ aufzustellen; wir werden sehen, daß wir dem System der übernommenen Formen nur die Formen $\Delta$ und $(a\Delta u)=N$ beizufügen haben (analog wie bei der kubischen Form und überhaupt allgemein gültig).

Wir betrachten zur Reduktion des Moduls $\Delta$ alle speziellen in Betracht kommenden Faltungen, d. h. die Faltungen des relativ vollständigen Systems mod $(\Delta,\nu)$ mit dem System von $\Delta$, und gehen aus von den in den Koeffizienten niedrigsten Formen, den Faltungen von $f$ mit $\Delta$.

\NFolio{2}{41}Zur Reduktion der Formen $(a\Delta u)^2$, $(a\Delta u)^3$, $(a\Delta u)^4$ ersetzen wir nach \S~5 die Symbole $\Delta$ durch niedrigere Formen der Formenreihe, d. h. wir entwickeln die Ausdrücke
\[
a_\vartheta b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,
\qquad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\]
1) nach Polaren der Formenreihe $a_\vartheta$ (Symbole $\Delta$ und $\nu$),

2) nach Polaren der Formenreihe $b_\vartheta(b\theta u)^2$ (Symbole $\nu$)

und erhalten die Reduktionsformeln (Rechnung siehe unten):
\[
\begin{aligned}
\text{a)}\quad \underline{(a\Delta u)^2}
&=\frac12(\vartheta \nu x)^2-\frac25f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta \nu x)^2
+u_x^2\left\{\frac16i f-\frac1{40}s\right\},\\
(3.)\quad\text{b)}\quad \underline{(a\Delta u)^3}
&=-\frac3{10}\theta_\nu(\vartheta \nu x),\\
\text{c)}\quad \underline{(a\Delta u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho.
\end{aligned}
\]

(Zu den gleichen Resultaten führt auch die doppelte Reduktion der Ausdrücke $a_\vartheta^2(b\theta u)^2$, $a_\vartheta^2(b\theta u)^3$, $a_\vartheta^2(a\theta u)^2(b\theta u)^2$ und $a_\vartheta^2(a\theta u)(b\theta u)^3$ nach Elimination von $a_j^2$).
Aus den Formeln (3.) folgt, daß $(a\Delta u)^2$ Reduzent ist in bezug auf den Modul $\nu$. Daraus ergibt sich:

1) Die Reduktion des Systems von $\Delta$: Die Formenreihe $(\Delta\Delta' u)^2\equiv a_\vartheta^2(a\Delta u)^2$ hat den Reduzenten $(a\Delta u)^2$ zum Faktor.

2) Die Reduktion des durch Faltung mit dem Modul $\Delta$ entstandenen Systems:

Die Formenreihe $(\theta\Delta u)^2$ hat den Reduzenten $(a\Delta u)^2$ zum Faktor.

Für die Formen $(\theta\Delta u)$ und $\Delta_\vartheta$ ergibt sich:
\[
(a\Delta u)^2(abu)=(\theta\Delta u)-u_x\cdot\Delta_\vartheta(\theta\Delta u),
\]
\[
(a\Delta u)(a\Delta b)=-\frac12\Delta_\vartheta+\frac12u_x\cdot\Delta_\vartheta^2.
\]

Aus dem Reduzenten $(\theta\Delta u)$ folgt aber die Reduktion des durch Faltung mit dem Modul $\Delta$ entstehenden Systems.

\bigskip

Das relativ vollständige System mod $\nu$ besteht also aus den sechs Formen:
\[
f,\ \theta,\ K,\ j,\ \A,\ N.
\]

Als \NFolio{2}{42}Beispiel zur Reihenentwicklung in \S~2 geben wir die Ableitung der Formel (3.)a ausführlich, bei späteren Rechnungen soll direkt die Schlußformel III aufgestellt werden. (Polaren verschwindender Formen sind schon während der Rechnung ausgelassen; die erste Zeile gibt die nach Entwicklung II eingetragenen Werte, die zweite Zeile die, mit der letzten Gleichung des Systems beginnend, rekurrierend gefundenen Schlußwerte.)

Es folgt nach Entwicklung II:
\[
\begin{aligned}
\text{1)}\quad&m=3.\quad n=4.\quad \lambda=2.\quad \mu=0.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\A u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{2)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\A u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{3)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=1.\quad \varkappa=2,
\end{aligned}
\]
\[
\begin{aligned}
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3\\
&\quad-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\NFolio{2}{43}\text{4)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=2.\quad(\varkappa>\nu).\\[0.25em]
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{6)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=3,\\[0.25em]
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[0.7em]
\text{7)}\quad&m=2.\quad n=4.\quad \lambda=2.\quad \mu=\nu=\varkappa=0.\quad(\text{Nach Entwicklung I}),\\[0.25em]
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[0.7em]
\text{8)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=0.\quad(\text{Entwicklung I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{9)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=\varkappa=1.\quad \nu=0.\quad(\text{Entwicklung I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{aligned}
\]

Aus 1) und 4) folgt:
\[
\begin{aligned}
(a\A u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\[0.4em]
(a\A u)^2&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

(Zur Umrechnung in Symbole $\theta$ vgl. \S~8 und 9.)
Formel (3.)a ließe sich noch kürzer durch direkte Übertragung von Entwicklung I unter Einführung der Hilfsvariablen $w=x\widehat{ub}$ berechnen, während \NFolio{2}{44}schon bei Formel (3.)b und (3.)c der von uns eingeschlagene Weg der einfachere wird; bei (3.)b weiß man im voraus, nach \S~9, daß alle Glieder mit dem Faktor $u_x$ auszulassen sind. Man erhält zur Berechnung von (3.)b und (3.)c:
\[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\A u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[0.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\A u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

Nachbemerkung: Analog berechnen sich die nach \S~5 reduziblen Überschiebungen von $f$ über $j$. Es wird
\[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\cdot\left\{\frac92\theta_\nu^2-\frac12H\right\}-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

Aus (3.) und (4.) folgt, durch Übertragung aus dem binären Gebiet,
\[
(\theta\theta'u)^2=\frac13 j\cdot f\modu{\nu}\srcfn{*)}{Gordan--Kerschensteiner, a. a. O. S. 181.}.
\]
Die übrigen Formen der Formenreihe $(\theta\theta'u)^2$ und die Form $\theta'_\vartheta$ sind reduzibel auf Symbole $\nu$. Wir können also ersetzen:
\[
\modu{\nu}:\quad \text{Faltungen mit } f\cdot j \text{ durch entsprechende mit }(\theta\theta'u)^2.
\]
Es wird ferner:
\[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A.\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel III.\quad Das relativ vollständige System mod $(s,\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~7.}\quad\emph{Überblick über die Bildung des Systems.}
\end{center}\nopagebreak[4]

Um von dem relativ vollständigen System mod $\nu$ zu dem relativ vollständigen System mit nächsthöherem Modul überzugehen, hat man nach der Definition \S~3 das System von $\nu$ in bezug auf diesen höheren Modul zu bilden und mit den Formen des relativ vollständigen Systems mod $\nu$ zu falten. Nun aber steht $\nu=u_\nu^4$ als Kontravariante 4. Grades der Form $f$ dualistisch gegenüber. Betrachten wir daher $\nu$ als Grundform, so erhalten wir ein relativ vollständiges System von sechs Formen mod $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$.

Wir haben also zur Bildung des relativ vollständigen Systems mod $s$ (System III) zu überschieben
\[
\begin{array}{ll}
\text{System I:} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{über}\vphantom{\dfrac11}\\[0.3em]
\text{System II:} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\]
Es wird sich zeigen (Formel (13.)), daß die Form $g$ reduzibel ist, daß also System II nur aus fünf Formen besteht.

Im \NFolio{2}{46}Laufe der Rechnung werden die quadratischen Formen
\[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\qquad t=t_x^2=a_\eta^4H_x^2
\]
als Moduln adjungiert, sodaß man ein relativ vollständiges System mod $(s,\varrho,t)$ erhält; und zwar soll der Modul $(\varrho,t)$ als höherer Modul als der Modul $s$ gelten.

Die Anordnung der einzelnen Formen soll nach der Ordnung in den Koeffizienten erfolgen.

Wir normieren die Faltung
\[
\theta_\eta(K_\eta,\theta_l,\ldots)
\]
höher als die Faltung
\[
H_\vartheta(H_k,L_\vartheta,\ldots).
\]
Dadurch ist nach \S~1 und \S~3b die Reihenfolge der einzelnen Formen gleicher Ordnung eindeutig bestimmt.

Die Bildung der Formen gleicher Ordnung wird tabellarisch durchgeführt:

I. Angabe, welche Formen von System I und II miteinander zu falten sind, um die bestimmte Ordnung in den Koeffizienten zu erzielen.

II. Aufstellung der irreduziblen Formen nach dem Schema der Formenreihe.

III. Reduktion der reduziblen oder zerfallenden Formenreihen oder Formen, d. h. derjenigen Stellen, wo die Gesamtformenreihe abbricht, und dadurch der Nachweis, daß alle irreduziblen Bildungen mit den angegebenen erschöpft sind.

IV. Folgerungen, und zwar 1) Angabe neu entstandener Reduzenten, 2) Angabe derjenigen Formen, die nicht in Produkten mit Formen des gleichen Systems in Faltung mit Formen des andern Systems eingehen.

Es wird sich zeigen, daß nur auftreten:

1) Faltungen von je einer Form von System I mit einer Form von System II.

2) Faltungen von Potenzen von $\theta$, bzw. $H$, oder von zwei Formen des einen Systems mit je einer Form des zweiten Systems.

Wir \NFolio{2}{47}werden folgendes Schema zur Faltung erhalten:
\[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{System I}} & \text{gefaltet mit} & \multicolumn{3}{c}{\text{System II}}\\[0.25em]
1. & \text{Ordnung} & f & & 2. & \text{Ordnung} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

Zur Kontrolle der Rechnung dienen, außer der \glqq{}doppelten Reduktion\grqq{}, die beiden speziellen Formen:
\[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\dfrac{i}{6}u_x^2,& s&=\dfrac{i}{3}f,\\
a_\eta^2&=-\dfrac19i\theta,& \A_\nu^2&=\dfrac{i}{6}\theta,& \sigma&=-\dfrac{i}{6}j,\\
g&=-\dfrac23i\A,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\dfrac43if,& a_\eta^2&=\dfrac29i\theta,\\
\A_\nu^2&=\dfrac1{15}i\theta,& \sigma&=\dfrac43ij,& g&=\dfrac43i\A,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

Nachbemerkung: Den Formeln (1.), (2.), (3.), (4.) entsprechen für die Grundform $\nu$ die folgenden:
\[
\tag{5.}
\begin{array}{@{}c|c|c@{}}
\cdot & \underline{H_\nu}=\dfrac13u_x\cdot\sigma & \cdot\\[0.45em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.45em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.45em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\]
\[
\begin{aligned}
A&=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,\\
B&=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,\\
C&=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\end{aligned}
\]
\[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-\frac45u_x\cdot s_\eta(Hsu)^2+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~8.}\quad\emph{Formen dritter Ordnung (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Faltung von $f$ mit $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{Reduktion:}
\[
a_\nu^3=\frac13iu_x\qquad\text{(Formel (2.)).}
\]
\noindent\emph{Folgerungen:} 1) $a_\nu^3$ \NFolio{2}{48}ist Reduzent. 2) $f$ tritt nur in Produkten mit kontragredienten Formen $(j)$ in Faltung mit $\nu$ ein. Das Gleiche gilt für $\nu$ in bezug auf $f$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~9.}\quad\emph{Formen vierter Ordnung (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Faltung von $\theta$ mit $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{Reduktionen:} Aus dem Reduzenten $a_\nu^3$ durch doppelte Reduktion der Ausdrücke
$a_\nu^3(abu)$, $a_\nu^3b_\nu$, $a_\nu^3b_\nu(abu)$ nach dem Ansatz:
\[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3
=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4
=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s
=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s
=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

Es entstehen die Formeln:
\[
\tag{9.}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
&\underline{\theta_\nu^3(\vartheta\nu x)}=0
&\underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{adj. Modul, \S~7}).\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
&&
\end{array}
\]

\noindent\emph{Folgerungen:} 1) $\theta_\nu^2(\vartheta\nu x)^2$ \NFolio{2}{49}ist Reduzent.
2) $\nu$ tritt nur in Produkten mit kontragredienten Formen $(g)$ in Faltung mit $\theta$ ein.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~10.}\quad\emph{Formen fünfter Ordnung (System III).}
\end{center}\nopagebreak[4]

\[
\text{Faltung von }\left\{\begin{array}{l}
K,j,\A \text{ mit }\nu,\\
f\text{ mit }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\]
\[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) Formenreihe $K_\nu^3$: Reduzent $a_\nu^3$.

Form $K_\nu^2(k\nu x)^2$: Reduzent $\theta_\nu^2(\vartheta\nu x)^2$.
\[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\]
\NFolio{2}{50}sind zerfallende Formen nach \S~3.

\noindent B) Form
\[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\]
\[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{vgl. \S~5 Schluß}).
\]

\noindent C) Form $\A_\nu^4$: Reduzent $\theta_\nu^4$.

Formen $\A_\nu^2$ und $\A_\nu^3$: Reduzent $a_\nu^3$ oder $\theta_\nu^4$ durch Ersetzen der Form $\A$ durch niedere Formen der Formenreihe (\S~5 Schluß), d. h. durch doppelte Reduktion der Ausdrücke
\[
a_\vartheta a_\nu^3,\qquad
a_\vartheta a_\nu^3\theta_\nu\ \text{und}\
a_\vartheta\theta_\nu^4.
\]
Die doppelte Berechnung von $\A_\nu^3$ gibt Anlaß zur Reduktion der höheren Form $a_\eta^3$.

\noindent\NFolio{2}{51}\emph{Reduktionsformeln:}
\[
\tag{10.}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{Ableitung der Formeln:}
\[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_\nu^3\Sic{5}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\]
\[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) Reduktion von $a_\eta^3$ durch doppelte Reduktion von $\A_\nu^3$ (C).

Die übrigen \NFolio{2}{52}Reduktionen durch Rechnung, die der in \S~9 dualistisch entgegengesetzt ist.

\noindent\emph{Reduktionsformeln:}
\[
\tag{11.}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3&
\underline{a_\eta^2(aHu)^2}&=\dfrac49 i \nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
&\underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{als Modul adjungiert}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $(j\nu x)^4$, $\A_\nu^2$, $a_\eta^2(aHu)$ sind Reduzenten.

2) $\nu$ tritt nur in Produkten mit kontragredienten Formen in Faltung mit $K,j,\A$ ein; das gleiche gilt von $f$ in bezug auf $H$ und von $j$ in bezug auf $\nu$, da $\theta_\nu(\vartheta\cdot j,\nu,x)^3$ nach \S~11 B reduzibel wird.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~11.}\quad\emph{Formen sechster Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta^2,\ f\cdot j,\ N \text{ mit }\nu,\\
\theta\text{ mit }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) $(\vartheta^2\nu x)^4$ zerfällt nach Formel (3.)a:
\[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$ \NFolio{2}{53}zerfällt nach Formel (9.)a, indem wir nach \S~6 Schluß $f\cdot j$ durch $(\theta\theta'u)^2$ ersetzen, und die Reduzibilität von $\theta_\vartheta'$ beachten:
\[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\]
Formen $a_\nu(j\nu x)^3$ und $a_\nu^2(j\nu x)^2$: Reduzent $a_j$ und $(j\nu x)^4$:
\[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\]
\[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) Formenreihe $N_\nu^2$; Reduzent $\A_\nu^2$.
$(n\nu x)$ und $N_\nu(n\nu x)$ zerfallen als Überschiebung über Funktionaldeterminanten nach \S~3.

\noindent D) \emph{Übersicht über die Reduktionen:}

a) Formenreihe $\theta_\eta^2H_\vartheta$: Reduzent $a_\eta^2(aHu)$. (Führt auf Formen mit höheren Symbolen.)

b) Formenreihe $\theta_\eta H_\vartheta$: Reduzent $a_\eta^2(aHu)$ durch doppelte Reduktion.
(Führt auf Formen mit höheren Symbolen und auf höhere Formen der Gesamtformenreihe, d. h. auf die Formenreihe $\theta_\eta^2$.) Wir betrachten an Stelle von $\theta_\eta H_\vartheta$ die Formenreihe
\[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\]
ersetzen darin die Symbole $\theta$ durch die niedere Form $(abu)$, gelangen so zur doppelten Reduktion der Formenreihe
\[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s}
\]
bis zur Endform
\[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\]

c) Formenreihe $\theta_\eta^3$: Durch doppelte Reduktion derjenigen Formen, die zugleich den Formenreihen $\theta_\eta H_\vartheta$ und $\theta_\eta^2H_\vartheta$ angehören -- d. h. der Formen der Formenreihe $\theta_\eta^2H_\vartheta$ -- auf Formen mit höheren Symbolen einerseits, auf Formen mit höheren Symbolen und auf die höhere Formenreihe $\theta_\eta^3$ andererseits.

d) Formen $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\vartheta\eta x)^2$, $\theta_\eta^3(\vartheta\eta x)$: Durch doppelte Reduktion mittelst des Reduzenten $a$\Sic{6} analog der Rechnung von \S~9.

e) Formen $\theta_\eta^2(\theta Hu)^2$ und $\theta_\eta^2(\vartheta\eta x)^2$: Durch doppelte Reduktion der Ausdrücke $\A_\nu^2(a\A u)^4$ und $(a\A\widehat{\nu x})^4$ mittelst der Reduzenten $\A_\nu^2$ und $(a\A u)^4$.

f) Formen $H_\vartheta$ und $H_\vartheta^2$: Zerfallende Formen. Ergibt sich bei $H_\vartheta^2$ durch doppelte Reduktion des Ausdrucks $\A_\nu^2(a\A u)^2$ oder auch durch direkte Berechnung der Produkte $(a_\nu^2)^2$, $a_\nu^2\cdot b_{\nu_1}$ durch Formen des Systems. (Die \NFolio{2}{54}analoge Berechnung von $(a_\nu)^2$ gibt eine Relation zwischen zerfallenden Formen.)

g) Reduktion höherer Formen dadurch, daß Formen der Formenreihe $\theta\cdot H$ zwei Reduktionsmöglichkeiten zulassen (zwei reduziblen Formenreihen angehören) und zwar:
\[
\begin{array}{rl}
g&\text{durch doppelte Reduktion von }\theta_\eta^2(\vartheta\eta x)^2:\text{ läßt Reduktion d) und e) zu;}\\[0.3em]
s_\vartheta^2(\theta s u)&\text{durch doppelte Reduktion von }\theta_\eta^3(\vartheta\eta x):\text{ läßt Reduktion c) und d) zu}\\[0.3em]
s_\vartheta^2(\theta s u)^2&\text{durch doppelte Reduktion von }\theta_\eta^2H_\vartheta^2:\text{ läßt Reduktion a) zu und hat}\\
&\text{Reduzent }\theta_\nu^2(\vartheta\nu x)^2\text{ zum Faktor;}\\[0.3em]
s_\nu^2&\text{durch doppelte Reduktion von }\theta_\eta^3H_\vartheta:\text{ läßt Reduktion a) und c) zu.}
\end{array}
\]
Der Nachweis der Unabhängigkeit der übrigen Formen ergibt sich durch doppelte Reduktion der Formenreihe $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$.

\noindent\emph{Ausführung der Reduktionen:}

Die Existenz der Reduktionen a), b), c), d) ist a priori klar, da nach dem angegebenen Bildungsgesetz die bei der doppelten Reduktion entstehenden Relationen von einander unabhängig sind. Bei den Reduktionen e), f), g) ist durch Rechnung nachzuweisen, daß keine Identitäten entstehen.

Wir geben, symmetrisch zum Diagonalglied in der Formenreihe $\theta\cdot H$ bis zur Form $\theta_\eta$ vorangehend, teilweise mit Andeutung der Rechnung, auch die durch Reduktion a), b), c), d) gewonnenen Formeln, da sie zum Teil bei Reduktion e), f), g), zum Teil später Anwendung finden.

\noindent 1) $H_\vartheta$ und $H_\vartheta^2$ nach f). Nach dem Ansatz\srcfn{*)}{Das Zeichen $\sim$ an Stelle des Gleichheitszeichens bedeutet, daß Produkte aus $u_x$ mit höheren Formen, als die durch Faltung III und IV entstehenden, ausgelassen sind.}
\[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\]
entstehen unter Eintragung \NFolio{2}{55}des Wertes von $\theta_\eta H_\vartheta$ die Formeln:
\[
\tag{12.}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2+\frac1{12}s\cdot\nu-\frac19 i f\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent 2) $\theta_\eta H_\vartheta$ nach b):
\[
\begin{aligned}
a_\eta^2(aHu)(abu)
&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)\sim\theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\]
Nach den Formeln (5.) und (11.) folgt:
\[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent 3) $\theta_\eta H_\vartheta(\theta Hu)$ berechnet sich nach b) analog wie $\theta_\eta H_\vartheta$:
\[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) $\theta_\eta H_\vartheta(\vartheta\eta x)$ nach b); $\theta_\eta^2(\vartheta\eta x)$ nach d) (vgl. \S~9):
\[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\]
\[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{ccc}
\theta_\eta H_\vartheta^2\text{ nach b)},&
\theta_\eta^2H_\vartheta\text{ nach a)},&
\theta_\eta^2H_\vartheta\text{ nach b) und dadurch }\theta_\eta^3\text{ nach c)},\\
\text{aus }a_\eta^2(aHb)(bHu);&
\text{aus }a_\eta^2(Hab)(abu);&
\text{aus }a_\eta^3(bHu)(abu):
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\varrho-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\varrho-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{und daraus}
\]
\[
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) $\theta_\eta^2(\theta Hu)^2$ nach e):
\[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)\Sic{7}+\nu\cdot\varrho
\quad(\text{nach Formel (3.) c}),
\]
\[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{nach Formel (10.) a}),
\]
\[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent 7) $\theta_\eta^2(\vartheta\eta x)^2$ nach d) und e). Daraus Reduktion der höheren Form $g$.

Nach \NFolio{2}{56}analoger Rechnung wie in \S~9 folgt:
\[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta\Sic{8}-\frac1{12}g=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\varrho x)^2+\frac4{15}f\cdot a_\varrho^2+\frac8{15}f\cdot t\quad(\text{nach Formel (11.)}).
\end{aligned}
\]
\NFolio{2}{57}Nach entsprechender Rechnung wie oben folgt:
\[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{nach Formel (3.) c}),
\]
\[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&=-\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{nach Formel (10.)}):
\end{aligned}
\]
\[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\varrho x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\]
und durch Vergleichen der beiden Werte von $\theta_\eta^2(\vartheta\eta x)^2$ nach g):
\srcnumdisplay{(13.)\srcfnmark{*)}}{%
0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}

\srcfntext{*)}{Es ist dies die in der Anmerkung zur Einleitung erwähnte Relation zwischen den drei Kovarianten 6. Ordnung und 6. Grades.}

\noindent 8) $\theta_\eta^2H_\vartheta(\theta Hu)$ nach a) und b), daraus $\theta_\eta^3(\theta Hu)$ nach c) (Formen mit dem Faktor $u_x$ verschwinden):
\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\varrho x),
\]
\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\varrho x),
\]
\[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent 9) $\theta_\eta^2H_\vartheta(\vartheta\eta x)$ nach a) und b), daraus $\theta_\eta^3(\vartheta\eta x)$ nach c). $\theta_\eta^3(\vartheta\eta x)$ nach d), daraus Reduktion der höheren Form $s_\vartheta^2(\theta su)$ nach g) (Formen mit dem Faktor $u_x$ verschwinden):
\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\]
\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\]
\[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\]
\[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\varrho(\vartheta\varrho x)+\frac15(atu):
\]
\srcnumdisplay{(14.)}{%
s_\vartheta^2(\theta su)=\frac45\theta_\varrho(\vartheta\varrho x)+\frac25(atu).
}

\noindent \NFolio{2}{58}10) $\theta_\eta^2H_\vartheta^2$ nach a) und durch Reduzent $\theta_\nu^2(\vartheta\nu x)^2$, $\theta_\eta^3H_\vartheta$ nach a) und c), $\theta_\eta^4$ nach c), daraus Reduktion der höheren Formen $s_\vartheta^2(\theta su)^2$ und $s_\nu^2$ nach g):
\[
\begin{aligned}
\text{Nach a)}\quad
\theta_n^2\Sic{9}H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{Durch }\theta_\nu^2(\vartheta\nu x)^2.\quad
\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\varrho x)^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{Nach a)}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2.
\end{aligned}
\]
\[
\begin{aligned}
\text{Nach c)}\quad
\theta_\eta^3H_\vartheta:\quad a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\varrho x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\]
Nach c)
\[
\theta_\eta^4=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\varrho^2-\frac{14}{45}(\nu\varrho x)^2+\frac2{15}(atu)^2.
\]
Nach g) aus den zwei Werten für $\theta_\eta^2H_\vartheta^2$:
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (15.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\varrho x)^2-\frac19J\cdot u_x^2\\
&=\frac89i\cdot a_\nu^2+\frac8{15}\theta_\varrho^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\varrho x)^2-\frac4{27}i^2\cdot u_x^2.
\end{aligned}
\)
\end{minipage}
\par\smallskip
Nach g) aus den zwei Werten für $\theta_\eta^3H_\vartheta$:
\par\smallskip\noindent
\begin{minipage}[c]{3.6em}
\centering (16.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-3.6em\relax}
\centering
\(\displaystyle
s_\nu^2=\frac43i\cdot a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-\frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2.
\)
\end{minipage}
\par\smallskip
Formel (16.) gibt die Grundlage zur Reduktion des Moduls $(ss'u)^4$, \NFolio{2}{59}Formel (13.) zur Reduktion des Systems von $s$. (\S~17.)

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $a_\nu(j\nu x)^3$, $\theta_\eta H_\vartheta$, $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\theta Hu)^2$ sind Reduzenten, $a_\nu(j\nu x)^2$, $H_\vartheta$ und $H_\vartheta^2$ zerfallende Formen.

2) Die Form des Systems II: $j(\nu)=g=(\nu\eta x)^4H_x^2$ ist reduzibel.

3) $\nu$ tritt, da die einzige kontragrediente Form $g$ reduzibel wird, überhaupt nicht in Potenzen oder in Produkten mit Formen des gleichen Systems in Faltung mit System I ein.

$\theta$ tritt nur als Kontravariante betrachtet in Produkten oder Potenzen in Faltung ein, und entsprechend $H$ als Kovariante betrachtet (vgl. \S~13 B).

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~12.}\quad\emph{Formen siebenter Ordnung.}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta\cdot K\text{ mit }\nu,\\
K,j,\A\text{ mit }H,\\
f\text{ mit }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$ zerfällt als einmalige Überschiebung über die zerfallende Form $(\vartheta^2\nu x)^4$.

\noindent B) Formenreihe $H_kK_\eta$: Reduzent $H_\vartheta\theta_\eta$.

Formenreihe $K_\eta^2(KHu)$: Reduzent $a_\eta^2(aHu)$.

Formenreihe $K_\eta^2(k\eta x)$: Reduzent $\theta_\eta^2(\vartheta\eta x)$.

Die \NFolio{2}{60}daraus sich ergebende doppelte Reduktion der Formenreihe $K_\eta^3$ gibt Anlaß zur Reduktion der höheren Formenreihe $(j\eta x)^3$.

$(KHu)$, $(k\eta x)$, $K_\eta(k\eta x)$ zerfallende Formen nach \S~3.

$H_k(KHu)$, $K_\eta(KHu)$ zerfallen als entstanden durch einmalige Faltung mit der zerfallenden Form $K_\nu(k\nu x)$ und der Funktionaldeterminante
\[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\]
Der doppelten Darstellung von $K_\nu^2$ entspricht eine Relation zwischen zerfallenden Formen. Es wird:
\[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{Produktsatz})\modu{(\nu^3)},\end{aligned}
\]
\[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu:
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{Produkte von Formen, unter denen eine Kontravariante ist, wie in diesem Fall $f\cdot\theta_\nu^3\cdot \nu$, sind bei allen Relationen zwischen zerfallenden Formen weggelassen, da sie bei der Anwendung der Formeln bei System $s_{IV}$ keine Bedeutung haben.}
Die Formen $H_k$, $H_k(k\eta x)$, $H_k^2$, $H_k^2(k\eta x)$ zerfallen als entstanden durch einmalige Faltung mit den zerfallenden Formen $H_\vartheta$ und $H_\vartheta^2$ (vgl. \S~3. 2), a) und b)).

Es ist
\[
H_k=H_\vartheta(a\theta u)\sim[H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu).\qquad(\text{Spezialisierung }y=\widehat{uv}\text{ von 2) a}).
\]
\[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S~3. 2)b).
\]
\[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent C) \NFolio{2}{61}Formenreihe $(j\eta x)^3$: Reduzibel durch doppelte Reduktion der Formenreihe $K_\eta^3$ nach B); nach dem Ansatz:
\[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{Vgl. \S~5 Schluß.})
\end{aligned}
\]
Der analoge Ansatz gilt bis zur Schlußform der Formenreihe:
\[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\]
Form $(j\eta x)^2$: Zerfällt 1) durch zweimalige \protect\Example{75}Polarisation der Relation für die zerfallende Form $H_\vartheta^2$ ((12.) b);

2) durch direkte Berechnung des Produktes $a_\nu\cdot\theta_\nu^3$; dadurch Zerfallen der höheren Form $(\A Hu)^2$. Es wird:
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (18.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2\cdot a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3\cdot a_{\nu_1}
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}
\)
\end{minipage}
\par\smallskip
nach dem Ansatz:
\[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{Produktsatz})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\]
\[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) Formenreihe $\A_\eta(\A Hu)$: Reduzent $\A_\nu^2$.

$(\A Hu)^2$ zerfallende Form \NFolio{2}{62}nach C).

\noindent E) Formenreihe $a_l^2(aLu)$: Reduzent $a_\eta^2(aHu)$.
Formen $(aLu)$ und $a_l(aLu)$: Zerfallen als Überschiebungen über Funktionaldeterminanten nach \S~3.

\noindent F) Formenreihe $a_\sigma^3$: Reduzent $a_\eta^3$.

Formen $a_\sigma^2$ und $a_\sigma^3$: Reduzent $a_\nu^3$ und $a_\eta^3$ durch doppelte Reduktion der entsprechenden Ausdrücke
\[
H_\nu a_\nu^3\quad\text{und}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{und}\quad H_\nu a_\eta^4
\]
(vgl. \S~10. C) Reduktion von $\A_\nu^2$ und $\A_\nu^3$).

Daraus Reduktion für die höheren Formen $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu(asu)^2$ und für Formen in Symbolen $\R,t$ ($a_\nu a_\varrho^2$) unter Berücksichtigung von (16.):
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (19.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0.
\end{array}\right\}\modu{(\R,t)}
\)
\end{minipage}
\par\smallskip
Form $a_\sigma$: Zerfällt durch Polarisation von (12.)b oder kürzer durch direkte Entwicklung des Produktes $a_\nu^2\cdot\theta_\nu^3$ nach dem Ansatz:
\[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\]
\NFolio{2}{63}und unter Berücksichtigung der Reduktion von $Hj\Sic{10}(j\eta x)^2$ (C):
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (20.)
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.\)
\end{minipage}
\par\smallskip

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $(j\eta x)^3$, $\A_\eta(\A Hu)$, $a_\sigma^2$ sind Reduzenten, $(j\eta x)^2$, $(\A Hu)^2$, $a_\sigma$ zerfallende Formen.

2) $f$ tritt nur in Produkten mit kontragredienten Formen in Faltung mit $L$ ein, $f$ und daher auch $K$ und $N$ überhaupt nicht in Faltung mit $\sigma$ und folglich auch $(\nu\sigma x)$. $j$ tritt nur in Produkten mit kontragredienten Formen, $\A$ überhaupt nicht in Produkten in Faltung mit $H$ und $L$ ein (folgt aus $\A_\eta(\A Hu)$ und $(\A Hu)^2$). Ebenso tritt $\sigma$ und folglich $(\nu\sigma x)$ nicht in Produkten in Faltung mit irgendeiner Form von System I ein. Es bleiben an Produkten in System II, unter Berücksichtigung der Folgerungen in \S~11, nur Potenzen von $H$ und Produkte von $H$ mit $L$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~13.}\quad\emph{Formen achter Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\A\cdot j\text{ mit }\nu,\\
\theta^2,
 f\cdot j,
 N\text{ mit }H,\\
\theta\text{ mit }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

\noindent A) $\A_\nu(j\nu x)^3$: Reduzent $a_\nu(j\nu x)^3$.

$\A_\nu(j\nu x)^2$ reduzibel durch die zerfallende Form $a_\nu(j\nu x)^2$ nach \S~3. 2)b unter Berücksichtigung des Reduzenten $\theta_{\vartheta'}$. Denn nach \S~11 B) wird:
\[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\]
(Reduzent $a_j$ \NFolio{2}{64}und $\theta_{\vartheta'}$).

\noindent B) Die Formen $H_\vartheta(\vartheta'\eta x)^2$, $H_\vartheta^2(\vartheta'\eta x)$, $H_\vartheta^2(\vartheta'\eta x)^2$ zerfallen als entstanden durch sukzessive einmalige Faltung mit den zerfallenden Formen $H_\vartheta$ und $H_\vartheta^2$, bzw. $H_\vartheta a_\eta$ und $H_\vartheta^2a_\eta$ nach \S~3. 2)b) und nach der Relation:
\[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\]

\noindent C) Formenreihe $a_\eta(j\eta x)^2$: Reduzenten $a_j$ und $(j\eta x)^3$.

Form $a_\eta(j\eta x)$ zerfällt: Reduzent $a_j$ und einmalige Faltung mit der zerfallenden Form $(j\eta x)^2$ nach \S~3, 2)a (Spezialisierung $y=uv$).

Form $a_\eta H_j$ zerfällt: 1) durch einmalige Faltung mit der zerfallenden Form $a_\nu(j\nu x)^2$;

2) durch spezielle zweimalige Faltung mit der zerfallenden Form $(j\eta x)^2$; daraus eine Relation zwischen zerfallenden Formen.

Aus $a_\nu(j\nu x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\]
Aus $(j\eta x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\]
(Produkte mit Kontravarianten sind ausgelassen), nach dem Ansatz:
\[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\]
und Vertauschung der Symbole in $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$.

\noindent D) Formenreihe $N_\eta(NHu)$: Reduzent $\A_\nu^2$.

$(NHu)$, $(n\eta x)$, $N_\eta(n\eta x)$, $H_n(NHu)$ zerfallende Formen (vgl. \S~12 B), $(NHu)^2$ zerfällt durch einmalige Faltung mit der Form $(\A Hu)^2$.

\noindent E) Formenreihen $\theta_lL_\vartheta$, $\theta_l^2(\theta Lu)^2$, $\theta_l^2(\vartheta lx)$:

Reduzenten: $\theta_\eta H_\vartheta$, $\theta_\eta^2(\theta Hu)^2$, $\theta_\eta^2(\vartheta\eta x)$.

Formen $(\theta Lu)$, $(\vartheta lx)$, $L_\vartheta$, $L_\vartheta(\theta Lu)$, $\theta_l(\theta Lu)$, $L_\vartheta(\vartheta lx)$, $\theta_l(\vartheta lx)$, $L_\vartheta^2$, $L_\vartheta^2(\theta Lu)$, $\theta_l^2(\theta Lu)$ zerfallen. (Den zerfallenden Formen von \S~12 B) dualistisch entgegengesetzt).

\noindent F) Formenreihe $\theta_\sigma(\vartheta\sigma x)$: Reduzent $a_\sigma^2$.

Formen $(\vartheta\sigma x)$ und $(\vartheta\sigma x)^2$ zerfallen, als entstanden durch einmalige Faltung mit der zerfallenden Form $a_\sigma$; $\theta_\sigma$ durch zweimalige Faltung entstanden, zerfällt, da die Formenreihe
\[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{modulo }(s,\R,t,i,J):
\]
\[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$\theta^3$ oder $\theta^2K$ \NFolio{2}{65}tritt nicht in Faltung mit $H$ ein; $\theta$ nur als Kontravariante betrachtet in Potenzen oder Produkten in Faltung mit $L$, überhaupt nicht in Faltung mit $\sigma$ und $(\nu\sigma x)$.

$N$ tritt nicht in Produkten in Faltung mit irgend einer Form von System II ein, ebensowenig wie mit Potenzen oder Produkten von Formen von System II. Es bleiben an Produkten in System I, unter Berücksichtigung der Folgerungen der letzten Paragraphen, nur Produkte $f\cdot j$, $\A\cdot j$, Potenzen von $\theta$ und Produkte von $\theta\cdot K$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~14.}\quad\emph{Formen neunter Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta\cdot K\text{ mit }H,\\
K,j,\A\text{ mit }L,\\
j,\A\text{ mit }\sigma,\\
f\text{ mit }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{Irreduzible Formen:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) die Formen $H_\vartheta(k\eta x)^3$, $H_\vartheta^2(k\eta x)^2$, $H_\vartheta^2(k\eta x)^3$ zerfallen als entstanden durch sukzessive einmalige Faltung mit zerfallenden Formen.

B) Formenreihen $K_lL_k$, $K_l^2(KLu)$, $K_l^2(klx)$:

Reduzenten: $\theta_\eta H_\vartheta$, $a_\eta^2(aHu)$, $\theta_\eta^2(\vartheta\eta x)$.

Formen $K_l$, $K_l(KLu)$, $K_l(klx)$, $(KLu)^2$, $(klx)^2$ zerfallen als Überschiebungen über Funktionaldeterminanten (\S~3).

Formen $L_k$, $L_k(KLu)$, $L_k(KLu)^2$, $L_k(klx)$, $L_k(klx)^2$, $L_k^2$, $L_k^2(KLu)$, $L_k^2(klx)$, $L_k^3$, $K_l(KLu)^2$, $K_l(klx)^2$ zerfallen als entstanden durch einmalige Faltung mit den zerfallenden Formen:
\[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx)
\]
nach \S~3. 2), a) und b).

C) Formenreihe $(jlx)^3$: Reduzent $(j\eta x)^3$.

Formen $(jlx)^2$ und $L_j(jlx)$: Entstanden durch einmalige Faltung mit der zerfallenden Form $(j\eta x)^2$.

D) Formenreihe $\A_l(\A Lu)$: Reduzent $\A_\nu^2$.

Formen $(\A Lu)^2$, $(\A Lu)^3$: Einmalige Faltung mit der zerfallenden Form $(\A Hu)^2$.

E) Formenreihe $(j\sigma x)^2$: Reduzent $a_\sigma^2$ durch Ersetzen von $j$ durch niedrigere Formen der Formenreihe (\S~5):
\[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots
\qquad
 a_\sigma^2(a\theta\sigma x)^2\Sic{11}=\frac13(j\sigma x)^4.
\]
F) Formenreihe $\A_\sigma^2$: Reduzent $a_\sigma^2$.

Form $\A_\sigma$: Reduzent $a_\sigma^2$ durch Ersetzen von $\A$ durch niedrigere Formen der Formenreihe:
\[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{Folgerungen:} Nur die Form $j$ tritt in Faltung mit $\sigma$ und $(\nu\sigma x)$ \NFolio{2}{67}ein.

$N$ tritt nicht in Faltung mit $L$ ein, da die $\A_l$ entsprechende Form $N_l$ zerfällt.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~15.}\quad\emph{Formen zehnter Ordnung (System III).}
\end{center}\nopagebreak[4]
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{ mit }L,\\
\theta\text{ mit }H^2.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) und B): Zerfallen der übrigen Formen durch einmalige Faltung mit zerfallenden Formen.

C) Zerfallen der übrigen Formen nach \S~13 B) durch dualistisch entgegengesetzte Betrachtung.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$\theta^2\cdot K$ tritt nicht in Faltung mit $L$ ein; entsprechend $H^2L$ nicht in Faltung mit $K$. $H^3$ und $H^2L$ treten nicht in Faltung mit $\theta$ ein. Das Schema zur Faltung \S~7 ist somit bewiesen.

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S~16.}\quad\emph{Formen 11., 12., 13., 15. Ordnung (System III).}
\end{center}\nopagebreak[4]

\noindent\emph{11. Ordnung.}
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta\cdot K\text{ mit }L,\\
K,j\text{ mit }H^2,\\
j\text{ mit }(\nu\sigma x),\\
f\text{ mit }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{12. Ordnung.}
\[
\text{Faltung von }\left\{\begin{array}{l}
\theta^3\text{ mit }L,\\
\theta\text{ mit }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u^4)\Sic{12}.\end{array}
\]

\noindent\emph{13. Ordnung.}
\[
\text{Faltung von }K\text{ mit }H\cdot L.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{15. Ordnung.}
\[
\text{Faltung von }K\text{ mit }H_3\Sic{13}.
\]
\noindent\emph{Irreduzible Form:}
\[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Formen $H_{j^3}^2$, $H_{j^4}^2$. Reduzent $L_j^3$ aus der Relation:
\[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\]
Zerfallen oder Reduzibilität der übrigen Formen nach den Betrachtungen der früheren Paragraphen.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

Nach dem Schema \NFolio{2}{69}zur Faltung \S~7 und den Folgerungen der \S\S~8 bis 15 sind hiermit die irreduziblen Formen des Systems III (117 Formen) erschöpft.

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Kapitel IV.\quad Das relativ vollständige System mod $(\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~17.}\quad\emph{Reduktion des Moduls $(ss'u)^4$ und des Systems von $s$.}
\end{center}\nopagebreak[4]

Zur Bildung des nächsthöheren relativ vollständigen Systems hat man nach Analogie von \S~7 das System von $s$ in bezug auf den nächsten Modul
\[
\nu(s)=(ss'u)^4
\]
zu bilden und mit den Formen des relativ vollständigen Systems mod $s$ zu falten. Es soll gezeigt werden, daß bei Einführung des Moduls $(\varrho,t)$ als höheren Moduls
\[
\begin{array}{ll}
\text{A)}&\text{der Modul }(ss'u)^4\text{ reduzibel wird,}\vphantom{\dfrac11}\\
\text{B)}&\text{das System von }s\text{ aus der einzigen Form }s\text{ besteht.}
\end{array}
\]

A) Die Reduktion des Moduls $(ss'u)^4$ ergibt sich sofort aus dem durch Formel (16.) \S~11 gefundenen Reduzenten $s_\nu^2$. Aus
\[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\]
folgt durch Polarisation von $x$ nach $\nu_1$:
\srcnumdisplay{(21.)\srcfnmark{*)}}{%
\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu
\end{aligned}
}
\noindent und damit die Reduktion des Moduls $(ss'u)^4$.

\srcfntext{*)}{Aus Formel (21.) folgt die in der Anmerkung zur Einleitung erwähnte Relation zwischen den drei Invarianten 9. Ordnung, unter Anwendung von Formel (10.)c
\srcnumdisplay{(22.)}{%
\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) Die Reduktion von
\[
Z=(ss'u)^2=\theta(s)
\]
und daraus die Reduktion des Systems von $s$ ergibt sich durch Ersetzen der Form $Z$ durch die niedrigere Form $g_\nu^2$ nach Formel (8.)b, \S~7 unter Berücksichtigung der Relation
\[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z.
\]
\NFolio{2}{70}Die Form $g_\nu^2$ hat nach Formel (13.), \S~11 den Reduzenten $s_\nu^2$ zum Faktor. Es wird, nach Formel (8.) und (16.):
\[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)},
\]
nach Formel (13.), (14.), (15.), (16.):
\[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)}:
\end{aligned}
\]
\srcnumdisplay{(23.)}{%
Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
}

Das relativ vollständige System mod $((ss'u)^4,\varrho,t)$ geht also über in ein relativ vollständiges System mod $(\varrho,t)$, und aus diesem entsteht durch Überschiebung über das bekannte System zweier quadratischen Formen das absolut vollständige. Zur Bildung des relativ vollständigen Systems mod $(\varrho,t)$ haben wir, da nach Formel (23.) das System von $s$ sich reduziert auf die Form $s$, das relativ vollständige System mod $(s,\varrho,t)$ über $s$ und Potenzen von $s$ zu überschieben. Es wird sich zeigen, daß Potenzen von $s$ nur mit System I in Faltung eingehen.

Als \glqq{}höhere \NFolio{2}{71}Formen\grqq{} definieren wir unter den Formen gleicher Ordnung und gleichen Grades diejenigen, die aus höheren Formen des relativ vollständigen Systems mod $(s,\varrho,t)$ durch Faltung mit $s$ hervorgegangen sind, indem wir die Faltung mit $s$ nur als Polarisation der ursprünglichen Formen betrachten. Dadurch ist die Anordnung der einzelnen Formen eindeutig bestimmt [vgl. \S~1. Formenreihen 2)]. Es wird beispielsweise:
\begingroup\postdisplaypenalty=10000\relax\[
(\theta_\eta(\theta Hu),s,u)^2\text{ höher als }s_\eta((\theta Hu)^2,s,u)\srcfnmark{*)},
\]\srcfntext{*)}{Der kürzeren Schreibart willen nehmen wir das Glied der Überschiebung an Stelle der vollständigen Überschiebung $[(\theta Hu)^2]_{\widehat{su}}s$ als Form des Systems auf. Bei Aufstellung von Formeln werden alle Überschiebungen durch ihre Anfangsglieder ersetzt; z. B.: $(\theta_\eta(\theta Hu),s,u)^2$ durch $\theta_\eta(\theta Hu)(\theta su)^2$.}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{ höher als }(\theta_\eta(\theta Hu),s,u)^2.
\]

Wir teilen das entstehende System in die vier Teilsysteme:
\[
\begin{array}{ll}
\text{System }s_I:&\text{Entstanden durch Faltung von }s\text{ und Potenzen von }s\text{ mit System I.}\\
\text{System }s_{II}:&\text{Entstanden durch Faltung von }s\text{ mit System II.}\\
\text{System }s_{III}:&\text{Entstanden durch Faltung von }s\text{ mit den einzelnen Formen}\\
&\text{(ohne Produkte) von System III und mit Produkten von je}\\
&\text{einer Form von System I und II.}\\
\text{System }s_{IV}:&\text{Entstanden durch Faltung von }s\text{ mit Produkten von je einer}\\
&\text{Form von System I und III, II und III, III und III.}
\end{array}
\]
Bemerkt sei noch, daß von jetzt an alle Formeln mod $(\varrho,t)$ zu verstehen sind, von Formel (27.) an mod $(\varrho,t,i,J,\text{ höhere Formen})$, ohne daß dies jedesmal ausdrücklich angegeben wird.

Zur Reduktion stellen wir die früher gewonnenen Formeln zusammen:
\srcnumdisplay{(24.)}{%
\begin{aligned}
s_\nu^2&=\frac43i\,a_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,\\
s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\
g&=2s_\vartheta^2-\frac43i\Delta,\\
s_\vartheta^2(\theta su)&=0,\\
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,\quad g_\nu^4=0.
\end{aligned}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}
\[
 s_\nu^2,\quad s_\vartheta^2(\theta su),\quad s_\vartheta^2s_\nu,\quad s_\vartheta^2\theta_\nu
\]
sind Reduzenten.

\begingroup
\abovedisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayskip=7.6pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S~18.}\quad\emph{System $s_I$.}
\end{center}\nopagebreak[4]

\[
\text{Faltung von }\left\{\begin{array}{l}
s\text{ mit } f;\ \theta;\ K,j,\Delta;\ f\cdot j,N;\ \Delta\cdot j,\\
s^2\text{ mit }\theta,K.
\end{array}\right.
\]

\noindent\emph{Irreduzible Formen.}

\noindent 5. Ordnung.
\[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent 6. Ordnung.
\[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent 7. Ordnung.
\[
\begin{array}{c@{\quad}c@{\quad}c@{\quad}c@{\qquad}l}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4&\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3&
\text{B)}\ s_j,\\
\cdot&s_k^2&\cdot&\cdot,&
\text{C)}\ (\Delta su),\ (\Delta su)^2.
\end{array}
\]

\noindent 8. Ordnung.
\[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent 10. Ordnung.
\[
\text{A)}\ s_j(\Delta su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent 11. Ordnung.
\[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Die Formenreihen
\[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\Delta su)^3,\quad (Nsu)^3
\]
haben den Reduzenten $s_\vartheta^2(\theta su)$ \NFolio{2}{73}zum Faktor, $s_j^2$ und $(\Delta su)^3$ durch Zurückgehen von $j$ und $\Delta$ auf niedrigere Formen der Formenreihe:
\[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\Delta su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\Delta su)^4+\frac13s_j^2.
\end{aligned}
\]
Formen $s_\vartheta^2s_{\vartheta'}$ und $s_\vartheta^2s_{\vartheta'}^2$: Reduzenten $s_\vartheta^2(\theta su)$ und $\theta_{\vartheta'}$:
\[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\]
Formenreihe $s_j(\Delta su)^2$: Reduzenten $\Delta_j$ und $(\Delta su)^3$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$s$ tritt nicht in Potenzen in Faltung mit $f,j,\Delta,N$ ein. $f,j,\Delta,N$ treten nur in Produkten mit kontragredienten Formen in Faltung ein, die aber bei den Produkten mit $f$ noch quadratisch in $x$, bei den Produkten mit $\Delta$ noch linear in $x$ sein können; d. h. folgende Produkte von Formen sind zu betrachten:
\[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{und}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\]
wobei $(\mu,\lambda)$ eine Form $\mu$ten Grades in $x$, $\lambda$ten Grades in $u$ \NFolio{2}{74}bedeutet.

$\theta$ oder $K$ treten nicht in Potenzen oder Produkten mit beliebigen Formen in Faltung mit $s$ oder $s^2$ ein. Für Produkte mit der Funktionaldeterminante $K$, $K\cdot\varphi_x$ ($\varphi\ne f$ oder $\theta$) gilt nämlich die Relation zwischen zerfallenden Formen:
\[
K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi a u).
\]
Das oben stehende Schema zur Faltung von System $s_I$ ist somit bewiesen.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~19.}\quad\emph{System $s_{II}$.}
\end{center}\nopagebreak[4]

Faltung von $s$ mit $\nu;\ H;\ L;\ H^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{6. Ordnung} & \text{8. Ordnung} & \text{10. Ordnung} & \text{12. Ordnung}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Formenreihen $s_\eta(Hsu)$ und $s_l(Lsu)$: Reduzent $s_\nu^2$.

Formenreihe $s_\sigma$: Reduzent $s_\nu^2$ aus $H_\nu s_\nu^2=\dfrac23s_\sigma$.

$(H^2su)^4$ zerfällt aus Formel (7.)a. (vgl. \S~11. A). Daraus: Zerfallen von $(H\cdot L,s,u)^4$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

$s^2$ tritt nicht in Faltung mit System II ein.

$\nu$ tritt nur in Produkten mit kontragredienten Formen, $H$ in Produkten mit Formen $(1,\lambda)$, $(2,\lambda)$, $(3,\lambda)$ ($\lambda$ beliebig), als Kovariante betrachtet, in Faltung ein.

$\sigma$ und $(\nu\sigma x)$ treten überhaupt \NFolio{2}{75}nicht, $L$ als Funktionaldeterminante nicht in Produkten in Faltung ein (die vollen Überschiebungen über Kovarianten von System III werden reduzibel).

Als Produkte von System I und II bleiben:
\[
f\cdot \nu,\qquad \Delta\cdot \nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~20.}\quad\emph{Formen 7. Ordnung (System $s_{III}$).}
\end{center}\nopagebreak[4]

Faltung von $s$ mit $f\cdot \nu$, $a_\nu$, $a_\nu^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,\quad
s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,\qquad a_\nu s_\nu(asu),\qquad a_\nu^2(asu),\qquad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Die selbstverständlichen, aus direkter Faltung mit den Reduzenten $s_\nu^2$ und $s_\eta(Hsu)$ hervorgehenden Reduktionen sollen nicht erwähnt werden, ebenso wenig das Zerfallen von Überschiebungen mit Funktionaldeterminanten.

Form $a_\nu s_\nu(asu)^2$ und $a_\nu^2s_\nu(asu)^2$: siehe Formel (19.), \S~12;
\[
a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\]
Formenreihe $a_\nu^2s_\nu$: Reduzent $s_\vartheta^2(\theta su)$ durch Zurückgehen von $a_\nu^2$ auf niedrigere Formen, d. h. durch doppelte Reduktion der Ausdrücke
\[
s_\vartheta^2(a\theta s)(a\theta u),\qquad
s_\vartheta^2(a\theta s)(a\theta u)^2
\]
nach dem Ansatz:
\[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\]
$(a_\nu^2b_\nu(abu)=0)$.

Es entstehen die Formeln:
\srcnumdisplay{(25.)}{%
\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
}

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu$ sind Reduzenten.

2) Es ergeben sich die Werte der in \S~19 als reduzibel erkannten Formen $(\Delta su)^3$, $(\Delta su)^4$; ebenso für die entsprechende Formenreihe $(agu)^2$, \NFolio{2}{76}die bei Faltung mit $\nu$ durch den Reduzenten $g_\nu$ Anlaß zur doppelten Reduktion gibt.
\srcnumdisplay{(26.)}{%
\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\Delta su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
}

Aus Formel (24.) und (26.), mod $(i,J)$ (vgl. S. 71):
\srcnumdisplay{(27.)}{%
\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\Delta su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~21.}\quad\emph{Formen 8. Ordnung (System $s_{III}$).}
\end{center}\nopagebreak[4]

Faltung von $s$ mit den Formen 4. Ordnung (System III). (\S~9).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x^2)\Sic{14},s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta\ s_\nu\Sic{15}
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

$((\vartheta \nu x),s,u)s_\nu$ \NFolio{2}{77}zerfällt als Überschiebung über Funktionaldeterminanten nach \S~3.

Formenreihe $((\vartheta \nu x),s,u)^2s_\nu$: Reduzent $s_\nu^2$ und $s_\vartheta^2\theta_\nu$:
\[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\]
\[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{(Produktsatz.)}
\]
Formenreihe $\theta_\nu s_\nu(\theta su)$: Reduzent $a_\nu s_\nu(asu)^2$ durch doppelte Reduktion der Ausdrücke:
\[
a_\nu s_\nu(asu)^2(abu)\quad\text{und}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\]
$\theta_\nu s_\nu(\theta su)^3$ durch doppelte Reduktion von $(agu)^3(abu)(bgu)^3$.

Formenreihe $\theta_\nu(\vartheta \nu x)s_\nu$: Reduzent $a_\nu^2s_\nu$ aus $\theta_\nu(\vartheta \nu x)s_\nu=a_\nu^2(abu)s_\nu$.

Formenreihe $(\theta_\nu(\vartheta \nu x)^2,s,u)$: Doppelte Reduktion der Formen der Formenreihe $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$, die zugleich den Formenreihen $((\vartheta \nu x)su)^2s_\nu$ und $\theta_\nu(\vartheta \nu x)s_\nu$ angehören.

Form $(\theta_\nu(\vartheta \nu x),s,u)$ zerfällt als einmalige Überschiebung über die Funktionaldeterminante $\theta_\nu(\vartheta \nu x)=a_\nu^2(abu)$.

Form $(\vartheta \nu x)^2\Sic{16},s,u)^4$: doppelte Reduktion des Ausdrucks $(a\A u)^2(\A su)^4$ oder auch von $(\theta gu)^4$ aus den Formeln (27.) und analog der Reduktion von $(j\eta x)^4$ (\S~12 C)).

Durch doppelte Reduktion entstehen die Formeln:
\srcnumdisplay{(28.)}{%
\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s\Sic{17}\ (\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13H(su)^2\Sic{18},\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2.
\end{aligned}
}
(entspricht $(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$).

\par\Needspace{3.4\baselineskip}\noindent\NFolio{2}{78}\emph{Folgerungen:}

1) $\theta\ (\vartheta \nu x)s_\nu$\Sic{19}, $(\widehat{\vartheta \nu}su)(\theta su)s_\nu$, $\theta_\nu(\widehat{\vartheta \nu}su)^2$, $(\widehat{\vartheta \nu}su)^2(\theta su)^2$ sind Reduzenten.

2) Die Formen vierter Ordnung $(5,\lambda)$, $(6,\lambda)$ usw. treten nicht in Faltung mit $s^2$ ein.

3) Für die Formenreihe $(\theta gu)^2$ ergeben sich nach (27.) unter Berücksichtigung der Reduktionen dieses Paragraphen folgende Formeln:
\srcnumdisplay{(29.)}{%
\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g\vartheta(\theta gu)^4\Sic{20}=0.
\end{aligned}
}

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~22.}\quad\emph{Formen neunter Ordnung (System $s_{III}$).}
\end{center}\nopagebreak[4]

Faltung von $s$ mit den Formen fünfter Ordnung (System III) und dem Produkt $\A\cdot \nu$ (\S~10).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& (j\nu x)^3\Sic{21},s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\]
\[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ (aHu)^2\Sic{22},s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) \NFolio{2}{79}Die Reduktionen folgen direkt aus den Reduktionen von \S~21 durch einmalige Faltung. Die Formenreihe $K_\nu s_\nu(Ksu)^2$ hat die Reduzenten $a_\nu s_\nu(asu)^2$ und $\theta_\nu s_\nu(\theta su)^2$ zu Faktoren. Daraus Zerfallen der höheren Formen $K_\nu^2(Ksu)^2$, $K_\nu^2(Ksu)^3$ nach dem Ansatz:
\[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) Formenreihe $(j\nu x)^2s_\nu$: Reduzent $a_\nu^2s_\nu$ aus
\[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\]
$((j\nu x)^3,s,u)^2$: Reduzent $a_\nu^2s_\nu$ aus
\[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\]

C) Formen $\A_\nu(\A su)^2$ und $s_\nu(\A su)^2$: Reduzent $g_\nu$ aus Formel (27.)a.

Form $\A_\nu s_\nu$: 1) Reduzent $a_\nu^2s_\nu$ aus $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$;

2) zerfällt nach Formel (27.)a durch doppelte Reduktion des Ausdrucks $(\A s\widehat{\nu x})^2$.

Daraus: Zerfallen der höheren Form $a_\eta s_\eta$.

D) Formenreihe $(aHu)^2s_\eta(asu)$: Reduzent $a_\nu s_\nu(asu)^2$ durch doppelte Reduktion der Formenreihe $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$; Reduktion von $(aHu)^2s_\eta(asu)^2$ aus $a_\nu s_\nu(asu)^2$ und $a_\nu s_\nu(asu)^3$. Daraus Reduktion von $(a_\eta,s,u)^4$.

Formenreihe $a_\eta(aHu)s_\eta$: Reduzent $a_\nu^2s_\nu$. $a_\eta^2s_\eta$ durch doppelte Reduktion des Ausdrucks $(\A s\widehat{\nu x})^3$, da $a_\eta^2s_\eta$ nicht aus dem reduziblen Glied $a_\nu^2s_\nu(\nu\nu_1x)$ der Form $a_\eta(aHu)s_\eta$ durch Faltung entsteht.

Formenreihe $(a_\eta^2su)^2$: Reduzent $a_\nu^2s_\nu$ aus
\[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\]
Form $(a_\eta(aHu),s,u)$ zerfällt als Überschiebung über eine Funktionaldeterminante.

Es entstehen die Reduktionsformeln:
\srcnumdisplay{(30.)}{%
\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots
\quad 0=a_\eta^2s_\eta.
\end{aligned}
}

\noindent\NFolio{2}{80}\emph{Folgerungen:}

1) $(j\nu x)^2s_\nu$, $\A_\nu s_\nu$, $\A_\nu(\A su)^2$ und folglich $N_\nu(Nsu)^2$, $(aHu)^2(asu)s_\eta$, $a_\eta(aHu)s_\eta$, $a_\eta^2(Hsu)^2$ sind Reduzenten; $a_\eta s_\eta$ ist zerfallende Form, die bei allen ein- und zweimaligen Faltungen in zerfallende Formen übergeht.

2) Die Formen 5. Ordnung $(5,\lambda)$, $(6,\lambda)$ usw. treten nicht in Faltung mit $s^2$ ein.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~23.}\quad\emph{Formen zehnter Ordnung (System $s_{III}$).}\end{center}\nopagebreak[4]
Faltung von $s$ mit den Formen sechster Ordnung (System III). (\S~11).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\]
\[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\]
\[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\]
\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) die Formen $((\vartheta^2\nu x)^3,s,u)^2$, $((\vartheta^2\nu x)^3,s,u)^3$ zerfallen:
\[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'}\nu\Sic{23}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\]
Übrige Formen: entweder Reduzenten zum Faktor oder einmalige Faltung mit zerfallenden Formen.

B) Reduzent $a_\nu^2s_\nu$ und $(\widehat{j\nu}su)s_\nu$.

C) 1. Formenreihe $(\theta Hu)^2s_\eta$: a) Reduzent $(aHu)^2(asu)s_\eta$; b) doppelte Reduktion der Formenreihen $(\theta gu)^3g_\nu$ und $g_\nu(agu)^3(bgu)^2(abu)$.

Daraus Reduktion der höheren Formen $(\theta_\eta su)^3$, $(H_\vartheta(\theta Hu),s,u)^3$ und $(a_\nu\cdot b_{\nu_1}^2,s,u)^4$ [letztere Form an Stelle von $(H_\vartheta su)^4$].

2. $((\vartheta\eta x),s,u)^4$: Reduzent $(a_\eta su)^4$.

3. $((\vartheta\eta x)^2,s,u)^3$: Reduzent $s_\vartheta^2s_\nu$ aus $(\widehat{\vartheta\eta}su)^2(Hsu)$.
Formen $(\vartheta\eta x)s_\eta$, $(\vartheta\eta x)^2s_\eta$, $((\vartheta\eta x)^2,s,u)^2$, $\theta_\eta s_\eta$ \NFolio{2}{81}zerfallen durch Faltung mit der zerfallenden Form $a_\eta s_\eta$.

4. Formenreihen $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$:
Reduzenten $a_\eta(aHu)s_\eta$ und $a_\eta^2s_\eta$.

Formenreihe $(\theta_\eta(\vartheta\eta x),s,u)^2$: Reduzent $a_\eta^2(Hsu)^2$ [mit Ausnahme von $(\theta_\eta^2(\theta Hu),s,u)^2$, das aus dem Glied $a_\eta^2(bsu)(Hsu)$ durch Faltung entsteht].

5. $(H_\vartheta(\vartheta\eta x),s,u)$, $(H_\vartheta(\vartheta\eta x),s,u)^2$: doppelte Reduktion von $a_\eta(aHu)s_\eta(abu)$ und $g_\vartheta(\theta gu)g_\nu$.

Formenreihe $(H_\vartheta(\vartheta\eta x),s,u)^3$: Reduzent $((\vartheta \nu x)^2,s,u)^2s_\nu$.

6. $(H_\vartheta(\theta Hu),s,u)$ zerfällt durch einmalige Faltung mit der zerfallenden Form $(\theta_\nu(\vartheta \nu x),s,u)$ nach \S~3. 2), c); d. h. durch doppelte Reduktion der niedrigeren zerfallenden Form $(H_\vartheta su)^2$:\srcfn{*)}{Das Zeichen $\equiv$ bedeutet, daß Produkte von Formen niedrigeren Grades ausgelassen sind.}
\[
\begin{aligned}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{aligned}
\]
Durch \NFolio{2}{82}doppelte Reduktion entstehen nach 1. und 5. die Formeln:
\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle
\begin{aligned}
0={}&\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)\\
&-\frac54\theta_\eta(\theta Hu)^2(\theta su)-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_\nu^2\Sic{24},
\end{aligned}\\[0.55em]
(31.)&\displaystyle 0=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\[0.55em]
&\displaystyle 0\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad
0\equiv H_\vartheta(\widehat{\vartheta\eta}su)(Hsu)-4\theta_\eta^2(Hsu).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Folgerungen:}

1) $(\theta Hu)^2s_\eta$, $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$, $(H_\vartheta(\vartheta\eta x),s,u)$, $(\theta_\eta(\vartheta\eta x),s,u)^2$ sind Reduzenten.

2) $s^2$ tritt nicht in Faltung mit den Formen $(5,\lambda)$ usw. 6. Ordnung.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~24.}\quad\emph{Formen 11. Ordnung (System $s_{III}$).}\end{center}\nopagebreak[4]
Faltung von $s$ mit den Formen 7. Ordnung (System III) (\S~12).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\]
\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\]
\[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\]
\[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

A) \NFolio{2}{83}Reduktion oder Zerfallen durch einmalige Faltung mit den entsprechenden Formen in Symbolen $\theta\cdot H$.

$(K_\eta(KHu)^2,s,u)$ und $(K_\eta(KHu)^2,s,u)^2$: Zerfallen nach \S~3. 2), a), durch Faltung mit $K_\nu^2(Ksu)$, $K_\nu^2(Ksu)^2$.

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$: Zerfallen nach \S~3. 2), b), aus der zerfallenden Form $K_\nu^2(Ksu)^3$.

B) Formenreihe $(j\eta x)s_\eta$: Reduzent $(j\nu x)^2s_\nu$.

Form $H_j(\widehat{j\eta}su)(Hsu)$: Reduzent $(j\nu x)(\widehat{j\nu}su)^2$.

Form $H_j(j\eta x)(Hsu)$: Zerfällt durch Reduktion der zerfallenden Form $((j\eta x)^2,s,u)^2$ durch den Reduzenten $(j\nu x)^2s_\nu$ (Formel (18.)a):
\[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\]
C) Reduzenten $\D_\nu s_\nu$ und $\D_\nu(\D su)^2$.

D) Reduktion und Zerfallen durch einmalige Faltung mit den entsprechenden Formen in Symbolen $f\cdot H$.

E) Aus (30.)c ergibt sich die Reduktion der zerfallenden Formenreihe $(a_\sigma su)^2$:
\[
\begin{aligned}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{aligned}
\]
\noindent\emph{Folgerung:} $s^2$ tritt nicht in Faltung mit den Formen 7. Ordnung ein.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~25.}\quad\emph{Formen 12., 13., 14., 15. Ordnung (System $s_{III}$).}\end{center}\nopagebreak[4]
Faltung von $s$ mit den Formen 8., 9., 10., 11. Ordnung (System III) (\S~13--16).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}

\noindent 12. Ordnung.
\[
\begin{adjustbox}{max width=0.98\linewidth}
$\displaystyle
\begin{array}{c@{\qquad}c@{\qquad}c}
\text{A)}&
\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
&
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\\[1.0em]
\text{C)}&
\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
&
\end{array}$
\end{adjustbox}
\]
\noindent\emph{Reduktionen:} \NFolio{2}{84}Die durch direkte Faltung mit Reduzenten oder zerfallenden Formen entstehenden Reduktionen sollen nicht mehr erwähnt werden.

B) Zerfallen von $((aHu)H_j,s,u)$ und $(a_\eta(aHu)H_j,s,u)$ als Überschiebung über Funktionaldeterminanten.

Zerfallen von $(a_\eta(aHu)H_j,s,u)^2$: Doppelte Reduktion der zerfallenden Form $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$ (\S~13. C)
\begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) Aus den Formeln (31.) ergibt sich die Reduktion der zerfallenden Formen
\[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{und}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\]
d. h. der Produkte $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$ und $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$:
\[
\begin{array}{@{}r@{\quad}l@{}}
&\displaystyle 0\equiv\theta_\nu^2(\theta su)^2(Hsu),\qquad
0\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\[0.55em]
&\displaystyle 0\equiv a_\nu^2(asu)^2(bHu)^2(bsu)+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\[0.55em]
(32.)&\displaystyle 0\equiv\theta_\nu^3(\theta su)(Hsu)^2
\quad\hbox{aus }0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\\[-0.05em]
&\displaystyle\hfill(\hbox{Reduzent }a_\eta^2(Hsu)^2).
\end{array}
\]

\noindent\emph{Irreduzible Formen.}

\noindent 13. Ordnung.
\[
\begin{array}{rl}
\text{A)}&((KLu)^3,s,u)^2;\ ((KLu)^3,s,u)^3,\\[0.25em]
\text{B)}&(L_jsu)^2,\\[0.25em]
\text{C)}&((aH^2u)^3,s,u)^2.
\end{array}
\]
\noindent 14. Ordnung.
\[
\begin{array}{rl}
\text{A)}&((aLu)^2L_j,s,u)^2,\\[0.25em]
\text{B)}&((\theta H^2u)^3,s,u)^2.
\end{array}
\]
\noindent 15. Ordnung.
\[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{Reduktionen:} Zerfallen von $(K_l(KLu)^3,s,u)^2$, $(H_\vartheta(\theta H^2u)^3,s,u)$, $((K,H\cdot L,u)^5,s,u)$ nach \S~3. 2), c); d. h. unter gleichzeitiger Betrachtung der zerfallenden Formen $(K_l(KLu)^2,s,u)^3$, $(H_\vartheta(\theta H'u)^2,s,u)^2$, $((K,H\cdot L,u)^4,s,u)^2$.

\noindent\emph{Folgerung:} $s^2$ tritt nicht mit einzelnen Formen von System III in Faltung ein.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~26.}\quad\emph{System $s_{IV}$.}\end{center}\nopagebreak[4]
\noindent 1) \emph{Faltung von $s$ mit System I$\cdot$III.}

\noindent\emph{Reduktionen:} Nach den Reduktionen der letzten Paragraphen $(a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}usw.) lassen die Formen $(0,\lambda)$, $(1,\lambda)$, $(2,\lambda)$ nicht die Faltungen I und III gleichzeitig zu; $f,\D,N$ tritt also nach \S~18, zur Bildung von System $s_{IV}$, nicht in Produkten in Faltung ein.

$j$ tritt nicht in Faltung ein, da nach den gleichen Reduktionen den zu $j$ kontragredienten Faltungen
\[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{usw.}
\]
die zu $j$ kogredienten Faltungen entsprechen:
\[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{usw.}
\]

\noindent 2) \emph{Faltung von $s$ mit System II$\cdot$III}
d. h. von $s$ mit $H\cdot(1,\lambda)$, $H\cdot(2,\lambda)$, $H\cdot(3,\lambda)$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\[0.25em]
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4.\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4.\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\[0.25em]
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\[0.25em]
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{Reduktionen:} $\nu$ \NFolio{2}{86}tritt analog wie $j$ nicht in Faltung ein.

B) und D). $(a_\nu^2\cdot H,s,u)^4$ und $(\theta_\nu^2\cdot H,s,u)^4$ zerfallen aus Formel (27.)c) und (29.)c) unter Berücksichtigung von $(gHu)^2=-\frac13s\cdot\sigma$:
\[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\]
daraus Zerfallen von $(a_\eta(aHu)\cdot H,s,u)^4$, $(\theta_\eta(\theta Hu)\cdot H,s,u)^4$.

$(\theta_\nu^2\cdot H,s,u)^3$, $(\theta_\nu^3\cdot H,s,u)^3$ und daraus $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$ zerfallen nach \S~25, Formen 12. Ordnung C).

\noindent 3) \emph{Faltung von $s$ mit System III$\cdot$III}, d. h. von $s$ mit Formen von System \NFolio{2}{87}III:
\[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad
(1,\lambda)\cdot(1,\lambda).
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreduzible Formen:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.45em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,\\[0.25em]
&((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reduktionen:}

Produkte II$\cdot$III sollen, bei gleicher Ordnung in Symbolen $\nu$ und $f$, als höher gelten wie Produkte III$\cdot$III.

Die Reduktionen entstehen zum Teil durch Relationen zwischen Produkten (Syzygien), zum Teil durch Ersetzen der Produkte durch die entsprechenden zerfallenden Formen und Reduktion der Faltung dieser Formen mit $s$. (Produkte, die Kontravarianten enthalten, sind stets ausgelassen, da sie in Produkte übergehen.)

A) $f$ quadratisch, Symbole $\nu$ in beliebiger Ordnung. Nach \S~11, Formeln (12.) und durch analoge Rechnung gilt:
\begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*}
Daraus folgt:
\begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(\text{aus }3)),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(\text{aus }2)),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(\text{aus }1)),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(\text{aus }1)),\\
\end{align*}
\[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{(aus 7)),}
\]
\begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(\text{aus }5)\text{ und }6)),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{aus Formel (30.)b)}).
\end{align*}
Die Reduktionen von
\[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\]
(Formeln (31.) \NFolio{2}{88}und (32.)) geben zusammen mit den Formeln 1) bis 11) die Reduktion aller Faltungen von $s$ mit Produkten, die in den Symbolen $f$ quadratisch, $\nu$ beliebig sind.

B) Produkte von je zwei der Symbole $f,\theta,j$; $\nu$ in beliebiger Ordnung. Nach den Formeln (17.), (18.), (20.) und durch direkte Rechnung gelten die Relationen:
\[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{(direkte Rechnung analog A 1)).}
\]
Daraus folgt:
\[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{(aus 1) und A 6)),}
\]
\begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{(aus 3), 4) und A 8)),}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{Formel (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\text{analoge Ableitung wie von }6)\text{ aus }\theta_\nu^2(\theta\theta'\widehat{\nu_1x})].
\end{align*}
Daraus folgt:
\begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(\text{aus }6)),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(\text{aus }8)),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(\text{aus }7)\text{ und }8)),
\end{align*}
\[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{(Formel (18.)),}
\]
\begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{Formel (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S~13. C)).
\end{align*}
Die Formeln sind so weit geführt, \NFolio{2}{89}bis die Produkte polarisierbar werden; d. h. daß durch Faltung nur \emph{ein} neues Produkt entsteht dadurch, daß
\begin{center}
\begin{tabular}{rl}
a)&die Faltung des Produktes in sich reduzibel wird,\\
b)&die übrigen durch Faltung entstehenden Produkte reduzibel werden
\end{tabular}
\end{center}
oder auf Kontravarianten führen (vgl. \S~3. 2), a) und b)).

Formeln 1) bis 5) geben die Reduktion aller Faltungen von $s$ mit Produkten, die aus $a_\nu\cdot\theta_\nu$ durch Faltung entstehen,

Formeln 6) bis 10) die Reduktion derjenigen Produkte, die aus $a_\nu\cdot\theta_\nu^2$ durch Faltung entstehen.

Nach \S~24 A) zerfallen, unter Berücksichtigung von Formeln 6) bis 10), die Faltungen von $s$ mit Produkten, die aus $a_\nu^2\cdot\theta_\nu$ entstehen.

Es wird:
\begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*}
Die Reduzenten:
\[
 ((j\eta x)^2,s,u)^3
 \ [\hbox{aus }(\vartheta\eta\widehat{su})^2(Hsu).\ \S~23.\ C\ 3)],
\]
\[
(H_j(j\eta x),s,u)^2\ [\S~24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S~24,\ C],
\]
\[
(a_\sigma su)^2\ [\S~24,\ E]
\]
geben zusammen mit den Formeln 11) bis 14) die Reduktion aller aus
$a_\nu\cdot\theta_{\nu_1}^3$, $a_\nu^2\cdot\theta_{\nu_1}^2$, $a_\nu^2\cdot\theta_{\nu_1}^3$ entstehenden Produkte.

Unsere bisherigen Rechnungen lassen sich zusammenfassen in der
\emph{Schlußfolgerung}:

Das relativ vollständige System $\modu{(\R,t)}$ besteht aus folgenden 331 Formen und Teilsystemen, die wir anschließend auch tabellarisch geordnet wiedergeben:
\[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{Form}\\
\text{System I}&6\ \text{Formen}\\
\text{System II}&5\ \text{Formen}\\
\text{System III}&117\ \text{Formen}
\end{array}
\right\}
\quad
\begin{gathered}
\text{Relativ vollständiges System mod }(s,\varrho,t)\\
[\text{\Go{\Here-table-1}{s. Tabelle I}}].
\end{gathered}
\]
\[
\left.
\begin{array}{lr}
s&1\ \text{Form}\\
\text{System }s_I&35\ \text{Formen}\\
\text{System }s_{II}&9\ \text{Formen}\\
\text{System }s_{III}&125\ \text{Formen}\\
\text{System }s_{IV}&32\ \text{Formen}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{s. Tabelle II}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries TABELLE I (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries TABELLE I (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)\Sic{25}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}

\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries TABELLE II (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries TABELLE II (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)\Sic{26},s,u)^2} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries TABELLE II (s. S. 90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H\;\Sic{27},s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (Die Zahlen der obersten Horizontalreihe bezeichnen den Grad in den $x$, die Zahlen der ersten Vertikalreihe den Grad in den $u$.)\end{center}
\endgroup
\end{landscape}
\PaperStart{3}{1910}{Zur Invariantentheorie der Formen von n Variabeln}\NFolio{3}{101}

\setcounter{footnote}{0}

\begin{center}
{\Large\bfseries Zur Invariantentheorie der Formen von $n$ Variabeln.\srcfn{1)}{Vortrag, gehalten auf der Salzburger Naturforscherversammlung 1909.}\par}
\vspace{1.2em}
Von \textsc{Emmy Noether} in Erlangen.\par
\medskip
Jahresbericht d. DMV 19 (1910), S. 101--104
\end{center}

\vspace{1em}
In der projektiven Invariantentheorie der Formen von $n$ Variabeln ist das Hauptproblem gelöst, die Endlichkeit des Formensystems bewiesen. Eine Reihe weiterer Fragen aber sind nicht behandelt, nämlich solche, die sich auf Methoden zur Erforschung des Formenzusammenhangs beziehen. Die Resultate, die ich in bezug auf solche Fragen erhalten habe, möchte ich kurz mitteilen, der Deutlichkeit halber aber die Fragestellungen erst im ternären Gebiet, wo sie bekannt sind, skizzieren.

\leavevmode\NFolio{3}{102}Ich denke zuerst an die beiden Fundamentalsätze der \protect\Example{97}symbolischen Methode, den Satz, daß sich alle invarianten Bildungen symbolisch darstellen lassen, und den zweiten, daß man alle zwischen Invarianten bestehenden Relationen erhält durch sukzessive Anwendung einer kleinen Anzahl von symbolischen Identitäten; daß also die symbolische Methode alle Relationen gibt, ohne aus dem Gebiet des Invarianten herauszutreten.\srcfn{1)}{Study: Methoden zur Theorie der ternären Formen. II. \S~6. (Leipzig, Teubner 1889.)} Darauf aufbauend kommen dann die Prozesse zur Erzeugung der Formen, der symbolische Faltungsprozeß und die unsymbolischen Differentiationsprozesse, die Theorie der Reihenentwicklungen u. ä. Hierzu gehörig möchte ich noch einen in meiner Dissertation\srcfn{2)}{Über die Bildung des Formensystems der ternären biquadratischen Form. \S~1. (Crelle's Journal Bd. 134. 1908.)} bewiesenen Satz nennen, daß alle Faltungen erzeugt werden können durch sukzessive Anwendung der zwei möglichen \glqq{}kogredienten\grqq{} Faltungen; darunter verstehe ich bei einem symbolischen Produkt $s_x t_x u_\sigma u_\tau$ die beiden Faltungen $(stu)$ und $(\sigma\tau x)$. Auf diesen Satz läßt sich die Theorie der Reduzenten und der Reduktion der Formensysteme aufbauen, analog wie im binären Gebiet, wie ich in meiner Dissertation gezeigt habe.

Wenn wir nun zum $n$-ären Gebiet übergehen, so gilt schon der erste Satz der symbolischen Methode nur in bedingtem Maße. Bekanntlich treten schon bei den quaternären Formen außer den Punkt- und Ebenenkoordinaten $x$ und $u$ Linienkoordinaten $p_{ik}$ auf, die Unterdeterminanten aus zwei Reihen von Punktkoordinaten. Analog haben wir im $n$-ären Gebiet Variablenreihen $p_\varrho$, deren einzelne Elemente die Unterdeterminanten aus $\varrho$ Reihen $x$ sind, und Symbolreihen $S^\varrho$, deren Elemente sich verhalten wie Unterdeterminanten aus $\varrho$ Reihen $s$, die den $u$ kogredient sind. Die symbolische Darstellung durch Determinanten gilt nun bekanntlich nur, wenn die Symbolreihen $S^\varrho$ in die Reihen $s$ aufgelöst und diese in verschiedene Determinanten verteilt werden; eine reale Bedeutung haben dann nur solche Aggregate von Determinanten, die von den $S^\varrho$ abhängen. Welche Determinantenaggregate das leisten, läßt sich aber nicht übersehen; und es gehen dadurch alle übrigen der im ternären Gebiete genannten Sätze verloren.

Ich möchte nun ein einfaches Prinzip angeben, um eine \emph{in den Reihen $S^\varrho$ explizite symbolische Darstellung} zu gewinnen und damit auch die übrigen Sätze wieder zu erhalten. Es ist dies eine Anwendung des bekannten Satzes über die korrespondierenden Matrizen: \glqq{}Einer jeden Variablenreihe $p_\varrho$ läßt sich ein-eindeutig eine andere $q_{n-\varrho}$ zuordnen, deren einzelne Elemente Unterdeterminanten aus $n-\varrho$ Reihen $u$ sind, die mit den $\varrho$ Reihen $x$ durch Gleichungen $(u\mid x)=0$ verbunden \NFolio{3}{103}sind.\grqq{} Entsprechend ist jeder Symbolreihe $S^\varrho$ eine andere $S_{n-\varrho}$ zugeordnet, die sich verhält wie aus $n-\varrho$ den $x$ kogredienten Reihen zusammengesetzt.
Der Satz läßt noch eine zweite, für Anwendungen geeignete Fassung zu: \glqq{}Einem jeden Matrizenprodukt $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$,\srcfn{1)}{D. h. der Summe über die Produkte entsprechender Determinanten, gebildet aus der Matrix der $\varrho$ Reihen $v$ und derjenigen der $\varrho$ Reihen $y$.} wo die Reihen der zweiten Matrix denjenigen der ersten \protect\Example{59}kontragredient sind, ist eine Determinante zugeordnet; und umgekehrt läßt sich jede Determinante in ein Matrizenprodukt von vorgegebener Reihenanzahl $\varrho$ verwandeln.\grqq{} Damit erscheinen aber Determinante und Matrizenprodukt als vollständig äquivalent, und der erste Satz der symbolischen Methode nimmt die Form an: \glqq{}Alle invarianten Bildungen lassen sich durch Matrizenprodukte symbolisch darstellen.\grqq{} Aus zwei Symbolreihen $S^\sigma$, $T^\tau$ läßt sich nun mit Hilfe von Variablenreihen sehr leicht ein diese Symbolreihen \emph{explizit} enthaltendes Matrizenprodukt bilden, das also eine invariante Bildung der Form $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ darstellt, nämlich das folgende:
\srcnumdisplay[3.2em]{(1)}{%
  \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
  \qquad (\lambda=1,2\ldots\tau\ \text{oder}\ n-\sigma).
}

\noindent Wichtiger ist die Umkehrung: \emph{daß sich alle invarianten Bildungen explizit durch Matrizenprodukte darstellen lassen}, daß also der obige Prozeß die Erweiterung des binären und ternären Faltungsprozesses bedeutet. Zum Beweise dieser Umkehrung ist es nötig, den zweiten Satz der symbolischen Methode auf das $n$-äre Gebiet zu übertragen, nämlich die Gesamtheit der unabhängigen unzerlegbaren Identitäten aufzustellen, bei denen alle Reihen $S^\varrho$, $p_\varrho$ als unzerlegbar betrachtet werden. Diese Identitäten ergeben sich aus den bekannten, nur Reihen $x$ und $u$ enthaltenden,\srcfn{2)}{E. Pascal in Memorie d. R. Acc. d. Lincei. (4) 5 (1888), p. 375.} durch Ersetzen des Produktsatzes für Determinanten durch ein System von Produktsätzen für Matrizen, und Zusammenziehen verschiedener Matrizenprodukte zu einem einzigen durch eben diese Produktsätze. Man gelangt so zu zwei dualistischen Formeln, von denen nur eine angeführt sei:
\srcnumdisplay[3.2em]{(2)}{%
\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
}

Die einzige Spezialisierung, die in diesen Formeln enthalten ist, daß eine Reihe $x$ eintritt, läßt sich nicht umgehen; bei ganz allgemeinen Symbol- und Variablenreihen gelangen wir zu einer \glqq{}Zerlegungsidentität,\grqq{} einer Identität, bei der eine Reihe $p_\varrho$ in die einzelnen Reihen $x$ zerlegt wird. Den einfachsten Spezialfall der Zerlegungsidentität benutzte schon Clebsch in seiner \glqq{}Fundamentalaufgabe der Invariantentheorie\grqq{} \NFolio{3}{104}zur Ableitung der Elementarkovarianten bei den Reihenentwicklungen. Mit Hilfe dieser Identitäten, die den Übergang von den nicht expliziten Determinantenausdrücken zum Matrizenprodukt vermitteln, läßt sich nun in der Tat nachweisen, daß mit der Matrizendarstellung die gewünschte explizite symbolische Darstellung gewonnen ist.

Für den Faltungsprozeß aber gilt ein ganz analoger Satz wie im ternären Gebiet, auf den sich auch analog die Reduktionssätze aufbauen lassen. Bezeichnet man in (1) die Zahl $\lambda$ als Defekt der Faltung, und Faltungen, für die $\sigma=\tau$, als kogredient, \emph{so lassen sich alle Faltungen erzeugen durch sukzessive Anwendung der kogredienten Faltungen vom Defekt 1}. Der Beweis dieses Satzes beruht wesentlich darauf, daß man die allgemeinsten Formen durch \glqq{}Normalformen\grqq{} ersetzen kann, d. h. durch Formen, die bei Anwendung aller invarianten Differentialoperationen identisch verschwinden. Im quaternären Gebiet hat diese letztere Tatsache Herr Mertens\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. Bd. 98. 1889.} bewiesen; unsere Kenntnis der allgemeinsten Differentialoperationen --- die bekanntlich aus den Faltungsprozessen durch Ersetzen der Symbolreihen durch Differentialsymbole hervorgehen --- gestattet uns, unter Anwendung der Zerlegungsidentität den Mertensschen Beweis fast wörtlich auf das $n$-äre Gebiet zu übertragen.

\PaperStart{4}{1911}{Zur Invariantentheorie der Formen von n Variabeln}\NFolio{4}{118}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries Zur Invariantentheorie\\
der Formen von $n$ Variabeln\footnote{Vgl. eine kurze Mitteilung an die Salzburger Naturforscherversammlung. Jahresbericht d. deutsch. Math.-Vereinigung. Bd.\ 19, S.\ 101.}\par}
\vspace{0.5em}
Von Frl.\ \emph{Emmy \emph{Noether}} in Erlangen.\par
\medskip
\rule{0.22\linewidth}{0.4pt}\par
\vspace{0.7em}
Journal f.\ d.\ reine u.\ angew.\ Math.\ 139 (1911), S.\ 118--154
\end{center}

\begin{center}
\textbf{Einleitung.}
\end{center}
In der projektiven Invariantentheorie der Formen von $n$ Variabeln sind die an das Hauptproblem -- den Endlichkeitsnachweis des Formensystems -- sich anschließenden Fragen kaum behandelt, wenn man über das binäre und ternäre Gebiet hinausgeht. Es sind dies die Fragen nach der gegenseitigen Abhängigkeit der Formen und nach den Methoden zur Beherrschung dieses Formenzusammenhangs. Diese Methoden beruhen wesentlich -- wie dies im binären und ternären Gebiet vollständig nachgewiesen ist -- auf zwei von Herrn \emph{Study} als \glqq{}Fundamentalsätze der symbolischen Methode\grqq{} bezeichneten Sätzen, nämlich dem Satz von der symbolischen Darstellbarkeit der Formen und dem Satz von den symbolischen Identitäten.\footnote{E. \emph{Study}, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. \S~6. -- Über das Auftreten dieser Fundamentalsätze auch in der Invariantentheorie spezieller Transformationsgruppen vgl. \emph{Study}, \emph{Das Apollonische Problem} (Math. Ann. Bd. 49 [1897]) und \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, Bd.~\href{https://doi.org/10.1090/S0002-9947-1909-1500824-2}{10} [Druck~1] [1909]).} Der letztere Satz sagt aus, daß man alle zwischen ganzen invarianten Bildungen bestehenden Relationen erhält durch sukzessive Anwendung einer kleinen Anzahl von symbolischen Identitäten; daß also die symbolische Methode, und nur diese, die Kenntnis des Formenzusammenhangs gibt, ohne aus dem Gebiet des Invarianten herauszutreten.

Auf den Grund der Schwierigkeit beim Übergang zu $n$ Variabeln \NFolio{4}{119}hat schon Herr \emph{Gordan} in seinem Erlanger Programm\footnote{P. \emph{Gordan}, über das Formensystem binärer Formen. S. 46. (Leipzig, Teubner, 1875).} hingewiesen; er liegt darin, daß der erste Satz der symbolischen Methode in seiner allgemeinen Fassung nicht mehr gilt. Es treten im $n$-nären Gebiet bekanntlich Variabelnreihen höherer Stufe $p_\rho$\footnote{Für die Bezeichnung vgl. \S~1.} auf und analog Symbolreihen höherer Stufe $S^\rho$; und zwar gelangt man zu diesen Reihen sowohl, wenn man, wie ursprünglich \emph{Clebsch}\footnote{A. \emph{Clebsch}, über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, Bd. XVII, 1872).}, ausgeht von Formen mit beliebig vielen Reihen $p_\rho$, als auch wenn man ausgeht von Formen, die nur beliebig viele kogrediente Reihen $x$ enthalten, nach dem Vorgang von \emph{F. Deruyts} und \emph{A. Capelli}.\footnote{Vgl. \emph{A. Capelli}, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), \S~22--24, und die dort angeführte Literatur.} Eine symbolische Darstellung, die die Reihen $p_\rho$, $S^\rho$ explizit\footnote{Genauere Definition der \glqq{}expliziten Darstellung\grqq{} in \S~2.} enthielte, existiert nun nicht; es ist nötig, die $p_\rho$, $S^\rho$ in die einzelnen Reihen $x$ und die dazu kontragredienten $s$ aufzulösen und diese in verschiedene Determinanten zu verteilen. Nun läßt sich allerdings mittels Differentialbedingungen (vgl. Formel (19.)) verifizieren, daß ein gegebenes Determinantenaggregat die Eigenschaft besitzt, nur von den Reihen $p_\rho$, $S^\rho$ abzuhängen; ein Überblick aber über die Gesamtheit der invarianten Bildungen und über die Prozesse zu ihrer Erzeugung läßt sich auf diese Art nicht gewinnen.\footnote{Auch eine von Herrn \emph{Study} herrührende rechnerisch sehr wertvolle Weiterbildung der Symbolik (mitgeteilt von \emph{F. Engel}, Ber. d. K. Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, S. 126, und für das quaternäre Gebiet von \emph{E. Study}, \emph{Geometrie der Dynamen}, S. 135) ist keine explizite Darstellung in unserm Sinne. Sie dürfte z. B. schwerlich zu den \emph{unsymbolischen} Differentiationsprozessen zur Erzeugung der Formen führen.}

Wir zeigen nun in \S\S~2 und 6, wie man unter Anwendung des \glqq{}Satzes von den korrespondierenden Matrizen\grqq{}\footnote{Abgesehen von \emph{Graßmanns} Ausdehnungslehre von 1862, Nr. 112 zuerst bei \emph{A. Brill}, über zwei Berührungsprobleme, \S~2 (Math. Ann. Bd. 4. 1871).} den ersten Fundamentalsatz in seiner Allgemeinheit wieder erhält, indem man die Darstellung durch Determinanten ersetzt durch eine Darstellung durch \glqq{}Matrizenprodukte\grqq{}. In \S~2 wird gezeigt, daß ein jedes die Reihen $S^\rho,p_\rho$ \NFolio{4}{120}explizit enthaltende Matrizenprodukt eine invariante Bildung der Grundform ist; die in \S~6 gegebene Umkehrung, daß sich jede invariante Bildung explizit durch Matrizenprodukte darstellen läßt, gelingt erst durch Übertragung des zweiten Fundamentalsatzes (\S\S~3--5).

Dieser Satz ist bekannt für Formen, die nur Variabelnreihen $x$ enthalten.\footnote{E. \emph{Pascal}, Giorn. di mat. 26 (1888), S. 33, 102; Rendic. d. Accad. d. Linc. (4) 4 (1888), S. 119; ib. Mem. (4) 5 (1888), S. 375.} Das allgemeine Problem, die Gesamtheit der unzerlegbaren Identitäten aufzustellen, bei denen alle Reihen $S^\rho,p_\rho$ als unzerlegbar betrachtet werden, ist von Herrn \emph{Study} formuliert;\footnote{\glqq{}Methoden \dots\grqq{}, S. 204, Anmerkung 17).} er sieht zugleich in der Anzahl der auftretenden Identitäten ein Maß für die Schwierigkeit der Methoden im $n$-nären Gebiet. Indem es nun gelingt, die Gesamtheit der Identitäten in eine einzige Formel (36.) zusammenzufassen, ist diese Schwierigkeit wenigstens auf ein Mindestmaß herabgedrückt. Bei der Anwendung werden allerdings häufig gewisse ausgezeichnete Spezialfälle von (36.) auftreten, wie (20.), (21.), die dadurch charakterisiert sind, daß sie die explizite Darstellung zulassen, ohne Substitution neuer Reihen; oder Formel (31.), die als \glqq{}Zerlegungsidentität\grqq{} bezeichnet wird, da eine Reihe $p_\rho$ scheinbar in die Reihen $y$ zerlegt auftritt.

Auf den beiden Fundamentalsätzen läßt sich nun leicht die weitere Theorie aufbauen. Der erste Satz gibt direkt die Prozesse zur Erzeugung der Formen, den \protect\Example{96}symbolischen Faltungsprozeß und die unsymbolischen Differentiationsprozesse,\footnote{In der Arbeit \glqq{}Invariante Gebilde von Nullsystemen\grqq{} (Sitzungsber. d. Ak. d. Wiss. Wien, Bd. 97, Abt. IIa, 1888) ist Herr \emph{Mertens} auf anderem, nicht direkt verallgemeinerungsfähigem Wege zum quaternären Faltungsprozeß gelangt. Die dort auftretende alternierende Invariante von 6 Reihen $S^2$ unterscheidet sich von der bei uns bei einmaliger Anwendung der Substitution (11.) entstehenden durch ein Aggregat gerader Invarianten. Für einen Spezialfall findet sich der quaternäre Faltungsprozeß auch bei Herrn \emph{P. Gordan}, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. Bd. 56. 1903).} während die Zerlegungsidentität unter diesen Prozessen alle äquivalenten ausschaltet (\S~6). Die Kenntnis der Differentiationsprozesse ergibt weiter die Übertragung des Begriffes der \glqq{}Normalform\grqq{} auf das $n$-näre \NFolio{4}{121}Gebiet, und mittels eines im quaternären Gebiet von Herrn \emph{Mertens}\footnote{F. \emph{Mertens}, Über invariante Gebilde quaternärer Formen. (Sitzber. d. Ak. d. Wiss. Wien. Bd. 98. Abt. IIa. 1889.)} angegebenen Beweisverfahrens den Satz, daß sich ein System von invarianten Bildungen ersetzen läßt durch ein äquivalentes System von Normalformen (\S~7). Unter dieser letzteren Voraussetzung habe ich in meiner Dissertation\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (Dieses Journal, Bd. 134. 1908.)} gezeigt, daß sich der ternäre Faltungsprozeß erzeugen läßt durch sukzessive Anwendung von zwei Grundfaltungen. Auf Grund dieses Satzes und der Theorie der Reihenentwicklung habe ich dann unter Einführung des Begriffes der \glqq{}Formenreihe\grqq{} die hauptsächlichsten Reduktionssätze für Formensysteme entwickelt. Ganz analog läßt sich im $n$-nären Gebiet der Faltungsprozeß aus $n-1$ Grundfaltungen erzeugen (\S~8) und lassen sich die Reduktionssätze aufstellen (\S~9).

\paragraph{Nachbemerkung.} Gelegentlich der Salzburger Mitteilung wurde ich durch Herrn Prof. E. Müller, Wien, darauf aufmerksam gemacht, daß das dieser Arbeit zugrundeliegende Rechnen mit Matrizenprodukten im Prinzip identisch ist mit dem Kalkül von \emph{Graßmanns} Ausdehnungslehre.\footnote{Hermann \emph{Graßmanns} gesammelte mathematische und physikalische Werke. Ersten Bandes zweiter Teil: Die Ausdehnungslehre von 1862. In Gemeinschaft mit \emph{H. Graßmann} d. Jüngeren herausgegeben v. \emph{Fr. Engel} (Leipzig, Teubner 1896).} In der Tat läßt sich \emph{Graßmanns} \glqq{}kombinatorisches Produkt\grqq{} $[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$ auffassen als eine durch diese Reihen gegebene Matrix (vgl. \S~2), und zwar das \glqq{}progressive Produkt\grqq{} als die Matrix der Reihen selbst, das \glqq{}regressive\grqq{} als die Matrix der zugeordneten Reihen $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$, während die dem \glqq{}gemischten Produkt\grqq{} entsprechende Matrix entsteht, indem man mehrere Reihen $S$ durch die Substitution (9.) zu neuen Reihen $P,Q$ zusammenfaßt. Unsere \glqq{}zugeordnete Reihe\grqq{} entspricht dabei \emph{Graßmanns} \glqq{}Ergänzung\grqq{}, unser \glqq{}Matrizenprodukt\grqq{} einem \glqq{}gemischten Produkt von der Stufenzahl 0\grqq{}.

Nach dieser Zuordnung wird die in der Ausdehnungslehre 1862, Nr. 113, gegebene Entwicklung identisch mit einer zu unserer Formel (32.) dualistischen Formel. Im Spezialfall $\rho=1$ geht (32.) in (17.), die dualistische Formel in (16.) über. Aus diesen Spezialfällen der \emph{Graßmann}schen \NFolio{4}{122}Entwicklung hat neuerdings Herr \emph{Müller}\footnote{E. \emph{Müller}, Beiträge zur \emph{Graßmann}schen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; Bd. 118. Abt. IIa. Juli 1909), Satz 16 und 18.} die oben erwähnten Identitäten (20.), (21.) abgeleitet.

Unsere Ableitung gibt im Unterschied von der \emph{Graßmann-Müllerschen} zugleich den Nachweis der \emph{Vollständigkeit} der Identitäten, was für die hier in Betracht kommenden Fragen als das Wesentlichste erscheint, und sie geht von (20.), (21.) weiter zu den allgemeinsten unzerlegbaren Identitäten (36.), die bis jetzt noch nicht bemerkt zu sein scheinen.

\section*{\S~1. Bezeichnungen und Definitionen. Zusammenfassung bekannter Resultate.}
Wir bezeichnen, wie üblich, als Variabelnreihe $x$ die Reihe der Elemente $x_1,x_2,\ldots,x_n$ und analog als Variabelnreihe $p_\rho$ ($\rho=1,2,\ldots,n-1$) die Reihe der $\binom n\rho$ Elemente $p_{i_1i_2\ldots i_\rho}$, wobei $p_{i_1i_2\ldots i_\rho}$ die aus der Matrix der $\rho$ Reihen $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$ gebildeten $\binom n\rho$ Determinanten
\[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n)
\]
bedeuten. Nach dem Satze über die korrespondierenden Matrizen\footnote{Vgl. etwa: \emph{Gordan-Kerschensteiner}, \emph{Vorlesungen über Invariantentheorie}, Bd. I, S. 99.} ist einer jeden Reihe $p_\rho$ eine zweite $q_{n-\rho}$ ein-eindeutig zugeordnet durch die für jedes Element der Reihe geltende Beziehung:
\begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1.}
\end{equation}
worin die $i$ und $j$ unter sich gut geordnet sind und zusammen eine volle Permutation der Zahlen 1 bis $n$ ergeben. Die Reihe $q_{n-\rho}$ besteht aus den $\binom n\rho$ Determinanten $(n-\rho)$-ten Grades $q_{j_1j_2\ldots j_{n-\rho}}$, die gebildet sind aus der Matrix von $n-\rho$ den $x$ kontragredienten Reihen $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$. Diese Reihen erfüllen die $\rho\cdot(n-\rho)$ Bedingungsgleichungen:
\begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2.}
\end{equation}
Wir wollen sie (mit \emph{Clebsch}\footnote{a. a. O. \S~5.}) so normiert annehmen, \NFolio{4}{123}daß der in (1.) sonst eingehende Proportionalitätsfaktor gleich Eins gesetzt ist.

Die allgemeinsten Formen lassen sich nach \emph{Clebsch}\footnote{a. a. O. \S~12.} (und ebenso nach den späteren Untersuchungen von \emph{F. Deruyts} und \emph{A. Capelli}, vgl. Einleitung) zurückführen auf solche, die von jeder der $n-1$ Reihen $p_\rho$ höchstens eine enthalten, die sich also symbolisch folgendermaßen darstellen lassen:
\begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3.}
\end{equation}
wobei wir in Analogie mit (2.) gesetzt haben:
\[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\]
Die Symbolreihen $S^\rho$ lassen sich infolge der zwischen den Elementen einer Reihe $p_\rho$ bestehenden nichtlinearen identischen Beziehungen so normieren, daß sie ebendenselben Identitäten genügen, daß sie sich also verhalten wie die Determinanten einer $\rho$-reihigen Matrix, deren Reihen $s^{(1)},s^{(2)},\ldots s^{(\rho)}$ zu den $x$ kontragredient sind.\footnote{Clebsch, a. a. O. \S~4.} Es läßt sich also einer jeden Reihe $S^\rho$ eine andere $S_{n-\rho}$ ein-eindeutig zuordnen durch die Beziehung:
\begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4.}
\end{equation}
wo wieder die $i$ und $j$ unter sich gut geordnet sind und zusammen die Zahlen 1 bis $n$ gerade erschöpfen. Die Elemente $S_{i_1i_2\ldots i_{n-\rho}}$ der Reihe $S_{n-\rho}$ verhalten sich wie die aus $(n-\rho)$ -- den $x$ kogredienten -- Reihen $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$ gebildeten Determinanten, und die Reihen $s$ und $\sigma$ sind durch die $\rho\cdot(n-\rho)$ Bedingungen verknüpft:
\begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho)
\tag{5.}
\end{equation}
Infolge der Beziehungen (1.) und (4.) ist ein jeder Faktor von (3.) der äquivalenten vierfachen symbolischen Darstellung fähig:
\begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6.}
\end{equation}
\footnotetext{Vgl. \emph{Clebsch}, a. a. O. \S~5.}
wobei, wie stets im folgenden, $(S^\rho q_{n-\rho})$ und $(S_{n-\rho}p_\rho)$ abkürzend für die Determinanten $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$ und $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$ gesetzt sind; durch Laplacesche Entwicklung erweisen sich diese als nur abhängig von den Reihen $S^\rho,q_{n-\rho}$ \NFolio{4}{124}bzw. $S_{n-\rho},p_\rho$, was die obige Schreibweise andeuten soll. Die Ausdrücke $(S^\rho\mid p_\rho)$ und $(q_{n-\rho}\mid S_{n-\rho})$ bedeuten nach den obigen Ausführungen die Produkte der Matrizen der Reihen $s$ und $x$, bzw. der Reihen $u$ und $\sigma$, wobei unter Matrizenprodukt die Summe über die Produkte entsprechender Determinanten, also der Wert der Determinante der Produktmatrix, verstanden ist.

Die einer Symbol- (bzw. Variabeln-) reihe zukommende charakteristische Zahl $\rho\cdot(n-\rho)$ bezeichnen wir nach \emph{Clebsch} als \emph{Gewicht} der Reihe,\footnote{a. a. O. \S~11.} die Zahl $\rho$, die die Anzahl der Reihen $s$ angibt, als \emph{oberen Gewichtsindex}, die Zahl $n-\rho$, die die Anzahl der Reihen $\sigma$ angibt, als \emph{unteren Gewichtsindex}. Aus den Beziehungen (4.) folgt, daß eine Symbolreihe in ein und derselben Relation einmal mit oberem, einmal mit unterem Gewichtsindex auftreten kann; dasselbe gilt für das Auftreten der zusammengehörigen Reihen $p_\rho$ und $q_{n-\rho}$. Es sei noch bemerkt, daß wir allgemein bezeichnen: Variabelnreihen höherer Stufe, deren zugehörige Matrix aus Reihen $x$ besteht, durch $p$, solche, deren Matrix aus Reihen $u$ besteht, durch $q$; die den $x$ kogredienten Symbolreihen durch kleine griechische Buchstaben: $\sigma,\tau,\alpha,\beta$; die den $u$ kogredienten Symbolreihen durch kleine lateinische Buchstaben: $s,t,a,b$; alle übrigen Symbolreihen durch große lateinische Buchstaben mit Gewichtsindex: $S^\sigma$, $T^\tau$, $A^\rho$ bzw. $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$. Entsprechend oberem oder unterem Gewichtsindex schreiben wir auch die einzelnen Elemente einer Reihe mit oberen oder unteren Indizes, wie z. B. in (4.).

\section*{\S~2. Darstellung durch Matrizenprodukte.}
Wir verstehen im folgenden stets unter \glqq{}\emph{Matrizenprodukt}\grqq{} die Summe über die Produkte entsprechender Determinanten zweier Matrizen von gleicher Reihenzahl, wo die Reihen der zweiten Matrix denjenigen der ersten kontragredient sind. Dabei können die Reihen jeder Matrix: 1. einzeln gegeben sein, 2. wie in (6.) zu einer Reihe $S^\rho$ zusammengefaßt, 3. zu verschiedenen Reihen $S^{\rho_1},S^{\rho_2}\ldots$ vereinigt sein. Bezeichnet soll das Matrizenprodukt durch das in (6.) angewandte Symbol $(\ \mid\ )$ werden. Die Darstellung (6.) \NFolio{4}{125}ist eine spezielle Anwendung einer zweiten Fassung des Satzes über die korrespondierenden Matrizen: \glqq{}\emph{Einem jeden $\rho$-reihigen Matrizenprodukt $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$ ist eine Determinante zugeordnet; und umgekehrt läßt sich jeder Determinante ein Matrizenprodukt von vorgegebener Reihenanzahl $\rho$ ($\rho=1,2,\ldots,n-1$) zuordnen}\grqq{}.\footnote{Für $\rho>n$ verschwindet bekanntlich das Matrizenprodukt; für $\rho=n$ geht es in das Produkt zweier Determinanten über.} In der Tat hat man nur die Reihen $y$ zu einer Reihe $p_\rho$ zusammenzufassen (bzw. die Reihen $v$ zu einer Reihe $q_\rho$) und die durch (1.) gegebenen Substitutionen auszuführen, um bei gegebenem Matrizenprodukt zur Determinante zu gelangen und umgekehrt. Der Wert der Determinante ist dabei allerdings nicht durch ihre einzelnen Elemente gegeben, sondern ergibt sich erst durch Laplacesche Entwicklung. Da sich also Determinante und Matrizenprodukt als äquivalent erweisen, drückt sich der Satz von der symbolischen Darstellbarkeit der Formen (erster Fundamentalsatz) auch so aus:

\emph{Satz I:} \glqq{}\emph{Alle invarianten Bildungen lassen sich symbolisch durch Matrizenprodukte darstellen, und umgekehrt sind alle Matrizenprodukte invariante Bildungen}\grqq{}.\footnote{Invariante Bildungen \emph{vorgegebener} Grundformen sind natürlich nur solche Aggregate von Matrizenprodukten, die von den Symbolreihen $S^\rho\ldots$ abhängen.}

Die Darstellung durch Matrizenprodukte erlaubt, die durch die Determinantendarstellung bedingte wesentliche Schwierigkeit der nicht expliziten Darstellung zu überwinden.\footnote{Vgl. die Einleitung.} \emph{Wir verstehen dabei unter \glqq{}expliziter Darstellung\grqq{} eine solche, in die nur die Reihen $S^\sigma,T^\tau,\ldots$ selbst eingehen, oder eindeutig aus diesen ableitbare Reihen $R^\rho$, in der aber die einzelnen Teilreihen $s,t,\ldots$ nicht mehr auftreten}. Wir werden in \S~6 für alle invarianten Bildungen, die nur von den Symbolreihen $S^\sigma,T^\tau,\ldots$ abhängen, eine in diesen Symbolreihen explizite Darstellung erhalten, und damit die Übertragung der erzeugenden Prozesse, Faltungsprozeß und Differentiationsprozesse, auf das $n$-näre Gebiet. Die Möglichkeit der expliziten Darstellung erhellt daraus, daß nur die einfachsten Matrizenprodukte gerade den bei der Determinantendarstellung auftretenden Determinanten zugeordnet werden können, daß also alle übrigen Matrizenprodukte Zusammenfassungen verschiedener Determinanten zu einem einzigen Ausdruck sind. Denn löst man die Symbol- und Variabelnreihen in die einzelnen Reihen $s,u,x$ auf, so muß nach dem ersten Fundamentalsatz in seiner gewöhnlichen \NFolio{4}{126}Form notwendig ein Aggregat von Determinanten entstehen. Der Beweis dafür, daß umgekehrt alle Determinantenaggregate, die invariante Bildungen vorgegebener Grundformen darstellen, sich zu expliziten Matrizenprodukten zusammenfassen lassen, ergibt sich unter Benutzung des zweiten Fundamentalsatzes (\S~6).

Um nun aus zwei Symbolreihen $S^\sigma,T^\tau$ unter Zuhilfenahme von Variabelnreihen eine alle Reihen explizit enthaltende invariante Bildung der Grundform $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ zu erhalten (\emph{Faltungsprozeß}), haben wir nur ein Matrizenprodukt dritter Art nach der am Anfang des Paragraphen gegebenen Definition zu bilden:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7.}
\end{equation}
\footnotetext{Die Zahl $\lambda$ läuft stets bis zu der kleineren der beiden zuletzt angegebenen Zahlen.}
Entwickelt gibt (7.):
\begingroup
\setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8.}
\end{equation}
\endgroup
d. h. einen nur von den Reihen $S,T,q,p$ abhängigen Ausdruck. Es ist dabei $\eps=\pm1$\footnote{Diese Bezeichnung soll durchweg beibehalten werden.} und die Summe so zu verstehen, daß die Indizes einer jeden Reihe $S\ldots$ unter sich gut geordnet sind, und für jede Kombination $i_1i_2\ldots i_{n-\lambda}$ die $k$ sowohl wie die $l$ einzeln alle dann noch möglichen Permutationen der Zahlen $i$ durchlaufen. Die in (7.) eingehende Zahl $\lambda$ bezeichnen wir als \emph{Defekt der Faltung} im Falle $\sigma\geqq\tau$; der Grund dieser letzteren Einschränkung ergibt sich in \S~6.

Die Determinanten der beiden in (7.) eingehenden Matrizen lassen sich als Elemente neuer Reihen $Q^{n-\lambda},P_{n-\lambda}$ betrachten, deren zugeordnete $Q_\lambda,P^\lambda$ seien. Diese Reihen $Q,P$ lassen sich nach (8.) durch die ursprünglichen $S$ \NFolio{4}{127}und $q$, bzw. $T$ und $p$ ausdrücken. Wir deuten dies an durch die Gleichungen:
\begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{oder auch}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{oder auch}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9.}
\end{equation}
Unter Berücksichtigung von (4.) gilt dann, analog (6.), für das Matrizenprodukt (7.) die äquivalente vierfache symbolische Darstellung:
\begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10.}
\end{equation}
Eine weitere Substitution neuer Reihen läßt sich an (7.) vornehmen, indem man setzt:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11.}
\end{equation}
Auch hier zeigt (8.), daß die Produkte der Elemente der Reihen $R$ sich eindeutig durch die Reihen $S$ und $T$ ausdrücken lassen. Die Substitutionen (9.) und (11.) werden insbesondere dann anzuwenden sein, wenn mit (7.) eine weitere Faltung mit anderen Reihen vorgenommen wird.

Die Matrizendarstellung setzt uns instand, die quadratischen Relationen zwischen den Elementen einer Reihe $p_\rho$ (aus denen bekanntlich alle übrigen folgen), also nach \S~1 die in den Koeffizienten der Grundform linearen Beziehungen, denen die Reihen $S^\rho$ genügen, invariant aufzustellen. Es sind die Identitäten:
\begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12.}
\end{equation}
\footnotetext{Vgl. einen Nachtrag von \emph{Study} in \emph{Graßmanns} Werken, ersten Bandes zweiter Teil, S. 510 (Bedingung, daß eine Größe $S^\rho$ einfach ist).}
wo die $p$ und $q$ als willkürliche Größen zu betrachten sind. Wir werden in \S~5 sehen, daß die Identitäten mit ungerader Defektzahl $\lambda$ eine Folge derjenigen von höherem Defekt sind. Die Beziehungen (12.) sind eine direkte Folge der Relationen (5.); denn man hat:
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\]
und die Anwendung des Produktsatzes gibt infolge von (5.) eine verschwindende $(n-\lambda)$-reihige Determinante. Die Identitäten (12.) sagen aus, daß es zur Aufsuchung aller Typen von Faltungen genügt, das Produkt von in jeder Variabelnreihe linearen Formen zu falten; oder auch, nach \S~6, daß die normierte Form $(S^\rho\mid p_\rho)^m$ keine in den Koeffizienten lineare invariante Bildung besitzt.

Die \NFolio{4}{128}Bedingungen (12.) sind auch \emph{hinreichend} zur Charakterisierung der Reihen $p_\rho$. Da nämlich die Eigenschaft, daß die einzelnen Elemente von $p_\rho$ Determinanten einer Matrix sind, eine invariante ist, muß sie sich auch invariant ausdrücken lassen; die Bedingungen (12.) stellen aber nach Satz VI die größtmögliche invariante Einschränkung für die $p_\rho$ dar, nämlich die, daß die aus der Reihe $p_\rho$ als Koeffizienten gebildete Linearform überhaupt keine invarianten Bildungen besitzt.

\section*{\S~3. Die symbolischen Identitäten\footnote{Für Formulierung und Literatur der Aufgabe vgl. die Einleitung.}.}
Wir haben nun den zweiten Fundamentalsatz der symbolischen Methode zu übertragen, nämlich die Gesamtheit der irreduziblen unzerlegbaren Identitäten aufzustellen, bei denen alle Reihen $S^\rho,p_\rho$ als unzerlegbar angesehen werden. Wir setzen dabei noch folgendes fest: Entsprechend der Bedeutung von Symbol- und Variabelnreihen sollen solche Identitäten als zusammengesetzt betrachtet werden, die entstehen, wenn man die Variabelnreihe $p_\rho$ zu $p_{\rho-1}y$ spezialisiert und auf die entstehenden Ausdrücke eine der Identitäten des Systems anwendet; während andrerseits Identitäten, die $k$ Symbolreihen enthalten, als unzerlegbar gelten sollen, auch wenn sie durch den obigen Prozeß aus Identitäten mit weniger Symbolreihen hervorgehen. Die Reihen $S^\rho,p_\rho$ brauchen nicht notwendig explizit in die Identitäten einzugehen; zu ihrer Auffassung als unzerlegbare Größen genügt der Nachweis, daß die auftretenden Matrizenprodukte nur von diesen Reihen abhängen. Wir werden aber zeigen, daß in diesem Falle, teilweise unter Anwendung der Substitution (11.), sich stets eine explizite Darstellung erzielen läßt. Die allgemeinen Identitäten erhalten wir mittels des Prinzipes der Matrizendarstellung aus den von Herrn \emph{Pascal} gegebenen speziellen, die nur Reihen $x$ und $u$ enthalten und eine direkte Übertragung der von Herrn \emph{Study} für das ternäre Gebiet gegebenen darstellen:
\begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13.}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14.}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^n\Sic{28}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15.}
\end{align}
Zwei \NFolio{4}{129}weitere Identitäten gehen aus (13.) und (15.) durch die Substitutionen $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$, bzw. $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$ hervor, sind also nach unserer Auffassung nicht als wesentlich verschieden zu betrachten. (14.) stellt den Produktsatz für Determinanten dar; wir wollen zeigen, wie man (13.) und (14.) (und dualistisch (15.) und (14.)) ersetzen kann durch das System der in geeigneter Weise gebildeten Produktsätze für Matrizen. Der Produktsatz, einmal für $\rho$-reihige, einmal für $(\rho-1)$-reihige Matrizen gebildet, lautet:
\[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\]
\[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho-1}\Sic{29});\end{aligned}
\]
und daraus folgt das System von Produktsätzen, wo $\rho=2,3,\ldots n$:
\begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16.}
\end{equation}
\footnotetext{Die Identitäten (16.) lassen sich auch auffassen als die aus dem Gebiet von $\rho$ Variabeln übernommenen Identitäten (13.).}
Für $\rho=n$ geht (16.) in (13.) über; spezialisieren wir weiter: $p_{n-1}=y^{(2)}p_{n-2}$, $p_{n-2}=y^{(3)}p_{n-3}$ usf., und wenden die Identitäten (16.) auf die Ausdrücke $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$, $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$ usf. an, so gelangen wir von (13.) zu (14.). Die Identität (14.) ist also nach unserer Definition aus den Identitäten (16.) zusammengesetzt; oder das System (16.) ist den Identitäten (13.) und (14.) äquivalent. Das System (16.) erfüllt eine der für die allgemeinen Identitäten geforderten Bedingungen; es enthält die Reihe $p_{\rho-1}$ als unzerlegbare Größe und zugleich in expliziter Form. Es ist das einzige System, das diese und nur diese Forderung erfüllt. Denn wir können aus den Reiheh\Sic{30} $a,x,p$ keine weiteren Determinanten oder Matrizenprodukte bilden; zwischen diesen können aber keine von (16.) unabhängigen Relationen bestehen, da sonst durch Elimination von $(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$ eine Relation zwischen $\rho$ ($\rho\leqq n$) Ausdrücken $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}a^{(\rho)}\Sic{31}q_{n-\rho+1})$ entstände, nach (13.) aber mindestens $n+1$ solcher Ausdrücke in eine Relation eingehen müssen. Aus analogen Betrachtungen ergibt sich das (15.) und (14.) äquivalente System:
\begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17.}
\end{equation}
Um \NFolio{4}{130}von (16.) zu Identitäten zwischen beliebigen Reihen $A^{\rho_1},B^{\rho_2},\ldots,x,p$ zu gelangen, bedenken wir, daß diese Identitäten mit (16.) identisch werden müssen, sobald wir auflösen: $A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$, $B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$ usf., und daß sie sich auch nur durch die durch (16.) bestimmten Operationen zu Schlußausdrücken zusammenfassen lassen, sobald die einzelnen Ausdrücke vom Typus der in (16.) eingehenden sind. Wir erhalten so, wenn wir noch
\begin{equation}
 \rho=\rho_1+\rho_2+\cdots\rho_k\Sic{32}\leqq n
\tag{18.}
\end{equation}
setzen:
\begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}b^{(\rho_2)}\Sic{33}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots\rho_{k-1})\rho_k}\Sic{34}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*}
Jede einzelne Summe (aber nicht schon ein Teil der Summe) enthält nun in der Tat die Reihen $A^{\rho_1},B^{\rho_2}\ldots$ als unzerlegbare Größe; denn sie erfüllt die dazu notwendigen und hinreichenden Bedingungen:\footnote{Capelli, a. a. O. \S~23, gibt hinreichende Bedingungen: $\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$. Daraus folgen am einfachsten die notwendigen und hinreichenden Bedingungen durch Anwendung des Poissonschen Klammerprozesses nach Wellstein, Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) \S~3.}
\begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1)
\tag{19.}
\end{equation}
Wir zeigen, daß sie alle Reihen auch explizit enthält. Denn setzen wir $B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$, so kommt nach (16.) und (10.):
\begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*}
Berechnen \NFolio{4}{131}wir analog die übrigen Summen und setzen nachträglich, da die Reihen durch die Gewichtsindizes schon als verschieden charakterisiert sind, $B^{\rho_2}=A^{\rho_2}$, $C^{\rho_3}=A^{\rho_3},\ldots$, so erhalten wir die gewünschten Identitäten:
\begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20.}
\end{equation}
und aus (17.) die dualistischen:
\begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21.}
\end{equation}
\emph{Satz II.} \emph{Mit (20.) und (21.) ist die Gesamtheit der unzerlegbaren Identitäten zwischen den Reihen $A^{\rho_i},x,p$, bzw. $A_{\sigma_i},u,q$ erschöpft, und zugleich die Gesamtheit derjenigen unzerlegbaren Identitäten, die explizite Darstellung ohne Vornahme der Substitution (11.) zulassen}.

Der erste Teil des Satzes ergibt sich aus den Betrachtungen zur Ableitung von (20.) und (21.); der zweite Teil aus der Unmöglichkeit einer Identität zwischen zwei Symbolreihen:
\[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\]
wo $\rho\leqq\tau\leqq\sigma$ und keine der Reihen vom Gewicht $1\cdot(n-1)$ ist. (Andere Annahmen über $\rho,\tau,\sigma$ lassen sich durch Vertauschen der Reihenbezeichnungen auf diese zurückführen.) Diese Unmöglichkeit folgt z. B. durch Entwicklung (8.) bei der Spezialisierung $q_\rho=lM^{\rho-1}$, $q_{n-\tau}=lN^{n-\tau-1}$, wenn man $l_1=1$; $M^{2,3,\ldots\rho}=1$; $A^{\rho+1,\ldots\rho+\sigma}=1$, alle anderen Elemente der Reihen $l,M,A$ gleich Null setzt, während $N$ und $B$ beliebig sind. Da nun Identitäten zwischen beliebigen Reihen durch Auflösen einer Reihe $p_\tau$ in $y^{(1)}y^{(2)}\cdots y^{(\tau)}$ in solche übergehen, die aus (20.) zusammengesetzt sind, ist der zweite Teil der Behauptung fertig bewiesen, sobald sich (20.) aus Identitäten mit nur zwei Symbolreihen erzeugen läßt. Man erhält in der Tat aus
\begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{wo }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a.}
\end{equation}
durch die Spezialisierung $A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$, d. h. durch
\[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{wo } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\]
eine Identität (20.) in drei Symbolreihen; und durch weitere Spezialisierungen von $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$ usf. die allgemeinen Identitäten (20.). Die Nichtexistenz \NFolio{4}{132}der expliziten Darstellung einer Identität zwischen zwei Symbolreihen und zwei beliebigen Variabelnreihen läßt somit auf die Nichtexistenz bei beliebig viel Symbolreihen schließen, wenn unter den Variabelnreihen keine Reihe $x$ oder $u$ enthalten ist.

\section*{\S~4. Die Zerlegungsidentitäten.}
Wir betrachten nun den allgemeinsten Fall der Identitäten zwischen beliebigen Symbol- und Variabelnreihen, in deren Schlußausdrücken ohne Vornahme der Substitution (11.) eine Reihe $p_\tau$ in ihre einzelnen Reihen $y^{(1)}\cdots y^{(\tau)}$ zerlegt auftritt, und bezeichnen diese Identitäten als \glqq{}Zerlegungsidentitäten.\grqq{} Im Anschluß\ an die Bemerkung am Schluß\ des vorigen Paragraphen bestimmen wir sie vorerst für den Fall nur zweier Symbolreihen, entwickeln also den Ausdruck $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$. Wir setzen dabei:
\begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22.}
\end{equation}
Inbezug auf die Zahlen $\rho,\sigma,\tau$ sind vier Fälle zu unterscheiden:
\[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma,
\end{array}
\]
von denen wir den ersten herausgreifen wollen, um danach die übrigen kurz zu charakterisieren. Nach (20.), (10.) und (9.) kommt, wenn wir die Reihe $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ in $y^{(1)}$ und $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ zerlegen:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23.}
\end{equation}
Das letzte Glied in (23.) hat nun genau die Form des ursprünglichen Ausdrucks -- es ist nur $\sigma$ durch $\sigma-1$, $\tau$ durch $\tau-1$ ersetzt -- läßt also wieder die Gleichung (23.) zu. Wir können also, da $\tau\leqq\sigma$, die Operation (23.) $\tau$-mal anwenden und gelangen unter Berücksichtigung von (10.) zu der Relation:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24.}
\end{equation}
Ein jedes Glied unter dem Summenzeichen ist nun wieder vom Typus des ursprünglichen Ausdrucks; es ist $\rho$ durch $\rho-1$, $\sigma$ durch $\sigma-i_1+1$, $\tau$ durch $\tau-i_1$ \NFolio{4}{133}ersetzt, die Bedingung 1) also noch stärker erfüllt. Wir können deshalb, da $\tau\leqq\rho$, die Operation (24.) $\tau$-mal anwenden und erhalten die gewünschte Zerlegungsidentität:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25.}
\end{equation}
Für den Modul $\eps$ ergibt sich aus (24.):
\begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26.}
\end{equation}
wo $i_0=0$ zu setzen ist. Das Summenzeichen in (25.) ist so zu verstehen, daß\ jeder Kombination $i_1i_2\ldots i_{\alpha-1}$, wo $i_1<i_2\cdots<i_{\alpha-1}$, alle Werte $i_\alpha$, für die $i_{\alpha-1}<i_\alpha\leqq\tau$, zugefügt werden. Die einzelnen Summen in (25.) genügen, wie man sich unter Berücksichtigung von (26.) leicht überzeugt, den (19.) analogen Differentialgleichungen:
\begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1)
\tag{27.}
\end{equation}
hängen also nur von der Reihe $p_\tau$ ab. Die Zerlegungsidentität ist also eine unzerlegbare Identität zwischen den Reihen $A,B,q,p$; auf die explizite Darstellung kommen wir im nächsten Paragraphen zurück.

Im \emph{Fall} 2) läßt sich die Operation (23.) ebenfalls $\tau$-mal anwenden, die Operation (24.) aber bricht nach dem $\rho$-ten Male ab. Es ist also im Schlußausdruck von (25.) das erste Summenzeichen zu ersetzen durch $\sum_{\alpha=0}^{\rho}$. Im \emph{Fall} 3) und 4) läßt sich die Operation (23.) nur $\sigma$-mal ausführen; an Stelle von (24.) tritt dann die Relation:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}};
\end{aligned}
\tag{28.}
\end{equation}
die $(\tau-\sigma)$-malige Wiederholung von (28.), wobei das Summenzeichen in $\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$ übergeht -- wie die $(\sigma-i_1+1)$-malige \NFolio{4}{134}Anwendung von (23.) auf die Glieder unter dem Summenzeichen in (28.) zeigt --, gibt alle Glieder der dem Index $\alpha=\tau-\sigma$ entsprechenden Einzelsumme von (25.) mit entsprechendem Vorzeichen. Dann aber geht Fall 3) und 4) in Fall 1) und 2) über, denn die $\sigma,\tau$ entsprechenden Zahlen werden: $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$, $\tau'=\tau-i_{\tau-\sigma}=\sigma'$; und bei Fortsetzung des Verfahrens wird $\tau'<\sigma'$. Es ist also im Schlußausdruck von (25.) das erste Summenzeichen zu ersetzen durch $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$.

Analog ergibt sich aus (21.) die dualistische Zerlegungsidentität, bei der eine Reihe $q_\rho$ in die einzelnen Reihen $v^{(1)},\ldots,v^{(\rho)}$ zerlegt wird. Setzen wir
\begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29.}
\end{equation}
so kommt:
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30.}
\end{equation}
wo der Summationsindex $\beta$ vom größeren der unteren Werte bis zum kleineren der oberen läuft. Alle Glieder einer Einzelsumme in (25.) und (30.) sind Polaren einer einzigen Form, entstanden durch die Polarprozesse
\[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\]
Um dies zum Ausdruck zu bringen, bezeichnen wir mit $\Pi$ ein Aggregat solcher Polaroperationen, multipliziert mit Konstanten, und erhalten dann an Stelle von (25.) und (30.) die Relation:
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31.}
\end{equation}

\section*{\S~5. Die Zerlegungsidentitäten in expliziter Form.}
Spezialisieren wir in (25.) im Falle 4) $\tau$ zu $\sigma+\rho$, so kommt:
\begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32.}
\end{equation}
wo $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$, $\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$ wird. Dies ist eine allgemeinere Form des Produktsatzes für Matrizen als (16.) und (17.) und ergibt sich durch Laplacesche Entwicklung der Determinante der Produktenmatrix:
\[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\]
Der allgemeinere Produktsatz ist also aus den Identitäten (20.), bzw. (21.) zusammengesetzt, und das Herausgreifen der speziellen Form (16.), (17.) ist dadurch erklärt.

Die \NFolio{4}{135}Relation (32.) gibt nun das Mittel zur expliziten Darstellung der Zerlegungsidentitäten. Wir betrachten dazu die in (31.) auftretenden Formen als Grundformen; d. h. wir führen die Substitution (11.) aus, die an der expliziten Darstellung in den Reihen $A,B$ nichts ändert, da nach (8.) die neu eingeführten Reihen $R$ sich durch die Reihen $A,B$ selbst und nicht durch deren Teilreihen $a^{(1)}a^{(2)}\ldots$, $b^{(1)}b^{(2)}\ldots$ ausdrücken lassen. Sei also
\begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}},
\tag{33.}
\end{equation}
so kommt für die dem Index $\alpha$ entsprechende Einzelsumme von (25.):
\begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34.}
\end{equation}
Damit ist nun in der Tat ein expliziter Schlußausdruck gegeben, und die symmetrische Form, in der $q_\rho$ und $p_\tau$ eingehen, zeigt, daß\ (30.) zum gleichen Schlußausdruck führt, der also unabhängig ist von der ursprünglichen Zerlegung. Ein Unterschied zwischen (25.) und (30.) besteht nur, solange die Reihen $y$ und $v$ selbständige Bedeutung haben, die Zerlegungsidentität also nach unserer Definition in eine zerlegbare Identität übergeht. Um zu Identitäten mit mehr Symbolreihen zu gelangen, hat man nach \S~3 (Schluß) nur eine Reihe $q_\rho$ in $q_{\rho_1}C^{\sigma_1}$, bzw. $p_\tau$ in $p_{\tau_1}C_{\tau-\tau_1}$ aufzulösen. Die dann entstehenden Ausdrücke:
\begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35.}
\end{equation}
sind nun genau vom Typus der bei zwei Symbolreihen auftretenden, lassen also bei einer (33.) entsprechenden Substitution wieder explizite Darstellung zu, so daß\ sich durch Wiederholung explizite Darstellung bei beliebig vielen Reihen ergibt. Bemerkt mag noch werden, daß\ je die erste und letzte Summe in (25.) bzw. (30.) die explizite Darstellung ohne Anwendung von (33.) allein durch die Formel (32.) ergibt, oder sich überhaupt auf ein einziges, alle Reihen explizit enthaltendes Glied beschränkt. Die durch Auflösung von $q_\rho$ in $q_{\rho_1}C^{\sigma_1}$ usf. aus (32.) entstehende Relation kann als der Produktsatz in seiner allgemeinsten Form aufgefaßt werden.

Zusammenfassend werden wir zeigen:

\emph{Satz III:} \emph{Mit den Identitäten}
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36.}
\end{equation}
\emph{wo die Reihen $R$ durch (33.) bestimmt sind, und mit den durch Auflösung von $q_\rho,p_\tau$ in $q_{\rho_1}C^{\sigma_1}$ usf. daraus entstehenden ist die Gesamtheit der unzerlegbaren Identitäten erschöpft}.

In der Tat sind die entstehenden Identitäten die allgemeinsten ihrer Art, da die einzelnen Reihen in bezug auf Gewicht und Anzahl keiner Beschränkung \NFolio{4}{136}mehr unterliegen, wie dies noch bei (20.), (21.) der Fall war. Es existieren aber auch keine weiteren Identitäten zwischen diesen Reihen; denn bei Auflösung einer Reihe $p_\tau$ in $y^{(1)}\cdots y^{(\tau)}$ sind die allgemeinsten Identitäten aus (20.), also nach \S~3 (Schluß) aus (20a.) zusammengesetzt; und zwar ist die im Anschluß\ an (16.) diskutierte Zusammensetzung genau die in \S~4 durchgeführte. Den Übergang zu beliebig vielen Reihen liefert aber, wie die Diskussion von (20a.) zeigt, die Anwendung immer derselben Operation auf die durch Auflösung von $q_\rho$ in $q_{\rho_1}C^{\sigma_1}$ usf. entstehenden Ausdrücke. Es folgt daraus auch, daß\ der direkte Übergang von (20.) an Stelle von (20a.) nichts Neues liefert; dies läßt sich rechnerisch leicht bestätigen, indem man einmal eine Reihe $q_\rho$ in (25.) spezialisiert, das andere Mal nach der Methode von \S~4 den Übergang von (20.) macht; es entstehen beide Male die gleichen Summen, die durch Anwendung des allgemeinen Produktsatzes (siehe oben) in die aus (36.) sich ergebenden Identitäten übergehen. Die Identitäten (20.), (21.) entsprechen den Spezialfällen $\tau=1$, $\rho=1$; es treten dann nur je zwei Einzelsummen auf, also einer obigen Bemerkung entsprechend explizite Darstellung ohne die Substitution (33.), was mit dem früheren übereinstimmt.

Zum Schluß\ seien noch zwei Spezialfälle der Zerlegungsidentität kurz erwähnt. Setzen wir in (31.): $\tau=\sigma$, $\rho=n-\sigma$ und bezeichnen die Reihe $p_\tau$ als $p'_\sigma\sim q'_{n-\sigma}$, so kommt:
\begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37.}
\end{equation}
Das ist die \emph{Clebsch}sche Formel\footnote{Clebsch, a. a. O., S. 25--32. \emph{Clebsch} weist nach, daß\ die einzelnen Glieder der rechten Seiten nur von den Reihen $A,B$ abhängen; die explizite Darstellung würde sich durch Anwendung von (32.) auf seine Ausdrücke $\Phi_h$ ergeben.} zur Entwicklung einer Form mit zwei kogredienten Reihen $p_\sigma,p'_\sigma$ nach Elementarkovarianten. Die zu einer Form $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$ gehörenden Elementarkovarianten sind dann die folgenden:
\begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p_\sigma}^{n-\rho}\Sic{35}.
 \qquad (\rho=0,1,\ldots m,n)
\tag{38.}
\end{equation}
Sie \NFolio{4}{137}gehen, wie wir kurz sagen wollen, aus der Grundform durch \glqq{}kogrediente Faltung vom Defekt $\alpha$\grqq{} (vgl. \S~2) hervor. ---

Setzen wir zweitens: $\tau=\sigma-\lambda$, $\rho=n-\sigma-\lambda$; $B^\sigma=A^\sigma$, so kommt:
\begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\Sic{36}.
\end{aligned}
\tag{39.}
\end{equation}
Es sind also, wie in \S~2 bemerkt, die die Symbolreihen charakterisierenden Bedingungen (12.) für ungeraden Defekt $\lambda$ eine Folge der Bedingungen von höherem Defekt. Für eine Linearform $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$ ergibt sich aus (39.), daß\ sich ihre irreduzibeln invarianten Bildungen, die in den Koeffizienten quadratisch sind, auf solche von geradem Defekt reduzieren; das stimmt mit der bekannten Tatsache überein, daß\ eine Linearform im binären und ternären Gebiet keine invarianten Bildungen besitzt.

Bemerkt sei, daß\ die allgemeinen Identitäten ursprünglich abgeleitet sind unter der Annahme, daß\ die einzelnen Reihen den Bedingungen (12.) genügen. Da indes diese einzelnen Reihen nur linear in die Identitäten eingehen, so gelten letztere auch für die allgemeineren, den Bedingungen (12.) nicht genügenden Reihen.

\section*{\S~6. Explizite Darstellung der invarianten Bildungen.\\Faltungs- und Differentiationsprozesse.}
Die Resultate der vorigen Paragraphen erlauben uns, den in \S~2 ausgesprochenen Satz von der symbolischen Darstellbarkeit (1. Fundamentalsatz) durch Zufügung der \emph{expliziten} Darstellbarkeit zum Abschluß\ zu bringen, indem wir zeigen:

\emph{Satz IV:} \glqq{}\emph{Alle invarianten Bildungen beliebiger Grundformen lassen sich explizit durch Matrizenprodukte darstellen; d. h. in die Schlußausdrücke gehen außer Variabelnreihen $p_\rho$ nur die Reihen $S^\sigma,\ldots T^\tau$ der ursprünglichen Formen oder die durch Substitution (9.) oder (11.) aus ihnen abgeleiteten Reihen $P,Q,R$ ein}.\grqq{}

Zum Beweise nehmen wir an, eine invariante Bildung möge außer von Variabelnreihen von den Reihen $S^\sigma,\ldots T^\tau$ abhängen; und zwar seien diese Reihen genügend weit in einzelne Reihen: $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$ aufgelöst, um eine Darstellung durch Determinanten zu ermöglichen. Die Reihen seien in einer an sich willkürlichen, aber bestimmt festgelegten Reihenfolge $S^\sigma,\ldots T^\tau$ \NFolio{4}{138}geordnet. Wir greifen nun ein solches Aggregat von Determinanten heraus, das von der ersten Gesamtreihe $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$, nicht nur von einzelnen der Teilreihen, abhängt. Diese Abhängigkeit ist aber nach \S~3--\S~5 eine Folge der allgemeinen Identitäten. Lösen wir nun eine Variabelnreihe $p_\rho$ in die Reihen $y,v$, oder eine der späteren Reihen $T$ in die einzelnen Reihen $t$, bzw. $\tau$ auf, so sind die allgemeinsten Identitäten aus (20.), (21.) zusammengesetzt. Diese letzteren Identitäten führen aber immer zu einem die Reihe $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ explizit enthaltenden Ausdruck, der linken Seite von (20.), (21.); man überzeugt sich nämlich durch (19.), daß\ erst die vollständige rechts stehende Summe -- nicht aber ein Teil derselben, der einem Gliede von (20a.) entspricht -- die Eigenschaft besitzt, nur von $S^\sigma$ abzuhängen. Bei Fortsetzung des Verfahrens bleiben alle einmal explizit eingehenden Reihen auch explizit erhalten; die Anwendung der Identitäten kann nur möglicherweise ein Zusammenfassen mehrerer Reihen zu einer einzigen, d. h. die Substitution (9.), verlangen. Ist schließlich nur noch eine einzige Reihe $T^\tau$ auf die explizite Form zu bringen, so sind zwei Fälle möglich. Es kann noch eine freie, d. h. nicht durch Substitution (9.) mit andern Reihen verbundene, Variabelnreihe auftreten; durch deren Zerlegung in Teilreihen $y$ oder $v$ läßt sich das Verfahren zum Abschluß\ bringen; es entstehen, wie in (31.), Polaren einer oder mehrerer, alle Reihen explizit enthaltenden Formen. Tritt keine freie Variabelnreihe mehr auf, so erkennen wir nach der Art, wie sie entstanden sind, in der Gesamtheit der Ausdrücke, die die einzelnen Reihen $t$ oder $\tau$ enthalten, aber von der Reihe $T^\tau$ abhängen, die Glieder einer Zerlegungsidentität; diese aber lassen nach \S~5 unter Anwendung der Substitution (11.) stets die explizite Darstellung in allen Reihen zu. \emph{Damit ist der obige Satz allgemein bewiesen.} Bemerkt mag noch werden, daß\ dann, wenn nur zwei Symbolreihen auftreten, die Substitution (11.) nie eintritt; es können nämlich -- wegen $\sigma,n-\sigma,\tau,n-\tau<n$ -- nur dann keine Variabelnreihen eingehen, wenn die beiden Symbolreihen in einer einzigen Determinante vereinigt, also explizit auftreten; sobald aber Variabelnreihen eingehen, zeigen (34.) und (33.), daß\ die Substitution (11.) überflüssig wird.

Aus dem eben Gesagten folgt, daß\ es zur Erzeugung aller invarianten Bildungen genügt, die Symbolreihen unter Zufügung von Variabelnreihen zu allen möglichen Matrizenprodukten zu vereinigen. Das allgemeinste Matrizenprodukt ist nun von der Form:
\begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40.}
\end{equation}
wo \NFolio{4}{139}die $P$ und $Q$ Reihen der ursprünglichen Formen sein können, oder durch eine Reihenfolge von Substitutionen (9.) oder (11.) aus den ursprünglichen Reihen hervorgegangen, oder endlich Variabelnreihen. Die Ausdrücke (40.) aber lassen sich erzeugen durch sukzessive Vereinigung je zweier Symbolreihen zu einem Matrizenprodukt, unter Zuhilfenahme von Variabelnreihen; denn man erhält aus
\[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\]
durch Vereinigung mit der Reihe $Q_{\nu_2}$ einen Ausdruck
\[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\]
also durch Fortsetzung des Verfahrens einen Ausdruck (40.). Sind dabei $P$ und $Q$ nicht die Reihen der ursprünglichen Formen, so zeigt (9.) und (11.) in Verbindung mit dem eben Gezeigten, daß\ sie gleichfalls durch eine Reihenfolge von Vereinigungen je zweier Symbolreihen entstanden sind. Es folgt daraus:

\emph{Satz V:} \emph{Der Prozeß\ zur Erzeugung aller invarianten Bildungen, der Faltungsprozeß, besteht in der sukzessiven Vereinigung je zweier Symbolreihen zu einem Matrizenprodukt, unter Zuhilfenahme von Variabelnreihen}.

Aus zwei Symbolreihen $S^\sigma,T^\tau$, wo $\sigma\geqq\tau$, lassen sich nun die folgenden Matrizenprodukte bilden:
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41.}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42.}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau)
\tag{43.}
\end{align}
Aus (31.) ergeben sich aber für (42.) und (43.) die Werte:
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a.}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a.}
\end{align}
Es lassen sich also die Formen (42.) linear ausdrücken durch (41.) und Polaren von (41.), die Formen (43.) durch Polaren der Grundform und der Formen (41.). Ebenso ergibt sich aus (31.) die lineare Abhängigkeit der Formen (41.) von (42.) und Polaren von (42.). Danach sind aber nach der \emph{Clebsch}schen Definition\footnote{Clebsch, a. a. O. \S~7.} die Formen (42.) den Formen (41.) äquivalent, während (43.) auf die Grundform zurückführt. Der erzeugende Prozeß\ ist also gleichberechtigt durch (41.) oder (42.) gegeben; wir wollen den in bezug auf die Zahl $\lambda$ einfacheren Prozeß\ (41.) als Faltungsprozeß\ definieren. Die Zahl $\lambda$, der Defekt der Faltung (vgl. \S~2) \NFolio{4}{140}gibt die Anzahl der zum Determinantenprodukt fehlenden Reihen an, und zwar in demjenigen Matrizenprodukt, das bei gegebener Faltung die Maximalzahl von Reihen enthält. Da $\lambda$ nur bis zum kleineren der beiden Werte $\tau,n-\sigma$ läuft, wo $\sigma\geqq\tau$, so ist:
\begin{equation}
 \lambda\leqq\frac n2,\ n\text{ gerade};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{ ungerade}.
\tag{44.}
\end{equation}
Die Zurückführung von (42.) und (43.) auf (41.) gilt auch dann noch, wenn durch weitere Faltung die Reihen $p,q$ in Symbolreihen übergegangen sind; denn nach (36.) kommt:
\[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\]
wo die Reihen $R$ nach (33.) aus $S$ und $T$ hervorgegangen sind. Man erhält also diese nur Symbolreihen enthaltenden Formen durch Faltung von $\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ bzw. $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$, -- je nachdem $\sigma-\tau\gtreqless 2\varkappa$ -- mit der Grundform und den Formen (41.).

Aus dem symbolischen Faltungsprozeß\ gewinnt man in bekannter Weise die \emph{invarianten Differentiationsprozesse}, wenn man nur die Symbolreihen $S^\sigma,T_{n-\tau}$ durch die Reihen von Differentiationssymbolen $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$ ersetzt, wobei bekanntlich jedem Produkte $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$ die reale Bedeutung $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$ zukommt. Da die Reihen $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$ den Reihen $S^\sigma,T_{n-\tau}$ kogredient sind, genügen sie denselben Identitäten wie diese, also speziell auch den zwischen (42.) und (42a.), (43.) und (43a.) bestehenden. Zusammenfassend erhalten wir:

\emph{Satz VI:} \emph{Alle invarianten Bildungen beliebiger Grundformen entstehen aus diesen durch wiederholte Anwendung des symbolischen Faltungsprozesses (41.) oder auch der invarianten Differentiationsprozesse}:
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots\sigma,n-\tau\Sic{37}).
\tag{45.}
\end{equation}
Es ist noch zu bemerken, daß\ bei jeder Faltung (41.) das Gesamtgewicht \NFolio{4}{141}der Form, d. h. die Summe der Gewichte der einzelnen Variabelnreihen (vgl. \S~1), abnimmt um die positive Zahl $2(\lambda^2+\lambda(\sigma-\tau))$. Daraus folgt, unabhängig vom allgemeinen Endlichkeitsbeweis, die Endlichkeit der \emph{Formenreihe}, d. h. der Gesamtheit der in den Koeffizienten linearen invarianten Bildungen einer gegebenen Grundform.\footnote{Vgl. \emph{Clebsch}, a. a. O. \S~11 u. 12. Endlichkeit des Systems von Elementarkovarianten.}

Bemerkt sei weiter, daß\ Satz VI auch noch gilt für Formen, die den Bedingungen (12.) nicht genügen. Es läßt sich nämlich jeder Faktor von (3.): $\pair{S^\rho}{p_\rho}^{m_\rho}$ ersetzen durch ein Produkt von $m_\rho$ Linearfaktoren $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$, wodurch die invarianten Bildungen übergehen in solche eines Systems von Linearformen, die erst nachträglich einander gleich gesetzt zu werden brauchen. Für jede einzelne Linearform aber sind die Bedingungen (12.), die bei Einführung von Differentialsymbolen nur Differentialquotienten 2. Ordnung enthalten, stets erfüllt.

\section*{\S~7. Entwicklung der allgemeinen Formen nach Normalformen.}
Wir werden im folgenden (\S~8) eine Haupteigenschaft des Faltungsprozesses (41.) ableiten, seine Zusammensetzbarkeit aus Grundfaltungen, bedürfen dazu aber der Übertragung eines wichtigen, von Herrn \emph{Mertens}\footnote{F. \emph{Mertens}, \emph{Über invariante Gebilde quaternärer Formen} (siehe Einleitung), zitiert als \glqq{}\emph{Mertens}\grqq{}.} im quaternären Gebiete gegebenen Satzes auf das $n$-näre Gebiet. Dieser Satz sagt aus, daß\ sich ein beliebiges endliches System von Formen ersetzen läßt durch ein äquivalentes System von Normalformen. Unter \glqq{}\emph{Normalform}\grqq{} verstehen wir dabei -- in Verallgemeinerung der binären und ternären Definition\footnote{Study, a. a. O. S. 54.} -- \emph{eine Form, deren sämtliche in den Koeffizienten lineare invariante Bildungen identisch verschwinden mit Ausnahme der Grundform selbst}. Nach Satz VI (\S~6) genügt also eine Normalform $\varphi$ dem System von Differentialgleichungen:
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{q_{n-\tau}}p_{\tau-\lambda}\right)\Sic{38}=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma)
\tag{46.}
\end{equation}
wo die Reihen $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ als willkürliche Größen zu betrachten sind. Diese Differentialgleichungen stimmen im quaternären Gebiet -- unter Berücksichtigung von (39.) für $\sigma=\tau=2$ -- mit den von Herrn \emph{Mertens} ohne Einführung der willkürlichen Reihen $p,q$ gegebenen 10 Differentialgleichungen (a. a. O., Formel 28)) vollständig überein; \NFolio{4}{142}ihre Kenntnis, zusammen mit Satz VI, erlaubt uns, das dortige Beweisverfahren fast wörtlich auf $n$ Variable zu übertragen. Hinzuzufügen ist einzig der mittels der Zerlegungsidentität (30.) erbrachte Nachweis, daß\ die konstruierten Formen Normalformen sind; im quaternären Gebiet ergibt sich dieser Nachweis noch ohne weitere Umformung. Es genügt deshalb auch eine kurze Darlegung des Beweises, und zwar der Einfachheit halber in dem für das folgende nur in Betracht kommenden Fall einer einzigen Grundform $f$ und ihrer Formenreihe (vgl. \S~6 Schluß), da für invariante Bildungen beliebigen Grades in den Koeffizienten beliebig vieler Grundformen der Beweis derselbe bleibt.

Der Grundgedanke des Beweises ist, durch Einführung der transformierten Koeffizienten eine Form mit $n-1$ Reihen $p_\rho$ zu ersetzen durch Formen mit $n$ den $x$ kogredienten Reihen $\xi$, den Reihen der Transformationsgrößen. Aus diesen Formen leiten sich durch invariante Differentiationsprozesse direkt die gesuchten Normalformen ab. Die Entwicklung der allgemeinen Formen nach Normalformen wird vermittelt durch eine Reihenentwicklung für Formen mit $\rho$ ($\rho\leqq n$) kogredienten Reihen $\xi$; invariante Differentiationsprozesse führen zu den Formen in den ursprünglichen Reihen $p_\rho$ zurück.

Es seien $\xi^{(1)},\ldots\xi^{(n)}$ die Reihen der Transformationsgrößen, so daß\ man hat:
\begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47.}
\end{equation}
Die transformierten Koeffizienten der Formen $f,\varphi,\ldots$ seien mit $(f),(\varphi),\ldots$ bezeichnet, und es sei
\[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\]
Es wird dann:
\begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48.}
\end{equation}
wo $m_{11}+\cdots+m_{1n}=m_1$ usf. Aus jedem Koeffizienten $(f)$, für den
\begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49.}
\end{equation}
ergibt sich durch den die Reihen $\xi$ genau erschöpfenden Differentiationsprozeß:
\begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n}
\tag{50.}
\end{equation}
die Form
\begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51.}
\end{equation}
Die Formen $\varphi$ sind die gesuchten Normalformen. Sie haben nämlich \NFolio{4}{143}die folgenden, die Normalformen definierenden Eigenschaften:

1. \emph{Sie sind in den Koeffizienten lineare invariante Bildungen der Grundform $f$}. Dies folgt daraus, daß\ sie aus $f$ durch die invarianten Differentiationsprozesse $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ und (50.) hervorgehen. Sie lassen sich also (nach \S~6 Schluß) linear ausdrücken durch Polaren der endlichen Formenreihe von $f$. Man erhält diese Polaren, indem man die in $\varphi$ eingehenden Variabeln $p_\rho$ auffaßt als Koeffizienten einer in Linearformen zerfallenden Form mit den Variabelnreihen $\mathfrak{p}_\sigma$:
\begin{equation}
 H=(q_{n-1}\mid\mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid\mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid\mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52.}
\end{equation}
Die Simultaninvarianten der Formenreihen $f$ und $H$ ergeben alle in Betracht kommenden Polaren, da diese letzteren in den einzelnen Reihen $p_\rho$ von gleicher Dimension sein müssen wie $\varphi$ selbst.

2. \emph{Sie genügen den Differentialgleichungen} (46.). Wendet man nämlich auf $\varphi$ den Differentialprozeß\ (45.) an, so kommt:
\[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau)
\]
Aus der Zerlegungsidentität (30.) folgt, wenn man die aus den Reihen $s$ gebildeten Reihen $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$, $p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$ mit den dortigen $q_\rho,p_\tau$ identifiziert:
\[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\]
Es wird dabei:
\[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\]
wo $i_1,\ldots i_\beta$ irgendwelche $\beta$, aus den Zahlen 1 bis $\sigma$ herausgegriffene, voneinander verschiedene Zahlen bedeuten. Da nun $\beta>\sigma-\tau$, so folgt, daß\ sich unter diesen Zahlen $i_1,\ldots i_\beta$ notwendig solche zwischen 1 bis $\tau$ befinden; damit verschwindet aber $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$ identisch, folglich jedes einzelne Matrizenprodukt und damit auch $\varphi'$.

Zur Äquivalenz des Systems der Normalformen mit der Formenreihe $f$ bleibt jetzt nur noch zu zeigen, daß\ sich alle Formen der Formenreihe \NFolio{4}{144}nach Polaren der Normalformen in dem unter 1. festgelegten Sinne entwickeln lassen. Es sei $\Pi$ ein Aggregat von Polaroperationen
\srcnumdisplay[4.2em]{(53.)}{%
 \left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho)}
\noindent und $\Pi^\sigma$ ein Aggregat der speziellen Operationen (53.), für die $i=\sigma$ und $k<\sigma$. Für eine Form $F$ der $\rho$ Reihen $\xi^{(1)},\ldots,\xi^{(\rho)}$, die in der Reihe $\xi^{(\rho)}$ vom Grade $k_\rho$ sei, gilt dann die Entwicklung\srcfn{*)}{F. \emph{Mertens}, \emph{Über eine Formel der Determinantentheorie}. Sitzungsber. d. Ak. d. Wiss., Wien, math.-naturw. Kl., Bd. 91. 2. Abt. (1885). Formel 20).}:
\srcnumdisplay[4.2em]{(54.)}{%
 F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n)}
\noindent wo $F_\alpha$ in der letzten Reihe $\xi^{(\rho)}$ vom $\alpha$-ten Grade ist und aus $F$ durch die invarianten Differentialoperationen
\srcnumdisplay[4.2em]{(55.)}{%
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha}
\noindent und $\Pi^\rho$ hervorgeht. Ersetzt man bei der Erzeugung von $F_\alpha$ den Prozeß\ (55.) durch
\srcnumdisplay[4.2em]{(56.)}{%
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,}
\noindent so entsteht eine Form $F_\alpha(p_\rho)$ mit nur $\rho-1$ Reihen $\xi^{(1)},\ldots,\xi^{(\rho-1)}$, auf die sich wieder (54.) anwenden läßt. Die Fortsetzung des Verfahrens führt zu Formen $G(p_\rho,p_{\rho-1},\ldots,p_1)$. Um aus diesen die Entwicklung von $F$ nach (54.) zu erhalten, hat man die einzelnen Reihen $p_\sigma$ durch $\xi^{(1)},\ldots,\xi^{(\sigma)}$ zu ersetzen und auf die entstehenden Formen den Polarprozeß\ $\Pi$ (53.) anzuwenden; dies gibt (vgl. (48.)) eine Summe von transformierten Koeffizienten $(G)$. Für $\rho=n$ bleibt beim ersten Schritt der Prozeß\ (55.) erhalten. Bedeuten $c$ numerische Konstanten und wird noch abkürzend gesetzt
\srcnumdisplay[4.2em]{(57.)}{%
 (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,}
\noindent so kommt im Falle $\rho=n$:
\srcnumdisplay[4.2em]{(58.)}{%
 F=\sum c\Delta^\alpha(G),}
\noindent während für $\rho<n$ nur $\alpha=0$, also $\sum c(G)$ rechts eintritt.

Wenden wir (58.) auf einen transformierten Koeffizienten $(f)$ (48.) an, so wird, wegen der Vertauschbarkeit der Polarprozesse $\Pi^\sigma$ mit allen Operationen (56.), für die $\rho\geqq\sigma$, und da Polaren transformierter Koeffizienten wieder transformierte Koeffizienten ergeben:
\[
\begin{aligned}
 G={}&\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)\\
 ={}&\sum c\varphi
\end{aligned}
\]
und aus (58.) folgt:
\srcnumdisplay[4.2em]{(59.)}{%
 (f)=\sum c\Delta^\alpha(\varphi)\qquad\text{(\emph{Mertens}, Formel 23)).}}
Um von (59.) zur Entwicklung von $f$ selbst überzugehen, betrachten wir wieder die Variabeln $p_\rho$ als Koeffizienten einer Form $H$ (52.) mit den $f$ entsprechenden Gradzahlen $m_1,\ldots m_{n-1}$, \NFolio{4}{145}und es sei $m=m_1+\cdots+m_{n-1}$. Es wird dann, nach der Definition der Invarianten:
\[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\]
und die Anwendung des die Reihen $\xi$ genau erschöpfenden Prozesses $\nabla^m$ ergibt:
\srcnumdisplay[4.2em]{(60.)}{%
 f=\sum c\Phi,}
\noindent wo die Formen $\Phi$ aus $\varphi$ und $H$ durch invariante Differentiationsprozesse nach den Variabeln abgeleitet, also Simultaninvarianten der Formenreihen $\varphi$ und $H$ sind\srcfn{*)}{An Stelle des direkten Schlusses werden bei \emph{Mertens}, \S~7 eine Reihe weiterer Differentialprozesse eingeführt, die wesentlich die Bildung der Formenreihe $H$ bezwecken, was unser Satz VI leistet.}. Nun beschränkt sich aber, da $\varphi$ Normalform, die Formenreihe $\varphi$ auf die Form $\varphi$ selbst; die Formenreihe $H$ enthält alle überhaupt möglichen invarianten Variabelnverbindungen; die Simultaninvarianten von $\varphi$ und $H$ sind also die Polaren von $\varphi$ in dem unter 1. angegebenen Sinne; d. h. (60.) stellt die Entwicklung von $f$ nach Polaren der Normalformen dar. Wir haben jetzt noch die gleiche Entwicklung für eine beliebige Form $\theta$ der Formenreihe $f$ nachzuweisen. Es seien $\Gamma$ die aus $(\theta)$ durch (50.) abgeleiteten Normalformen, so daß\ man hat:
\srcnumdisplay[4.2em]{(61.)}{%
 (\theta)=\sum c\Delta^\beta(\Gamma).}
Die Formen $\theta$ sind charakterisiert durch die für jeden transformierten Koeffizienten geltende Relation:
\[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{(\emph{Mertens}, Formel 9)).}
\]
Da aber eine jede Form $F$ der $n$ Reihen $\xi$, die den Faktor $\Delta^\sigma$ enthält, auch den zweiten $\nabla^\sigma\Pi F$ enthält (\emph{Mertens}, Formel 20)), so folgt:
\[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{also}\qquad \Gamma=\sum c\varphi,
\]
und daraus nach (61.) die (59.) entsprechende Relation:
\[
 (\theta)=\sum c\Delta^\beta(\varphi),
\]
die für $\theta$ \NFolio{4}{146}die Entwicklung (60.) nach Polaren der Normalformen $\varphi$ nach sich zieht. Zusammenfassend haben wir:

\emph{Satz VII. Eine jede Formenreihe $f$ läßt sich ersetzen durch ein äquivalentes System von Normalformen.}

\par\Needspace{5.8\baselineskip}\begin{center}
\emph{\S~8. Zurückführung des Faltungsprozesses auf Grundfaltungen.}
\end{center}\nopagebreak[4]
Im Anschluß\ an Satz VII führen wir jetzt die am Anfang vom \S~7 erwähnte Zurückführung des Faltungsprozesses auf Grundfaltungen durch. Wir bezeichnen dabei (vgl. \S~5) jede Faltung zweier kogredienter Reihen $S^\rho,T^\rho$ als \glqq{}\emph{kogrediente Faltung}\grqq{}, und speziell die kogrediente Faltung vom Defekt 1 zweier Reihen $S^\rho,T^\rho$ als \glqq{}\emph{Grundfaltung vom Typus $\rho$}\grqq{}. Dann beweisen wir, in Vervollständigung von Satz VI, den

\emph{Satz VIII: Der allgemeine Faltungsprozeß\ (41.) läßt sich zusammensetzen aus den $(n-1)$ Grundfaltungen vom Typus $\rho$, wo $\rho=1,2,\ldots n-1$. Mit anderen Worten: Zur Erzeugung aller invarianten Bildungen genügt die sukzessive Anwendung der $n-1$ Grundfaltungen.}

Im binären Gebiet fällt der Faltungsprozeß\ (41.) direkt mit der einzigen möglichen Grundfaltung zusammen; im ternären Gebiet habe ich Satz VIII in \S~1 meiner Dissertation (vgl. Einleitung) bewiesen. Es sind dort, wegen (44.), die allgemeinen kogredienten Faltungen noch identisch mit den Grundfaltungen, und es ist bemerkenswert, daß\ Satz VIII für $n$ Variable die Reduktion auf Grundfaltungen leistet, und nicht nur die viel schwächere auf kogrediente Faltungen. Der Beweis ist im Prinzip dem ternären nachgebildet, indem die allgemeinsten Faltungen aus den Grundfaltungen konstruiert werden, unter Anwendung der symbolischen Identitäten. Wir werden erzeugen:
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item beliebige Faltungen vom Defekt 1 durch kogrediente vom Defekt 1, d. h. durch Grundfaltungen (Analogon zum ternären Fall),
\item beliebige Faltungen vom Defekt $\lambda$ durch kogrediente vom Defekt $\lambda$ und durch beliebige Faltungen vom Defekt 1,
\item kogrediente Faltungen vom Defekt $\lambda$ durch kogrediente vom Defekt $\lambda-1$ und durch beliebige Faltungen vom Defekt 1.
\end{enumerate}
Dabei setzen \NFolio{4}{147}wir, was wesentlich ist, nach Satz VII die beiden zu faltenden Formen $S$ und $T$ als Normalformen voraus. Es gelten also, nach (46.), die Relationen:
\srcnumdisplay[4.2em]{\raisebox{-1.7ex}{(62.)}}{%
\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\geqq\sigma_2,\ \lambda=1,2,\ldots\sigma_2,n-\sigma_1)\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0.
&& (\tau_1\geqq\tau_2,\ \lambda=1,2,\ldots\tau_2,n-\tau_1)
\end{aligned}}
Es genügt weiter, nach \S~2 (Schluß) die Formen $S$ und $T$ in allen Variabelnreihen linear anzunehmen; d. h. die konstruierten Formen gehören der Formenreihe an:
\[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\]
\emph{1) Erzeugung von $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$, wo $\sigma>\tau$, aus Grundfaltungen vom Typus $\tau+\alpha$; $\alpha=0,1,\ldots\sigma-\tau$.} Aus der Grundfaltung vom Typus $\tau$
\[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\]
erhalten wir durch die Substitution
\[
 w\sim T_{n-\tau}p_{\tau-1}
\]
eine Form der Formenreihe $f$, mit drei Reihen vom oberen Gewichtsindex (vgl. \S~1) $\tau+1$:
\srcnumdisplay[4.2em]{(63.)}{%
 \pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.}
Eine Grundfaltung vom Typus $\tau+1$, angewandt auf (63.), ergibt:
\[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\]
aus (31.) ergibt sich daraus, durch die Substitution $q_{n-\tau-2}w=q'_{n-\tau-1}$, der Wert:
\[
 \eps(q_{n-\tau-2}wS^{\tau+1})\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\]
Der Ausdruck unter dem Summenzeichen verschwindet nach (62.) identisch; wir sind also zu einer Form gelangt:
\[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}},
\]
die aus (63.) durch Verwandlung von $\tau$ in $\tau+1$ hervorgeht. Die $(\sigma-\tau)$-fache Wiederholung des Prozesses führt also zu der gesuchten Faltung:
\[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\]
Wir deuten den durchgeführten Prozeß\ kurz an durch die Formel:
\srcnumdisplay[4.2em]{(64.)}{%
 T^\tau S^\tau,\quad S^{\tau+1},\quad S^{\tau+2},\ldots S^\sigma;}
\noindent wir sehen, daß\ nur die Normalformeigenschaft von $S$, nicht aber die von $T$, benutzt wird. Ein zu (64.) dualistischer Prozeß\ läßt sich unter alleiniger Benutzung der Normalformeigenschaft von $T$ in umgekehrter Reihenfolge durchführen, nämlich der folgende:
\srcnumdisplay[4.2em]{(65.)}{%
 S^\sigma T^\sigma,\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots T^\tau}
\noindent nach \NFolio{4}{148}den Relationen:
\begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{wo }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*}
Es mag noch auf den Zusammenhang mit der in \S~6 (Schluß) angegebenen Abnahme des Gesamtgewichtes hingewiesen werden, die für Faltungen vom Defekt 1 den Wert $2(1+(\sigma-\tau))$, für Grundfaltungen den Wert $2\cdot1$ hat. Wenn also die Zusammensetzbarkeit aus Grundfaltungen überhaupt möglich ist, so sind notwendig $\sigma-\tau+1$ solcher dazu erforderlich, wie oben durchgeführt.

\emph{2) Erzeugung allgemeiner Faltungen aus kogredienten und Grundfaltungen.} Die Gewichtsabnahme beträgt für eine allgemeine Faltung (41.): $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$, ergibt also die Möglichkeit einer Zerlegung in eine kogrediente Faltung vom Defekt $\lambda$ (Gewichtsabnahme $2\lambda^2$) und $\sigma-\tau$ Faltungen vom Defekt 1 und der Differenz der Gewichtsindizes $\lambda-1$ (Gewichtsabnahme $2\{1+(\lambda-1)\}$). Diese Zerlegung stimmt im Falle $\lambda=1$ mit der unter 1) angegebenen überein; wir zeigen, daß\ sie sich in der Tat realisieren läßt.

Aus der kogredienten Faltung vom Defekt $\lambda$
\[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\]
erhalten wir durch die Substitution: $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$ eine Form mit den beiden Reihen vom oberen Gewichtsindex $\tau+\lambda$ und $\tau+1$:
\srcnumdisplay[4.2em]{(66.)}{%
 \pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.}
Die Reihe mit dem niedrigeren Gewichtsindex $\tau+1$ gehört einer Normalform an; (66.) läßt also eine aus $\lambda$ Grundfaltungen zusammengesetzte Faltung vom Defekt 1 zu, in der Reihenfolge von (65.):
\[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\]
Dies ergibt, unter Berücksichtigung von (31.) und (62.):
\[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\]
also eine Form, die aus (66.) durch Verwandlung von $\tau$ in $\tau+1$ hervorgeht, \NFolio{4}{149}analog wie dies unter 1) mit (63.) der Fall war. Die $(\sigma-\tau)$-fache Wiederholung des Prozesses führt zu der gesuchten Faltung:
\[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\]
Bei dem ganzen Prozeß\ war allein die Normalformeigenschaft von $S$ benutzt; die Betrachtung von $T$ als Normalform führt auf den dualistischen Prozeß, mit vollständiger Umkehrung der Reihenfolge, nach den Formeln:
\begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{wo }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*}
\emph{3) Erzeugung kogredienter Faltungen vom Defekt $\lambda$ aus kogredienten vom Defekt $\lambda-1$ und Grundfaltungen.} Die Gewichtsabnahme für kogrediente Faltungen vom Defekt $\lambda$ beträgt: $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$, läßt also die Möglichkeit einer Zerlegung in eine kogrediente Faltung vom Defekt $\lambda-1$ und $2\lambda-1$ Grundfaltungen zu. Wir finden dieselbe am einfachsten, wenn wir erst speziell setzen: $n=2\lambda$. Die einzig mögliche kogrediente Faltung vom Defekt $\lambda$ wird: $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$; sie enthält eine Reihe $u$ und $x$ weniger als die Faltung vom Defekt $\lambda-1$ ebenderselben Reihen $\pair{uS^\lambda}{T_\lambda x}$. Wir setzen umgekehrt die Faltung vom Defekt $\lambda$ aus Grundfaltungen, die das Verschwinden einer Reihe $u$ und $x$ bewirken (Gewichtsabnahme $2(n-1)=2(2\lambda-1)$) und zugleich eine neue Symbolreihe $R^\lambda$ erzeugen, und aus einer kogredienten Faltung vom Defekt $\lambda-1$ zusammen. Die einfachste Faltung, die das leistet, ist die folgende vom Defekt 1:
\[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\]
wo gesetzt ist:
\[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\]
Sie ist nach (65.) und (64.) zusammengesetzt aus den $2\lambda-1$ Grundfaltungen:
\srcnumdisplay[4.2em]{(67.)}{%
 T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.}
Eine Faltung vom Defekt $\lambda-1$ ergibt, unter Berücksichtigung von (21.) und (62.):
\[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S^\lambda x}\Sic{39}=\eps\pair{S^\lambda}{T_\lambda}.
\]
Der allgemeine Fall, für zwei Reihen $S^\rho,T^\rho$ und beliebiges $n$, läßt sich nun direkt aus dem speziellen übertragen. An Stelle von (67.) treten die folgenden $2\lambda-1$ Grundfaltungen:
\srcnumdisplay[4.2em]{(68.)}{%
 T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.}
Die erste Hälfte \NFolio{4}{150}der Faltungen ergibt die Form:
\[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\]
aus der durch die Substitutionen
\[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1}
\]
und Anwendung der zweiten Hälfte der Faltungen hervorgeht:
\[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\]
Substituiert man:
\[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\]
so kommt durch eine kogrediente Faltung vom Defekt $\lambda-1$:
\srcnumdisplay[4.2em]{(69.)}{%
 \pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.}
Wir zeigen, daß\ dies die gesuchte Faltung vom Defekt $\lambda$ ist. Substituiert man
\[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\]
und beachtet, daß\ durch Auflösen von $y$
\[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0
\]
kommt, so ergibt sich nach (20.) für (69.) der Wert:
\[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\]
Diese Faltung ist aber vom Typus (43.), also äquivalent
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{wo }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\]
Hier ist $R_\lambda$ schon von der gewünschten Schlußform; der Ausdruck entspricht der Form $\pair{sT^\lambda}{S_\lambda x}$ im Spezialfall. Beachtet man nun, daß\ durch Auflösen von $w$ und $R_\lambda$ sich ergibt:
\[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\]
so kommt nach (21.) der Wert:
\[
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \;\text{äquivalent}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\]
Bei dem ganzen Prozeß\ war nur die Normalformeigenschaft von $S$, nicht die von $T$ benutzt; die kogrediente Faltung vom Defekt $\lambda-1$ zur Erzeugung von (69.) läßt sich also ersetzen durch $2\lambda-3$ Grundfaltungen und eine kogrediente Faltung vom Defekt $\lambda-2$, die ihrerseits wieder eine Zerlegung in Grundfaltungen zuläßt usf. Analog ergibt sich die Erzeugung bei Benutzung der Normalformeigenschaft von $T$ und Anwendung des dualistischen Prozesses, d. h. der Grundfaltungen:
\[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1},
\]
\NFolio{4}{151}und einer zu (69.) dualistischen Faltung. Es entsteht jetzt die der vorigen äquivalente Faltung
\[
 \pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}}.
\]

Nimmt man die unter 2) erhaltene Zerlegung hinzu, so hat man in der Tat eine \emph{Erzeugung der allgemeinsten Faltungen aus Grundfaltungen} erhalten. Es bleibt noch nachzuweisen, daß\ diese Erzeugung, abgesehen von der Vertauschung der Reihenfolge, \emph{eindeutig} ist, d. h., daß\ jeder Faltung eine und nur eine Zahl $\alpha_\rho$ von Grundfaltungen vom Typus $\rho$, wo $\rho=1,2,\ldots n-1$, zukommt.

Es seien $m_\rho$ die Gradzahlen in den Variabelnreihen $p_\rho$ der Ausgangsform $f$, $l_\rho$ die Gradzahlen der durch Faltung entstandenen Form. Eine jede Grundfaltung vom Typus $\rho$ verwandelt die Gradzahlen $m_{\rho-1},m_\rho,m_{\rho+1}$ bzw. in $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$. Die $\alpha$ genügen also dem Gleichungssystem:
\srcnumdisplay[4.2em]{(70.)}{%
 m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1)}
\noindent wo $\alpha_0$ und $\alpha_n=0$ zu setzen ist und dessen Determinante den Wert $n$ hat\srcfn{*)}{Bezeichnet $\Delta_n$ die $n$-reihige Determinante, so gilt die Rekursionsformel: $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$; d. h. $\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$, da $\Delta_2=3$, $\Delta_1=2$.}. Es sind dadurch die $\alpha$ also eindeutig bestimmt, und zwar nach Satz VIII als positive ganze Zahlen, was Bedingungen für die Differenzen $m_\rho-l_\rho$ ergibt.

Die Ergebnisse dieses Paragraphen gelten \emph{vermöge der Relationen (62.)}; es sind aber nicht etwa in dem Falle, daß\ die Relationen (62.) nicht gelten, die Schlußausdrücke den Anfangsausdrücken äquivalent. Die in \S~6 gegebene Definition der Äquivalenz läßt nämlich auch die Fassung zu\srcfn{**)}{Vgl. dazu die Überlegung am Schlusse des nächsten Paragraphen.}: \glqq{}Zwei Formen sind dann und nur dann äquivalent, wenn sie sich unterscheiden durch Formen von höherer Faltung, d. h. durch Formen, die eine höhere Gewichtsabnahme aufweisen.\grqq{} Diese höhere Gewichtsabnahme hat stets statt, wenn die beiden in die Faltung eingehenden Reihen $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ wirklich Variabelnreihen sind, wie dies bei (41.), (42.), bei den in diesem Paragraphen als äquivalent auftretenden Faltungen, oder auch bei den äquivalenten Formen des Satz VII der Fall war. Sie braucht aber nicht stattzuhaben, wenn diese Reihen durch Substitution aus Symbolreihen abgeleitet sind, wie dies der Fall war bei den Formen dieses Paragraphen, die vermöge (62.) durch einander ausdrückbar waren. Man sieht leicht, daß\ \NFolio{4}{152}die verschwindenden Formen zum Teil sogar ein höheres Gesamtgewicht aufweisen.

\begin{center}
\emph{\S~9. Formenreihen. Reduktionssätze}\srcfn{*)}{Vgl. die entsprechenden Betrachtungen im ternären Gebiet. Diss. \S\S~1--3.}.
\end{center}
Die in \S~6 (Schluß) eingeführte \emph{Formenreihe} definieren wir jetzt etwas schärfer als \glqq{}die Gesamtheit der in den Koeffizienten linearen invarianten Bildungen einer gegebenen Ausgangsform, d. h. die Gesamtheit der durch Faltung in sich aus der Ausgangsform entstandenen Formen, \emph{in der Anordnung nach höheren Formen}\grqq{}.

Zur Erklärung der höheren Formen sei die Ausgangsform nach Satz VII als Produkt zweier Normalformen $S\cdot T$ gegeben; als \emph{höhere Form} bezeichnen wir dann Formen mit höherer Faltung in sich, unter den Formen mit gleicher Faltung in sich speziell normierte. Genauer ausgedrückt heißt das: Es sei die Form $A$ durch $\alpha_\rho$, die Form $B$ durch $\beta_\rho$ Grundfaltungen vom Typus $\rho$ entstanden. $B$ ist höher als $A$:
\begin{enumerate}
\NoetherNewcommand{\labelenumi}{\arabic{enumi})}
\item wenn in dem System von Ungleichungen: $\beta_\rho\geqq\alpha_\rho$, $\rho=1,2,\ldots n-1$, mindestens für einen Wert $\rho$ das Ungleichheitszeichen gilt\srcfn{**)}{Gilt in dem System von Ungleichungen zum Teil das Zeichen $>$, zum Teil das Zeichen $<$, so sind die Formen nicht miteinander vergleichbar, da einer Form, die aus einer anderen durch Faltung hervorgegangen, stets ein positives Wertesystem von Grundfaltungen zukommt, also in unserem Fall positive oder verschwindende Werte $\beta_\rho-\alpha_\rho$.};
\item wenn für alle Werte $\rho$ das Gleichheitszeichen gilt, aber weniger Symbolreihen zu einem einzigen Matrizenprodukt zusammengefaßt sind. Diese Normierung erweist sich als notwendig wegen der Reduktionen in \S~8. Danach wird z. B.: $\pair{S^{n-1}}{T_{n-1}}$ höher als $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$.
\item Wenn für alle Werte $\rho$ das Gleichheitszeichen gilt und die Anzahl der zu einem Matrizenprodukt zusammengefaßten Symbolreihen die gleiche ist, wird $B$ höher als $A$ durch eine an sich willkürliche, aber ein für allemal festgelegte Normierung. Diese Normierung ist wegen der endlichen Anzahl der zu einem Wertesystem $\alpha$ gehörenden Formen stets möglich, läßt sich z. B. erreichen durch Auszeichnung der einen Form $S$ (größere Anzahl von Symbolreihen $S$, höhere Summe der oberen Gewichtsindizes der Reihen $S$ usf.).
\end{enumerate}
Wir können uns zweckmäßig die Formenreihe als $(n-1)$-dimensionale Mannigfaltigkeit von Gitterpunkten angeordnet denken, wobei die $n-1$ Richtungen \NFolio{4}{153}den $n-1$ Grundfaltungen entsprechen. Einer jeden Form ist dann ein und nur ein Wertesystem $\alpha$, d. h. ein positiv ganzzahliger Gitterpunkt zugeordnet, während die verschiedenen Formen, die zu einem Wertesystem $\alpha$ gehören, durch die obige Normierung in ihrer Anordnung eindeutig bestimmt sind. Eine beliebige Form der Formenreihe gibt die Ausgangsform einer neuen Formenreihe, die als Teil in der Gesamtformenreihe enthalten ist; und zwar als Teil enthalten in denjenigen Formen, die man von der neuen Ausgangsform aus, in den $n-1$ positiven Richtungen fortschreitend, erhält.

Vermöge Satz VIII und der allgemeinen Theorie der Reihenentwicklungen gelten nun für Formenreihen genau die Reduktionssätze des binären und ternären Gebiets (vgl. Diss. \S~3), von denen wir den Hauptsatz noch kurz ableiten wollen. Wir schicken die Definition voraus:

,,In einem gegebenen System von Formen sei eine gewisse endliche Anzahl von Formen zu einem Modul zusammengefaßt; als \emph{reduzibel} bezeichnen wir eine Form, die sich ausdrücken läßt durch Formen, die Invarianten zum Faktor haben, oder durch \glqq{}höhere Formen\grqq{}; d. h. durch höhere Formen der Gesamtformenreihe, der die Form angehört, oder durch Formen, die die Symbole des Moduls in höherer Ordnung enthalten. Eine reduzible Formenreihe nennen wir \emph{Reduzent}.`` Es gilt dann

\emph{Satz IX: Ist die Ausgangsform einer Formenreihe reduzibel dadurch, daß\ sie durch Faltung mit einem Reduzenten hervorgegangen ist, so ist die gesamte, aus dieser Ausgangsform entstehende Formenreihe reduzibel.}

Zum Beweise bedenken wir, daß\ eine durch Faltung einer Form $f$ mit einer zweiten $g$ entstandene Form $h$ sich wegen (45.) auffassen läßt als eine mehrere kogrediente Variabelnreihen $p_\rho,p'_\rho$ enthaltende Form $f$. Solche Formen lassen sich aber nach der allgemeinen Theorie der Reihenentwicklung darstellen als Polaren der Elementarkovarianten von $f$, dadurch daß\ man die Reihenentwicklung sukzessive auf je zwei kogrediente Variabelnreihen $p_\rho,p'_\rho$ anwendet. Dabei sind nach (38.) die auftretenden Elementarkovarianten die durch kogrediente Faltung erzeugten Formen. Da aber die Reihenfolge in der Anwendung der Reihenentwicklung noch willkürlich ist, können wir insbesondere eine solche Reihenfolge nehmen, die der Erzeugung der allgemeinen Faltungen aus Grundfaltungen entspricht. Das entstehende System von Elementarkovarianten wird dann identisch mit der Formenreihe $f$; \NFolio{4}{154}und zwar ordnen sich die durch kogrediente Faltung von höherem Defekt entstandenen Formen in die durch Grundfaltungen entstandenen ein. Zu Polaren der Formenreihe $f$ gelangt man aber auch bei beliebiger Reihenfolge der Reihenentwicklung, der ein zweites System von Elementarkovarianten entsprechen möge. Da nämlich die Formenreihe die Gesamtheit der invarianten Bildungen erschöpft, läßt sich jede Form des zweiten Systems linear ausdrücken durch Polaren der Formenreihe, und zwar Polaren derjenigen Formen, die gleiche oder höhere Gewichtsabnahme zeigen. Dies letztere folgt daraus, daß\ sich (vgl. \S~7) die Polaren auffassen lassen als Simultaninvarianten einer Formenreihe $H$ (52.), mit der Form $h$ entsprechenden Gradzahlen, und der Formenreihe $f$. Jeder Faltung von $H$ in sich entspricht eine Gewichtsabnahme, die sich nach Vornahme von Substitution (11.) auf die Symbolreihen und damit auf die Formen von $f$ überträgt\srcfn{*)}{Diese Betrachtung liegt auch der zweiten Fassung des Äquivalenzbegriffes (\S~8 Schluß) zugrunde. Weitere Ausführungen über die verschiedenen Systeme von Elementarkovarianten finden sich im ternären Gebiet bei \emph{Study}, a. a. O., II. \S~7. Satz 7) und 8). Vermöge unseres Satz VII gelten dieselben auch für $n$ Variable.}.

Eine beliebige Form der Formenreihe $h$ ist entstanden durch Faltung von $h$ in sich; d. h. durch höhere Faltung von $g$ mit $f$ einerseits, durch Faltung von $f$ oder $g$ in sich andererseits. In beiden Fällen führt die Reihenentwicklung, ebenso wie oben bei der Ausgangsform $h$ gezeigt, auf Polaren der Formenreihe $f$. Ist insbesondere $f$ Reduzent, so ergibt sich eine Entwicklung nach Polaren des Reduzenten; die Formenreihe $h$ wird also reduzibel.

Anwendungen des Satzes auf die Reduktion vollständiger Formensysteme ergeben sich analog wie im binären und ternären Gebiet.

\PaperStart{5}{1913}{Rationale Funktionenkörper}\NFolio{5}{316}
\setcounter{footnote}{0}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}
{\Large\bfseries Rationale Funktionenkörper.\srcfn{1)}{Vortrag, gehalten auf der Naturforscherversammlung Wien 1913.}\par}
\vspace{1.2em}
Von \textsc{Emmy Noether} in Erlangen.\par
\medskip
J. Ber. d. DMV 22 (1913), S. 316--319
\end{center}

\vspace{2em}

Die folgenden Fragestellungen gehen ursprünglich auf Gespräche mit E. \srcspaced{Fischer} zurück. Einige der Fragen sind übrigens für den speziellen Fall \srcspaced{einer} Unbestimmten --- und zwar unter allgemeineren Voraussetzungen über den Koeffizientenbereich --- schon von E. \srcspaced{Steinitz} aufgeworfen und erledigt.\srcfn{2)}{E. \srcspaced{Steinitz}: Algebraische Theorie der Körper (besonders \S~24). Crelles Journal 137. 1910.}

Unter einem \glqq{}\srcspaced{rationalen Funktionenkörper}\grqq{} verstehe ich einen Körper, dessen Elemente rationale Funktionen von $n$ Unbestimmten sind, mit Koeffizienten aus einem vorgegebenen Zahlkörper, der insbesondere auch alle komplexen Zahlen umfassen kann. Beispiele solcher Körper bilden der Körper der symmetrischen Funktionen von $n$ Größen, oder allgemeiner die Gesamtheit der rationalen Funktionen von $n$ Unbestimmten, die die Permutationen einer gewissen Gruppe gestatten (\srcspaced{Lagrangesche} Gattungsbereiche); ferner der Invariantenkörper.

Zwischen den beiden erstgenannten Körpern und dem letzteren besteht ein charakteristischer Unterschied: die ersteren enthalten $n$ \srcspaced{algebraisch unabhängige Funktionen}, die symmetrischen Elementarfunktionen; während die Anzahl der algebraisch unabhängigen Invarianten stets kleiner ist als die Anzahl der Unbestimmten. Es ist deshalb wichtig, daß man allgemein solche Körper zweiter Art eineindeutig den Körpern erster Art zuordnen kann, indem man einige der Unbestimmten durch Zahlen ersetzt. Ich will mich also im folgenden auf \srcspaced{Körper erster Art}, d. h. auf \srcspaced{Körper mit} $n$ \srcspaced{algebraisch unabhängigen Funktionen} beschränken; die Resultate gelten vermöge der Zuordnung dann allgemein.

Die Fragestellungen gruppieren sich um drei Basisbegriffe: \srcspaced{Rationalbasis, Minimalbasis und Integritätsbasis}.

\textbf{1.} Unter einer \glqq{}\srcspaced{\protect\Example{84}Rationalbasis}\grqq{} verstehe ich eine endliche Anzahl von Funktionen des Körpers derart, daß jede Funktion des Körpers sich als \srcspaced{rationale Verbindung} dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus dem vorgegebenen Koeffizientenbereich. Man zeigt durch einfache Überlegungen --- die im Fall \srcspaced{einer} Unbestimmten sich auch bei E. \srcspaced{Steinitz} a. a. O. finden --- die Existenz der Rationalbasis für jeden rationalen Funktionenkörper. Beispielsweise bilden nach dem \srcspaced{Lagrangeschen} \NFolio{5}{317}Satz die symmetrischen Elementarfunktionen und eine Funktion, die zur Gruppe gehört, eine Rationalbasis für die früher erwähnten \srcspaced{Lagrangeschen} Gattungsbereiche.

\textbf{2.} Jede Rationalbasis muß (für Körper erster Art) \srcspaced{mindestens} $n$ Funktionen enthalten; enthält sie \srcspaced{genau} $n$ Funktionen, die dann algebraisch unabhängig sein müssen, so bezeichne ich sie als \glqq{}\srcspaced{Minimalbasis}\grqq{}. Die Frage nach der Existenz der Minimalbasis läßt sich teilweise beantworten durch Sätze von \srcspaced{Lüroth}, \srcspaced{Castelnuovo} und \srcspaced{Enriques}.\srcfn{1)}{J. \srcspaced{Lüroth}: Beweis eines Satzes über rationale Kurven. Math. Ann. 9. 1875. --- G. \srcspaced{Castelnuovo}: Sulla razionalità delle involuzioni piane. Math. Ann. 44. 1893. --- F. \srcspaced{Enriques}: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. vol. 21. 21. Jan. 1912.} Danach existiert für Körper \srcspaced{einer} Unbestimmten stets eine Minimalbasis: die bis auf lineargebrochene Transformation eindeutig bestimmte \srcspaced{Lürothsche} Funktion des Körpers (vgl. \srcspaced{Steinitz} \S~24). Für Körper von zwei Unbestimmten existiert eine Minimalbasis stets dann und im allgemeinen nur dann, wenn man algebraische Erweiterung des Koeffizientenbereichs zuläßt, während für drei und mehr Unbestimmte eine Minimalbasis im allgemeinen überhaupt nicht existiert. Die speziellen Körper mit Minimalbasis zu charakterisieren, ist noch nicht versucht worden.

Ich habe nun die Frage nach der Minimalbasis bei den \srcspaced{Lagrangeschen} Gattungsbereichen weiter verfolgt. Hier gewinnt sie die folgende Bedeutung: \glqq{}\srcspaced{Wenn der zur Gruppe} $G$ \srcspaced{gehörende Lagrangesche Gattungsbereich eine Minimalbasis besitzt, so kann man die} \textbf{Gesamtheit} \srcspaced{der Gleichungen mit vorgeschriebener Gruppe} $G$ \srcspaced{rational durch Parameterdarstellung konstruieren; und zwar für jeden Zahlkörper, der den Koeffizientenbereich der Minimalbasis enthält} --- \srcspaced{also insbesondere für jeden beliebigen Zahlkörper, wenn dieser Koeffizientenbereich der Körper der rationalen Zahlen ist.}\grqq{}

Das einfachste Beispiel bietet die symmetrische Gruppe; hier bilden die symmetrischen Elementarfunktionen eine Minimalbasis mit rationalen Zahlkoeffizienten. Daraus ergibt sich als Parameterdarstellung einfach die Gleichung mit unbestimmten Koeffizienten. Wie man von dieser zu beliebig vielen affektlosen Gleichungen für jeden Zahlkörper übergeht, zeigt der \srcspaced{Hilbertsche} Irreduzibilitätssatz.

Nun ergibt sich direkt aus den Sätzen von \srcspaced{Lüroth} und \srcspaced{Castelnuovo} die Existenz der Minimalbasis für alle bei den Gleichungen 3. und 4. Grades auftretenden Gruppen; wobei sich weiter zeigt, daß diese \NFolio{5}{318}Minimalbasis rationale Zahlkoeffizienten besitzt. Man kann also \srcspaced{für jeden beliebigen Zahlkörper die Gesamtheit der Gleichungen 3. und 4. Grades mit vorgeschriebener Gruppe rational konstruieren}. Für die zyklischen und Diedergruppen existiert eine Minimalbasis mit dem Körper der $n$ten Einheitswurzeln als Koeffizientenbereich; das gleiche gilt für einige weitere metazyklische Gruppen. Die Frage, ob die Minimalbasis überhaupt für gewisse Gruppen charakteristisch ist, muß unentschieden bleiben.

\textbf{3.} Um zu dem letzten Basisbegriff zu gelangen, betrachte ich die Gesamtheit der in dem Körper enthaltenen Polynome. Unter einer \glqq{}\srcspaced{\protect\Example{47}Integritätsbasis}\grqq{} verstehe ich eine endliche Anzahl dieser Polynome derart, daß jedes Polynom des Körpers sich als \srcspaced{ganze rationale Verbindung} dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus dem vorgegebenen Koeffizientenbereich. Die Frage nach der Existenz der Integritätsbasis --- die z. B. als Spezialfall die Endlichkeit des Invariantensystems in sich schließt --- ist in etwas anderer Fassung von \srcspaced{Hilbert} in seinen \glqq{}Mathematischen Problemen\grqq{}\srcfn{1)}{D. \srcspaced{Hilbert}: Mathematische Probleme. Vortrag Paris 1900. Problem 14. Göttinger Nachr. 1900.} als Problem der relativ ganzen Funktionen aufgeworfen.

Ich kann einstweilen nur eine Klasse von Körpern angeben, für die eine Integritätsbasis existiert. Enthält nämlich der Körper \srcspaced{ein System von} $n$ \srcspaced{Polynomen derart, daß die homogene Resultante der Glieder höchster Dimension dieser Polynome von Null verschieden ist, so existiert eine Integritätsbasis; diese ist gegeben durch die Koeffizienten aller} $u$ \srcspaced{der im Körper irreduzibeln Gleichung für die Linearform}:
\[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\]
\srcfntext{2)}{Diese irreduzible Gleichung findet sich im Falle \srcspaced{einer} Unbestimmten bei E. \srcspaced{Steinitz} zum Beweis des \srcspaced{Lürothschen} Satzes.}
Ist insbesondere der Wert der Resultante gleich einer \srcspaced{Einheit} des Koeffizientenbereichs, so ist auch die \srcspaced{Ganzzahligkeit} der Darstellung gesichert. Ein Beispiel zu dieser Klasse von Körpern bilden die \srcspaced{Lagrangeschen} Gattungsbereiche, da die Resultante der symmetrischen Elementarfunktionen den Wert $\pm 1$ hat. Ein weiteres Beispiel (ohne Ganzzahligkeit) ist gegeben durch alle Körper, die nur \srcspaced{ein} algebraisch unabhängiges Polynom enthalten; die Integritätsbasis ist hier identisch mit der \srcspaced{Lürothschen} Funktion des kleinsten, alle Polynome enthaltenden Teilkörpers. So sind bekanntlich alle ganzen rationalen, projektiven Invarianten einer quadratischen Form von $n$ Variabeln ganze Funktionen der Diskriminante.

Die angegebene Bedingung ist nur hinreichend, keineswegs notwendig \NFolio{5}{319}für die Existenz der Integritätsbasis. Man kann leicht Körper konstruieren, bei denen die Resultante von je $n$ Polynomen verschwindet, und die dennoch eine durch die Koeffizienten jener irreduzibeln Gleichung gegebene Integritätsbasis besitzen. Es entsteht die Frage, ob etwa auch im allgemeinsten Fall die Koeffizienten jener Gleichung die Integritätsbasis liefern.

\PaperStart{6}{1915}{Körper und Systeme rationaler Funktionen}\NFolio{6}{161}

\begin{center}
{\Large\bfseries Körper und Systeme rationaler Funktionen\par}
\vspace{0.6em}
Von Emmy Noether in Erlangen.\par
\vspace{1.2em}
Math. Ann. 76 (1915), S. 161--196
\end{center}

\vspace{2em}

Die vorliegende Arbeit behandelt \emph{Basisfragen bei beliebigen Systemen rationaler und ganzer rationaler Funktionen}; und zwar lassen die angewandten Methoden der Körpertheorie die Erledigung dieser Fragen bei \emph{Körpern} aus rationalen Funktionen --- \protect\Example{85}rationalen Funktionenkörpern\srcfn{*)}{Vgl. eine vorläufige Mitteilung gelegentlich der Wiener Naturforscherversammlung: Rationale Funktionenkörper --- Jahresber. d. D. Math.-Ver. 22 (1913) ---, wo ein Überblick über die Fragestellungen und die die Funktionenkörper betreffenden Resultate gegeben ist.} --- als das Wesentliche erscheinen, während die Verallgemeinerung der Resultate auf beliebige Systeme sich als Folgerung ergibt.

Von Basisfragen bei allgemeinen Systemen ist bis jetzt nur die durch das Hilbertsche Theorem (Math. Ann. 36) gewährleistete Existenz der \emph{Modulbasis} bekannt. Im folgenden wird die \emph{Frage der rationalen Darstellbarkeit mit der Existenz der Rationalbasis für jedes beliebige System vollständig beantwortet} (\S~7); die Rationalbasis der \emph{Körper} ergibt sich schon in \S~4. Diese Existenz der Rationalbasis erlaubt es, durchweg von dem abstrakt definierten Körper oder System auszugehen und dadurch solche Schwierigkeiten zu vermeiden, die nur durch die spezielle Wahl der Rationalbasis und nicht durch das System an sich bedingt sind, wie etwa Auftreten von speziellen Nennern oder von Fundamentalpunkten der Basisfunktionen.

Für Körper wird noch die Frage der \emph{Minimalbasis}, d. h. einer Rationalbasis aus algebraisch unabhängigen Funktionen, behandelt (\S~6). Die Methoden der Körpertheorie führen ferner zu einer ausgezeichneten Rationalbasis, der \emph{Involutionsbasis}\srcfn{**)}{Der Name wurde gewählt, weil der rationale Funktionenkörper in geometrischer Deutung die allgemeinste Involution in einem linearen Raum darstellt.} (\S~5), die insbesondere bei Integritätsbereichen aus Polynomen wesentlich wird (\S~8). Sie gibt hier eine Darstellung mit festem Nenner (Potenz einer durch den Integritätsbereich bestimmten Funktion), wie sie etwa im Spezialfall der typischen Darstellung der Invarianten bekannt ist.

Aus der rationalen Darstellbarkeit werden nun möglichst weitgehende Folgerungen für ganze rationale Darstellbarkeit, d. h. für die Frage der Endlichkeit im engeren Sinn, gezogen.

Die bis jetzt bekannten Endlichkeitssätze beruhen alle auf der Tatsache, daß das Hilbertsche Theorem von der Modulbasis die Endlichkeit für alle solchen Systeme garantiert, bei denen eine Darstellung
\[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\]
\NFolio{6}{162}eine zweite Darstellung
\[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k
\]
nach sich zieht, wo die $B_i$ dem System angehören und von niedrigerem Grad als $F$ sind.

Der Satz von der Rationalbasis und die Methoden der Körpertheorie erlauben es dagegen, bei Voraussetzungen ganz anderer Art auf die Endlichkeit zu schließen.

So ergibt sich in teilweiser Beantwortung eines Hilbertschen Problems (Math. Probleme 14) eine Klasse von relativ-ganzen Funktionen (relativ-ganze Bereiche erster Art), die \protect\Example{50}endliche Integritätsbereiche sind und deren Integritätsbasis durch die vorerwähnte Involutionsbasis gegeben ist (\S~10). In Analogie mit dem Hilbertschen Beweis des Kroneckerschen Satzes vom Fundamentalsystem der algebraisch-ganzen Größen (Volle Invariantensysteme, \S~2; Math. Ann. 42) läßt sich ferner zeigen, daß alle \emph{regulären Systeme aus Polynomen} --- d. h. alle Systeme, die sich auf fundamentalpunktlose abbilden lassen --- eine Integritätsbasis besitzen (\S~12), während sich leicht nichtreguläre Systeme ohne Integritätsbasis angeben lassen. Als einfaches Beispiel zu dieser Tatsache sei der Satz erwähnt: \glqq{}In jedem beliebigen System von unendlich vielen Polynomen \emph{einer} Unbestimmten existiert eine endliche Anzahl dieser Polynome derart, daß jedes Polynom des Systems sich als ganze rationale Verbindung dieser endlichen Anzahl darstellen läßt.\grqq{} Weitere Beispiele finden sich in \S~13.

Die letzten Paragraphen (\S\S~14 und 15) bringen endlich eine Verschärfung der Basissätze in bezug auf Ganzzahligkeit.

Ein wesentliches Hilfsmittel der Untersuchung bietet das \emph{Übertragungsprinzip} des \S~3, wonach es genügt, alle hier aufgeworfenen Basisfragen bei solchen Systemen zu betrachten, bei denen die Zahl der \protect\Example{105}Unbestimmten mit der Zahl der \protect\Example{3}algebraisch unabhängigen Funktionen des Systems übereinstimmt.

Den Anstoß zu der vorliegenden Arbeit gaben Gespräche mit Herrn E. Fischer, insbesondere eine Frage des letzteren nach der Minimalbasis der Lagrangeschen Gattungsbereiche. Die diesbezüglichen Untersuchungen, die auf die Konstruktion von Gleichungen mit vorgeschriebener Gruppe führten (vgl. die zitierte Mitteilung über \glqq{}Rationale Funktionenkörper\grqq{}, Teil 2), sind einer weiteren Veröffentlichung vorbehalten.

Die wesentliche Erweiterung der jetzigen Arbeit gegenüber der ursprünglichen \NFolio{6}{163}Mitteilung liegt darin, daß die dort nur für Körper oder spezielle Integritätsbereiche ausgesprochenen Basissätze auf beliebige Systeme übertragen sind. Diese Übertragung gelingt auf einfache Art vermöge des Begriffs des \emph{kleinsten enthaltenden Körpers eines beliebigen Systems} als Verallgemeinerung des Quotientenkörpers eines Integritätsbereichs (\S~7). Ich wurde zur Bildung dieses Begriffs dadurch veranlaßt, daß Herr K. Hentzelt nach Kenntnis der Rationalbasis der Körper auf dem Umweg über die Hilbertsche Modulbasis die Existenz der Rationalbasis für beliebige Systeme beweisen konnte. Auch zu dem Satz über die Integritätsbasis der regulären Systeme führte mich die Bemerkung von K. Hentzelt, daß die von mir auf Integritätsbereiche angewandten Schlüsse für beliebige Systeme, die denselben Voraussetzungen unterliegen, gültig seien; und ebenso verdanke ich noch vereinzelte kleinere Bemerkungen Herrn Hentzelt.

Schließlich sei erwähnt, daß im Fall \emph{einer} Unbestimmten Rationalbasis und Minimalbasis der Körper bei E. Steinitz in seiner \glqq{}Algebraischen Theorie der Körper\grqq{}, \S~24 (Crelles Journ. 137) sich finden; und zwar ist dort der Koeffizientenbereich als Körper im allgemeinsten Sinn angenommen. Die Frage, wie weit bei diesen allgemeineren Voraussetzungen die hier gegebenen Sätze erhalten bleiben, ist im folgenden nicht berührt; die Beweise verlangen jedenfalls eine Modifikation, da z. B. schon die Hilfsmittel aus der Theorie der Funktionaldeterminanten bei Körpern von der Charakteristik $p$ versagen.

\section*{\S~1. Körper $\Kfield_{n\rho}$ und Systeme $\Ssys_{n\rho}$.}

Es handelt sich im folgenden um die Untersuchung von \emph{Systemen} rationaler Funktionen von $n$ Unbestimmten, speziell um Körper rationaler Funktionen.

Unter $f(x_1\cdots x_n)$, $g(x_1\cdots x_n)$, \ldots\ oder abkürzend $f(x)$, $g(x)$, \ldots\ sind daher stets \emph{rationale} Funktionen von $x_1\cdots x_n$ zu verstehen; diese sind in \emph{reduzierter Darstellung} --- d. h. Zähler und Nenner teilerfremd --- vorausgesetzt. \protect\Example{33}\emph{Ganze} rationale Funktionen (Polynome) sollen mit großen Buchstaben, $F(x)$, $G(x)$, \ldots\ bezeichnet werden. Der \emph{Koeffizientenbereich} $\Omega$ ist als irgendein Zahlkörper vorausgesetzt, kann also insbesondere auch alle komplexen Zahlen umfassen; $\Omega$ kann auch noch eine endliche Anzahl von Parametern enthalten.

Die Größen ans\Sic{40} $\Omega$, \NFolio{6}{164}also alle Funktionen nullten Grades, sind stets mit zum System gehörig gerechnet.

Nach diesen Festsetzungen läßt sich der \emph{Körper aus rationalen Funktionen} --- der rationale Funktionenkörper --- abstrakt definieren.

\emph{Definition I: Ein System rationaler Funktionen heißt \protect\Example{62}Körper, wenn es die Bedingungen erfüllt:}
\begin{enumerate}
\item \emph{Es enthält neben $f(x)$ und für jede Größe $c$ aus $\Omega$ auch $c\cdot f(x)$.}
\item \emph{Es enthält neben $f(x)$ und $g(x)$ stets auch $f(x)+g(x)$, $f(x)\cdot g(x)$ und --- für $g(x)\ne0$ --- den Quotienten $f(x):g(x)$.}\srcfn{*)}{Dabei können $f(x)$ und $g(x)$ auch nullten Grades, d.\Sic{41} Größen aus $\Omega$ sein.}
\end{enumerate}
Spezielle Körper sind diejenigen, die durch Adjunktion einer \emph{endlichen} Anzahl rationaler Funktionen
\[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\]
zu $\Omega$ entstehen; sie sollen mit
\[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{oder}\quad
  \Omega(f_1\cdots f_k)
\]
bezeichnet werden.\srcfn{**)}{Daß mit diesen \glqq{}speziellen Körpern\grqq{} schon die Gesamtheit aller erschöpft ist, ergibt sich in \S~4.} Unter diesen speziellen Körpern sei noch der durch Adjunktion von $x_1\cdots x_n$ zu $\Omega$ entstehende Körper
\[
  \Omega(x_1\cdots x_n)
\]
erwähnt, der identisch ist mit der \emph{Gesamtheit} der rationalen Funktionen von $x_1\cdots x_n$, mit Koeffizienten aus $\Omega$.

Wir führen noch (nach E. Steinitz) den Begriff des \emph{Zwischenkörpers} ein:
\begin{quote}
\glqq{}Ein Körper $\Mfield$ liegt \emph{zwischen} $\mathfrak{L}_1$ und $\mathfrak{L}_2$, wenn er $\mathfrak{L}_1$ enthält und in $\mathfrak{L}_2$ enthalten ist\grqq{};
\end{quote}
dann läßt die Definition I auch die Fassung zu:

Der Körper rationaler Funktionen von $n$ Unbestimmten ist ein Zwischenkörper von $\Omega$ und $\Omega(x_1\cdots x_n)$, der in \emph{mindestens einer} Funktion die $n$ Unbestimmten wirklich enthält.

Neben der Zahl der Unbestimmten ergibt sich für Systeme rationaler Funktionen eine weitere charakteristische Zahl, die Zahl der algebraisch unabhängigen Funktionen oder der \emph{algebraische Rang} durch die

\emph{Definition II: Ein System rationaler Funktionen hat den algebraischen Rang $\rho$, wenn sich $\rho$ Funktionen des Systems angeben lassen, die algebraisch unabhängig sind; wenn aber je $(\rho+1)$ Funktionen des Systems algebraisch abhängig sind.}\srcfn{***)}{$\rho$ Funktionen $f_1(x)\cdots f_\rho(x)$ heißen algebraisch unabhängig, wenn aus \emph{jeder} Relation
\[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad\text{identisch in }x_1\cdots x_n
\]
folgt:
\[
F(\lambda_1\cdots \lambda_\rho)=0\quad\text{identisch in }\lambda_1\cdots \lambda_\rho.
\]
Im entgegengesetzten Fall heißen sie algebraisch abhängig.}

Systeme von (endlich oder unendlich vielen) rationalen Funktionen von $n$ Unbestimmten und \NFolio{6}{165}vom algebraischen Rang $\rho$ sollen durch Doppelindex
\[
  \Ssys_{n\rho}
\]
bezeichnet werden. Speziell ist unter
\[
  \Kfield_{n\rho}
\]
ein Körper von $n$ Unbestimmten und vom algebraischen Rang $\rho$ zu verstehen. Es gilt die Ungleichung:
\[
  1\leq \rho\leq n.
\]

Wir geben noch einige Beispiele von Körpern $\Kfield_{nn}$ und $\Kfield_{n\rho}$:

1. Körper $\Kfield_{nn}$ sind die \emph{Lagrangeschen Gattungsbereiche}, die sich definieren lassen als
\begin{quote}
\glqq{}die Gesamtheit der rationalen (und ganzen rationalen) Funktionen von $x_1\cdots x_n$, die die Permutationen einer Permutationsgruppe $G$ von $x_1\cdots x_n$ gestatten.\grqq{}
\end{quote}
Sie enthalten stets den Körper der symmetrischen Funktionen, also auch die $n$ algebraisch unabhängigen symmetrischen Elementarfunktionen.

2. Körper $\Kfield_{n\rho}$ sind die projektiven \emph{Invariantenkörper}, die gebildet sind aus der Gesamtheit der rationalen (und ganzen rationalen) Invarianten einer oder mehrerer Grundformen.\srcfn{*)}{Es ist zweckmäßig, nur Transformationen von der Determinante $1$ zu betrachten; dann gestattet jede rationale Verbindung von beliebig vielen Invarianten wieder die Transformation, und man erhält in der Tat einen Körper. Die homogenen, isobaren Invarianten für sich allein genommen bilden keinen Körper, wohl aber ein System $\Ssys_{n\rho}$.} Es ist $\rho<n$, da die Anzahl der algebraisch unabhängigen Invarianten stets kleiner ist als die Anzahl der Koeffizienten.

Entsprechendes gilt für die Invariantenkörper gegenüber Untergruppen der projektiven Gruppe.

\section*{\S~2. Hilfssatz über algebraisch abhängige Funktionen.}

Durch den Hilfssatz dieses Paragraphen wird sich in \S~3 \emph{der algebraische Rang} eines Systems als die eigentlich charakteristische Zahl ergeben. Der Hilfssatz zeigt nämlich, daß durch \emph{solche sukzessive} zahlenmäßige Spezialisierung einiger Unbestimmten, durch welche $\rho$ algebraisch unabhängige Funktionen algebraisch unabhängig bleiben, eine beliebige von diesen $\rho$ Funktionen algebraisch abhängige Funktion weder identisch verschwinden noch unbestimmt werden kann.

Sei also das System
\[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\]
vom algebraischen Rang $\rho$ --- wo $\rho<n$ --- und $h(x)$ eine von den Funktionen (1) \NFolio{6}{166}algebraisch abhängige rationale Funktion. Nach bekannten Sätzen ist der Rang der Funktionalmatrix von (1) gleich $\rho$. Die Unbestimmten seien daher etwa so bezeichnet, daß
\[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\]
wobei $G(x)$ bekanntlich den gemeinsamen Nenner der Funktionen (1) bedeutet.

\emph{Die Zahl $a$ sei nun so gewählt, daß das Produkt $G(x)\cdot\Gamma(x)$ nicht durch $(x_i-a)$ teilbar}, unter $i$ eine der Zahlen $\rho+1,\rho+2,\ldots,n$ verstanden. Es kann also für $x_i=a$ der gemeinsame Nenner der Funktionen (1) nicht verschwinden, und die $\rho$ Funktionen
\[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\]
sind ebenfalls algebraisch unabhängig. Der algebraische Rang des Systems (1) bleibt, wie wir sagen wollen, durch die Substitution $x_i=a$ erhalten.

Die irreduzible Gleichung, der $h(x)$ in bezug auf die Funktionen (1) genügt, sei gegeben durch
\[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\]
wobei $A_0(g_1\cdots g_\rho)$ und $A_\tau(g_1\cdots g_\rho)$ nicht identisch verschwinden. Um daraus zu einer Identität zwischen Polynomen zu gelangen, setzen wir:
\[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x),
\end{array}
\]
und bemerken, daß --- wegen der vorausgesetzten reduzierten Darstellung von $h(x)$ --- $H_1(x)$ und $H_2(x)$ teilerfremd sind. Vermöge (5) geht (4) über in:
\[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\]
wo die $B_k$ homogene Formen von $G,G_i$ sind und mindestens einer der nichtnegativen Exponenten $\sigma_k$ gleich Null sein muß.

Angenommen nun, $H_1(x)$ wäre durch $(x_i-a)$ teilbar, so wäre nach (6) auch
\[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\]
durch $(x_i-a)$ teilbar. Das ist nach Voraussetzung für $G(x)$ ausgeschlossen; aus der Teilbarkeit von $B_\tau$ würde also auch die Teilbarkeit von
\[
  A_\tau=B_\tau:G^\lambda
\]
folgen und es bestände zwischen den Funktionen (3) die Beziehung $A_\tau=0$, entgegen der vorausgesetzten algebraischen Unabhängigkeit.
Schließlich kann auch $H_2(x)$, als teilerfremd zu $H_1(x)$, \NFolio{6}{167}nicht durch $(x_i-a)$ teilbar sein\srcfn{*)}{Dieser letzte, auf der reduzierten Darstellung beruhende Schluß wäre nicht mehr möglich bei einer Substitution: $x_i=a$, $x_k=b$ unter Wahrung der übrigen Voraussetzungen. Es könnten dann $H_1(x)$ und $H_2(x)$ \emph{gleichzeitig} verschwinden, der Quotient würde durch die Substitution unbestimmt $=\frac00$; wie z. B.
\[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\]
bei der Substitution $x_3=0$, $x_4=0$.}; und die Annahme, daß $H_1(x)$ durch $(x_i-a)$ teilbar, führt also zu einem Widerspruch. Ebenso zeigt man, daß auch $H_2(x)$ nicht durch $(x_i-a)$ teilbar sein kann. Die Funktion $[h(x)]_{x_i=a}=k(x)$ kann also weder identisch verschwinden, noch unbestimmt werden.

Auf das System (3) und die Funktion $k(x)$, die wieder in reduzierter Darstellung vorausgesetzt wird, läßt sich der obige Schluß wieder anwenden, und die Fortsetzung des Verfahrens führt schließlich zu dem

\emph{Hilfssatz: Die beiden Systeme}
\[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\]
\emph{seien je vom algebraischen Rang $\rho$ --- wo $\rho<n$ --- und es sei etwa}
\[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\]
\emph{Die Zahlen}
\[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\]
\emph{seien so gewählt, daß durch die Substitution}
\[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\]
\emph{das Produkt $G(x)\cdot\Gamma(x)$ nicht verschwindet --- d. h. daß der algebraische Rang des Systems (1) erhalten bleibt. In den sukzessiven Substitutionen}
\[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\]
\emph{seien die Funktionen $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$ je in reduzierte Darstellung gebracht. Unter diesen Voraussetzungen kann in der Funktion $h^*(x_1\cdots x_\rho)$ weder Zähler noch Nenner identisch verschwinden, und die Funktion kann auch nicht $\frac00$ werden.}\srcfn{**)}{Die \emph{sukzessive} Substitution gibt z. B. in der Funktion $h(x)$ der vorigen Anmerkung:
\[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\]}

\section*{\S~3. Ein-eindeutige Abbildung von Systemen $\Ssys_{n\rho}$ auf Systeme $\Ssys^*_{\rho\rho}$.}

Aus dem Hilfssatz \NFolio{6}{168}werden wir unmittelbar eine Abbildung der Systeme $\Ssys_{n\rho}$ auf Systeme $\Ssys^*_{\rho\rho}$ erhalten dadurch, daß einige der Unbestimmten durch Zahlen ersetzt werden; der algebraische Rang $\rho$ ergibt sich so als eigentlich charakteristische Zahl.

Da $\Ssys_{n\rho}$ vom algebraischen Rang $\rho$, existieren $\rho$ Funktionen aus $\Ssys_{n\rho}$
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& g_1(x)\cdots g_\rho(x),
\end{array}
\]
die algebraisch-unabhängig sind. Bedeutet ferner $f(x)$ eine beliebige Funktion aus $\Ssys_{n\rho}$, so hat das System
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1(x)\cdots g_\rho(x),\ f(x)
\end{array}
\]
ebenfalls den algebraischen Rang $\rho$; und die Systeme (1) und (2) erfüllen die Bedingungen des Hilfssatzes.\srcfn{*)}{Wenn nötig, sind die Unbestimmten umzunumerieren.}

Bestimmt man daher die Zahlen
\[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\]
nach dem Hilfssatz derart, daß der algebraische Rang $\rho$ des Systems (1) durch die Substitution erhalten bleibt --- was auf beliebig viele Arten möglich --- so kann in der durch
\[
\begin{array}{c}
[f(x)]_{(x_n=a_n)}=f^{(n-1)}(x);\quad
[f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x);\\[0.25em]
[f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}=f^*(x_1\cdots x_\rho)
\end{array}
\]
definierten Funktion
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& f^*(x_1\cdots x_\rho)
\end{array}
\]
\emph{weder Zähler noch Nenner identisch verschwinden}.

Es durchlaufe nun $f(x)$ \emph{alle} (endlich oder unendlich vielen) \emph{Funktionen aus} $\Ssys_{n\rho}$. Wir betrachten das aus der \emph{Gesamtheit aller Funktionen} (3) bestehende System, das folgende Eigenschaften hat:

1. Es hat den \emph{algebraischen Rang} $\rho$; denn es enthält die aus (1) entstehenden Funktionen
\[
g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\]
die wegen der Wahl von $a_n,a_{n-1},\ldots,a_{\rho+1}$ algebraisch-unabhängig sind. Das System soll deshalb mit
\[
\Ssys^*_{\rho\rho}
\]
bezeichnet werden.\srcfn{**)}{Unter $f^*(x)$, $g^*(x)$, \ldots sollen entsprechend durchweg Abbildungsfunktionen, also Funktionen von $x_1\cdots x_\rho$ zu verstehen sein.}

2. Die Zuordnung der Funktionen $f(x)$ und $f^*(x)$ ist ausnahmslos ein-eindeutig.

Denn gehören $f_1(x)$ und $f_2(x)$ zu $\Ssys_{n\rho}$, so ist auch die Differenz
\[
d(x)=f_1(x)-f_2(x)
\]
algebraisch-abhängig von dem System (1); es gilt ferner:
\[
d^*(x)=f_1^*(x)-f_2^*(x).
\]
Da $d(x)$ zusammen mit System (1) die Bedingungen des Hilfssatzes erfüllt, so folgt aus
\[
d(x)\ne0
\]
notwendig:
\[
d^*(x)\ne0;
\]
d. h. verschiedenen Funktionen aus $\Ssys_{n\rho}$ entsprechen verschiedene Funktionen aus $\Ssys^*_{\rho\rho}$.

3. Aus jeder Relation zwischen Funktionen aus $\Ssys^*_{\rho\rho}$:
\[
F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
\quad\text{identisch in }x_1\cdots x_\rho
\]
folgt für die eindeutig entsprechenden Funktionen aus $\Ssys_{n\rho}$:
\[
F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
\quad\text{identisch in }x_1\cdots x_n.
\]
\NFolio{6}{169}Denn mit $f_1(x),f_2(x),\ldots,f_k(x)$ ist auch jede rationale Verbindung dieser Funktionen algebraisch-abhängig von dem System (1).

Es folgt ferner aus
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& h(x)=F\bigl(f_1(x)\cdots f_k(x)\bigr):\\
& h^*(x)=F\bigl(f_1^*(x)\cdots f_k^*(x)\bigr).
\end{array}
\]
Nach dem Hilfssatz folgt also aus:
\[
h(x)\ne0\quad\text{auch}\quad h^*(x)\ne0;
\]
q. e. d.

Zusammenfassend erhalten wir den

\emph{Satz I: Jedem System $\Ssys_{n\rho}$ von (endlich oder unendlich vielen) rationalen Funktionen läßt sich --- auf beliebig viele Arten --- ein-eindeutig ein System $\Ssys^*_{\rho\rho}$ zuordnen derart, daß alle zwischen Funktionen aus $\Ssys^*_{\rho\rho}$ bestehenden Relationen auch in $\Ssys_{n\rho}$ erhalten bleiben und umgekehrt. Einem Körper $\Kfield_{n\rho}$ entspricht dabei nach (4) speziell wieder ein Körper $\Kfield^*_{\rho\rho}$.}

Aus Satz I ziehen wir noch die alle weiteren Beweise vereinfachende Folgerung: \emph{Eigenschaften von Systemen $\Ssys_{n\rho}$, die charakterisiert sind durch endlich oder unendlich viele Relationen zwischen Funktionen des Systems, gelten für die Systeme $\Ssys_{n\rho}$, sobald sie für ein Abbildungssystem $\Ssys^*_{\rho\rho}$ gelten.}

Wir bezeichnen diese Folgerung kurz als \glqq{}\emph{Übertragungsprinzip}\grqq{}.

Das einfachste Beispiel dieser Abbildung bildet die Theorie der algebraischen \NFolio{6}{170}Invarianten. In der Tat kann man stets durch lineare Transformation einige Koeffizienten der Grundform derart zahlenmäßig festlegen, daß \emph{alle} für die spezielle Form geltenden Relationen auch allgemein erhalten bleiben.

\section*{\S~4. Rationalbasis der Körper $\Kfield_{n\rho}$.}

In den folgenden, um Basisbegriffe sich gruppierenden Untersuchungen machen wir durchweg von dem \glqq{}Übertragungsprinzip\grqq{} des \S~3 Gebrauch. Wir beweisen die Existenz der Basis vorerst für Körper, geben aber die Definitionen allgemein:

\emph{Definition III: Eine endliche Anzahl von Funktionen aus $\Ssys_{n\rho}$ heißt Rationalbasis, wenn jede Funktion aus $\Ssys_{n\rho}$ sich als rationale Verbindung dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus $\Omega$.}

Die Rationalbasis muß $\rho$ algebraisch-unabhängige Funktionen enthalten, da der algebraische Rang eines aus einer Rationalbasis abgeleiteten Systems gleich ist dem algebraischen Rang der Rationalbasis.

Wir zeigen zuerst, daß der Existenzbeweis der Rationalbasis das \emph{Übertragungsprinzip} zuläßt. Die Definition III läßt nämlich die Fassung zu:

Die Funktionen aus $\Ssys_{n\rho}$
\[
g_1(x),\ g_2(x),\ldots,g_k(x)
\]
bilden dann und nur dann eine Rationalbasis, wenn die unendlich vielen Relationen erfüllt sind:
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& f(x)=\gamma\bigl(g_1(x)\cdots g_k(x)\bigr),
\end{array}
\]
wo $f(x)$ alle Funktionen aus $\Ssys_{n\rho}$ durchläuft und $\gamma$ eine --- mit $f$ sich ändernde --- rationale Funktion von $k$ Argumenten bedeutet.

Ist daher in dem Abbildungssystem $\Ssys^*_{\rho\rho}$ eine Rationalbasis gegeben durch
\[
g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\]
was die Relationen
\[
f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr)
\]
zur Folge hat, so sind nach Satz I für $\Ssys_{n\rho}$ die Relationen (1) erfüllt; d. h. das \emph{Übertragungsprinzip für die Rationalbasis} lautet:

Aus der Existenz der Rationalbasis für ein Abbildungssystem $\Ssys^*_{\rho\rho}$ folgt die Rationalbasis für das ursprüngliche System $\Ssys_{n\rho}$.\srcfn{*)}{Entsprechend formuliert sich das Übertragungsprinzip für jede hier behandelte Basisfrage.}

Um die Existenz der Rationalbasis aller \emph{Körper} $\Kfield_{n\rho}$ zu beweisen, können wir uns also auf Körper $\Kfield^*_{\rho\rho}$ beschränken; hier führt eine direkte Verallgemeinerung einer von E. Steinitz angewandten Schlußweise zum Ziel.\srcfn{*)}{E. Steinitz, Algebraische Theorie der Körper, \S~24, Crelles Journ. 137 (1909).}

Es sei
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& g_1^*(x_1\cdots x_\rho),\ldots,g_\rho^*(x_1\cdots x_\rho)
\end{array}
\]
ein System von $\rho$ \NFolio{6}{171}algebraisch unabhängigen Funktionen aus $\Kfield^*_{\rho\rho}$. Durch Elimination von $x_1\cdots x_\rho$ ergeben sich $\rho$ Relationen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& F_1\bigl(g_1^*(x)\cdots g_\rho^*(x),x_1\bigr)=0,\ldots,
F_\rho\bigl(g_1^*(x)\cdots g_\rho^*(x),x_\rho\bigr)=0,
\end{array}
\]
wobei in jeder Relation $F_i=0$ die Unbestimmte $x_i$ wirklich auftritt, da sonst entgegen der Annahme eine algebraische Abhängigkeit zwischen den Funktionen (2) statt hätte. Die Relationen (3) sagen aus, daß
\[
x_1,x_2,\ldots,x_\rho
\]
\emph{algebraische} Elemente in bezug auf
\[
\Omega\bigl(g_1^*(x)\cdots g_\rho^*(x)\bigr)
\]
sind; der durch die Adjunktion von $x_1\cdots x_\rho$ entstehende Körper:
\[
\Omega\bigl(g_1^*\cdots g_\rho^*;\ x_1\cdots x_\rho\bigr)=\Omega(x_1\cdots x_\rho)
\]
ist also (endlicher) algebraischer Körper über $\Omega(g_1^*\cdots g_\rho^*)$. Nach einem bekannten Satze\srcfn{**)}{Vgl. etwa Weber, Lehrbuch d. Algebra I, \S~144 (1. Aufl.) oder \S~55 (kleine Ausgabe).} ist $\Kfield^*_{\rho\rho}$ als Zwischenkörper von $\Omega(g_1^*\cdots g_\rho^*)$ und $\Omega(x_1\cdots x_\rho)$ selbst algebraischer Körper über $\Omega(g_1^*\cdots g_\rho^*)$, während $\Omega(x_1\cdots x_\rho)$ algebraischer Körper über $\Kfield^*_{\rho\rho}$ ist. $\Kfield^*_{\rho\rho}$ entsteht also aus $\Omega(g_1^*\cdots g_\rho^*)$ durch Adjunktion einer \emph{endlichen} Anzahl von Elementen aus $\Kfield^*_{\rho\rho}$, oder auch durch Adjunktion \emph{einer} geeignet gewählten Funktion; d. h. es gilt
\[
\Kfield^*_{\rho\rho}
=\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
=\Omega(g_1^*\cdots g_\rho^*g_0^*).
\]

Nach dem Übertragungsprinzip haben wir somit

\emph{Satz II: Jeder Körper $\Kfield_{n\rho}$ besitzt eine Rationalbasis vom algebraischen Rang $\rho$; die Rationalbasis läßt sich speziell so wählen, daß sie höchstens $\rho+1$ Funktionen enthält.}

Es sei ein beliebiges System von $\rho$ algebraisch unabhängigen Funktionen aus $\Kfield_{n\rho}$ gegeben durch $h_1(x)\cdots h_\rho(x)$, das sich nach der obigen Methode zu einer Rationalbasis:
\[
h_1(x)\cdots h_\rho(x);\ h_{\rho+1}(x)\cdots h_\sigma(x)
\]
erweitern läßt. Nach der Definitionseigenschaft existieren Relationen:
\[
\begin{array}{ll}
h_i(x)=\chi_i\bigl(g_1(x)\cdots g_k(x)\bigr)&(i=1,2,\ldots,\sigma),\\
g_j(x)=\psi_j\bigl(h_1(x)\cdots h_\sigma(x)\bigr)&(j=1,2,\ldots,k),
\end{array}
\]
wobei $\chi_i$, $\psi_j$ rationale Funktionen ihrer Argumente bedeuten; d. h.:

Aus einer beliebigen Rationalbasis ergibt sich jede weitere durch birationale Transformation; und

Ist
\[
h_1(x)\cdots h_\rho(x)
\]
ein beliebiges System von $\rho$ algebraisch unabhängigen Funktionen aus $\Kfield_{n\rho}$, so ist $\Kfield_{n\rho}$ (endlicher) algebraischer Körper über
\[
\Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\]

\section*{\S~5. Involutionsform und Involutionsbasis der Körper $\Kfield_{n\rho}$.}

Während jede in \S~4 konstruierte Rationalbasis den Nachteil hatte, von den willkürlich \NFolio{6}{172}gewählten Ausgangsfunktionen abhängig zu sein, zeigen wir jetzt die Existenz einer \emph{durch den Körper eindeutig bestimmten Rationalbasis}.

Nach \S~4 ist $\Omega(x_1\cdots x_\rho)$ algebraischer Körper --- etwa vom Grade $i$ --- über $\Kfield^*_{\rho\rho}$ und entsteht wegen
\[
\Kfield^*_{\rho\rho}(x_1\cdots x_\rho)=\Omega(x_1\cdots x_\rho)
\]
durch Adjunktion der in bezug auf $\Kfield^*_{\rho\rho}$ algebraischen Elemente $x_1\cdots x_\rho$. Wir betrachten daher die in bezug auf $\Kfield^*_{\rho\rho}$ irreduzible ganze Funktion $\Phi^*(z,u)$ mit der Nullstelle
\[
z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x),
\]
die vom $i^{\text{ten}}$ Grade in $z$ ist. $\Phi^*(z,u)$ ist ferner als Produkt der mit $[z-u(x)]$ konjugierten Größen eine \emph{homogene Form $i^{\text{ter}}$ Dimension} in $z,u_1\cdots u_\rho$; enthält also als Koeffizient von $z^i$ eine von $u$ freie Funktion aus $\Kfield^*_{\rho\rho}$. Machen wir diesen höchsten Koeffizienten durch Division zu $1$, so ist die irreduzible Funktion $\Phi^*(z,u)$ eindeutig bestimmt. Diese so definierte \emph{homogene Form}
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle \Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\]
soll als \emph{Involutionsform}\srcfn{*)}{Der Grund für die Bezeichnung ergibt sich am Schluß des Paragraphen; $\sum'$ bedeutet, daß die Summation über alle Glieder mit Ausnahme von $z^i$ zu erstrecken ist.} von $\Kfield^*_{\rho\rho}$ bezeichnet werden; aus (1) ergibt sich
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \Phi(z,u)=z^i+\sum{}'g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
& \displaystyle\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{array}
\]
als eine \emph{Involutionsform} von $\Kfield_{n\rho}$.

Die Koeffizienten der Involutionsform $\Phi^*(z,u)$ werden sich als Rationalbasis von $\Kfield^*_{\rho\rho}$ ergeben; d. h. es besteht die Beziehung
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\bigr)=\Kfield^*_{\rho\rho}\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\end{array}
\]
Zum Beweise bemerken wir, daß $\Phi^*(z,u)$ \NFolio{6}{173}Koeffizienten aus $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ besitzt und wegen der Irreduzibilität in bezug auf $\Kfield^*_{\rho\rho}$ um so mehr irreduzibel in bezug auf diesen Teilkörper ist. $\Phi^*(z,u)$ stellt also die irreduzible Gleichung von $u(x)$ in bezug auf $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ dar. Daraus folgt, daß $\Omega(x_1\cdots x_\rho)$ algebraischer Körper --- vom Grade $i$ --- über $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ ist. Da $\Kfield^*_{\rho\rho}$ zwischen $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ und $\Omega(x_1\cdots x_\rho)$ liegt, folgt bekanntlich aus der Identität der Grade die Identität der Körper, also die Beziehung (3). Nach dem Übertragungsprinzip ergeben entsprechend die Koeffizienten von $\Phi(z,u)$ eine Rationalbasis von $\Kfield_{n\rho}$; d. h. wir haben den

\emph{Satz III: Die Koeffizienten der Involutionsform bilden eine durch den Körper bestimmte Rationalbasis, die Involutionsbasis; für Körper $\Kfield_{\rho\rho}$ ist diese Basis eindeutig bestimmt.}\srcfn{*)}{Für Körper $\Kfield_{n\rho}$ kann die Involutionsform von der Abbildung abhängig sein; Eindeutigkeit läßt sich durch Abbildung mit unbestimmten Koeffizienten erzielen.}

Wir geben noch eine \emph{irrationale Deutung} dieser Tatsache, die den Zusammenhang mit der \emph{geometrischen Theorie der Involution} herstellt.

Die Zerlegung von $\Phi^*(z,u)$ in Linearfaktoren sei in einem Erweiterungskörper gegeben durch:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \Phi^*(z,u)=(z-u_1x_1-\cdots-u_\rho x_\rho)(z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\[0.25em]
& \qquad\qquad\quad (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{array}
\]
Der Vergleich mit (1) zeigt, daß die Funktionen
\[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1\cdots x_\rho)\qquad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
identisch sind mit den symmetrischen Elementarfunktionen der Größenreihen:
\[
\begin{array}{@{}l@{\quad}cccc@{}}
(5)&x_1&x_2&\cdots&x_\rho\\
&x_1^{(1)}&x_2^{(1)}&\cdots&x_\rho^{(1)}\\
&\vdots&&&\\
&x_1^{(i-1)}&x_2^{(i-1)}&\cdots&x_\rho^{(i-1)}.
\end{array}
\]
Es ist also jede Funktion aus $\Kfield^*_{\rho\rho}$ als rationale Verbindung dieser Elementarfunktionen, symmetrisch in den Größenreihen (5), und umgekehrt gehört jede symmetrische Funktion der Größenreihen (5) zu $\Kfield^*_{\rho\rho}$.

Durchläuft somit
\[
f^*(x)=\frac{F^*(x)}{H^*(x)}
\]
\NFolio{6}{174}\emph{alle Funktionen} aus $\Kfield^*_{\rho\rho}$, so besteht das System von unendlich vielen Relationen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(6)&\displaystyle \frac{F^*(x)}{H^*(x)}=\frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=\frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})};
\end{array}
\]
oder zusammenfassend:
\[
F^*(x^{(k)})H^*(x^{(l)})-F^*(x^{(l)})H^*(x^{(k)})=0\qquad\Bigl(\genfrac{}{}{0pt}{}{k}{l}=0,1,\cdots,(i-1)\Bigr);
\]
wobei weder $F^*(x^{(k)})$, noch $H^*(x^{(k)})$ --- als konjugiert zu $F^*(x)$, $H^*(x)$ und formal symmetrisch --- identisch verschwinden.

Umgekehrt ergibt sich für jede Größenreihe $\xi$, die den unendlich vielen Relationen
\[
\begin{array}{@{}l@{\quad}c@{}}
(7)&F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,\qquad H^*(\xi)\ne0
\end{array}
\]
genügt, die Zugehörigkeit zu den Größenreihen (5).

Denn bedeutet $G^*(x)$ den gemeinsamen Nenner der Koeffizienten von $\Phi^*(z,u)$, so verschwindet nach Voraussetzung (7) die auch in $\xi$ ganze Funktion
\[
G^*(\xi)\cdot\Phi^*(z,u;\xi)
\]
nicht identisch --- d. h. die Koeffizienten von $\Phi^*(z,u;\xi)$ werden nicht unbestimmt --- und besitzt die Nullstelle
\[
z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho
\]
Wegen (7) hat daher auch $\Phi^*(z,u;x)$ die Nullstelle $z=u(\xi)$; d. h. $\xi$ gehört zu den Größenreihen (5). Entsprechendes gilt nach (6), wenn $\xi$ einem Gleichungssystem in bezug auf eine konjugierte Größenreihe genügt:
\[
F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;\qquad H(\xi)\Sic{42}\ne0,
\]
d. h.: die Größenreihen (5) sind definiert als die Lösungen $\xi$ des Gleichungssystems
\[
F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;\qquad H(\xi)\Sic{43}\ne0,
\]
wobei $\frac{F^*(x)}{H^*(x)}$ alle Funktionen aus $\Kfield^*_{\rho\rho}$ durchläuft; dabei läßt sich die Reihe $x$ auch durch irgendeine konjugierte Reihe ersetzen.

Geometrisch besagt das, indem man jede Reihe $x$ als Punkt deutet: Die Lösungen von (7) stellen in einem $\rho$ dimensionalen linearen Raum $\infty^\rho$ Gruppen von je $i$ Punkten dar derart, daß durch \emph{irgendeinen} Punkt der Gruppe die einzelne Gruppe eindeutig bestimmt ist. Ein solches System von Punktgruppen wird als \glqq{}\emph{Involution in einem linearen Raum}\grqq{} bezeichnet.\srcfn{*)}{Die ausgeschlossenen Lösungen von (7), für die $F^*(\xi)=0$, $H^*(\xi)=0$ wird, --- und ebenso die ausgeschlossenen Lösungen des Gleichungssystems, das der Involutionsbasis entspricht --- bezeichnet man als \emph{Fundamentalpunkte} der Involution, und zwar sind dabei auch die durch Homogenisierung sich ergebenden, \glqq{}im Unendlichen liegenden\grqq{}, mitzuzählen.}

Entsprechend ist durch einen Körper $\Kfield_{n\rho}$ \NFolio{6}{175}eine aus Kurven, Flächen usw. bestehende Involution in einem linearen Raum charakterisiert.

Da nach dem Obigen der Grad $i$ von $\Omega(x_1\cdots x_\rho)$ in bezug auf $\Kfield^*_{\rho\rho}$ gleich der Anzahl der Lösungssysteme von (7) mit der Nebenbedingung $H^*(\xi)\ne0$ ist --- die wir als Lösungssysteme von $\Kfield^*_{\rho\rho}$ bezeichnen können ---, so läßt der zum Existenzbeweis der Involutionsbasis benutzte Schluß auch die irrationale Fassung zu:

\glqq{}Ist $\Lsys^*$ ein Teiler von $\Kfield^*_{\rho\rho}$ und ist jedes Lösungssystem des Körpers $\Lsys^*$ auch Lösungssystem von $\Kfield^*_{\rho\rho}$, so sind $\Lsys^*$ und $\Kfield^*_{\rho\rho}$ identisch.\grqq{}

Das Entsprechende gilt nach dem Übertragungsprinzip für Teiler $\Lsys$ von $\Kfield_{n\rho}$.

\section*{\S~6. Minimalbasis der Körper $\Kfield_{n\rho}$.}

Dieser Paragraph bringt eine Übersicht über bekannte Sätze, aber in einer erweiterten Fassung, die durch das Übertragungsprinzip und die Existenz der Rationalbasis ermöglicht ist.

\emph{Definition IV: Eine Rationalbasis von $\Kfield_{n\rho}$ heißt Minimalbasis, wenn sie nur die Mindestzahl $\rho$ von Funktionen enthält, die dann algebraisch unabhängig sein müssen.}

Aus Sätzen von Lüroth, Castelnuovo und Enriques\srcfn{*)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875). --- G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). --- F. Enriques: Sopra una involuzione non razionale dello spazio, Rend. Acc. Linc., Vol. 21, 21. Jan. 1912.} ergeben sich die Tatsachen:

I. Jeder Körper $\Kfield_{n1}$ besitzt eine Minimalbasis, die bis auf lineargebrochene Transformation eindeutig bestimmte Lürothsche Funktion des Körpers.

II. Für Körper $\Kfield_{n2}$ existiert eine Minimalbasis stets dann und im allgemeinen nur dann, wenn mau\Sic{44} algebraische Erweiterung des Koeffizientenbereichs $\Omega$ zuläßt.

III. Für Körper $\Kfield_{n\rho}$ ($\rho\ge3$) existiert im allgemeinen keine Minimalbasis. Eine Charakterisierung der speziellen Körper $\Kfield_{n\rho}$ mit Minimalbasis ist noch nicht versucht.

Wir deuten kurz den von E. Steinitz\srcfn{**)}{A. a. O. \S~24.} gegebenen Beweis des Lürothschen Satzes für Körper $\Kfield^*_{11}$ an:

Sei $\Phi^*(z,u)$ die Involutionsform von $\Kfield^*_{11}$ und $\psi^*(x)$ irgendein die Unbestimmte $x$ wirklich enthaltender Koeffizient von $\Phi^*(z,u)$. Es zeigt sich, daß der Grad von $\Omega(x)$ in bezug auf $\Omega(\psi^*(x))$ gleich ist dem Grad von $\Omega(x)$ in bezug auf $\Kfield^*_{11}$, woraus \NFolio{6}{176}die Identität der Körper folgt. Sei ferner $\Omega(\chi^*(x))$ gleich $\Omega(\psi^*(x))$, so folgt wegen der gegenseitig rationalen Abhängigkeit von $\chi^*(x)$ und $\psi^*(x)$ die lineargebrochene Abhängigkeit der beiden Funktionen.

Nach dem Übertragungsprinzip läßt der Lürothsche Satz also auch die Fassung zu:

\emph{Die Minimalbasis der Körper $\Kfield_{n1}$ besteht aus irgendeiner Funktion der Involutionsbasis; und je zwei Funktionen der Involutionsbasis von $\Kfield_{n1}$ hängen linear gebrochen voneinander ab.}

Den Beweis der Tatsache II führt G. Castelnuovo mittels der geometrischen Theorie der Involution für Körper $\Kfield^*_{22}$, die aus einer Rationalbasis von drei Funktionen abgeleitet sind. Da das Übertragungsprinzip auch bei endlicher algebraischer Erweiterung des Koeffizientenbereichs $\Omega$ erhalten bleibt, ist wegen der Existenz der Rationalbasis der Beweis damit für alle Körper $\Kfield_{n2}$ erbracht.

Zu III ist zu bemerken, daß Enriques eine nichtrationale Involution im dreidimensionalen Raum konstruiert; d. h. einen Körper $\Kfield_{33}$, der keine Minimalbasis besitzt.

\section*{\S~7. Beliebiges System $\Ssys_{n\rho}$, lineare Schar $\Lsys_{n\rho}$ und Integritätsbereich $\Jdom_{n\rho}$ rationaler Funktionen. Existenz der Rationalbasis.}

Aus der Existenz der Rationalbasis der Körper $\Kfield_{n\rho}$ wird sich jetzt die Rationalbasis für beliebige Systeme rationaler und ganzer rationaler Funktionen ergeben. Wir ordnen diese Systeme so an, wie sie sukzessive durch die elementaren Operationen der Addition, Multiplikation und Division auseinander hervorgehen.

I. Es bezeichne, wie immer, $\Ssys_{n\rho}$ ein \emph{beliebiges System} rationaler (oder ganzer rationaler) Funktionen von $n$ Unbestimmten, vom algebraischen Rang $\rho$. Die Größen aus $\Omega$ sind mit zum System gehörig gerechnet.

II. Das System $\Lsys_{n\rho}$ heißt \emph{lineare Schar}, wenn es die Bedingungen erfüllt:

1. $\Lsys_{n\rho}$ enthält neben $f(x)$ stets auch $c\cdot f(x)$, wo $c$ eine beliebige Größe aus $\Omega$;

2. $\Lsys_{n\rho}$ enthält neben $f(x)$ und $g(x)$ stets auch $f(x)+g(x)$.

III. Die lineare Schar $\Jdom_{n\rho}$ heißt \emph{Integritätsbereich} unter der weiteren Bedingung:

3. $\Jdom_{n\rho}$ enthält neben $f(x)$ und $g(x)$ stets auch $f(x)\cdot g(x)$.

IV. Der Integritätsbereich $\Kfield_{n\rho}$ heißt \emph{Körper} unter der weiteren Bedingung:

4. $\Kfield_{n\rho}$ enthält neben $f(x)$ und $g(x)$ --- wo $g(x)\ne0$ --- stets auch den Quotienten $f(x):g(x)$.

Die Bedingungen 1 bis 4 sind die in \S~1 für den Körper angegebenen.\srcfn{*)}{$f(x)$ und $g(x)$ können auch nullten Grades, d. h. Größen aus $\Omega$ sein.}

Diese \NFolio{6}{177}Bereiche sollen nun sukzessive auseinander hergeleitet werden.

a) Ein beliebiges System $\Ssys_{n\rho}$ wird zu einer linearen Schar $\Lsys_{n\rho}$ erweitert durch die Forderung:

$\Lsys_{n\rho}$ enthält neben $\Ssys_{n\rho}$ \emph{alle Funktionen $h(x)$ und nur diese}, die sich linear mit Koeffizienten aus $\Omega$ durch eine \emph{endliche} Anzahl von Funktionen aus $\Ssys_{n\rho}$ darstellen lassen:
\[
h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\]
wobei $f_1(x)\cdots f_k(x)$ alle Funktionen aus $\Ssys_{n\rho}$, $c_1\cdots c_k$ alle Größen aus $\Omega$ durchlaufen.

Denn durch Hinzufügung rationaler Verbindungen von Funktionen des Systems bleibt der algebraische Rang eines Systems erhalten. $\Lsys_{n\rho}$ erfüllt die Bedingungen 1 und 2, ist also eine lineare Schar. Da ferner \emph{jede} lineare Schar, die $\Ssys_{n\rho}$ enthält, nach 1 und 2 auch $\Lsys_{n\rho}$ enthält, ist $\Lsys_{n\rho}$ \emph{die kleinste $\Ssys_{n\rho}$ enthaltende lineare Schar}.

b) Entsprechend entsteht aus einer linearen Schar $\Lsys_{n\rho}$ \emph{der kleinste enthaltende Integritätsbereich} $\Jdom_{n\rho}$ durch die Forderung:

$\Jdom_{n\rho}$ enthält neben $\Lsys_{n\rho}$ alle Funktionen $h(x)$ und nur diese, die sich als \emph{ganze rationale Verbindung} --- mit Koeffizienten aus $\Omega$ --- einer endlichen Anzahl von Funktionen aus $\Lsys_{n\rho}$, $f_1(x)\cdots f_k(x)$ darstellen lassen, wobei $f_1(x)\cdots f_k(x)$ alle Funktionen aus $\Lsys_{n\rho}$ durchlaufen.

c) Endlich entsteht aus einem Integritätsbereich $\Jdom_{n\rho}$ \emph{der kleinste enthaltende Körper} $\Kfield_{n\rho}$ durch die Forderung: $\Kfield_{n\rho}$ enthält neben $\Jdom_{n\rho}$ alle Funktionen $h(x)$ und nur diese, die sich als Quotienten zweier Funktionen aus $\Jdom_{n\rho}$ darstellen lassen.

Faßt man die drei Erweiterungen in einen Schritt zusammen, so kommt:

\emph{Jedes System $\Ssys_{n\rho}$ läßt sich zu einem kleinsten enthaltenden Körper $\Kfield_{n\rho}$ erweitern durch die Forderung:}

\emph{$\Kfield_{n\rho}$ enthält neben $\Ssys_{n\rho}$ alle Funktionen $h(x)$ und nur diese, die sich als rationale Verbindung --- mit Koeffizienten aus $\Omega$ --- einer endlichen Anzahl von Funktionen aus $\Ssys_{n\rho}$, $f_1(x)\cdots f_k(x)$ darstellen lassen, wobei $f_1(x)\cdots f_k(x)$ alle Funktionen aus $\Ssys_{n\rho}$ durchlaufen.}

Aus der letzteren Tatsache ergibt sich unmittelbar die Existenz der Rationalbasis \NFolio{6}{178}für beliebige Bereiche:

Es sei $\Kfield_{n\rho}$ der kleinste $\Ssys_{n\rho}$ enthaltende Körper und eine Rationalbasis von $\Kfield_{n\rho}$ gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)&h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\end{array}
\]
Nach der Definition von $\Kfield_{n\rho}$ existieren Relationen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)&h_1(x)=\gamma_1(g_1(x)\cdots g_\lambda(x));\quad\ldots;\quad h_\sigma(x)=\gamma_\sigma(g_\mu(x)\cdots g_\nu(x)),
\end{array}
\]
wobei $\gamma_1\cdots\gamma_\sigma$ rationale Funktionen ihrer Argumente sind, und
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)&g_1(x)\cdots g_\lambda(x),\ldots,g_\mu(x)\cdots g_\nu(x)
\end{array}
\]
sämtlich zu $\Ssys_{n\rho}$ gehören. Wegen der Relationen (2) stellt neben (1) auch (3) eine Rationalbasis von $\Kfield_{n\rho}$ dar; wegen der Zugehörigkeit der Funktionen (3) zu $\Ssys_{n\rho}$ ist diese zugleich Rationalbasis von $\Ssys_{n\rho}$; wir haben also

\emph{Satz IV: Ein beliebiges System $\Ssys_{n\rho}$ von rationalen (oder ganzen rationalen) Funktionen besitzt eine aus einer endlichen Anzahl von Funktionen des Systems bestehende Rationalbasis vom algebraischen Rang $\rho$.}

Es sei nun speziell $\Lsys_{n\rho}$ eine lineare Schar und
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&g_1(x)\cdots g_\rho(x),\ g_{\rho+1}(x)\cdots g_\nu(x)
\end{array}
\]
eine Rationalbasis von $\Lsys_{n\rho}$. Seien etwa
\[
g_1(x)\cdots g_\rho(x)
\]
algebraisch unabhängig. Setzt man dann
\[
g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\]
so lassen sich die $c_i$ so als Zahlen aus $\Omega$ wählen, daß
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)&g_1(x)\cdots g_\rho(x),\ g(x)
\end{array}
\]
eine Rationalbasis des kleinsten enthaltenden Körpers $\Kfield_{n\rho}$ wird. Da aber $\Lsys_{n\rho}$ eine lineare Schar, gehört $g(x)$ zu $\Lsys_{n\rho}$ und (5) stellt eine Rationalbasis von $\Lsys_{n\rho}$ dar; d. h.

\emph{Satz V: Die Rationalbasis jeder linearen Schar $\Lsys_{n\rho}$ von rationalen (oder ganzen rationalen) Funktionen, also insonderheit die Rationalbasis jedes Integritätsbereich\Sic{45} $\Jdom_{n\rho}$ und jeden Körpers $\Kfield_{n\rho}$ läßt sich speziell so wählen, daß sie höchstens $\rho+1$ Funktionen enthält (und mindestens $\rho$).}

Die in \S~4 für den Körper gefundene Anzahlbeschränkung der Funktionen der Rationalbasis beruht also auf der Eigenschaft des Körpers, eine lineare Schar zu sein; während die Beschränkung auf $\rho$ Funktionen im Falle der Existenz der Minimalbasis alle Voraussetzungen des Körpers benutzt.

Es sei noch bemerkt, daß nach \S~3 (4) alle charakteristischen Eigenschaften der Systeme und kleinsten enthaltenden Systeme bei der Abbildung erhalten bleiben.

\section*{\S~8. Involutionsbasis der Integritätsbereiche $\Jdom_{n\rho}$ aus Polynomen.}

In \NFolio{6}{179}den folgenden Paragraphen handelt es sich um Systeme $\Ssys_{n\rho}$, deren Elemente \emph{ganze rationale Funktionen (Polynome)} sind; zunächst um Integritätsbereiche $\Jdom_{n\rho}$ aus Polynomen. Für diese Bereiche $\Jdom_{n\rho}$ sollen vorerst Teilbarkeitsbegriffe festgelegt werden.

Es seien $F(x),G(x)$ zwei Polynome aus $\Jdom_{n\rho}$ und $L(x)$ ein gemeinsamer Teiler dieser Polynome, so daß man hat:
\[
F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\]
$L(x)$ heißt dann und nur dann \emph{gemeinsamer Teiler in $\Jdom_{n\rho}$}, wenn die drei Polynome $L(x),F_1(x),G_1(x)$ zu $\Jdom_{n\rho}$ gehören.

Zwei Polynome aus $\Jdom_{n\rho}$ heißen \emph{teilerfremd in $\Jdom_{n\rho}$}, wenn sie keinen \emph{gemeinsamen Teiler} in $\Jdom_{n\rho}$ besitzen.

Sei $\Kfield_{n\rho}$ der kleinste $\Jdom_{n\rho}$ enthaltende Körper. Dann ergibt sich aus der Definition für jede Funktion aus $\Kfield_{n\rho}$ eine Darstellung:
\[
f(x)=F_1(x):F_2(x),
\]
wobei $F_1(x),F_2(x)$ zu $\Jdom_{n\rho}$ gehören und in $\Jdom_{n\rho}$ teilerfremd sind. Entsprechend lassen sich mehrere Funktionen aus $\Kfield_{n\rho}$ auf gemeinsamen Nenner in $\Jdom_{n\rho}$ bringen:
\[
f_1(x)=\frac{F_1(x)}{F(x)}\cdots f_k(x)=\frac{F_k(x)}{F(x)}.
\]
$F(x)$ heißt dann und nur dann \emph{ein kleinster gemeinsamer Nenner in $\Jdom_{n\rho}$}, wenn die Polynome aus $\Jdom_{n\rho}$: $F(x),F_1(x),\ldots,F_k(x)$ \emph{teilerfremd} in $\Jdom_{n\rho}$ sind.

Eine solche Darstellung kann auf verschiedene Weise möglich sein, da in $\Jdom_{n\rho}$ im allgemeinen \emph{nicht} die Gesetze der eindeutigen Zerlegbarkeit in irreduzible Funktionen gelten.

Wir untersuchen jetzt die Bedeutung der Involutionsbasis von $\Kfield_{n\rho}$ für $\Jdom_{n\rho}$, indem wir die Begriffe der Involutionsform und Involutionsbasis auf Integritätsbereiche übertragen. Es sei
\[
\begin{gathered}
\Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\]
eine Involutionsform von $\Kfield_{n\rho}$ und $G(x)$ ein kleinster gemeinsamer Nenner in $\Jdom_{n\rho}$ der Koeffizienten von $\Phi(z,u)$. Durch Multiplikation mit $G(x)$ geht $\Phi(z,u)$ in eine Form $\Psi(z,u)$ über, deren Koeffizienten Polynome aus $\Jdom_{n\rho}$ und in $\Jdom_{n\rho}$ teilerfremd sind:
\[
\begin{gathered}
G(x)\cdot\Phi(z,u)=\Psi(z,u)=G(x)z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_o\Sic{46}=i).
\end{gathered}
\]

\emph{Jede Form $\Psi(z,u)$, die aus einer Involutionsform $\Phi(z,u)$ von $\Kfield_{n\rho}$ durch Multiplikation mit einem Polynom aus $\Jdom_{n\rho}$ hervorgeht derart, daß die Koeffizienten von $\Psi(z,u)$ Polynome aus $\Jdom_{n\rho}$ und in $\Jdom_{n\rho}$ teilerfremd sind, soll als eine Involutionsform von $\Jdom_{n\rho}$ und die Koeffizienten von $\Psi(z,u)$ sollen als eine zugehörige Involutionsbasis bezeichnet werden.}

Zunächst \NFolio{6}{180}ist aus der Bedeutung der Involutionsbasis von $\Kfield_{n\rho}$ klar, daß jede Involutionsbasis von $\Jdom_{n\rho}$ zugleich Rationalbasis ist. Zur weiteren Untersuchung betrachten wir einen Abbildungsbereich $\Jdom^*_{\rho\rho}$, für dessen kleinsten enthaltenden Körper $\Kfield^*_{\rho\rho}$ die irreduzible Gleichung mit der Nullstelle
\[
z=u_1x_1+\cdots+u_\rho x_\rho
\]
durch $\Phi^*(z,u)=0$ gegeben ist.

Nach \S~5 stellen die Koeffizienten von
\[
\begin{gathered}
\Phi^*(z,u)=z^i+\sum{}'g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\]
die symmetrischen Elementarfunktionen der in bezug auf $\Kfield^*_{\rho\rho}$ konjugierten \emph{Größenreihen}
\[
x,\ x^{(1)}\cdots x^{(i-1)}
\]
dar. Sei $F^*(x)$ ein beliebiges Polynom aus $\Kfield^*_{\rho\rho}$, so folgt wegen
\[
F^*(x)=\frac1i\left(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\right),
\]
daß $F^*(x)$ eine \emph{ganze} symmetrische Funktion dieser Größenreihen ist; und sich folglich als \emph{ganze} rationale Verbindung der symmetrischen Elementarfunktionen, d. h. der Funktionen
\[
g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
\]
ausdrücken läßt. Ist nun
\[
\begin{gathered}
G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)=G^*(x)z^i+
\sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}\\
(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{gathered}
\]
eine Involutionsform von $\Jdom^*_{\rho\rho}$, so wird demnach jedes Polynom aus $\Kfield^*_{\rho\rho}$, also insbesondere jedes Polynom aus $\Jdom^*_{\rho\rho}$, eine \emph{ganze} rationale Verbindung der Quotienten
\[
G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\]

Unter Berücksichtigung des Übertragungsprinzips ergibt sich so

\emph{Satz VI: Zu jedem Integritätsbereich aus Polynomen $\Jdom_{n\rho}$ existiert mindestens eine ausgezeichnete Rationalbasis, die Involutionsbasis derart, daß in der rationalen Darstellung aller Polynome aus $\Jdom_{n\rho}$ durch die Funktionen der Involutionsbasis nur die Potenz einer festen Funktion (des höchsten Koeffizienten der zugehörigen Involutionsform) im Nenner auftritt.}

\section*{\protect\NFolio{6}{181}\S~9. Relativ-ganze Bereiche $\Gdom_{n\rho}$ aus Polynomen.}

Wir betrachten im folgenden spezielle Integritätsbereiche aus Polynomen, die eine Zwischenstufe zwischen Integritätsbereich und Körper bilden.

Ein \emph{Integritätsbereich} aus Polynomen $\Gdom_{n\rho}$ heißt \glqq{}relativ-ganzer Bereich\grqq{} unter der Bedingung:

\emph{4a) $\Gdom_{n\rho}$ enthält neben $F(x)$ und $G(x)$ --- wo $G(x)\ne0$ --- stets dann und nur dann den Quotienten $F(x):G(x)$, wenn dieser Quotient ganz in den Unbestimmten, also ein Polynom ist.}

Es ist zunächst die Identität der relativ-ganzen Bereiche mit der \emph{Gesamtheit der Polynome eines Körpers} $\Kfield_{n\sigma}$ ($\sigma\ge \rho$) rationaler Funktionen nachzuweisen.

Sei $\Kfield_{n\rho}$ der kleinste $\Gdom_{n\rho}$ enthaltende Körper. Für jede Funktion $f(x)$ aus $\Kfield_{n\rho}$ gilt eine Darstellung als Quotient zweier Polynome aus $\Gdom_{n\rho}$:
\[
f(x)=F_1(x):F_2(x),
\]
wobei auch Polynome nullten Grades zugelassen sind. Sobald $f(x)$ ein Polynom wird, gehört es nach Bedingung 4a) zu $\Gdom_{n\rho}$ und da $\Gdom_{n\rho}$ auch keine weiteren Polynome enthalten kann, ist \emph{jeder relativ-ganze Bereich $\Gdom_{n\rho}$ identisch mit der Gesamtheit der Polynome des kleinsten enthaltenden Körpers.}

Sei umgekehrt $\Kfield_{n\sigma}$ ein beliebiger Körper rationaler Funktionen (also nicht kleinster enthaltender eines gegebenen Systems) und sei $\mathfrak J$ die \emph{Gesamtheit der in $\Kfield_{n\rho}\Sic{47}$ enthaltenen Polynome}. $\mathfrak J$ erfüllt die Bedingungen 1, 2, 3 des Integritätsbereichs und Bedingung 4a), ist also relativ-ganzer Bereich; d. h. \emph{die Gesamtheit der in einem Körper $\Kfield_{n\sigma}$ enthaltenen Polynome bildet einen relativ-ganzen Bereich $\Gdom_{n\rho}$ ($\rho\le\sigma$).}\srcfn{*)}{Es kann auch $\rho=0$ sein; d. h. die Gesamtheit der Polynome aus $\Kfield_{n\sigma}$ aus dem Koeffizientenbereich $\Omega$ bestehen.}

Wir zeigen ferner die Identität der relativ-ganzen Bereiche mit den von Hilbert eingeführten \glqq{}Integritätsbereichen aus relativ-ganzen Funktionen.\grqq{}\srcfn{**)}{D. Hilbert: Mathematische Probleme. Vortrag Paris 1900. Problem 14 (Göttinger Nachrichten 1900).}

Es sei
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1(x)\cdots G_k(x)
\end{array}
\]
eine Rationalbasis von $\Gdom_{n\rho}$; nach den Bedingungen 1, 2, 3, 4a gehört \emph{jede} rationale Verbindung der Polynome (1), die ganz in den Unbestimmten, also ein Polynom wird, zu $\Gdom_{n\rho}$. Da umgekehrt auch jedes Polynom aus $\Gdom_{n\rho}$ \NFolio{6}{182}sich nach dem Begriff der Rationalbasis rational durch die Polynome (1) ausdrücken läßt, ist $\Gdom_{n\rho}$ \emph{identisch mit der Gesamtheit derjenigen rationalen Verbindungen der Polynome (1), die ganz in den Unbestimmten, \emph{also Polynome sind}.} Wir haben die von der \emph{speziellen Rationalbasis} ausgehende Definition Hilberts, während unsere Definition nur abstrakte Eigenschaften des Bereichs benutzt.

Für relativ-ganze Bereiche vereinfacht sich die in \S~8 für allgemeine Integritätsbereiche gegebene Definition eines gemeinsamen Teilers:

Seien $F(x),G(x)$ zwei Polynome aus $\Gdom_{n\rho}$ und $L(x)$ ein gemeinsamer Teiler dieser Polynome. $L(x)$ heißt dann und nur dann ein \emph{gemeinsamer Teiler in $\Gdom_{n\rho}$}, wenn $L(x)$ zu $\Gdom_{n\rho}$ gehört.

Denn die Zugehörigkeit der Quotienten $F(x):L(x)$, $G(x):L(x)$ folgt dann aus der Bedingung 4a).

Eine wesentliche Eigenschaft der relativ-ganzen Bereiche ist ferner, daß sich der Begriff des \glqq{}Algebraisch-ganzen in bezug auf $\Gdom_{n\rho}$\grqq{} genau so an einer beliebigen Gleichung definieren läßt, wie dies in bezug auf algebraische Zahlkörper oder auf den Körper $\Omega(x_1\cdots x_n)$ bekannt ist.

\emph{Definition V: Eine Größe $\xi$ heißt algebraisch-ganz in bezug auf $\Gdom_{n\rho}$ --- oder auch relativ-algebraisch-ganz ---, wenn sie irgendeiner Gleichung genügt, deren höchster Koeffizient die Einheit, deren übrige Polynome aus $\Gdom_{n\rho}$ sind.}

Es möge nämlich die relativ-algebraisch-ganze Größe $\xi$ etwa der Gleichung
\[
L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0
\]
genügen. $L(z)$ ist durch die in bezug auf den kleinsten enthaltenden Körper $\Kfield_{n\rho}$ irreduzible ganze Funktion
\[
M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x)
\]
teilbar. Aus dieser Teilbarkeit folgt aber nach der bekannten Erweiterung des Gaußschen Satzes\srcfn{*)}{Vgl. etwa J. König: Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, B. G. Teubner, 1903), Kap. IX, \S~2 oder Weber (kleine Ausgabe), \S~20.}, daß die rationalen Funktionen $H_1(x)\cdots H_\mu(x)$ \emph{Polynome} aus $\Kfield_{n\rho}$ sind, und \emph{also zu $\Gdom_{n\rho}$ gehören}. Damit ist die Definition der relativ-algebraisch-ganzen Größe $\xi$ an der irreduziblen Gleichung gewonnen. Insbesondere ist jedes Polynom $F(x)$ aus $\Gdom_{n\rho}$ auch algebraisch-ganz in bezug auf $\Gdom_{n\rho}$, da es der Gleichung $z-F(x)=0$ genügt.

Weiter sei erwähnt, daß zu einem Integritätsbereich $\Jdom_{n\rho}$ aus Polynomen analog wie der kleinste enthaltende Körper auch \emph{der kleinste enthaltende relativ-ganze Bereich} $\Gdom_{n\rho}$ definiert ist durch die Forderung:

$\Gdom_{n\rho}$ enthält neben $\Jdom_{n\rho}$ alle Polynome $H(x)$ und nur diese, die sich als Quotienten zweier Polynome aus $\Jdom_{n\rho}$ darstellen lassen.

Aus dieser Definition folgt weiter: Aus jeder Involutionsform \NFolio{6}{183}und Involutionsbasis von $\Jdom_{n\rho}$ entsteht eine zugehörige von $\Gdom_{n\rho}$ dadurch, daß höchstens ein gemeinsamer Teiler in $\Gdom_{n\rho}$ aller Polynome der Basis abzuspalten ist.

Denn $\Jdom_{n\rho}$ und $\Gdom_{n\rho}$ besitzen denselben kleinsten enthaltenden Körper $\Kfield_{n\rho}$; und jede Involutionsform von $\Jdom_{n\rho}$ entsteht aus einer Involutionsform von $\Kfield_{n\rho}$ durch Multiplikation mit einem Polynom aus $\Jdom_{n\rho}$; besitzt also Koeffizienten aus $\Gdom_{n\rho}$, die aber in $\Gdom_{n\rho}$ einen gemeinsamen Teiler haben können.\srcfn{*)}{Z. B. ergibt sich für den aus allen ganzen rationalen Verbindungen von $x_1^2$ und $x_1x_2$ bestehenden Integritätsbereich $\Jdom_{22}$ als Involutionsform:
\[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\]
Da $x_1^2$ zu $\Jdom_{22}$, also umsomehr zu dem kleinsten enthaltenden relativ-ganzen Bereiche $\Gdom_{22}$ gehört und folglich gemeinsamer Teiler in $\Gdom_{22}$ ist, ergibt sich als Involutionsform von $\Gdom_{22}$:
\[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\]}

Schließlich sei bemerkt, daß der \emph{Abbildungsbereich} eines relativ-ganzen Bereichs $\Gdom_{n\rho}$, der nach \S~7 wieder ein Integritätsbereich $\Jdom^*_{\rho\rho}$ aus Polynomen ist, \emph{nicht notwendig relativ-ganzer Bereich} zu sein braucht. Denn sind $F(x)$ und $G(x)$ zwei Polynome aus $\Gdom_{n\rho}$, deren Quotient kein Polynom ist und folglich nicht zu $\Gdom_{n\rho}$ gehört, so gehört auch der Quotient $F^*(x):G^*(x)$ nicht zu $\Jdom^*_{\rho\rho}$. Dieser durch Spezialisierung einiger Unbestimmten entstehende Quotient kann aber sehr wohl ein Polynom sein, und für $\Jdom^*_{\rho\rho}$ ist dann Bedingung 4a) nicht erfüllt.\srcfn{**)}{Bestehe $\Gdom_{32}$ z. B. aus allen Polynomen, die rationale Verbindungen von $F=x_1^2x_2$, $G=x_1^2(1+x_3)$ sind. Die zulässige Spezialisierung $x_3=0$ gibt $F^*:G^*=x_2$, während $F:G$ kein Polynom ist. $\Jdom^*_{22}$ ist also kein relativ-ganzer Bereich.}

\section*{\S~10. Relativ-ganze Bereiche erster Art und ihre Integritätsbasis.}

Der in \S~9 (Definition V) eingeführte Begriff des \glqq{}Relativ-algebraisch-Ganzen\grqq{} gestattet es, eine Klasse von relativ-ganzen Bereichen anzugeben, die endliche Integritätsbereiche sind; und damit eine von D. Hilbert aufgeworfene Frage (Math. Probleme, Probl. 14) wenigstens für diese Klasse positiv zu beantworten. Wir geben die

\emph{Definition VI: Eine endliche Anzahl von Polynomen aus $\Ssys_{n\rho}$ heißt Integritätsbasis, wenn sich jedes Polynom aus $\Ssys_{n\rho}$ als ganze rationale Verbindung dieser endlichen Anzahl darstellen läßt, mit Koeffizienten aus $\Omega$. Ein Integritätsbereich aus Polynomen, der eine Integritätsbasis besitzt, heißt endlicher Integritätsbereich.}

Die zu betrachtende Klasse von relativ-ganzen Bereichen, für die sich die Involutionsbasis als Integritätsbasis erweisen wird, bezeichnen wir als relativ-ganze Bereiche erster Art nach der

\emph{Definition VII: Ein relativ-ganzer Bereich $\Gdom_{n\rho}$ heißt erster Art, wenn er als Abbildungsbereich einen relativ-ganzen Bereich $\Gdom^*_{\rho\rho}$ besitzt derart, daß jedes beliebige Polynom von $x_1\cdots x_\rho$ (mit Koeffizienten aus $\Omega$) algebraisch ganz von $\Gdom^*_{\rho\rho}$ abhängt.}

Nach \NFolio{6}{184}dieser Definition hängen nämlich die Unbestimmten $x_1\cdots x_\rho$ und folglich auch die Linearform $u(x)=u_1x_1+\cdots+u_\rho x_\rho$ algebraisch ganz von $\Gdom^*_{\rho\rho}$ ab. Die irreduzible ganze Funktion mit der Nullstelle $z=u(x)$ --- die Involutionsform des kleinsten enthaltenden Körper $\Kfield^*_{\rho\rho}$ --- besitzt also als höchsten Koeffizienten die Einheit, als weitere Koeffizienten Polynome aus $\Gdom^*_{\rho\rho}$, ist daher gleichzeitig Involutionsform von $\Gdom^*_{\rho\rho}$ und es kann in $\Gdom^*_{\rho\rho}$ keine weitere Involutionsform existieren. Nach dem Übertragungsprinzip besitzt also auch $\Gdom_{n\rho}$ eine Involutionsform, deren höchster Koeffizient die Einheit ist; und da nach Satz VI in der rationalen Darstellung aller Polynome aus $\Gdom_{n\rho}$ durch die zugehörige Involutionsbasis nur dieser höchste Koeffizient in den Nenner tritt, wird die Involutionsbasis Integritätsbasis; d. h.

\emph{Satz VII. Jeder relativ-ganze Bereich erster Art ist endlicher Integritätsbereich; die Integritätsbasis ist gegeben durch die aus dem charakterisierenden Abbildungsbereich gewonnene Involutionsbasis. Insbesondere ist die Integritätsbasis der relativ-ganzen Bereiche erster Art $\Gdom_{\rho\rho}$ durch die eindeutig definierte Involutionsbasis von $\Gdom_{\rho\rho}$ gegeben.}

Wir geben noch ein Kriterium für relativ-ganze Bereiche erster Art. Sei $\Gdom_{n\rho}$ erster Art und eine Integritätsbasis von $\Gdom_{n\rho}$ gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& F_1(x),F_2(x),\ldots,F_k(x).
\end{array}
\]
Dann existieren nach einem Hilbertschen Hilfssatz\srcfn{*)}{D. Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), \S~1. (Der dort nur für \emph{homogene} Polynome ausgesprochene Hilfssatz gilt ebenso für \emph{inhomogene}.)} $\rho$ algebraisch unabhängige Polynome aus $\Gdom_{n\rho}$:
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x),G_2(x),\ldots,G_\rho(x)
\end{array}
\]
derart, daß die Polynome (1) und mithin jedes Polynom aus $\Gdom_{n\rho}$ algebraisch ganz von den Polynomen (2) abhängt. Das Gleiche gilt für jedes Polynom des Abbildungsbereichs $\Gdom^*_{\rho\rho}$ in bezug auf die entsprechenden Polynome:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\end{array}
\]

Nach Definition VII hängt also auch jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch ganz von den Polynomen (3) ab.

Es enthalte nun umgekehrt ein Abbildungsbereich $\Jdom^*_{\rho\rho}$ eines beliebigen relativ-ganzen \NFolio{6}{185}Bereichs $\Gdom_{n\rho}$ $\rho$ Polynome (3), von denen jedes Polynom von $x_1\rcdots x_\rho$ algebraisch ganz abhängt. Dann zeigen wir, daß daraus $\Jdom^*_{\rho\rho}$ sich als relativ-ganzer Bereich $\Gdom^*_{\rho\rho}$ ergibt, und weiter, daß $\Gdom^*_{\rho\rho}$ und folglich $\Gdom_{n\rho}$ erster Art sind.

In der Tat sei $F^*(x)$ ein Polynom aus dem kleinsten $\Jdom^*_{\rho\rho}$ enthaltenden Körper $\Kfield^*_{\rho\rho}$, das also nach Voraussetzung algebraisch-ganz von den Polynomen (3) abhängt. Da die entsprechende Funktion aus $\Kfield_{n\rho}$ dann algebraisch-ganz von $\rho$ Polynomen aus $\Gdom_{n\rho}$ abhängt, ist sie ein Polynom $F(x)$ und gehört folglich zu $\Gdom_{n\rho}$; somit gehört $F^*(x)$ zu $\Jdom^*_{\rho\rho}$. Der Abbildungsbereich $\Jdom^*_{\rho\rho}$ enthält also \emph{alle} Polynome von $\Kfield^*_{\rho\rho}$, ist relativ-ganzer Bereich $\Gdom^*_{\rho\rho}$. Für $\Gdom^*_{\rho\rho}$ und daher auch für $\Gdom_{n\rho}$ folgt aber nach Definition V und VII aus der Voraussetzung unmittelbar, daß sie erster Art sind, d. h.

\emph{Die relativ-ganzen Bereiche erster Art $\Gdom_{n\rho}$ sind dadurch charakterisiert, daß in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ $\rho$ Polynome existieren, von denen jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch ganz abhängt. Der Abbildungsbereich ergibt sich aus dieser Voraussetzung als relativ-ganzer Bereich.}\srcfn{*)}{Z. B. ergibt in dem in der Schlußanmerkung zu \S~9 erwähnten Bereich $\Gdom_{32}$ die zulässige Spezialisierung $x_1=1$ die beiden Polynome $F^*=x_2$, $G^*=1+x_3$, von denen jedes beliebige Polynom von $x_2,x_3$ algebraisch-ganz abhängt. $\Gdom_{32}$ ist somit erster Art und zwar mit $F(x)$ und $G(x)$ als Integritätsbasis.}

\section*{\S~11. Hilfssatz über algebraisch-ganze Abhängigkeit.}

Wir geben nunmehr ein Kriterium dafür, daß jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch ganz von $\rho$ Polynomen von $x_1\rcdots x_\rho$
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x)
\end{array}
\]
abhängt.

Sind die Polynome (1) speziell \emph{homogene} Formen, so verschwinden für jedes spezielle Wertsystem, das (1) zum Verschwinden bringt, gleichzeitig auch alle algebraisch-ganz abhängigen Formen; also insbesondere auch $x_1\rcdots x_\rho$.

Die Formen (1) können also für kein Wertsystem außer
\[
x_1=0,\ldots,x_\rho=0
\]
verschwinden; ihre \emph{Resultante} muß \emph{von Null verschieden} sein.

Umgekehrt \NFolio{6}{186}ist diese Bedingung auch hinreichend und läßt eine Erweiterung auf inhomogene Polynome zu nach dem

\emph{Hilfssatz: Eine hinreichende Bedingung dafür, daß jedes beliebige Polynom von $x_1\rcdots x_\rho$ algebraisch-ganz von $\rho$ Polynomen von $x_1\rcdots x_\rho$
\[
\tag{1} G_1^*(x)\rcdots G_\rho^*(x)
\]
abhängt, ist das Nichtverschwinden der nach $x_1\rcdots x_\rho$ genommenen Resultante der Glieder höchster Dimension}
\[
H_1^*(x)\rcdots H_\rho^*(x)
\]
\emph{der Polynome (1):}
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& \displaystyle R_0=\left[\begin{array}{c} H_1^*\rcdots H_\rho^*\\ x_1\rcdots x_\rho\end{array}\right]\ne0.
\end{array}
\]
\emph{Für homogene Formen (1) ist die Bedingung (2) notwendig.}\srcfn{*)}{Zur Resultantentheorie vgl. F. Mertens, Zur Theorie der Elimination (I. u. II. Teil), Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. Abt. IIa, Bd. 108 (1899). (Teilweise wiedergegeben bei J. König, Theorie d. algebr. Größen, Kap. VI).}

Zum Beweise bilden wir die Polynome
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \begin{gathered}
\bar G_1^*(x)=G_1^*(x)-\lambda_1,\ldots,\bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
\bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\end{array}
\]
wo $\lambda_1\rcdots\lambda_\rho,\mu$ Unbestimmte, $\Phi^*(x)$ ein beliebiges Polynom von $x_1\rcdots x_\rho$ bedeuten. Die Resultante der Polynome (3) nach $x_1\rcdots x_\rho,1$\srcfn{**)}{D. h. die homogene Resultante nach $x_1\rcdots x_\rho x_0$, wenn man die Polynome (3) mittels einer weiteren Unbestimmten $x_0$ homogenisiert, so daß der Grad in den $x$ erhalten bleibt.} sei gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)& \displaystyle R(\lambda,\mu)=\left[\begin{array}{cc} \bar G_1^*\rcdots \bar G_\rho^*\bar\Phi^*\\ x_1\rcdots x_\rho\quad 1\end{array}\right];
\end{array}
\]
sie ist eine ganze rationale Funktion von $\lambda_1\rcdots\lambda_\rho,\mu$. Nun läßt sich nach F. Mertens in der Entwicklung von (4) nach Potenzen von $\mu$ der höchste Koeffizient explizit angeben\srcfn{***)}{A. a. O. \S~3 (Beweis von Satz I) und explizit \S~6 (Bestimmung des Inbegriffs aller Glieder der Resultante $R$, welche ein gegebenes Potenzprodukt $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$ als Faktor enthalten). In unserem Fall ist $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$, $a_{\sigma\sigma}=(-\mu)$ gesetzt. Wiedergegeben bei König, Kap. VI, \S~9.}; es wird
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)& (-1)^\tau\cdot R(\lambda,\mu)=R_0^\sigma\cdot\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\end{array}
\]
wo $A_1(\lambda)\rcdots A_\tau(\lambda)$ ganze ganzzahlige Funktionen von $\lambda_1\rcdots\lambda_\rho$ und den Koeffizienten der Polynome (3) bedeuten. Diese Entwicklung zeigt vorerst, daß unter der Annahme (2) $R_0\ne0$ auch $R(\lambda,\mu)$ nicht identisch verschwinden kann. Die Identität in $x_1\rcdots x_\rho,\lambda_1\rcdots\lambda_\rho\mu$:
\[
R(\lambda,\mu)\equiv0\pmod{\bar G_1^*(x),\ldots,\bar G_\rho^*(x),\bar\Phi^*(x)}
\]
geht ferner durch die Substitution:
\[
\lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x)
\]
über in:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle R(G_i^*(x),\Phi^*(x))=R_0^\sigma\cdot\Phi^{*\tau}(x)+A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots\\
& \displaystyle\qquad +A_\tau(G_i(x))\Sic{48}=0,
\end{array}
\]
womit der Hilfssatz bewiesen ist, da $R_0$ nach Annahme eine Zahl aus $\Omega$.

\section*{\S~12. Die Integritätsbasis der regulären Systeme $\Ssys_{n\rho}$ aus Polynomen.}

Der Hilfssatz \NFolio{6}{187}des \S~11 liefert zusammen mit dem Schluß von \S~10 unmittelbar die Tatsache:

\emph{Existieren in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ von $\Gdom_{n\rho}$ $\rho$ Polynome derart, daß die homogene Resultante der Glieder höchster Dimension nicht identisch verschwindet --- $R_0\ne0$ --- so ist $\Gdom_{n\rho}$ erster Art und folglich endlicher Integritätsbereich, mit der Involutionsbasis als Integritätsbasis.}

Die Bedingung $R_0\ne0$ läßt nun vermöge des Hilfssatzes einen zweiten, wesentlich von D. Hilbert angegebenen Existensbeweis\Sic{49} der Integritätsbasis zu\srcfn{*)}{Über die vollen Invariantensysteme, \S~2. Bei Hilbert handelt es sich unter \emph{Voraussetzung der anderweitig gewonnenen Existenz} der Integritätsbasis des Invariantenkörpers nur um eine \emph{Deutung} dieser Basis durch das Kroneckersche Fundamentalsystem der algebraisch-ganzen Größen eines Körpers.}, der zwar \emph{nicht} die Involutionsbasis als solche erkennen läßt, dafür aber gleichmäßig für alle Systeme $\Ssys_{n\rho}$ mit der angegebenen Eigenschaft gilt.

Seien nämlich die $\rho$ Polynome aus $\Ssys^*_{\rho\rho}$, für die $R_0\ne0$ und die folglich algebraisch unabhängig sind, gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& G_1^*(x)\rcdots G_\rho^*(x).
\end{array}
\]
Nach dem Hilfssatz ist jedes beliebige Polynom von $x_1\rcdots x_\rho$, also insbesondere auch jedes Polynom des kleinsten $\Ssys^*_{\rho\rho}$ enthaltenden Körpers $\Kfield^*_{\rho\rho}$ \emph{algebraisch-ganz} von den Polynomen (1) abhängig. Entsprechen diesen daher in $\Ssys_{n\rho}$ die Polynome:
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& G_1(x)\rcdots G_\rho(x),
\end{array}
\]
so ist nach dem Übertragungsprinzip jedes Polynom des kleinsten $\Ssys_{n\rho}$ enthaltenden Körpers $\Kfield_{n\rho}$, mithin insonderheit jedes Polynom aus $\Ssys_{n\rho}$, \emph{algebraisch-ganz} von den Polynomen (2) abhängig. Umgekehrt ist auch jede Funktion aus $\Kfield_{n\rho}$, die algebraisch-ganz von den Polynomen (2) abhängt, ein Polynom. Betrachtet man daher (nach \S~4) $\Kfield_{n\rho}$ als algebraischen Körper über $\Omega(G_1\rcdots G_\rho)$, so ist die Gesamtheit der Polynome aus $\Kfield_{n\rho}$ --- der relativ-ganze Bereich $\Gdom_{n\rho}$ --- identisch mit den algebraisch-ganzen \NFolio{6}{188}Größen dieses Körpers. Es sei $G(x)$ ein Polynom aus $\Kfield_{n\rho}$, das (2) zu einer Rationalbasis ergänzt, und $D(x)$ die Diskriminante der irreduzibeln Gleichung $k$ten Grades, der $G(x)$ in bezug auf $\Omega(G_1\rcdots G_\rho)$ genügt. Dann läßt jedes Polynom aus $\Kfield_{n\rho}$, insonderheit jedes Polynom $F(x)$ aus $\Ssys_{n\rho}$, als algebraisch-ganze Größe die Darstellung zu:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \displaystyle F(x)=\frac{\Gamma_1(G_i)\cdot G(x)^{k-1}+\Gamma_2(G_i)\cdot G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\end{array}
\]

Es durchlaufe nun $F(x)$ alle Polynome aus $\Ssys_{n\rho}$; dann zeigt die Anwendung des Hilbertschen Theorems I von der Modulbasis (Math. Ann. 36) auf das aus den zugehörigen Funktionen $v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)$ zu bildende System die Existenz einer endlichen Anzahl von Polynomen aus $\Ssys_{n\rho}$:
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)& F_1(x),F_2(x),\ldots,F_\lambda(x)
\end{array}
\]
derart, daß jedes Polynom aus $\Ssys_{n\rho}$ eine Darstellung zuläßt:
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)& F(x)=A_1(G_i)F_1(x)+A_2(G_i)\cdot F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\end{array}
\]
wo $A_1\rcdots A_\lambda$ Polynome der $G_i(x)$ bedeuten. Die Polynome (2) und (4) bilden somit eine Integritätsbasis von $\Ssys_{n\rho}$; d. h.

\emph{Satz VIII: Existieren in einem Abbildungssystem $\Ssys^*_{\rho\rho}$ des Systems aus Polynomen $\Ssys_{n\rho}$ $\rho$ Polynome derart, daß die Resultante der Glieder höchster Dimension nicht identisch verschwindet --- $R_0\ne0$ ---, so besitzt $\Ssys_{n\rho}$ eine Integritätsbasis.}

Dieser Satz läßt noch eine leichte Verallgemeinerung zu. Es genügt, daß die $\rho$ Polynome (1), für die $R_0\ne0$, dem kleinsten $\Ssys^*_{\rho\rho}$ enthaltenden Integritätsbereich $\Jdom^*_{\rho\rho}$ angehören. In der Tat zeigen die zu Satz VIII führenden Schlüsse, daß auch dann noch die Darstellung (5) gilt. Nun läßt aber nach der Definition sich jedes Polynom $L(x)$ des kleinsten enthaltenden Integritätsbereichs $\Jdom_{n\rho}$ ganz und rational durch eine endliche Anzahl von --- mit $L(x)$ sich ändernden --- Polynomen aus $\Ssys_{n\rho}$ darstellen, und es existieren somit $\sigma$ Polynome aus $\Ssys_{n\rho}$
\[
\begin{array}{@{}l@{\quad}c@{}}
(6)& K_1(x),K_2(x),\ldots,K_\sigma(x)
\end{array}
\]
derart, daß die Polynome $G_i(x)$ ganze rationale Verbindungen von (6) werden. Durch (6) und (4) ist somit eine Integritätsbasis gegeben. Unter Einführung von:

\emph{Definition VIII: Ein System $\Ssys_{n\rho}$ von Polynomen heißt regulär, wenn in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ des kleinsten enthaltenden Integritätsbereichs $\rho$ Polynome existieren derart, daß die Resultante der Glieder höchster Dimension nicht identisch verschwindet --- $R_0\ne0$ ---}

gilt somit:

\emph{Satz IX: Jedes reguläre System $\Ssys_{n\rho}$ aus Polynomen besitzt eine Integritätsbasis.}\srcfn{*)}{Daß es nichtreguläre Systeme ohne Integritätsbasis gibt, hat Hilbert an einem Beispiel gezeigt (Gött. Nachr. 1891, S. 233). Noch etwas einfacher ist das folgende:
\[
\Ssys_{22}=x_1,
x_1x_2,
x_1x_2^2,
\ldots,
x_1x_2^\nu
\ldots\quad\text{in inf.}
\]
Die Existenz der Integritätsbasis wäre hier gleichbedeutend mit der Existenz einer ganzen positiven Zahl $\nu$, so daß die Identitäten bestehen:
\[
x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2)^{i_2}\Sic{50}\cdots(x_1x_2^\nu)^{i_\nu}.
\qquad(\sigma=1,2,\ldots).
\]
Das Vergleichen der Dimension in $x_1,x_2$ führt aber schon für $\sigma=1$ zu den beiden Bedingungsgleichungen für die Exponenten:
\[
1=i_0+i_1+i_2+\cdots+i_\nu,
\qquad
\nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu,
\]
die ersichtlich keine Lösung in nichtnegativen ganzen Zahlen haben. $\Ssys_{22}$ besitzt also keine Integritätsbasis.}

Wir geben noch, analog wie in \S~5 für die Involution, eine geometrische \NFolio{6}{189}Deutung der regulären Systeme. Dazu betrachten wir, wie dort in (7), das Gleichungssystem
\[
\begin{array}{@{}l@{\quad}c@{}}
(7)& L^*(x)-L^*(\xi)=0,
\end{array}
\]
wobei $L^*(x)$ alle Polynome aus $\Jdom^*_{\rho\rho}$ durchlaufe. Homogenisiert man mittelst $x_0,\xi_0$, so möge (7) in das Gleichungssystem zwischen homogenen Formen übergehen:
\[
\begin{array}{@{}l@{\quad}c@{}}
(8)& \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\end{array}
\]
wobei, wenn $H^*(x)$ die Glieder höchster Dimension von $L^*(x)$ bezeichnet, die Beziehung besteht:
\[
\begin{array}{@{}l@{\quad}c@{}}
(9)& H^*(x)\equiv M^*(x)\ \text{mod.}\ x_0.
\end{array}
\]

Als \emph{Fundamentalpunkte} von $\Jdom^*_{\rho\rho}$ bezeichnen wir (vgl. \S~5, Anmerkung) die von $x$ unabhängigen --- also von den zu $x$ konjugierten Reihen verschiedenen --- Lösungen von (8). Fundamentalpunkte sind also die von $\xi_1=0,\ldots,\xi_\rho=0$ verschiedenen Wertesysteme, für die gleichzeitig gilt:
\[
\xi_0^m=0,
\qquad M^*(\xi)=0
\]
oder wegen (9):
\[
\xi_0=0,
\qquad H^*(\xi)=0.
\]

Existieren nun $\rho$ Formen $H^*(\xi)$, für die $R_0\ne0$, die also kein gemeinsames Lösungssystem besitzen, so kann $\Jdom^*_{\rho\rho}$ keinen Fundamentalpunkt besitzen. Besteht speziell $\Ssys^*_{\rho\rho}$ aus \emph{homogenen} Formen, so kann bei $R_0\ne0$ auch $\Ssys^*_{\rho\rho}$ keinen Fundamentalpunkt besitzen, da dieser zugleich Fundamentalpunkt von $\Jdom^*_{\rho\rho}$ wäre. Es gilt aber auch das Umgekehrte. Dazu betrachten wir das aus \NFolio{6}{190}der Gesamtheit der Formen $H^*(x)$ gebildete System $\Jdom(H^*)$, das wieder einen Integritätsbereich bildet.

Aus dem Hilbertschen Theorem I von der Modulbasis und dem Hilbertschen Hilfssatz (vgl. \S~10, Zitat) folgt deshalb die Existenz von $\rho$ Formen aus $\Jdom(H^*)$, deren Verschwinden das Verschwinden aller Formen aus $\Jdom(H^*)$ zur Folge hat. Besitzt nun $\Jdom^*_{\rho\rho}$ keinen Fundamentalpunkt, so können diese $\rho$ Formen nicht gleichzeitig verschwinden, ihre Resultante $R_0\ne0$.

Es gilt also:

\emph{Die regulären Systeme $\Ssys_{n\rho}$ aus Polynomen sind dadurch charakterisiert, daß ein Abbildungsbereich $\Jdom^*_{\rho\rho}$ des kleinsten enthaltenden Integritätsbereichs keinen Fundamentalpunkt besitzt. Bei regulären Systemen $\Ssys^*_{\rho\rho}$ aus homogenen Formen besitzt schon das System selbst keinen Fundamentalpunkt.}\srcfn{*)}{Das in der vorigen Anmerkung angegebene nichtreguläre System $\Ssys_{22}$ besitzt den Fundamentalpunkt:
\[
\xi_1:\xi_2:\xi_0=0:1:0.
\]}

\section*{\S~13. Beispiele von relativ-ganzen Bereichen erster Art und von regulären Systemen.}

1. Als erstes Beispiel eines relativ-ganzen Bereichs erster Art $\Gdom_{nn}$ betrachten wir die \emph{Gesamtheit der Polynome von $x_1\rcdots x_n$, die eine gegebene Permutationsgruppe $G$ gestatten} --- also die Gesamtheit der Polynome eines Lagrangeschen Gattungsbereiches. Da $x_1\rcdots x_n$ vermöge der Identität
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0\quad(k=1,2,\ldots,n)
\end{array}
\]
algebraisch ganz von den zu $\Gdom_{nn}$ gehörigen symmetrischen Elementarfunktionen, also nach Definition V algebraisch ganz von $\Gdom_{nn}$ abhängen, ist $\Gdom_{nn}$ \emph{erster Art}. $\Gdom_{nn}$ bildet ferner als Bereich erster Art, da seine Elemente homogene Formen und $n=\rho$ ist, (nach \S~10 Schluß) ein reguläres System. In der Tat kann wegen (1) die Resultante $R_0$ der symmetrischen Elementarfunktionen nicht identisch verschwinden; $R_0$ berechnet sich nach den Rechnungsregeln der Resultantentheorie zu $\pm1$. Die \emph{Involutionsform} von $\Gdom_{nn}$ ist --- da $G_{nn}\Sic{51}$ erster Art und $n=\rho$ ist --- eindeutig bestimmt als die \emph{Involutionsform des zugehörigen Lagrangeschen Gattungsbereichs}. Da die zu $x_1\rcdots x_n$ in bezug auf diesen konjugierten Größen durch die Permutationen der Gruppe $G$ entstehen, ist also diese Involutionsform gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\end{array}
\]
wobei das Produkt über alle Permutationen von $G$ zu \NFolio{6}{191}erstrecken ist. (2) stellt die \glqq{}Galoissche Form der Gruppe $G$\grqq{} dar, und es gilt also die Tatsache:

\emph{Alle Polynome von $x_1\rcdots x_n$, die eine Permutationsgruppe $G$ gestatten, sind ganze rationale Verbindungen der Koeffizienten $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ der Galoisschen Form der Gruppe.}

2. Als Beispiel \emph{regulärer Systeme} seien die \emph{Systeme $\Ssys_{n1}$ aus Polynomen} betrachtet, also Systeme die nur ein algebraisch-unabhängiges Polynom enthalten.

In der Tat sei $\Ssys^*_{11}$ ein Abbildungssystem von $\Ssys_{n1}$ und
\[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0),
\]
ein Polynom aus $\Ssys^*_{11}$, so wird
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& R_0=a_0\ne0\text{\srcfnmark{*)}}
\end{array}
\]
\srcfntext{*)}{Mertens, a. a. O. \S~5.}
$\Ssys_{n1}$ ist also nach Definition VIII regulär und es gilt somit:

\emph{Jedes System $\Ssys_{n1}$ aus Polynomen, insonderheit jedes System von unendlich vielen Polynomen einer Unbestimmten, besitzt eine Integritätsbasis.}\srcfn{**)}{Die einfachsten möglichen nichtregulären Systeme \emph{ohne} Integritätsbasis sind also Systeme $\Ssys_{22}$. Daß solche tatsächlich existieren, zeigt das Hilbertsche und das in der Anmerkung zu \S~12 gegebene Beispiel.}

3. Wir spezialisieren jetzt die Systeme $\Ssys_{n1}$ zu \emph{relativ-ganzen Bereichen} $\Gdom_{n1}$, die als reguläre Systeme nach \S~12 \emph{relativ-ganze Bereiche erster Art} sind. Ihre Integritätsbasis ist also gegeben durch eine Involutionsbasis, die zugleich Involutionsbasis des kleinsten enthaltenden Körpers $\Kfield_{n1}$ ist. Nun ist nach \S~6 eine beliebige Funktion der Involutionsbasis von $\Kfield_{n1}$ zugleich Minimalbasis --- wir bezeichneten sie als Lürothsche Funktion des Körpers --- und jede Funktion der Involutionsbasis hängt linear gebrochen von dieser Lürothschen Funktion ab. In unserem Fall wird die Lürothsche Funktion, da sie zu $\Gdom_{n1}$ gehört, ein Polynom; jedes weitere Polynom der Involutionsbasis hängt also \emph{linear gebrochen} und wegen (3) \emph{algebraisch ganz}, also \emph{ganz und linear} von dieser Lürothschen Funktion $L(x)$ ab, die somit Integritätsbasis wird. Die Involutionsform von $\Gdom^*_{11}$ ergibt sich, noch $(u_1=1)$ gesetzt, zu:
\[
  \Psi^*(z)=L^*(z)-L^*(x),
\]
woraus wieder $L(x)$ als Integritätsbasis erhellt. Somit gilt:

\emph{Die relativ-ganzen Bereiche $\Gdom_{n1}$ sind erster Art; ihre Integritätsbasis besteht aus einem Polynom, der Lürothschen Funktion des kleinsten enthaltenden Körpers.}

4. Als Beispiel eines relativ-ganzen Bereichs $\Gdom_{n1}$ seien noch speziell die ganzen rationalen projektiven Invarianten einer quadratischen Form von $s$ Veränderlichen erwähnt. In Übereinstimmung mit dem Vorhergehenden lassen sich \NFolio{6}{192}dieselben bekanntlich als ganze rationale Verbindung der Determinante $|a_{ik}|$ der Form darstellen; und diese Determinante ist zugleich Lürothsche Funktion des zugehörigen Invariantenkörpers.

\section*{\S~14. Systeme aus ganzzahligen Polynomen.}

Die gewonnenen Basissätze sollen nun in bezug auf \emph{Ganzzahligkeit} verschärft werden.

Der Koeffizientenbereich $\Omega$ sei daher im folgenden als (endlicher) algebraischer Zahlkörper angenommen; und es bezeichne $[\Omega]$ die Gesamtheit der \emph{algebraisch-ganzen} Zahlen aus $\Omega$, die wir kurz \emph{ganze} Zahlen nennen wollen. Unter einem \emph{ganzzahligen Polynom} sei ein Polynom mit Koeffizienten aus $[\Omega]$ verstanden; $F(x),G(x),\ldots$ sollen von jetzt an nur ganzzahlige Polynome bedeuten.

Wir betrachten in Analogie zu \S~7 die verschiedenen Systeme aus ganzzahligen Polynomen:

Ein beliebiges System aus ganzzahligen Polynomen soll als \emph{ganzzahliges System} $\Ssys_{n\rho}$ bezeichnet werden.

Die \emph{ganzzahlige lineare Schar} $\Lsys_{n\rho}$ ist ein ganzzahliges System, das neben $F_1(x)$ und $F_2(x)$ stets auch $c_1F_1(x)+c_2F_2(x)$ enthält, wo $c_1,c_2$ beliebige ganze Zahlen aus $[\Omega]$.

Der \emph{ganzzahlige Integritätsbereich} $\Jdom_{n\rho}$ ist eine ganzzahlige lineare Schar, die neben $F(x)$ und $G(x)$ stets auch $F(x)\cdot G(x)$ enthält.

Der \emph{ganzzahlige relativ-ganze Bereich} $\Gdom_{n\rho}$ ist ein Integritätsbereich, der neben $F(x)$ und $G(x)$ --- wo $G(x)\ne0$ --- stets dann und nur dann den Quotienten $F(x):G(x)$ enthält, wenn dieser Quotient ein ganzzahliges Polynom ist.

Entsprechend wie in \S~7 besteht der \emph{kleinste enthaltende ganzzahlige Integritätsbereich} $\Jdom_{n\rho}$ eines ganzzahligen Systems $\Ssys_{n\rho}$ aus allen Polynomen $H(x)$, die ganze rationale, ganzzahlige Verbindungen einer \emph{endlichen} Anzahl von Polynomen aus $\Ssys_{n\rho}$ sind;

der \emph{kleinste enthaltende ganzzahlige relativ-ganze Bereich} $\Gdom_{n\rho}$ aus allen ganzzahligen Polynomen $H(x)$, die rationale Verbindungen einer endlichen Anzahl von Polynomen aus $\Ssys_{n\rho}$ sind.

Wir gehen nun zur Übertragung der Basissätze über. In bezug auf die Rationalbasis ist zu bemerken, daß die nur auf \glqq{}Rationalem\grqq{} beruhenden Begriffe des Körpers, kleinsten enthaltenden Körpers und der Rationalbasis keine Veränderung erfahren. Es läßt sich ferner das Abbildungssystem $\Ssys^*_{\rho\rho}$ eines ganzzahligen \NFolio{6}{193}Systems $\Ssys_{n\rho}$ auf beliebig viele Arten wieder als ganzzahliges System wählen. Da auch bei der ganzzahligen linearen Schar die zur Anzahlbeschränkung führenden Schlüsse erhalten bleiben, so gilt:

\emph{Satz V$'$. Jedes ganzzahlige System $\Ssys_{n\rho}$ besitzt eine Rationalbasis; die Rationalbasis einer ganzzahligen linearen Schar $\Lsys_{n\rho}$ läßt sich speziell so wählen, daß sie höchstens $\rho+1$ Polynome enthält.}

Wir untersuchen nun das Analogon zu der Involutionsbasis der Integritätsbereiche aus Polynomen (\S~8). Dazu ist der Satz über die \emph{symmetrischen Funktionen von Größenreihen} in bezug auf \emph{Ganzzahligkeit} zu erweitern durch den

\emph{Hilfssatz. Die ganzen ganzzahligen symmetrischen Funktionen von $n$ Größenreihen $(yz\cdots t)$:}
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)&
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1,\\
  y_2&z_2&\cdots&t_2,\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\end{array}
\]
\emph{sind ganze ganzzahlige Funktionen einer endlichen Zahl unter ihnen; nämlich der symmetrischen Elementarfunktionen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)&
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t);
\end{gathered}
\end{array}
\]
\emph{und der Funktionen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)&
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\end{array}
\]
\emph{die algebraisch ganz und ganzzahlig von den Funktionen (2) abhängen.}

In der Tat hängen die $n$ Größen $y_1\cdots
y_n$ algebraisch ganz und ganzzahlig von $\sigma_1(y)\cdots
\sigma_n(y)$ ab; entsprechendes gilt für $z_1\cdots
z_n$ in bezug auf $\sigma_1(z)\cdots
\sigma_n(z)$ usw. Der Körper der symmetrischen Funktionen der Größenreihen (1) bildet also einen algebraischen Körper über dem durch die Funktionen (2) bestimmten Körper derart daß die algebraisch-ganzen und ganzzahligen Größen dieses Körpers identisch sind mit den ganzen ganzzahligen symmetrischen Funktionen der Größenreihen (1). Bestimmt man daher (3) als Kroneckersches Fundamentalsystem, so ist der Hilfssatz bewiesen.

Es sei nun $\Jdom_{n\rho}$ ein ganzzahliger Integritätsbereich, $\Jdom^*_{\rho\rho}$ ein ganzzahliger Abbildungsbereich und
\[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\]
eine Involutionsform von $\Jdom^*_{\rho\rho}$; dabei kann $G^*(x)$ auch nullter Dimension, d.~h. eine Zahl aus $[\Omega]$ sein. Die den Funktionen (2) entsprechenden symmetrischen Elementarfunktionen sind dann gegeben durch \NFolio{6}{194}gewisse unter den Quotienten:
\[
\begin{array}{@{}l@{\quad}c@{}}
(4)&
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\end{array}
\]
Da nach dem Hilfssatz die Funktionen (3) algebraisch ganz und ganzzahlig von (2) abhängen, so sind --- nach der Erweiterung des Gaußschen Satzes auf Polynome mit algebraisch-ganzzahligen Koeffizienten --- die (3) entsprechenden Funktionen aus $\Kfield^*_{\rho\rho}$ gegeben durch
\[
\begin{array}{@{}l@{\quad}c@{}}
(5)&
  K_\lambda^*(x):(G^*(x))^\sigma,
\end{array}
\]
wo $K_\lambda^*(x)$ \emph{ganzzahlige Polynome} aus $\Kfield^*_{\rho\rho}$ sind. $K_\lambda^*(x)$ gehören also, wenn es sich um relativ-ganze Bereiche handelt, dem Bereich an; sind im allgemeinen Quotienten von Polynomen aus $\Jdom^*_{\rho\rho}$.

Ist nun $F^*(x)$ ein beliebiges ganzzahliges Polynom aus $\Jdom^*_{\rho\rho}$, so hat man
\[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr)
\]
und es wird also $i\cdot F^*(x)$ eine ganze, ganzzahlige symmetrische Funktion der Größenreihen $x,x^{(1)},\ldots,x^{(i-1)}$.

Nach dem Hilfssatz und dem Übertragungsprinzip gilt somit:

\emph{Satz VI$'$: Für die ganzzahligen Integritätsbereiche $\Jdom_{n\rho}$ ist durch jede Involutionsform eine ausgezeichnete Rationalbasis bestimmt derart, daß jedes Polynom $F(x)$ aus $\Jdom_{n\rho}$ eine Darstellung zuläßt:}
\[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\]
\emph{wo $\Gamma$ eine ganze, ganzzahlige Funktion bedeutet. Für ganzzahlige relativ-ganze Bereiche $\Gdom_{n\rho}$, mit ganzzahligem relativ-ganzen Bereich $\Gdom^*_{\rho\rho}$ als Abbildungsbereich, ist der Nenner $H(x)$ durch den höchsten Koeffizienten der zugehörigen Involutionsform gegeben.}

\section*{\S~15. Ganzzahlige relativ-ganze Bereiche erster Art und reguläre Systeme.}

An Stelle der Integritätsbasis tritt bei ganzzahligen Systemen die \emph{ganzzahlige Integritätsbasis}, d.~h. \emph{eine endliche Anzahl von ganzzahligen Polynomen des Systems derart, daß jedes ganzzahlige Polynom des Systems sich als ganze ganzzahlige Verbindung dieser endlichen Anzahl darstellen läßt}.

Die Sätze über die ganzzahlige Integritätsbasis laufen den früheren im wesentlichen parallel, und nur die Beweise verlangen geringe Modifikationen.

Zunächst läßt sich die Definition V (\S~9) direkt übertragen.

\emph{\NFolio{6}{195}Definition V$'$: Eine Größe $\xi$ heißt algebraisch-ganz und ganzzahlig in bezug auf den ganzzahligen relativ-ganzen Bereich $\Gdom_{n\rho}$, wenn sie irgendeiner Gleichung genügt, deren höchster Koeffizient eine Einheit aus $[\Omega]$, deren übrige Polynome aus $\Gdom_{n\rho}$ sind.}

Die Erweiterung des Gaußschen Satzes auf Polynome mit algebraisch-ganzzahligen Koeffizienten zeigt nämlich wie in \S~9, daß sich hieraus die Definition an der irreduzibeln Gleichung gewinnen läßt.

Aus der Definition V$'$ ergibt sich weiter die Übertragung von Definition VII.

\emph{Definition VII$'$: Ein ganzzahliger relativ-ganzer Bereich $\Gdom_{n\rho}$ heißt erster Art, wenn er als Abbildungsbereich einen relativ-ganzen Bereich $\Gdom^*_{\rho\rho}$ besitzt derart, daß jedes beliebige ganzzahlige Polynom von $x_1\rcdots x_\rho$ algebraisch-ganz und ganzzahlig von $\Gdom^*_{\rho\rho}$ abhängt.}

Um die Endlichkeit dieser Bereiche erster Art zu zeigen, bedenken wir vorerst, daß wie in \S~10 aus der Definition folgt, daß der höchste Koeffizient der Involutionsform eine Einheit aus $[\Omega]$ ist.

Nach Satz VI$'$ (\S~14) läßt also jedes Polynom $F(x)$ aus $\Gdom_{n\rho}$ eine Darstellung zu:
\[
  F(x)=\frac{\Gamma(H_1(x)\rcdots H_\sigma(x))}{i}.
\]
Wendet man hier auf das aus den ganzzahligen Polynomen $\Gamma(H_1\rcdots H_\sigma)$ gebildete System das --- für ganze \emph{rationale} Zahlkoeffizienten ausgesprochene --- Hilbertsche Theorem II von der ganzzahligen Modulbasis (Math. Ann. 36) in seiner Ausdehnung auf algebraisch-ganzzahlige Polynome\srcfn{*)}{Bezeichnet $w_1\rcdots w_k$ ein Fundamentalsystem der algebraisch-ganzen Zahlen aus $\Omega$, und setzt man
\[
  \Gamma(H_1\rcdots H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k,
\]
so haben $\Gamma_1(H)\rcdots \Gamma_k(H)$ ganze \emph{rationale} Zahlkoeffizienten. Die Anwendung des Theorems II auf das aus den Formen $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$ gebildete System zeigt unmittelbar die Gültigkeit der Ausdehnung.} an, so erhellt daraus die Existenz der ganzzahligen Integritätsbasis, d.~h.

\emph{Satz VII$'$: Jeder ganzzahlige relativ-ganze Bereich erster Art besitzt eine ganzzahlige Integritätsbasis.}

Wir übertragen weiter die Definition der regulären Systeme:

\emph{Definition VIII$'$: Ein ganzzahliges System $\Ssys_{n\rho}$ heißt ganzzahlig-regulär, wenn in einem Abbildungsbereich $\Jdom^*_{\rho\rho}$ des kleinsten enthaltenden ganzzahligen Integritätsbereichs $\rho$ Polynome existieren derart, daß die Resultante der Glieder höchster Dimension eine Einheit aus $[\Omega]$ ist --- $R_0=\eps$.}

Um den Existenzbeweis der Integritätsbasis zu \NFolio{6}{196}übertragen, bemerken wir, daß der Hilfssatz des \S~11 die folgende schärfere Fassung zuläßt ---, die sich aus Gleichung (5) und (6) in \S~11 und dem Umstand ergibt daß $A_1(\lambda)\rcdots A_\tau(\lambda)$ ganze \emph{ganzzahlige} Funktionen von $\lambda_1\rcdots\lambda_\rho$ sind:

\emph{Eine hinreichende Bedingung dafür, daß jedes beliebige ganzzahlige Polynom von $x_1\rcdots x_\rho$ algebraisch-ganz und ganzzahlig von $\rho$ ganzzahligen Polynomen abhängt, ist, daß die Resultante der Glieder höchster Dimension dieser Polynome eine Einheit aus $[\Omega]$ ist --- $R_0=\eps$.}

Aus diesem Hilfssatz folgt genau wie in \S~12 für jedes Polynom $F(x)$ eines ganzzahlig-regulären Systems die Darstellung (3), \S~12, wo nun $\Gamma_1(G_i)\rcdots\Gamma_k(G_i)$ \emph{ganzzahlige} Polynome der $G_i$ sind. Und weiter ergibt wie in \S~12 die Anwendung des Hilbertschen Theorems II (Math. Ann. 36) in seiner Ausdehnung auf algebraisch-ganzzahlige Polynome, verbunden mit der Definition des kleinsten enthaltenden ganzzahligen Integritätsbereichs, die Existenz der ganzzahligen Integritätsbasis; d.~h.

\emph{Satz IX$'$: Jedes ganzzahlig-reguläre System besitzt eine ganzzahlige Integritätsbasis.}

Als \emph{Beispiel} eines \emph{ganzzahligen, relativ-ganzen Bereichs erster Art} sei --- in Analogie mit Beispiel 1 in \S~13 --- auf die Gesamtheit $\Gdom_{nn}$ der ganzzahligen Polynome eines Lagrangeschen Gattungsbereichs verwiesen. Daß $\Gdom_{nn}$ ganzzahlig-erster Art, ergibt sich aus der Identität:
\[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\]
da die Resultante der symmetrischen Elementarfunktionen den Wert $\pm1$ hat, ist $\Gdom_{nn}$ auch ein ganzzahliges reguläres System.

Ein \emph{weiteres Beispiel} ist nach dem Hilfssatz des \S~14 durch die Gesamtheit der ganzen ganzzahligen symmetrischen Funktionen von $n$ Größenreihen gegeben.

Erlangen, Mai 1914.

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}
\providecommand{\NoetherSrcNote}[2]{\textsuperscript{#1}\RecordCall\begingroup\NoetherNewcommand{\thefootnote}{}\footnotetext{\textsuperscript{#1}~#2}\endgroup}

\PaperStart{7}{1916}{Der Endlichkeitssatz der Invarianten endlicher Gruppen}\NFolio{7}{89}
\setcounter{footnote}{0}
\section*{Der \protect\Example{19}Endlichkeitssatz der Invarianten endlicher Gruppen.}
\begin{center}
Math. Ann. 77 (1916), S. 89--92
\end{center}

\begin{center}
Von\par
\vspace{0.8em}
{\scshape Emmy Noether} in Erlangen.
\end{center}

Im folgenden soll ein ganz elementarer --- nur auf der Theorie der symmetrischen Funktionen beruhender --- Endlichkeitsbeweis der Invarianten \emph{endlicher} Gruppen gebracht werden, der zugleich eine \emph{wirkliche Angabe des vollen Systems} liefert; während der gewöhnliche, auf das Hilbertsche Theorem von der \protect\Example{67}Modulbasis (Ann. 36) sich stützende Beweis nur Existenzbeweis ist.\NoetherSrcNote{*)}{Vgl. etwa Weber, Lehrbuch der Algebra (2. Aufl.) 2. Band, \S~57.}

Die endliche Gruppe $\Hgrp$ bestehe aus den $h$ linearen Transformationen (von nichtverschwindender Determinante) $A_1\cdots A_h$, wobei durch $A_k$ die lineare Transformation
\[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\]
oder abkürzend: $(x^{(k)})=A_k(x)$ dargestellt sei. Die Gruppe $\Hgrp$ führt also die Reihe $(x)$ mit den Elementen $x_1\cdots x_n$ über in die Reihen $(x^{(k)})$ mit den Elementen $x_1^{(k)}\cdots x_n^{(k)}$. Da unter $A_1\cdots A_h$ die Identität enthalten sein muß, ist auch unter den Reihen $(x^{(k)})$ die Reihe $(x)$ enthalten. --- Unter einer \protect\Example{35}ganzen rationalen (absoluten) Invariante der Gruppe sei eine solche ganze rationale Funktion von $x_1\cdots x_n$ verstanden, die bei Anwendung von $A_1\cdots A_h$ identisch ungeändert bleibt; für eine solche Invariante $f(x)$ gilt also:
\srcdisplay{(1)}{%
  f(x)=f(x^{(1)})=\cdots=f(x^{(k)})\Sic{52}=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
}

1. %
Formel (1) drückt aus, daß $f(x)$ eine ganze rationale, \emph{symmetrische} Funktion der Größenreihen $(x^{(1)})\cdots(x^{(h)})$ ist --- und zwar handelt es sich, da jeder Summand $f(x^{(k)})$ nur die \emph{eine} Reihe $(x^{(k)})$ enthält, um den einfachsten, gewöhnlich als \emph{einförmigen} bezeichneten Fall. Nach dem bekannten Satz über die symmetrischen Funktionen von Größen\emph{reihen}\NoetherSrcNote{*)}{Vgl. die Anmerkung zu 2.} ist also $f(x)$ \NFolio{7}{90}ganz und rational durch die symmetrischen Elementarfunktionen dieser Reihen darstellbar, d. h. durch die Koeffizienten $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ der \glqq{}Galoisschen Resolvente\grqq{}:
\[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n}
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+\cdots+\alpha_n=h)\\
\alpha\ne h
\end{array}\right)
\]
wo die $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ Invarianten vom Grade $\alpha_1+\cdots+\alpha_n$ in den $x$ sind. Somit ist bewiesen:

\emph{Die Koeffizienten $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ der Galoisschen Resolvente bilden ein volles Invariantensystem der Gruppe derart, daß jede Invariante sich ganz und rational durch diese endlich vielen Invarianten darstellen läßt.}

2. %
Man kann auch, von (1) ausgehend, die folgende noch elementarere Betrachtung anstellen,\NoetherSrcNote{**)}{Es kommt dies auf einen Beweis des Satzes über die symmetrischen Funktionen von Größenreihen im oben erwähnten \emph{einförmigen} Fall hinaus.} die zugleich zu einem zweiten vollen System führt. Sei gesetzt
\[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\]
wo $a,b,\cdots,c$ Konstanten bedeuten, so hat man nach (1):
\[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\]
Jede Invariante läßt sich also ganz und linear aus den speziellen:
\[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
\]
zusammensetzen, und es genügt daher der Nachweis für diese speziellen. $J_{\mu_1\cdots\mu_n}$ bildet aber, abgesehen von einem Zahlenfaktor, den Koeffizient von $u_1^{\mu_1}\cdots u_n^{\mu_n}$ in dem Ausdruck
\[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\]
wo $\mu=\mu_1+\cdots+\mu_n$ gesetzt ist, und der die $\mu^{\mathrm{te}}$ Potenzsumme der $h$ Linearformen
\[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}
\]
darstellt. Nun sind bekanntlich die unendlich vielen Potenzsummen $S_\mu$ \NFolio{7}{91}ganze rationale Verbindungen von
\[
  S_1,S_2,\cdots,S_h,
\]
deren Koeffizienten durch die Invarianten
\[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h)
\]
gegeben sind; somit ist ein zweites volles System gewonnen:

\emph{Ein volles Invariantensystem der Gruppe ist gegeben durch alle Invarianten $J_{\mu_1\cdots\mu_n}$, wo $\mu_1+\cdots+\mu_n\leqq h$ und $h$ die \protect\Example{73}Ordnung der Gruppe bedeutet.}

Der Zusammenhang mit 1. wird hergestellt durch die Bemerkung, daß die Potenzsummen $S_1\cdots S_h$ sich durch die elementaren \protect\Example{98}symmetrischen Funktionen von $\xi_1\cdots\xi_h$ ersetzen lassen, was auf das dort gegebene volle System der $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ führt. Beide Resultate zeigen, daß sich \emph{alle Invarianten ganz und rational durch diejenigen ausdrücken lassen, deren Grad in den $x$ die Ordnung $h$ der Gruppe nicht übersteigt}.

3. %
Aus dem eben Bewiesenen lassen sich Folgerungen für rationale Darstellung ziehen. Jede \emph{rationale} absolute Invariante läßt sich --- wie durch Erweiterung von Zähler und Nenner mit den in bezug auf die Gruppe Konjugierten des Nenners unmittelbar einzusehen --- darstellen als Quotient von zwei, nicht notwendig teilerfremden, ganzen rationalen absoluten Invarianten. Daraus folgt, daß \emph{jede rationale absolute Invariante sich rational durch die Koeffizienten $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ der \protect\Example{29}Galoisschen Resolvente $\Phi(z,u)$ ausdrücken läßt}. Dieser Satz läßt sich auch ohne Durchgang durch den Endlichkeitssatz auf verschiedene Art leicht beweisen; er findet sich schon formuliert in Weber II, \S~58.\NoetherSrcNote{*)}{Der dort gegebene Beweis ist allerdings nicht stichhaltig; es ist nämlich nur gezeigt, daß die Funktion $\Psi(t)$ in Formel (7) Invarianten zu Koeffizienten hat, nicht aber daß diese Invarianten rational durch die Koeffizienten von $\Phi(t)$ ausdrückbar sind. Diese Lücke wird vermieden, wenn man zur Darstellung der $x_i^{(k)}$ durch $\xi_k$ statt der Lagrangeschen Interpolationsformel ein bekanntes Differentiationsverfahren anwendet. Es ist dies die durch Differentiation der Identität $\Phi(-\xi_k,u)=0$ nach allen $u$ gewonnene Relation:
\[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\]
Danach hat an Stelle von Formel (7) und (8) bei Weber für jede rationale Funktion $\omega(x)$ die folgende Formel zu treten:
\[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
 \omega\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)_{z=-\xi_k},
\]
die nur noch Koeffizienten von $\Phi(z,u)$ enthält, und deren Summation über alle $k$ für Invarianten $\omega(x)$ die gewünschte Darstellung gibt.}

4. %
Schließlich \NFolio{7}{92}sei erwähnt, daß die hier abgeleiteten Resultate implizit enthalten sind in meiner Arbeit \glqq{}Körper und Systeme rationaler Funktionen\grqq{}\NoetherSrcNote{*)}{Math. Ann. 76, S. 161 (1915).}; und zwar das in 1. gegebene volle System in Satz VI und VII, ein von diesem Endlichkeitssatz unabhängiger Beweis der rationalen Darstellung in Satz III.\NoetherSrcNote{**)}{Für \emph{relative} Invarianten ist in Satz VIII und IX ein Endlichkeitsbeweis enthalten, der ebenfalls auf anderer Grundlage beruht als der gewöhnliche, aber auch nur Existenzbeweis ist; es rührt dies daher, daß die relativen Invarianten keinen Körper bilden.} Beweisgang und Resultat vereinfachen sich aber in dem hier vorliegenden speziellen Fall erheblich gegenüber der allgemeinen Theorie. Darauf, die allgemeinen Untersuchungen auf die Invarianten endlicher Gruppen anzuwenden, kam ich durch Gespräche mit Herrn E. Fischer, von dem auch dem Inhalt nach der unter 2. gegebene Beweis --- im allgemeinen Fall ist das dort auftretende volle System nicht rational definierbar --- und die Anmerkung zu 3. herrührt.

\srcspaced{Erlangen}, Mai 1915.

\PaperStart{8}{1916}{Über ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen}\NFolio{8}{93}
\section*{Über \protect\Example{32}ganze rationale Darstellung der Invarianten eines Systems von beliebig vielen Grundformen.}
\begin{center}
Math. Ann. 77 (1916), S. 93--102
\end{center}

\begin{center}
Von\par
\vspace{0.8em}
{\scshape Emmy Noether} in Erlangen.
\end{center}

Am Schluß seines Beitrags zur Schwarz-Festschrift \glqq{}Über die Invarianten eines Systems von beliebig vielen Grundformen\grqq{} spricht D. Hilbert die Vermutung aus, daß sich \emph{diese Invarianten ganz und rational durch die endlich vielen Invarianten des Systems $(J,PJ)$ darstellen lassen}, wo $J$ das volle Invariantensystem von den linear unabhängigen der Grundformen bedeutet, und die Invarianten $PJ$ aus $J$ durch Polarprozesse hervorgehen.

Ich zeige im folgenden in I., daß diese Vermutung tatsächlich zutrifft, und zwar als einfache Folge des \emph{Reduktionssatzes}, \emph{daß jede Form von beliebig vielen Reihen von je $n$ Variabeln sich darstellen läßt als Summe von Polaren von Formen, die nur $n$ feste Reihen enthalten und ihrerseits aus der Ausgangsform durch Polarprozesse abgeleitet sind}. Dieser Reduktionssatz ist ein zuerst von F. Mertens formulierter Spezialfall der von A. Capelli, F. Mertens und J. Deruyts gegebenen Verallgemeinerung der Clebsch-Gordanschen Reihenentwicklung auf Formen von beliebig vielen Reihen von je $n$ Variabeln; eine Verallgemeinerung, die durch formale Umformung der Differentiationsprozesse bewiesen ist.\NoetherSrcNote{*)}{F. Mertens: \glqq{}Über eine Formel der Determinantentheorie.\grqq{} (Formel 5) Sitzb. d. Ak. d. Wiss. Wien, Bd. 91, II. Abt. (1885), und ausführlicher (mit Anwendungen) in: \glqq{}Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten\grqq{}. Monatsh. f. Math. u. Phys. 4. Jahrg. (1893). Für einige der Capellischen Beweise (seit 1882) vgl. etwa: Math. Ann. 37 oder die (autographierten) \glqq{}Lezioni sulla teoria delle forme algebriche\grqq{} (1902). J. Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

Ich gebe noch in II. einen mehr begrifflichen Beweis des Reduktionssatzes, indem ich die Frage als ein Problem der Äquivalenz von linearen Formenscharen auffasse. Diese Auffassung und ebenso einen wesentlichen Teil der benutzten Überlegungen entnehme ich einer Arbeit \glqq{}Über algebraische Modulsysteme\grqq{}\NoetherSrcNote{*)}{E. Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, \S~1--4, J. f. M. 140 (1911).} und daran anschließenden unveröffentlichten Sätzen von E. Fischer, deren Verwendung mir dieser freundlichst gestattete.

Schließlich zeige ich noch in III., wie die entsprechenden Überlegungen auch zu den allgemeinsten Reihenentwicklungen führen.

\subsection*{I.}
Es sei $\theta$ \NFolio{8}{94}eine in jeder der $N>n$ Reihen
\[
  A_1,A_2,\ldots,A_N
\]
homogene Form, wobei allgemein die Reihe $A_k$ aus den $n$ Elementen
\[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}
\]
bestehen möge. Die Koeffizienten von $\theta$ können Unbestimmte oder Größen eines gegebenen Rationalitätsbereichs sein. Es bezeichne ferner $P$ eine ganze rationale Funktion --- mit \emph{rationalen} Zahlkoeffizienten --- der Polarprozesse:
\[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\]
wobei unter dem Produkt $P_{hk}P_{ij}\theta$ die Anwendung von $P_{hk}$ auf $P_{ij}\theta$ zu verstehen ist.

Dann ist der erwähnte \emph{Reduktionssatz} gegeben durch die Identität:
\begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation}
wo die Formen $Z$ nur noch die Reihen
\[
  A_1,A_2,\ldots,A_n
\]
enthalten, und aus $\theta$ durch Polarprozesse $P$ abgeleitet sind.

Wir betrachten nun das Grundformensystem $(F)$, bestehend aus den $N$ Formen gleicher Ordnung und gleicher Variabelnzahl
\[
  F_1,F_2,\ldots,F_N,
\]
deren Koeffizienten bzw. als die $N$ Reihen
\[
  A_1,A_2,\ldots,A_N
\]
genommen werden. Mit $(J)$ sei das --- aus endlich vielen Invarianten bestehende --- volle Systeme\Sic{53} von $F_1,\ldots,F_n$ bezeichnet, derart, daß jede Invariante von $F_1,\ldots,F_n$ sich ganz und rational durch die Invarianten $(J)$ ausdrücken läßt. \emph{Die zu beweisende Hilbertsche Vermutung besteht dann darin, daß für die Simultaninvarianten $S$ von $F_1,\ldots,F_N$ ein volles System durch die endlich vielen Invarianten $(J,PJ)$ gegeben ist, wo $PJ$ alle durch Polarprozesse $P$ aus $J$ ableitbaren Invarianten bedeutet.}

In \NFolio{8}{95}der Tat wird jede rationalzahlige Simultaninvariante $S$ von $(F)$ eine in jeder der $N$ Reihen $A_1,\ldots,A_N$ homogene Form --- mit rationalen Zahlenkoeffizienten ---, auf die sich somit die Identität (1) anwenden läßt. Da die Anwendung der Polarprozesse $P$ auf $S$ bekanntlich wieder Invarianten erzeugt, werden auch die Formen $Z$ wieder Invarianten, und zwar Simultaninvarianten von $F_1,
\ldots,F_n$, da sie nur noch die Reihen $A_1,
\ldots,A_n$ enthalten; sie sind also nach Voraussetzung ganze rationale Funktionen der Invarianten $(J)$. Somit geht die Identität (1) über in:
\[
  S=\sum PY
\]
wo die $Y$ Potenzprodukte der Invarianten $(J)$ bedeuten. Die wirkliche Ausführung der Prozesse $P$ auf $Y$ besteht aber nach der Definition von $P$ in der sukzessiven, endlich oft wiederholten Ausführung der einfachen Polaroperationen $P_{hk}$, die nach der Differentiationsregel für Produkte auf Summen von Produkten aus Invarianten $(J)$ und $(PJ)$ führen. Das gleiche gilt für die Anwendung von $P_{hk}$ auf ein Produkt aus $(J)$ und $(PJ)$, und somit liefert auch $PY$ nur ganze rationale Verbindungen von $(J,PJ)$. \emph{Die ganze rationale Darstellbarkeit aller Invarianten $S$ durch $(J,PJ)$ ist damit bewiesen.}

\subsection*{II.}
Dem Beweis des Reduktionssatzes schicken wir einiges über lineare Formenscharen voraus. Unter einer \emph{linearen Formenschar in $K$} verstehen wir dabei ein System von Formen gleicher Dimension von der Vollständigkeit, daß neben $\theta_1$ und $\theta_2$ stets auch $c_1\theta_1+c_2\theta_2$ zum System gehört, wo $c_1,c_2$ Größen eines vorgegebenen Rationalitätsbereichs $K$ sind, und $K$ den Koeffizientenbereich der $\theta$ enthält. Unter diesen Formen gibt es stets eine endliche Anzahl --- etwa $\rho$ --- linear unabhängige in $K$, während je $\rho+1$ Formen einer linearen Relation mit Koeffizienten aus $K$ genügen; die Schar hat den \emph{Rang $\rho$} in bezug auf $K$.\NoetherSrcNote{*)}{Allgemeinere lineare Formenscharen --- deren Rang nicht endlich zu sein braucht --- erhält man, indem man die Beschränkung der gleichen Dimension fallen läßt, oder auch die Beschränkung daß $K$ den Koeffizientenbereich der $\theta$ enthält.} Es gilt die leicht einzusehende \emph{Tatsache}: Sind $\mathfrak L$ und $\mathfrak T$ zwei lineare Scharen in $K$ von gleichem Rang $\rho$, und ist $\mathfrak T$ eine Teilschar von $\mathfrak L$, so sind $\mathfrak L$ und $\mathfrak T$ identisch (äquivalent).

Dies vorausgeschickt, gehen wir zum Reduktionssatz über. Nun geht die Identität (in I)
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
in eine analoge \NFolio{8}{96}für $P\theta$ über, wenn man auf beiden Seiten denselben Polarprozeß $P$ anwendet; der Reduktionssatz gibt also gleichzeitig eine Darstellung \emph{aller} Polaren von $\theta$ durch Summen der speziellen Polaren $PZ$. Da andererseits diese speziellen Polaren sicher in der Gesamtheit aller enthalten sind, \emph{sagt also der Reduktionssatz die Äquivalenz dieser beiden linearen Formenscharen aus}; insbesondere auch die Äquivalenz derjenigen Teilscharen, deren Formen in jeder \emph{einzelnen} Reihe gleicher Dimension wie $\theta$ sind. Zum Nachweis dieser Äquivalenz fügen wir noch eine durch die Formen $Z$ bedingte Zwischenschar ein. Wir geben der Einfachheit halber den \emph{Beweis zunächst im Falle dreier binärer Reihen $(N=3,n=2)$}, um dann den parallel laufenden allgemeinen Beweis kurz anzudeuten.

Sei also $\theta(x,y,z)$ bzw. von den Dimensionen $\alpha,\beta,p$ in den Reihen
\[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\]
die Koeffizienten von $\theta$ sollen vorerst Unbestimmte $a$ (oder auch rationale Zahlen) sein. Dann betrachten wir die drei linearen Formenscharen:

1. Die Schar $\mathfrak L$, bestehend aus allen Formen $f(x,y,z)$, die aus $\theta$ durch Polarprozesse $P$ hervorgegangen und in den einzelnen Reihen $x,y,z$ von gleicher Dimension wie $\theta$ sind; $\mathfrak L$ enthält insbesondere auch $\theta$. Indem man $f(x,y,z)$ als Formen von $x,y,z$ und den Unbestimmten $a$ betrachtet, ist der Koeffizientenbereich durch den Körper $R$ der rationalen Zahlen gegeben; auch für $K$ muß $R$ genommen werden, da nur bei rationalzahligem $c_1,c_2$ auch $c_1P_1+c_2P_2$ wieder ein Prozeß $P$ wird; $\mathfrak L$ sei vom Rang $\rho$ in bezug auf $R$.

2. Die Schar $\mathfrak S$, bestehend aus allen Formen $g(\lambda;x,y)$, die definiert sind durch
\[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\]
oder, durch Polarprozesse ausgedrückt:
\[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p
\end{aligned}
\]
wobei man hat:
\[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\]
\srcfntext{*)}{Es bedeutet wie in I:
\[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\]
also speziell:
\[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2};
\]
\[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]}
Durch die $g_i(xy)$ sind somit Formen $Z$ der Identität (1) gegeben: Die $g$ sind \NFolio{8}{97}rationalzahlige Formen in $x,y,\lambda$ und den Unbestimmten $a$; $\mathfrak S$ sei vom Rang $\sigma$ in bezug auf $R$.

3. Die Schar $\mathfrak T$, die aus $\mathfrak S$ durch den inversen Polarprozeß hervorgeht, wie $\mathfrak S$ aus $\mathfrak L$; die Formen $h$ von $\mathfrak T$ sind definiert durch
\[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\]
wobei nach 2. gilt:
\[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\]
Die einzelnen $h_i$ und folglich auch $h$ sind also Formen $PZ$ und deren Summen; $\mathfrak T$ sei vom Rang $\tau$ in bezug auf $R$.

Wie die Konstruktion der Formen $h(x,y,z)$ von $\mathfrak T$ zeigt, sind diese durch Polarprozesse $P$ aus $\theta$ hervorgegangen, und in den Reihen $x,y,z$ einzeln gleicher Dimension wie $\theta$; \emph{die Schar $\mathfrak T$ bildet somit eine Teilschar von $\mathfrak L$}, und nach der oben erwähnten Tatsache ist zum Nachweis der Äquivalenz nur noch die Gleichheit des Ranges nachzuweisen. Bei diesem Nachweis wird von der speziellen Struktur der $f(xyz)$ --- Polaren ein und derselben Form $\theta$ --- nicht mehr Gebrauch gemacht.

\emph{a) Zum Vergleich des Ranges von $\mathfrak L$ und $\mathfrak S$ dient der Hilfssatz a): Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ folgt notwendig $f(x,y,z)=0$.} Dies ergibt sich unmittelbar aus der zwischen drei binären Reihen bestehenden identischen Relation:
\[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{wo }(xy)=(x_1y_2-x_2y_1)\cdots,
\]
die zur Folge hat:
\[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\]
Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ (identisch in $\lambda$) ergibt sich somit, wie die Substitution $\lambda_1=(zy)$, $\lambda_2=(xz)$ zeigt, da $(xy)\ne0$ --- notwendig $f(x,y,z)=0$.

Nach diesem Hilfssatz \emph{herrscht zwischen den Formen aus $\mathfrak S$ und aus $\mathfrak L$ ein-eindeutiges Entsprechen}. Aus
\[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy);\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\]
folgt nämlich notwendig:
\[
  f_1(xyz)=f_2(xyz).
\]
Es bleibt weiter \emph{jede Relation in $\mathfrak S$ auch zwischen den eindeutig entsprechenden Formen in $\mathfrak L$ erhalten (und umgekehrt)}. Denn aus
\[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\]
folgt nach dem Hilfssatz notwendig:
\[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\]
\emph{Damit ist die Gleichheit des Ranges von $\mathfrak L$ und $\mathfrak S$ bewiesen; $\rho=\sigma$.}

\emph{b) Zum Vergleich des Ranges von $\mathfrak S$ und $\mathfrak T$ dient entsprechend der Hilfssatz b): Aus $h(x,y,z)=0$ folgt notwendig $g(\lambda;xy)=0$.} Zum Beweise \NFolio{8}{98}bedenken wir, daß nach 3. $h(x,y,z)=0$ gleichbedeutend ist mit dem Verschwinden der einzelnen Potenzprodukte
\[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p)
\]
woraus durch weiteres Differenzieren auch das Verschwinden der Potenzprodukte
\[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy)
\end{aligned}
\]
folgt. Mithin verschwindet auch jede lineare Kombination dieser Potenzprodukte, daher jede Form
\[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\]
Wählt man $f$ speziell so, daß man hat:
\[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),
\]
so kommt also auch:
\[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\]
oder --- wenn man setzt:
\[
  g(\lambda,xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\]
wo also die $G_i$ rationalzahlige Linearformen der Unbestimmten $a$ sind ---
\[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0
\]
und folglich $g(\lambda;xy)=0$.

Aus Hilfssatz b) folgt genau wie in a) \emph{die Gleichheit des Ranges von $\mathfrak S$ und $\mathfrak T$; $\sigma=\tau$.}

Mithin hat man nach a) und b): $\rho=\tau$; und damit ist --- da $\mathfrak T$ Teilschar von $\mathfrak L$ --- die Äquivalenz dieser beiden linearen Scharen bewiesen. Es läßt sich also jede Form aus $\mathfrak L$, insbesondere auch $\theta$, darstellen als lineare, rationalzahlige Kombination von $\rho$ linearunabhängigen Formen $h(x,y,z)$:
\[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\]
Diese für unbestimmte Koeffizienten $a$ von $\theta$ abgeleitete Identität bleibt aber erhalten, wenn man die Unbestimmten $a$ durch Größen irgendeines Rationalitätsbereichs ersetzt, und \emph{der Reduktionssatz ist somit im Falle dreier binären Reihen allgemein bewiesen.}

Der allgemeine Beweis, für $N$ Reihen von je $n$ Variabeln, \NFolio{8}{99}läuft nun völlig parallel. Es sei $\theta(A)$ bzw. von der Dimension $\alpha_i$ in der Reihe $A_i$. Dann betrachten wir wieder die drei linearen Formenscharen:

1. die Schar $\mathfrak L$, bestehend aus allen Formen $f(A)$, die aus $\theta(A)$ durch Polarprozesse $P$ hervorgegangen, und in jeder einzelnen Reihe $A_i$ von gleicher Dimension wie $\theta(A)$ sind;

2. die Schar $\mathfrak S$, bestehend aus allen Formen $g(\lambda;A_1\cdots A_n)$, die aus $f(A)$ durch die Substitutionen:
\[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n
\end{aligned}
\]
hervorgehen; dabei sind durch die Koeffizienten der einzelnen Potenzprodukte der $\lambda$ in $g(\lambda;A_1\cdots A_n)$ Formen $Z$ der Identität (1) gegeben;

3. die Schar $\mathfrak T$, bestehend aus allen Formen $h(A)$, die definiert sind durch:
\[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n);
\end{aligned}
\]
$h(A)$ ist eine Summe von Formen $PZ$.

Nun bleibt wegen der zwischen je $n+1$ Reihen bestehenden identischen Relation Hilfssatz a) erhalten; ebenso gilt Hilfssatz b), bei dessen Beweis die Variabelnzahl gar nicht in Betracht kam. $\mathfrak L$ und $\mathfrak T$ sind also von gleichem Rang, und --- da $\mathfrak T$ Teilschar von $\mathfrak L$ --- identisch. Somit gilt die Identität
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
für unbestimmte Koeffizienten, und folglich für Größen eines beliebigen Rationalitätsbereichs als Koeffizienten; \emph{der Reduktionssatz ist damit allgemein bewiesen.}

\subsection*{III.}
Wir zeigen noch kurz, wie durch analoge Überlegungen auch die \emph{allgemeine Reihenentwicklung} (für $N\le n$) gewonnen wird. Es sei $Z$ eine einzeln homogene Form der $n$ Reihen $A_1\cdots
A_n$ von je $n$ Größen; und $\Delta$ die Determinante dieser Reihen. Dann beweisen wir vorerst die (1) entsprechende Identität:
\begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation}
wo die Formen $H$ nur noch die Reihen $A_1\cdots A_{n-1}$ enthalten, und aus $Z$ durch Prozesse $P$ abgeleitet sind.

Der Beweis beruht in der Umwandlung der in II. abgeleiteten Relationen in Kongruenzen mod $\Delta$. Der Einfachheit halber seien \emph{drei ternäre Reihen} $x,y,z$ \NFolio{8}{100}zugrunde gelegt; die Koeffizienten seien als Unbestimmte vorausgesetzt.

Die drei linearen Scharen $\mathfrak L,\mathfrak S,\mathfrak T$ seien wie in II. im Fall der binären Reihen definiert; ihr Rang sei $\rho,\sigma,\tau$; während $\rho^*$ und $\tau^*$ den Rang von $\mathfrak L$ und $\mathfrak T$ mod $\Delta$ bezeichnen (d. h. es gibt $\rho^*$, aber nicht $\rho^*+1$ Formen aus $\mathfrak L$, die linearunabhängig mod $\Delta$ sind). Dann gilt wie in II. der

\emph{Hilfssatz a): Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ folgt notwendig $f(xyz)\equiv0\pmod{\Delta}$ (und umgekehrt).} Es herrscht nämlich vermöge der zwischen vier ternären Reihen bestehenden Relation:
\[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{wo }\Delta_1=(yzt)\cdots,
\]
stets zwischen drei ternären Reihen eine lineare Relation mod $\Delta$:
\[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta};
\]
und man hat folglich wie in II:
\[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\]
Aus $f(x,y,\lambda_1x+\lambda_2y)=0$ (ident. in $\lambda$) folgt somit --- da $\Delta$ irreduzibel und $\Delta_3$ nicht durch $\Delta$ teilbar --- notwendig $f(x,y,z)\equiv0\pmod{\Delta}$. Die Umkehrung ist wegen $\Delta(x,y,\lambda_1x+\lambda_2y)=0$ klar. Hieraus schließt man wie in II.: $\rho^*=\sigma$.

Hilfssatz b) bleibt mit Beweis erhalten und man hat somit: $\sigma=\tau$.

Zum Nachweis $\tau=\tau^*$ dient der

\emph{Hilfssatz c): Aus $h(x,y,z)\equiv0\pmod{\Delta}$ folgt notwendig $h(x,y,z)=0$.}
$h(x,y,z)$ verschwindet nämlich als Polare bei Anwendung des bekannten $\Omega$-Prozesses, was sich audrückt\Sic{54} durch die Differentialgleichung:
\[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(xyz)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\]
\srcfntext{*)}{Man hat nach 3.:
\[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta)
\]
und $\Omega(h)$ verschwindet also wegen des Verschwindens des Determinantenfaktors.}
Hat man nun: $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$, so verschwindet durch weiteres Differenzieren auch:
\[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)\Sic{55}
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z),
\]
und folglich $h(x,y,z)$. Somit hat man $\rho^*=\sigma=\tau=\tau^*$, und da $\mathfrak T$ Teilschar von $\mathfrak L$, \emph{ist die Identität (2) bewiesen}; eine entsprechende Überlegung ergibt den Beweis bei $n$ Variabeln.

Indem man die Identität (2) \NFolio{8}{101}auf den Multiplikator von $\Delta$ anwendet, kommt eine Entwicklung:
\[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\]
wo die $\varphi_i$ einzeln bei Anwendung des $\Omega$-Prozesses verschwinden. Die $i$malige Wiederholung des Prozesses ergibt somit --- da man allgemein hat: $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ ---:
\[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\]
andererseits hat man nach (2):
\[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\]
wo die $H_i$ ebenso aus der Form $\Omega^i(Z)$ abgeleitet sind wie $H$ aus $Z$. Nach Hilfssatz c) (in der Ausdehnung auf $n$ Variable) kommt somit: $\varphi_i=\sum PH_i$, und folglich:
\begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation}
\emph{als allgemeinste Reihenentwicklung einer Form von $n$ Reihen von je $n$ Variabeln nach Polaren von Formen von nur $n-1$ Reihen.}

Die Reihenentwicklung für Formen von $N$ Reihen von $n$ Variabeln $(N<n)$ gewinnt man daraus bekanntlich durch eine einfache Substitution. Wir setzen (für $N=3$, $n>3$):
\[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z
\]
und entwickeln $H(u,v,w)=Z(\xi,\eta,\zeta)$ nach (3). Man hat dann, da $\xi,\eta,\zeta$ nur in den Verbindungen $u,v,w$ auftreten:
\[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots;
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\]
Vermöge der Spezialisierung: $\xi_1=\eta_2=\zeta_3=1$; $\xi_2=\xi_3=\cdots=\zeta_2=0$ geht $H(u,v,w)$ über in $H(x,y,z)$, $\nabla_{uvw}(xyz)$ bis auf einen Zahlfaktor in $\nabla_{xyz}(xyz)=\nabla_{xyz}$, da die Anwendung von $(y\partial/\partial x)$ usw. auf die Determinanten $(xyz)_{ikl}$ diese zum Verschwinden bringt. Da Entsprechendes auch bei $N$ Reihen gilt, folgt somit aus (3) eine Entwicklung:
\begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation}
wo die $\Phi_i$ aus $\nabla^i_{A_1\ldots A_N}H$ durch Prozesse $P$ hervorgegangen und nur noch die Reihen $A_1\cdots
A_{N-1}$ enthalten, abgesehen von den in $\nabla^i$ auftretenden Determinantenverbindungen --- die wie erwähnt bei der Polarisation nicht in Betracht kommen.

Ersetzt \NFolio{8}{102}man daher diese Determinanten in $\nabla^i$ durch Unbestimmte $p$, so kann man die entstehenden Formen wieder nach (4) entwickeln; und erhält so schließlich eine Entwicklung
\begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=\text{Determinanten der }A_1\cdots A_N},
\tag{5}
\end{equation}
wo die $\psi$ aus der Ausgangsform durch Prozesse $P$ und $\nabla_{A_1\ldots A_N}(p)$, $\nabla_{A_1\ldots A_{N-1}}(p)$ usw. hervorgehen. Mit diesen Entwicklungen und ihren Kombiuationen\Sic{56} --- indem man etwa auf die in (1) auftretenden Formen $Z$ (3) und hierauf (4) und (5) anwendet --- \emph{sind alle bekannten Entwicklungen für Formen von beliebig vielen Reihen von je $n$ kogredienten Variabeln erschöpft}.

Erlangen, 5. Januar 1915.

\PaperStart{9}{1916}{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen}\NFolio{9}{103}
\setcounter{footnote}{0}

\section*{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen.}
\begin{center}
Von Emmy Noether in Erlangen.\par
\vspace{1.2em}
Math. Ann. 77 (1916), S. 103--128
\end{center}

Vermöge des Wohlordnungssatzes hat E. Zermelo einen Bereich von
\glqq{}ganzen transzendenten Zahlen\grqq{} konstruiert, d. h. einen Zahlbereich
$\mathfrak G$, dem die folgenden \emph{abstrakten} Eigenschaften zukommen:
\begin{enumerate}
\item[I.] Summe, Differenz und Produkt zweier Zahlen aus $\mathfrak G$ ist wieder
eine Zahl aus $\mathfrak G$.
\item[II.] Jede reelle oder komplexe Zahl ist Quotient zweier Zahlen aus $\mathfrak G$.
\item[III.] Jede ganze rationale (bzw. algebraische) Zahl ist Element von $\mathfrak G$.
\item[IV.] Keine nicht-ganze rationale (bzw. algebraische) Zahl gehört zu
$\mathfrak G$.\srcfn{*)}{E. Zermelo, Über ganze transzendente Zahlen,
Math. Ann. 75, S. [434] (1914).}
\end{enumerate}

Die Konstruktion beruht darauf, daß der Wohlordnungssatz die Existenz
einer \emph{algebraischen Basis} aller Zahlen erkennen läßt; d. h. eines
\emph{Systems} $\mathsf{H}$ \emph{von Zahlen} $\eta$, \emph{zwischen denen keine
algebraischen Beziehungen bestehen, welche aber alle übrigen Zahlen algebraisch
auszudrücken gestatten}. Diese Basiszahlen $\eta$ lassen sich wegen der
algebraischen Unabhängigkeit als \emph{Unbestimmte} auffassen, und der gesuchte
Bereich geht somit über in einen \emph{Integritätsbereich aus rationalen und
algebraischen Funktionen von Unbestimmten} $\eta$\srcfn{**)}{Aus diesem Grunde
laufen die Überlegungen der vorliegenden Arbeit teilweise parallel denjenigen
der früheren Arbeit der Verf.: Körper und Systeme rationaler Funktionen,
Math. Ann. 76, S. 161 (1915).}, deren Koeffizienten dem Körper $\mathsf{K}$ aller
algebraischen Zahlen angehören. Der spezielle, von Zermelo konstruierte
Bereich $\mathfrak G_\eta$ ist dann durch die folgenden \emph{Basiseigenschaften}
charakterisiert:

$\mathfrak G_\eta$ enthält:
\begin{enumerate}
\item[1)] alle Basiszahlen $\eta$,
\item[2)] alle Polynome der $\eta$ mit ganzzahligen\srcfn{***)}{Unter
\glqq{}ganzzahlig\grqq{} soll durchweg verstanden werden, daß die Koeffizienten dem
Integritätsbereich $[\mathsf{K}]$ \emph{aller \protect\Example{34}ganzen algebraischen Zahlen} angehören. Zur
Definition von $\mathfrak G_\eta$ würde es bei 1) bis 5) auch genügen, nur
ganze rationale Zahlkoeffizienten in Betracht zu ziehen; für allgemeinere
Bereiche würden aber dann die Basiseigenschaften weniger einfach werden.}
Koeffizienten,
\item[3)] alle ganzen algebraischen Funktionen der $\eta$ mit ganzzahligen
Koeffizienten.
\end{enumerate}
$\mathfrak G_\eta$ schließt aus:
\begin{enumerate}
\item[4)] alle rational-gebrochenen Funktionen der $\eta$ mit ganzzahligen
Koeffizienten,
\item[5)] alle algebraisch-gebrochenen Funktionen der $\eta$ mit ganzzahligen
Koeffizienten.\srcfn{*)}{Zermelo, a. a. O., \S~3.}
\end{enumerate}

Nun zeigt sich leicht (vgl. \NFolio{9}{104}die Beispiele in \S~2 und 3), daß es von dem
Zermeloschen Bereich $\mathfrak G_\eta$ \emph{wesentlich verschiedene}
Bereiche $\mathfrak G$ gibt --- d. h. Bereiche $\mathfrak G$, denen bei
\emph{keiner Wohlordnung} alle Basiseigenschaften 1) bis 5) zukommen, und die
sich folglich bei keiner Wohlordnung durch die Zermelosche Konstruktion
erzeugen lassen; mit andern Worten: es gibt Bereiche $\mathfrak G$, die sich
\emph{nicht} eineindeutig und isomorph auf $\mathfrak G_\eta$ abbilden lassen.
Somit entsteht die Frage nach den \emph{allgemeinsten Bereichen aus ganzen
transzendenten Zahlen}, die im folgenden vollständig beantwortet wird.

Hierzu ist vorerst festzustellen, welche der Basiseigenschaften Folgen der
abstrakten Definitionseigenschaften, und welche durch die spezielle Konstruktion
bedingt sind. Es zeigt sich (\S~1), daß zu jedem vorgegebenen Bereich
$\mathfrak G$ eine Wohlordnung existiert, so daß die Basiseigenschaften 1) und
2) erfüllt sind; \emph{jeder Bereich $\mathfrak G$ läßt sich somit vermöge
einer algebraischen Basis aller Zahlen konstruieren}. Von den weiteren
Basiseigenschaften braucht keine erfüllt zu sein (\S~2 und 3). Daraus folgt
insbesondere, daß eine weitere abstrakte Eigenschaft des Zermeloschen Bereichs
nicht allen Bereichen $\mathfrak G$ zukommt: Die \emph{algebraisch-ganze
Abgeschlossenheit}. Sie läßt sich so formulieren:
\begin{enumerate}
\item[V.] Jede von endlich vielen Zahlen aus $\mathfrak G$ algebraisch-ganz
und ganzzahlig abhängende Zahl gehört zu $\mathfrak G$.
\end{enumerate}

Die speziellen Bereiche, denen neben I---IV auch V zukommt, seien als Bereiche
$\mathfrak H$ aus \emph{algebraisch-ganzen transzendenten} Zahlen bezeichnet.
Für die allgemeinsten Bereiche $\mathfrak H$ ergeben sich die einfachen
Resultate (\S~4):
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller vermöge der gleichen Basis $\mathsf{H}$
konstruierbaren Bereiche $\mathfrak H$ ist gegeben durch alle ganzen
algebraischen Funktionen der Basis --- also durch den Zermeloschen Bereich
$\mathfrak G_\eta$, der selbst ein Bereich $\mathfrak H$ ist.} (Damit ist
zugleich eine abstrakte Charakterisierung des Zermeloschen Bereichs gewonnen.)
\item[b)] \emph{Jeder Bereich $\mathfrak H$ entsteht durch algebraisch-ganze
Adjunktion\srcfn{**)}{Erklärung des Ausdrucks in \S~4.} eines beliebigen Systems
$\mathfrak S(\eta)$ zu $\mathfrak G_\eta$, wobei $\mathfrak S(\eta)$ nur der
einen Bedingung zu genügen hat, daß durch die Adjunktion keine
algebraisch-gebrochene Zahl in den Bereich eintritt.}
\end{enumerate}

Weniger einfach sind die Resultate für die allgemeinsten Bereiche $\mathfrak G$
\NFolio{9}{105}bei Zugrundelegung einer algebraischen Basis. Hier ist der Durchschnitt aller
Bereiche $\mathfrak G$ selbst kein Bereich $\mathfrak G$; und auch die
Konstruktion der allgemeinsten Bereiche ist infolgedessen schwieriger zu
übersehen (\S~5).

Um analoge Resultate wie für die Bereiche $\mathfrak H$ zu erhalten, wird die
algebraische Basis ersetzt durch eine \emph{rationale Basis} $\Theta$ --- d. h.
durch ein \emph{System} $\Theta$ \emph{von Zahlen} $\vartheta$, \emph{welche
alle Zahlen rational auszudrücken gestatten, während bei mindestens einer
Wohlordnung keine Basiszahl sich rational durch endlich viele vorangehende
darstellen läßt}. Dieser rationalen Basis $\Theta$ muß noch die Nebenbedingung
auferlegt werden, daß der aus allen ganzzahligen Polynomen der $\vartheta$
bestehende Integritätsbereich $[\Theta]$ keine algebraisch-gebrochene Zahl
enthält. (Die Konstruktion einer solchen Basis mit Nebenbedingung wird in \S~7
gezeigt.) Dann ergeben sich für die allgemeinsten Bereiche $\mathfrak G$ ---
die man auch als Bereiche aus \emph{rational-ganzen transzendenten} Zahlen
bezeichnen könnte --- wieder die einfachen Resultate (\S~6):
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller vermöge der gleichen rationalen Basis
$\Theta$ konstruierbaren Bereiche $\mathfrak G$ ist gegeben durch alle ganzen
rationalen Funktionen der Basis --- also durch den Bereich $[\Theta]$, der selbst
ein Bereich $\mathfrak G$ ist.}
\item[b)] \emph{Jeder Bereich $\mathfrak G$ entsteht durch rational-ganze
Adjunktion eines beliebigen Systems $\mathfrak S(\vartheta)$ zu $[\Theta]$,
wobei $\mathfrak S(\vartheta)$ nur der einen Bedingung zu genügen hat, daß durch
die Adjunktion keine algebraisch-gebrochene Zahl in den Bereich eintritt.}
\end{enumerate}

Um vollständige Analogie mit den Bereichen $\mathfrak H$ zu haben, müßte man
in die Definitionseigenschaften III und IV für die Bereiche $\mathfrak G$ die
\emph{algebraischen} Zahlen nicht mit aufnehmen. Bei dieser Modifikation von III und
IV ist die Konstruktion der ganzen Elemente mittels einer rationalen Basis auf
jeden \emph{beliebigen} Körper übertragbar (\S~10), während die Zermelosche
Konstruktion die algebraische Abgeschlossenheit des Körpers zur Voraussetzung
hat.

\emph{Durchläuft $\mathsf{H}$ jede algebraische, bzw. $\Theta$ jede der Nebenbedingung
genügende rationale Basis, so ergeben die Resultate} a) \emph{und} b) \emph{die Gesamtheit
aller Bereiche $\mathfrak H$ und $\mathfrak G$.} Faßt man alle isomorphen
Bereiche zu einer Klasse zusammen, so läßt sich aus dieser Gesamtheit eine
Teilmenge herausgreifen, die die Gesamtheit aller --- nach \S~9 mindestens
abzählbar unendlich vielen --- Klassen repräsentiert (\S~8).

\par\Needspace{5.8\baselineskip}\begin{center}\S~1.\\[0.3em]\textbf{Nachweis der Basiseigenschaften 1) und 2) für alle Bereiche
$\mathfrak G$.}\end{center}\nopagebreak[4]

Es \NFolio{9}{106}sei $\mathfrak G$ irgend ein vorgegebener Bereich aus ganzen transzendenten
Zahlen, dem also die abstrakten Eigenschaften I---IV zukommen. Nach dem von
E. Zermelo --- auf den Körper aller komplexen Zahlen --- angewandten Verfahren
greifen wir aus $\mathfrak G$ eine \emph{algebraische Basis} $\mathsf{H}$ \emph{aller
Zahlen aus $\mathfrak G$} heraus. Da nach II sich \emph{jede} reelle oder
komplexe Zahl als Quotient zweier Zahlen aus $\mathfrak G$ darstellen läßt, ist
$\mathsf{H}$ zugleich eine algebraische Basis \emph{aller} Zahlen. Zu jedem vorgegebenen
Bereich $\mathfrak G$ läßt sich also die algebraische Basis aller Zahlen so
wählen, daß sie zu $\mathfrak G$ gehört, daß somit die \emph{Basiseigenschaft} 1) \emph{%
erfüllt ist.} $\mathfrak G$ enthält ferner nach III den Integritätsbereich $[\mathsf{K}]$
aller ganzen algebraischen Zahlen, und somit nach I auch alle Polynome der
Basisgrößen $\eta$ mit Koeffizienten aus $[\mathsf{K}]$, d. h. alle ganzzahligen Polynome
der $\eta$, die den Integritätsbereich $[\mathsf{H}]$ bilden. Es ist also auch die
\emph{Basiseigenschaft} 2) \emph{immer erfüllt;} d. h. \emph{jeder Bereich
$\mathfrak G$ läßt sich vermöge einer algebraischen Basis $\mathsf{H}$ aller Zahlen
konstruieren derart, daß $\mathfrak G$ den Integritätsbereich $[\mathsf{H}]$ als Teiler
enthält.}

\srcspaced{Bemerkung:} Natürlich kann man trotzdem, ausgehend von einer Basis $\mathsf{H}$,
einen Bereich $\mathfrak G$ konstruieren, dem die Basiseigenschaften 1) und 2)
nicht gerade in bezug auf $\mathsf{H}$ zukommen, sondern in bezug auf irgend eine andere
Basis $\mathsf{H}'$. Es gehe etwa $\mathfrak G'$ aus dem Zermeloschen Bereich
$\mathfrak G_\eta$ dadurch hervor, daß man in der ganzen Konstruktion irgend
eine Basisgröße $\eta$ durch ein Polynom $f(\eta)$ ersetzt. $\mathfrak G'$
enthält weder $\eta$, noch $[\mathsf{H}]$; ersetzt man aber in der Basis $\mathsf{H}$ die
Basisgröße $\eta$ durch $\zeta=f(\eta)$ --- wobei $\mathsf{H}$ wieder in eine algebraische
Basis $\mathsf{H}'$ übergeht ---, so sind die Basiseigenschaften 1) und 2) für
$\mathfrak G'$ in bezug auf $\mathsf{H}'$ erfüllt.

\par\Needspace{5.8\baselineskip}\begin{center}\S~2.\\[0.3em]\textbf{Ausschluß der Basiseigenschaften 4) und 5).}\end{center}\nopagebreak[4]

Es soll nun gezeigt werden, daß die Bereiche $\mathfrak G$ keiner der weiteren
Basiseigenschaften zu genügen brauchen. \srcspaced{Vorerst} sei 4) und 5) ausgeschlossen
dadurch, daß in der Zermeloschen Konstruktion der Integritätsbereich $[\mathsf{H}]$ durch
einen Bereich aus ganzen rationalen \glqq{}Funktionalen\grqq{} ersetzt wird.

Nach Weber\srcfn{*)}{H. Weber, Lehrbuch der Algebra. Kleine Ausgabe \S~96 und
97.} versteht man unter einem \emph{rationalen Funktional} jede rationale
Funktion mit rationalen Zahlkoeffizienten, in der folgenden eindeutig bestimmten
Darstellung:
\[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\]
wo $E_1$, $E_2$ zueinander teilerfremde, primitive Polynome mit ganzen
rationalen Zahlkoeffizienten, und $a$ eine positive rationale Zahl (der absolute
Betrag von $A$) bedeuten. Ist $a$ insbesondere eine \emph{ganze rationale} Zahl,
so heißt $A$ ein \emph{ganzes rationales Funktional}. \NFolio{9}{107}Als Spezialfall sind unter
den ganzen rationalen Funktionalen die ganzen rationalen Zahlen und die Polynome
mit ganzen rationalen Zahlkoeffizienten enthalten, während die rational
gebrochenen Zahlen und die Polynome mit rational gebrochenen Koeffizienten zu
den gebrochenen rationalen Funktionalen zu zählen sind.

\emph{Der Bereich $\mathfrak G$ möge nun aus der Gesamtheit $\mathfrak J$ aller
ganzen rationalen Funktionale von je endlich vielen Basisgrößen $\eta$ bestehen,
und aus allen Funktionen die algebraisch-ganz von $\mathfrak J$ abhängen} ---
d. h. die \emph{irgend} einer Gleichung genügen, deren höchster Koeffizient die Einheit,
deren übrige Koeffizienten ganze rationale Funktionale sind.

Der Nachweis der Eigenschaften I---IV für $\mathfrak G$ läuft dem entsprechenden
bei Zermelo genau parallel und sei kurz angedeutet. Vorerst ist II und III klar,
da $\mathfrak G$ den Zermeloschen Bereich $\mathfrak G_\eta$ als Teiler
enthält. Nach dem Gaußschen Satze über Polynome mit ganzen rationalen
Zahlkoeffizienten sind ferner Summe, Differenz und Produkt von ganzen rationalen
Funktionalen wieder \emph{ganze} rationale Funktionale; $\mathfrak J$ bildet
somit einen Integritätsbereich; nach bekannten Schlüssen\srcfn{*)}{Vgl. etwa
Weber, \S~97, 8.} wird daher auch $\mathfrak G$ ein Integritätsbereich, womit I
erfüllt ist. Ferner folgen aus dem erweiterten Gaußschen Satze\srcfn{**)}{Weber,
\S~20, 5.} die beiden Hilfssätze: \glqq{}Hängt $z$ algebraisch-ganz von $\mathfrak J$
vermöge \emph{irgend} einer Gleichung ab, so auch vermöge der
\emph{irreduziblen} Gleichung, der $z$ in bezug auf den Körper aller rationalen
Funktionale genügt\grqq{}\srcfn{***)}{Vgl. Weber, \S~97, 4.} und \glqq{}die in bezug auf den
Körper aller rationalen Zahlen irreduzible Gleichung, der eine algebraische Zahl
genügt, ist auch irreduzibel in bezug auf den Körper aller rationalen
Funktionale.\grqq{} Somit kann $\mathfrak G$ keine gebrochene algebraische Zahl
enthalten; womit IV und also alle abstrakten Eigenschaften I---IV als erfüllt
nachgewiesen sind.

\emph{Dagegen läßt sich bei keiner Wohlordnung eine Basis aus $\mathfrak G$
herausgreifen derart, daß $\mathfrak G$ alle rational- und
algebraisch-gebrochenen Funktionen der Basisgrößen ausschließt.} Denn sei
$z(\eta)$ irgend eine als Basisgröße zu wählende Funktion des Bereichs, also
definiert durch eine Gleichung:
\[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\]
wo
$A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}$
ganze rationale Funktionale sind, so gehört die Funktion
$\frac{a_k}{z}$ zu $\mathfrak G$, und ebenso
$\frac{a_k}{\sqrt z}$, $\frac{a_k}{\sqrt[3]z}$ usw.\srcfn{*)}{Ganz analog läßt
sich \emph{jede} algebraische Funktion der $\eta$ durch Multiplikation mit einer ganzen
rationalen Zahl in eine Größe des Funktionalbereichs $\mathfrak G$ verwandeln.
Diesem Bereich kommt also die Eigenschaft zu, daß sich \emph{jede komplexe Zahl
als Quotient einer Größe aus $\mathfrak G$ und einer ganzen rationalen Zahl
darstellen läßt} --- in Analogie mit den algebraischen Zahlen.} Damit sind also
die \emph{Basiseigenschaften} 4) \emph{und} 5) \emph{für die Gesamtheit der Bereiche
$\mathfrak G$ ausgeschlossen.}

\srcspaced{Bemerkung:} \NFolio{9}{108}Ein Beispiel in \S~3 wird zeigen, daß $\mathfrak G$ auch bei
jeder Wohlordnung \emph{rational-gebrochene Funktionale} enthalten kann, ohne eine
rational- oder algebraisch-gebrochene Zahl zu enthalten.

\par\Needspace{5.8\baselineskip}\begin{center}\S~3.\\[0.3em]\textbf{Ausschluß der Basiseigenschaft 3).}\end{center}\nopagebreak[4]

Zum Ausschluß der Basiseigenschaft 3) dient ein verallgemeinerter
\emph{Modulbereich}, bei dem als Argumente der Polynome des Bereichs nicht mehr
die Unbestimmten, sondern alle ganzen algebraischen Funktionen der
Unbestimmten\srcfn{**)}{Unter \glqq{}ganzen algebraischen Funktionen\grqq{} seien immer solche
mit \emph{ganzzahligen} Koeffizienten verstanden; also Funktionen, die irgend
einer Gleichung genügen, deren höchster Koeffizient die Einheit, deren übrige
Koeffizienten Polynome der $\eta$ mit algebraisch-ganzen Zahlkoeffizienten ---
Polynome aus $[\mathsf{H}]$ --- sind. Insonderheit gehören alle Polynome aus $[\mathsf{H}]$ zu
den ganzen algebraischen Funktionen.} auftreten, während die Unbestimmten selbst
die Rolle der Modulbasis übernehmen.

\emph{$\mathfrak G$ bestehe aus allen Größen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\end{array}
\]
\emph{wobei $\alpha$ alle algebraisch-ganzen Zahlen,
$\eta_1\cdots \eta_t$ alle Basisgrößen und $g_1(\eta)\cdots g_t(\eta)$ bei
jeder festen Kombination $\eta_1\cdots\eta_t$ einzeln alle ganzen algebraischen
Funktionen der $\eta$ durchlaufe\Sic{57}.}\srcfn{***)}{Die Moduleigenschaft kommt den
Größen $z-\alpha$ zu.}

Daß die Eigenschaften I---IV für diesen Modulbereich erfüllt sind, ist leicht
nachzuweisen. Vorerst ist I erfüllt, da Summe, Differenz und Produkt zweier
Größen $z$ wieder von der Form (1) wird. $\mathfrak G$ enthält ferner alle
Basisgrößen $\eta$, außerdem alle Größen $\eta\cdot g(\eta)$, wo $g(\eta)$ alle
ganzen algebraischen Funktionen der $\eta$ durchläuft. Es lassen sich also alle
\emph{ganzen} algebraischen Funktionen der $\eta$, und somit alle algebraischen
Funktionen der $\eta$ überhaupt, als Quotienten zweier Größen aus $\mathfrak G$
darstellen, womit II nachgewiesen ist. In der Darstellung (1) sind weiter
insbesondere --- für $g_1=0\cdots g_t=0$ --- alle ganzen algebraischen Zahlen
enthalten; aber $z$ kann keiner gebrochenen algebraischen Zahl gleich werden.
Denn stellt $z$ eine algebraische Zahl $\beta$ dar, so folgt aus
\[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t
\]
\NFolio{9}{109}identisch in den $\eta$, notwendig $\beta=\alpha$. Dies zeigt die Spezialisierung
\[
 \eta_1=0\cdots \eta_t=0,
\]
bei der die Multiplikatoren $g_1(\eta)\cdots g_t(\eta)$ als \emph{ganze} algebraische
Funktionen endlich bleiben, da sie in \emph{ganze} algebraische Funktionen oder Zahlen
übergehen.\srcfn{*)}{Dieser ausführlichere Beweis für IV ist wegen des erweiterten
Beispiels am Schluß des Paragraphen gegeben. Hier würde die Bemerkung genügen,
daß $z$ nach Konstruktion eine \emph{ganze} algebraische Funktion ist.} Die Bedingungen
I---IV sind somit für $\mathfrak G$ erfüllt.

\emph{Dagegen läßt sich bei keiner Wohlordnung eine Basis aus $\mathfrak G$
herausgreifen derart, daß alle ganzen algebraischen Funktionen der Basisgrößen zu
$\mathfrak G$ gehörten.} Denn sei $z(\eta)$ irgend eine als Basisgröße zu
wählende Funktion des Bereichs --- die also die Unbestimmten $\eta$ wirklich
enthalten muß ---, so zeigen wir, daß die Funktionen
\(%
 \zeta=\sqrt[\nu]{z-\alpha}
\)
von einem gewissen endlichen, mit $z$ sich ändernden $\nu$ ab nicht mehr zu
$\mathfrak G$ gehören können.

Angenommen nämlich, $\zeta$ gehöre zu $\mathfrak G$, so wird es nach (1) von der
Form:
\[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\]
wo wieder $h_1(\eta)\cdots h_\tau(\eta)$ \emph{ganze} algebraische Funktionen der
$\eta$ sind; und $\eta_{i_1}\cdots\eta_{i_\tau}$ irgend welche Basisgrößen, die
insbesondere auch mit $\eta_1\cdots\eta_t$ übereinstimmen können. Hier ist
vorerst die ganze algebraische Zahl $\gamma$ gleich Null nachzuweisen. Es wird
nämlich --- da $h_1(\eta)\cdots h_\tau(\eta)$ \emph{ganze} algebraische Funktionen ---
$\zeta$ gleich $\gamma$ für
$\eta_{i_1}=0\cdots\eta_{i_\tau}=0$ bei beliebigen Werten der übrigen $\eta$;
insbesondere hat man also $\zeta$ gleich $\gamma$ für
\[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\]
Für diese Spezialisierung verschwindet aber nach (1) die Funktion $(z-\alpha)$
und mithin $\zeta$; folglich wird $\gamma=0$ und man hat:
\[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\]
Durch Erheben auf die $\nu^{\text{te}}$ Potenz ergibt sich hieraus:
\[
 \zeta^\nu=z-\alpha=F_\nu(\eta)
\]
wo $F_\nu(\eta)$ eine homogene --- nicht identisch verschwindende --- Form
$\nu^{\text{ter}}$ Dimension von $\eta_{i_1}\cdots\eta_{i_\tau}$ bedeutet, deren
Koeffizienten ganze algebraische Funktionen der $\eta$ sind. Nun genügt
$z-\alpha$, das nach (1) eine \emph{ganze} algebraische Funktion der $\eta$,
einer in bezug auf $[\mathsf{H}]$ irreduzibeln Gleichung
\[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\]
wo der letzte Koeffizient $C(\eta)$ --- das Produkt von $(z-\alpha)$ mit seinen
Konjugierten --- ein Polynom ist, dessen \emph{Grad} $\lambda$ sei. Andererseits
ergibt \NFolio{9}{110}sich aus $z-\alpha=F_\nu(\eta)$ durch Multiplikation von $F_\nu(\eta)$
mit den entsprechenden Konjugierten:
\[
 C(\eta)=G_{\nu\varkappa}(\eta),
\]
wo $G_{\nu\varkappa}(\eta)$ eine homogene Form $\nu\varkappa^{\text{ter}}$ Dimension von
$\eta_{i_1}\cdots\eta_{i_\tau}$ bedeutet, deren Koeffizienten Polynome der
$\eta$ sind. $G_{\nu\varkappa}$ ist also \emph{mindestens vom Grade} $\nu\varkappa$ in $\eta$
oder $\lambda\geqq\nu\varkappa$; d. h. \emph{die Funktionen
$\sqrt[\nu]{z-\alpha}$, für die $\nu>\frac{\lambda}{\varkappa}$, gehören nicht zu
$\mathfrak G$. Die Basiseigenschaft} 3) \emph{ist somit für die Gesamtheit der
Bereiche $\mathfrak G$ ausgeschlossen.}

\srcspaced{Bemerkung:} Eine geringfügige Verallgemeinerung des eben konstruierten
Bereichs führt zu einem Bereich $\mathfrak G$, der bei jeder Wohlordnung auch
\emph{gebrochene} Funktionale enthält. $\mathfrak G$ bestehe aus allen Größen
\[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\]
wo aber jetzt $\gamma(\eta)$ alle algebraisch-ganzen, aber \emph{nicht
notwendig ganzzahligen} Funktionen der $\eta$ durchlaufen. Der Nachweis der
Eigenschaften I---IV bleibt der gleiche wie oben. Da $\mathfrak G$ aber neben
jeder Funktion $z$ auch $a\cdot(z-\alpha)$ enthält, nur\Sic{58} $a$ eine beliebige
rationale oder algebraisch-gebrochene Zahl bedeutet, treten bei jeder Wohlordnung
auch gebrochene Funktionale auf.

\par\Needspace{5.8\baselineskip}\begin{center}\S~4.\\[0.3em]\textbf{Die allgemeinsten Bereiche aus algebraisch-ganzen
transzendenten Zahlen.}\end{center}\nopagebreak[4]

Zur bequemeren Formulierung des folgenden sei die Ausdrucksweise eingeführt:
\glqq{}\emph{Eine Größe $z$ hängt algebraisch-ganz von $\mathfrak T$ ab}\grqq{}, die besagt:
$z$ genügt \emph{irgend} einer Gleichung, deren höchster Koeffizient die Einheit,
deren übrige Koeffizienten ganzzahlige Polynome der Größen aus $\mathfrak T$
sind, wo $\mathfrak T$ irgend einen vorgegebenen Bereich bedeutet.\srcfn{*)}{Für
einen Integritätsbereich $\mathfrak T$ wird der höchste Koeffizient die Einheit,
die übrigen Koeffizienten Größen aus $\mathfrak T$.}

Ein Bereich $\mathfrak T$ heißt \emph{algebraisch-ganz abgeschlossen}, wenn er
die Bedingung erfüllt (vgl. Einleitung):
\begin{enumerate}
\item[V.] Jede Größe, die algebraisch-ganz von $\mathfrak T$ abhängt, gehört zu
$\mathfrak T$.
\end{enumerate}

Wir zeigen vorerst, daß die \emph{abstrakte Eigenschaft} V dem Zermeloschen
Bereich $\mathfrak G_\eta$ zukommt. Es möge eine Größe $z$ vermöge einer
Gleichung $f(z)=0$ algebraisch-ganz von $\mathfrak G_\eta$ abhängen; dann zeigt
die Multiplikation von $f(z)$ mit seinen in bezug auf $[\mathsf{H}]$ Konjugierten, daß
$z$ auch algebraisch-ganz von $[\mathsf{H}]$ abhängt und folglich zu $\mathfrak G_\eta$
gehört. Ebenso zeigt sich die algebraisch-ganze Abgeschlossenheit des in \S~2
betrachteten Funktionalbereichs.

Daß die Eigenschaft V nicht jedem Bereich $\mathfrak G$ zukommt, zeigt der in
\S~3 betrachtete Modulbereich, der ja die Basiseigenschaft 3) nicht besitzt. \NFolio{9}{111}Noch
genauer hat sich in \S~3 gezeigt, daß der Modulbereich in bezug auf \emph{kein
transzendentes} Element des Bereichs algebraisch-ganz abgeschlossen ist, während
dies natürlich nach III und IV in bezug auf \emph{jedes algebraische} Element des
Bereichs der Fall ist.

Dies führt dazu, aus der Gesamtheit der Bereiche $\mathfrak G$ vorerst
diejenigen herauszugreifen, denen auch noch die abstrakte Eigenschaft V zukommt
und die als \glqq{}\emph{Bereiche $\mathfrak H$ aus algebraisch-ganzen
transzendenten Zahlen}\grqq{} bezeichnet werden sollen.

Sei $\mathfrak H$ ein solcher Bereich, und $\mathsf{H}$ eine algebraische Basis aller
Zahlen aus $\mathfrak H$; nach II ist $\mathsf{H}$ zugleich eine algebraische Basis
\emph{aller} Zahlen. $\mathfrak H$ enthält nach III, I und V neben $\mathsf{H}$ auch alle
ganzen algebraischen Funktionen der $\eta$ --- den Zermeloschen Bereich
$\mathfrak G_\eta$ --- und es gilt somit in Analogie mit \S~1: \emph{Jeder
Bereich $\mathfrak H$ aus algebraisch-ganzen transzendenten Zahlen läßt sich
vermöge einer algebraischen Basis aller Zahlen konstruieren derart, daß
$\mathfrak H$ den Zermeloschen Bereich $\mathfrak G_\eta$ als Teiler enthält.}

Sei nun $\mathsf{H}$ irgend eine algebraische Basis aller Zahlen und bezeichne
$\mathfrak M(\mathfrak H)$ die Gesamtheit aller Bereiche $\mathfrak H$, die $\mathsf{H}$ enthalten.
Jeder Bereich $\mathfrak H$ aus $\mathfrak M(\mathfrak H)$ enthält, wie eben bewiesen, den
Zermeloschen Bereich $\mathfrak G_\eta$ als Teiler; und da $\mathfrak G_\eta$
selbst ein Bereich $\mathfrak H$, ist $\mathfrak G_\eta$ \emph{größter
gemeinsamer Teiler oder Durchschnitt aller Bereiche $\mathfrak H$ aus
$\mathfrak M(\mathfrak H)$}. Damit ist $\mathfrak G_\eta$ abstrakt definiert; zugleich
folgt direkt, daß $\mathfrak M(\mathfrak H)$ abgeschlossen ist in bezug auf
Durchschnittsbildung, d. h. daß auch der Durchschnitt aller Bereiche
$\mathfrak H$ eines jeden Teilsystems aus $\mathfrak M(\mathfrak H)$ zu $\mathfrak M(\mathfrak H)$
gehört. Denn als Durchschnitt ist I und V erfüllt; II und III folgt daraus, daß
$\mathfrak G_\eta$ Teiler ist; IV folgt, da der Durchschnitt ein Teiler von
$\mathfrak H$.

Wie das Beispiel des Funktionalbereichs in \S~2 zeigt, enthalten die Bereiche
$\mathfrak H$ im allgemeinen noch weitere Funktionen außer $\mathfrak G_\eta$.
Sei $\psi(\eta)$ eine solche (rationale oder algebraische) Funktion der $\eta$;
dann gehören nach I zu $\mathfrak H$ auch alle ganzen rationalen Verbindungen
von $\psi$ und je endlich vielen Funktionen aus $\mathfrak G_\eta$; der so
entstehende Integritätsbereich --- der aus allen Polynomen von $\psi$ mit
Koeffizienten aus $\mathfrak G_\eta$ besteht --- sei mit $[\mathfrak G_\eta,\psi]$
bezeichnet und der dazu führende Prozeß als \glqq{}\emph{rational-ganze Adjunktion
von $\psi$ zu $\mathfrak G_\eta$.}\grqq{} Nach V gehören ferner zu $\mathfrak H$ alle
Funktionen, die algebraisch-ganz von $[\mathfrak G_\eta,\psi]$ abhängen; der so
entstehende Bereich sei mit $\{\mathfrak G_\eta,\psi\}$ bezeichnet und der dazu
führende Prozeß als \glqq{}\emph{algebraisch-ganze Adjunktion von $\psi$ zu
$\mathfrak G_\eta$.}\grqq{} $\{\mathfrak G_\eta,\psi\}$ besteht aus allen ganzen
algebraischen Funktionen von $\psi$ mit Koeffizienten aus $\mathfrak G_\eta$ und
ist folglich nach bekannten Schlüssen\srcfn{*)}{Vgl. etwa Weber, \S~97, 6 und 7.}
Integritätsbereich.

Wir zeigen, daß $\{\mathfrak G_\eta,\psi\}$ auch algebraisch-ganz abgeschlossen
ist, d. h. die Bedingung V erfüllt. In der Tat, es möge $z$ algebraisch-ganz von
$\{\mathfrak G_\eta,\psi\}$ abhängen vermöge einer Gleichung:
\[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\]
wo $a\cdots c$ als Größen aus $\{\mathfrak G_\eta,\psi\}$ Gleichungen mit
Koeffizienten aus $[\mathfrak G_\eta,\psi]$ genügen:
\[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0,
\end{gathered}
\]
\NFolio{9}{112}deren Wurzeln durch $a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$
gegeben seien. Bildet man nun das Produkt über alle Kombinationen der Wurzeln:
\[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}),
\]
so hat $g(z)$ als höchsten Koeffizienten die Einheit, als übrige Koeffizienten
Größen aus $[\mathfrak G_\eta,\psi]$, und $z$ gehört folglich zu
$\{\mathfrak G_\eta,\psi\}$.\srcfn{*)}{Durch die Definition des
Algebraisch-ganzen an \emph{irgend} einer Gleichung wird also für den Nachweis
von I und V der Irreduzibilitätsbegriff in bezug auf einen Grundkörper
entbehrlich. Vgl. auch \S~2, wo nur zum Nachweis von IV der Hilfssatz benötigt
wird, der von der Definition des Algebraisch-ganzen an einer beliebigen Gleichung
zu der irreduzibeln übergeht. Da dieser Hilfssatz im vorliegenden Fall im
allgemeinen nicht mehr gilt, ist IV der Funktion $\psi$ als besondere Bedingung
aufzuerlegen.}

Dem Bereich $\{\mathfrak G_\eta,\psi\}$ kommen somit die Eigenschaften I und V
zu; und da $\mathfrak G_\eta$ ein Teiler des Bereichs, auch II und III. Ob IV
erfüllt ist, hängt von der Wahl von $\psi$ ab; IV ist z. B. nicht erfüllt für
$\psi=\frac{1}{n\cdot\eta}$, da hier $\frac1n$ zum Bereich gehört; wohl aber
nach \S~2 für $\psi=\frac1\eta$ oder auch für $\psi=\frac{\eta}{n}$. Stellt
nämlich in diesem letzteren Fall eine Funktion aus $\{\mathfrak G_\eta,\psi\}$
eine algebraische Zahl dar, so bleibt ihr Wert erhalten für $\eta=0$; dadurch
geht sie aber in eine Funktion aus $\mathfrak G_\eta$ und folglich in eine ganze
algebraische Zahl über.

\emph{$\{\mathfrak G_\eta,\psi\}$ wird also ein Bereich $\mathfrak H$, sobald
man $\psi$ die Bedingung auferlegt, daß durch die algebraisch-ganze Adjunktion
keine algebraisch-gebrochene Zahl in den Bereich eintritt.}

Ganz analog ist die \emph{rational-ganze}, bzw. \emph{algebraisch-ganze Adjunktion eines
beliebigen Systems} $\mathfrak S$ von rationalen oder algebraischen Funktionen der
$\eta$ \emph{zu} $\mathfrak G_\eta$ zu definieren. Die rational-ganze Adjunktion führt
zu dem Integritätsbereich $[\mathfrak G_\eta,\mathfrak S]$, der aus allen
ganzzahligen Polynomen von je endlich vielen Größen aus $\mathfrak G_\eta$ und
$\mathfrak S$ besteht. Die algebraisch-ganze Adjunktion ergibt den Bereich
$\{\mathfrak G_\eta,\mathfrak S\}$, der aus allen von
$[\mathfrak G_\eta,\mathfrak S]$ algebraisch-ganz \NFolio{9}{113}abhängenden Größen besteht.
Es zeigt sich wörtlich wie oben, daß der Integritätsbereich
$\{\mathfrak G_\eta,\mathfrak S\}$ algebraisch-ganz abgeschlossen ist, ferner II
und III erfüllt sind, und es gilt somit wie oben:

\emph{$\{\mathfrak G_\eta,\mathfrak S\}$ wird ein Bereich $\mathfrak H$, sobald
man $\mathfrak S$ die Bedingung auferlegt, daß durch die algebraisch-ganze
Adjunktion keine algebraisch-gebrochene Zahl in den Bereich eintritt} --- (daß
$\mathfrak S$ ein zulässiges System wird).\srcfn{*)}{Allgemein zeigt sich analog:
Ist $\mathfrak T$ ein beliebiger Bereich, und bezeichnet $\{\mathfrak T\}$ die
Gesamtheit der von $\mathfrak T$ algebraisch-ganz abhängenden Größen, so ist
$\{\mathfrak T\}$ algebraisch-ganz abgeschlossen.}

Es ist nun wichtig, daß auch die Umkehrung gilt, so daß die Bereiche
$\{\mathfrak G_\eta,\mathfrak S\}$ tatsächlich alle Bereiche $\mathfrak H$ aus
$\mathfrak M(\mathfrak H)$ erschöpfen, wenn $\mathfrak S$ alle zulässigen Systeme
durchläuft. Sei nämlich $\mathfrak H$ irgend ein Bereich aus $\mathfrak M(\mathfrak H)$
und bezeichne $\mathfrak L=\mathfrak H-\mathfrak G_\eta$ das System, das aus
allen nicht zu $\mathfrak G_\eta$ gehörigen Funktionen aus $\mathfrak H$ gebildet
wird. Nach V enthält $\mathfrak H$ den Bereich $\{\mathfrak G_\eta,\mathfrak L\}$
als Teiler; $\{\mathfrak G_\eta,\mathfrak L\}$ ist aber auch durch $\mathfrak H$
teilbar, denn er enthält $\mathfrak G_\eta$ und $\mathfrak L$ und da diese kein
gemeinsames Element besitzen, auch $\mathfrak H$. Mithin kommt:
$\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$; und da IV für $\mathfrak H$
erfüllt ist, ist $\mathfrak L$ natürlich ein zulässiges System.\srcfn{**)}{Es kann
schon die Adjunktion eines Teilsystems von $\mathfrak L$ genügen; z. B. entsteht
der Funktionalbereich des \S~2 durch algebraisch-ganze Adjunktion aller ganzen
rationalen Funktionale --- mit Ausnahme der Polynome --- zu $\mathfrak G_\eta$.}

Durchläuft $\mathsf{H}$ jede mögliche algebraische Basis, so durchläuft --- wie anfangs
bewiesen --- $\mathfrak M(\mathfrak H)$ die Gesamtheit aller Bereiche $\mathfrak H$; die
Frage nach den allgemeinsten Bereichen $\mathfrak H$ aus algebraisch-ganzen
transzendenten Zahlen ist somit vollständig beantwortet durch die Resultate dieses
Paragraphen:
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller Bereiche $\mathfrak H$ aus
$\mathfrak M(\mathfrak H)$ ist gegeben durch den Zermeloschen Bereich $\mathfrak G_\eta$,
der selbst ein Bereich $\mathfrak H$ ist; $\mathfrak M(\mathfrak H)$ ist abgeschlossen in
bezug auf die Durchschnittbildung.}
\item[b)] \emph{Jeder Bereich $\mathfrak H$ aus $\mathfrak M(\mathfrak H)$ entsteht durch
algebraisch-ganse\Sic{59} Adjunktion eines zulässigen Systems $\mathfrak S$ zu
$\mathfrak G_\eta$. Durchläuft $\mathsf{H}$ jede mögliche algebraische Basis, so
durchläuft $\mathfrak M(\mathfrak H)$ die Gesamtheit aller Bereiche $\mathfrak H$.}\srcfn{***)}{Die
zulässigen Systeme $\mathfrak S$ lassen sich folgendermaßen finden. Man
unterwerfe alle algebraisch-gebrochenen Funktionen der $\eta$ irgend einer
Wohlordnung $\Omega$, und nehme zu $\mathfrak S$ alle Funktionen mit Ausnahme
derjenigen, die zu $\mathfrak G_\eta$ und den vorangehenden aufgenommenen
algebraisch-ganz adjungiert, eine algebraisch-gebrochene Zahl erzeugen. Mit
diesem Verfahren kann an jeder beliebigen Stelle abgebrochen werden. Durchläuft
$\Omega$ jede Wohlordnung, und wird zu jedem festen $\Omega$ an jeder beliebigen
Stelle abgebrochen, so sind damit alle zulässigen Systeme $\mathfrak S$
erschöpft.}
\end{enumerate}

\par\Needspace{5.8\baselineskip}\begin{center}\S~5.\\[0.3em]\textbf{Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen bei Zugrundelegung einer algebraischen Basis.}\end{center}\nopagebreak[4]

Es sei $\mathsf{H}$ \NFolio{9}{114}irgend eine algebraische Basis aller Zahlen, und es bezeichne
$\mathfrak M(\mathfrak G)$ die Gesamtheit aller Bereiche $\mathfrak G$, die $\mathsf{H}$
und folglich $[\mathsf{H}]$ enthalten. Durchläuft $\mathsf{H}$ jede beliebige Basis, so
durchläuft $\mathfrak M(\mathfrak G)$ die Gesamtheit aller Bereiche
$\mathfrak G$; wir können uns deshalb wie in \S~4 auf die Betrachtung der
Bereiche $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$ beschränken.

Die Bereiche $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$ enthalten alle
$[\mathsf{H}]$ zum Teiler; da aber $[\mathsf{H}]$ selbst kein Bereich $\mathfrak G$, läßt sich
nicht wie in \S~4 schließen, daß $[\mathsf{H}]$ größter gemeinsamer Teiler ist. Daß dies
trotzdem der Fall, zeigt eine abzählbare Menge von Bereichen $\mathfrak G$ aus
$\mathfrak M(\mathfrak G)$, die durch geringe Verallgemeinerung aus dem
Modulbereich in \S~3 hervorgehen und die tatsächlich außer $[\mathsf{H}]$ kein weiteres
Element gemein haben.

\emph{Die Bereiche $\mathfrak G_\nu$} $(\nu=1,2\cdots$ in inf.$)$ \emph{mögen
für jedes feste $\nu$ bestehen aus allen Größen}
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\end{array}
\]
\emph{wobei $f(\eta)$ alle ganzzahligen Polynome der $\eta$;
$\eta_1\cdots\eta_t$ alle Basisgrößen und $g_1(\eta)\cdots g_t(\eta)$ bei
jeder festen Kombination $\eta_1^\nu\cdots\eta_t^\nu$ einzeln alle ganzen
algebraischen Funktionen der $\eta$ durchlaufen mögen.}

Es zeigt sich analog wie in \S~3, daß den Bereichen $\mathfrak G_\nu$ die
abstrakten Eigenschaften I---IV zukommen; $\mathfrak G_\nu$ enthält nur ganze
algebraische Funktionen und ist für $\nu=1$ mit dem Bereich des \S~3 identisch.
Wir zeigen nun, daß die Bereiche $\mathfrak G_\nu$ außer den Polynomen
$f(\eta)$ aus $[\mathsf{H}]$ kein weiteres Element gemein haben. Sei nämlich $z$ eine
beliebige ganze algebraische --- nicht rationale --- Funktion der $\eta$, die der
in bezug auf $[\mathsf{H}]$ irreduzibeln Gleichung
\[
\begin{array}{@{}l@{\quad}c@{}}
(2)& z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0
\end{array}
\]
genügen möge, wo also $\varkappa>1$; und sei $\lambda$ die größte unter den
Gradzahlen der Polynome $a_1(\eta)\cdots a_\varkappa(\eta)$. Gehört $z$ zu
$\mathfrak G_\nu$, so genügt die Größe $\zeta=z-f(\eta)$ der --- in bezug auf
$[\mathsf{H}]$ --- ebenfalls irreduzibeln Gleichung:
\[
\begin{array}{@{}l@{\quad}c@{}}
(3)& \zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0,
\end{array}
\]
wobei $b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$ --- als symmetrische Funktionen
der $\zeta$ --- nach (1) als Glieder niedrigster Dimension solche von mindestens
der Dimension $\nu,2\nu,\cdots,\varkappa\nu$ enthalten. Der Vergleich von (2) und
(3) ergibt:
\[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\]
Genügt daher die Größe $\xi=z+\frac{a_1(\eta)}{\varkappa}$ der Gleichung:
\srcnumdisplay[3.2em]{(4)}{%
\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
}
\noindent so wird:
\srcnumdisplay[3.2em]{(5)}{%
\xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};\qquad
c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa}
}
\noindent wo also $b_1(\eta)$ \NFolio{9}{115}mit Gliedern von mindestens der Dimension $\nu$ beginnt.
Nun sind die $c_i(\eta)$, wie der Vergleich von (2) mit (4) zeigt, vom Grade
$\varkappa$ in den Koeffizienten $a_i(\eta)$ von (2), also \emph{höchstens} vom Grade
$\varkappa\cdot\lambda$ in $\eta$; andererseits beginnen alle $b_i(\eta)$ mit Gliedern
von mindestens der Dimension $\nu$. Wählt man daher
$\nu>\varkappa\cdot\lambda$, so ergibt sich aus (5):
\[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{oder}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0,
\]
d. h. $z$ wird gegen die Annahme rational in den $\eta$. Es folgt also:

Ist $z$ eine ganze algebraische, nicht rationale Funktion der $\eta$, so
kann $z$ zu keinem Bereich $\mathfrak G_\nu$ gehören für den
$\nu>\varkappa\lambda$, oder:

\emph{Der Durchschnitt aller Bereiche $\mathfrak G$ aus
$\mathfrak M(\mathfrak G)$ ist gegeben durch den Integritätsbereich $[\mathsf{H}]$, der
selbst kein Bereich $\mathfrak G$; $\mathfrak M(\mathfrak G)$ ist also nicht
abgeschlossen in bezug auf Durchschnittbildung.}

Infolgedessen ist auch die Konstruktion der allgemeinsten Bereiche $\mathfrak G$
vermöge einer algebraischen Basis schwieriger zu übersehen als die der Bereiche
$\mathfrak H$. Dem Bereiche $[\mathsf{H}]$ kommen die Eigenschaften I, III und IV zu;
adjungiert man daher ein beliebiges System $\mathfrak S$ rational-ganz, so
bleiben für den entstehenden Integritätsbereich $[\mathsf{H},\mathfrak S]$ die
Eigenschaften I und III erhalten, während IV eine besondere Bedingung für
$\mathfrak S$ bildet. Damit ein Bereich $\mathfrak G$ entsteht, ist auch II noch
$\mathfrak S$ als Bedingung aufzuerlegen, oder anders ausgedrückt: Zu jedem in
bezug auf $(\mathsf{H})$\srcfn{*)}{$(\mathsf{H})$ bedeutet den aus allen rationalen Funktionen der
$\eta$, mit algebraischen Zahlkoeffizienten, bestehenden Körper.} endlichen
Körper $\mathfrak K$ über $(\mathsf{H})$ muß es einen in bezug auf $\mathfrak K$
endlichen Körper $\mathfrak L$ über $\mathfrak K$ geben, so daß
$[\mathsf{H},\mathfrak S]$ ein primitives Element aus $\mathfrak L$ enthält.\srcfn{**)}{Vgl.
dazu \S~7.} Umgekehrt läßt sich auch jeder Bereich $\mathfrak G$ aus
$\mathfrak M(\mathfrak G)$ in der Form $[\mathsf{H},\mathfrak S]$ darstellen; und man
erhält somit alle Bereiche $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$, wenn
$\mathfrak S$ alle derart eingeschränkten Systeme durchläuft. Die Struktur der
Systeme $\mathfrak S$ wird sich einfacher im nächsten Paragraphen vermöge der
\glqq{}rationalen Basis\grqq{} ergeben; wodurch zugleich eine vollständige Analogie zu den
Sätzen des \S~4 gewonnen wird.

\par\Needspace{5.8\baselineskip}\begin{center}\S~6.\\[0.3em]\textbf{%
Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen bei\\
Zugrundelegung einer rationalen Basis.}\end{center}\nopagebreak[4]

In Analogie mit der algebraischen Basis ist die rationale Basis zu definieren:
\glqq{}Ein System $\Theta$ von \NFolio{9}{116}Zahlen $\vartheta$ heißt eine rationale Basis aller
Zahlen, wenn $\Theta$ jede Zahl rational --- mit Koeffizienten aus
$\mathsf{K}$\srcfn{*)}{Unter rationalen Funktionen sollen immer solche mit algebraischen
Zahlkoeffizienten verstanden werden; diese \emph{algebraischen} Zahlkoeffizienten sind
wegen III und IV in die Definition aufgenommen. Entsprechender wäre es,
\emph{rationale} Zahlkoeffizienten sowohl in III und IV wie bei der Definition der
rationalen Basis zu verlangen. Die Schlüsse von \S~6 und 7 bleiben dabei wörtlich
erhalten, wenn man nur den Körper $\mathsf{K}$ aller algebraischen Zahlen durch den
Körper aller rationalen Zahlen ersetzt.} --- auszudrücken gestattet, während
bei mindestens einer Wohlordnung keine Basiszahl sich rational --- mit
Koeffizienten aus $\mathsf{K}$ --- durch endlich viele vorangehende Basiszahlen
ausdrücken läßt.\grqq{}\srcfn{**)}{Im Gegensatz zu der linearen und algebraischen Basis
spielt hier die Anordnung der Elemente eine Rolle. In der Anordnung
$\eta,\sqrt{\eta}$ sind z. B. beide Elemente aufzunehmen, in der umgekehrten
nur $\sqrt{\eta}$.}

Es sei ein Bereich $\mathfrak G$ aus ganzen transzendenten Zahlen einer
Wohlordnung $\Omega$ unterworfen. Dann kann es vorkommen, daß eine Größe $z$
aus $\mathfrak G$ rational durch endlich viel vorangehende Größen aus
$\mathfrak G$ ausdrückbar ist; d. h. einer Gleichung genügt:
$z=\varphi(\zeta)$, wo $\varphi(\zeta)$ eine rationale Funktion, mit Koeffizienten
aus $\mathsf{K}$, von $\zeta_1\cdots\zeta_t$ ist; insonderheit genügt jede algebraische
Zahl $\alpha$ des Bereichs der Gleichung $z=\alpha$. Die übrigen Größen
$\vartheta$ aus $\mathfrak G$ bilden ein System $\Theta$, das als eine rationale
Basis aller Größen aus $\mathfrak G$ nachgewiesen werden soll. Denn nach
Voraussetzung ist jede Größe $\vartheta$ von den vorangehenden Größen aus
$\Theta$ rational unabhängig. Der Induktionsschluß\srcfn{***)}{Vgl. Zermelo, a.
a. O., \S~1.} zeigt ferner, daß jede Relation $z=\varphi(\zeta)$ eine Relation
$z=\psi(\vartheta)$ nach sich zieht; denn sonst müßte es ein \emph{erstes} Element
geben, $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$ das sich nicht rational durch die
$\vartheta$ ausdrücken läßt, während die vorangehenden
$\zeta_1\cdots\zeta_t$ rationale Funktionen der $\vartheta$ sind; wodurch also ein
Widerspruch abgeleitet ist. $\Theta$ ist nach II zugleich eine rationale Basis
aller Zahlen; nach III und I enthält $\mathfrak G$ neben $\Theta$ den aus allen
ganzzahligen Polynomen der $\vartheta$ bestehenden Integritätsbereich $[\Theta]$
als Teiler, während $[\Theta]$ nach IV keine algebraisch-gebrochene Zahl
enthält. Die rationale Basis aller Zahlen $\Theta$ genügt also der
Nebenbedingung, daß der aus $\Theta$ abgeleitete Integritätsbereich $[\Theta]$
keine algebraisch-gebrochene Zahl enthält\srcfn{*)}{Daß dies tatsächlich eine
Bedingung darstellt, zeigt sich etwa daraus, daß die beiden Größen
$\eta,\frac1{2\sqrt{\eta}}$ nicht als Basiselemente zulässig sind, wohl aber die
Größen $\eta,\frac1{\sqrt{\eta}}$.}; $\Theta$ ist eine \emph{rationale Basis mit
Nebenbedingung} \NFolio{9}{117}für alle Zahlen. Somit gilt in Analogie mit \S~2: \emph{Jeder
Bereich $\mathfrak G$ läßt sich vermöge einer rationalen Basis mit
Nebenbedingung konstruieren, derart daß $\mathfrak G$ den Integritätsbereich
$[\Theta]$ als Teiler enthält.}

Es sei $\Theta$ irgend eine rationale Basis mit Nebenbedingung für alle Zahlen
--- deren Existenz also durch die Existenz der Bereiche $\mathfrak G$
sichergestellt ist. Es bezeichne $\mathfrak N(\mathfrak G)$ die Gesamtheit aller
Bereiche $\mathfrak G$, die $\Theta$ und folglich $[\Theta]$ enthalten.
Durchläuft $\Theta$ jede beliebige Basis mit Nebenbedingung, so durchläuft
$\mathfrak N(\mathfrak G)$ nach dem obigen die Gesamtheit aller Bereiche
$\mathfrak G$; wir können uns also wieder auf die Bereiche $\mathfrak G$ aus
$\mathfrak N(\mathfrak G)$ beschränken.

Nun ist $[\Theta]$ selbst ein Bereich $\mathfrak G$; denn jede Zahl läßt sich
rational durch $\Theta$, also als Quotient zweier Polynome aus $[\Theta]$
darstellen; und $[\Theta]$ erfüllt nach seiner Konstruktion auch die übrigen
Bedingungen I, III, IV. \emph{$[\Theta]$ ist also größter gemeinsamer Teiler
oder Durchschnitt aller Bereiche $\mathfrak G$ aus $\mathfrak N(\mathfrak G)$;
$\mathfrak N(\mathfrak G)$ ist ferner abgeschlossen in bezug auf
Durchschnittbildung; d. h. auch der Durchschnitt aller Bereiche $\mathfrak G$
eines jeden Teilsystems aus $\mathfrak N(\mathfrak G)$ gehört zu
$\mathfrak N(\mathfrak G)$.} Denn für den Durchschnitt ist I erfüllt; II und
III folgen daraus, daß $[\Theta]$ Teiler ist; IV daraus, daß der
Durchschnittsbereich in einem Bereich $\mathfrak G$ als Teiler enthalten ist.

Die rational-ganze Adjunktion eines beliebigen Systems $\mathfrak S$ von
rationalen Funktionen der $\vartheta$ zu $[\Theta]$ --- jede algebraische
Funktion der $\vartheta$ läßt sich vermöge der Eigenschaft der rationalen Basis
rational durch gewisse andere $\vartheta$ darstellen --- ergibt einen
Integritätsbereich $[\Theta,\mathfrak S]$, dem die Eigenschaften I, II, III
zukommen und der also ein Bereich $\mathfrak G$ wird, sobald $\mathfrak S$ ein
\glqq{}zulässiges System\grqq{} ist, d. h. der Bedingung genügt, daß durch die
rational-ganze Adjunktion keine algebraisch-gebrochene Zahl in den Bereich
eintritt. Umgekehrt läßt jeder Bereich $\mathfrak G$ aus
$\mathfrak N(\mathfrak G)$ die Darstellung $[\Theta,\mathfrak S]$ zu, wenn nur
$\mathfrak S$ das Restsystem $\mathfrak G-[\Theta]$ bedeutet. Somit gelten für
die allgemeinsten Bereiche $\mathfrak G$ in voller Analogie mit \S~4 die
Resultate:
\begin{enumerate}
\item[a)] \emph{Der Durchschnitt aller Bereiche $\mathfrak G$ aus
$\mathfrak N(\mathfrak G)$ ist gegeben durch den Integritätsbereich $[\Theta]$,
der selbst ein Bereich $\mathfrak G$ ist; $\mathfrak N(\mathfrak G)$ ist
abgeschlossen in bezug auf Durchschnittbildung.}
\item[b)] \emph{Jeder Bereich $\mathfrak G$ aus $\mathfrak N(\mathfrak G)$
entsteht durch rational-ganze Adjunktion eines zulässigen Systems $\mathfrak S$
zu $[\Theta]$. Durchläuft $\Theta$ jede mögliche rationale Basis mit
Nebenbedingung, so durchläuft $\mathfrak N(\mathfrak G)$ die Gesamtheit aller
Bereiche $\mathfrak G$.}\srcfn{*)}{Über die allgemeinsten zulässigen Systeme
$\mathfrak S$ gilt das in \S~4 Gesagte, wenn man nur \glqq{}algebraisch\grqq{} durch
\glqq{}rational\grqq{} ersetzt.}
\end{enumerate}

\srcspaced{Bemerkung:} Greift man aus $\Theta$ eine algebraische Basis $\mathsf{H}$ aller
Größen aus $\Theta$ \NFolio{9}{118}heraus, so wird $\mathsf{H}$ zugleich algebraische Basis aller Zahlen;
umgekehrt läßt sich jede algebraische Basis zu einer rationalen ergänzen, indem
man $\mathsf{H}$ in der Wohlordnung voranstellt. Danach läßt sich die in \S~5 gegebene
Konstruktion der Bereiche $\mathfrak G$ vermöge einer algebraischen Basis so
deuten: Man zerlege das zu $[\mathsf{H}]$ zu adjungierende System $\mathfrak S$ in zwei
Teilsysteme $\mathfrak S_1$ und $\mathfrak S_2$; die Adjunktion von
$\mathfrak S_1$ kommt auf die Ergänzung von $\mathsf{H}$ zu einer rationalen Basis mit
Nebenbedingung hinaus, der dann noch ein zulässiges System $\mathfrak S_2$
rational-ganz adjungiert wird.

\par\Needspace{5.8\baselineskip}\begin{center}\S~7.\\[0.3em]\textbf{%
Konstruktion der allgemeinsten rationalen Basis mit\\
Nebenbedingung.}\end{center}\nopagebreak[4]

Die Resultate des vorigen Paragraphen bedürfen insofern einer Ergänzung, als
zwar dort die \emph{Existenz} einer rationalen Basis mit Nebenbedingung für alle
Zahlen nachgewiesen war, nicht aber eine Methode zu ihrer Konstruktion --- nach
vorgegebener Wohlordnung. Diese Konstruktion gestaltet sich wegen der
Nebenbedingung komplizierter, wenn anstelle eines Bereiches $\mathfrak G$ der
Körper aller komplexen Zahlen vorliegt.\srcfn{**)}{Es würde in \S~6, b) genügen,
$\Theta$ nur jede solche spezielle rationale Basis durchlaufen zu lassen, die aus
einer algebraischen Basis und algebraisch-\emph{ganzen} Funktionen der Basisgrößen
besteht, wodurch die Nebenbedingung von selbst erfüllt ist. Um dies einzusehen,
hat man nur nach \S~6 eine algebraische Basis aus $\mathfrak G$ zu einer
rationalen zu ergänzen und in der entstehenden Basis jede algebraisch-gebrochene
Funktion der $\eta$ mit einem geeignet gewählten Polynom der $\eta$ zu
multiplizieren, wodurch die Basiseigenschaft erhalten bleibt. Diese Konstruktion
läßt sich unverändert auf den Körper aller komplexen Zahlen übertragen. Die aus
\S~6 entstehende Frage nach der \emph{allgemeinsten} rationalen Basis mit Nebenbedingung
hat aber auch selbständiges Interesse.}

Es sei der Körper aller komplexen Zahlen einer Wohlordnung $\Omega$
unterworfen. Dann können Größen von dreierlei Verhalten auftreten:
\begin{enumerate}
\item[1.] Größen $y$, deren rational-ganze Adjunktion zu den vorangehenden ---
in 3. rekurrierend definierten --- Basisgrößen\srcfn{***)}{Wie der Induktionsschluß
zeigt, ist eine solche rekurrierende Definition möglich.} das Eintreten einer
algebraisch-gebrochenen Zahl in den entstehenden Integritätsbereich bedingt;
dieser Bereich besteht aus allen ganzzahligen Polynomen von $y$, wenn keine
Basisgröße vorangeht. Insonderheit sind alle algebraisch-gebrochenen \NFolio{9}{119}Zahlen
Größen $y$, da der entstehende Integritätsbereich die Größen $y=\beta$ enthält.
\item[2.] Größen $z$, denen die Eigenschaft 1. nicht zukommt, die sich aber
rational durch endlich viele vorangehende, von den $y$ verschiedene Zahlen
ausdrücken lassen, die also einer Relation genügen:
$z=\varphi(\zeta_1\cdots\zeta_t)$, wo $\varphi$ eine rationale Funktion mit
Koeffizienten aus $\mathsf{K}$ ist und unter den $\zeta$ sich keine $y$ befinden.
Insbesondere gehören hierzu alle ganzen algebraischen Zahlen $\alpha$, da ihnen
1. nicht zukommt und sie der Relation $z=\alpha$ genügen.
\item[3.] Größen $\vartheta$, für die weder 1. noch 2. gilt und die als
Basisgrößen bezeichnet werden sollen. Insonderheit ist die in der Wohlordnung
erste transzendente Zahl $\vartheta_0$ eine solche Basisgröße; denn die
ganzzahligen Polynome von $\vartheta_0$ können keine algebraisch-gebrochene
Zahl darstellen, und $\vartheta_0$ kann auch nicht von den vorangehenden
algebraischen Zahlen rational abhängig sein.
\end{enumerate}

\emph{Das System $\Theta$ aller Basisgrößen $\vartheta$ soll nun als eine
rationale Basis mit Nebenbedingung für alle Zahlen nachgewiesen werden.}

Da unter den $\vartheta$ keine Größe $y$, kann der Integritätsbereich $[\Theta]$
keine algebraisch-gebrochene Zahl enthalten; die Nebenbedingung ist somit
erfüllt; da ferner unter den $\vartheta$ keine Größe $z$, ist auch jedes
$\vartheta$ von den vorangehenden Basisgrößen rational-unabhängig. Der
Induktionsschluß zeigt weiter genau wie in \S~6, daß jede Relation
$z=\varphi(\zeta)$ --- wo unter den $\zeta$ keine Größen $y$ --- eine Relation
$z=\psi(\vartheta)$ nach sich zieht, so daß also alle Größen $z$ rational durch
die $\vartheta$ ausdrückbar sind.

Es bleibt nur noch der mehr Mühe erfordernde Nachweis, daß auch die $y$ rational
durch die $\vartheta$ ausdrückbar sind. Wir zeigen vorerst, daß die $y$
\emph{algebraisch} von den $\vartheta$ abhängen. Nach Voraussetzung existiert nämlich
zu jedem $y$ mindestens eine algebraisch-gebrochene Zahl $\beta$, die die
Darstellung zuläßt:
\[
\begin{array}{@{}l@{\quad}c@{}}
(1)& \beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa,
\end{array}
\]
wo $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$ Polynome aus $[\Theta]$ sind und
folglich keine algebraisch-gebrochene Zahl darstellen können. Wäre nun $y$ von
den $\vartheta$ algebraisch-unabhängig, so wäre (1) identisch in $y$ erfüllt und
man hätte: $\beta=f_0(\vartheta)$ im Widerspruch zu den Eigenschaften von
$[\Theta]$.

Um aus der algebraischen Abhängigkeit die \emph{rationale} zu erschließen, greifen wir
aus $\Theta$ eine algebraische Basis $\mathsf{H}$ aller Größen aus $\Theta$ heraus. Dann
wird jedes $y$, als algebraische Funktion der $\vartheta$, auch
algebraisch-abhängig von den $\eta$; durch $y=y(\eta)$ wird also ein
algebraischer Körper $(\mathsf{H},y(\eta))$ über $(\mathsf{H})$ bestimmt. Der Nachweis der
rationalen Abhängigkeit kommt --- da alle $\eta$ zugleich Größen $\vartheta$
sind --- darauf hinaus zu zeigen, \NFolio{9}{120}daß es zu jedem solchen Körper primitive
Elemente gibt, die rationale Funktionen der $\vartheta$ sind; genauer wird sich
zeigen, daß $y(\eta)$ durch Multiplikation mit einem Polynom der $\eta$ die
Eigenschaft 1. verliert und folglich in ein solches Element übergeht.

Bekanntlich liegen zwischen $(\mathsf{H})$ und $(\mathsf{H},y)$ nur \emph{endlich viele} Zwischenkörper.
Seien $\mathfrak L_0=(\mathsf{H})$, $\mathfrak L_1\cdots\mathfrak L_\sigma$ diejenigen unter ihnen, die
ein durch die $\vartheta$ rational ausdrückbares primitives Element besitzen, so
daß also \emph{jedes} Element des Körpers eine rationale Funktion der $\vartheta$ wird;
eine Bedingung, die wenigstens für $\mathfrak L_0=(\mathsf{H})$ immer erfüllt ist. Die zu
$\mathfrak L_i$ gehörige primitive Funktion sei gegeben durch
$\frac{g_i(\vartheta)}{h_i(\vartheta)}$, wo $g_i,h_i$ Polynome aus $[\Theta]$.
Dann wird --- unter $\alpha_i$ eine geeignet gewählte ganze Zahl verstanden ---
das Polynom aus $[\Theta]$:
\[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta),
\]
eine primitive Funktion von $\mathfrak L_i$ oder einem algebraischen Körper über
$\mathfrak L_i$\srcfn{*)}{Vgl. dazu \S~5 Schluß.} und jede Funktion $\psi(\eta)$ aus
$\mathfrak L_i$ läßt also die Darstellung zu:
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle \psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)}
\end{array}
\]
wo $a(\eta)$, $a_1(\eta)\cdots a_\varkappa(\eta)$ ganzzahlige Polynome der $\eta$
und folglich $A(\eta,\zeta_i)$ und $a(\eta)$ Größen aus $[\Theta]$ sind.

Die irreduzible Gleichung, der $y$ in bezug auf $\mathfrak L_i$ genügt, sei vermöge
(2) von der Form:
\[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\]
und es gehören alle Koeffizienten dieser Gleichung zu $[\Theta]$. Dann genügt
die Funktion $y_i=f^{(i)}(\eta)\cdot y$ der in bezug auf $\mathfrak L_i$ gleichfalls
irreduzibeln Gleichung:
\[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}(\eta,\zeta_i)\Sic{60}=0
\]
vermöge deren sie zugleich algebraisch-ganz von $[\mathsf{H},\zeta_i]$ abhängt; das
gleiche gilt von dem Produkt $y_i$ mit einem beliebigen Polynom der $\eta$.
Insbesondere hängt also die Funktion
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\end{array}
\]
algebraisch-ganz von allen Bereichen $[\mathsf{H},\zeta_i]$ ab vermöge der jeweils in bezug
auf $\mathfrak L_i$ irreduzibeln Gleichung:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\end{array}
\]
Wir zeigen jetzt, daß $Y$ das gesuchte, durch die $\vartheta$ rational
ausdrückbare primitive Element darstellt. Durch $Y$ und $[\Theta]$ sei etwa die
algebraische Zahl $\gamma$ dargestellt:
\srcnumdisplay[3.2em]{(5)}{%
\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu
}
\noindent wo also $k_0(\vartheta)\cdots k_\nu(\vartheta)$ \NFolio{9}{121}Polynome aus $[\Theta]$. Wir
bestimmen jetzt die irreduzible Gleichung, der $Y$ in bezug auf den aus dem
Koeffizientenbereich von (5) entstehenden Körper
$\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$ genügt; diese ist
bekanntlich gegeben durch die irreduzible Gleichung von $Y$ in bezug auf den
--- zwischen $(\mathsf{H})$ und $(\mathsf{H},Y)$ liegenden --- Durchschnittskörper von
$\mathfrak K$ und $(\mathsf{H},Y)$. Nun ist $(\mathsf{H},Y)$ nach (3) mit $(\mathsf{H},y)$ identisch; da
ferner alle Elemente aus $\mathfrak K$, also auch alle Elemente des
Durchschnittskörpers sich rational durch endlich viele $\vartheta$ ausdrücken
lassen, ist dieser letztere notwendig durch einen der Körper
$\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ gegeben, etwa durch $\mathfrak L_\tau$.
Die gesuchte irreduzible Gleichung wird somit nach (4) vom Grade
$\lambda_\tau$ und ergibt sich als:
\srcnumdisplay[3.2em]{(6)}{%
Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0
}
\noindent mit Polynomen aus $[\Theta]$ als Koeffizienten. Vermöge (6) läßt sich (5)
umformen in:
\srcnumdisplay[3.2em]{(7)}{%
\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
}
\noindent wo $K_0(\vartheta),K_1(\vartheta),\cdots$ zu $\mathfrak K$ gehören und
andererseits Polynome aus $[\Theta]$ sind. Da aber $\gamma$ eine algebraische
Zahl, erreicht die Relation (7) in $Y$ den Grad $\lambda_\tau$ nicht und ist
also \emph{identisch} in $Y$ erfüllt. Somit wird
\[
 \gamma=K_0(\vartheta),
\]
d. h. $\gamma$ gehört zu $[\Theta]$ und ist folglich eine \emph{ganze} algebraische
Zahl.

Durchläuft nun $\gamma$ alle durch $Y$ und $[\Theta]$ darstellbaren
algebraischen Zahlen, so durchläuft der Durchschnittskörper von $(\mathsf{H},Y)$ und dem
zugehörigen Körper $\mathfrak K$ immer nur die Körper
$\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$ und alle obigen Schlüsse bleiben
erhalten; d. h. \emph{durch rational-ganze Adjunktion von $Y$ zu $[\Theta]$ kann
keine algebraisch-gebrochene Zahl dargestellt werden}. $Y$ hat also die
Eigenschaft 1) nicht mehr; ist nach 2) oder 3) eine Größe $z$ oder $\vartheta$
und folglich rational durch endlich viele $\vartheta$ darstellbar; dasselbe gilt
nach (3) für $y$: \emph{$\Theta$ ist als rationale Basis aller Zahlen erwiesen.}
Da umgekehrt, durch Voranstellung von $\Theta$ in der Wohlordnung, jede
rationale Basis mit Nebenbedingung sich nach 1), 2), 3) konstruieren läßt, ist
somit bewiesen: \emph{Die durch} 1), 2), 3) \emph{gegebene Konstruktion führt zu der
allgemeinsten rationalen Basis mit Nebenbedingung für alle Zahlen.}

\par\Needspace{9\baselineskip}\begin{center}\S~8.\\[0.3em]\textbf{Die Einteilung der Bereiche $\mathfrak G$ und $\mathfrak H$ in Klassen.\srcfn{*)}{Vgl. E. Steinitz, Algebraische Theorie der Körper. Crelles Journal 137 (1910). Besonders \S~23 und 24. (In \S~23 wird schon die Existenz der algebraischen Basis bewiesen.)}}\end{center}\nopagebreak[4]

Neben die Frage nach den allgemeinsten Bereichen $\mathfrak G$ \NFolio{9}{122}und $\mathfrak H$
tritt die weitere Frage nach den \emph{wesentlich verschiedenen} Bereichen, die
sich --- in unten näher zu präzisierendem Sinne --- nicht durch das gleiche
Konstruktionsprinzip erzeugen lassen. Dies führt zu einer Einteilung dieser
Bereiche in Klassen.

\emph{Zwei Bereiche sollen als zu der gleichen Klasse gehörig oder isomorph
bezeichnet werden, wenn sich ihre Elemente derart ein-eindeutig aufeinander
beziehen lassen, daß der Summe und dem Produkt irgend zweier Elemente des einen
Bereichs immer Summe und Produkt der entsprechenden Elemente zugeordnet sind.}
Aus dieser Definition folgt, daß bei jeder isomorphen Beziehung die Null und die
Einheit sich selbst entsprechen, und daß alle algebraischen Relationen zwischen
endlich vielen Elementen für die entsprechenden Elemente erhalten bleiben und
umgekehrt. Insbesondere entsprechen also neben der Einheit auch alle rationalen
Zahlen sich selbst, während die Gesamtheit der algebraischen Zahlen --- und
ebenso die Gesamtheit der algebraisch-ganzen Zahlen --- in sich übergeht, aber
sehr wohl einer einzelnen algebraischen Zahl die konjugierte entsprechen kann.

Vorerst sei bemerkt daß jeder Bereich aus der Gesamtheit
$\mathfrak M(\mathfrak G)$ aller Bereiche $\mathfrak G$, die eine feste
algebraische Basis $\mathsf{H}$ enthalten, einem Bereich aus der zu einer anderen
algebraischen Basis $\mathsf{H}^*$ gehörigen Gesamtheit $\mathfrak M^*(\mathfrak G)$
isomorph ist. Denn der Körper aller komplexen Zahlen geht aus jeder algebraischen
Basis durch \emph{algebraische} Erweiterung hervor, und ist folglich von gleicher
Mächtigkeit wie die Basis\srcfn{**)}{Steinitz, \S~23 und 24.}; $\mathsf{H}$ und $\mathsf{H}^*$ sind
also von gleicher Mächtigkeit und durch Zuordnung der Basisgrößen $\eta_i$ und
$\eta_i^*$ ist die gewünschte isomorphe Abbildung hergestellt.\srcfn{***)}{Dieser
Schluß gilt natürlich nicht für zu zwei \emph{rationalen} Basen $\Theta$ und
$\Theta^*$ gehörigen Mengen $\mathfrak N(\mathfrak G)$ und
$\mathfrak N^*(\mathfrak G)$; auch aus der gegenseitig rationalen
Ausdrückbarkeit von $\Theta$ und $\Theta^*$ kann noch nicht auf die Isomorphie
von $\mathfrak N(\mathfrak G)$ und $\mathfrak N^*(\mathfrak G)$ geschlossen
werden, wohl aber ist dadurch eine isomorphe Beziehung zwischen den Körpern
$(\Theta)$ und $(\Theta^*)$ hergestellt.} Hingegen enthält
$\mathfrak M(\mathfrak G)$ \emph{nicht-isomorphe} oder \emph{wesentlich verschiedene} Bereiche
$\mathfrak G$, wie aus den Beispielen in \S~2, 3 und 5 folgt; denn da bei der
isomorphen Abbildung alle algebraischen Relationen erhalten bleiben, muß einer
algebraischen Basis wieder eine algebraische Basis entsprechen, in \S~2 und 3 \NFolio{9}{123}war
aber gezeigt, daß Funktional- und Modulbereich keine algebraische Basis besitzen,
derart, daß alle Basiseigenschaften des Zermeloschen Bereichs erfüllt wären. Da
der Funktionalbereich des \S~2 algebraisch-ganz abgeschlossen ist, enthält also
auch die Teilmenge $\mathfrak M(\mathfrak H)$ wesentlich verschiedene Bereiche
$\mathfrak H$.

Es soll nun --- analog der Basiskonstruktion --- gezeigt werden, wie man aus
$\mathfrak M(\mathfrak G)$ eine solche Teilmenge $\mathfrak L(\mathfrak G)$
herausgreifen kann, daß alle Bereiche $\mathfrak G$ aus
$\mathfrak L(\mathfrak G)$ wesentlich verschieden, aber jeder Bereich aus
$\mathfrak M(\mathfrak G)$ --- und folglich jeder Bereich $\mathfrak G$
überhaupt --- einem Bereich aus $\mathfrak L(\mathfrak G)$ isomorph ist. Es sei
$\mathfrak M(\mathfrak G)$ einer Wohlordnung $\Omega$ unterworfen; dann kann
ein Bereich $\mathfrak G$ aus $\mathfrak M(\mathfrak G)$ irgend einem
vorangehenden isomorph sein oder auch nicht. Die Bereiche $\mathfrak G$, die
keinem vorangehenden isomorph sind, bilden eine Menge $\mathfrak L(\mathfrak G)$,
die nach ihrer Konstruktion nur wesentlich verschiedene Bereiche $\mathfrak G$
enthält. Der Induktionsschluß zeigt ferner, daß jeder Bereich aus
$\mathfrak M(\mathfrak G)$ einem Bereich aus $\mathfrak L(\mathfrak G)$ isomorph
ist. Denn sei $\mathfrak G_1$ der erste Bereich für den dies nicht erfüllt;
$\mathfrak G_1$ gehört entweder zu $\mathfrak L(\mathfrak G)$ oder ist einem
vorangehenden Bereich $\mathfrak G_0$ isomorph, der nach Voraussetzung einem
Bereich aus $\mathfrak L(\mathfrak G)$ isomorph ist, was folglich auch für
$\mathfrak G_1$ gilt. Da jeder Bereich $\mathfrak G$ zu einer Menge
$\mathfrak M^*(\mathfrak G)$ gehört und folglich einem Bereich aus
$\mathfrak M(\mathfrak G)$ isomorph ist, \emph{ist somit durch
$\mathfrak L(\mathfrak G)$ die Gesamtheit der Klasse von Bereichen
$\mathfrak G$ repräsentiert.}

Ersetzt man in einem Bereich $\mathfrak G$ aus $\mathfrak L(\mathfrak G)$ die
Basisgrößen $\eta$ durch diejenigen $\eta^*$ irgend einer anderen Basis, so
entsteht --- wie oben gezeigt --- ein zu $\mathfrak G$ isomorpher Bereich. Sei
umgekehrt $\mathfrak G^*$ ein beliebiger Bereich und also einem Bereich
$\mathfrak G$ aus $\mathfrak L(\mathfrak G)$ isomorph. Entsprechen dabei den
Basisgrößen $\eta$ die Größen $\eta^*$ aus $\mathfrak G^*$, so bilden diese
wieder eine algebraische Basis, und $\mathfrak G^*$ enthält dieselben
algebraischen Funktionen von $\eta^*$ wie $\mathfrak G$ von $\eta$ --- oder
deren Konjugierte. \emph{Jeder zu $\mathfrak G$ isomorphe Bereich} entsteht also,
indem man in $\mathfrak G$ und seinen in bezug auf $(\mathsf{H})$ Konjugierten\srcfn{*)}{Die
Elemente dieser zu $\mathfrak G$ konjugierten Bereiche lassen sich sicher nach
II \emph{rational} durch die Elemente von $\mathfrak G$ ausdrücken, aber nicht
notwendig \emph{ganz und rational}, und die Konjugierten können somit von $\mathfrak G$
verschieden sein.} --- falls diese von $\mathfrak G$ verschieden --- die
algebraische Basis $\mathsf{H}$ jede mögliche algebraische Basis durchlaufen läßt. Aus
jedem festen Bereich $\mathfrak G_i$ aus $\mathfrak L(\mathfrak G)$ entsteht auf
diese Weise die Klasse $\mathfrak K_i$, die alle und nur die Bereiche
$\mathfrak G$ enthält die $\mathfrak G_i$ isomorph sind, aber möglicherweise
jeden Bereich mehrmals oder auch unendlich oft. Aus $\mathfrak K_i$ läßt sich
nach dem obigen Verfahren eine Teilmenge $\mathfrak K_i^*$ herausgreifen, die
jeden zu $\mathfrak G_i$ isomorphen Bereich einmal und nur einmal enthält.
Durchläuft $\mathfrak K_i^*$ alle Klassen, so erhält man also die Gesamtheit
aller Bereiche $\mathfrak G$, jeden Bereich \NFolio{9}{124}einmal und nur einmal. Zur
Charakterisierung der Klasse $\mathfrak K_i$ kann natürlich an Stelle von
$\mathfrak G_i$ irgend ein anderer Bereich der Klasse treten, aus dem sich wie
oben alle Bereiche aus $\mathfrak K_i$ ableiten lassen. Zusammenfassend erhalten
wir:

\emph{Aus $\mathfrak M(\mathfrak G)$ läßt sich eine Teilmenge
$\mathfrak L(\mathfrak G)$ herausgreifen, derart, daß die Bereiche $\mathfrak G$
aus $\mathfrak L(\mathfrak G)$ der Gesamtheit der Klassen (ohne Wiederholung)
eineindeutig zugeordnet sind. Dabei entsteht aus $\mathfrak G_i$ die zugehörige
Klasse $\mathfrak K_i$ dadurch, daß in $\mathfrak G_i$ und seinen in bezug auf
$(\mathsf{H})$ Konjugierten $\mathsf{H}$ jede mögliche algebraische Basis durchläuft. Bedeutet
$\mathfrak K_i^*$ alle voneinander verschiedenen Bereiche aus $\mathfrak K_i$,
und durchläuft $\mathfrak K_i^*$ alle Klassen, so entsteht die Gesamtheit aller
Bereiche $\mathfrak G$, jeder Bereich einmal und nur einmal.}\srcfn{*)}{$\mathfrak
M(\mathfrak G)$ ist dabei nach \S~6 und 7 zu konstruieren: man ergänze nach \S~7
eine algebraische Basis $\mathsf{H}$ zu jeder aus ihr hervorgehenden rationalen Basis
$\Theta$, mit Nebenbedingung, und bilde zu jedem $\Theta$ nach \S~6$^{\mathrm b}$ die
Gesamtheit $\mathfrak N(\mathfrak G)$ aller Bereiche $\mathfrak G$ die $\Theta$
enthalten.}

Analoges gilt für die Bereiche $\mathfrak H$ aus algebraisch-ganzen
transzendenten Zahlen.

\par\Needspace{5.8\baselineskip}\begin{center}\S~9.\\[0.3em]\textbf{Ein Beispiel von abzählbar unendlich vielen Klassen von Bereichen $\mathfrak G$.}\end{center}\nopagebreak[4]

Die Mächtigkeit der in \S~4$^{\mathrm b}$ und \S~6$^{\mathrm b}$ angegebenen Konstruktionen läßt sich
aus den Anmerkungen dazu ablesen als gleich der Mächtigkeit aller Wohlordnungen,
also gleich $2^c$, wenn $c$ die Mächtigkeit des Kontinuums bedeutet. Daraus läßt
sich aber kein Rückschluß ziehen auf die Mächtigkeit der Gesamtheit aller
Bereiche $\mathfrak G$, jeden Bereich einmal und nur einmal gezählt, und noch
weniger auf die Mächtigkeit aller Klassen. Daß die Anzahl der Klassen sicher
nicht endlich ist, sei noch an einem Beispiel von abzählbar unendlich vielen
Bereichen $\mathfrak G$ --- analog denen des \S~5 --- gezeigt, die sich alle als
wesentlich verschieden erweisen werden und somit abzählbar unendlich viele
Klassen liefern.\srcfn{**)}{Ebenso liefern die Bereiche $\mathfrak G$ des \S~5
abzählbar unendlich viele Klassen; der Nachweis ist aber etwas komplizierter.}

Analog \S~5, (1) bestehe der \emph{Bereich $\mathfrak G_\sigma$ aus der Gesamtheit der
Größen}
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\end{array}
\]
\emph{wo $a_i(\eta)$ homogene Formen $i^{\mathrm{ter}}$ Dimension der $\eta$ bedeuten; und
der Modul $\mathfrak M_\sigma$ als Basis alle Potenzprodukte $\sigma^{\mathrm{ter}}$
Dimension der $\eta$\srcfn{***)}{Natürlich treten bei jedem einzelnen $z$ nur
\emph{endlich} viele Potenzprodukte der $\eta$ im Modul auf.} und als Multiplikatoren
alle ganzen algebraischen Funktionen der $\eta$ enthält.} Wir zeigen, daß bei
einer isomorphen Beziehung zwischen zwei Bereichen $\mathfrak G_\sigma$ und
$\mathfrak G_\tau$ $(\sigma\ne\tau)$ notwendig auch die Moduln
$\mathfrak M_\sigma$ und $\mathfrak M_\tau$ sich isomorph entsprechen, woraus
leicht die Unmöglichkeit folgt.
Die Unbestimmten in $\mathfrak G_\tau$ \NFolio{9}{125}seien mit $\zeta$ bezeichnet; durch die
isomorphe Beziehung seien diesen $\zeta$ die Größen $f(\eta)$ aus
$\mathfrak G_\sigma$ zugeordnet. Da die isomorphe Beziehung auch bei
Quotientenbildung erhalten bleibt, entspricht dadurch dem Bereich
$\mathfrak G_\zeta$ aller ganzen algebraischen Funktionen der $\zeta$ ein
\emph{algebraisch-ganz abgeschlossener Bereich} $\mathfrak T$, bestehend aus allen
Funktionen, die algebraisch-ganz von den $f(\eta)$ abhängen, also auch in den
$\eta$ algebraisch-ganz sind.

Es entspreche (1) einer Größe aus $\mathfrak M_\tau$; dann muß wegen der
Moduleigenschaft von $\mathfrak M_\tau$ auch das Produkt von (1) mit einer
beliebigen Größe $\psi(\eta)$ aus $\mathfrak T$ zu $\mathfrak G_\sigma$
gehören, in Formeln:
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\]
Da durch Nullsetzen aller $\eta$ sich $a_0\cdot\psi(0)=b_0$ ergibt, schreibt (2) sich
um in
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\end{array}
\]
Da nun neben $\psi(\eta)$ auch die Funktionen
\[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\]
für jedes $\nu$ zu $\mathfrak T$ gehören, und da $\chi_\nu(0)=0$ ist, gelten
analog (3) die Formeln:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle (a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\end{array}
\]
Es bezeichne $A(\eta)$ vom Grade $\lambda$ das Produkt von
$\chi_1=\psi(\eta)-\psi(0)$ mit seinen $\varkappa-1$ Konjugierten; wegen
$\chi_1(0)=0$ muß $A(\eta)$ mit Gliedern mindestens erster Dimension beginnen.
Aus (4) ergibt sich:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\end{array}
\]
und also, für $a_0\ne0$ analog wie in \S~3: $\lambda>\nu\varkappa$. Da aber
$\nu<\frac{\lambda}{\varkappa}$ im Widerspruch zu der algebraisch-ganzen
Abgeschlossenheit von $\mathfrak T$ steht, wird notwendig $a_0=0$. Aus (4)
ergibt sich jetzt:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1};
\end{array}
\]
und daraus, da $A(\eta)$ mit Gliedern mindestens erster Dimension beginnt,
$c_1^{(\nu)}(\eta)=0$. Also hat man in voller Analogie zu (5) für jedes $\nu$:
\[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa}
\]
und daraus $a_1(\eta)=0$. So fortfahrend gibt die abwechselnde Anwendung von
(5) und (6):
\[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0;
\]
d. h. da die analoge Betrachtung auch in bezug auf $\mathfrak G_\tau$ gilt:
\emph{Bei jeder isomorphen Beziehung zwischen $\mathfrak G_\sigma$ und
$\mathfrak G_\tau$ $(\sigma\ne\tau)$ entsprechen die Moduln $\mathfrak M_\sigma$
und $\mathfrak M_\tau$ sich isomorph.}

Sei etwa $\sigma>\tau$: den Unbestimmten $\zeta$ hatten die Größen $f(\eta)$ aus
$\mathfrak G_\sigma$ entsprochen; und da sich alle Größen aus $\mathfrak G_\tau$
durch Polynome der $\zeta$ mod. $\mathfrak M_\tau$ \NFolio{9}{126}darstellen lassen, ergeben sich
wegen des Entsprechens von $\mathfrak M_\tau$ und $\mathfrak M_\sigma$ alle
Größen aus $\mathfrak G_\sigma$ als Polynome der $f(\eta)$ mod.
$\mathfrak M_\sigma$. Da wegen $\sigma>\tau\geqq1$ die Unbestimmten $\eta$ sicher
nicht zu $\mathfrak M_\sigma$ gehören, und also ganz und rational durch die
$f(\eta)$ mod. $\mathfrak M_\sigma$ ausdrückbar sind, muß es $f(\eta)$ mit
nicht verschwindenden linearen Gliedern geben. Es entspreche also:
\[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\]
\[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad\text{für }a_0\ne0;
\]
\[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad\text{für }a_0=0.
\]
$\zeta^\tau$ gehört zu $\mathfrak M_\tau$; $[f(\eta)]^\tau$ beginnt mit nicht
verschwindenden Gliedern $0^{\mathrm{ter}}$ oder $\tau^{\mathrm{ter}}$ Dimension und kann wegen
$\tau<\sigma$ nicht zu $\mathfrak M_\sigma$ gehören, im Widerspruch zu dem
abgeleiteten Entsprechen von $\mathfrak M_\sigma$ und $\mathfrak M_\tau$. Da der
Fall $\tau>\sigma$ durch Vertauschen von $\eta$ mit $\zeta$ miterledigt ist, ist
somit gezeigt, daß \emph{die Bereiche $\mathfrak G_\sigma$ und $\mathfrak G_\tau$}
\emph{nicht-isomorph oder wesentlich verschieden sind.} \emph{Durch die
Bereiche $\mathfrak G_i$} $(i=1,2,\cdots$ in inf.$)$ \emph{ist somit ein Beispiel
von abzählbar unendlich vielen Klassen von Bereichen $\mathfrak G$ gegeben.}

\srcspaced{Bemerkung.} Obwohl also je zwei Bereiche $\mathfrak G_i$ nicht-isomorph
sind, kann sehr wohl \emph{von zwei Bereichen} jeder einem Teil des andern isomorph
sein.\srcfn{*)}{Dies Verhalten kann auch bei Körpern auftreten, vgl. Steinitz,
a. a. O. Schluß.} Sei etwa $\tau=1$, $\sigma$ beliebig:
\[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
G_\sigma\Sic{61}:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\]
Durch die Zuordnung $\zeta=\eta$ wird $\mathfrak G_\sigma$ ein echter Teiler von
$\mathfrak G_1$; durch die in $\mathfrak G_1$ und $\mathfrak G_\sigma$
gegenseitig eindeutige Zuordnung: $\zeta=\eta^\sigma$, $\eta=\sqrt[\sigma]{\zeta}$
wird umgekehrt $\mathfrak G_1$ ein echter Teiler von $\mathfrak G_\sigma$; jedes
$\mathfrak G_\sigma$ ist also auch einem echten Teiler von sich selbst isomorph. Im
Gegensatz zu dem Durchschnittsbegriff existiert also der Begriff der
Durchschnittsklasse --- d. h. einer Klasse derart, daß jeder ihrer Bereiche einem
\emph{echten} Teiler jedes Bereiches jeder anderen Klasse isomorph wäre --- nicht,
wenigstens nicht als eindeutig bestimmter.

\par\Needspace{5.8\baselineskip}\begin{center}\S~10.\\[0.3em]\textbf{Die ganzen Größen eines beliebigen Körpers.}\end{center}\nopagebreak[4]

Die Entwicklungen der vorhergehenden Paragraphen haben --- sofern man in die
Definitionseigenschaften III und IV für die Bereiche $\mathfrak G$ die
\emph{algebraischen} Zahlen nicht mit aufnimmt --- für die Bereiche $\mathfrak G$ sich
nur auf die Tatsache gestützt, daß die Gesamtheit aller komplexen Zahlen einen
Körper bildet\srcfn{**)}{Nur in \S~7 wurde die weitere Voraussetzung benutzt, daß
der \glqq{}Primkörper\grqq{} der rationalen Zahlen unendlich viele Elemente enthält; im Falle
eines Primkörpers von nur endlich vielen Elementen fällt aber --- wie wir sehen
werden --- dieser Paragraph einfach fort.}; für die Bereiche $\mathfrak H$ auf
die weitere, daß dieser \NFolio{9}{127}Körper algebraisch abgeschlossen ist. Die gewonnenen
Resultate lassen daher direkt die \emph{Verallgemeinerung auf den allgemeinsten
Körper} zu, der nach Weber und E. Steinitz\srcfn{*)}{a. a. O., Einleitung.}
abstrakt definiert ist als \glqq{}ein System von Elementen mit zwei Operationen;
Addition und Multiplikation, welche dem assoziativen und kommutativen Gesetz
unterworfen, durch das distributive Gesetz verbunden sind, und unbeschränkte und
eindeutige Umkehrungen zulassen.\grqq{}\srcfn{**)}{Nur die Division durch Null ist
auszuschließen.}

Jeder solche Körper enthält ein Einheitselement, und folglich den durch die
Operationen der Addition und Multiplikation und ihrer Umkehrungen daraus
abgeleiteten \glqq{}Primkörper\grqq{}, der entweder vom Typus der rationalen Zahlen
(Charakteristik 0) oder vom Typus des Restklassensystems einer Primzahl $p$
(Charakteristik $p$) ist.\srcfn{***)}{Steinitz, \S~4.} Die \emph{ganzen Größen des
Primkörpers} sind dann wohldefiniert als die durch Addition und Subtraktion aus
dem Einheitselement hervorgehenden Größen; für Primkörper von der
Charakteristik $p$ erschöpfen die ganzen Größen schon den Primkörper, es gibt
keine gebrochenen Größen des Primkörpers. Jeder algebraisch abgeschlossene
Körper enthält einen \glqq{}absolut algebraischen Körper\grqq{}, der aus dem Primkörper
durch Adjunktion aller in bezug auf den Primkörper algebraischen Elemente
hervorgeht; der also für Körper von der Charakteristik 0 vom Typus des Körpers
aller algebraischen Zahlen ist. Die \emph{algebraisch-ganzen Größen des absolut
algebraischen Körpers} sind dann wohldefiniert als alle Größen, die
algebraisch-ganz von den ganzen Größen des Primkörpers abhängen (oder --- was
dasselbe ist --- von der Einheit); für Körper von der Charakteristik $p$
existieren also auch keine algebraisch-gebrochenen Größen des absolut
algebraischen Körpers. Nach diesen Vorbemerkungen läßt sich die Definition der
\glqq{}ganzen\grqq{} und \glqq{}algebraisch-ganzen\grqq{} Größen auf beliebige Körper, bzw. auf
algebraisch abgeschlossene übertragen: Die \emph{ganzen Größen eines Körpers
$\mathfrak K$} sind definiert als ein \emph{Integritätsbereich $\mathfrak G$ von Größen
aus $\mathfrak K$, dessen Quotientenkörper\srcfn{$\dagger$)}{D. h. der aus allen
Quotienten von je zwei Größen aus $\mathfrak G$ bestehende Körper.}
$\mathfrak K$ erschöpft und der das Einheitselement, aber keine gebrochene Größe
des Primkörpers enthält.}

Die \emph{algebraisch-ganzen Größen eines algebraisch-abgeschlossenen Körpers
$\mathfrak L$} sind definiert als ein \emph{algebraisch-ganz abgeschlossener
Integritätsbereich $\mathfrak H$ von Größen aus $\mathfrak L$, dessen
Quotientenkörper $\mathfrak L$ erschöpft und der das Einheitselement, aber keine
algebraisch-gebrochene Größe des absolut algebraischen Körpers enthält.}

Für \NFolio{9}{128}Körper von der Charakteristik Null gelten wörtlich die in den vorangehenden
Paragraphen gewonnenen Resultate, wenn man nur die \glqq{}algebraischen Zahlen\grqq{} durch
die Größen des Primkörpers, bzw. absolut algebraischen Körpers ersetzt. Für
Körper von der Charakteristik $p$ vereinfachen die Resultate sich noch
wesentlich dadurch, daß der Primkörper keine gebrochenen Größen enthält und die
Nebenbedingung für die rationale Basis und die zu adjungierenden Systeme also
einfach wegfällt.\srcfn{*)}{Vgl. die erste Anmerkung zu diesem Paragraphen.}
Somit lautet das Resultat: \emph{Die abstrakte Definition läßt als ganze Größen
eines Körpers von der Charakteristik $p$ zu: jeden aus einer beliebigen
rationalen Basis abgeleiteten Integritätsbereich, den Körper selbst und jeden
zwischen diesen Bereichen und dem Körper liegenden Integritätsbereich.}
Entsprechend gelten als \emph{algebraisch-ganze Größen eines algebraisch
abgeschlossenen Körpers von Primzahlcharakteristik: jeder algebraisch-ganz
abgeschlossene Integritätsbereich, der zwischen dem aus einer algebraischen Basis
abgeleiteten und dem Körper selbst liegt --- mit Einschluß der beiden
Grenzbereiche.} Für die allgemeinsten Körper von Primzahlcharakteristik ist also
wie bei den zugehörigen Primkörpern der Unterschied zwischen Ganz und Gebrochen
verwischt.

\medskip
\srcspaced{Erlangen}, 30. März 1915.

\PaperStart{10}{1916}{Die Funktionalgleichungen der isomorphen Abbildung}\NFolio{10}{536}
\setcounter{footnote}{0}

\relax
\begin{center}
{\Large\bfseries Die Funktionalgleichungen der isomorphen\\ Abbildung.\par}
\vspace{0.75em}
Von\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Math. Ann. 77 (1916), S. 536--545
\end{center}

\vspace{3em}

Nach Dedekind\srcfn{*)}{Vgl. etwa: Dirichlet-Dedekind, Vorlesungen über Zahlentheorie (4. Aufl.). Supplement XI, \S~161. Die der Gruppentheorie nachgebildete Bezeichnung \qtext{\protect\Example{55}isomorphe Abbildung} oder \qtext{Isomorphismus} findet sich erst in der späteren Literatur; Dedekind spricht von den \qtext{Permutationen eines Körpers}.} versteht man unter einer \emph{isomorphen Abbildung des Körpers} \(\Afield\) \emph{auf ein System} \(\Bfield\) --- das sich nachträglich ebenfalls als Körper ergibt --- \emph{eine solche eindeutige Zuordnung, daß jedem Element aus} \(\Afield\) \emph{ein und nur ein Element aus} \(\Bfield\) \emph{entspricht; und daß der Summe, der Differenz, dem Produkt und dem Quotienten irgend zweier Elemente aus} \(\Afield\) \emph{immer wieder Summe, Differenz, Produkt und Quotient der eindeutig entsprechenden Elemente aus} \(\Bfield\) \emph{zugeordnet sind.}

Eine solche Abbildung sei durch eine --- nach dem Obigen eindeutige --- Funktion \(f(z)\) vermittelt. Durchläuft dann \(z\) alle Elemente \(x,y,\cdots\) des Körpers \(\Afield\), so ist also \(f(z)\) charakterisiert durch die Funktionalgleichungen:
\[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\]
\emph{Im folgenden sollen die allgemeinsten eindeutigen Lösungen} \(f(z)\) \emph{dieser Funktionalgleichungen angegeben werden, wenn} \(x,y,\cdots\) \emph{alle reellen und komplexen Zahlen durchläuft; also die allgemeinste Funktion} \(f(z)\), \emph{die eine isomorphe Abbildung des Körpers aller komplexen Zahlen leistet.}\srcfn{**)}{Diese Frage wurde mir gegenüber gelegentlich von Herrn Landau aufgeworfen. Wie ich nachträglich bemerke, findet sich ein \emph{Teil} der Lösungen schon bei H. Lebesgue: Sur les transformations ponctuelles, transformant les plans en plans. Atti Acad. Torino, 1906/07; und ebenso implizit bei A. Ostrowski: Über einige Fragen der allgemeinen Körpertheorie. Crelles Journal 143 (1913), \S~2.} Ganz analog ergibt sich die Lösung für beliebige Körper.

Die allgemeinsten Lösungen der Funktionalgleichung (1) hat G. Hamel\srcfn{*)}{G. Hamel: Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\), Math. Ann. 60, S. 459 (1905).} vermöge einer \emph{linearen} \NFolio{10}{537}Basis aller Zahlen konstruiert. Die hier gegebene Konstruktion der Lösungen von (1) bis (4) --- also der Abbildungsfunktion, der gegenüber die rationalen und algebraischen Operationen invariant sind --- bedient sich der \emph{rationalen} und \emph{algebraischen} Basis aller Zahlen. Nachdem in 1. die isomorphe Abbildung genauer diskutiert wird, werden in 2. notwendige Bedingungen für \(f(z)\) gegeben, die in 3., als hinreichend erkannt, zur wirklichen Konstruktion führen.\srcfn{**)}{Vgl. parallel verlaufende Betrachtungen in meiner Arbeit: Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen. Math. Ann. 77, S. 103 (1915), besonders \S~8 und \S~10.} --- Die Lösungen von (1) bis (4) sind bekanntlich mit Ausnahme von \(f(z)=z\) oder \(\overline z\) unstetig; in 4. wird weitergehend gezeigt, daß sie \qtext{extrem unstetig} sind --- eine Tatsache, die G. Hamel für die reellen Lösungen von (1) nachgewiesen hat, die aber dort im Komplexen nicht erfüllt zu sein braucht.\srcfn{***)}{Die Hamelsche Bezeichnung \qtext{total unstetig} wird in der sonstigen Literatur in anderem Sinne gebraucht.}

\medskip
1. Wir ziehen zunächst einige Folgerungen aus den Funktionalgleichungen (1) bis (4), und zwar direkt für allgemeine Körper \(\Afield\). Nach (1) folgt aus der Eindeutigkeit: \(f(0)=0\). Bei nicht verschwindendem \(f(y)\) kann also auch das ursprüngliche \(y\) nicht verschwinden, und die Funktionalgleichungen (1) bis (4) zeigen somit, daß \emph{das Abbildungssystem} \(\Bfield\) \emph{aller Werte} \(f(z)\) \emph{wieder einen Körper bildet.} Schreibt man umgekehrt die Anfangsbedingung \(f(0)=0\) vor, so folgt aus (2) die Eindeutigkeit der Funktion \(f(z)\): \emph{Eindeutigkeitsforderung oder Anfangsbedingung} \(f(0)=0\) \emph{sind also gleichwertig.} Aus (4) folgt, daß \(f(z)\) nicht identisch verschwinden kann; aus (3) weiter, daß \(f(z)\) nur verschwindet für \(z=0\). Denn aus \(f(y)=0\) und \(y\ne0\) würde folgen, da \(\frac{z}{y}\) auch zu \(\Afield\) gehört:
\[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\]
also im Widerspruch zu (4) identisches Verschwinden von \(f(z)\). Aus \(f(x)=f(y)\) folgt somit \(x=y\); d. h. jedem Wert von \(f(z)\) entspricht auch ein und nur ein Wert von \(z\): \emph{\(f(z)\) ist eine umkehrbar eindeutige Funktion von} \(z\). Wie die Funktionalgleichungen zeigen, ist die durch die Umkehrfunktion vermittelte Abbildung wieder eine isomorphe. Da jede rationale Operation aus einer endlichen Anzahl von Additionen, Multiplikationen und ihrer Umkehrungen zusammengesetzt ist, kann man also auch sagen: \emph{Durch die isomorphe Abbildung ist eine eineindeutige Beziehung zwischen den Elementen aus} \(\Afield\) \emph{und aus} \(\Bfield\) \emph{hergestellt, derart, daß alle zwischen je endlich vielen Elementen aus} \(\Afield\) \emph{bestehenden rationalen Relationen:}
\[
F(x,y,\cdots,t)=0
\]
\emph{in} \(\Bfield\) \emph{erhalten bleiben und umgekehrt.}

Es sei noch bemerkt, daß \(f(z)\) für einen Körper schon charakterisiert \NFolio{10}{538}ist durch die Funktionalgleichungen (1) und (3), die Forderung daß \(f(z)\) nicht identisch verschwindet und die Anfangsbedingung \(f(0)=0\). Es folgt nämlich (2) aus (1), indem man \(x\) durch das zu \(\Afield\) gehörige \((x-y)\) ersetzt; und dann ergibt (2) und \(f(0)=0\) die Eindeutigkeit von \(f(z)\); wie oben gezeigt, folgt aus (3) weiter, indem man \(x\) durch das zu \(\Afield\) gehörige \(\frac{x}{y}\) ersetzt, daß \(f(y)\) für \(y\ne0\) nicht verschwinden kann, also die Gültigkeit von (4) und zugleich die Eineindeutigkeit. Legt man statt eines Körpers einen Integritätsbereich \(\Jdom\) zugrunde, so braucht \(\frac{x}{y}\) nicht zu \(\Jdom\) zu gehören, und man kann aus (3) nicht auf Eineindeutigkeit schließen. Hier genügt aber die folgende, bekannteste Fassung: Eine isomorphe Abbildung ist eine \emph{eineindeutige} Zuordnung zwischen den Elementen aus \(\Jdom\) und \(\Jdom'\), derart, daß der Summe und dem Produkt immer Summe und Produkt entsprechen.\srcfn{*)}{Vgl. zu Nr. 1: Dedekind a. a. O. \S~161.}

\medskip
2. Von jetzt an sei der Einfachheit halber an Stelle von \(\Afield\) der Körper \(\Cfield\) aller reellen und komplexen Zahlen zugrunde gelegt. Es handelt sich zunächst um die Diskussion der Wertsysteme, die \(f(z)\) annimmt. Aus (3) oder (4) folgt: \(f(1)=1\), und daraus vermöge der Funktionalgleichungen für jede \emph{rationale} Zahl \(\alpha\): \(f(\alpha)=\alpha\); \emph{jede rationale Zahl entspricht also bei der Abbildung sich selbst.} Da eine \emph{algebraische} Zahl \(\beta\) einer irreduziblen Gleichung mit rationalen Zahlkoeffizienten \(F(\beta,\alpha)=0\) genügt, folgt nach 1. und dem eben Bemerkten für \(f(\beta)\): \(F(f(\beta),\alpha)=0\); \emph{jede algebraische Zahl geht also in sich oder eine ihrer Konjugierten über}, und der Gesamtheit der algebraischen Zahlen entspricht wegen der Eineindeutigkeit wieder der Körper aller algebraischen Zahlen. Um das Verhalten der \emph{transzendenten} Zahlen zu erkennen und zugleich die konjugierten Werte zu trennen, legen wir eine \emph{rationale Basis aller Zahlen}\srcfn{**)}{Vgl. meine zitierte Arbeit über \qtext{ganze transzendente Zahlen}, \S~6.} zugrunde, d. h. ein System \(\Theta\) von Zahlen \(\vartheta\), die alle Zahlen rational --- mit rationalen Zahlkoeffizienten\srcfn{***)}{Unter \qtext{rationaler Funktion} soll immer eine solche, deren Koeffizienten auch \emph{rationale} Zahlen sind, verstanden sein.} --- auszudrücken gestatten, während bei mindestens einer Wohlordnung keine Basiszahl rational durch endlich viel vorangehende ausdrückbar ist. Die Existenz dieser Basis folgt genau analog wie lineare und algebraische Basen aus dem Wohlordnungssatz.
Es sei \(\Cfield\) \NFolio{10}{539}einer Wohlordnung \(\Omega\) unterworfen; dann ist jede Zahl entweder rational durch endlich viele vorangehende ausdrückbar --- oder von den vorangehenden rational unabhängig. Diese letzteren Zahlen bilden die Basis \(\Theta\), und der Induktionsschluß zeigt, daß wirklich jede Zahl rational durch endlich viele \(\vartheta\) ausdrückbar ist.

Zu jeder Basiszahl \(\vartheta\) ist der \qtext{Abschnittskörper \(\Kfield(\vartheta)\)} definiert, bestehend aus allen rationalen Verbindungen derjenigen Basiszahlen, die \(\vartheta\) in der Wohlordnung vorangehen. Als Abschnittskörper der ersten Basiszahl ist der Körper \(\Rfield\) aller rationalen Zahlen zu betrachten. \(\vartheta\) kann zweierlei Verhalten in bezug auf \(\Kfield(\vartheta)\) zeigen: es kann von \(\Kfield(\vartheta)\) algebraisch-abhängig oder algebraisch-unabhängig sein. Da nach 1. alle in \(\Cfield\) geltenden Relationen auch im Abbildungskörper gelten und umgekehrt, bildet die Gesamtheit der den \(\vartheta\) entsprechenden Werte \(f(\vartheta)\) eine Basis des Abbildungsbereichs, die vermöge der Wohlordnung von \(\Theta\) selbst wohlgeordnet ist. Dem Abschnittskörper \(\Kfield(\vartheta)\) entspricht also insbesondere der Abschnittskörper \(\Kfield(f(\vartheta))\); und je nachdem \(\vartheta\) von \(\Kfield(\vartheta)\) algebraisch-abhängig oder unabhängig ist, gilt das gleiche von \(f(\vartheta)\) in bezug auf \(\Kfield(f(\vartheta))\); und im Fall der Abhängigkeit entsprechen sich auch die irreduzibeln Gleichungen für \(\vartheta\) und \(f(\vartheta)\). Die Gesamtheit der Werte \(\vartheta\), die jeweils von \(\Kfield(\vartheta)\) algebraisch-unabhängig sind, bilden --- wie wieder der Induktionsschluß zeigt --- eine \emph{algebraische Basis aller Zahlen}\srcfn{*)}{Vgl. E. Zermelo: Über ganze transzendente Zahlen, \S~1, Math. Ann. 75 (1914).}, d. h. ein System \(\mathsf{H}\) von Zahlen \(\eta\), die alle Zahlen algebraisch auszudrücken gestatten, zwischen denen selbst aber keine algebraischen Relationen bestehen. Dieser algebraischen Basis \(\mathsf{H}\) entspricht im Abbildungsbereich wieder eine algebraische Basis \(\mathsf{Z}\), die wegen der Eineindeutigkeit von gleicher Mächtigkeit wie \(\mathsf{H}\) ist --- und zwar von der Mächtigkeit des Kontinuums, da durch algebraische Erweiterung die Mächtigkeit bekanntlich nicht vergrößert wird.\srcfn{**)}{Vgl. E. Steinitz: Algebraische Theorie der Körper. Crelles Journal 137 (1910), \S~24.} Aus der Kenntnis der Werte \(f(\vartheta)\) ergibt sich aber \(f(z)\) unmittelbar für alle Wertsysteme, da aus \(z=\psi(\vartheta)\) stets folgt: \(f(z)=\psi(f(\vartheta))\).

\medskip
3. Wir zeigen jetzt, daß die gefundenen notwendigen Bedingungen tatsächlich auch die Konstruktion von \(f(z)\) leisten. Die der algebraischen Basis \(\mathsf{H}\) eineindeutig entsprechende Basis \(\mathsf{Z}\) werde folgendermaßen konstruiert und \(\mathsf{H}\) zugeordnet: Man lege eine zweite Wohlordnung \(\Omega'\) zugrunde, die eine algebraische Basis \(\mathsf{Z}'\) aller Zahlen liefert; es sei \(\mathsf{Z}\) --- mit den Elementen \(\zeta\) --- eine Teilmenge von \(\mathsf{Z}'\) von gleicher Mächtigkeit wie \(\mathsf{Z}'\), und folglich wie \(\mathsf{H}\). Jedem Element \(\eta_i\) von \(\mathsf{H}\) sei nun ein (gleich \NFolio{10}{540}numeriertes) \(\zeta_i\) eineindeutig zugeordnet durch die Bestimmung: \(\zeta_i\) sei das in der Wohlordnung \(\Omega'\) \emph{erste} aller derjenigen Elemente aus \(\mathsf{Z}\), die keinem \(\eta_i\) vorangehenden Element aus \(\mathsf{H}\) zugeordnet sind.

Nun sei \(f(z)\) \emph{definiert:}
\begin{enumerate}
\item[a)] \emph{für alle rationalen Zahlen} \(\alpha\) \emph{durch} \(f(0)=0\), \(f(\alpha)=\alpha\);
\item[b)] \emph{für alle Größen der algebraischen Basis} \(\mathsf{H}\) \emph{durch} \(f(\eta_i)=\zeta_i\);
\item[c)] \emph{für alle übrigen Größen} \(\vartheta\) \emph{der rationalen Basis} \(\Theta\) --- \emph{die vom Abschnittskörper} \(\Kfield(\vartheta)\) \emph{algebraisch abhängen und folglich einer in} \(\Kfield(\vartheta)\) \emph{irreduzibeln Gleichung} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\) \emph{genügen} --- \emph{als Nullstelle der Gleichung} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\);
\item[d)] \emph{für alle übrigen Werte} \(z\), \emph{die nach der Definition von} \(\Theta\) \emph{als} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\) \emph{darstellbar sind durch} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\).\srcfn{*)}{In (d) ist (a) als Spezialfall enthalten.}
\end{enumerate}
Um zu zeigen, daß das so definierte \(f(z)\) tatsächlich den Funktionalgleichungen (1) bis (4) genügt, genügt nach Nr. 1 der Nachweis für (1) und (3), da \(\Cfield\) ein Körper ist und \(f(z)\) wegen (a) und (b) nicht identisch verschwinden kann und überdies die Anfangsbedingung \(f(0)=0\) erfüllt. Vermöge der rationalen Basis \(\Theta\) drücke sich \(x,y,x+y\) aus durch:
\[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t);
\]
der Nachweis, daß \(f(z)\) der Funktionalgleichung (1):
\[
f(x)+f(y)-f(x+y)=0
\]
genügt, ist also nach (d) identisch damit, daß aus
\[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\]
stets folgt:
\[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\]
wo \(H_1,H_2\) \emph{ganze} rationale Funktionen ihrer Argumente bedeuten. Auf genau die gleiche Form der Bedingung führt aber auch die Funktionalgleichung (3); und das Erfülltsein aller Funktionalgleichungen ist also identisch mit dem Bestehen der --- nach Nr. 1 und 2 auch notwendigen --- Bedingung, daß für \emph{jede} ganze rationale Funktion \(H(\vartheta)\) stets folgt: \emph{aus} \(H(\vartheta)=0\) \emph{auch} \(H(f(\vartheta))=0\); \emph{aus} \(H(\vartheta)\ne0\) \emph{auch} \(H(f(\vartheta))\ne0\), letzteres wegen des Auftretens des Nenners.

Daß dies tatsächlich der Fall, zeigt der Induktionsschluß. Sei etwa in \(H(\vartheta_1\cdots\vartheta_t)\) die Basisgröße \(\vartheta_t\), die in der Wohlordnung letzte unter \(\vartheta_1\cdots\vartheta_t\);\srcfn{**)}{Die Ausdrücke \(H(\vartheta)\), die \emph{nullten} Grades in den \(\vartheta\) sind, gehen durch die Abbildung in sich über, brauchen also nicht weiter untersucht zu werden.} dann läßt sich \(H(\vartheta_1\cdots\vartheta_t)=0\) auffassen als eine Relation, der \(\vartheta_t\) in \NFolio{10}{541}bezug auf den Abschnittskörper \(\Kfield(\vartheta_t)\) genügt, und ebenso \(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\) als Relation von \(f(\vartheta_t)\) in bezug auf \(\Kfield(f(\vartheta_t))\). Wären nun nicht alle Relationen \(H(\vartheta)=0\) auch für \(f(\vartheta)\) erfüllt und umgekehrt, so müßte es eine erste Basisgröße --- etwa \(\vartheta_0\) --- geben, für die mindestens eine in bezug auf \(\Kfield(\vartheta_0)\) geltende Relation nicht für den Abbildungskörper erhalten bliebe oder umgekehrt, während die vorangehenden Abschnittskörper \(\Kfield(\vartheta_0)\) und \(\Kfield(f(\vartheta_0))\) isomorph wären. Insbesondere ist nach (a) der Abschnittskörper der ersten Basisgröße von \(\Theta\), der Körper \(\Rfield\) aller rationalen Zahlen, seinem Abbildungskörper isomorph. Sei nun \(H(\vartheta_0)\) von der Form:
\[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\]
wo \(a_i(\vartheta)\) Größen aus \(\Kfield(\vartheta_0)\). Dann sind zwei Möglichkeiten:

1) \(\vartheta_0\) ist von \(\Kfield(\vartheta_0)\) algebraisch unabhängig: Dann ist \(H(\vartheta_0)=0\) identisch in \(\vartheta_0\) erfüllt,\srcfn{*)}{Vermöge der Ausdrückbarkeit der \(x,y,\cdots\) durch die \(\vartheta\) kann diese Form der Relation sehr wohl auftreten.}, man hat \(a_i(\vartheta)=0\) für alle Koeffizienten und folglich wegen des Isomorphismus von \(\Kfield(\vartheta_0)\) und \(\Kfield(f(\vartheta_0))\) auch \(a_i(f(\vartheta))=0\); aus \(H(\vartheta_0)=0\) folgt also stets \(H(f(\vartheta_0))=0\). Sei umgekehrt \(H(f(\vartheta_0))=0\); da \(\vartheta_0\) --- als von \(\Kfield(\vartheta_0)\) algebraisch-unabhängig --- zu der algebraischen Basis \(\mathsf{H}\) gehört, gehört \(f(\vartheta_0)\) nach (b) zu der algebraischen Basis \(\mathsf{Z}\) und ist von \(\Kfield(f(\vartheta_0))\) algebraisch-unabhängig. Es verschwinden also alle \(a_i(f(\vartheta))\) und wegen des Isomorphismus alle \(a_i(\vartheta)\); aus \(H(f(\vartheta_0))=0\) folgt \(H(\vartheta_0)=0\) oder aus \(H(\vartheta_0)\ne0\) auch \(H(f(\vartheta_0))\ne0\).

2) \(\vartheta_0\) ist von \(\Kfield(\vartheta_0)\) algebraisch-abhängig: Dann ist \(H(\vartheta_0)\) durch die in bezug auf \(\Kfield(\vartheta_0)\) irreduzible Gleichung \(F(\vartheta_0)\) teilbar, d. h. es gilt identisch in \(t\):
\[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\]
Da aber alle auftretenden Koeffizienten zu \(\Kfield(\vartheta_0)\) gehören, ist in dem isomorphen Körper \(\Kfield(f(\vartheta_0))\) die entsprechende Relation erfüllt:
\[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\]
Nach (c) war aber \(f(\vartheta_0)\) so gewählt, daß es Nullstelle von \(F(t;f(\vartheta))\); aus \(H(\vartheta_0)=0\) folgt also \(H(f(\vartheta_0))=0\).

Hat man umgekehrt \(H(f(\vartheta_0))=0\), so folgt ebenso aus der Teilbarkeit von \(H(t;a_i(f(\vartheta)))\) durch die in bezug auf \(\Kfield(f(\vartheta_0))\) irreduzible Funktion \(F(t;f(\vartheta))\) für den isomorphen Körper \(\Kfield(\vartheta_0)\) die Teilbarkeit von \(H(t;a_i(\vartheta))\) durch \(F(t;\vartheta)\); und da \(F(t;f(\vartheta))\) aus der irreduziblen Gleichung für \(\vartheta_0\) durch isomorphe Beziehung entstanden ist, und diese Beziehung eineindeutig ist, stellt \(F(t;\vartheta)\) notwendig die irreduzible Funktion dar, deren Nullstelle \(\vartheta_0\) ist. Aus \(H(f(\vartheta_0))=0\) folgt also \(H(\vartheta_0)=0\) oder aus \(H(\vartheta_0)\ne0\) auch \(H(f(\vartheta_0))\ne0\).

Aus \NFolio{10}{542}isomorphen Abschnittskörpern \(\Kfield(\vartheta_0)\) und \(\Kfield(f(\vartheta_0))\) gehen also durch Adjunktion von \(\vartheta_0\), bzw. \(f(\vartheta_0)\) auch isomorphe Körper hervor; die Annahme, daß dies für ein \(\vartheta_0\) nicht der Fall, führt zu einem Widerspruch. Somit ist bewiesen, daß \emph{die durch} (a) \emph{bis} (d) \emph{definierte Funktion} \(f(z)\) \emph{tatsächlich eine Lösung der Funktionalgleichungen} (1) \emph{bis} (4) \emph{darstellt, und zwar nach} 2. \emph{die allgemeinste.}

Alle zur Konstruktion von \(f(z)\) benutzten Überlegungen haben nur die Tatsache benutzt, daß die Gesamtheit \(\Cfield\) aller Zahlen einen \emph{Körper} bildet, und gelten somit für jeden abstrakt definierten Körper \(\Afield\); wobei zu bemerken ist, daß dem Körper \(\Rfield\) der rationalen Zahlen der \qtext{Primkörper} von \(\Afield\) entspricht, d. h. der aus dem Einheitselement von \(\Afield\) durch die Operationen der Addition und Multiplikation und ihrer Umkehrungen abgeleitete Körper. Ersetzt man daher in (a) bis (d) die rationalen Zahlen durch die Elemente des Primkörpers, so \emph{leistet die so entstehende Funktion} \(f(z)\) \emph{die allgemeinste isomorphe Abbildung eines beliebigen abstrakt definierten Körpers.}

\medskip
4. Es sei nun noch gezeigt, daß die für den Körper \(\Cfield\) aller reellen und komplexen Zahlen definierten Funktionen \(f(z)\) --- die bekanntlich mit Ausnahme von \(f(z)=z\) oder \(\overline z\) unstetig sind --- \emph{extrem unstetig} sind, d. h. daß es in der Umgebung jeder reellen oder komplexen Zahl \(z_0\) Werte \(z\) gibt, für die \(f(z)\) einem beliebig vorgegebenen Wert \(Z_0\) beliebig nahe kommt. Diese extreme Unstetigkeit kommt, wie G. Hamel a. a. O. nachgewiesen hat, den für alle \emph{reellen} Zahlen definierten \emph{reellen} Lösungen \(\varphi(x)\) der Funktionalgleichung (1) zu; aber --- wie die unten gegebenen Beispiele zeigen --- nicht notwendig den für das Komplexe definierten Lösungen. Hamel schließt folgendermaßen: Ist \(\varphi(x)\) von \(C\cdot x\) verschieden, so gibt es mindestens zwei Werte der linearen Basis\srcfn{*)}{Die lineare Basis aller (reellen) Zahlen ist gegeben durch ein System von (reellen) Zahlen, das alle (reellen) Zahlen linear, mit rationalen Koeffizienten, auszudrücken gestattet, während zwischen je endlich vielen Basiszahlen keine lineare Relation mit rationalen Koeffizienten besteht.}, etwa \(x_1\) und \(x_2\), so daß \(\varphi(x_1):x_1\ne\varphi(x_2):x_2\); dann haben die beiden Gleichungen
\[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\]
eine Lösung in reellen Zahlen \(\alpha,\beta\); und folglich läßt sich \(a\) und \(b\) durch \emph{rationale} Zahlen \(\alpha,\beta\) beliebig approximieren; wegen der \emph{rationalen} Zahlen \(\alpha,\beta\) stellt aber \(\alpha\varphi(x_1)+\beta\varphi(x_2)\) wirklich \(\varphi(\alpha x_1+\beta x_2)\) dar. Dieser Schluß versagt bei komplexen Wertsystemen; tatsächlich lassen sich auch im \NFolio{10}{543}Komplexen definierte Lösungen von (1) angeben, die unstetig, aber nicht extrem unstetig sind, etwa:
\[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x));
\]
wo \(\varphi(x)\) eine reelle, im Reellen extrem unstetige Lösung bedeutet; oder noch einfacher \(\varphi(z)=\varphi(x)\). Der reelle Teil von \(\varphi(z)\) ist beidemal extrem unstetig, während der imaginäre durch den reellen mitbestimmt ist.

Dies Verhalten, und zugleich das Verhalten der Funktion \(f(z)\), wird vollständig klar, wenn man den Begriff des Rangs einführt. Wir setzen \(z=x+iy\), \(\varphi(z)=X+iY\), und nennen \(\varphi(z)\) bzw. vom Rang vier, drei, zwei oder eins, je nachdem keine, eine, zwei oder drei linear unabhängige Relationen existieren:
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
wo die \(c\) natürlich reelle Zahlen sind.

1) Sei \(\varphi(z)\) vom \emph{Rang vier}. Dann existieren mindestens vier Werte der linearen Basis, etwa \(z_1,z_2,z_3,z_4\), so daß die Determinante
\[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\]
nicht verschwindet. Die Gleichungen
\[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\]
haben somit eine Lösung in reellen Zahlen \(\alpha,\cdots,\delta\), und \(a,b,A,B\) lassen sich durch \emph{rationale} Zahlen \(\alpha,\beta,\gamma,\delta\) beliebig approximieren. Man hat zudem:
\[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\]
\qtext{Im allgemeinen} sind also die Lösungen \(\varphi(z)\) auch im Komplexen extrem unstetig; die \emph{Unstetigkeitswerte} von \(\varphi(z)\) in der Umgebung von \(z_0=a+ib\) \emph{bilden eine zweidimensionale lineare Mannigfaltigkeit.}

2) \(\varphi(z)\) vom \emph{Rang drei}. Dann gibt es mindestens drei Wertsysteme der linearen Basis, etwa \(z_1,z_2,z_3\), so daß die obige Determinante den Rang drei hat. Die Werte \(a,b,A,B\), die der Relation
\[
c_1a+c_2b+c_3A+c_4B=0
\]
genügen, und nur diese, lassen sich beliebig approximieren; die \emph{Unstetigkeitswerte} bilden eine durch \(z_0=a+ib\) bestimmte \emph{eindimensionale lineare Mannigfaltigkeit}. \NFolio{10}{544}Wie die angegebenen Beispiele zeigen, kann dieser Fall wirklich eintreten.

3) \(\varphi(z)\) vom \emph{Rang zwei}. Da man stets zwei komplexe Zahlen \(z_1,z_2\) wählen kann, so daß
\(\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0\),
haben die Relationen die Form:
\[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\]
Das daraus sich ergebende
\[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\]
stellt aber die allgemeinste \emph{stetige} Lösung der Funktionalgleichung (1) im Gebiet der komplexen Zahlen dar.

4) \(\varphi(z)\) vom \emph{Rang eins}. Dieser Fall kann im Gebiet der komplexen Zahlen nicht eintreten, bedeutet im Gebiet der \emph{reellen} Zahlen die \emph{stetige} Lösung \(\varphi(x)=C\cdot x\).

Wir zeigen nun, daß die für alle reellen und komplexen Zahlen definierten \emph{Lösungen} \(f(z)\) \emph{der Funktionalgleichungen} (1) \emph{bis} (4) \emph{nur den Rang zwei oder vier} haben können. Dabei ergibt der Rang zwei nur die beiden \emph{stetigen} Funktionen \(f(z)=z\) oder \(\overline z\), wie die Spezialisierung \(f(1)=1\) und \(f(i)=\pm i\) in Verbindung mit 3) zeigt. Da der Rang eins schon oben ausgeschlossen, ist noch der Rang drei auszuschließen. Wir nehmen also an, daß mindestens eine Relation existiert:
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
so daß \(f(z)\) vom Rang drei, eventuell von niedrigerem ist, und zeigen, daß unter dieser Annahme stets der letztere Fall statt hat. Wie wieder die Spezialisierung \(f(1)=1\); \(f(i)=\pm i\) zeigt, geht die Relation über in:
\[
c_3(X-x)+c_4(Y\mp y)=0,
\]
wo \(c_3\) und \(c_4\) nicht gleichzeitig verschwinden. Sei vorerst etwa \(c_4=0\). Die Relation \((X-x)=0\) bedeutet aber, daß einem rein imaginären \(z\) auch ein rein imaginäres \(f(z)\) entspricht. Es gilt also für jedes reelle \(\mathfrak{y}\): \(f(i\mathfrak{y})=i\cdot\Yreal\), wo \(\Yreal\) wieder reell ist. Daraus folgt aber wegen
\[
f(i\mathfrak{y})=\pm i f(\mathfrak{y})\quad\text{auch}\quad f(\mathfrak{y})=\pm\Yreal;
\]
es entspricht also jedem reellen \(z\) auch ein reelles \(f(z)\); und wegen \((X-x)\Sic{62}\) gehen alle reellen Werte in sich über. Man hat somit nur \(f(z)=z\) oder \(\overline z\), also tatsächlich Rang zwei. Ganz analog schließt man, wenn \(c_3=0\), \(c_4\ne0\).

Sei nun \(c_3\) und \(c_4\) von Null verschieden, so daß die Relation in der Form geschrieben werden kann:
\[
(Y\mp y)=c\cdot(X-x)
\]
mit \emph{reellem}, \NFolio{10}{545}von Null verschiedenen, endlichen \(c\). Dies bedeutet aber, daß für \(y=\pm cx\) auch \(Y=c\cdot X\) wird. Somit gilt, unter Berücksichtigung der Funktionalgleichungen, für jedes reelle \(\mathfrak{x}\):
\[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\]
wo \(\Xreal\) wieder reell ist. Hier kann aber nach Nr. 1 der Faktor von \(f(\mathfrak{x})\) nicht identisch verschwinden, und die Division ergibt:
\[
f(\mathfrak{x})=\Xreal(\sigma+i\tau)
\]
mit reellen, von \(\mathfrak{x}\) und \(\Xreal\) unabhängigen \(\sigma\) und \(\tau\). Es gehört also insbesondere auch zu \(\mathfrak{x}=1\) ein reelles \(\mathfrak{X}_0\), und die Bedingung: \(1=\mathfrak{X}_0(\sigma+i\tau)\) zeigt, daß notwendig \(\tau=0\), also \(f(\mathfrak{x})=\sigma\cdot\Xreal\) wird. Es entspricht also jedem reellen \(z\) auch ein reelles \(f(z)\); oder aus \(y=0\) folgt notwendig \(Y=0\). Damit geht aber die lineare Relation für \emph{reelle} \(z\) über in \(X-x=0\);\srcfn{*)}{Hier wird die Tatsache benutzt, daß \(c\ne0\), daß also weder \(c_3\) noch \(c_4\) verschwindet, während vorher nur \(c_4\ne0\) benutzt war; deshalb mußte der Fall, daß eines dieser beiden verschwindet, vorweg genommen werden.} jeder reelle Wert entspricht sich selbst; man hat nur \(f(z)=z\) oder \(\overline z\), also tatsächlich Rang zwei. Damit ist der Rang drei in allen Fällen ausgeschlossen. Da aber --- wie die Untersuchungen der ersten Nummern zeigen --- unstetige Lösungen tatsächlich existieren und diese also notwendig vom Rang vier sein müssen, so gilt nach 1) der Satz: \emph{\glqq{}Alle Lösungen \(f(z)\) der Funktionalgleichungen \textup{(1)} bis \textup{(4)} --- mit Ausnahme der stetigen Lösungen \(f(z)=z\) oder \(\overline z\) --- sind im Reellen und im Komplexen extrem unstetig.}\srcfn{**)}{Lebesgue zeigt a. a. O., daß Real- und Imaginärteil von \(f(z)\) beide \qtext{nichtmeßbare} Funktionen von \(x\) und \(y\) sind; wie das Beispiel am Anfang von Nr. 4 \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\) zeigt, folgt daraus noch nicht die extreme Unstetigkeit im Komplexen.}

\medskip
\srcspaced{Erlangen}, 30. Oktober 1915.

\PaperStart{11}{1918}{Gleichungen mit vorgeschriebener Gruppe}\NFolio{11}{221}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries Gleichungen mit vorgeschriebener Gruppe.\par}
\vspace{0.75em}
Von\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1.5em}
Math. Ann. 78 (1918), S. 221--229
\end{center}

\vspace{4em}

Das Problem der Konstruktion von Gleichungen mit vorgeschriebener Gruppe läßt sich in zwei Richtungen angreifen, die man kurz als die \glqq{}irrationale\grqq{} oder die Wurzeln charakterisierende, und die \glqq{}rationale\grqq{} oder die Koeffizienten charakterisierende, bezeichnen kann.

In der \glqq{}irrationalen\grqq{} Richtung, die funktionentheoretisch-arithmetisch arbeitet, liegt der Kroneckersche Satz, daß alle Abelschen Körper im Gebiet der rationalen Zahlen Kreiskörper sind, und die entsprechenden Sätze für relativ-Abelsche Körper in bezug auf quadratische Zahlkörper. Diese Sätze geben einerseits die Realisierbarkeit aller Abelschen Gruppen in bezug auf diese speziellen Rationalitätsbereiche; anderseits liefern sie die \emph{Gesamtheit} der Gleichungen und geben zugleich einen tieferen Einblick in die Struktur der dadurch definierten Zahlkörper. Jeder einzelne Satz ist aber auf einen speziellen Rationalitätsbereich beschränkt; und jeder neue Rationalitätsbereich erfordert eine ganz neue Behandlung.

Die \glqq{}rationale\grqq{}, algebraisch arbeitende Richtung stützt sich auf den \protect\Example{43}Hilbertschen Irreduzibilitätssatz, demzufolge man sich in der Koeffizientendarstellung auf Parameterdarstellung beschränken kann. Hierher gehört z. B. die Existenz von beliebig vielen Gleichungen mit alternierender Grnppe\Sic{63} in bezug auf jeden beliebigen Rationalitätsbereich. Es fehlt hier naturgemäß der oben gekennzeichnete Einblick in die Struktur der durch die Gleichungen definierten Körper; der Vorzug dieser \glqq{}rationalen\grqq{} Richtung liegt aber darin, daß die Realisierbarkeit der Gruppen für \emph{alle Rationalitätsbereiche gleichzeitig} bewiesen wird; doch ergeben die bis jetzt bekannten Parameterdarstellungen im allgemeinen nicht die Gesamtheit der Gleichungen.\srcfn{*)}{Für \emph{auflösbare} Gleichungen läßt sich die Parameterdarstellung der Koeffizienten ersetzen durch diejenige der Wurzeln. Hier hat neuerdings F. Mertens für gewisse Gruppen 8. Grades allgemeinste Wurzeldarstellungen gegeben: \glqq{}Gleichungen 8\textsuperscript{ten} Grades mit Quaternionengruppen\grqq{}, Sitzb. d. Ak. d. Wiss., Wien, Abt. IIa, Bd. 125, S. 735. Wie ich dieser Note entnehme, hat schon vorher G. Bucht für stets herstellbare Normalformen der Gleichungen 3. und 4. Grades und der Gleichungen 8. Grades mit den erwähnten Gruppen die allgemeinsten Wurzelausdrücke angegeben: \glqq{}Über einige algebraische Körper achten Grades\grqq{}, Arkiv for Math., Astron. och Physik, Bd. 6, Nr. 30. [Zusatz bei der Korrektur.]}

Das Folgende ist ein Beitrag zu der \glqq{}rationalen\grqq{} Richtung; es werden \emph{hinreichende Bedingungen} angegeben für die \emph{Existenz von Parameterdarstellungen, die bei beliebigem Rationalitätsbereich die \srcspacedit{Gesamtheit} der Gleichungen mit vorgeschriebener Gruppe liefern}. \NFolio{11}{222}Diese Bedingungen bestehen darin, daß der zur Gruppe gehörige \protect\Example{52}Invariantenkörper --- Lagrangesche Gattungsbereich --- sich rational durch \emph{unabhängige} Funktionen des Bereichs darstellen läßt, eine \glqq{}Minimalbasis\grqq{} besitzt; oder anders ausgedrückt, dem Körper aller rationalen Funktionen von $n$ Unbestimmten isomorph ist. Dies ist, wie noch in \S~2 gezeigt wird, beispielsweise erfüllt bei allen bei den Gleichungen 3. und 4. Grades auftretenden Gruppen. Die wirkliche Aufstellung und genauere Diskussion dieser Gleichungen 3. und 4. Grades findet sich in der Dissertation von F. Seidelmann\srcfn{*)}{Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich. Erlangen 1916.}, von der ein Auszug dieser Mitteilung unmittelbar folgt.

Die Frage nach der Minimalbasis der Lagrangeschen Gattungsbereiche wurde --- wie schon in der Arbeit \glqq{}Körper und Systeme rationaler Funktionen\grqq{} (Math. Ann. 76) erwähnt --- unabhängig von dem dargelegten Zusammenhang mir gegenüber von E. Fischer aufgeworfen und gab den Anstoß zu den vorliegenden Untersuchungen.\srcfn{**)}{Vgl. Teil 2. der vorläufigen Mitteilung über \glqq{}Rationale Funktionenkörper\grqq{}, Jahresb. d. d. Math. Vereinig., Bd. 22, 1913.}

\par\Needspace{5.8\baselineskip}\begin{center}
\S~1.\\[0.75em]
\textbf{Hinreichende Bedingungen für die Parameterdarstellung.}
\end{center}\nopagebreak[4]

1. Die Möglichkeit, die Konstruktion von Gleichungen mit vorgeschriebener Gruppe auf Parameterdarstellung zurückzuführen, folgt aus dem Hilbertschen Irreduzibilitätssatz, der folgendes aussagt: Es habe die Gleichung
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\]
--- wo $F_i(\lambda_1\cdots\lambda_r)$ rationale Funktionen der unabhängigen Parameter $\lambda_1\cdots\lambda_r$, mit Koeffizienten aus einem Zahlkörper\srcfn{***)}{Anstelle des Zahlkörpers könnte auch ein allgemeiner Rationalitätsbereich treten.} $\Omega$ bedeuten --- in bezug auf den Körper $\Omega(\lambda_1\cdots\lambda_r)$ aller rationalen Funktionen von $\lambda_1\cdots\lambda_r$ mit Koeffizienten aus $\Omega$, die Gruppe $\Gamma$; dann kann man die Parameter $\lambda$ durch \NFolio{11}{223}beliebig viele rationale Zahlen ersetzen, so daß die entstehende numerische Gleichung
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\]
in bezug auf $\Omega$ eben die Gruppe $\Gamma$ besitzt. Ein solches $g(x)$ soll genauer durch $g_\Gamma$ bezeichnet werden.

Es fragt sich nun, ob sich eine \emph{solche Parameterdarstellung} (1) \emph{angeben läßt, daß die entstehende numerische Gleichung} (2) \emph{die \srcspacedit{Gesamtheit} aller $g_\Gamma$ durchläuft, wenn $\lambda_1\cdots\lambda_r$ alle Größen aus $\Omega$ durchlaufen} --- mit Ausschluß derjenigen Größen aus $\Omega$, die eine Reduktion der Gruppe bedingen.\srcfn{*)}{Hierher ist auch das Auftreten einer Doppelwurzel von $g(x)=0$ zu rechnen.} Mit anderen Worten: das nichtlineare Gleichungssystem:
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\]
soll für jedes Wertsystem $a_1\cdots a_n$, das einem $g_\Gamma$ entspricht, eine Lösung besitzen und zwar in Größen $\lambda_1\cdots\lambda_r$ aus $\Omega$. Da das Gleichungssystem (3) nichtlinear ist, muß von vornherein bei der Forderung, die \emph{Gesamtheit} der $g_\Gamma$ durch \emph{eine} Parameterdarstellung zu erhalten, eine Einschränkung gemacht werden. Es können nämlich bei solchen nichtlinearen Systemen immer singuläre, einer algebraischen Relation $H(a_1\cdots a_n)=0$ genügende, Wertsysteme $a_1\cdots a_n$ auftreten, für die \emph{keine} Lösung existiert\srcfn{**)}{Dies soll demnächst allgemein ausgeführt werden in einer Arbeit über die \glqq{}Alternative bei nichtlinearen Gleichungssystemen.\grqq{}}; die Parameterdarstellung (1) also versagt und eine Ergänzungsdarstellung notwendig wird. Diese singulären Werte von $a_1\cdots a_n$ lassen sich aber im vorliegenden Fall, wie sich zeigen wird, einfach charakterisieren.

2. Um eine solche Parameterdarstellung zu gewinnen, fordern wir weitergehend, daß die $\lambda_i$ \emph{identisch in den als Unbestimmten aufgefaßten Wurzeln natürliche zur Gruppe gehörige Irrationalitäten} sind. Darunter verstehen wir folgendes: Ersetzt man in (1) die Parameter $\lambda_1\cdots\lambda_r$ durch geeignet gewählte \emph{rationale} Funkticnen\Sic{64} $\varphi_1(x)\cdots\varphi_r(x)$ der Unbestimmten $x_1\cdots x_n$ --- mit Koeffizienten aus $\Omega$ ---, so soll dadurch (1) übergehen in
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\]
--- wo $\sigma_1(x)\ldots\sigma_n(x)$ die symmetrischen Elementarfunktionen von $x_1\ldots x_n$ bedeuten ---; und es soll $h(x)$ in bezug auf den dabei aus $\Omega(\lambda_1\ldots\lambda_r)$ entstehenden Rationalitätsbereich $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$ die Gruppe $\Gamma$ besitzen; $\varphi_1(x)\ldots\varphi_r(x)$ seien dabei wegen der Unabhängigkeit der Parameter auch algebraisch-unabhängige Funktionen.

Zur Präzisierung dieser Forderung ist der Zusammenhang von $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ mit der Gruppe $\Gamma$ klarzulegen. Dazu bestimmen wir zunächst den allgemeinsten Rationalitätsbereich $K$, in bezug auf welchen $h(x)$ zu $h_\Gamma$ wird. Es bezeichne $\mathfrak L_\Gamma$ den Körper aller rationalen, rationalzahligen Funktionen von $x_1\ldots x_n$, die $\Gamma$ gestatten --- auch als der zu $\Gamma$ gehörige \glqq{}Lagrangesche Gattungsbereich\grqq{} \NFolio{11}{224}oder als Invariantenkörper von $\Gamma$ bezeichnet ---; $\Omega(\mathfrak L_\Gamma)$ den entsprechenden, durch Adjunktion von $\mathfrak L_\Gamma$ zu $\Omega$ entstehenden Körper. $\mathfrak L_\Gamma$ ist also ein Teiler des Körpers $\mathfrak R(x_1\ldots x_n)$ aller rationalen, rationalzahligen Funktionen von $x_1\ldots x_n$. Dann ist nach der Definition der Gruppe der allgemeinste Bereich $K$ gegeben durch \emph{jeden Körper, der $\mathfrak L_\Gamma$ als Teiler enthält und dessen Durchschnitt mit $\mathfrak R(x_1\ldots x_n)$ genau $\mathfrak L_\Gamma$ wird}. Entsprechend ist für jeden Bereich $K$, der $\Omega$ enthält, der Durchschnitt mit $\Omega(x_1\ldots x_n)$ durch $\Omega(\mathfrak L_\Gamma)$ gegeben. Es ist also insbesondere, da nach unserer Forderung $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ ein Bereich $K$ wird, der Durchschnitt von $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ mit $\Omega(x_1\ldots x_n)$ durch $\Omega(\mathfrak L_\Gamma)$ gegeben; da andererseits $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ ein Teiler von $\Omega(x_1\ldots x_n)$, so wird $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ genau gleich $\Omega(\mathfrak L_\Gamma)$. Die Forderung besagt also, daß der \emph{Lagrangesche Gattungsbereich $\Omega(\mathfrak L_\Gamma)$ durch Adjunktion der algebraisch-unabhängigen Funktionen $\varphi_1(x)\ldots\varphi_r(x)$ zu $\Omega$ entstehen soll}; dabei muß $r=n$ werden, da $\mathfrak L_\Gamma$ die $n$ algebraisch-unabhängigen Elementarfunktionen enthält, andererseits nicht mehr als $n$ Funktionen algebraisch-unabhängig sein können. $\varphi_1(x)\ldots\varphi_n(x)$ sollen, wie wir noch sagen wollen, eine \emph{Minimalbasis} von $\Omega(\mathfrak L_\Gamma)$ bilden; oder auch $\mathfrak L_\Gamma$ besitze eine Minimalbasis mit Koeffizienten aus $\Omega$.

3. Es ist nun wesentlich, daß diese ganze Betrachtung sich umkehren läßt; und so tatsächlich zu hinreichenden Bedingungen\srcfn{*)}{Die Forderung war in 2. gegenüber 1. erweitert, so daß die Bedingungeu\Sic{65} nicht notwendig zu sein brauchen.} für die gesuchte Parameterdarstellung führt. Wir nehmen also an, es sei $\varphi_1(x)\ldots\varphi_n(x)$ eine Minimalbasis von $\Omega(\mathfrak L_\Gamma)$; und zwar sei $\Omega$ der kleinste, die Koeffizienten von $\varphi_1(x)\ldots\varphi_n(x)$ enthaltende Körper; $\Omega$ wird dabei notwendig ein algebraischer Zahlkörper, kann insbesondere der Körper $\mathfrak R$ aller rationalen Zahlen sein. Da $\sigma_1(x),\ldots,\sigma_n(x)$ zu $\Omega(\mathfrak L_\Gamma)$ gehören, bestehen Identitäten in $x_1\ldots x_n$ --- wo $F_i$ rationale Funktionen ihrer Argumente bedeuten:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\]
während umgekehrt $\varphi_1(x)\ldots\varphi_n(x)$ und folglich auch $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$ algebraisch von $\sigma_1(x)\ldots\sigma_n(x)$ abhängen vermöge der in bezug auf $\Omega(\sigma_1(x)\ldots\sigma_n(x))$ irreduzibeln Gleichung:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0,
\end{array}
\]
die wieder eine Identität in den $x$ darstellt.

Vermöge (5) geht diese Identität (6) über in
\[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\]
und wegen der algebraischen Unabhängigkeit von $\varphi_1(x)\ldots\varphi_n(x)$ ist (7) nicht nur identisch in $x$, sondern auch in den $\varphi_i$ erfüllt; d. h. es gilt identisch in unabhängigen \emph{Parametern} $\lambda$:
\[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\]
\NFolio{11}{225}Aus der Identität (8) läßt sich folgern, daß die Gleichung
\[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\]
\emph{in bezug auf} $\Omega(\lambda_1\ldots\lambda_n)$ \emph{die Gruppe} $\Gamma$ besitzt. Denn diese Identität zeigt, daß das rational bekannte $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$ eine zu $\Gamma$ gehörige Funktion der Wurzeln ist; es kann aber weiter keine zu einer Untergruppe von $\Gamma$ gehörige Funktion rational bekannt sein, wie die Substitution $\lambda_i=\varphi_i(x)$ zeigt; während nach der gleichen Substitution auch $\lambda$ von all seinen Konjugierten verschieden ist. Ist ferner $\Omega^*$ ein beliebiger $\Omega$ enthaltender Zahlkörper, so besitzt $f(x)$ \emph{die Gruppe} $\Gamma$ \emph{in bezug auf} $\Omega^*(\lambda_1\ldots\lambda_n)$; denn nach 2. wird bei der Substitution $\lambda_i=\varphi_i(x)$ auch bei Adjunktion von $\Omega^*$ die Gruppe nicht reduziert.

Es ist jetzt noch nachzuweisen, daß in dem in 1. modifizierten Sinn $f(x)$ tatsächlich die \emph{Gesamtheit} aller $g_\Gamma$ durchläuft. Dazu bedenken wir, daß wegen (5) die $F_i(\lambda)$ algebraisch-unabhängige Funktionen ihrer Argumente $\lambda$ sind. Das Gleichungssystem
\[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\]
besitzt daher Lösungen für jedes beliebige Wertsystem $a_1\ldots a_n$ --- mit Ausnahme der noch anzugebenden singulären. Für jedes Wertsystem $a_1\ldots a_n$, das einem $g_\Gamma$ in bezug auf $\Omega^*$ entspricht, werden aber dabei die zugehörigen $\lambda_i$, als zur Gruppe gehörige natürliche Irrationalitäten\srcfn{*)}{Vgl. auch weiter unten!}, \emph{Größen aus} $\Omega^*$. Durchlaufen somit $\lambda_1\ldots\lambda_n$ alle Wertsysteme, so durchläuft $g(x)$ die Gesamtheit aller Gleichungen (im modifizierten Sinn); darunter ist aber die \emph{Gesamtheit} $g_\Gamma$ enthalten, der \emph{Werte aus} $\Omega^*$ entsprechen. Da umgekehrt den Werten $\lambda$ aus $\Omega^*$ nach dem Hilbertschen Irreduzibilitätssatz \glqq{}im allgemeinen\grqq{} auch Gleichungen $g_\Gamma$ entsprechen, erhält man also in dem in 1. modifizierten Sinn tatsächlich \emph{durch die Parameterdarstellung} (9) \emph{die Gesamtheit aller $g_\Gamma$ in bezug auf $\Omega^*$}.

Es bleibt jetzt noch die Ermittlung der singulären Wertsysteme, für welche die Parameterdarstellung versagt. Es seien, in Zähler und Nenner gespalten, die Funtionen\Sic{66} der Minimalbasis gegeben durch
\[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\]
Setzt man dies in die Identitäten (5) ein, so mögen diese (ohne Kürzung) übergehen in:
\[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{oder}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\]
wo also das Produkt über alle $H_k(x)$ durch das Produkt \NFolio{11}{226}aller Nenner $\chi_i(x)$ teilbar ist. Für alle Wurzelsysteme $\alpha_1\ldots\alpha_n$, für die das Produkt
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0
\]
und für die folglich auch kein Nenner $\chi_i(\alpha)$ verschwindet, kann man in (11) durch $H_k(\alpha)$ dividieren und erhält so
\[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\]
wobei die $\varphi_i(\alpha)$ wegen des Nichtverschwindens der Nenner \emph{endliche} Werte annehmen --- und bei Gleichungen $g_\Gamma$ Größen aus $\Omega^*$ werden. (12) stellt das Lösungssystem von (10) dar, sobald man die $\alpha_1\ldots\alpha_n$ so bestimmt, daß $a_k=(-1)^k\sigma_k(\alpha)$ wird.\srcfn{*)}{Die Auflösung der Gleichung ist dadurch zurückgeführt auf die Auflösung des aus unabhängigen Funktionen bestehenden Systems:
\[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\]}

\emph{Singulär} können also nur solche Koeffizientensysteme $a_k=(-1)^k\sigma_k(\alpha)$ werden, für die
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0;
\]
für die also (11) statt in die Darstellung in $0=0$ übergeht. Es ist dann eine besondere Untersuchung nötig, ob unter den so definierten singulären $a_1\ldots a_n$ auch solche enthalten sind, denen Gleichungen $g_\Gamma$ entsprechen und für welche Zahlkörper.\srcfn{**)}{Z. B. treten, wie F. Seidelmann a. a. O. gezeigt hat, nur bei der \emph{alternierenden} Gruppe der Gleichungen 3. und 4. Grades solche --- singulären Wertsystemen entsprechende --- Gleichungen auf, und zwar nur für solche Zahlkörper $\Omega^*$, die den Körper der dritten Einheitswurzeln enthalten. Es läßt sich hier jedesmal eine einfache Ergänzungsdarstellung angeben.} Zusammenfassend ergibt sich der

\srcspaced{Satz:} \emph{Besitzt der zur Gruppe $\Gamma$ gehörende Lagrangesche Gattungsbereich eine Minimalbasis}\srcfn{***)}{Aus der Existenz \emph{einer} Minimalbasis folgt sofort die Existenz von beliebig vielen, die sich aus der ursprünglichen durch umkehrbar-rationale Transformation ableiten lassen.} \emph{mit Koeffizienten aus $\Omega$, so läßt sich für jeden Zahlkörper $\Omega^*$, der $\Omega$ enthält, die \srcspacedit{Gesamtheit} der Gleichungen mit vorgeschriebener Gruppe $\Gamma$ in bezug auf $\Omega^*$ rational durch die Parameterdarstellung \textup{(2)}\Sic{67} konstruieren --- eventuell mit Ausnahme der in bezug auf die Parameterdarstellung singulären, die sich gesondert angeben lassen. Die Parameter haben dabei alle Werte aus $\Omega^*$ zu durchlaufen, die keine Reduktion der Gruppe bedingen. Die Konstruktion ist für jeden beliebigen Zahlkörper möglich, wenn der Koeffizientenbereich $\Omega$ der Minimalbasis gleich dem Körper $\mathfrak R$ aller rationalen Zahlen wird.}

Da nach dem Hilbertschen Irreduzibilitätssatz die Parameter-Mannigfaltigkeit durch Ausscheiden derjenigen Werte ans\Sic{68} $\Omega^*$, \NFolio{11}{227}die eine Reduktion der Gruppe bedingen, nicht erniedrigt wird, so gilt noch: \emph{Aus der Existenz einer Minimalbasis folgt, daß die Mannigfaltigkeit der Gleichungen mit der Gruppe $\Gamma$ in bezug auf $\Omega^*$ gleich der Mannigfaltigkeit der affektlosen Gleichungen ist; die Mannigfaltigkeit wird durch den Affekt nicht erniedrigt.}

\par\Needspace{5.8\baselineskip}\begin{center}
\S~2.\\[0.75em]
\textbf{Anwendung auf spezielle Gleichungen.}
\end{center}\nopagebreak[4]

Wir weisen nun die Existenz der Minimalbasis für alle bei den Gleichungen 3. und 4. Grades auftretenden Gruppen nach; und zwar zeigen wir dazu vorerst ganz allgemein, daß sich für Gleichungen $n^{\text{ten}}$ Grades das Problem auf ein solches von $n-2$ Unbestimmten reduzieren läßt. Die erste Reduktion entspricht der linearen Tschirnhausentransformation zur Wegschaffung des zweithöchsten Gliedes. Wir nehmen als erste Basisfunktion $\varphi_1(x)=\sigma_1(x)$; und beachten weiter, daß $\mathfrak L_\Gamma$ sich rational aus allen \emph{homogenen}, $\Gamma$ gestattenden Formen von $x_1\ldots x_n$ ableiten läßt. Sei $p(x_1\ldots x_n)$ eine solche Form; dann gehört auch
\[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\]
da es $\Gamma$ gestattet, zu $\mathfrak L_\Gamma$ und man hat überdies:
\[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x)
\]
oder:
\[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x)
\]
mit zu $\mathfrak L_\Gamma$ gehörigen $p_1(x)$; das überdies von geringerer Dimension als $p(x)$ ist. Die Fortsetzung des Verfahrens zeigt somit, daß sich alle homogenen Formen aus $\mathfrak L_\Gamma$ --- und folglich überhaupt alle rationalen Funktionen aus $\mathfrak L_\Gamma$ rational ausdrücken lassen durch $\varphi_1(x)=\sigma_1(x)$ und durch homogene Formen
\[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\]
Zwischen diesen Verbindungen $y_i$ besteht aber die lineare Relation: $\sum y_i=0$; \emph{die $q(x)$ hängen somit nur von $(n-1)$ Argumenten ab.}

Die zweite Reduktion beruht darauf, daß die $q(x)$ \emph{homogene} Formen ihrer Argumente sind. Wir nehmen als zweite Basisfunktion
\[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)};\quad \text{wo }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i);\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\]
$\varphi_2(x)$ ist also eine homogen-gebrochene Funktion ersten Grades von $(n-1)$ Argumenten, \NFolio{11}{228}nämlich den $y_i$ mit $\sum y_i=0$. Vermöge $\varphi_2(x)$ lassen sich aber alle $q(x)$ rational ausdrücken durch die ebenfalls zu $\mathfrak L_\Gamma$ gehörigen
\[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\]
wo $\lambda$ den Grad von $q(x)$ bezeichnet. $r(x)$ wird also homogen vom nullten Grade, hängt somit nur von $(n-2)$ \emph{Argumenten} ab, den Verhältnissen $y_1:y_2:\cdots:y_n$ mit $\sum y_i=0$. $\mathfrak L_\Gamma$ läßt sich also rational ausdrücken durch
$
\varphi_1(x)=\sigma_1(x);\ \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)}
$
und den \emph{Körper aller von diesen $(n-2)$ Argumenten abhängenden Funktionen $r(x)$ aus $\mathfrak L_\Gamma$},\srcfn{*)}{Für die Gleichung $n^{\text{ten}}$ Grades ohne zweites Glied:
\[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0
\]
entspricht diese zweite Reduktion der --- für $a_2\neq0$, $a_3\neq0$ immer möglichen --- Substitution $y=\frac{x\cdot a_2}{a_3}$, wodurch $f(x)$, bis auf einen Faktor, übergeht in
\[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0;
\]
also in eine nur noch $n-2$ Parameter enthaltende Gleichung:
\[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\]} womit die gewünschte Reduktion geleistet ist.

Für Gleichungen 3. und 4. Grades hat man hierdurch insbesondere eine Reduktion auf Funktionenkörper von ein bzw. zwei Argumenten. Für diese existiert aber stets eine Minimalbasis nach den Sätzen von Lüroth und Castelnuovo.\srcfn{**)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875); G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). Daß für Körper von mehr als zwei Unbestimmten keine Minimalbasis zu existieren braucht, hat F. Enriques an einem Gegenbeispiel gezeigt, Rend. Acc. Linc., Vol. 21, 21. Jan. 1912.} Und zwar läßt sich im Fall \emph{einer} Unbestimmten die Minimalbasis durch \emph{rationale} Operationen ableiten, enthält also speziell für $\mathfrak L_\Gamma$ nur \emph{rationale Zahlkoeffizienten}. Bei zwei Unbestimmten könnte es sich nach Castelnuovo noch um eine Basis mit Koeffizienten aus einem algebraischen Zahlkörper $\Omega$ handeln; die tatsächliche Untersuchung (vgl. F. Seidelmann a. a. O.) zeigt, daß man auch hier für jedes $\mathfrak L_\Gamma$ eine rationalzahlige Basis erhält. Man sieht dies fast ohne Rechnung schon daraus ein, daß für die Vierergruppe sich eine solche rationalzahlige Basis wählen läßt, nämlich
\[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\]
wo
\[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4,
\]
daß die alternierende Gruppe in die zyklische der drei Basisfunktionen $\varphi_2,\varphi_3,\varphi_4$; jede Achtergruppe in die symmetrische von je zwei dieser \NFolio{11}{229}Funktionen übergeht, wodurch eine Reduktion auf die Gruppen der Gleichungen 3. und 2. Grades bewirkt ist. Für die zyklische Gruppe aber ist eine rationalzahlige Basis schon durch Abel bekannt, wenn auch nicht als solche formuliert.\srcfn{*)}{Vgl. Weber Algebra (kleine Ausgabe), \S~93, Formel (12).} Somit ist bewiesen: \emph{Die Gesamtheit der Gleichungen 3. und 4. Grades mit vorgeschriebener Gruppe --- eventuell mit Ausnahme der in bezug auf die Parameterdarstellung singulären --- läßt sich für jeden beliebigen Rationalitätsbereich rational durch Parameterdarstellung konstruieren: ihre Mannigfaltigkeit ist gleich der Mannigfaltigkeit der affektlosen Gleichungen.}

Die tatsächliche Untersuchung zeigt (vgl. F. Seidelmann a. a. O.), daß nur je für die alternierende Gruppe in bezug auf Rationalitätsbereiche, die den Körper der dritten Einheitswurzeln enthalten, eine Ergänzungsdarstellung nötig wird, während in allen anderen Fällen die Parameterdarstellung die Gesamtheit schlechthin liefert.

Es sei noch bemerkt, daß die Minimalbasis auch bekannt ist für alle \emph{Abelschen Gruppen}.\srcfn{**)}{E. Fischer: Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen. Gött. Nachr. 1915, und Zur Theorie der endlichen Abelschen Gruppen. Math. Ann. 77 (1915).} Hier handelt es sich aber um eine Basis mit Koeffizienten aus dem aus den Gruppencharakteren abgeleiteten Kreiskörper. Für die Konstruktion der Gleichungen mit vorgeschriebener Gruppe lassen sich somit in diesem Fall keine neuen Resultate erzielen.

\srcspaced{Göttingen}, Juli 1916.

\PaperStart{12}{1918}{Invarianten beliebiger Differentialausdrücke}\Example{10}\NFolio{12}{37}
\setcounter{footnote}{0}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries Invarianten beliebiger Differentialausdrücke.\par}
\vspace{0.8em}
Von\par
\vspace{0.8em}
\textbf{Emmy Noether} in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, S. 37--44
\end{center}

\vspace{3em}
\begin{center}
Vorgelegt in der Sitzung vom 25. Januar 1918 durch F. \srcspaced{Klein}.
\end{center}

Unter einem Differentialausdruck verstehe ich eine Funktion
\(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\) der \(n\)
Variabeln \(x_1\ldots x_n\) und ihrer Differentiale
\(dx_1\ldots dx_n\), die analytisch in beiden System\Sic{69} von je
\(n\) Argumenten, aber nicht notwendig reell vorausgesetzt wird.
Ich lege nun zugrunde die Gruppe aller analytischen Transformationen
der Variabeln, der die Gruppe aller linearen Transformationen der
Differentiale entspricht:
\srcnumdisplay{(1)}{%
x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
}
\noindent wodurch \(f(x,dx)\) übergehen möge in \(g(y,dy)\). Unter einer
\srcspaced{Invariante} von \(f(x,dx)\) verstehe ich eine Invariante gegenüber
dieser Gruppe, und der dadurch für die höheren Differentiale
\(d^2x,d\delta x\ldots\) und für die Ableitungen von \(f(x,dx)\)
induzierten Gruppe; also eine solche (analytische) Funktion \(J\),
daß für \srcspaced{beliebige} \(f\), und vermöge (1) identisch in Variabeln und
allen auftretenden Differentialen gilt:
\[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\]
\srcfntext{1)}{\(\displaystyle
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\)
soll durchweg abkürzend gesetzt werden für
\[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{t_\varrho}\Sic{70}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\]
wo die Indizes irgend welche der Zahlen \(1\) bis \(n\) bedeuten.}
Ganz entsprechend ist die Invariante eines simultanen Systems von
Differentialausdrücken zu definieren. Enthält eine solche Invariante
insbesondere nur erste Differentiale \(dx,\delta x\) und nur Ableitungen
nach diesen Differentialen, nicht nach den Variabeln, so kommt das
Auftreten der Variabeln in \NFolio{12}{38}den Funktionen und der linearen
Transformation der Differentiale nicht in betracht; diese speziellen
Invarianten werden Invarianten gegenüber der Gruppe aller linearen
Transformationen der Differentiale \(dx,\delta x\) mit unbestimmten
Koeffizienten, und sollen als \srcspaced{projektive} Invarianten des simultanen
Systems bezeichnet werden.

Für quadratische, homogene Differentialformen haben nun \srcspaced{Christoffel}
(Crelle 70) und \srcspaced{Ricci} (Math. Annalen 54) ein solches System von
invarianten Bildungen aufgestellt, daß alle Invarianten projektive
Invarianten dieses simultanen Systems werden, womit die Fragen nach
der Gesamtheit der Invarianten und nach der Äquivalenz auf Fragen der
linearen Invariantentheorie zurückgeführt sind, was ich als
\glqq{}Reduktionssatz\grqq{} bezeichnen möchte. Das vollständige System besteht
aus abzählbar unendlich vielen Formen; aber für Invarianten jeder
endlichen Ordnung \(\varrho\) (d.~h. solche, die keine höheren als
\(\varrho\)te Ableitungen nach den Variabeln enthalten) nur aus endlich
vielen Formen.

Ich zeige im folgenden die \srcspaced{Giltigkeit des \glqq{}Reduktionssatzes\grqq{} für}
\srcspaced{beliebige Differentialausdrücke}; und zwar handelt es sich wieder um
ein vollständiges System von abzählbar unendlich vielen, aber für jede
endliche Ordnung nur endlich vielen invarianten Bildungen. Während
aber Christoffel und Ricci sich zur Erzeugung der Invarianten und zum
Beweise des Reduktionssatzes auf schwer übersehbare Eliminationen
stützen, erzeuge ich die Invarianten direkt durch invariante
Differentiations- und Variationsprozesse (welch letztere sich einfach
als Differentiationsprozesse nach anderen Parametern auffassen lassen).
Den Algorithmus dieser invarianten Differentiationsprozesse haben ---
im Anschluß an \srcspaced{Lagrange} (Mécanique analytique, 2. Teil, Abschn. IV)
--- \srcspaced{Riemann} (Werke XXII) und \srcspaced{Lipschitz} (Crelle 70, 72) für
quadratische Differentialformen entwickelt, ohne indes bis zum
Reduktionssatz vorzudringen. Das Hilfsmittel zum Beweis des
Reduktionssatzes bieten die für quadratische Formen von \srcspaced{Riemann}
eingeführten \glqq{}Normalkoordinaten\grqq{} (Werke XIII), die die von einem
Punkte auslaufenden Extremalen des zugehörigen Variationsproblems in
Gerade transformieren, aber nur für homogene Differentialausdrücke:
--- \(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\)\srcfn{1)}{Es
zeigt sich leicht, daß \(\varPhi(\varkappa)=\varkappa^c\) wird, wo \(c\)
irgend eine reelle oder komplexe Größe bedeutet.} --- \NFolio{12}{39}existieren. Der
inhomogene Fall läßt sich indes auf diesen zurückführen.

\begin{center}
\textbf{I. Erzeugung von Invarianten.}
\end{center}

Eine im allgemeinen nicht abbrechende Reihe von projektiven Invarianten
von \(f(x,dx)\) wird durch die Polaren geliefert. Wegen der Linearität
der Transformation der Differentiale folgt aus
\(f(x,dx)=g(y,dy)\) auch:
\(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\); und daraus ergeben
sich durch Entwicklung nach \(\lambda\) die für die Invarianz
charakteristischen Relationen:
\srcnumdisplay{(2)}{%
\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma.\\
\vdots
\end{gathered}
}

Jede Polare gibt durch Anwendung eines Variationsprozesses \(\bdelta\)
Veranlassung zu einer nicht abbrechenden Reihe allgemeiner Invarianten:
\srcnumdisplay{(3)}{%
\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma.\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots)
\end{gathered}
}
Die Relationen (2) und (3) lassen vermöge (1) die Transformationsgesetze
für die Ableitungen von \(f(x,dx)\) ablesen, was aber im folgenden
nicht gebraucht wird. Aus den Invarianten (3) läßt sich nun durch
lineare Kombination die \glqq{}Normalform der \(\varrho\)ten Variation\grqq{}
gewinnen, die sich für \(\varrho=1\) bei \srcspaced{Lagrange}, für \(\varrho=2\) bei
\srcspaced{Riemann} findet; und die dadurch charakterisiert ist, daß die gemischten
Differentiale \((\varrho+1)\)ter Ordnung: \(d^\varrho\delta\),
\(d^{\varrho-1}\delta^2\ldots\) eliminiert sind. Man erhält für sie:
\srcnumdisplay{(4)}{%
\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho}.\\
\vdots
\end{gathered}
}

Aus den Invarianten (4) läßt sich nun durch Verallgemeinerung eines
\srcspaced{Riemann}schen Ansatzes zu Invarianten gelangen, die nur erste
Differentiale enthalten; solche Invarianten sollen als
\glqq{}Grundfunktionen\grqq{} bezeichnet werden. Ersetzt man nämlich in
\(\varOmega_1\) \NFolio{12}{40}die Differentiale durch die Differentialquotienten, so gibt
\(\varOmega_1=0\) (identisch in \(\delta x\)) genau die \srcspaced{Lagrange}schen
Gleichungen des zu
$
f\!\left(\frac{dx}{dt}\right)
$
gehörigen Variationsproblems. Ich stelle nun die invariante Bedingung
auf, daß die Richtung \((d+\lambda\delta)\) diesen \srcspaced{Lagrange}schen
Gleichungen genügt:
\srcnumdisplay{(5)}{%
\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\text{identisch in }\bdelta x),
\end{gathered}
}
\noindent woraus durch die Substitution \(\bdelta=d+\lambda\delta\) für
\srcspaced{homogenes} \(f(dx)\) noch folgt:
\srcnumdisplay{(6)}{%
(d+\lambda\delta)f(dx+\lambda\delta x)=0,
}
\noindent mit Ausnahme des Falles der Homogenität erster Ordnung. Im letzteren
Falle soll (6) als neue Bedingung zugefügt werden, da dann das
Gleichungssystem (5) nur \((n-1)\) unabhängige Bedingungen darstellt.
Setzt man in (5), bezw. (5) und (6) die Koeffizienten der nullten,
ersten und zweiten Potenz von \(\lambda\) gleich Null, so erhält man
also drei invariante Gleichungssysteme
\(\varphi=0\), \(\psi=0\), \(\chi=0\) (identisch in \(\bdelta x\)),
vermöge deren sich \(d^2x,d\delta x,\delta^2x\) durch erste Differentiale
ausdrücken lassen. Die weiteren invarianten Gleichungssysteme:
\srcnumdisplay{(7)}{%
\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
}
\noindent genügen dann gerade, um alle höheren Differentiale durch erste
auszudrücken\srcfn{1)}{Nur die Linearform \(\sum A_i\,dx_i\) bedarf
einer besonderen Behandlung, da hier das Gleichungssystem (5) keine
zweiten Differentiale enthält.}. Die Funktionen (4), verbunden mit dem
invarianten Gleichungssystem (7), führen also zu Grundfunktionen
\([\varOmega_\varrho]\) mit nur ersten Differentialen, wobei noch
\([\varOmega_1]\) identisch verschwindet.

Ebenso läßt sich aus dem Differential \(\delta h(dx,\delta x)\) einer
Grundfunktion \(h\) vermöge (7) wieder eine Grundfunktion erhalten, die
als \glqq{}kovariante Ableitung\grqq{} \([h^{(1)}]\) von \(h\) bezeichnet werden
soll; allgemein bezeichne \([h^{(\sigma)}]\) die kovariante Ableitung von
\([h^{(\sigma-1)}]\). Diese beiden Prozesse führen so zu einer doppelt
unendlichen Reihe von Grundfunktionen:
\srcnumdisplay{(8)}{%
\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

Es \NFolio{12}{41}zeigt sich ferner, daß die linken Seiten der Gleichungen, die die
höheren Differentiale durch erste ausdrücken, den ersten Differentialen
kogredient sind (d.~h. denselben linearen Transformationen unterliegen).
Führt man also statt der höheren Differentiale diese linken Seiten
\(p,q,r\ldots\) als Argumente der Invariante ein, so hängt diese außer
von den Ableitungen nur von zu einander kogredienten Größen ab. Die
oben angegebene Bildung der Funktionen (8) kommt einfach auf die
Einführung dieser neuen Größen hinaus; jede Invariante geht dadurch in
eine Summe von Invarianten über, und man greift daraus diejenige heraus,
die gerade \(dx,\delta x\), nicht aber \(p,q,r\ldots\) enthält.

Im folgenden wird gezeigt, daß unter der Homogenitäts-Voraussetzung
---
$f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)$
---
die \srcspaced{Grundfunktionen} (8) \srcspaced{das gesuchte vollständige System erschöpfen}.

\begin{center}
\textbf{II. Normalkoordinaten, Äquivalenz und Reduktionssatz.}
\end{center}

Zu den Normalkoordinaten gelange ich durch Integration des zu
\(f\!\left(\frac{dx}{dt}\right)\) gehörigen Variationsproblems:
\srcnumdisplay{(9)}{%
\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\text{identisch in }\delta x),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{als Folge oder Zusatzbedingung}).
\end{gathered}
}
Wegen der vorausgesetzten Homogenität von \(f(dx)\) geht dieses
Gleichungssystem in sich über bei der Parameter-Substitution
\(t=\varkappa\cdot\tau\); drückt man also vermöge (9)
\(\frac{d^\varrho x_i}{dt^\varrho}\) als Funktion
\(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\) der ersten
Ableitungen aus, so wird \(\varphi_\varrho^{(i)}\) homogen \(\varrho\)ter
Ordnung:
\srcnumdisplay{(10)}{%
\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa\Sic{71}\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
}
Gibt man nun bei der Integration von (9) für \(t=t_0\) die Anfangswerte
$
x=(x)_0,\ \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0
$
vor, und setzt man:
\srcnumdisplay{(11)}{%
u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
}
\noindent --- wo der Parameter \((t-t_0)\) vermöge
\(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\) der \glqq{}Länge \NFolio{12}{42}der
Extremale\grqq{} proportional wird --- so gibt die Entwicklung nach Potenzen
von \((t-t_0)\) vermöge (10):
\srcnumdisplay{(12)}{%
x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots
}
Diese Entwicklung läßt sich auffassen als Variabelntransformation
\(x_i=x_i(u)\), wobei die Größen \(u\) gerade die \srcspaced{Riemann}schen
Normalkoordinaten sind. Diese Koordinaten transformieren also nach
(11) und (12) die durch \((x_0)\) gehenden Extremalen in Gerade. Einer
beliebigen Variabelntransformation \(x=x(y)\) entspricht ferner nach
(11) eine \srcspaced{lineare} Transformation \(u=u(v)\) der zugehörigen
Normalkoordinaten, wobei die Koeffizienten nur von dem willkürlichen
Wertsystem \((x)_0\) abhängen, die Differentiale \(du,\delta u\) also
derselben Transformation wie die \(u\) selbst unterliegen.

Vermöge (12) gehe \(f(x,dx)\) über in \(F(u,du)\); oder nach Potenzen
der \(u\) entwickelt:
\srcnumdisplay{(13)}{%
F(u,du)=F_0(u,du)+F_1(u,du)+\cdots \Sic{72}F_\varrho(u,du)+\cdots
}
\noindent wo also \(F_\varrho(u,du)\) eine homogene Form \(\varrho\)ter Dimension in
\(u\) bezeichnet. Wegen der Linearität der Transformation \(u=u(v)\)
gehen vermöge \(F(u,du)=G(v,dv)\) auch die einzelnen homogenen
Bestandteile in die entsprechenden über:
\srcnumdisplay{(14)}{%
F_\varrho(u,du)=G_\varrho(v,dv).
}
Nimmt man somit für \((x)_0\) irgend ein festes, konstantes
Wertsystem, so zeigt (13) und (14), daß die Äquivalenz von \(f(dx)\)
mit \(g(dy)\) gleichbedeutend ist mit der Äquivalenz der zugehörigen
Funktionensysteme \(F_\varrho(u,du)\) gegenüber \srcspaced{linearer} Transformation.
Die \(F_\varrho(u,du)\) oder die entsprechenden \(F_\varrho(\delta u,du)\)
stellen ferner Invarianten von \(f(dx)\) dar, genommen an der Stelle
\(x=(x)_0\), und zwar bilden sie ein vollständiges System von
Grundfunktionen für diese Stelle \(x=(x)_0\). Man hat nämlich:
\[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial F_\varrho}{\partial \delta u^\varrho}\Sic{73}\,\delta u^\varrho;
\qquad
\frac{\partial F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial F(du)}{\partial u^\varrho}\right)_0,
\]
und diese letztere Ableitung läßt sich vermöge (12) gerade so durch
Ableitungen von \(f(dx)\), genommen für \(x=(x)_0\), ausdrücken; wie
die entsprechend gebildete von \(G(dv)\) durch Ableitungen von \(g(dy)\)
ausdrückbar ist. Wegen
\[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma}
\]
\NFolio{12}{43}wird ferner jede Invariante von \(f(dx)=F(du)\), genommen an der Stelle
\(x=(x)_0\) eine projektive Invariante der \(F(\delta u,du)\Sic{74}\),
sobald man nur die höhere\Sic{75} Differentiale durch die zu den \(dx,\delta x\)
kogredienten \(p,q,r\ldots\) ersetzt hat. Nun läßt sich aber \((x)_0\)
als Parameter auffassen; jeder Invariante an der Stelle \(x=(x)_0\)
entspricht eine Invariante von \(f(dx)\), wenn man nur \((x)_0\) wieder
durch \(x\) ersetzt. Werden also die \(F_\varrho(\delta u,du)\) Invarianten
\(\varPsi_\varrho(\delta x,dx)\), genommen für \(x=(x)_0\) --- für \(x=(x)_0\)
gehen \(du,\delta u\) über in \(dx,\delta x\) ---, so bilden die
\(\varPsi_\varrho\) selbst die Grundfunktionen eines vollständigen Systems.
Es handelt sich noch darum, dieses System von Grundfunktionen durch
explizite Invarianten von \(f(dx)\), und zwar durch die Funktionen (8),
auszudrücken. Daß dies möglich, zeigt deren Erzeugung durch
Differentiationsprozesse. Für die Glieder höchster Ordnung gehen
nämlich diese Prozesse in einfache Polarprozesse über, und eine der
\srcspaced{Clebsch-Gordan}schen Reihenentwicklung analoge Umformung, verbunden mit
Induktionsschluß wegen der vernachlässigten Glieder, beweist die
Behauptung. Handelt es sich um Invarianten eines simultanen Systems, so
sind den Grundfunktionen (8) noch die kovarianten Ableitungen der
übrigen Differentialausdrücke zuzufügen, wie die Einführung der zu
\(f(dx)\) gehörigen Normalkoordinaten in diese Ausdrücke zeigt.

Die Äquivalenz von \(f(dx)\) mit \(g(dy)\), die auf (14) zurückgeführt
war, wird somit auch gleichbedeutend mit der Äquivalenz der \(\varPsi_\varrho\)
oder auch der Funktionen (8) gegenüber linearer Transformation der
Differentiale, ohne daß dabei besondere Integrabilitätsbedingungen
erforderlich wären, wie aus der Möglichkeit der Zurückführung auf (14)
folgt. Damit ist aber der \srcspaced{Reduktionssatz in allen Teilen bewiesen}.
Insbesondere wird noch das identische Verschwinden der Funktionenreihe
\([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) notwendig und
hinreichend dafür, daß sich \(f(dx)\) in einen Ausdruck mit konstanten
Koeffizienten transformieren läßt.

Legt man schließlich statt der Gruppe aller analytischer Transformationen
eine Untergruppe zugrunde, so geht auch die Gruppe der zugehörigen
linearen Transformationen der \(u\) in eine Untergruppe der projektiven
Gruppe über; die Invarianten von \(f(dx)\) werden wieder Invarianten der
Funktionen (8) gegenüber linearer Transformation, aber jetzt gegenüber
dieser Untergruppe. So läßt sich durch Homogenisieren der Fall
\srcspaced{nichthomogener Funktionen} \(f(dx)\) auf die affine Gruppe zurückführen;
das vollständige \NFolio{12}{44}System läßt sich hier aus den für eine Variable mehr
gebildeten Funktionen (8) ableiten.

Aus dem Reduktionsssatz\Sic{76} ergibt sich der Spezialfall der quadratischen
Formen, allgemeiner der Formen \(p\)ter Dimension, dadurch, daß hier das
Funktionensystem mit \([\varOmega_2]\), allgemeiner mit \([\varOmega_p]\) und
seinen kovarianten Ableitungen abbricht, indem alle späteren
Grundfunktionen projektive Invarianten dieser werden. Daraus erklärt
sich die ausgezeichnete Stellung der \srcspaced{Riemann}schen Krümmungsform
\([\varOmega_2]\) bei den quadratischen Formen. Die Frage nach der
Äquivalenz von quadratischen Formen, bezw. Formen \(p\)ter Dimension,
kommt eben auf die Äquivalenz von \([\varOmega_2]\), bezw.
\([\varOmega_2]\ldots[\varOmega_p]\) und deren kovarianten Ableitungen
gegenüber linearer Transformation zurück; und das identische Verschwinden
von \(]\varOmega_2]\Sic{77}\), bezw. \([\varOmega_2]\ldots[\varOmega_p]\) ist notwendig
und hinreichend zur Transformation in Formen mit konstanten Koeffizienten,
womit für quadratische Formen eines der bekanntesten Resultate
ausgesprochen ist.

Eine ausführlichere Darstellung soll demnächst in den Math. Annalen
erscheinen.

\PaperStart{13}{1918}{Invariante Variationsprobleme}\NFolio{13}{235}
\setcounter{footnote}{0}
\relax
\begin{center}
{\Large\bfseries Invariante Variationsprobleme.\par}
\vspace{0.6em}
(F. Klein zum fünfzigjährigen Doktorjubiläum.)\par
\vspace{0.6em}
Von\par
\vspace{0.8em}
\textbf{Emmy Noether} in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, S. 235--257
\end{center}

\vspace{3em}
\begin{center}
Vorgelegt von F. \srcspaced{Klein} in der Sitzung vom 26. Juli 1918\srcfn{1)}{Die endgiltige Fassung des Manuskriptes wurde erst Ende September eingereicht.}.
\end{center}

Es handelt sich um \protect\Example{107}Variationsprobleme, die eine kontinuierliche Gruppe (im Lieschen Sinne) gestatten; die daraus sich ergebenden Folgerungen für die zugehörigen Differentialgleichungen finden ihren allgemeinsten Ausdruck in den in \S~1 formulierten, in den folgenden Paragraphen bewiesenen Sätzen. Über diese aus Variationsproblemen entspringenden Differentialgleichungen lassen sich viel präzisere Aussagen machen als über beliebige, eine Gruppe gestattende Differentialgleichungen, die den Gegenstand der Lieschen Untersuchungen bilden. Das folgende beruht also auf einer Verbindung der Methoden der formalen \protect\Example{108}Variationsrechnung mit denen der Lieschen Gruppentheorie. Für spezielle Gruppen und Variationsprobleme ist diese Verbindung der Methoden nicht neu; ich erwähne Hamel und Herglotz für spezielle endliche, Lorentz und seine Schüler (z.\,B. Fokker), Weyl und Klein für spezielle unendliche Gruppen\srcfn{2)}{Hamel: Math. Ann. Bd. 59 und Zeitschrift f. Math. u. Phys. Bd. 50. Herglotz: Ann. d. Phys. (4) Bd. 36, bes. \S~9, S. 511. Fokker, Verslag d. Amsterdamer Akad., 27./1. 1917. Für die weitere Litteratur vergl. die zweite Note von Klein: Göttinger Nachrichten 19. Juli 1918.\par In einer eben erschienenen Arbeit von Kneser (Math. Zeitschrift Bd. 2) handelt es sich um Aufstellung von Invarianten nach ähnlicher Methode.}. Insbesondere sind die zweite Kleinsche Note und die vorliegenden Ausführungen gegenseitig durch einander beeinflußt, \NFolio{13}{236}wofür ich auf die Schlußbemerkungen der Kleinschen Note verweisen darf.

\section*{\S~1. Vorbemerkungen und Formulierung der Sätze.}

Alle im folgenden auftretenden Funktionen sollen als analytisch oder wenigstens als stetig und endlich oft stetig differentieerbar\Sic{78}, und im betrachteten Bereich eindeutig angenommen werden.

Unter einer \glqq{}Transformationsgruppe\grqq{} versteht man bekanntlich ein System von Transformationen derart, daß zu jeder Transformation eine im System enthaltene Umkehrung existiert, und daß die Zusammensetzung irgend zweier Transformationen des Systems wieder dem System angehören. Die Gruppe heißt eine \srcspaced{endliche kontinuierliche} \(\G_\varrho\), wenn ihre Transformationen enthalten sind in einer allgemeinsten, die analytisch von \(\varrho\) \srcspaced{wesentlichen} Parametern \(\eps\) abhängt (d.\,h. die \(\varrho\) Parameter sollen sich nicht als \(\varrho\) Funktionen von weniger Parametern darstellen lassen). Entsprechend versteht man unter einer \srcspaced{unendlichen kontinuierlichen} \(\G_{\infty\varrho}\) eine Gruppe, deren allgemeinste Transformationen von \(\varrho\) wesentlichen willkürlichen Funktionen \(p(x)\) und ihren Ableitungen analytisch oder wenigstens stetig und endlich oft stetig differentiierbar abhängen. Als Zwischenglied zwischen beiden steht die von unendlich vielen Parametern, aber nicht von willkürlichen Funktionen abhängende Gruppe. Schließlich bezeichnet man als \srcspaced{gemischte Gruppe} eine solche, die sowohl von willkürlichen Funktionen, als von Parametern abhängt\srcfn{1)}{Lie definiert in den \glqq{}Grundlagen für die Theorie der unendlichen kontinuierlichen Transformationsgruppen\grqq{} (Ber. d. K. Sächs. Ges. der Wissensch. 1891) [zitiert \glqq{}Grundlagen\grqq{}] die unendliche \protect\Example{58}kontinuierliche Gruppe als Transformationsgruppe, deren Transformationen durch die allgemeinsten Lösungen eines Systems partieller Differentialgleichungen gegeben sind, sobald diese Lösungen nicht nur von einer endlichen Anzahl von Parametern abhängen. Dadurch erhält man also einen der oben angegebenen, von der endlichen Gruppe verschiedenen Typen; während umgekehrt der Grenzfall von unendlich vielen Parametern nicht notwendig einem Differentialgleichungssystem zu genügen braucht.}.

Es seien \(x_1,\ldots,x_n\) unabhängige Veränderliche, \(u_1(x),\ldots,u_\mu(x)\) von diesen abhängige Funktionen. Unterwirft man die \(x\) und \(u\) den Transformationen einer Gruppe, so müssen wegen der vorausgesetzten Umkehrbarkeit der Transformationen unter den transformierten Größen wieder genau \(n\) unabhängige --- \(y_1,\ldots,y_n\) --- enthalten sein; die übrigen davon abhängigen seien mit \(v_1(y),\ldots,v_\mu(y)\) bezeichnet. In den Transformationen können auch die Ableitungen der \(u\) \NFolio{13}{237}nach den \(x\), also \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\) auftreten\srcfn{1)}{Ich lasse --- soweit möglich auch bei Summationen --- die Indices weg; also etwa \(\frac{\p^2u}{\p x^2}\) für \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\) u.\,s.\,w.}. Eine Funktion heißt eine \srcspaced{Invariante} der Gruppe, wenn eine Relation besteht:
\[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\]
Insbesondere wird also ein Integral \(I\) eine Invariante der Gruppe wenn eine Relation besteht:
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\[0.5em]
&\displaystyle\quad
=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y\srcfnmark{2)}
\end{array}
\]
\srcfntext{2)}{Ich schreibe abkürzend \(d x,d y\) für \(d x_1\ldots d x_n,d y_1\ldots d y_n\).}
integriert über ein \srcspaced{beliebiges} reelles \(x\)-Gebiet und das entsprechende \(y\)-Gebiet\srcfn{3)}{Alle in den Transformationen auftretenden Argumente \(x,u,\eps,p(x)\) sollen als reell angenommen werden, während die Koeffizienten komplex sein dürfen. Da es sich aber in den Schlußresultaten um \srcspaced{Identitäten} in den \(x,u\), Parametern und willkürlichen Funktionen handelt, gelten diese auch für komplexe Werte, sobald nur alle auftretenden Funktionen als analytisch angenommen werden. Ein großer Teil der Resultate läßt sich übrigens integralfrei begründen, sodaß hier die Beschränkung auf das Reelle auch bei der Begründung nicht notwendig ist. Dagegen scheinen die Betrachtungen am Schlusse von \S~2 und Anfang von \S~5 nicht integralfrei durchfuhrbar\Sic{79} zu sein.}.

Anderseits bilde ich für ein beliebiges, nicht notwendig invariantes Integral \(I\) die erste Variation \(\delta I\) und forme sie nach den Regeln der Variationsrechnung durch partielle Integration um. Es kommt bekanntlich, sobald man \(\delta u\) mit allen auftretenden Ableitungen am Rande als verschwindend, sonst aber beliebig annimmt:
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)&\displaystyle
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\end{array}
\]
wo \(\psi\) die \srcspaced{\protect\Example{64}Lagrangeschen Ausdrücke} bedeuten; d.\,h. die linken Seiten der Lagrangeschen Gleichungen des zugehörigen Variationsproblems \(\delta I=0\). Dieser Integralrelation entspricht eine integralfreie \srcspaced{Identität} in \(\delta u\) und seinen Ableitungen, die dadurch entsteht, daß man die Randglieder mit anschreibt. Wie die partielle Integration zeigt, sind diese Randglieder Integrale über \srcspaced{Divergenzen}, d.\,h. über Ausdrücke
\[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\]
\NFolio{13}{238}wobei \(A\) linear in \(\delta u\) und seinen Ableitungen ist. Somit kommt:
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)&\displaystyle \sum\psi_i\,\delta u_i=\delta f+\Div A.
\end{array}
\]
Enthält \(f\) insbesondere nur \srcspaced{erste} Ableitungen der \(u\), so ist im Fall des einfachen Integrals die Identität (3) identisch mit der von Heun sogenannten \glqq{}Lagrangeschen Zentralgleichung\grqq{}:
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\end{array}
\]
während für das \(n\)-fache Integral (3) übergeht in:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)&\displaystyle
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_1}}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \frac{\p u_i}{\p x_n}}\,\delta u_i\right).
\end{array}
\]
Für das einfache Integral und \(\varkappa\) Ableitungen der \(u\) ist (3) gegeben durch:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)&\displaystyle
\sum \psi_i\,\delta u_i
=\delta f -\\[0.25em]
&\displaystyle
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}+\\[0.25em]
&\displaystyle
+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}+\cdots\\[0.25em]
&\displaystyle
\phantom{{}+{}}\vdots\qquad\vdots\qquad\vdots\\[0.15em]
&\displaystyle
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\}
\end{array}
\]
und eine entsprechende Identität gilt beim \(n\)-fachen Integral; \(A\) enthält insbesondere \(\delta u\) bis zur \((\varkappa-1)\)ten Ableitung. Daß durch (4), (5), (6) tatsächlich die Lagrangeschen Ausdrücke \(\psi_i\) definiert sind, folgt daraus, daß durch die Kombinationen der rechten Seiten alle höheren Ableitungen der \(\delta u\) eliminiert sind, während andererseits die Relation (2) erfüllt ist, zu der die partielle Integration \srcspaced{eindeutig} führt.

Es handelt sich nun im folgenden um die beiden Sätze:

I. \srcspaced{Ist das Integral \(I\) invariant gegenüber einer \(\G_\varrho\), so werden \(\varrho\) linear-unabhängige Verbindungen der Lagrangeschen Ausdrücke zu Divergenzen \textemdash{} umgekehrt folgt daraus die Invarianz von \(I\) gegenüber einer \(\G_\varrho\). Der Satz gilt auch noch im Grenzfall von unendlich vielen Parametern.}

II. \srcspaced{Ist das Integral \(I\) invariant gegenüber einer \(\G_{\infty\varrho}\), in der die willkürlichen Funktionen bis zur \(\sigma\)ten Ableitung auftreten, so bestehen \(\varrho\) identische Relationen zwischen den Lagrangeschen Ausdrücken und ihren Ableitungen bis zur \(\sigma\)ten Ordnung; auch hier gilt die Umkehrung}\srcfn{1)}{Für gewisse triviale Ausnahmefälle vergl. \S~2, 2. Anmerkung.}.

Für \NFolio{13}{239}die gemischten Gruppen gelten die Aussagen beider Sätze; es treten also sowohl Abhängigkeiten wie davon unabhängige Divergenzrelationen auf.

Geht man von diesen Identitäten zu dem zugehörigen Variations\srcspaced{problem} über, setzt also \(\psi=0\)\srcfn{2)}{Etwas allgemeiner kann man auch \(\psi_i=T_i\) setzen, vergl. \S~3, erste Anmerkung.}, so sagt Satz I im eindimensionalen Fall --- wo die Divergenz in ein totales Differential übergeht --- die Existenz von \(\varrho\) ersten Integralen aus, zwischen denen allerdings nichtlineare Abhängigkeiten bestehen können\srcfn{3)}{Vergl. den Schluß von \S~3.}; im mehrdimensionalen Fall erhält man die neuerdings oft als \glqq{}Erhaltungssätze\grqq{} bezeichneten Divergenzgleichungen; Satz II sagt aus, daß \(\varrho\) der Lagrangeschen Gleichungen eine Folge der übrigen sind.

Das einfachste Beispiel zu Satz II --- ohne Umkehrung --- bildet die Weierstraßsche Parameterdarstellung; hier ist das Integral bei Homogenität erster Ordnung bekanntlich invariant, wenn man die unabhängige Variable \(x\) durch eine willkürliche Funktion von \(x\) ersetzt, die \(u\) ungeändert läßt \((y=p(x);\ v_i(y)=u_i(x))\). Es tritt also \srcspaced{eine} willkürliche Funktion, aber ohne Ableitungen auf; und dem entspricht die bekannte lineare Relation zwischen den Lagrangeschen Ausdrücken selbst:
$
\sum \psi_i\,\frac{d u_i}{d x}=0.
$
Ein weiteres Beispiel bietet die \glqq{}allgemeine Relativitätstheorie\grqq{} der Physiker; es handelt sich hier um die Gruppe \srcspaced{aller} Transformationen der \(x\): \(y_i=p_i(x)\), während die \(u\) (als \(g_{\mu\nu}\) und \(q\) bezeichnet) den dadurch für die Koeffizienten einer quadratischen und linearen Differentialform induzierten Transformationen unterworfen werden, Transformationen, die die ersten Ableitungen der willkürlichen Funktionen \(p(x)\) enthalten. Dem entsprechen die bekannten \(n\) Abhängigkeiten zwischen den Lagrangeschen Ausdrücken und ihren ersten Ableitungen\srcfn{4)}{Vergl. etwa die Kleinsche Darstellung.}.

Spezialisiert \NFolio{13}{240}man insbesondere die Gruppe dadurch, daß man keine Ableitungen der \(u(x)\) in den Transformationen zuläßt, und außerdem die transformierten unabhängigen Größen nur von den \(x\), nicht von den \(u\) abhängen läßt, so folgt (wie in \S~5 gezeigt wird) aus der Invarianz von \(I\) die relative Invarianz von \(\sum\psi_i\delta u_i\)\srcfn{1)}{D.\,h. \(\sum \psi_i\delta u_i\) nimmt bei Transformation einen Faktor an.} und ebenso der in Satz I auftretenden Divergenzen, sobald die Parameter geeigneten Transformationen unterworfen werden. Daraus folgt noch, daß auch die oben erwähnten ersten Integrale die Gruppe gestatten. Für Satz II ergibt sich ebenso die relative Invarianz der mittelst der willkürlichen Funktionen zusammengefaßten linken Seiten der Abhängigkeiten; und als Folge davon noch eine Funktion, deren Divergenz identisch verschwindet und die Gruppe gestattet --- die in der Relativitätstheorie der Physiker den Zusammenhang zwischen Abhängigkeiten und Energiesatz vermittelt\srcfn{2)}{Vergl. die zweite Kleinsche Note.}. Satz II gibt schließlich noch in gruppentheoretischer Fassung den Beweis einer hiermit zusammenhängenden Hilbertschen Behauptung über das Versagen eigentlicher Energiesätze bei \glqq{}allgemeiner Relativität\grqq{}. Mit diesen Zusatz-Bemerkungen enthält Satz I alle in Mechanik u.\,s.\,w. bekannten Sätze über erste Integrale, während Satz II als größtmögliche gruppentheoretische Verallgemeinerung der \glqq{}allgemeinen Relativitätstheorie\grqq{} bezeichnet werden kann.

\section*{\S~2. Divergenzrelationen und Abhängigkeiten.}

Es sei \(\G\) eine --- endliche oder unendliche --- kontinuierliche Gruppe; dann läßt sich immer erreichen, daß der identischen Transformation die Werte Null der Parameter \(\eps\), bezw. der willkürlichen Funktionen \(p(x)\) entsprechen\srcfn{3)}{Vergl. etwa Lie: \glqq{}Grundlagen\grqq{}, S. 331. Handelt es sich um willkürliche Funktionen, so sind die speziellen Werte \(a^\sigma\) der Parameter durch feste Funktionen \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\) zu ersetzen; und entsprechend die Werte \(a^\sigma+\eps\) durch \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\) u.\,s.\,w.}. Die allgemeinste Transformation wird also von der Form:
\[\begin{aligned}
y_i&=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots\\
v_i(y)&=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots
\end{aligned}\]
wo \(\varDelta x_i,\varDelta u_i\) die Glieder niedrigster Dimension in \(\eps\), bezw. \(p(x)\) und seinen Ableitungen, bedeuten; und zwar sollen sie \srcspaced{linear} \NFolio{13}{241}darin angenommen werden. Wie sich später zeigen wird, ist das keine Einschränkung der Allgemeinheit.

Sei nun das Integral \(I\) eine Invariante gegenüber \(\G\), also die Relation (1) erfüllt. Insbesondere ist dann \(I\) auch invariant gegenüber der in \(\G\) enthaltenen infinitesimalen Transformation:
\[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i;
\]
und dafür geht die Relation (1) über in:
\srcnumdisplay[3.8em]{(7)}{%
\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x,
\end{aligned}
}
\noindent wo das erste Integral über das dem \(x\)-Gebiet entsprechende \(x+\varDelta x\)-Gebiet zu erstrecken ist. Diese Integration läßt sich aber auch in eine Integration über das \(x\)-Gebiet verwandeln vermöge der für infinitesimale \(\varDelta x\) geltenden Umformung
\srcnumdisplay[3.8em]{(8)}{%
\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
}
Führt man somit an Stelle der infinitesimalen Transformation \(\varDelta u\) die Variation ein:
\srcnumdisplay[3.8em]{(9)}{%
\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
}
\noindent so geht (7) und (8) über in:
\srcnumdisplay[3.8em]{(10)}{%
0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
}
\par Die rechte Seite ist die bekannte Formel für gleichzeitige Variation der abhängigen und unabhängigen Variabeln. Da die Beziehung (10) bei Integration über jedes \srcspaced{beliebige} Gebiet erfüllt ist, so muß der Integrand identisch verschwinden; die Lieschen Differentialgleichungen für die Invarianz von \(I\) gehen also über in die Relation:
\srcnumdisplay[3.8em]{(11)}{%
\bd f+\Div(f\cdot\varDelta x)=0.
}
Drückt man hierin nach (3) \(\bd f\) durch die Lagrangeschen Ausdrücke aus, so kommt:
\srcnumdisplay[3.8em]{(12)}{%
\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x),
}
\noindent und diese Relation stellt also für jedes \srcspaced{invariante} Integral \(I\) \NFolio{13}{242}eine Identität in allen auftretenden Argumenten dar; es ist die gesuchte Form der Lieschen Differentialgleichungen für \(I\)\srcfn{1)}{(12) geht über in \(0=0\) für den trivialen Fall --- der nur auftreten kann, wenn \(\varDelta x,\varDelta u\) auch von Ableitungen der \(u\) abhängen --- wenn \(\Div(f\cdot\varDelta x)=0,\ \bd u=0\); diese infinitesimalen Transformationen sind also stets von den Gruppen abzuspalten; und nur die Anzahl der übrigen Parameter oder willkürlichen Funktionen bei den Formulierungen der Sätze zu zählen. Ob die übrigen infinitesimalen Transformationen noch stets eine Gruppe bilden, muß dahingestellt bleiben.}.

Sei nun vorerst \(\G\) als \srcspaced{endliche kontinuierliche Gruppe} \(\G_\varrho\) \srcspaced{angenommen}; da nach Annahme \(\varDelta u\) und \(\varDelta x\) linear in den Parametern \(\eps_1,\ldots,\eps_\varrho\), so gilt nach (9) das gleiche für \(\bd u\) und seine Ableitungen; somit sind \(A\) und \(B\) linear in den \(\eps\). Setze ich daher
\[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\]
wo also \(\bd u^{(1)},\ldots\) Funktionen von \(x,u,\frac{\p u}{\p x},\cdots\), so folgen aus (12) die gesuchten \protect\Example{13}Divergenzrelationen:
\srcnumdisplay[3.8em]{(13)}{%
\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
}
\srcspaced{Es werden also} \(\varrho\) \srcspaced{linear-unabhängige Verbindungen der Lagrangeschen Ausdrücke zu Divergenzen}; die lineare Unabhängigkeit folgt daraus, daß nach (9) aus \(\bd u=0,\ \varDelta x=0\) auch \(\varDelta u=0,\ \varDelta x=0\) folgen würde, also eine Abhängigkeit zwischen den infinitesimalen Transformationen. Eine solche ist aber nach Voraussetzung für keinen Parameterwert erfüllt; da sonst die aus den infinitesimalen Transformationen durch Integration wieder entstehende \(\G_\varrho\) von weniger als \(\varrho\) wesentlichen Parametern abhinge. Die weitere Möglichkeit \(\bd u=0,\ \Div(f\varDelta x)=0\) war aber ausgeschlossen. Diese Schlüsse gelten auch noch im Grenzfall von unendlich vielen Parametern.

Sei nun \(\G\) \srcspaced{eine unendliche kontinuierliche Gruppe} \(\G_{\infty\varrho}\); dann werden wieder \(\bd u\) und seine Ableitungen, also auch \(B\), linear in den willkürlichen Funktionen \(p(x)\) und ihren Ableitungen\srcfn{2)}{Daß es keine Einschränkung bedeutet, die \(p\) von den \(u,\frac{\p u}{\p x},\cdots\) frei anzunehmen, zeigt die Umkehrung.}; sei durch Einsetzen der Werte von \(\bd u\), noch unabhängig von (12):
\[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\]
Nun \NFolio{13}{243}lassen sich, analog der Formel der partiellen Integration nach der Identität:
\[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ Divergenzen}
\]
die Ableitungen von \(p\) ersetzen durch \(p\) selbst und durch Divergenzen, die linear in \(p\) und seinen Ableitungen werden; somit kommt:
\srcnumdisplay[3.8em]{(14)}{%
\begin{aligned}
\sum\psi_i\delta u_i\Sic{80}
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1^\sigma)
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}\Sic{81}+\Div\varGamma
\end{aligned}
}
\noindent und in Verbindung mit (12):
\srcnumdisplay[3.8em]{(15)}{%
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
}
Ich bilde nun das \(n\)-fache Integral über (15), erstreckt über irgend ein Gebiet; und wähle die \(p(x)\) so, daß sie mit allen in \((B-\varGamma)\) auftretenden Ableitungen am Rande verschwinden. Da das Integral über eine Divergenz sich auf ein Randintegral reduziert, verschwindet also auch das Integral über die linke Seite von (15) für willkürliche, nur am Rande mit genügend vielen Ableitungen verschwindende \(p(x)\); und daraus folgt nach bekannten Schlüssen das Verschwinden des Integranden für jedes \(p(x)\), also die \(\varrho\) Relationen:
\srcnumdisplay[3.8em]{(16)}{%
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho)
}
\srcspaced{Das sind die gesuchten Abhängigkeiten zwischen den Lagrangeschen Ausdrücken und ihren Ableitungen bei Invarianz von \(I\) gegenüber} \(\G_{\infty\varrho}\); die lineare Unabhängigkeit zeigt sich wie oben, da die Umkehrung auf (12) zurückführt; und da man wieder von den infinitesimalen Transformationen auf die endlichen zurückschließen kann, wie in \S~4 näher ausgeführt wird. Danach treten also bei einer \(\G_{\infty\varrho}\) schon in den infinitesimalen Transformationen immer \(\varrho\) willkürliche Transformationen\Sic{82} auf. Aus (15) und (16) folgt noch \(\Div(B-\varGamma)=0\).

Setzt man entsprechend einer \glqq{}gemischten Gruppe\grqq{} \(\varDelta x\) und \(\varDelta u\) linear in den \(\eps\) und den \(p(x)\) an, so sieht man, indem man einmal die \(p(x)\), einmal die \(\eps\) Null setzt, daß sowohl Divergenzrelationen (13), wie Abhängigkeiten (16) bestehen.

\section*{\S~3. Umkehrung im Fall der endlichen Gruppe.}

Um die Umkehrung zu zeigen, \NFolio{13}{244}sind zuerst im wesentlichen die vorhergehenden Überlegungen in umgekehrter Reihenfolge zu durchlaufen. Aus dem Bestehen von (13) folgt durch Multiplikation mit den \(\eps\) und Addition das Bestehen von (12); und vermöge der Identität (3) daraus eine Beziehung:
$
\bd f+\Div(A-B)=0.
$
Setzt man also: \(\varDelta x=\frac{1}{f}\cdot(A-B)\), so ist man dadurch zu (11) gelangt; daraus folgt durch Integration schließlich (7): \(\varDelta I=0\), also die Invarianz von \(I\) gegenüber der durch \(\varDelta x,\varDelta u\) bestimmten infinitesimalen Transformation, wobei die \(\varDelta u\) sich vermöge (9) aus \(\varDelta x\) und \(\bd u\) bestimmen, und \(\varDelta x\) und \(\varDelta u\) \srcspaced{linear} in den Parametern werden. \(\varDelta I=0\) zieht aber in bekannter Weise die Invarianz von \(I\) gegenüber den endlichen Transformationen nach sich, die durch Integration des simultanen Systems entstehen:
\srcnumdisplay[3.8em]{(17)}{%
\frac{d x}{d t}\Sic{83}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y\\
u_i=v_i
\end{array}
\quad\text{für }t=0\right)\Sic{84}.
}
Diese endlichen Transformationen enthalten \(\varrho\) Parameter \(a_1\ldots a_\partial\Sic{85}\) nämlich die Verbindungen \(t\eps_1,\ldots,t\eps_\varrho\). Aus der Annahme, daß es \(\varrho\) und nur \(\varrho\) linear unabhängige Divergenzrelationen (13) geben soll, folgt ferner, daß die endlichen Transformationen, sobald sie die Ableitungen \(\frac{\p u}{\p x}\) nicht enthalten, stets eine Gruppe bilden. Im entgegengesetzten Fall wäre nämlich mindestens eine durch den Lieschen Klammerprozeß entstehende \protect\Example{46}infinitesimale Transformation keine lineare Verbindung der \(\varrho\) übrigen; und da \(I\) auch diese Transformation gestattet, würde es mehr als \(\varrho\) linear-unabhängige Divergenzrelationen geben; oder diese infinitesimale Transformation wäre von der speziellen Form, daß \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\), dann aber wäre \(\varDelta x\) oder \(\varDelta u\) gegen Voraussetzung von Ableitungen abhängig. Ob dieser Fall eintreten kann, wenn Ableitungen in \(\varDelta x\) oder \(\varDelta u\) auftreten, muß dahingestellt bleiben; es sind dann dem oben bestimmten \(\varDelta x\) noch alle Funktionen \(\varDelta x\) hinzuzufügen, für welche \(\Div(f\cdot\varDelta x)=0\), um wieder Gruppeneigenschaft zu erhalten; die dadurch hinzutretenden Parameter sollen aber nach Verabredung nicht mitgezählt werden. \srcspaced{Damit ist die Umkehrung bewiesen}.

Aus dieser Umkehrung folgt noch, daß tatsächlich \(\varDelta x\) und \(\varDelta u\) \srcspaced{linear} in den Parametern angenommen werden dürfen. Wären nämlich \(\varDelta u\) und \(\varDelta x\) Formen höheren Grades in \(\eps\), so würden wegen der Linearunabhängigkeit der Potenzprodukte der \(\eps\) ganz entsprechende \NFolio{13}{245}Relationeu\Sic{86} (13), nur in größerer Anzahl folgen, aus denen nach der Umkehrung Invarianz von \(I\) folgt gegenüber einer Gruppe, deren infinitesimale Transformationen die Parameter \srcspaced{linear} enthalten. Soll diese Gruppe genau \(\varrho\) Parameter enthalten, so müssen zwischen den ursprünglich durch die Glieder höheren Grades in \(\eps\) erhaltenen Divergenzrelationen lineare Abhängigkeiten bestehen.

Es sei noch bemerkt, daß in dem Fall, wo \(\varDelta x\) und \(\varDelta u\) auch Ableitungen der \(u\) enthalten, die endlichen Transformationen von unendlich vielen Ableitungen der \(u\) abhängen können; denn die Integration von (17) führt in diesem Fall bei der Bestimmung von
$
\frac{d^2x_i}{d t^2},\ \frac{d^2u_i}{d t^2}
$
auf
$
\varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right)
=\frac{\p\,\varDelta u}{\p x_\varkappa}
-\sum\limits_\lambda\frac{\p u}{\p x_\lambda}
\frac{\p\,\varDelta x_\lambda}{\p x_\varkappa},
$
so daß die Anzahl der Ableitungen von \(u\) im allgemeinen bei jedem Schritt wächst. Ein Beispiel bietet etwa:
\[
f=\frac12 u'^2;\qquad
\psi=-u'';\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps;
\]
\[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\]
Da die Lagrangeschen Ausdrück\Sic{87} einer Divergenz identisch verschwinden, zeigt die Umkehrung schließlich noch das folgende: Gestattet \(I\) eine \(\G_\varrho\), so gestattet jedes Integral, das sich von \(I\) nur um ein Randintegral, d.\,h. ein Integral über ein\Sic{88} Divergenz unterscheidet, ebenfalls eine \(\G_\varrho\) mit denselben \(\bd u\), deren infinitesimalen Transformationen im allgemeinen Ableitungen der \(u\) enthalten werden. So gestattet etwa entsprechend dem obigen Beispiel:
$
f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\}
$
die infinitesimale Transformation \(\varDelta u=x\eps,\ \varDelta x=0\); während in den \(f\) entsprechenden infinitesimalen Transformationen Ableitungen der \(u\) auftreten.

Geht man zum Variations\srcspaced{problem} über; d.\,h. setzt man \(\psi_i=0\)\srcfn{1)}{\(\psi_i=0\) oder etwas allgemeiner \(\psi_i=T_i\), wo \(T_i\) neu hinzutretende Funktionen sind, werden in der Physik als \glqq{}Feldgleichungen\grqq{} bezeichnet. Im Fall \(\psi_i=T_i\) gehen die Identitäten (13) in Gleichungen: \(\Div B^{(\lambda)}=\sum T_i\delta u_i^{(\lambda)}\Sic{89}\) über, die in der Physik auch noch als Erhaltungssätze bezeichnet werden.}, so geht (13) über in die Gleichungen:
$
\Div B^{(1)}=0,\ldots,\ \Div B^{(\varrho)}=0,
$
die vielfach als \glqq{}Erhaltungssätze\grqq{} bezeichnet werden. Im eindimensionalen Fall folgt daraus:
$
B^{(1)}=\mathrm{const};\ldots,\ B^{(\varrho)}=\mathrm{const};
$
und hierbei enthalten die \(B\) höchstens \((2\varkappa-1)\)te Ableitungen der \(u\) (nach (6)), sobald \(\varDelta u\) und \(\varDelta x\) keine höheren Ableitungen als die in \(f\) auftretenden \(\varkappa\)-ten enthalten. Da in \(\psi\) im allgemeinen \(2\varkappa\)-te \NFolio{13}{246}Ableitungen auftreten\srcfn{1)}{Sobald \(f\) nichtlinear in den \(\varkappa\)-ten Ableitungen ist.}, hat man also die \srcspaced{Existenz von} \(\varrho\) \srcspaced{ersten Integralen}. Daß unter diesen nicht-lineare Abhängigkeiten bestehen können, zeigt wieder das obige \(f\). Den linear-unabhängigen \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\) entsprechen die linear-unabhängigen Relationen:
$
u''=\frac{d}{d x}u';\
u''\cdot u'=\frac12\frac{d}{d x}(u')^2;
$
während zwischen den ersten Integralen \(u'=\mathrm{const.};\ u'^2=\mathrm{const.}\) eine nichtlineare Abhängigkeit besteht. Dabei handelt es sich um den elementaren Fall, daß \(\varDelta u,\varDelta x\) keine Ableitungen der \(u\) enthalten\srcfn{2)}{Sonst hat man noch \(u'^\lambda=\mathrm{const.}\) für jedes \(\lambda\), entsprechend:
\[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\]}.

\section*{\S~4. Umkehrung im Fall der unendlichen Gruppe.}

Vorerst sei gezeigt, daß die Annahme der Linearität von \(\varDelta x\) und \(\varDelta u\) keine Einschränkung vorstellt, was sich hier schon ohne Umkehrung aus der Tatsache ergibt, daß \(\G_{\infty\varrho}\) von \(\varrho\) \srcspaced{und nur}\Sic{90} willkürlichen Funktionen formal abhängt. Es zeigt sich nämlich, daß im nichtlinearen Fall bei Zusammensetzung der Transformationen, wobei die Glieder niedrigster Ordnung sich addieren, die Anzahl der willkürlichen Funktionen zunehmen würde. In der Tat, sei etwa
\[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)
=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}\\
&\qquad+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots\qquad\left(p^\nu=(p^{(1)})^{\nu_1}\ldots(p^{(\varrho)})^{\nu_\varrho}\right);
\end{aligned}
\]
und entsprechend \(v=B\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\), so kommt durch Zusammensetzung mit \(z=A\!\left(y,v,\frac{\p v}{\p y},\cdots;q\right)\) für die Glieder niedrigster Ordnung:
\[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\]
Ist hier irgend ein von \(a\) und \(b\) verschiedener Koeffizient von Null verschieden, kommt also ein Term:
$
p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma
+q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma
$
wirklich für \(\sigma>1\) vor, so läßt sich dieser nicht als Differentialquotient einer \srcspaced{einzigen} Funktion oder Potenzprodukt eines solchen schreiben; \NFolio{13}{247}die Zahl der willkürlichen Funktionen hat also gegen die Voraussetzung zugenommen. Verschwinden alle von \(a\) und \(b\) verschiedenen Koeffizienten, so wird je nach den Werten der Exponenten \(\nu_1\ldots\nu_\varrho\) der zweite Term der Differentialquotient des ersten (wie z.\,B. immer für eine \(\G_{\infty1}\)), so daß also tatsächlich Linearität eintritt; oder aber die Anzahl der willkürlichen Funktionen nimmt auch hier zu. --- Die infinitesimalen Transformationen genügen also wegen der \srcspaced{Linearität} der \(p(x)\) einem System linear\Sic{91} partieller Differentialgleichungen; und da die Gruppeneigenschaft erfüllt ist, bilden sie eine \glqq{}unendliche Gruppe infinitesimaler Transformationen\grqq{} nach der Definition von Lie (Grundlagen, \S~10).

Die \srcspaced{Umkehrung} ergibt sich nun ähnlich wie im Fall der endlichen Gruppe. Das Bestehen der Abhängigkeiten (16) führt durch Multiplikation mit \(p^{(\lambda)}(x)\) und Addition vermöge der identischen Umformung (14) auf
$
\sum\psi_i\bd u_i=\Div\varGamma;
$
und daraus folgt wie in \S~3 die Bestimmung von \(\varDelta x\) und \(\varDelta u\) und die Invarianz von \(I\) gegenüber diesen infinitesimalen Transformationen, die tatsächlich linear von \(\varrho\) willkürlichen Funktionen und ihren Ableitungen bis zur \(\sigma\)-ten Ordnung abhängen. Daß diese infinitesimalen Transformationen, wenn sie keine Ableitungen \(\frac{\p u}{\p x},\cdots\) enthalten, sicher eine Gruppe bilden, folgt wie in \S~3 daraus, daß sonst durch Zusammensetzung \srcspaced{mehr} willkürliche Funktionen auftreten würden, während es nach Annahme nur \(\varrho\) Abhängigkeiten (16) geben soll; sie bilden also eine \glqq{}unendliche Gruppe von infinitesimalen Transformationen\grqq{}. Eine solche besteht aber (Grundlagen, Theorem VII, S. 391) aus den allgemeinsten infinitesimalen Transformationen einer gewissen dadurch definierten im Lieschen Sinne \glqq{}unendlichen Gruppe \(\G\) von endlichen Transformationen\grqq{}. Jede endliche Transformation wird dabei aus infinitesimalen erzeugt (Grundlagen, \S~7)\srcfn{1)}{Daraus folgt insbesondere, daß die aus den infinitesimalen Transformationen \(\varDelta x,\varDelta u\) einer \(\G_{\infty\varrho}\) erzeugte Gruppe \(\G\) wieder auf \(\G_{\infty\varrho}\) zurückführt. Denn \(\G_{\infty\varrho}\) enthält keine von \(\varDelta x,\varDelta u\) verschiedenen, von willkürlichen Funktionen abhängenden infinitesimalen Transformationen, und kann auch keine davon unabhängigen, von Parametern abhängenden enthalten, da es sonst eine gemischte Gruppe wäre. Durch die infinitesimalen Transformationen sind aber nach dem obigen die endlichen bestimmt.}, entsteht also durch Integration des simultanen Systems:
\[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v
\end{array}
\quad\text{für }t=0\right)\Sic{92},
\]
wobei es aber nötig sein kann, die willkürlichen \(p(x)\) \NFolio{13}{248}noch von \(t\) abhängig anzunehmen. \(\G\) \srcspaced{hängt also tatsächlich von} \(\varrho\) \srcspaced{willkürlichen Funktionen ab}; genügt es insbesondere, \(p(x)\) von \(t\) frei anzunehmen, so wird diese Abhängigkeit analytisch in den willkürlichen Funktionen \(q(x)=t\cdot p(x)\)\srcfn{1)}{Die Frage, ob etwa immer dieser letztere Fall eintritt, ist in anderer Formulierung von Lie aufgeworfen worden (Grundlagen, \S~7 und \S~13 Schluß).}. Treten Ableitungen \(\frac{\p u}{\p x},\cdots\) auf, so kann es nötig sein, noch infinitesimale Transformation\Sic{93} \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) zuzufügen, ehe man dieselben Schlüsse macht.

Es sei im Anschluß an ein Liesches Beispiel (Grundlagen, \S~7) noch ein ziemlich allgemeiner Fall angegeben, wo man bis zu expliziten Formeln vordringen kann, die zugleich zeigen, daß die Ableitungen der willkürlichen Funktionen bis zur \(\sigma\)-ten Ordnung auftreten; wo die Umkehrung also vollständig ist. Es sind das solche Gruppen infinitesimaler Transformationen, denen die Gruppe \srcspaced{aller} Transformationen der \(x\) und dadurch \glqq{}induzierter\grqq{} Transformationen der \(u\) entspricht; d.\,h. solche Transformationen der \(u\), bei denen \(\varDelta u\) und folglich \(u\) nur von den in \(\varDelta x\) auftretenden willkürlichen Funktionen abhängen; wobei noch angenommen sei, daß die Ableitungen \(\frac{\p u}{\p x},\cdots\) in \(\varDelta u\) nicht auftreten. Man hat also:
\[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\]
Da die infinitesimale Transformation \(\varDelta x=p(x)\) jede Transformation \(x=y+g(y)\) mit willkürlichem \(g(y)\) erzeugt, läßt sich insbesondere \(p(x)\) so von \(t\) abhängig bestimmen, daß die eingliedrige Gruppe erzeugt wird:
\srcnumdisplay[3.8em]{(18)}{%
x_i=y_i+t\cdot g_i(y),
}
\noindent die für \(t=0\) in die Identität, für \(t=1\) in die gesuchte \(x=y+g(y)\) übergeht. Durch Differentiation von (18) folgt nämlich:
\srcnumdisplay[3.8em]{(19)}{%
\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
}
\noindent wo sich \(p(x,t)\) aus \(g(y)\) durch Umkehrung von (18) bestimmt; und umgekehrt entsteht (18) aus (19) vermöge der Nebenbedingung \(x_i=y_i\) für \(t=0\), durch die das Integral eindeutig festgelegt ist. Vermöge (18) lassen sich in \(\varDelta u\) die \(x\) durch die \glqq{}Integrationskonstanten\grqq{} \(y\) und durch \(t\) ersetzen; dabei treten die \(g(y)\) genau bis zur \(\sigma\)-ten Ableitung auf, indem man in
$
\frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x}
$
die \(\frac{\p y}{\p x}\) durch \(\frac{\p x}{\p y}\) \NFolio{13}{249}ausdrückt, allgemein \(\frac{\p^\sigma p}{\p x^\sigma}\) durch seinen Wert in
$
\frac{\p g}{\p y},\cdots,\frac{\p x}{\p y},\cdots\frac{\p^\sigma x}{\p y^\sigma}
$
ersetzt. Zur Bestimmung der \(u\) ergibt sich also das Gleichungssystem:
\[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right)
\qquad (u_i=v_i\ \text{für }t=0)
\]
in dem nur \(t\) und \(u\) Variable sind, die \(g(y),\ldots\) aber dem Koeffizientenbereich angehören, sodaß die Integration ergibt:
\[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1},
\]
also Transformationen, die \srcspaced{genau von} \(\sigma\) \srcspaced{Ableitungen der willkürlichen Funktionen abhängen}. Die Identität ist darin nach (18) für \(g(y)=0\) enthalten; und die Gruppeneigenschaft folgt daraus, daß das angegebene Verfahren \srcspaced{jede} Transformation \(x=y+g(y)\) liefert, wodurch die induzierte der \(u\) eindeutig festgelegt ist, die Gruppe \(\G\) also erschöpft wird.

Aus der Umkehrung folgt noch nebenbei, daß es keine Einschränkung bedeutet, die willkürlichen Funktionen nur von den \(x\), nicht von den \(u,\frac{\p u}{\p x},\cdots\) abhängig anzunehmen. In letzterem Falle würden nämlich in der identischen Umformung (14), also auch in (15), außer den \(p^{(\lambda)}\) noch \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\) auftreten. Nimmt man nun sukzessive die \(p^{(\lambda)}\) als nullten, ersten, \(\ldots\) Grades in \(u,\frac{\p u}{\p x},\cdots\) an, mit willkürlichen Funktionen von \(x\) als Koeffizienten, so kommen wieder Abhängigkeiten (16), nur in größerer Anzahl; die aber nach der obigen Umkehrung durch Zusammenfassung mit nur von \(x\) abhängigen willkürlichen Funktionen auf den früheren Fall zurückführen. Ebenso zeigt man, daß gleichzeitigem Auftreten von Abhängigkeiten und davon unabhängigen Divergenzrelationen gemischte Gruppen entsprechen\srcfn{1)}{Wie in \S~3 folgt auch hier aus der Umkehrung, daß neben \(I\) auch jedes um ein Integral über eine Divergenz verschiedene Integral \(I^*\) ebenfalls eine unendliche Gruppe gestattet, mit denselben \(\bd u\), wobei aber \(\varDelta x\) und \(\varDelta u\) im allgemeinen Ableitungen der \(u\) enthalten werden. Ein solches Integral \(I^*\) hat Einstein in die allgemeine Relativitätstheorie eingeführt, um eine einfachere Fassung der Energiesätze zu erhalten; ich gebe die infinitesimalen Transformationen an, die dieses \(I^*\) gestattet, indem ich mich in der Bezeichnung genau an die zweite Kleinsche Note halte. Das Integral \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\) gestattet die Gruppe \srcspaced{aller} Transformationen der \(w\) und die dadurch induzierte für die \(g_{\mu\nu}\); dem entsprechen die Abhängigkeiten ((30) bei Klein):
\[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\nu}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}\Sic{94}=0.
\]
Nun wird: \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\), wo \(\mathfrak{K}^*=\mathfrak{K}+\Div\), und folglich wird: \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\), wo \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\) jeweils die Lagrangeschen Ausdrücke bedeuten. Die angegebenen Abhängigkeiten sind also auch solche für \(\mathfrak{K}_{\mu\nu}^*\); und nach Multiplikation mit \(p^\tau\) und Addition ergibt sich durch die Umformungen der Produktdifferentiation rückwärts:
\[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0;
\]
\[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\]
Durch Vergleichen mit der Lieschen Differentialgleichung:
\(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\) folgt daraus:
\[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum (2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)\Sic{95};
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma
\]
als infinitesimale Transformationen, die \(I^*\) gestattet. Diese infinitesimalen Transformationen hängen also von den ersten und zweiten Ableitungen der \(g^{\mu\nu}\) ab, und enthalten die willkürlichen \(p\) bis zur ersten Ableitung.}.

\section*{\S~5. Invarianz der einzelnen Bestandteile der Relationen.}

Spezialisiert man die Gruppe \(\G\) auf den einfachsten, gewöhnlich \NFolio{13}{250}betrachteten Fall dadurch, daß man in den Transformationen keine Ableitungen der \(u\) zuläßt, und daß die transformierten unabhängigen Variabeln nur von den \(x\), nicht von den \(u\) abhängen, so kann man auf Invarianz der einzelnen Bestandteile in den Formeln schließen. Vorerst ergibt sich nach bekannten Schlüssen die Invarianz von
$
\int\!\ldots\!\int\left(\sum\psi_i\delta u_i\right)d x;
$
also die relative Invarianz von \(\sum\psi_i\delta u_i\)\srcfn{1)}{D.\,h. \(\sum\psi_i\delta u_i\) nimmt bei Tansformationen\Sic{96} einen Faktor an, was in der algebraischen Invariantentheorie immer als relative Invarianz bezeichnet wurde.}, unter \(\delta\) irgend eine Variation verstanden. Man hat nämlich einerseits:
\[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p x},\cdots\right)\Sic{97}d y,
\]
anderseits für am Rande verschwindendes \(\delta u,\delta\frac{\p u}{\p x},\cdots\), dem wegen der linearen, homogenen Transformation der \(\delta u,\delta\frac{\p u}{\p x},\cdots\) auch am Rande verschwindendes \(\delta v,\delta\frac{\p v}{\p y},\cdots\) entspricht:
\[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x;
\]
\[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y,
\]
folglich für am Rande verschwindendes \(\delta u,\delta\frac{\p u}{\p x},\cdots\):
\[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\]
\[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\]
Drückt man im dritten Integral \(y,v,\delta v\) durch \(x,u,\delta u\) aus, und \NFolio{13}{251}setzt es dem ersten gleich, so hat man also eine Relation
\[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0
\]
für am Rande verschwindendes, sonst willkürliches \(\delta u\), und hieraus folgt bekanntlich das Verschwinden des Integranden für beliebiges \(\delta u\); \srcspaced{es gilt also identisch in} \(\delta u\) \srcspaced{die Relation}:
\[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right),
\]
\srcspaced{die die relative Invarianz von} \(\sum\psi_i\delta u_i\) \srcspaced{und folglich die Invarianz von}
$
\int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x
$
\srcspaced{aussagt}\srcfn{1)}{Diese Schlüsse versagen, wenn \(y\) auch von den \(u\) abhängt, da dann \(\delta f\left(y,v,\frac{\p v}{\p y},\cdots\right)\) auch Glieder \(\sum\frac{\p f}{\p y}\delta y\) enthält, die Divergenzumformung also nicht auf die Lagrangeschen Ausdrücke führt, ebenso wenn man Ableitungen der \(u\) zuläßt; dann werden nämlich die \(\delta v\) lineare Kombinationen von \(\delta u,\delta\frac{\p u}{\p x},\cdots\), führen also erst nach einer weiteren Divergenzumformung auf eine Identität \(\int\!\ldots\!\int(\sum\chi_i(u,\ldots)\delta u)\,dx=0\), sodaß rechts wieder nicht die Lagrangeschen Ausdrücke auftreten.\par Die Frage, ob aus der Invarianz von \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) auch schon auf das Bestehen von Divergenzrelationen geschlossen werden kann, ist nach der Umkehrung gleichbedeutend damit, ob daraus auf die Invarianz von \(I\) geschlossen werden kann gegenüber einer Gruppe, die nicht notwendig auf dieselben \(\varDelta u,\varDelta x\), wohl aber auf dieselben \(\bd u\) führt. Im Spezialfall des einfachen Integrals und nur erster Ableitungen in \(f\) kann man bei der endlichen Gruppe aus der Invarianz der Lagrangeschen Ausdrücke auf die Existenz erster Integrale schließen (vergl. z.\,B. Engel, Gött. Nachr. 1916, S. 270).}.

Um dies auf die abgeleiteten Divergenzrelationen und Abhängigkeiten anzuwenden, ist zuerst nachzuweisen, daß das aus den \(\varDelta u,\varDelta x\) abgeleitete \(\bd u\) tatsächlich den Transformationsgesetzen für die Variation \(\delta u\) genügt, sobald nur die Parameter, bezw. willkürlichen Funktionen in \(\bd v\) so bestimmt werden, wie sie der ähnlichen Gruppe der infinitesimalen Transformationen in \(y,v\) entsprechen. Bezeichnet \(\frakT_q\) die Transformation, die \(x,u\) überführt in \(y,v\); \(\frakT_p\) eine infinitesimale in \(x,u\), so ist die dazu ähnliche in \(y,v\) gegeben durch \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\), wo also die Parameter, bezw. willkürlichen Funktionen \(r\) \NFolio{13}{252}sich aus \(p\) und \(q\) bestimmen. In Formeln drückt sich das so aus:
\[
\frakT_p:\ \xi=x+\varDelta x(x,p);\qquad u^*=u+\varDelta u(x,u,p);
\]
\[
\frakT_q:\ y=A(x,q);\qquad v=B(x,u,q);
\]
\[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q);\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\]
Hieraus entsteht aber \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\), also
\[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\]
indem man vermöge der Umkehrung von \(\frakT_q\) die \(x\) als Funktionen der \(y\) betrachtet und nur die infinitesimalen Glieder berücksichtigt; also hat man die Identität:
\srcnumdisplay[3.8em]{(20)}{%
\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
}
Ersetzt man hierin \(\xi=x+\varDelta x\) durch \(\xi-\varDelta \xi\), wodurch also \(\xi\) wieder in \(x\) übergeht, also \(\varDelta x\) verschwindet; so geht nach der ersten Formel (20) auch \(\eta\) wieder in \(y=\eta-\varDelta\eta\) über; geht durch diese Substitution \(\varDelta u(p)\) über in \(\bd u(p)\), so geht also auch \(\varDelta v(r)\) über in \(\bd v(r)\), und die zweite Formel (20) gibt:
\[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\]
\[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p),
\]
\srcspaced{so daß also tatsächlich die Transformationsformeln für Variationen erfüllt sind, sobald nur} \(\bd v\) \srcspaced{von den Parametern, bezw. willkürlichen Funktionen} \(r\) \srcspaced{abhängig angenommen wird}\srcfn{1)}{Es zeigt sich wieder, daß \(y\) von \(u\) unabhängig angenommen werden muß usw., damit die Schlüsse gelten. Als Beispiel seien etwa die von Klein angegebenen \(\delta g^{\mu\nu}\) und \(\delta q_\varrho\) genannt, die den Transformationen für Variationen genügen sobald die \(p\) einer Vektortransformation unterworfen werden.}.

Es folgt also insbesondere die relative Invarianz von \(\sum\psi_i\bd u_i\); also auch nach (12), da die Divergenzrelationen auch in \(y,v\) erfüllt sind, die relative Invarianz von \(\Div B\); und weiter nach (14) und (13) die relative Invarianz von \(\Div\varGamma\) und der mit den \(p^{(\lambda)}\) zusammengefaßten linken Seiten der Abhängigkeiten, wo immer in den transformierten Formeln die willkürlichen \(p(x)\) (bezw. die Parameter) durch die \(r\) zu ersetzen sind. Daraus ergibt sich noch die relative Invarianz von \(\Div(B-\varGamma)\), also einer Divergenz eines \NFolio{13}{253}nicht identisch verschwindenden Funktionensystems \(B-\varGamma\), dessen Divergenz identisch verschwindet.

Aus der relativen Invarianz von \(\Div B\) läßt sich im eindimensionalen Fall und bei endlicher Gruppe noch ein Schluß auf die Invarianz der ersten Integrale ziehen. Die der infinitesimalen Transformation entsprechende Parametertransformation wird nach (20) linear und homogen, und wegen der Umkehrbarkeit aller Transformationen werden auch die \(\eps\) linear und homogen in den transformierten Parametern \(\eps^*\). Diese Umkehrbarkeit bleibt sicher erhalten, wenn man \(\psi=0\) setzt, da in (20) keine Ableitungen der \(u\) auftreten. Durch Gleichsetzen der Koeffizienten der \(\eps^*\) in
\[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*)
\]
werden somit auch die \(\frac{d}{d y}B^{\lambda)}\Sic{98}(y,v,\ldots)\) lineare, homogene Funktionen der \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\), sodaß aus
$
\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0
\ \text{oder}\ B^{(\lambda)}(x,u)=\mathrm{const.}
$
auch folgt:
$
\frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0
\ \text{oder}\ B^{(\lambda)}(y,v)=\mathrm{const.}
$
\srcspaced{Die} \(\varrho\) \srcspaced{ersten Integrale, die einer} \(\G_\varrho\) \srcspaced{entsprechen, gestatten also jeweils die Gruppe}, so daß sich auch die weitere Integration vereinfacht. Das einfachste Beispiel hierzu ist, daß \(f\) von \(x\) oder einem \(u\) frei ist, was den infinitesimalen Transformation\Sic{99} \(\varDelta x=\eps,\varDelta u=0\) bezw. \(\varDelta x=0,\varDelta u=\eps\) entspricht. Es wird \(\bd u=-\eps\frac{d u}{d x}\) bezw. \(\eps\), und da \(B\) sich aus \(f\) und \(\bd u\) durch Differentiation und rationale Verbindungen ableitet, ist es also auch frei von \(x\) bezw. \(u\) und gestattet die entsprechenden Gruppen\srcfn{1)}{In den Fällen, wo schon aus der Invarianz von \(\int(\sum\psi_i\delta u_i)d x\) die Existenz erster Integrale folgt, gestatten diese nicht die vollständige Gruppe \(\G_\varrho\); z.\,B. gestattet \(\int(u''\delta u)d x\) die infinitesimale Transformation: \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\); während das erste Integral \(u-u'x=\mathrm{const}\), das \(\varDelta x=0,\varDelta u=x\eps_3\) entspricht, die beiden andern infinitesimalen Transformationen nicht gestattet, da es sowohl \(u\) wie \(x\) explizit enthält. Diesem ersten Integral entsprechen eben infinitesimale Transformationen für \(f\), die Ableitungen enthalten. Man sieht also, daß die Invarianz von \(\int\!\ldots\!\int(\sum\psi_id u_i\Sic{100})d x\) jedenfalls weniger leistet als die Invarianz von \(I\), was zu der in einer vorangehenden Anmerkung aufgeworfenen Frage zu bemerken ist.}.

\section*{\S~6. Eine Hilbertsche Behauptung.}

Aus dem Vorhergehenden ergibt sich schließlich noch der Beweis einer Hilbertschen Behauptung über den Zusammenhang des Versagens eigentlicher Energiesätze mit \glqq{}allgemeiner Relativität\grqq{} (erste Kleinsche Note, Göttinger Nachr. 1917, Antwort, 1. Absatz), und zwar in verallgemeinerter gruppentheoretischer Fassung.

Es gestatte das Integral \(I\) \NFolio{13}{254}eine \(\G_{\infty\varrho}\), und \(\G_\sigma\) sei irgend eine durch Spezialisierung der willkürlichen Funktionen entstehende endliche Gruppe, also Untergruppe von \(\G_{\infty\varrho}\). Der unendlichen Gruppe \(\G_{\infty\varrho}\) entsprechen dann Abhängigkeiten (16), der endlichen \(\G_\sigma\) Divergenzrelationen (13); und umgekehrt folgt aus dem Bestehen irgend welcher Divergenzrelationen die Invarianz von \(I\) gegenüber einer endlichen Gruppe, die dann und nur dann mit \(\G_\sigma\) identisch ist, wenn die \(\bd u\) lineare Kombinationen der sich aus \(\G_\sigma\) ergebenden sind. Die Invarianz gegenüber \(\G_\sigma\) kann also zu keinen von (13) verschiedenen Divergenzrelationen führen. Da aber aus dem Bestehen von (16) die Invarianz von \(I\) gegenüber den infinitesimalen Transformationen \(\varDelta u,\varDelta x\) von \(\G_{\infty\varrho}\) bei \srcspaced{beliebigem} \(p(x)\) folgt, so folgt daraus insbesondere schon die Invarianz gegenüber den daraus durch Spezialisierung entstehenden infinitesimalen Transformationen von \(\G_\sigma\), und folglich gegenüber \(\G_\sigma\). Die Divergenzrelationen
$
\sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)}
$
müssen also Folgen der Abhängigkeiten (16) sein, welch letztere sich auch schreiben lassen:
$
\sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)},
$
wo die \(\chi^{(\lambda)}\) lineare Verbindungen der Lagrangeschen Ausdrücke und ihrer Ableitungen sind. Da die \(\psi\) sowohl in (13) wie in (16) linear eingehen, müssen die Divergenzrelationen also insbesondere \srcspaced{lineare} Kombinationen der Abhängigkeiten (16) sein; somit kommt
$
\Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right);
$
und die \(B^{(\lambda)}\) selbst setzen sich also linear aus den \(\chi\), d.\,h. den Lagrangeschen Ausdrücken und ihren Ableitungen zusammen, und aus Funktionen, deren Divergenz identisch verschwindet, wie etwa die am Schluß von \S~2 auftretenden \(B-\varGamma\), für welche \(\Div(B-\varGamma)=0\), und wo die Divergenz zugleich Invarianteneigenschaft hat. Divergenzrelationen, bei denen sich die \(B^{(\;)}\Sic{101}\) auf die angegebene Art aus den Lagrangeschen Ausdrücken und ihren Ableitungen zusammensetzen lassen, will ich als \glqq{}uneigentliche\grqq{}, alle übrigen als \glqq{}eigentliche\grqq{} bezeichnen.

Sind umgekehrt die Divergenzrelationen lineare Verbindungen der Abhängigkeiten (16), also \glqq{}uneigentliche\grqq{}, so folgt die Invarianz gegenüber \(\G_\sigma\) aus der gegenüber \(\G_{\infty\varrho}\); \(\G\Sic{102}\) wird Untergruppe von \(\G_{\infty\varrho}\). \srcspaced{Die einer endlichen Gruppe} \(\G_\sigma\) \srcspaced{entsprechenden Divergenzrelationen werden also dann und nur dann uneigentliche, wenn} \(\G_\sigma\) \srcspaced{Untergruppe einer unendlichen Gruppe ist, der gegenüber} \(I\) \srcspaced{invariant ist}.

Durch Spezialisierung der Gruppen ergibt sich hieraus die ursprüngliche Hilbertsche Behauptung. Unter \glqq{}Verschiebungsgruppe\grqq{} sei die endliche Gruppe verstanden:
\[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x);
\]
also:
\[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\]
Die Invarianz gegenüber der Verschiebungsgruppe sagt bekanntlich aus, daß in
$
I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
$
die \(x\) \NFolio{13}{255}nicht explizit in \(f\) auftreten. Die zugehörigen \(n\) Divergenzrelationen
\[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\]
seien als \glqq{}Energierelationen\grqq{} bezeichnet, da die dem Variationsproblem entsprechenden \glqq{}\protect\Example{21}Erhaltungssätze\grqq{} \(\Div B^{(\lambda)}=0\) den \glqq{}Energiesätzen\grqq{}, die \(B^{(\lambda)}\) den \glqq{}Energiekomponenten\grqq{} entsprechen. Dann gilt also: \srcspaced{Gestattet} \(I\) \srcspaced{die Verschiebungsgruppe, so werden die Energierelationen dann und nur dann uneigentliche, wenn} \(I\) \srcspaced{invariant ist gegenüber einer unendlichen Gruppe, die die Verschiebungsgruppe als Untergruppe enthält}\srcfn{1)}{Die Energiesätze der klassischen Mechanik und ebenso die der alten \glqq{}Relativitätstheorie\grqq{} (wo \(\sum d x^2\) in sich übergeht), sind \glqq{}eigentliche\grqq{}, da hier keine unendlichen Gruppen auftreten.}.

Ein Beispiel von solchen unendlichen Gruppen ist gegeben durch die Gruppe \srcspaced{aller} Transformationen der \(x\) und solcher induzierter Transformationen der \(u(x)\), in denen nur \srcspaced{Ableitungen} der willkürlichen Funktionen \(p(x)\) auftreten; die Verschiebungsgruppe entsteht durch die Spezialisierung \(p^{(i)}(x)=\eps_i\); doch muß unentschieden bleiben, ob damit --- und durch die durch Abänderung von \(I\) um ein Randintegral entstehenden Gruppen --- schon die allgemeinsten dieser Gruppen gegeben sind. Induzierte Transformationen der angegebenen Art entstehen etwa, indem man die \(u\) den Koeffiziententransformationen einer \glqq{}totalen Differentialform\grqq{} unterwirft, d.\,h. einer Form
$
\sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots,
$
die außer den \(d x\) noch höhere Differentiale enthält; speziellere induzierte Transformationen, bei denen die \(p(x)\) nur in erster Ableitung auftreten, sind durch die Koeffiziententransformationen gewöhnlicher Differentialformen \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\) gegeben, und diese hat man gewöhnlich nur betrachtet.

Eine weitere Gruppe der angegebenen Art --- die wegen des Auftretens des logarithmischen Gliedes keine Koeffiziententransformation sein kann --- ist etwa die folgende:
\[
y=x+p(x);\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\]
\[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\]
\srcfntext{1)}{Aus diesen infinitesimalen Transformationen berechnen sich die endlichen rückwärts nach der in \S~4, Schluß angegebenen Methode.}
Die Abhängigkeiten (16) werden hier:
\[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0,
\]
die uneigentlichen Energierelationen werden:
\[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\]
\NFolio{13}{256}Ein einfachstes invariantes Integral der Gruppe ist:
\[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\]
Das allgemeinste \(I\) bestimmt sich durch Integration der Lieschen Differentialgleichung (11):
\[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0,
\]
die durch Einsetzen der Werte für \(\varDelta x\) und \(\bd u\), sobald man \(f\) als von nur ersten Ableitungen der \(u\) abhängig annimmt, übergeht in
\[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i''}\right\}\Sic{103}p''(x)=0
\]
(identisch in \(p(x),p'(x),p''(x)\)). Dieses Gleichungssystem besitzt schon für zwei Funktionen \(u(x)\) Lösungen, die die Ableitungeu\Sic{104} wirklich enthalten, nämlich:
\[
f=(n_1'\Sic{105}-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\]
wo \(\varPhi\) eine willkürliche Funktion der angegebenen Argumente bedeutet.

Hilbert spricht seine Behauptung so aus, daß das Versagen eigentlicher Energiesätze ein charakterisches\Sic{106} Merkmal der \glqq{}allgemeinen Relativitätstheorie\grqq{} sei. Damit diese Behauptung wörtlich gilt, ist also die Bezeichnung \glqq{}allgemeine Relativität\grqq{} weiter als gewöhnlich zu fassen, auch auf die vorangehenden von \(n\) willkürlichen \NFolio{13}{257}Funktionen abhängenden Gruppen auszudehnen\srcfn{1)}{Hiermit ist wieder die Richtigkeit einer Bemerkung von Klein bestätigt, daß die in der Physik übliche Bezeichnung \glqq{}Relativität\grqq{} zu ersetzen sei durch \glqq{}Invarianz relativ zu einer Gruppe\grqq{}. (Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. Bd. 19, S. 287, 1910; abgedruckt in der phys. Zeitschrift.)}.

\PaperStart{14}{1919}{Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries Die arithmetische Theorie der algebraischen Funktionen einer Veränderlichen, in ihrer Beziehung zu den übrigen Theorien und zu der Zahlkörpertheorie.\par}
\vspace{1em}
Bericht von \textsc{Emmy Noether} in Göttingen.\par
\vspace{0.5em}
Jahresber. d. D. Math.-Verein. 28 (1919), S. 182--203
\end{center}

Der folgende Bericht ist aus dem Wunsche entstanden, ein verbindendes Glied zwischen den einzelnen Theorien der algebraischen Funktionen zu haben; zugleich kann er als eine Ergänzung zu dem Bericht von \srcspaced{Brill-Noether}\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. Jahresb. d. D. Math. Verein. Bd. \textbf{3} (1894) [zitiert Brill-Noether].} angesehen werden, in dem die Besprechung der arithmetischen Theorie im wesentlichen fehlt.\srcfn{2)}{Mit Ausnahme einer Besprechung der Kroneckerschen Untersuchung über die Diskriminante. (J. f. M. Bd. 91.)}

An Besprechungen der einzelnen Theorien kommen außer \srcspaced{Brill-Noether} noch die folgenden Enzyklopädie-Artikel mit der darin angegebenen Literatur in Betracht:

Für die Theorie von \srcspaced{Riemann}: \srcspaced{Wirtinger} (II B 2), Nr. 1---19;

für die Theorie von \srcspaced{Weierstraß}: \srcspaced{Wirtinger} (II B 2), Nr. 23, 32, 33, 34;

für die algebraisch-geometrische Theorie von \srcspaced{Brill-Noether}: \srcspaced{Wirtinger} (II B 2), Nr. 21---31; \srcspaced{Berzolari} (III C 4), Nr. 23---38;

für die arithmetische Theorie von \srcspaced{Dedekind-Weber} und \srcspaced{Hensel-Landsberg}: Hensel (II C 5), [zitiert Hensel]\srcfn{3)}{Die auf \srcspaced{Dedekind-Weber} bezüglichen Teile rühren von A. \srcspaced{Ostrowski} her.};

allgemeiner für die arithmetische Theorie der algebraischen Größen: \srcspaced{Landsberg} (I C 5) und für die arithmetische Theorie der algebraischen Funktionen von mehr Veränderlichen: \srcspaced{Jung} (II C 6).

Für die Zahlkörpertheorie vergleiche den \glqq{}Zahlbericht\grqq{} von \srcspaced{Hilbert}\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. Jahresb. d. D. Math. Verein. Bd. \textbf{4} (1894/95).} und die Vorlesungen über Zahlentheorie von \srcspaced{Dirichlet-Dedekind} [zitiert Dedekind-Zahlentheorie].\srcfn{5)}{Braunschweig, Vieweg, 4. Aufl. 1894.}

\par\medskip\begin{center}\srcspaced{Inhaltsverzeichnis.}\end{center}\par\smallskip
\begin{enumerate}
\item \Historic{14-1}{Grundlagen der verschiedenen Theorien.}
\item \Historic{14-2}{Parallelismus zwischen algebraischen Zahlen und algebraischen Funktionen (Konjugierte Elemente, Basissätze, Modulbegriff).}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{Parallelismus und Verschiedenheiten in der Idealtheorie der algebraischen Zahlen und Funktionen.}
\item \Historic{14-4}{Zusammenhang der arithmetischen Begründung der Reihenentwicklung mit der Idealtheorie.}
\item \Historic{14-5}{Vergleich der arithmetischen Theorie der algebraischen Funktionen mit der geometrischen Theorie. Verschiedener Invarianzbegriff.}
\item \Historic{14-6}{Fortsetzung des Vergleichs. Singuläre Punkte.}
\item \Historic{14-7}{Vergleich zwischen Restsatz und Sätzen der Idealtheorie.}
\item \Historic{14-8}{Transzendente Fragen bei algebraischen Funktionen und algebraischen Zahlen.}
\end{enumerate}

\par\medskip\textbf{\protect\HistoryTarget{14-1}1. Grundlagen der verschiedenen Theorien.}
Die Theorie von \srcspaced{Riemann} ist die einzige \emph{rein transzendente}, auf \emph{Existenzsätzen} (Dirichletsches Prinzip, Schwarz-Neumannsche Methoden) beruhende. Die \emph{Integrale} der \protect\Example{4}algebraischen Funktionen sind hier das Primäre, die algebraischen Funktionen selbst das Sekundäre. Die Funktionen sind auf der \protect\Example{92}Riemannschen Fläche durch ihre Null- und Unendlichkeitsstellen charakterisiert, was den Polygonen (bzw. Divisoren) der arithmetischen Theorie entspricht; während \srcspaced{Weierstraß} auch von den Funktionen selbst mit ihren Null- und Unendlichkeitsstellen spricht. Das Hauptproblem ist außer den Existenzsätzen die Aufstellung aller Funktionen mit gegebenen Unendlichkeitsstellen, was durch die Integrale erster und zweiter Gattung geleistet wird; und weiter die Frage nach der Anzahl der willkürlichen Konstanten, die bei vorgegebenen Unendlichkeitspunkten noch eingehen. Diese letztere Frage wird beantwortet durch den Riemann-Rochschen Satz; ihr entspricht in der arithmetischen Theorie die Frage nach der Dimension einer Polygonklasse (bzw. Divisorenklasse), in der algebraisch-geometrischen Theorie die Frage nach der Dimension einer linearen Vollschar, deren Beantwortung auch hier durch den Riemann-Rochschen Satz geleistet wird. Die wirkliche Bildung der Funktionen geschieht in der arithmetischen Theorie mittels der Basissätze; in der algebraisch-geometrischen Theorie durch den Restsatz. Insbesondere entspricht den Nullstellen der Integranden erster Gattung die Differentialklasse in der arithmetischen Theorie, die Lehre von den Spezialgruppen (d. h. die durch die adjungierten Kurven \((n-3)\). Ordnung, die \(\varphi\)-Kurven, ausgeschnittene Schar von Punktgruppen) in der algebraisch-geometrischen Theorie.

Wie die Riemannsche Theorie historisch den übrigen Theorien voranging, wenn auch der strenge Nachweis der Existenzsätze erst später gelang, so sind auch später mit ihren transzendenten Hilfsmitteln algebraische Fragen erledigt worden, die einer rein algebraischen oder arithmetischen Behandlung bis heute noch nicht zugänglich sind; hier ist vor allem die Hurwitzsche Theorie der singulären Korrespondenzen zu erwähnen.\srcfn{1)}{A. \srcspaced{Hurwitz}, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. Ann. Bd. 28. (Vgl. Brill-Noether, 10. Abschnitt.)}

Analogien zu \NFolio{14}{184}den transzendenten Fragestellungen in der Theorie der algebraischen Zahlkörper werden in der letzten Nummer besprochen.

Für die übrigen Theorien sind die \emph{algebraischen Funktionen} das Primäre, die Integrale das Sekundäre. Dabei beruht die \emph{Weierstraßsche Theorie} auf den transzendenten Grundlagen der Potenzreihenentwicklung und des Residuensatzes; geht aber dann algebraisch weiter, durch explizite Angabe aller in Betracht kommenden Funktionen.

Auch die \emph{arithmetische Theorie} in der Fassung von \srcspaced{Hensel-Landsberg} benutzt \emph{die transzendenten Grundlagen der Reihenentwicklung}. Indem aber auf dieser Grundlage den einzelnen Punkten Divisoren zugeordnet werden, geht sie dann rein arithmetisch weiter und kann somit als eine Verschmelzung von \srcspaced{Weierstraß} und \srcspaced{Dedekind-Weber} betrachtet werden. Im Gegensatz zu letzteren liefert sie zugleich Methoden zur wirklichen Bildung aller in Betracht kommenden Basisfunktionen. Im einzelnen weist sie eine Reihe von Vereinfachungen gegenüber \srcspaced{Dedekind-Weber} auf; wesentlich durch Einführung der \glqq{}gebrochenen\grqq{} Divisoren. Neuerdings hat \srcspaced{Hensel}\srcfn{1)}{Mathematische Zeitschrift Bd. 4; die Begründung ist auch seinem Bericht zugrunde gelegt.} die Theorie der Reihenentwicklung arithmetisch begründet (bis auf eine Majorantenmethode zum Konvergenzbeweis), wodurch die Theorie fast rein arithmetisch geworden ist.

Die \emph{algebraisch-geometrische Theorie} von \srcspaced{Brill-Noether} setzt nur den Begriff \glqq{}aufeinanderfolgender Punkte\grqq{} eines Zweiges voraus, der auf die Reihenentwicklung in einem \emph{gewöhnlichen} Punkt zurückgeführt wird\srcfn{2)}{Für aufeinanderfolgende \glqq{}singuläre\grqq{} Punkte vergleiche \srcspaced{Brill-Noether}, 6. Abschnitt, insbes. Nr. 10 und 11. Gewöhnliche aufeinanderfolgende Punkte sind etwa die Schnittpunkte der Tangente mit der Kurve oder höhere Berührungspunkte (Verzweigungspunkte).} und dem Weierstraßschen Elementbegriff entspricht; sie arbeitet dann mit algebraisch-rationalen Methoden, wesentlich denen der ternären Eliminationstheorie weiter; auch sie dringt bis zu expliziten Darstellungen vor.

Die ursprüngliche, \emph{rein arithmetische Theorie} von \srcspaced{Dedekind-Weber}\srcfn{3)}{J. f. M. 92 (zitiert D.-W.).} ist insofern der Riemannschen verwandt, als ihre Sätze wieder den Charakter von Existenzbeweisen tragen; sie wahrt volle Reinheit der Methode.\srcfn{4)}{Aus diesem Grunde ist sie auch geeigneter zum Vergleich mit den übrigen Theorien als etwa die Theorie von \srcspaced{Hensel-Landsberg}, die nur gelegentlich bei den folgenden Vergleichen auftreten wird. --- Die Theorie der Abelschen Integrale und ihrer Umkehrung ist allerdings, soweit sie Stetigkeit voraussetzt, bei D.-W. und auch in der Weiterentwicklung der algebraischen Theorie (M. \srcspaced{Noether}, Ann. 37) nicht behandelt.} Die arithmetische Begründung der Theorie, wo die Variabeln nur die Rolle von Unbestimmten spielen, läuft der Theorie der \emph{algebraischen Zahlen} parallel, wie in 2. näher ausgeführt werden wird.\srcfn{1)}{Ein Vergleich der Theorie von \srcspaced{Hensel-Landsberg} mit der Zahlentheorie, insbesondere der Theorie der \(p\)-adischen Zahlen, findet sich bei \srcspaced{Hensel}.} \NFolio{14}{185}Diese Begründung gibt das Mittel, den Punktbegriff arithmetisch einzuführen (vgl. \srcspaced{Hensel} Nr. 10a) und so den Begriff der absoluten Riemannschen Fläche ohne jede Stetigkeitsbetrachtung aufzustellen. Die Theorie erhält dadurch einen formalen Charakter; es wird z. B. auch der Begriff des Differentials rein formal eingeführt. Auf der durch den Punktbegriff gewonnenen Grundlage läßt sich die nahe Verwandtschaft mit den Methoden und Begriffen der algebraisch-geometrischen Theorie nachweisen, die ja auch, abgesehen vom Elementbegriff, von transzendenten Hilfsmitteln frei ist; dies soll in den folgenden Nummern geschehen.

\par\medskip\textbf{\protect\HistoryTarget{14-2}2. Parallelismus zwischen algebraischen Zahlen und algebraischen Funktionen. (Konjugierte Elemente, Basissätze, Modulbegriff).}
Ein algebraischer Zahlkörper ist definiert als ein Körper \(n\)-ten Grades über dem Körper \(R\) der rationalen Zahlen; ein Körper algebraischer Funktionen einer Veränderlichen als ein Körper \(n\)-ten Grades über dem Körper \(K(z)\) aller rationalen Funktionen einer Unbestimmten \(z\) mit beliebigen komplexen Koeffizienten. Es gelten also für beide Körper alle Sätze gemeinsam, die von der speziellen Natur des Grundkörpers völlig abstrahieren; das sind die Sätze über Basis, Normen, Spuren und Diskriminanten.\srcfn{2)}{D.-W., \S~1 und 2; \srcspaced{Hensel} Nr. 4 (mit Anmerkung 5).} All diese Begriffe werden bei \srcspaced{Dedekind-Weber} ohne Benutzung konjugierter Elemente eingeführt. Es sei aber bemerkt, daß sich der \emph{Begriff des konjugierten Körpers völlig formal definieren} läßt, wie \srcspaced{Steinitz} im Anschluß an \srcspaced{Kronecker} gezeigt hat.\srcfn{3)}{\srcspaced{Steinitz}, Algebraische Theorie der Körper. (J. f. M. 137, \S~6 und 8.)} Ist nämlich \(K\) ein beliebiger Körper und \(\varphi(x)\) ein in \(K\) irreduzibles Polynom von \(x\), so bildet das System der Restklassen modulo \(\varphi(x)\) einen Körper. Ordnet man der Restklasse von \(x\) ein Element \(j\) zu, so entspricht bei isomorpher Zuordnung der durch das Polynom \(f(x)\) repräsentierten Restklasse das Element \(f(j)\). Da alle durch \(\varphi(x)\) teilbaren Polynome die Restklasse Null repräsentieren, wird \(\varphi(j)\) der Nullklasse zugeordnet; das Element \(j\) kann somit symbolisch als Nullstelle von \(\varphi(x)=0\) betrachtet werden und erzeugt den algebraischen Körper \(K(j)\). Die Wiederholung des Verfahrens führt zu den \(n\) konjugierten Körpern \(K(j), K(j'),\ldots,K(j^{(n-1)})\). Man kann also insbesondere auch bei den algebraischen Funktionen von \emph{konjugierten Elementen} sprechen, \emph{ohne die rein arithmetische Theorie zu verlassen}.

Die beiden Grundkörper \(R\) und \(K(z)\) haben die Eigenschaft gemein, daß in ihnen das System aller \emph{ganzen} \NFolio{14}{186}Größen definiert ist, als ganze rationale Zahlen bzw. ganze rationale Funktionen einer Unbestimmten. Diese ganzen Größen haben die charakteristische Eigenschaft, daß je zwei \(a\) und \(b\) einen \emph{größten gemeinsamen Teiler} \(d\) besitzen, der in der Form \(ma+nb\) darstellbar ist, wo auch \(d,m,n\) ganze Größen aus \(R\) bzw. \(K(z)\) sind; und zwar ist \(d\) die absolut kleinste Zahl bzw. das Polynom niedrigsten Grades, das in dieser Form darstellbar ist. Aus\Sic{107} dieser Eigenschaft allein, die die \emph{eindeutige Zerlegbarkeit in Primfaktoren für die ganzen} rationalen Zahlen bzw. Funktionen einer Unbestimmten nach sich zieht, beruhen die Sätze über die ganzen Größen des algebraischen oder Oberkörpers. Die Überlegung, die die Existenz des größten gemeinsamen Teilers nachweist, ergibt auch die Existenz eines \emph{Fundamentalsystems} oder einer \emph{Basis der ganzen Größen} des algebraischen Körpers. Betrachtet man nämlich nur solche Basen des Körpers, die aus \emph{ganzen} Größen bestehen, so wird ihre Diskriminante eine ganze rationale Zahl bzw. ganze rationale Funktion einer Unbestimmten. Jede Basis, die der absolut kleinsten Zahl bzw. Funktion niedrigsten Grades entspricht, bildet ein Fundamentalsystem.

Genaueren Einblick in die Basisfragen, auch für allgemeinere Körper, gibt die Einführung des \emph{Modulbegriffes}, der so gefaßt werden soll, daß er die je nach der Natur der Elemente in der Literatur verschieden auftretenden Definitionen umfaßt. Als \emph{Modul --- in bezug auf einen Grundintegritätsbereich \(\mathfrak J\) ---} wird ein \emph{System von Elementen} bezeichnet derart, daß die \emph{Differenz zweier Elemente wieder dem System angehört, ebenso das Produkt eines Elements mit einer beliebigen Größe aus \(\mathfrak J\)}. (Besteht \(\mathfrak J\) aus den ganzen rationalen Zahlen, so ist die zweite Forderung eine Folge der ersten.)\srcfn{1)}{Der Modulbegriff rührt von \srcspaced{Dedekind} her, der den Zahlmodul (\(\mathfrak J=\) ganze rationale Zahlen) zuerst in der 2. Aufl. der Zahlentheorie einführte; auch der Modul aus ganzzahligen Linearformen ist hier implizit enthalten. Bei \srcspaced{Dedekind-Weber} treten dann die \glqq{}Funktionenmoduln\grqq{} auf, deren Elemente aus algebraischen Funktionen bestehen, während \(\mathfrak J\) aus allen ganzen rationalen Funktionen einer Unbestimmten besteht. --- Der Modul aus homogenen Formen von \(n\) Unbestimmten, allgemeiner aus Polynomen, tritt zuerst bei \srcspaced{Hilbert} (Annalen 36) auf; \(\mathfrak J\) besteht aus allen Polynomen, und da auch die Elemente Polynome sind, fällt dieser Modul unter unsere Idealdefinition. Die Kroneckerschen \glqq{}Modulsysteme\grqq{} aus Polynomen gehen von der Basis, nicht von der abstrakten Definition aus.}

Jeder Modul, der eine Basis aus endlich vielen Elementen besitzt, durch die sich jedes Element linear mit Koeffizienten aus \(\mathfrak J\) darstellen läßt, wird als ein \emph{endlicher} (endlichgliedriger) bezeichnet; insbesondere ist also jeder eingliedrige Modul von der Form \(c\cdot\alpha\), wo \(\alpha\) das Basiselement bedeutet, \(c\) alle Größen aus \(\mathfrak J\) durchläuft. \emph{Ein Modul, dessen Elemente selbst \(\mathfrak J\) angehören, heißt ein Ideal in \(\mathfrak J\);} woraus der Begriff des endlichen Ideals, insbesondere des eingliedrigen (Hauptideals) folgt.

Nun \NFolio{14}{187}beruhen alle Basissätze für ganze Größen und Ideale auf dem folgenden Satz:

\emph{Ist \(M\) ein Modul in bezug auf \(\mathfrak J\), dessen Elemente aus Linearformen von \(n\) Unbestimmten mit Koeffizienten aus \(\mathfrak J\) bestehen, und ist jedes Ideal in \(\mathfrak J\) ein endliches, so ist auch \(\mathfrak J\Sic{108}\) ein endlicher Modul. Ist insbesondere jedes Ideal in \(\mathfrak J\) ein Hauptideal, so besitzt \(M\) eine Basis aus linearunabhängigen Formen.}\srcfn{1)}{Der Satz tritt in der Literatur für die verschiedenen Koeffizientenbereiche \(\mathfrak J\) gesondert auf. Für ganze rationale Zahlen vgl. etwa \srcspaced{Hilbert}, Zahlbericht \S~3 u. 4; für Polynome von mehreren Unbestimmten: \srcspaced{Hilbert}, Über die vollen Invariantensyteme\Sic{109}: \S~2 Schluß (Math. Ann. 42).}

Sind nämlich die Elemente von \(M\) gegeben durch \(l(x)=a_1x_1+\cdots+a_nx_n\), so durchläuft die Gesamtheit der Koeffizienten \(a_n\) ein Ideal in \(\mathfrak J\), das nach Voraussetzungen\Sic{110} von der Form: \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\) ist. Die zu \(M\) gehörige Linearform
$
m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x)
$
hängt also nur von \((n-1)\) Unbestimmten ab, woraus durch endlich oftmalige Wiederholung die Behauptung folgt. Wird jeweils \(\varrho=1\), so besteht die Basis aus \(n\) Formen von bzw. \(n,\ n-1\ldots1\) Unbestimmten, was die lineare Unabhängigkeit der nichtverschwindenden Formen ergibt.

Der Satz vom Fundamentalsystem ergibt sich daraus in den verschiedenen Fällen wie folgt:

Entsteht der algebraische Körper durch Adjunktion des ganzen algebraischen Elements \(\delta\) zum Grundkörper, und bedeutet \(\mathfrak J\) die Gesamtheit aller ganzen Größen des Grundkörpers, so läßt jede ganze Größe des Oberkörpers die Darstellung zu (vgl. etwa Zahlbericht \S~3):
\[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\]
wo \(a_i\) Größen aus \(\mathfrak J\) und \(\Delta(\delta)\) die Diskriminante von \(\delta\) bedeutet. Durch die Substitution
$
x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)}
$
geht also der Modul aller ganzen Größen in einen Modul aus Linearformen über; somit ergibt sich die Existenz des Fundamentalsystems in allen Fällen, wo jedes Ideal in \(\mathfrak J\) ein endliches ist. Die gleiche Überlegung zeigt, daß allgemeiner jedes Ideal im Bereich der ganzen Größen des Oberkörpers ein endliches ist. Nun ist insbesondere für die ganzen rationalen Zahlen bzw. Funktionen einer Unbestimmten jedes Ideal ein Hauptideal; woraus also folgt, daß die Fundamentalsysteme in algebraischen Zahlkörpern bzw. Körpern von algebraischen Funktionen einer Unbestimmten aus \emph{genau \(n\) Größen} bestehen, \NFolio{14}{188}wenn \(n\) den Grad angibt. Und da in diesen Körpern nach dem obigen jedes Ideal ein endliches ist, ergibt sich also zugleich das Fundamentalsystem für Relativkörper, das im allgemeinen aus mehr Größen bestehen wird, als der Relativgrad angibt.\srcfn{1)}{Nach den Untersuchungen von \srcspaced{Steinitz} über Moduln aus Linearformen, wo \(\mathfrak J\) aus den ganzen Zahlen eines (endlichen) algebraischen Zahlkörpers besteht, genügen \(\nu+1\) Basiselemente, wenn \(\nu\) den Relativgrad angibt (Math. Ann. 71, \S~4).} Da ferner auch, wenn \(\mathfrak J\) den Bereich aller Polynome von mehreren Unbestimmten bedeutet, in \(\mathfrak J\) jedes Ideal ein endliches ist,\srcfn{2)}{Nach dem Hilbertschen Theorem von der Modulbasis (Math. Ann. 36). Die hier der Konsequenz halber als Ideale bezeichneten Moduln aus Polynomen werden gewöhnlich als \glqq{}Formenmoduln\grqq{} oder einfach \glqq{}Moduln\grqq{} bezeichnet. Auch der Hilbertsche Satz, daß ein solcher Modul \(N\) ein endlicher ist, läßt sich auf den Linearformensatz zurückführen. Sei nämlich \(f\) ein in \(N\) enthaltenes Polynom \(n\)-ten Grades der \(\varrho+1\) Unbestimmten \(\xi_1\ldots\xi_\varrho,\eta\), das den Term \(\eta^n\) enthält (was durch lineare Transformation stets erreichbar), so sind alle Polynome aus \(N\) mod. \(f\) denjenigen kongruent, die sich in der Form: \(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\) darstellen lassen; also vermöge \(\eta^{n-i}=x_i\) einen Modul von Linearformen bilden, für den jedes Ideal im Bereich von \(\varrho\) Unbestimmten als endlich angenommen werden darf, da dies für \emph{eine} Unbestimmte der Fall ist.} so ergibt sich die Existenz des Fundamentalsystems auch für algebraische Funktionenkörper von mehreren Unbestimmten, das wieder aus mehr Größen bestehen wird, als der Grad angibt.

\par\medskip\textbf{\protect\HistoryTarget{14-3}3. Parallelismus und Verschiedenheiten in der Idealtheorie der algebraischen Zahlen und Funktionen.}
Der Beweis des Fundamentalsatzes der Idealtheorie, daß jedes Ideal sich eindeutig als Potenzprodukt von Primidealen darstellen läßt, läßt sich für algebraische Zahlen und Funktionen gemeinsam führen; allein auf Grund der Eigenschaft, daß für ganze rationale Zahlen bzw. Funktionen einer Unbestimmten jedes Ideal ein Hauptideal wird.\srcfn{3)}{Vgl. eine Bemerkung in der Einleitung von \srcspaced{Hurwitz}: Über die Theorie der Ideale (Gött. Nachr. 1894). Im Weberschen Lehrbuch der Algebra ist der Beweis im Anschluß an \srcspaced{Kronecker} vermöge Einführung der Funktionale für beide Körper parallellaufend erbracht. [Den Zusammenhang zwischen der Kroneckerschen Theorie und der Idealtheorie vermittelt der \glqq{}erweiterte Gaußsche Satz\grqq{}; \srcspaced{Hurwitz} a. a. O.]} Der Hauptpunkt des Beweises liegt in dem Nachweis, daß aus der Teilbarkeit eines Ideals \(\frc\) durch ein Ideal \(\fra\) (d. h. jedes Element von \(\frc\) ist in \(\fra\) enthalten) die Produktdarstellung: \(\frc=\fra\cdot\frb\) folgt.\srcfn{4)}{Besonders hervorgehoben bei \srcspaced{Dedekind} (Zahlentheorie); Supplement XI, Satz VII, \S~177; vgl. die Anmerkung S. 554. Der Satz benutzt die Tatsache, daß es sich um \emph{algebraische} Körper handelt; gilt nicht mehr für Ideale (Moduln) aus Polynomen, wo das kleinste gemeinsame Vielfache an Stelle des Produktes tritt.} Dieser Nachweis stützt sich bei \srcspaced{Hurwitz} auf den \glqq{}erweiterten Gaußschen Satz\grqq{}, der aussagt, daß eine ganze Größe \(\omega\), die in jedem \NFolio{14}{189}Koeffizienten des Produktes zweier Polynome \(\varphi\) und \(\psi\) aufgeht, auch in dem Produkt aller Koeffizienten von \(\varphi\) und \(\psi\) aufgeht, bei \srcspaced{Dedekind} auf einen diesem Satz äquivalenten Modulsatz.\srcfn{1)}{Zahlentheorie, Suppl. XI; Satz VI, \S~173. Auf die Äquivalenz der beiden Sätze weist \srcspaced{Dedekind} hin (Über die Begründung der Idealtheorie, Göttinger Nachr. 1895).}

Weitergehend läßt sich gemeinsam der Begriff des komplementären Moduls (\srcspaced{Hensel} Nr. 12) und daraus das Verzweigungsideal (Grundideal, Differente) \(\mathfrak z\) definieren (dessen Norm die Körperdiskriminante \(D\) wird); und es gilt der Fundamentalsatz, daß \emph{das Verzweigungsideal der größte gemeinsame Teiler aller Hauptideale \(F'(\delta)\) ist}; wo \(\delta\) alle ganzen Größen des Körpers durchläuft und \(F(\delta)=0\) jeweils die zugehörige irreduzible Gleichung bedeutet. Hieraus folgt, daß die \emph{Körperdiskriminante alle und nur solche rationale Primzahlen bzw. Linearfaktoren in \(z\) enthält, die durch das Quadrat eines Primideals teilbar sind}. Für \(F'(\delta)\) selbst ergibt sich die Darstellung: \(F'(\delta)=\frf\cdot\mathfrak z\), und durch Normbildung \(\Delta(\delta)=R^2\cdot D\);
dabei bedeutet \(\frf\) den Führer des aus \(\delta\) abgeleiteten Ringes, (Ordnung, Integritätsbereich), d. h. \(\frf\) besteht aus der Gesamtheit der (ganzen) Größen, die mit jeder ganzen Größe multipliziert durch den Modul \([1,\delta,\ldots\delta^{n-1}]\) teilbar sind. \(R^2=\operatorname{Norm}\frf\) stellt das Quadrat der Substitutionsdeterminante dar, die die Basis \(1,\delta\ldots\delta^{n-1}\) in eine Basis der ganzen Größen überführt.\srcfn{2)}{\srcspaced{Dedekind}, Über die Diskriminante endlicher Körper (Abhandl. der Gött. Ges. d. Wissensch. Bd. 29, 1882). Die dort für algebr. Zahlen gegebenen Definitionen lassen sich direkt auf algebr. Funktionen übertragen; auch die Beweise lassen sich fast genau übertragen. Die Beweisanordnung bei D.-W. ist davon verschieden; siehe unten. Für die angeführten Sätze vergleiche auch Zahlbericht, \S~31 und 32. (\(F'(\delta)\) wird dort als \glqq{}Differente\grqq{} der ganzen Zahl \(\delta\) bezeichnet.)}

\emph{Verschiedenheiten} in der weiteren Entwicklung werden durch spezielle Eigenschaften der Grundkörper bedingt. So führt die Tatsache, daß im Fall der algebraischen Zahlen die \emph{Elemente des Grundkörpers zugleich Exponenten} sind, dazu, daß das Verzweigungsideal durch eine höhere als die \((e-1)\)te Potenz eines Primideals \(\frp\) teilbar sein kann, das in \(p\) zur \(e\)-ten Potenz aufgeht (wenn nämlich \(e\) durch \(p\) teilbar ist); und führt dadurch auf die weiteren Begriffe des Trägheits- und Verzweigungskörpers\srcfn{3)}{Vgl. Zahlbericht, \S~39---45.}, die kein Analogon in der Theorie der algebraischen Funktionen besitzen. Vor allem aber fällt, wegen der \emph{Existenz der unendlich vielen Konstanten} im Grundkörper, bei den algebraischen Funktionen die Endlichkeit der Anzahl der Idealklassen fort und damit alle mit der Bestimmung der Klassenanzahl zusammenhängenden Fragestellungen. Indessen läßt sich in gewissem Sinne als transzendentes Analogon zum Klassenkörper der Bereich aller (transzendenten) Primformen\srcfn{1)}{\srcspaced{Klein}, Zur Theorie der Abelschen Funktionen (Ann. 36, 1890).} \NFolio{14}{190}ansehen; da hier jeder Punkt durch eine einzige Form, ein Hauptideal, erzeugt wird.

Auf der andern Seite führt die \emph{Existenz der unendlich vielen Konstanten} im Grundkörper \(K(z)\) bei den algebraischen Funktion\Sic{111} zu Sätzen und Fragestellungen, die kein Analogon bei den algebraischen Zahlen besitzen. Vorerst ergibt sich daraus eine gewisse Vereinfachung in der Beweisanordnung; so etwa in dem von D.-W. gegebenen Beweis der eindeutigen Zerlegbarkeit der Ideale in Primideale, wo sich der \glqq{}erweiterte Gaußsche Satz\grqq{} oder ein diesem äquivalenter Satz umgehen läßt durch Benutzung der Tatsache, daß jede Linearform \((z-c)\) unendlich viele Restklassen besitzt, nämlich alle Konstanten (während die Anzahl der Restklassen mod. einer Primzahl endlich ist).\srcfn{2)}{D.-W. \S~9. Vgl. die Anmerkungen S. 212 u. 213.}

Zu wirklich neuen Resultaten führt die weitere Tatsache, daß jedes Polynom mit ganzen rationalen Funktionen von \(z\) als Koeffizienten, mod.\((z-c)\) in Linearfaktoren zerfällt (was für ein ganzzahliges Polynom mod. \(p\) nicht statthat); eine Tatsache, die auch noch gilt, wenn statt aller Konstanten nur alle algebraischen Zahlen genommen werden.\srcfn{3)}{Daß in diesem Fall die ganze Theorie erhalten bleibt, bemerken D.-W. in der Einleitung.} Hieraus folgt nämlich, daß \emph{jedes Primideal ein Ideal ersten Grades ist}\srcfn{4)}{D.-W., \S~9, Nr. 7.}; und daraus weiter, daß die \emph{Körperdiskriminante \(D\) der Durchschnitt aller Diskriminanten \(\Delta(\delta)\)} wird, wo \(\delta\) alle ganzen Größen durchläuft\srcfn{5)}{D.-W., S. 224.}; beides im Gegensatz zu den algebraischen Zahlen. Hinterher ergibt sich daraus wieder, daß das Verzweigungsideal der Durchnitt\Sic{112} aller Hauptideale \(F'(\delta)\) wird.

Weitere Verschiedenheiten werden dadurch bedingt, daß für die algebraischen Zahlen der Grundkörper \(R\) der \emph{rationalen Zahlen} etwas \emph{absolut Ausgezeichnetes} ist, nämlich der im Körper enthaltene \emph{Primkörper}, (d. h. der aus der Einheit abgeleitete Körper); während der \emph{Grundkörper \(K(z)\)} etwas \emph{Relatives} ist. Es läßt sich jede nichtkonstante Funktion \(\xi\) als unabhängige \emph{Veränderliche} wählen; der Körper wird dann ein algebraischer Körper über \(K(\xi)\). Der Satz, daß jedes Primideal \(\frp\) ein Ideal ersten Grades ist, also jede Funktion mod. \(\frp\) einer Konstanten kongruent ist, verbunden mit der Möglichkeit, eine beliebige Funktion als unabhängige Veränderliche zu nehmen, führt zu dem wichtigsten, über die algebraischen Zahlen hinausgehenden Begriff, zu dem \emph{Punktbegriff} in rein arithmetischer Fassung. (Vgl. \srcspaced{Hensel} 10a.) \emph{Jeder Punkt ist dabei repräsentiert durch einen dem Funktionenkörper isomorphen Körper von Konstanten.}\srcfn{1)}{Zwei Körper heißen bekanntlich \glqq{}isomorph\grqq{}, wenn sie derart ein-eindeutig aufeinander bezogen werden können, daß auch Summe, Differenz, Produkt und Quotient sich entsprechen.} Die Gesamtheit der so definierten Punkte bildet die \glqq{}absolute Riemannsche Fläche\grqq{}. Diese Punktdefinition hängt nur vom Körper ab, nicht von einer speziellen Veränderlichen. Dagegen wird der Existenzbeweis unter Auszeichnung irgendeiner Funktion als unabhängigen Veränderlichen \(z\) geführt; ein Punkt \(P\) wird durch ein Primideal \(\frp\) \NFolio{14}{191}erzeugt, indem jeder Funktion ihr konstanter Rest modulo \(\frp\) zugeordnet wird; es verschwinden also insbesondere die durch \(\frp\) teilbaren Funktionen in \(P\) und umgekehrt. Durchläuft \(\frp\) alle Primideale in \(z\), so werden dadurch alle Punkte erhalten, in denen \(z\) endlich ist; die übrigen Punkte entstehen durch Einführung der unabhängigen Veränderlichen \(\zeta=\frac{1}{z}\) und entsprechen den Primidealen, die im Hauptideal \(\zeta\) aufgehen. Naturgemäß können auch die an den Punktbegriff anschließenden Begriffe kein Analogon bei den algebraischen Zahlen haben; wie der Begriff des Polygons, der Polygonklasse, der Dimension einer Polygonklasse usw.

Es sei noch bemerkt, daß die freie Wahl der unabhängigen Veränderlichen zu einer weiteren Deutung der Zerlegung: \(F'(\vartheta)=\frf\cdot\mathfrak z\) führt. Betrachtet man nämlich \(\vartheta\) als unabhängige Veränderliche, so ergibt sich entsprechend: \(\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra\), da ja der aus \(\vartheta\) abgeleitete Ring symmetrisch in bezug auf \(z\) und \(\vartheta\) definiert war; und es wird \(\frf\) der größte gemeinsame Teiler der beiden Hauptideale \(\frac{\p F}{\p z}\) und \(\frac{\p F}{\p\vartheta}\); \emph{der Führer \(\frf\) wird zugleich das \glqq{}Doppelpunktsideal\grqq{} in bezug auf \(\vartheta,z\).}\srcfn{2)}{D.-W. S. 263.}

\par\medskip\textbf{\protect\HistoryTarget{14-4}4. Zusammenhang der arithmetischen Begründung der Reihenentwicklung mit der Idealtheorie.} Bei \srcspaced{Hensel-Landsberg} tritt das transzendente Hilfsmittel der Reihenentwicklung und der der Funktionentheorie entnommene Punktbegriff an Stelle der Idealtheorie. Die neuerdings von \srcspaced{Hensel} gegebene arithmetische Begründung der Reihenentwicklung für algebraische Zahlen und Funktionen\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen (Math. Zeitschr. Bd. 2, 1918) und Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen (Math. Zeitschr. Bd. 4, 1919). Für eine ausführlichere Darlegung vgl. \srcspaced{Hensel} Nr. 44ff.} kann somit als ein Äquivalent der Idealtheorie angesehen werden. Tatsächlich kommt diese arithmetische Begründung darauf hinaus, für jedes Primideal zu einem solchen (transzendenten) Erweiterungskörper überzugehen, wo dies Primideal zu einem Hauptideal wird, also die gewöhnlichen Zerlegungssätze gelten; und zwar genügt es, diese Überlegung für alle in einer Primzahl \(p\) bzw. Linearfunktion \(z-a\) aufgehenden Primideale \NFolio{14}{192}durchzuführen.

Es handelt sich zuerst um die Einführung eines transzendenten Erweiterungskörpers, der gebildet ist durch alle Reihenentwicklungen nach ganzen Potenzen von \(z-a\) bzw. \(p\) (\(p\)-adischen Zahlen), mit jeweils höchstens endlich vielen negativen Potenzen. In diesem Körper zerfällt die den algebraischen Zahl- bzw. Funktionenkörper definierende irreduzible Gleichung in das Produkt von \(\varrho\) irreduziblen Faktoren, was der Zerlegung von \(p\) bzw. \(z-a\) in das Produkt der \(\varrho\) \glqq{}primären\grqq{} Ideale \(\mathfrak q_1,\ldots\mathfrak q_\varrho\) entspricht. Der weiteren Darstellung jedes primären Ideals als Potenz eines Primideals: \(\mathfrak q_i=\frp_i^{\,l_i}\), entspricht bei \srcspaced{Hensel} die Einführung eines weiteren, in bezug auf den transzendenten Erweiterungskörper algebraischen Körpers. Und zwar läßt sich dieser im Fall der algebraischen Funktionen durch eine reine Gleichung definieren; im Fall der algebraischen Zahlen allgemeiner durch eine algebraisch-auflösbare Gleichung. Die Vereinfachung bei den algebraischen Funktionen ist darauf zurückzuführen, daß hier keine Trägheits- und Verzweigungskörper (vgl. Nr. 3) auftreten.

Die bei diesen Untersuchungen auftretende \glqq{}abbrechende Reihe\grqq{} nach einem Primelement \(\pi\)\srcfn{1)}{Neue Begründung \(\ldots\), Formel (11).} (die noch keinen transzendenten Konvergenzbeweis verlangt)
\[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\]
wo \(c_0\ldots c_{\sigma-1}\) Konstante, \(v_\sigma\) ein ganzes Element des Körpers bedeuten, findet sich ganz entsprechend bei D.-W.\srcfn{2)}{D.-W., S. 231 und \S~15.} Hier wird sie aus der Idealtheorie abgeleitet und ergibt die Grundlage für die Definition der Ordnung des Verschwindens (bzw. Unendlichwerdens) einer Funktion in einem Punkt.

\par\medskip\textbf{\protect\HistoryTarget{14-5}5. Vergleich der arithmetischen Theorie der algebraischen Funktionen mit der geometrischen Theorie. Verschiedener Invarianzbegriff.} \glqq{}Invariant\grqq{} ist jeder \emph{allein durch den Körper charakterisierte} Begriff. Diese Invarianz wird in der arithmetischen Theorie im allgemeinen schon in der Definition gegeben, die in bezug auf \emph{alle} Elemente des Körpers, nicht in bezug auf irgendeine Basis oder ausgezeichnete Variable, ausgesprochen wird; ein Beispiel bietet der oben angegebene Punktbegriff. Dagegen geben\Sic{113} die übrigen Theorien von irgendeiner speziellen Variabeln oder Basis aus und zeigen nachträglich die Unabhängigkeit des Begriffes von dieser speziellen Wahl; die Invarianz wird hier eine \emph{Invarianz gegenüber birationaler Transformation.}

Es möge nämlich der Körper einerseits entstehen durch Adjunktion des algebraischen Elements \(s\) zu \(K(z)\), andererseits durch Adjunktion von \(\sigma\) zu \(K(\zeta)\), wobei \(f(z,s)=0\) bzw. \(F(\zeta,\sigma)=0\) jeweils die irreduzibeln \NFolio{14}{193}Gleichungen für \(s\) bzw. \(\sigma\) bedeuten; oder noch allgemeiner durch Adjunktion einer endlichen Anzahl von Elementen zu \(K(\eta)\), mit den zugehörigen irreduzibeln Gleichungen \(g(\eta,\tau_1)=0; g_2(\eta\tau_1\tau_2)=0\Sic{114}\ldots\).
Dann lassen sich nach Definition alle Elemente rational ausdrücken durch \(z\) und \(s\) sowohl wie durch \(\zeta\) und \(\sigma\) wie auch durch \(\eta,\tau_1,\tau_2\ldots\). Insbesondere sind also \(z\) und \(s\) rational durch \(\zeta\) und \(\sigma\) ausdrückbar und umgekehrt; ebenso \(z\) und \(s\) rational durch \(\eta,\tau_1,\tau_2\ldots\) und umgekehrt. Die ebene Kurve \(f(z,s)=0\) geht also durch \glqq{}birationale Transformation\grqq{} in die ebene Kurve \(F(\zeta,\sigma)=0\) über oder auch in die durch \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\ldots\) definierte Kurve im Raume der Variabeln \(\eta,\tau_1,\tau_2\ldots\). Die Invarianz zeigt sich also so, daß die für eine spezielle Kurve ausgesprochene Definition für alle durch birationale Transformation daraus hervorgehenden Kurven (im Raum von beliebig vielen Dimensionen) erhalten bleibt; für alle Kurven der \glqq{}Klasse\grqq{} nach \srcspaced{Riemann}. Als \glqq{}Punkt\grqq{} wird hier ein zusammengehöriges Wertsystem \(z=a,s=b\) definiert, so daß also \(f(a,b)=0\); dieser Punkt geht durch birationale Transformation im allgemeinen wieder in \emph{ein} zusammengehöriges Wertsystem \(\alpha,\beta\) von \(F(\zeta,\sigma)=0\) über, kann in besonderen Eällen\Sic{115}, wenn \(a,b\) ein \glqq{}singulärer\grqq{} Punkt war, mehreren \glqq{}Punkten\grqq{} auf \(F(\zeta,\sigma)=0\) entsprechen, und es lassen sich immer Kurven angeben, auf denen ein \glqq{}singulärer\grqq{} Punkt von \(f(z,s)=0\) einer endlichen Anzahl einfacher, getrennt oder benachbart liegender Punkte entspricht (Auflösung der Singularitäten).\srcfn{1)}{\hypertarget{de-noeth-p14-repeat-note}{}Vgl. etwa \srcspaced{Brill-Noether}, 6. Abschnitt. Genaueres über \glqq{}singuläre\grqq{} Punkte in der nächsten Nummer.} Ebenso geht eine Punktgruppe wieder in eine Punktgruppe über; und zwar ist die Anzahl ihrer Punkte invariant, sobald man einen singulären Punkt als so viel Punkte zählt, wie ihm einfache bei einer geeigneten Transformation entsprechen. Da sich jede Kurve birational in eine solche mit \glqq{}gewöhnlichen vielfachen\grqq{} Punkten transformieren läßt\hyperlink{de-noeth-p14-repeat-note}{\textsuperscript{1)}}, entwickelt die geometrische Theorie ihre Begriffe nur für solche speziellen Kurven und zeigt nachträglich die Invarianz gegenüber jeder birationalen Transformation, auch einer solchen, die zu den allgemeinsten singulären Punkten führt.

Insbesondere läßt sich als ausgezeichnete Kurve der \glqq{}Klasse\grqq{} --- den hyperelliptischen Fall ausgenommen --- die sogenannte \glqq{}Normalkurve der \(\varphi\)\grqq{} im Raum von \((p-1)\) Dimensionen einführen, die keine singulären Punkte besitzt; wo die \(\varphi\) die \glqq{}adjuugierten\Sic{116} Kurven \((n-3)\)-ter Ordnung\grqq{} für das homogen gemachte \(f(z,s)=0\) sind. Einer birationalen Transformation von \(f(z,s)=0\) in \(F(\zeta,\sigma)=0\) entspricht eine lineare \NFolio{14}{194}Transformation der \(\varphi\), so daß es sich hier um Invarianz im projektiven Sinn handelt. Die Darstellung aller Funkionen\Sic{117} des Körpers als rationale Funktionen der \(\varphi\) wird als \glqq{}invariante Darstellung\grqq{} in der geometrischen Theorie bezeichnet.\srcfn{1)}{Vgl. etwa \srcspaced{Brill-Noether}. 8. Abschnitt. Für algebraische Funktionen von mehr Veränderlichen ist die Frage, ob sich die Invarianz auf eine solche gegenüber linearer Transformation zurückführen läßt, nicht behandelt.}

Die \emph{lineare Schar} der \(\varphi\) oder auch der von ihnen ausgeschnittenen \glqq{}Spezialgruppen\grqq{} geht also bei jeder birationalen Transformation in sich über, ist somit allein durch den Körper charakterisiert. Sie entspricht der Differentialklasse in der arithmetischen Theorie, bei der sich die Invarianz wieder direkt in der Definition zeigt, die durch Eigenschaften in bezug auf \emph{jede} Funktion des Körpers als unabhängige Veränderliche, gegeben wird.

\par\medskip\textbf{\protect\HistoryTarget{14-6}6. Fortsetzung des Vergleichs. Singuläre Punkte.} Mit der verschiedenen Auffassung des Punktbegriffes hängt es zusammen, daß die \glqq{}singulären Punkte\grqq{} der Kurven, die in der algebraisch-geometrischen Theorie besondere Schwierigkeiten bereiten, in der Begründung der arithmetischen Theorie überhaupt nicht auftreten; und daß folglich auch die \glqq{}adjungierten Funktionen\grqq{} nicht zum Aufbau der arithmetischen Theorie erforderlich sind, wie dies in der geometrischen Theorie der Fall ist, sondern speziellen höheren Teilen der Theorie angehören. Andererseits treten in der Grundlegung der geometrischen Theorie die Verzweigungspunkte nicht auf; tatsächlich fallen diese auch bei der Darstellung der Integrale in der Aronholdschen Normalform (\srcspaced{Hensel} Nr. 27, Formel 80) heraus.

Die in 5. gegebene Definition des singulären Punktes läßt sich so fassen: \(f(z,s)=0\) (bzw. eine Kurve in einem höheren Raum) besitzt in \(z=a,s=b\) (bzw. \(z=a; s_i=b_i\)) \emph{einen singulären Punkt, wenn dies Wertesystem von mehr als einem Punkt der absoluten Riemannschen Fläche} (Punkt im arithmetischen Sinn) \emph{angenommen wird; oder in einem oder mehreren Punkten in höherer Ordnung angenommen wird.} Im letzteren Fall handelt es sich um einen Punkt des Verzweigungspolygons von \(z\) sowohl wie von \(s\); es entspricht das den \glqq{}aufeinanderfolgenden Punkten\grqq{} der geometrischen Theorie; der Punkt wird ein (höherer) Rückkehrpunkt von \(f(z,s)=0\) (bzw. der Kurve im höheren Raum).

Da sich jede beliebige Funktion \(\eta\) des Körpers nach Voraussetzung rational durch \(z\) und \(s\) darstellen läßt, entsteht wegen der Isomorphie jeder Punkt der absoluten Riemannschen Fläche, wo \(z=a,s=b\) wird, dadurch, daß jeder Funktion \(\eta\), dargestellt durch \(z\) und \(s\), ihr Wert für \(z=a,s=b\) zugeordnet wird. Damit der Punkt ein \emph{singulärer} ist, muß es also mindestens \emph{eine} \NFolio{14}{195}Funktion \(\eta\) geben, die für \(z=a,s=b\) mehrere Werte oder ein Wertsystem mehrmals annimmt. Und das kann wegen der rationalen Ausdrückbarkeit durch \(z\) und \(s\) nur dann der Fall sein, wenn in dieser Darstellung für \(z=a,s=b\) \emph{Zähler und Nenner gleichzeitig verschwinden.} Daraus folgt, daß die \emph{obige Definition identisch ist mit der üblichen, daß \(f\), \(\frac{\p f}{\p z}\) und \(\frac{\p f}{\p s}\) für \(z=a,s=b\) verschwinden. Denn} in diesem Fall ist \(\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}\) eine Funktion der angegebenen Art, die für \(z=a,s=b\) mehrwertig ist, während im entgegengesetzten Fall jede Funktion, auch wenn sie \(0/0\) wird, nur einen Wert annimmt.

Bei dem arithmetischen Punktbegriff kann der singuläre Punkt nicht auftreten, da zwei Punkte als verschieden gelten, sobald nur \emph{einer} Funktion verschiedene Wertsysteme zugeordnet sind. Aber auch bei der zur Begründung des arithmetischen Punktbegriffs dienenden Idealtheorie tritt der Begriff des singulären Punktes nicht auf dadurch, daß immer zugleich die \emph{Gesamtheit} aller ganzen Größen des Körpers betrachtet wird. Alle im Endlichen gelegenen singulären Punkte von \(F(z,\delta)=0\), wo \(\delta\) algebraisch-ganz in bezug auf \(z\) ist, werden nämlich (nach der zweiten Definition und Nr. 3 Schluß) durch das \glqq{}Doppelpunktsideal\grqq{} \(\frf\) erzeugt. Da nun nach dem Fundamentalsatz das Verzweigungsideal \(\mathfrak z\) größter gemeinsamer Teiler aller Hauptideale \(F'(\delta)\) ist, so läßt sich zu jedem Primideal \(\frp\) ein \(\delta\) angeben, daß das zugehörige \(\frf\) nicht durch \(\frp\) teilbar, und folglich, --- da \(\frf\) größter gemeinsamer Teiler von \(F'(\delta)\) und \(F'(z)\) --- mindestens eines der beiden Hauptideale \(F'(\delta)\) und \(F'(z)\) nicht durch \(\frp\) teilbar ist. Es gibt also \emph{kein Wertsystem, für das gleichzeitig alle \(F'(\delta)\) und \(F'(z)\) verschwinden}, und folglich wird das Wertsystem \(z=a,\delta_i=b_i\) nur in \emph{einem} Punkt der absoluten Riemannschen Fläche angenommen; die \emph{Gesamtheit der ganzen algebraischen Funktionen des Körpers} (die man als Kurve im Raum von unendlich vielen Dimensionen deuten kann) \emph{besitzt keinen singulären Punkt im Endlichen}; nur endliche Werte kommen aber bei der Idealtheorie in Betracht.

Aber auch die Basisfunktionen \(\omega_1\ldots\omega_n\) aller ganzen Größen besitzen keine singulären Punkte im Endlichen. Nach dem Obigen ist nämlich durch ein allen \emph{ganzen} Funktionen isomorph zugeordnetes Konstantensystem schon jeder Punkt im arithmetischen Sinn \emph{eindeutig} bestimmt. Besitzt somit eine durch irgendwelche \emph{ganze} Funktionen \(s_i\) definierte \glqq{}Raumkurve\grqq{} für \(s_i=\alpha_i\) einen singulären Punkt im Endlichen, so muß es mindestens \emph{eine ganze} Funktion \(\eta\) geben, die für \(s_i=\alpha_i\) mehrere Wertsysteme annimmt. Bedeutet nun \(\omega_1\ldots\omega_n\) eine Basis aller ganzen Größen, so entspricht wegen \(\delta=a_1\omega_1\ldots+a_n\omega_n\) mit \emph{ganzen} rationalen \(a_i\), jedem Wertsystem der \(\omega\) nur \emph{ein} \NFolio{14}{196}Wertsystem der \(\delta\); folglich kann die durch \(\omega_1\ldots\omega_n\) definierte Raumkurve keinen singulären Punkt im Endlichen besitzen; und \emph{jeder Punkt der absoluten Riemannschen Fläche}, in dem \(z\) endlich ist, ist schon \emph{eindeutig definiert durch ein den \(\omega\) isomorph zugeordnetes Konstantensystem. Die Basisfunktionen sind gerade die Funktionen \(\eta\), die für \(s_i=\alpha_i\) mehrwertig werden.} Durch die Einführung der Basis der ganzen Größen, etwa an Stelle einer Basis \(1,\delta\ldots\delta^{n-1}\), wird also die Schwierigkeit der singulären Punkte umgangen.

In der geometrischen Theorie wird die Aufgabe, alle Punkte der absoluten Riemannschen Fläche eindeutig zu erzeugen --- allgemeiner alle Funktionen zu bilden, die in gegebenen Punkten unendlich werden --- vermöge der adjungierten Formen und ihrer Quotienten, geleistet. Eine Form \(\psi\) heißt dabei adjungiert, wenn \(\psi=0\) in jedem \(i\)-fachen Punkt der Grundkurve \(f(z,s)=0\) mindestens einen \((i-1)\)fachen Punkt besitzt; ein höherer singulärer Punkt ist dabei erst in gewöhnliche vielfache Punkte aufzulösen. Daß für \emph{die allgemeinste Funktion \(\eta=\frac{\psi}{\chi}\) in einem singulären Punkt von \(f(z,s)=0\) Zähler und Nenner überhaupt verschwinden müssen}, wurde oben gezeigt; daß sie adjungiert sein müssen, zeigt die Betrachtung der überall endlichen Differentiale. Daß umgekehrt die Bedingungen des Adjungiertseins zur Bildung der allgemeinsten Funktion auch hinreichend ist, zeigt der \glqq{}Restsatz\grqq{}, auf den noch näher eingegangen werden wird. Die adjungierten Funktionen vertreten also die Stelle der Basisfunktionen der arithmetischen Theorie.

Arithmetisch entspricht einer \emph{adjungierten Form} der Zähler einer durch das \emph{\glqq{}Doppelpunktsideal\grqq{} \(\frf\) teilbaren Funktion} des Körpers, sobald man die singulären Punkte --- was durch Transformation immer erreichbar --- alle im Endlichen gelegen annimmt. Daraus zeigt sich formal die \emph{Darstellung der Basisgrößen \(\omega_1\ldots\omega_n\) als Quotienten adjungierter Formen}, und daraus der \emph{Zusammenhang der verschiedenen Darstellungsweisen} wie folgt:

Bedeutet \(R(z)\) die Substitutionsdeterminante einer Basis \(1,\delta\ldots\delta^{n-1}\) in eine Basis \(\omega_1\ldots\omega_n\), so drückt sich umgekehrt jedes \(\omega\) als Quotient einer ganzen Funktion von \(z\) und \(\delta\) durch \(R(z)\) aus; \(\omega_i=\frac{G_i(z,\delta)}{R(z)}\). Da also \(R(z)\omega_i\) dem aus \(\delta\) abgeleiteten Ringe angehört, so ist nach der Definition des Führers \(R(z)\) durch \(\frf\) teilbar [aus \((R(z))^2=\operatorname{Norm}\frf\) folgt diese Teilbarkeit nur für \((R(z))^2\)]. Da nun \(\omega_i\) als ganze Funktion für alle endlichen \(z\) endlich bleibt, muß auch die Zählerfunktion \(G_i(z,\delta)\) durch \(\frf\) teilbar sein; \emph{Zähler und Nenner aller \(\omega_i\) sind also adjungiert.} \NFolio{14}{197}Aus dieser Darstellung der \(\omega\) folgt aber die Darstellung aller Funktionen des Körpers durch Quotienten adjungierter.

Nach dem Vorangehenden läßt sich die \emph{geometrische Theorie} charakterisieren als die \emph{Theorie des aus einer Größe \(\delta\) abgeleiteten Ringes} (Ordnung), im Gegensatz zu der \emph{alle} ganzen Größen gleichzeitig betrachtenden arithmetischen Theorie. So ist es klar, daß der Führer des Ringes --- die singulären Punkte --- eine entscheidende Rolle spielt. Es lassen sich noch weitere Analogien zwischen der arithmetischen Theorie der Ringe (Ordnungen) und der geometrischen Theorie angeben. So zählt die geometrische Theorie die bei dem Schnitt mit adjungierten Kurven in die singulären Punkte fallenden Schnittpunkte nirgends mit, sondern betrachtet nur die davon verschiedenen Punktgruppen. Dem entspricht, daß \srcspaced{Dedekind}\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers. (Festschrift Braunschweig 1877); \S~3---5. (Die in diesen Paragraphen für algebraische Zahlen ausgesprochenen Sätze gelten wörtlich für algebraische Funktionen einer Veränderlichen.)} nur solche Ringideale betrachtet, die zu dem Führerideal \(\frf\) teilerfremd sind, und für diesen Bereich von Idealen alle Teilbarkeitsgesetze, einschließlich der eindeutigen Zerlegbarkeit in Primideale, aufstellt.

Auch der der geometrischen Theorie zugrunde liegende \glqq{}Fundamentalsatz der algebraischen Funktionen\grqq{}\srcfn{2)}{M. \srcspaced{Noether}, Über einen Satz aus der Theorie der algebraischen Funktionen. Math. Ann. Bd. 6 (1873).}, oder wenigstens eine unmittelbare Folge davon, findet in gewissem Sinn ein Analogon in der arithmetischen Theorie der Ringe. Dieser Satz gibt die Bedingungen an für eine Darstellbarkeit:
\[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\]
wo alle auftretenden Größen ganz rational in \(s,z\) sind (allgemeiner ganz und homogen in \(x_1x_2x_3\)). Aus diesen Bedingungen folgt\srcfn{3)}{\srcspaced{Brill-Noether}, Nr. 55.}, daß vermöge \(f(z,s)=0\) der Quotient \(\frac{\psi}{\varphi}\) stets dann gleich einer ganzen rationalen Funktion \(B(z,s)\) wird, wenn er zu \(f\) adjungiert ist. Dem entspricht der Satz aus Nr. 3, der all diesen Vergleichen zugrunde liegt, daß der Führer \(\frf\) eines aus \(\delta\) abgeleiteten Ringes gleich dem Doppelpunktsideal von \(f(z,\delta)=0\) ist. Denn nach der Definition des Führers gehört jede durch \(\frf\) teilbare algebraische ganze Größe dem Ring an, ist also ganz und rational durch \(z\) und \(\delta\) darstellbar; während der erwähnte Satz aussagt daß eine solche Größe eine adjungierte Funktion ist.\srcfn{4)}{Es ist hier im Anschluß an \srcspaced{Dedekind} stets die Voraussetzung gemacht daß \(\delta\) eine \emph{ganze} algebraische Größe (was durch Transformation stets erreichbar). Den der Geometrie genauer entsprechenden Fall \(f(z,s)=0\), wo \(s\) auch algebraisch gebrochen von \(z\) abhängen kann, behandeln \srcspaced{Hensel-Landsberg}; vgl. \srcspaced{Hensel} Nr. 26 u 29.}

\par\medskip\textbf{\protect\HistoryTarget{14-7}7. Vergleich zwischen Restsatz und Sätzen der Idealtheorie.} Die eben erwähnte Folgerung des \glqq{}Fundamentalsatzes der algebraischen Funktionen\grqq{} führt in der geometrischen Theorie direkt zum \glqq{}Restsatz\grqq{}, \NFolio{14}{198}und damit zu der Grundlage, auf der die ganze geometrische Theorie sich aufbaut. In gewisser Hinsicht hat aber der Restsatz wieder elementareren Charakter als die übrigen Grundlagen, insofern als er sich arithmetisch als direkte Folgerung der eindeutigen Zerlegbarkeit der Ideale in Primideale oder vielmehr der diesem Zerlegungssatz zugrunde liegenden Tatsachen, aussprechen läßt, also nicht auf der höheren Theorie der Ringe beruht. Zu dieser arithmetischen Fassung wird man so geführt:

Die Grundkurve \(f(z,\delta)=0\) sei so angenommen --- was durch lineargebrochene Transformation der Variabeln stets erreichbar --- daß die singulären Punkte sowohl wie die endlich vielen, in Betracht kommen-\Sic{118} Punktgruppen im Endlichen gelegen sind; und daß ferner \(\delta\) algebraisch-ganz von \(z\) abhängt, was durch eine nachträgliche, in den Variabeln ganze lineare Transformation, stets erreichbar ist. Dann entspricht einem Primideal \(\frp\), das einen Punkt \(P\) der absoluten Riemannschen Fläche erzeugt, wo \(z=a,\delta=b\) wird, der Punkt \(z=a,\delta=b\) von \(f(z,\delta)=0\); allgemeiner erzeugt ein Ideal \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) die Punktgruppe, die aus den Punkten \(z=a_i,\delta=b_i\) in der entsprechenden Vielfachheit besteht; und alle im Endlichen gelegenen Punkte von \(f(z,\delta)=0\) werden so erzeugt. Da in einem Punkt \(P\) alle durch \(\frp\) teilbaren Funktionen \(g_1,g_2\ldots\) verschwinden, und da umgekehrt diese Gesamtheit von Funktionen \(g\) das Ideal \(\frp\) erzeugt, so wird der entsprechende Punkt auf \(f\) der Schnitt von \(g_1(z,\delta)=0,\ g_2(z,\delta)=0\ldots\) mit \(f=0\); das gleiche gilt für die einem Ideal \(\fra\) entsprechende Punktgruppe; und zwar genügen nach dem Satz, daß jedes Ideal größter gemeinsamer Teiler von zwei Hauptidealen ist, stets zwei solcher Kurven zum Ausschneiden einer Punktgruppe. Insbesondere wird die einem Hauptideal entsprechende Punktgruppe durch \emph{eine} Kurve \(g(z,\delta)=0\) ausgeschnitten und umgekehrt; das Hauptideal entspricht dem vollständigen Schnitt.

Zwei Punktgruppen \(A\) und \(B\) werden in der geometrischen Theorie \emph{korresidual} genannt, wenn sie sich mit derselben Punktgruppe \(R\) zu einem vollen Schnitt ergänzen. Werden diese Punktgruppen bzw. durch die Ideale \(\fra,\frb,\frr\) erzeugt, so besteht also zwischen diesen Idealen die Beziehung: \(\fra\cdot\frr=(\alpha),\ \frb\cdot\frr=(\beta)\), die zeigt, daß die Ideale \(\fra\) und \(\frb\) \emph{äquivalent} sind. Umgekehrt folgt aus der Äquivalenz zweier Ideale: \(\fra=\eta\frb\), stets diese Beziehung auf Grund des Satzes, daß jedes Ideal sich durch \NFolio{14}{199}Multiplikation mit einem andern in ein Hauptideal verwandeln läßt\srcfn{1)}{Vgl. \srcspaced{Dedekind}, Zahlentheorie \S~181; ist nämlich \(\frr\) so gewählt, daß \(\fra\frr\) gleich einem Hauptideal \((\alpha)\) wird, so kommt \(\frb\frr=\eta\Sic{119}\cdot(\alpha)\); und da \(\frb\frr\) nur ganze Größen enthält, gilt dies auch für \(\eta\Sic{120}\cdot(\alpha)\), das also auch ein Hauptideal \((\beta)\) wird.}; \emph{äquivalente Ideale und korresiduale Punktgruppen sind also identische Begriffe.}

Der \emph{Restsatz} sagt nun aus: \emph{Sind \(A\) und \(B\) korresidual, so lassen sie sich durch adjungierte Kurven mit gleichem Rest (außerhalb der singulären Punkte) ausschneiden.} Da die Null- und Unendlichkeitspunkte einer Funktion immer korresidual sind, ist damit zugleich bewiesen, daß die allgemeinsten Funktionen des Körpers als Quotienten adjungierter Formen darstellbar sind. In der Sprache der Idealtheorie kommt der Restsatz einfach daraus\Sic{121} hinaus, daß neben \(\fra\) und \(\frb\) auch \(\fra\frf\) und \(\frb\frf\) äquivalent sind; wo \(\frf\) das Doppelpunktsideal bedeutet. Denn dann existiert nach dem obigen stets ein Ideal \(\frm\), so daß \(\fra\frf\frm=(\alpha),\ \frb\frf\frm=(\beta)\) Hauptideale werden; \(\alpha=0\) und \(\beta=0\) sind die adjungierten Kurven, die die Punktgruppen \(A\) und \(B\) bzw. deren von den singulären Punkten verschiedenen Teilgruppen \(A'\) und \(B'\) ausschneiden.\srcfn{2)}{Ist \(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\), wo \(\fra_1,\frb_1,\frf_1\) teilerfremd; so werden schon \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\) Haupideale\Sic{122}; wo \(\mathfrak n\) zu \(\frf\) teilerfremd. Denn jedes Ideal läßt sich in ein Hauptideal verwandeln durch Multiplikation mit einem Ideal, das zu einem gegebenen teilerfremd ist (D.-W. S. 214; oder Zahlentheorie, \S~178, Satz XI.)} Der Beweis des Restsatzes liegt also arithmetisch in der Möglichkeit, den Primidealen Punkte zuzuordnen, und in dem Nachweis, daß äquivalente Ideale sich durch Multiplikation mit ein und demselben Ideal in ein Hauptideal verwandeln lassen.

Korresiduale Punktgruppen brauchen nicht aus der gleichen Anzahl von Punkten zu bestehen; ebenso wie äquivalente Ideale nicht gleichen Grades zu sein brauchen. So sind etwa alle Hauptideale äquivalent, alle durch vollen Schnitt erzeugten Punktgruppen korresidual. Dieser Unterschied gegenüber äquivalenten Polygonen (Divisoren)\srcfn{3)}{Ein Polygon \(A\) besteht aus endlich vielen Punkten der absoluten Riemannschen Fläche; zwei Polygone \(A\) und \(B\) heißen äquivalent, wenn sie die Null- und Unendlichkeitspunkte einer Funktion \(\eta\) sind; \(\eta\) läßt dann die Darstellung durch Polygonquotienten \(\eta=\frac{A}{B}\) zu. (D.-W. \S~17 u. 18.)} erklärt sich daraus, daß diejenigen Punkte, in denen \(z\) unendlich wird, nicht durch Primideale in \(z\) erzeugt werden. In der Darstellung einer Funktion als Idealbruch; \(\eta=\frac{\fra}{\frb}\), die die Äquivalenz von \(\fra\) und \(\frb\) aussagt, treten also die Null- oder Unendlichkeitsstellen von \(\eta\), wo \(z\) unendlich wird, nicht in Erscheinung. So wird etwa das Hauptideal \((\alpha)\) \NFolio{14}{200}das Produkt der Primideale, die den \emph{Nullstellen} der ganzen Funktion \(\alpha\) entsprechen; die Unendlichkeitsstellen von \(\alpha\) treten nicht auf, da \(\alpha\) nur in Punkten unendlich wird, wo \(z\) unendlich wird. Insofern ist die Idealtheorie das genaue Analogon zur \emph{Formentheorie} in der geometrischen Theorie, bei der es auch nur Nullstellen und keine Unendlichkeitsstellen gibt.

Der Übergang von den Formen zu den Funktionen geschieht im geometrischen durch Quotientenbildung von Formen gleicher Ordnung; dem entspricht im arithmetischen der Übergang von den Idealklassen zu den invarient\Sic{123} definierten Polygon-(Divisoren)-Klassen. Denn da hier keine Veränderliche mehr ausgezeichnet ist, gibt die Darstellung einer Funktion durch Polygonquotienten \emph{alle} Null- und Unendlichkeitsstellen an. Das Verhältnis von Idealklasse (Klasse korresidualer Punktgruppen) zur Polygonklasse ist das folgende: Sind \(\mA\) und \(\mB\) die durch die Ideale \(\fra\) und \(\frb\) erzeugten Polygone; \(\mN\) das Polygon der Punkte, wo \(z\) unendlich wird (das Nennerpolygon von \(z\) und der ganzen Funktionen von \(z\)), so folgt aus der Äquivalenz von \(\fra\) und \(\frb\) die von \(\mA\) und \(\mB\) dann und nur dann, wenn \(\fra\) und \(\frb\) gleichen Grades sind; allgemein folgt daraus nur die Äquivalenz von \(\mA\mN^\varrho\) mit \(\mB\mN^\sigma\) \((\varrho\ne\sigma)\). Die Einteilung der Ideale (bzw. der korresidualen Punktgruppen) in Klassen ist also eine Zusammenfassung von unendlich vielen Polygonklassen zu einer Klasse, läßt sich auch auffassen als eine Einteilung der Polygone in Klassen modulo einer Potenz von \(\mN\).\srcfn{1)}{\srcspaced{Hensel-Landsberg}, 25. Vorlesung, S. 438. --- Stellt man die beiden Variabeln \(z\) und \(s\) durch Polygonquotienten dar, so läßt sich das auffassen als binäres Homogenisieren jeder dieser Variabeln; wählt man insbesondere \(z\) und \(s\) so, daß sie dasselbe Nennerpolygon besitzen, so entsteht das in der Geometrie übliche ternäre Homogenisieren.}

Der Restsatz für den Fall korresidualer Punktgruppen, die aus verschieden vielen Punkten bestehen, tritt nur in rein geometrischen Fragen auf. Bei der Anwendung auf die algebraischen Funktionen tritt tatsächlich nur der den Polygonklassen entsprechende Fall von korresidualen Punkten gleicher Anzahl auf. Die durch eine Punktgruppe erzeugte \glqq{}lineare Vollschar\grqq{}, d. h. die Gesamtheit der dieser Punktgruppe korresidualen Punktgruppen von gleicher Anzahl von Punkten, entspricht genau der durch das entsprechende Polygon erzeugten Polygonklasse; auch die Begriffe \glqq{}Summe zweier Vollscharen\grqq{} und \glqq{}Produkt zweier Polygonklassen\grqq{} decken sich. Daß eine solche Vollschar nur endlich viele linear-unabhängige Punktgruppen enthält, ist eine direkte Folge des Restsatzes, der die Dimension der Schar (die Anzahl der linear-unabhängigen Punktgruppen) auf die Dimension aller adjungierten \NFolio{14}{201}Kurven einer beliebigen, aber festen Ordnung, die durch die Restgruppe gehen, zurückführt. Um zu der wirklichen Bestimmung dieser Dimension, dem Riemann-Rochschen Satz, zu gelangen, folgert die geometrische Theorie aus dem Restsatz erst den \glqq{}Reduktionssatz\grqq{} (Satz über die festen Punkte)\srcfn{1)}{\srcspaced{Brill-Noether}, Nr. 58.}; und daraus den Riemann-Rochschen Satz.

Ganz entsprechend zeigt die arithmetische Theorie, daß jede Klasse von Polygonen von endlicher Dimension ist, und bestimmt deren Dimension durch eine spezielle Basis der ganzen Größen, eine normale Basis, die vermöge des komplementären Moduls definiert ist; erhält so den Riemann-Rochschen Satz als Folgerung des Zusammenhangs des komplementären Moduls mit dem Verzweigungspolygon. Dabei tritt in der Darstellung von D.-W. auch der Reduktionssatz auf\srcfn{2)}{D.-W., \S~30, Nr. 2.}, allerdings nicht als Grundlage wie in der geometrischen Theorie. Infolge des in Nr. 6 erwähnten Entsprechens von Basis und adjungierten Funktionen läßt sich also auch hier ein gewisses Entsprechen der Hilfsmittel bei den Theorien konstatieren. Zusammenfassend läßt sich sagen, daß die Begriffsbildungen in den beiden Theorien sich im wesentlichen decken, wenn sie auch, abgesehen von der Formulierung, in der Anordnung abweichen. Entstanden sind die beiden Theorien unabhängig voneinander, die geometrische um ein Jahrzehnt früher. Es sei noch bemerkt, daß der Riemann-Rochsche Satz ursprünglich, bei \srcspaced{Riemann} und \srcspaced{Roch} und auch bei \srcspaced{Weierstraß}, als Rangsatz auftritt; es handelt sich um den Rang der Matrix \((\varphi_i(x_\varkappa))\), wo die \(\varphi\) die \(p\) adjungierten Kurven \(n-3\)ter Ordnung durchlaufen; die \(x\) die Punkte der Restgruppe.

\par\medskip\textbf{\protect\HistoryTarget{14-8}8. Transzendente Fragen bei algebraischen Funktionen und algebraischen Zahlen.} Auf Analogien zwischen transzendenten Fragestellungen bei algebraischen Funktionen und algebraischen Zahlen hat besonders \srcspaced{Hilbert} hingewiesen\srcfn{3)}{Mathematische Probleme, Problem 12. (Göttinger Nachrichten 1900).}; es handelt sich wesentlich um Existenzfragen. So entspricht der Riemannschen Fragestellung nach der Existenz einer algebraischen Funktion bei gegebener Riemannschen Fläche (also auch bei gegebenen Verzweigungspunkten) die Frage nach der Existenz algebraischer Zahlkörper mit vorgeschriebener Gruppe und Diskriminante.\srcfn{4)}{Die dadurch nahegelegte Behandlung der algebraischen Funktionen von der Gruppe aus hat R. \srcspaced{König} als Spezialfall von allgemeineren Fragestellungen durchgeführt; vgl. besonders: Riemannsche Funktionen- und Differentialsysteme in der Ebene (J. f. M. Bd. 148) und Math. Ann. 78, 79. An Stelle des algebraischen Körpers tritt bei \srcspaced{König} ein spezieller endlicher Modul in bezug auf \(K(z)\); es besteht nur \glqq{}Klasseneigenschaft\grqq{}.} Während aber im Fall der algebraischen Funktionen der Existenzbeweis sich allgemein führen läßt, ist er im Bereich der algebraischen Zahlkörper nur für spezielle Grundkörper (rationale \NFolio{14}{202}Zahlen, quadratische Zahlkörper) und nur für Abelsche Gruppen gelungen.\srcfn{1)}{Nur der einfache Fall der bei den Gleichungen dritten und vierten Grades auftretenden Gruppen und einiger ganz spezieller Gruppen bei Gleichungen 8. Grades läßt sich für beliebige Grundkörper erledigen: G. \srcspaced{Bucht}, Über einige algebraische Körper 8. Grades (Arkiv f. Math., Astron. och Physik, Bd. 6. Nr. 30.) Vgl. auch E. \srcspaced{Noether}, Gleichungen mit vorgeschriebener Gruppe und die dort zitierte Diss. \srcspaced{Seidelmann}. (Math. Ann. 78).} Es handelt sich um den Kroneckerschen Satz, daß jeder Abelsche Zahlkörper im Bereich der rationalen Zahlen sich aus Körpern von Einheitswurzeln zusammensetzen läßt, und um die entsprechenden Sätze von \srcspaced{Fuëter}\srcfn{2)}{Math. Ann. 75.} und \srcspaced{Hecke}\srcfn{3)}{Math. Ann. 76.} für relativ Abelsche Zahlkörper. Die gesuchten Zahlkörper werden also durch ein transzendentes Mittel, Exponentialfunktion, Modulfunktionen, wirklich geliefert; im Gegensatz zu dem reinen Existenzbeweis bei den algebraischen Funktionen.

Dem Existenzbeweis der algebraischen Funktionen geht die Existenz der überall endlichen Integrale voraus. Ein Analogon dazu ist die Existenz der in bezug auf eine Primzahl \(l\) definierten \glqq{}singulären Primärzahlen\grqq{} eines algebraischen Zahlkörpers, deren \(l\)-te Wurzeln relativ unverzweigt sind und die ersten Bausteine zum Klassenkörper liefern.\srcfn{4)}{\srcspaced{Furtwängler}, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. Math. Ann. 67 und 72.} Dieser Existenzbeweis wird mit wesentlicher Hilfe des Satzes geführt, daß es im Zahlkörper stets Primideale mit vorgeschriebenen Restcharakteren gibt; dieser Satz kann also als Analogon zum Randwertproblem gelten, auf dem die Existenz der überall endlichen Integrale beruht.

Die überall endlichen Integrale liefern ein transzendentes Kriterium zur Bestimmung, ob zwei Polygone derselben Klasse angehören (zwei Punktgruppen von gleicher Anzahl korresidual sind), und zwar durch das Abelsche Theorem, das aussagt, daß die Integrale erster Gattung, erstreckt über \glqq{}korresiduale Wege\grqq{}, verschwinden; oder das entsprechende Differentialtheorem mit seiner Umkehrung.\srcfn{5)}{Vgl. etwa die Fassung bei M. \srcspaced{Noether} (Ann. 37). Da der Restsatz historisch aus dem Abelschen Theorem erwachsen ist, spricht die geometrische Theorie von der \glqq{}Summe\grqq{} von Punktgruppen und linearen Scharen, in Anlehnung an die Integralsummen; im Gegensatz zu dem \glqq{}Produkt\grqq{} der Klassen in der arithmetischen Theorie.}

Als Analogon des Abelschen Theorems für algebraische Zahlkörper hat das \glqq{}Reziprozitätsgesetz für \(l\)-te Potenzreste\grqq{} zu gelten, das für den Körper selbst oder wenigstens für einen geeigneten Oberkörper ein \NFolio{14}{203}Kriterium gibt, daß zwei Ideale zu derselben Klasse gehören. Sein Inhalt läßt sich auch so fassen, daß in diesem Oberkörper die singulären Primärzahlen in bezug auf alle Ideale derselben Klasse denselben Restcharakter haben. Diese letztere Tatsache gilt auch im Körper selbst, deckt sich aber dort nicht mit dem Reziprozitätsgesetz.\srcfn{1)}{\srcspaced{Furtwängler}, a. a. O. Annalen 67, (vgl. die Einleitung).}

Schließlich liefert die Henselsche Theorie der \(p\)-adischen Zahlen das Analogon zur Potenzreihenentwicklung der algebraischen Funktionen, wofür auf den Henselschen Bericht verwiesen sei.

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\PaperStart{15}{1919}{Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen}\NFolio{15}{138}
\setcounter{footnote}{0}
\Example{5}
\begin{center}
{\Large\bfseries Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen.\par}
\vspace{1em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1919, S. 138--156
\end{center}

\vspace{6em}
\begin{center}
Von\par
\vspace{0.5em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Vorgelegt von F. Klein in der Sitzung vom 27. März 1919.
\end{center}

\makeatletter\tagsleft@true\makeatother

Im folgenden wird, als Erweiterung des bekannten Endlichkeitssatzes, der Satz bewiesen:
\srcspaced{Alle ganzen ganzzahligen Invarianten eines binären Grundformensystems sind ganze rationale, ganzzahlige Funktionen einer endlichen Anzahl unter ihnen.}
Dabei ist wie üblich, unter \glqq Invariante\grqq{} immer eine ganze rationale Invariante einer Grundform oder eines Grundformensystems zu verstehen, und zwar eine Invariante gegenüber der durch die Gruppe \emph{aller} linearen Transformationen induzierten Koeffiziententransformation.

Der Beweis beruht auf einer Ganzzahligkeits-Verschärfung des Mertens-Hilbertschen Endlichkeitsbeweises\srcfn{1)}{F. Mertens, Wiener Sitzungsberichte Jan. 1889; D. Hilbert, \emph{Math. Ann.} Bd. 33 (1889) [datiert März 1888]. Die beiden, unabhängig von einander im Anschluß an Mertens, Crelle Bd. 100 entstandenen Beweise stimmen inhaltlich überein.}.
Dieser Endlichkeitsbeweis läßt sich so charakterisieren: Man zerlegt die Grundformen in ihre Linearfaktoren --- präziser ausgedrückt: man ordnet jeder Grundform ein Produkt von Linearformen zu ---, wodurch jede Invariante \(I\) in eine Invariante dieser Linearformen, also in eine Funktion der homogen gemachten Wurzeln übergeht. Diese Funktion hat drei Bedingungen zu genügen: 1) Der Bedingung der Invarianz, 2) Gewichtsbedingungen, 3) Symmetriebedingungen. Die Bedingungen 2) und 3) sind notwendig, damit \(I\) ganz und rational in den Koeffizienten der Grundformen wird. Der Bedingung 1) \NFolio{15}{139}wird dadurch genügt, daß \(I\) als ganze rationale Funktion der Determinanten der Linearformen dargestellt wird; der Bedingung 2) dadurch, daß statt der einzelnen Determinanten gewisse ihrer Potenzprodukte als neue Argumente genommmen\Sic{124} werden. Die Bedingung 3) sagt jetzt einfach aus, daß \(I\) eine ganze rationale, symmetrische Funktion von \emph{Größenreihen} wird, und daß umgekehrt jede solche symmetrische Fumktion\Sic{125} von Größenreihen eine Invariante der Grundformen wird. \srcspaced{Die symmetrischen Elementarfunktionen dieser Größenreihen ergeben also das vollständige System.}

Betrachtet man nun nur \emph{ganzzahlige} Invarianten, so läßt sich der Bedingung 1) ebenso wie oben genügen, sobald für Invarianten von Linearformen der schärfere Satz bewiesen ist, daß \srcspaced{alle ganzzahligen Invarianten binärer Linearformen ganze ganzzahlige Funktionen der Determinanten dieser Linearformen sind}. Daß dies tatsächlich zutrifft, zeige ich in \S~3, und zwar in der Fassung, daß die Gesamtheit aller modulo irgend einer Primzahl zwischen diesen Determinanten bestehenden Relationen übereinstimmt mit der Gesamtheit aller identischen Relationen; daß also der diesen Relationen entsprechende Modul ein Primmodul modulo jeder Primzahl bleibt. Dieser Nachweis geschieht durch Normierung der Restklassen inbezug auf den Modul der quadratischen Formen, die den quadratischen Relationen zwischen den Determinanten entsprechen; diese quadratischen Formen ergeben sich dabei als \emph{ganzzahlige} Basis des Moduls, und zwar modulo jeder Primzahl; während sie bisher nur unter Vernachlässigung der Ganzzahligkeit als Modulbasis bekannt waren.

Um der Bedingung 2) zu genügen, ist keine Abänderung nötig, da die Einführung der Potenzprodukte die Zahlkoeffizienten nicht beeinflußt. Die Bedingung 3) sagt jetzt aus, daß \(n_1!\ldots n_\mu! I\) (wo \(n_1,\ldots n_\mu\) die Gradzahlen der einzelnen Grundformen bedeuten) eine ganzzahlige symmetrische Funktion von Größenreihen wird, und daß umgekehrt jede ganzzahlige symmetrische Funktion dieser Reihen eine ganzzahlige Invariante wird. Nun besitzen aber, wie sich leicht zeigen läßt, diese ganzzahligen symmetrischen Funktionen von Reihen eine ganzzahlige Basis, zu der allerdings die Elementarfunktionen nicht mehr ausreichen. Die Anwendung des Hilbertschen Theorems von der ganzzahligen Modulbasis ergibt daraus auch für die \(I\) selbst eine ganzzahlige Basis.

\S~1 stellt die den Bedingungen 1), 2), 3) entsprechenden speziellen Endlichkeitssätze zusammen, woraus dann in \S~2 der Endlichkeitsbeweis folgt. Die der Bedingung 3) entsprechenden speziellen Endlichkeitssätze ergeben zugleich die \srcspaced{Endlichkeit der ganzzahligen Invarianten endlicher Gruppen ganzzahliger oder algebraisch-ganzzahliger Substitutionen}, wie in \S~4 noch kurz ausgeführt wird.

\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~1. Spezielle Endlichkeitssätze.}\end{center}\nopagebreak[4]\par\smallskip

Ich \NFolio{15}{140}schicke die folgenden speziellen Endlichkeitssätze voraus, die dazu dienen werden, den in der Einleitung erwähnten Bedingungen der Invarianz, des Gewichts und der Symmetrie zu genügen:

\textbf{I.} \srcspaced{Jede ganzzahlige Invariante eines Systems binärer Linearformen ist eine ganze rationale, ganzzahlige Funktion der Determinanten dieser Linearformen} (der Beweis wird in \S~3 erbracht werden).

\textbf{II.} \srcspaced{Jedes System \(\frS\) von Potenzprodukten von \(n\) Variabeln mit nichtnegativen Exponenten, das neben irgend zwei Potenzprodukten \(f\) und \(g\) auch deren Quotienten enthält, sobald dieser Quotient ganz in den Variabeln ist, besitzt eine endliche multiplikative Basis \(f_1,\ldots,f_k\) von Funktionen aus \(\frS\), derart daß für jedes \(f\) aus \(\frS\) eine Darstellung gilt: \(f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}\), mit nicht-negativen Exponenten \(\lambda_1,\ldots,\lambda_k\).}

Nach dem Hilbertschen Satz von der Modulbasis existiert nämlich eine endliche Anzahl von Funktionen aus \(\frS\): \(f_1,\ldots,f_k\), die sämtlich die \(x\) wirklich enthalten, derart daß jedes nicht-konstante \(f\) aus \(\frS\) dem daraus abgeleiteten Modul angehört: \(f\equiv0\modu{(f_1,\ldots,f_k)}\).
Daraus folgt, daß zu jedem \(f=x_1^{i_1}\cdots x_n^{i_n}\) mindestens \emph{ein} \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\) existiert derart daß \(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\). In der Darstellung:
\[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\]
\srcfntext{1)}{Diese Darstellung läßt sich auch direkt beweisen, und daraus folgt dann umgekehrt wieder der Hilbertsche Satz: vergl. P. Gordan: Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899. Ein anderer direkter Beweis dieser Darstellung, aus der dann auch Satz II abgeleitet wird, bei A. Ostrowski: Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen (\emph{Math. Ann.} 78, 1916) \S~2,1 und \S~3,2. Der in \S~2 benutzte Spezialfall von Satz II, wo die Exponenten alle nichtnegativen Lösungen eines Diophantischen Gleichungssystems durchlaufen, findet sich schon bei Gordan-Kerschensteiner: \emph{Vorlesungen über Invariantentheorie}, Bd. I, S. 199.}
gehört nach Voraussetzung \(A\) zu \(\frS\), hat aber niedrigeren Grad in den Variabeln \NFolio{15}{141}als \(f\), so daß durch endlich oftmalige Wiederholung der Schlußweise die Behauptung folgt (damit die Darstellung auch noch für \(f=1\) gilt, sind nur alle Exponenten \(\lambda\) gleich Null zu setzen).

\textbf{III.} \srcspaced{Alle ganzen ganzzahligen symmetrischen Funktionen von \(n\) Größenreihen sind ganze, ganzzahlige Funktionen einer endlichen Anzahl unter ihnen.}

Denn bezeichnen \(\tau_1(x),\ldots,\tau_n(x)\) die elementaren symmetrischen Funktionen der Unbestimmten \(x_1,\ldots,x_n\), so gilt für jeden Exponenten \(k\) eine Identität:
\[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\]
wo \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\) ganze, ganzzahlige Funktionen der \(\tau(x)\) bedeuten. Es seien nun \(x_i,y_i,\ldots,z_i\) die Elemente der \(i\)-ten Reihe; dann werden vermöge dieser Identitäten und entsprechender für die \(y,\ldots,z\) alle speziellen (einförmigen) symmetrischen Funktionen:
\[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\]
ganze ganzzahlige Funktionen der endlich vielen:
\[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n;\;0\le b<n;\;\ldots\;0\le c<n)
\]
und der elementaren symmetrischen Funktionen \(\tau(x),\tau(y),\ldots,\tau(z)\).\srcfn{1)}{Hilbert nimmt a. a. O. anstelle der \(\tau(x),\ldots,\tau(z)\) die Potenzsummen in die Basis auf, wodurch auch diese nur aus einförmigen Funktionen besteht, aber die Ganzzahligkeit der Darstellung verloren geht.}
Hat man den im folgenden nicht auftretenden Fall der allgemeinsten symmetrischen Funktionen der \(n\) Reihen, so zeigt sich ebenso, daß die Funktionen
\[
\begin{gathered}
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n}
        \\
        (0\le a_\lambda<n;\;0\le b_\lambda<n;\;\ldots\;0\le c_\lambda<n),
\end{gathered}
\]
wo \(i_1,i_2,\ldots,i_n\) alle Permutationen durchläuft, zusammen mit den \(\tau(x),\tau(y),\ldots,\tau(z)\) eine ganzzahlige Basis bilden.

\textbf{IV.} \srcspaced{Es seien \(F_1(x),\ldots,F_k(x)\) ganze ganzzahlige Funktionen von \(x_1,\ldots,x_n\); \(a\) eine feste ganze Zahl. Dann sind alle Funktionen \(\frac{G(F)}{a}\), wo \(G\) eine ganze ganzzahlige Funktion bedeutet, die ganzzahlig in den \(x\) werden, ganze ganzzahlige Funktionen einer endlichen Anzahl unter ihnen.}

Denn nach dem Hilbertschen Satz von der ganzzahligen Modulbasis \NFolio{15}{142}gilt für jedes solche \(\frac{G(F)}{a}\) eine Darstellung:
\[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\]
wo \(A_1,\ldots,A_\varrho\) ganze ganzzahlige Funktionen der \(F\) bedeuten, und \(\frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}\) zum System gehören. Die Funktionen
\[
        F_1=\frac{aF_1}{a};\ldots;F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\]
bilden also die gewünschte Basis.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~2. Endlichkeit der ganzzahligen binären Invarianten.}\end{center}\nopagebreak[4]\par\smallskip

Es seien \(x,y\) binäre Veränderliche, die einer Transformation mit \emph{unbestimmten} Koeffizienten
\srcnumdisplay[3.6em]{(1)}{%
        x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y'
}
\noindent unterworfen werden; \(f\) eine binäre Grundform, deren Koeffizienten \emph{Unbestimmte} seien. Dann gilt vermöge (1):
\srcnumdisplay[3.6em]{(2)}{%
        f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n_n\Sic{126}+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
}
Unter einer \emph{ganzzahligen Invariante} von \(f\) versteht man bekanntlich eine ganze \emph{ganzzahlige} Funktion \(I(a)\), derart daß
\srcnumdisplay[3.6em]{(3)}{%
        I(a')=|s_{ik}|^\varrho I(a),\qquad \text{(identisch in \(a,s_{ik}\))}\srcfnmark{1)};
}
\srcfntext{1)}{Schreibt man, wie vielfach in der Invariantentheorie üblich, \(f\) mit Binomialkoeffizienten: \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\), so wird der Bereich aller \emph{ganzzahligen} Invarianten \(I(b)\) gegenüber dem der \(I(a)\) erweitert, und die angewandten Endlichkeitsschlüsse versagen; \(I(b)\) wird keine ganzzahlige Funktion der Wurzeln mehr.}
entsprechend sind die ganzzahligen Invarianten eines Grundformensystems zu definieren, wobei noch die Homogenität in den Koeffizienten der einzelnen Grundformen mit in die Definition aufgenommen werden kann, da aus solchen einzeln-homogenen Invarianten sich die übrigen ganzzahlig-linear zusammensetzen lassen.

Ich betrachte nun neben (2) noch eine \emph{spezielle} binäre Form \(g\), nämlich das Produkt von \(n\) Linearformen, deren Koeffizienten wieder \emph{Unbestimmte} seien:
\srcnumdisplay[3.6em]{(4)}{%
\begin{aligned}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots\sigma_n\Sic{127}(\alpha,\beta)y^n\notag\\
         &=(\alpha'_1x'+\beta'_1y')(\alpha'_2x'+\beta'_2y')\cdots(\alpha'_nx'+\beta'_ny')\notag\\
         &=\sigma'_0x'^n+\sigma'_1x'^{\,n-1}y'+\cdots\sigma'_n\Sic{128}y'^n,
\end{aligned}
}
\noindent wo also \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\) die homogen gemachten symmetrischen \NFolio{15}{143}Elementarfunktionen bedeuten, und die transformierten Koeffizienten \(\sigma'_i\) gleich \(\sigma_i(\alpha',\beta')\) werden.

Wegen der algebraischen Unabhängigkeit dieser Elementarfunktionen entspricht jeder Relation:
\srcnumdisplay[3.6em]{(5)}{%
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identisch in \(\alpha,\beta\)}]
}
\noindent eine weitere:
\srcnumdisplay[3.6em]{(6)}{%
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identisch in \(\sigma_0,\ldots,\sigma_n\)}],
}
\noindent und somit für Unbestimmte \(a_0,\ldots,a_n\):
\srcnumdisplay[3.6em]{(7)}{%
        G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{identisch in \(a_0,\ldots,a_n\)}].
}

Nun entspricht jeder ganzzahligen Invariante \(I(a)\) von \(f\) durch die Substitution \(a_i=\sigma_i(\alpha,\beta)\) eine ganzzahlige Invariante \(I(\sigma)=H(\alpha,\beta)\) von \(g\), wo \(H\) eine ganzzahlige Funktion von \(\alpha,\beta\) wird, für diese Invariante geht die Relation (3) über in:
\srcnumdisplay[3.6em]{(8)}{%
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identisch in \(\sigma,s_{ik}\)}],
}
\noindent und wegen \(\sigma'=\sigma(\alpha',\beta')\) folgt aus (8):
\srcnumdisplay[3.6em]{(9)}{%
        H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{identisch in \(\alpha,\beta;s_{ik}\)}];
}
\(I(\sigma)=H(\alpha,\beta)\) \emph{wird also eine ganzzahlige Invariante der \(n\) Linearformen} \((\alpha_i x+\beta_i y)\). Es sei nun umgekehrt \(H(\alpha,\beta)\) eine ganzzahlige Invariante dieser \(n\) Linearformen, also (9) erfüllt, und es sei zugleich \(H(\alpha,\beta)\) gleich einer ganzzahligen Funktion \(I(\sigma)\) der \(\sigma\). Da dann auch
\[
        H(\alpha',\beta\Sic{129})=I(\sigma(\alpha',\beta'))=I(\sigma')
\]
wird, schreibt sich (9) auch:
\srcnumdisplay[3.6em]{(9a)}{%
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identisch in \(\alpha,\beta;s_{ik}\)}];
}
\noindent und daraus folgt nach (5) und (6) auch (8); und nach (7) auch (3). \srcspaced{Es entspricht somit jeder ganzzahligen Invariante \(I(a)\) eine ganzzahlige Invariante \(H(\alpha,\beta)=I(\sigma)\) der \(n\) Linearformen, und umgekehrt.} Bedeutet ferner \(I_1(a),\ldots,I_k(a)\) eine ganzzahlige Basis aller \(I(\alpha)\Sic{130}\), so wird \(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\) eine ganzzahlige Basis aller \(H(\alpha,\beta)\), die zugleich ganzzahlige Funktionen \(I(\sigma)\) \NFolio{15}{144}sind; und auch hier gilt nach (5), (6), (7) die Umkehrung. \srcspaced{Um also die Existenz einer ganzzahligen Basis für alle \(I(a)\) nachzuweisen, genügt der Nachweis für alle ganzzahligen Invarianten \(H(\alpha,\beta)\), die zugleich ganzzahlige Funktionen \(I(\sigma)\) sind; und die Basis
\(
        H_1(\alpha,\beta)=I_1(\sigma),\ldots H_k(\alpha,\beta)=I_k(\sigma)
\)
liefert für die \(I(a)\) die Basis \(I_1(a),\ldots I_k(a)\).}

Es durchlaufe nun \(H(\alpha,\beta)=I(\sigma)\) die Gesamtheit aller ganzzahligen Invarianten von (4). Da wegen (3) jede Invariante homogen in den \(\sigma\) wird, und nach (4) jedes \(\sigma\) homogen und linear in den Koeffizienten jeder Linearform ist, wird also \(H(\alpha,\beta)\) homogen in jeder Reihe \(\alpha_i\beta_i\) und in jeder Reihe von gleicher Dimension; außerdem natürlich eine symmetrische Funktion der \(n\) Reihen. Umgekehrt wird jede ganzzahlige symmetrische Funktion \(H(\alpha,\beta)\) der \(n\) Reihen, die einzeln homogen und gleicher Dimension in jeder Reihe ist, nach dem Fundamentalsatz über die symmetrischen Funktionen eine ganze, \emph{ganzzahlige} Funktion der \(\sigma\); also nach dem obigen eine Invariante \(I(\sigma)\), sobald \(H(\alpha,\beta)\) invariant ist. Die Gesamtheit der ganzzahligen Invarianten von (4) ist also charakterisiert als Gesamtheit der ganzzahligen Funktionen \(H(\alpha,\beta)\) mit folgenden Eigenschaften:
\[
\begin{array}{ll}
1) & \text{Ganzzahlige Invariante der \(n\) Linearformen \(\alpha_i x+\beta_i y\);}\\
2) & \text{Einzeln homogen und gleicher Dimension in jeder der \(n\) Reihen \(\alpha_i,\beta_i\);}\\
3) & \text{Symmetrisch in den \(n\) Reihen \(\alpha_i,\beta_i\).}
\end{array}
\]
Nach dem speziellen Endlichkeits-Satz I wird \(H(\alpha,\beta)\) wegen 1) eine ganze, ganzzahlige Funktion der Determinanten
\[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k;
\]
also
\[
        H(\alpha,\beta)=G((ik)).
\]
In dieser Darstellung läßt sich die Symmetrie auch formal zum Ausdruck bringen, indem man auf \(G((ik))\) alle Permutationen der \(n\) Reihen anwendet:
\srcnumdisplay[3.6em]{(10)}{%
        n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
}
\(G^*\) enthält also neben jedem Potenzprodukt \(P\) der \((ik)\) auch die Summe \(Q=P^{(1)}+\cdots+P^{(n!)}\) über alle Permutationen von \(P\); und zwar wird \(G^*\) eine ganzzahlige, lineare Kombination endlich vieler \(Q\), \(G^*=\sum cQ\). Da die \(Q\) den Bedingungen 1), 2), 3) genügen, also selbst Invarianten werden, genügt es die \(Q\) anstelle von \(G^*((ik))\) zu betrachten.

Es durchlaufe nun \(P\) das System \(\frS\) aller in den \(Q\) auftretenden, d. h. der Bedingung 2) genügenden Potenzprodukte der \((ik)\). Ist der Quotient zweier \(P\) \srcspaced{ganz} in den \((ik)\), so genügt er ebenfalls der Bedingung 2), gehört also zu \(\frS\). Nach \NFolio{15}{145}Satz II gibt es somit eine endliche Anzahl derartiger \(P\), etwa \(P_1,\ldots,P_\varrho\), derart, daß jedes \(P\) sich darstellen läßt in der Form
\[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\]
mit nicht-negativen Exponenten \(\lambda\). Durch Anwendung aller Permutationen erhält man daraus:
\[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho};
\]
\(Q\) wird also eine ganzzahlige symmetrische Funktion der \(n!\) Größenreihen von je \(\varrho\) Elementen:
\[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)};
\]
also nach Satz III eine ganze ganzzahlige Funktion endlich vieler symmetrischer Funktionen dieser Reihen. Diese Basisfunktionen werden selbst Größen \(Q\) oder symmetrische Elementarfunktionen der \(n!\) Elemente \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\), genügen somit den Bedingungen 1) 2) 3) und werden ganzzahlige Invarianten
\srcnumdisplay[3.6em]{(11)}{%
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;\quad
        H_l(\alpha,\beta)=I_l(\sigma).
}
Nach (10) wird somit wegen \(G^*=\sum cQ\) jedes \(H(\alpha,\beta)=I(\sigma)\) von der Form:
\[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\]
wo \(\Phi\) eine ganze ganzzahlige Funktion bedeutet; und umgekehrt wird \(\frac1{n!}\Phi\) eine ganzzahlige Invariante, sobald es ganz in \(\alpha,\beta\) wird. Es lassen sich also nach Satz IV den Invarianten (11) noch endlich viele \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\) zufügen, derart daß
\[
\begin{gathered}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
        \\
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\end{gathered}
\]
\srcspaced{eine ganzzahlige Basis aller Invarianten \(H(\alpha,\beta)=I(\sigma)\) bilden, womit der Satz für den Fall einer Grundform bewiesen ist.}

Handelt es sich um ein Grundformensystem, so kann, wie oben bemerkt, Homogenität der Invarianten in den Koeffizienten jeder Grundform vorausgesetzt werden. Man ersetzt nun wieder die allgemeinen Grundformen durch solche, die jeweils das Produkt von Linearformen sind. Deren Invarianten werden dann: 1) Invarianten \NFolio{15}{146}dieser Linearformen; 2) einzeln homogen in den aus den Koeffizienten der Linearformen gebildeten Reihen, und gleicher Dimension in den Reihen jeder einzelnen Grundform; 3) symmetrisch in den Reihen jeder einzelnen Grundform. Umgekehrt entspricht wieder jeder ganzzahligen Invariante aller Linearformen, die diesen Bedingungen genügt, eine ganzzahlige Invariante des Grundformensystems. Der Beweis verläuft dem angegebenen absolut parallel; auf jedes, den Gewichtsbedingungen genügende Potenzprodukt \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\) der einzelnen Determinanten (Satz I und II) sind alle \(N=n_1!n_2!\cdots n_\mu!\) Permutationen anzuwenden, wo \(n_1,\ldots n_\mu\) die Gradzahlen der Grundformen bedeuten. Dadurch geht \(N\cdot I\) über in eine ganzzahlige symmetrische Funktion von \(N\) Reihen aus je \(\varrho\) Elementen, woraus die ganzzahlige Basis für alle \(N\cdot I\) und folglich nach Satz IV die ganzzahlige Basis für alle \(I\) sich ergibt.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~3. Die Basis der ganzzahligen Invarianten binärer Linearformen.}\end{center}\nopagebreak[4]\par\smallskip

Es ist jetzt noch der Beweis des speziellen Endlichkeitssatzes I nachzutragen. Nach einem bekannten, zuerst von Clebsch bewiesenen Satz sind alle ganzen rationalen Invarianten der \(n\) Linearformen \(\alpha_i x+\beta_i y\) ganze rationale Funktionen der Determinanten \((ik)\). Insbesondere werden also alle \srcspaced{ganzzahligen} Invarianten dieser Linearformen ganze rationale, aber nicht notwendig ganzzahlige Funktionen dieser Determinanten.

\srcspaced{Im folgenden wird gezeigt, daß vermöge der zwischen den \((ik)\) bestehenden identischen Relationen diese Darstellung auch stets ganzzahlig möglich ist.}

In Formeln und in der Sprache der Modultheorie drückt sich das so aus: Es seien \(\xi_{ik}\), wo \(i<k\), Unbestimmte; dann bildet die Gesamtheit aller ganzzahligen Polynome \(F(\xi_{ik})\) von der Eigenschaft, daß \(F((ik))\) identisch in \(\alpha,\beta\) verschwindet, einen Modul \(\frM\); da die Summe zweier \(F\) und ebenso das Produkt eines \(F\) mit einem beliebigen ganzzahligen Polynom der \(\xi_{ik}\) auch dieser Gesamtheit angehört. In Formeln: aus
\[
        F((ik))=0\quad [\text{identisch in \(\alpha,\beta\)}]
\]
folgt
\[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{identisch in \(\xi_{ik}\)}],
\]
und umgekehrt.

Ich zeige nun, \NFolio{15}{147}daß ganz entsprechend gilt: Aus
\[
        F((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]
\]
\srcnumdisplay[3.6em]{(1)}{%
        \text{folgt}\qquad
        F(\xi_{ik})\equiv0\pmod{(\frM,p)}\quad [\text{identisch in \(\xi_{ik}\)}],
}
\noindent und umgekehrt, und zwar für \srcspaced{jede} Primzahl \(p\). Dadurch ist \srcspaced{\(\frM\) also auch identisch mit dem der Gesamtheit aller Relationen der \((ik)\) modulo \(p\) entsprechenden Modul \(\frM_p\),} der aus allen ganzzahligen Polynomen \(F(\xi_{ik})\) besteht, für die \(F((ik))\) modulo \(p\) identisch in \(\alpha,\beta\) verschwindet.

Daß (1) \srcspaced{die ganzzahlige Darstellbarkeit aussagt}, zeigt sich so: (1) läßt sich auch in der Form schreiben: Aus \(F((ik))=p\cdot H(\alpha,\beta)\) [identisch in \(\alpha,\beta\)] folgt:
\[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{identisch in \(\xi_{ik}\)}],
\]
also nach der Definition von \(\frM\):
\[
        F((ik))=p\cdot G((ik))\quad [\text{identisch in \(\alpha,\beta\)}]\srcfnmark{1)}.
\]
\srcfntext{1)}{Dieser letztere Schluß beweist zugleich die Umkehrung von (1).}
Somit ergibt sich: \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\) oder:
\[
        H(\alpha,\beta)=G((ik)).
\]
Liegt also eine Darstellung vor:
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\]
wo \(p_1,\ldots p_\varrho\) Primzahlen bedeuten, so folgt daraus auch:
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)),
\]
woraus durch endlich oftmalige Wiederholung sich die Ganzzahligkeit der Darstellung ergibt.

Zum Nachweis von (1) bezeichne
\[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s
\]
die den quadratischen Relationen zwischen den \((ik)\):
\[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0
\]
entsprechenden Formen der Unbestimmten \(\xi_{ik}\); \(\frN=(f_{ik,rs})\) den aus ihnen abgeleiteten Modul aus ganzzahligen Polynomen. Aus
\[
        F(\xi_{ik})\equiv0\pmod{\frN}
        \quad\text{folgt also:}\quad
        F((ik))=0\quad [\text{identisch in \(\alpha,\beta\)}],
\]
\srcnumdisplay[3.6em]{(2)}{%
\begin{array}{rcl}
        \text{Aus }F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{folgt }F((ik))&\equiv&0\pmod p\quad[\text{identisch in \(\alpha,\beta\)}].
\end{array}
}
Ich zeige nun, vermöge einer Normierung der Restklassen inbezug auf \(\frN\), daß auch die Umkehrung von (2) gilt, womit \(\frN=\frM=\frM_p\) und \NFolio{15}{148}damit (1) bewiesen sein wird. Dabei ergibt sich \(\frN=\frM\) als Spezialfall von \(\frN=\frM_p\) für \(p=0\); \srcspaced{der Fall \(p=0\) ist in den folgenden Überlegungen stets mit enthalten.} Anders ausgedrückt: \srcspaced{Die \(f_{ik,rs}\) bilden eine ganzzahlige Modulbasis von \(\frM_p\), insbesondere auch von \(\frM_0=\frM\).}

\noindent \srcspaced{a) Fall von zwei oder drei Reihen \(\alpha_i\beta_i\).} Da noch keine vier verschiedenen Indices auftreten, wird \(\frN\) der Nullmodul. Es ist also zu zeigen, daß aus
\srcnumdisplay[3.6em]{(3)}{%
\begin{array}{c}
        F((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]\quad\text{folgt:}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\end{array}
}
\noindent womit (1) mit \(\frM=\frM_p=0\) bewiesen sein wird.

Da die Bedingung \(F(ik)\Sic{131}=p\cdot H(\alpha,\beta)\) für die in den einzelnen Reihen \srcspaced{homogenen} Bestandteile einzeln erfüllt sein muß, genügt es durchweg, \srcspaced{\(F((ik))\) in jeder einzelnen Reihe homogen, also \(F(\xi_{ik})\) in jedem Index homogen,} anzunehmen. Nun gibt es im Fall von zwei Reihen nur die \srcspaced{eine} Determinante \((12)\) und die entsprechende Unbestimmte \(\xi_{12}\). Wegen der angenommenen Homogenität wird also: \(F=c\cdot\xi_{12}^{\varkappa}\). Aus
\[
        c\cdot(12)^{\varkappa}\equiv0\pmod p\quad[\text{identisch in \(\alpha,\beta\)}]
\]
folgt aber wegen \((12)\not\equiv0\pmod p\) [identisch in \(\alpha,\beta\)] stets \(c\equiv0\pmod p\): also
\[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\]
womit (3) und somit (1) bewiesen ist.

Im Fall von drei Reihen gibt es die Determinanten \((12),(13),(23)\), denen die Unbestimmten \(\xi_{12},\xi_{13},\xi_{23}\) entsprechen; es wird also
\[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\]
Sei nun \(F\) bezw. von den Gradzahlen \(\sigma_1,\sigma_2,\sigma_3\) in den Indices \(1,2,3\); dann gilt also das Gleichungssystem
\[
        \sigma_1=\tau_{12}+\tau_{13};\qquad
        \sigma_2=\tau_{12}+\tau_{23};\qquad
        \sigma_3=\tau_{13}+\tau_{23}
\]
mit der eindeutigen Umkehrung:
\[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3);\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3);\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3);
\]
sodaß jedes einzeln homogene \(F\) höchstens \srcspaced{einen} Term enthält;
\(
        F=c\cdot\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{13}}\Sic{132},
\)
woraus wie oben das Erfülltsein von (3) und folglich (1) sich ergibt.

\noindent \srcspaced{b) Fall von 4 Reihen \(\alpha_i,\beta_i\).} Es treten die sechs Unbestimmten \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\) und die entsprechenden Determinanten auf; und es wird \(\frN=(f_{12,34})\). Wegen
\srcnumdisplay[3.6em]{(4)}{%
        \xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN}
}
\noindent ist jedes Potenzprodukt der \(\xi_{ik}\) modulo \(\frN\) einer linearen ganzzahligen Kombination solcher Potenzprodukte kongruent, in denen das Produkt \(\xi_{14}\xi_{23}\) nicht auftritt. Für jedes Polynom \(F(\xi_{ik})\) gilt also:
\srcnumdisplay[3.6em]{(5)}{%
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
}
\noindent wo \(F_0\) das Produkt \(\xi_{14}\xi_{23}\) nicht enthält; \srcspaced{\(F_0\) soll als das normierte Polynom der Restklasse von \(F\) bezeichnet werden.} \NFolio{15}{149}Dabei entspricht einem einzeln homogenen \(F\), da (4) einzeln homogen ist, wieder ein einzeln homogenes \(F_0\).

Ich setze nun:
\srcnumdisplay[3.6em]{(6)}{%
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
}
\noindent wo \(G\) kein durch \(\xi_{34}\) teilbares Potenzprodukt enthält, und weiter:
\srcnumdisplay[3.6em]{(7)}{%
        [G]_{(\xi_{i4}=\xi_{i3})}
        =K(\xi_{12},\xi_{13},\xi_{23}).
}
Aus
\[
        F((ik))\equiv0\pmod p\quad[\text{identisch in \(\alpha,\beta\)}]
\]
folgt nun nach (5) unter Berücksichtigung von (2):
\srcnumdisplay[3.6em]{(8)}{%
        F_0((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}];
}
\noindent und daraus durch die Spezialisierung \(\alpha_4=\alpha_3,\;\beta_4=\beta_3\) nach (6) und (7):
\[
        K(ik)\Sic{133}\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}].
\]
Also gilt nach dem unter a) Bewiesenen:
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\]
und hieraus folgt, was noch unten zu zeigen ist:
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}].
\]
Es wird also nach (6):
\[
        F_0(\xi_{ik})\equiv\xi_{34}\cdot F_1(\xi_{ik})\pmod p\quad [\text{identisch in \(\xi_{ik}\)}];
\]
und wegen \((34)\not\equiv0\pmod p\) [identisch in \(\alpha,\beta\)] folgt aus (8) auch:
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}];
\]
wo \(F_1(\xi_{ik})\) wieder normiert und von niedrigerem Grad in \(\xi_{34}\) ist. Die endlich oftmalige Wiederholung des Verfahrens führt somit zu:
\[
        F_0(\xi_{ik})\equiv\xi_{34}^\lambda F_\lambda(\xi_{ik})\pmod p,
\]
wo \(F_\lambda\) nullten Grades in \(\xi_{34}\) ist, also nach dem eben Bewiesenen modulo \(p\) verschwindet. Somit ergibt sich:
\srcnumdisplay[3.6em]{(9)}{%
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],\quad\text{oder}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identisch in \(\xi_{ik}\)}],
\end{array}
}
\srcspaced{womit die Umkehrung von (2) und damit (1) bewiesen ist;} \NFolio{15}{150}zugleich in der schärferen Aussage für \(F_0(\xi_{ik})\)\srcfn{1)}{Diese schärfere Aussage bedeutet, daß jede Restklasse nur ein einziges normiertes Polynom enthält.}.

Es ist noch nachzutragen, daß aus \(K(\xi_{ik})\equiv0\pmod p\) auch \(G(\xi_{ik})\equiv0\pmod p\) folgt; d. h. aus \(G(\xi_{ik})\not\equiv0\pmod p\) auch \(K(\xi_{ik})\not\equiv0\pmod p\); \srcspaced{nur zu diesem Teil des Induktionsschlusses wird die Normierung gebraucht.} Da durch die Substitution \(\xi_{i4}=\xi_{i3}\) die einzelnen Potenzprodukte von \(G\) nicht verschwinden, könnte ein Verschwinden von \(K\) nur dadurch eintreten, daß verschiedenen Potenzprodukten in \(G\) gleiche in \(K\) entsprechen; und das kann wieder nur dann der Fall sein, wenn diese Potenzprodukte sich nur um eine Vertauschung der Indices 3 und 4 unterscheiden. Sei nun ein solches, nach Voraussetzung normiertes, Potenzprodukt etwa gegeben durch
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\]
Wegen der vorausgesetzten Einzelhomogenität in jedem Index muß einem Ersetzen von 3 durch 4 in einem \(\xi_{ik}\) ein Ersetzen von 4 durch 3 in einem andern entsprechen; ein inbetrachtkommendes Glied würde also statt \(\xi_{13}\xi_{24}\) das Produkt \(\xi_{14}\xi_{23}\) enthalten, was durch die Normierung ausgeschlossen ist. Ganz entsprechend könnte gegen
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\]
wieder nur ein Glied sich aufheben, das den Faktor \(\xi_{14}\xi_{23}\) enthält, was durch die Normierung ausgeschlossen ist. Somit folgt aus \srcspaced{\(K(\xi_{ik})\equiv0\pmod p\) auch \(G(\xi_{ik})\equiv0\pmod p\).}

\noindent \srcspaced{c) Der Fall von \(n\) Reihen \(\alpha_i,\beta_i\)} läßt sich nun durch volle Induktion erledigen, in genauer Verallgemeinerung des eben behandelten Falles von vier Reihen\srcfn{2)}{Der Beweis gilt auch noch für \(n=3\).}.
Ich zeige zuerst wieder, daß für jedes Polynom \(F\) eine Kongruenz statthat:
\srcnumdisplay[3.6em]{(10)}{%
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}\quad [\text{identisch in \(\xi_{ik}\)}],
}
\noindent wo also \(\frN=(f_{ik,rs})\) und wo \(F_0(\xi_{ik})\) \emph{normiert} ist. Die Normierung soll dabei in folgendem bestehen: \srcspaced{Sind \(i,k,r,s\) vier verschiedene Indices, und \(i<k<r<s\), so soll \(F_0\) das Produkt \(\xi_{is}\xi_{kr}\) nicht enthalten; d. h. es sollen die Indices des einen \(\xi\) nicht beide zwischen denen des andern liegen.} Diese Normierung stellt noch keine Einschränkung dar für den Fall von zwei und drei Reihen, wo also jedes Polynom normiert \NFolio{15}{151}ist; auch im Fall von vier Reihen existiert, wie gezeigt, ein normiertes Polynom für jede Restklasse. \srcspaced{Die Existenz eines normierten Polynoms für jede Restklasse kann also für \((n-1)\) Reihen als bewiesen angenommen werden.}

Ein beliebiges Potenzprodukt von \(F\) sei in der Form geschrieben:
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\]
wo \(P\) den Index \(n\) nicht mehr enthält. Nach Voraussetzung ist also \(P\) einem ganzzahligen normierten Polynom \(P_0\) mod \(\frN\) kongruent:
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\]
Enthält nun \(P_0\) kein \(\xi_{rs}\) derart, daß für mindestens einen Index \(i\) dies \(r,s\) zwischen \(i_\lambda\) und \(n\) liegt (\(i_\lambda<r<s<n\)), so ist die Normierung schon erreicht, da für das Produkt irgend zweier \(\xi\) aus \(P_0\) die Voraussetzungen erfüllt sind. Andernfalls sei \(i_\lambda\) ein solcher Index, daß \(i_\lambda<r<s<n\); und \(P_0^*\) das \(\xi_{rs}\) enthaltende Potenzprodukt aus \(P_0\); wegen
\[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN}
\]
kommt dann:
\begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN},\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*}
wo \(Q_0\) und \(R_0\) wieder die normierten Polynome der Restklassen von \(Q\) und \(R\) bedeuten; \(Q_0\) und \(R_0\) existieren nach Voraussetzung, da \(Q\) und \(R\) den Index \(n\) nicht enthalten, und sind sicher ganzzahlige Polynome, da \(Q\) und \(R\) einfach Potenzprodukte sind. Wegen \(i_\lambda<r<s<n\) folgt aber auch:
\[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)),
\]
\[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\]
Durch den Übergang von \(P_0^*\) zu \(Q_0,R_0\) hat also diese Differenzensumme abgenommen; und da diese Summe notwendig \(\ge \sigma\) ist, muß das Verfahren für jedes Potenzprodukt \(P_0^*\) nach endlich vielen Schritten abbrechen. Somit kommt:
\[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\]
wo das \srcspaced{ganzzahlige} Polynom \(F_0(\xi_{ik})\) notwendig normiert ist, da sich sonst die Differenzensumme noch weiter erniedrigen ließe; damit ist (10) bewiesen. Da weiter nach Voraussetzung bei \((n-1)\) Indices jedem \srcspaced{einzeln homogenen} \(F\) ein \srcspaced{einzeln homogenes} normiertes \(F_0\) \NFolio{15}{152}entspricht, zeigt das angegebene Verfahren, daß dies auch für \(n\) Indices der Fall ist; es handelt sich daher im folgenden nur um einzeln homogene Polynome.

Ich setze nun wieder, analog wie unter b):
\srcnumdisplay[3.6em]{(11)}{%
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
}
\srcfntext{1)}{Die (10) und (11) entsprechende Identität:
        \[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)\cdot F_1((ik))
        \]
        stellt ein Analogon zu der Clebsch-Gordanschen Reihenentwicklung dar, sobald man die beiden Reihen \((n-1)\) und \((n)\) durch Variabelnreihen \(x,y\), also \((n-1,n)\) durch \((xy)\) ersetzt. Während es sich aber bei Clebsch-Gordan um Entwicklung nach Polaren handelt, entspricht die Normierung von \(F_0\) \glqq Anfangsgliedern\grqq{} von Polaren, und dadurch läßt sich die bei Clebsch-Gordan nicht geltende Ganzzahligkeit erzwingen. Der bekannte Beweis, daß unter Vernachlässigung der Ganzzahligkeit die \(f_{ik,rs}\) eine Basis von \(\frM\) bilden, wird gerade vermöge der Clebsch-Gordanschen Reihenentwicklung geführt (Gordan-Kerschensteiner: Vorlesungen über Invariantentheorie S. 132).}
wo \(G\) kein durch \(\xi_{n-1,n}\) teilbares Potenzprodukt enthält, und weiter:
\srcnumdisplay[3.6em]{(12)}{%
        [G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik});
}
\noindent wie die Definition der Normierung zeigt, ist neben \(G\) auch \(K\) normiert.

Dann besteht wieder zwischen \(G\) und \(K\) \srcspaced{ein-eindeutiges Entsprechen}; denn es können nur solchen verschiedenen Potenzprodukten aus \(G\) gleiche in \(K\) entsprechen, die sich nur um eine Vertauschung der Indices \(n\) und \((n-1)\) unterscheiden. Sei nun etwa \(G\) vom Grade \(\varrho\) im Index \((n-1)\), vom Grade \(\sigma\) im Index \(n\), und seien
\[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\]
die in einem Potenzprodukt von \(G\) mit \((n-1)\) und \(n\) verbundenen Indices, deren Anzahl \(\varrho+\sigma\) sein muß, da nach (11) die Unbestimmte \(\xi_{n-1,n}\) in \(G\) nicht auftritt. Dann ist wegen der Normierung das Potenzprodukt von der Form:
\[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\]
wo \(P(\xi_{ik})\) die Indices \(n\) und \((n-1)\) nicht mehr enthält. Jede Vertauschung von \(n\) mit \((n-1)\) gibt für \(i\ne j\) den Faktor: \(\xi_{in}\xi_{j,n-1}\) mit \(i<j\); so daß also \(j,n-1\) zwischen \(i\) und \(n\) liegt, das Glied nicht normiert wäre. \(G\) enthält somit \srcspaced{zu festen \(\varkappa_1,\varkappa_\varrho,\ldots,\varkappa_{r+\sigma}\Sic{134}\) und festem \(P\) nur ein} Potenzprodukt, womit gezeigt ist, daß verschiedenen Potenzprodukten aus \(G\) verschiedene in \(K\) entsprechen.
\srcnumdisplay[3.6em]{(13)}{%
        \text{Aus }K(\xi_{ik})\equiv0\pmod p\text{ folgt somit }G(\xi_{ik})\equiv0\pmod p.
}

Aus
\[
        F((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]
\]
folgt nun nach (10) unter Berücksichtigung von (2):
\srcnumdisplay[3.6em]{(14)}{%
        F_0((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}]
}
\noindent und daraus durch die Spezialisierung: \(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\) nach (11) und (12):
\srcnumdisplay[3.6em]{(15)}{%
        K((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}].
}
Da \(K(\xi_{ik})\) \NFolio{15}{153}normiert ist und nur \((n-1)\) Indices enthält, kann nach dem unter a) und unter b) (9) Bewiesenen wegen (15) vorausgesetzt werden:
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}]
\]
und daraus folgt nach (13):
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}].
\]
Nach (11) kommt also:
\[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}F_1(\xi_{ik})\pmod p\quad [\text{identisch in \(\xi_{ik}\)}],
\]
und wegen \((n,n-1)\not\equiv0\pmod p\) [identisch in \(\alpha,\beta\)] folgt aus (14) auch:
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identisch in \(\alpha,\beta\)}];
\]
wo \(F_1(\xi_{ik})\) wieder normiert und von \emph{niedrigerem Grad} in \(\xi_{n-1,n}\) als \(F_0\) ist. Die endlich oftmalige Wiederholung des Verfahrens führt somit zu:
\[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\]
wo \(F_\lambda\) nullten Grades in \(\xi_{n-1,n}\) ist, also nach dem eben Bewiesenen modulo \(p\) verschwindet. Somit ergibt sich:
\srcnumdisplay[3.6em]{(16)}{%
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identisch in \(\xi_{ik}\)}]\quad \text{oder}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identisch in \(\xi_{ik}\)}].
\end{array}
}
\emph{Damit ist aber die Umkehrung von (2) und folglich (1) bewiesen}; und zugleich für \(F_0(\xi_{ik})\) die beim Induktionsschluß benutzte schärfere Aussage auch im Falle von \(n\) Indices, also allgemein-gültig, bewiesen.

\setcounter{equation}{0}
\par\medskip\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~4. Die Endlichkeit der ganzzahligen Invarianten endlicher Gruppen.}\end{center}\nopagebreak[4]\par\smallskip

Der in \NFolio{15}{154}meiner Note \glqq der Endlichkeitssatz der Invarianten endlicher Gruppen\grqq{}\srcfn{1)}{\emph{Math. Ann.} 77, S. 89 (1915).} gegebene elementare Endlichkeitsbeweis läßt vermöge der speziellen Endlichkeitssätze III und IV des \S~1 die Verschärfung auf Ganzzahligkeit zu; während der gewöhnliche, auf den Hilbertschen Satz von der Modulbasis sich stützende Beweis diese Ganzzahligkeit nicht liefert. Denn auch die Heranziehung der ganzzahligen Modulbasis gibt nur eine Darstellung, bei der eine beliebig hohe Potenz der ganzen Zahl \(h\) --- der Ordnung der Gruppe --- in den Nenner tritt.

Ich schließe mich durchweg den Bezeichnungen der erwähnten Note an. Die endliche Gruppe \(\frH\) bestehe aus den \(h\) linearen Transformationen (von nicht verschwindender Determinante)\srcfn{2)}{Es würde genügen, vorauszusetzen, daß \(\frH\) einer abstrakten endlichen Gruppe einstufig isomorph ist; d. h. wenn eine Transformationsdeterminante der \(A\) verschwindet, soll \(\frH\) einer Gruppe \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\) ähnlich sein, wo die Determinanten der Substitutionen von \(\mathfrak{G}\) nicht verschwinden. Die Invarianten von \(\frH\) decken sich aber in diesem Fall mit den Invarianten von \(\mathfrak{G}\), sodaß die Bedingung des Nichtverschwindens der Determinanten tatsächlich keine Beschränkung der Allgemeinheit vorstellt.} \(A_1,\ldots,A_h\), wobei durch \(A_k\) die lineare Transformation:
\[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu
\]
oder abkürzend \((x^{(k)})=A_k(x)\) dargestellt sei. Die Gruppe \(\frH\) führt also die Reihe \((x)\) mit den Elementen \(x_1,\ldots,x_n\) über in die Reihen \((x^{(k)})\) mit den Elementen \(x_1^{(k)},\ldots,x_n^{(k)}\). Dabei seien die Koeffizienten \(a_{i\nu}^{(k)}\) als \srcspaced{ganze algebraische Zahlen} vorausgesetzt; das bedeutet insofern keine Beschränkung der Allgemeinheit, als nach einem Satz von J. Schur\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. Satz VII. \emph{Math. Ann.} 71. S. 355 (1912).} jede endliche Gruppe linearer Transformationen einer solchen ähnlich ist, für die die \(a_{i\nu}^{(k)}\) ganze algebraische Zahlen werden.

Unter einer \srcspaced{ganzzahligen (absoluten) Invariante} der Gruppe sei eine solche ganze rationale Funktion von \(x_1,\ldots,x_n\) verstanden, mit \srcspaced{ganzen Zahlen des aus den \(a_{i\nu}^{(k)}\) abgeleiteten algebraischen Zahlkörpers} \(\frK\) als Koeffizienten, die bei Anwendung von \(A_1,\ldots,A_h\) identisch ungeändert bleibt; für eine solche Invariante \(f(x)\) gilt also:
\srcnumdisplay[3.6em]{(1)}{%
        f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
}
Umgekehrt wird auch jede ganzzahlige symmetrische Funktion der \(h\) Größenreihen \((x^{(k)})\) eine ganzzahlige Invariante der Gruppe.

Es bezeichne nun \(\omega_1,\omega_2,\ldots,\omega_\varrho\) \NFolio{15}{155}eine Basis aller ganzen Zahlen aus \(\frK\), so daß jede Invariante sich darstellen läßt als
\[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\]
wo \(f_1(x),\ldots,f_\varrho(x)\) ganze rationale Zahlkoeffizienten besitzen. Nach (1) kommt somit:
\[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\]
Hier sind die einzelnen Summen symmetrische Funktionen der \(h\) Größenreihen \((x^{(k)})\), und zwar mit ganzen rationalen Zahlkoeffizienten; also nach Satz III ganz und rational, mit ganzen rationalen Zahlkoeffizienten, durch endlich viele ganzrationalzahlige symmetrische Funktionen dieser Reihen ausdrückbar. Diese Basisfunktionen \(I_1(x),\ldots,I_\sigma(x)\) werden dabei nach dem obigen ganzzahlige Invarianten der Gruppe, mit im allgemeinen \srcspaced{ganzen algebraischen} Zahlkoeffizienten, da \(\frH\) neben \(A\) nicht alle algebraisch-konjugierten Transformationen enthalten wird.

Es gilt somit eine Darstellung
\srcnumdisplay[3.6em]{(2)}{%
        h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
}
\noindent wo \(G_1,\ldots,G_\varrho\) ganze rationale Zahlkoeffizienten besitzen.

Sind nun \(w_1,\ldots,w_\varrho\) Unbestimmte, und durchläuft
\[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\]
alle Linearformen der \(w\), denen durch die Substitution \(w_i=\omega_i/h\) Invarianten \(f(x)\) in der Darstellung (2) entsprechen, so ergibt sich nach dem Hilbertschen Satz von der ganzzahligen Modulbasis
\srcnumdisplay[3.6em]{(3)}{%
        L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
}
\noindent wo die \(A_i\) ganze rationale Zahlkoeffizienten besitzen und wo wegen der Linearität aller \(L\) in den \(w\) die \(A_i\) die \(w\) nicht mehr enthalten. Entsprechen nun durch die Substitution: \(w_i=\frac{\omega_i}{h}\) den \(L_1,\ldots,L_\tau\) die Invariauten\Sic{135} \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\), so geht (3) durch diese Substitution über in:
\srcnumdisplay[3.6em]{(4)}{%
        f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
}
Diese Darstellung (4) zeigt, daß \(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) \srcspaced{eine Basis aller ganzzahligen Invarianten der Gruppe \(\frH\) bilden, derart, daß jede Invariante sich ganz und rational, mit ganzen rationalen Zahlkoeffizienten, durch diese endlich vielen darstellen läßt.}

Hat die Gruppe \(\frH\) \NFolio{15}{156}insbesondere die Eigenschaft, daß sie neben jeder Transformation \(A\) auch alle \(A',A'',\ldots\) mit algebraisch-konjugierten Zahlkoeffizienten enthält, so werden die ganzrationalzahligen symmetrischen Funktionen der \(h\) Reihen \((x^{(k)})\) Funktionen von \(x\) mit \srcspaced{ganzen rationalen} Zahlkoeffizienten; dies gilt insbesondere auch von den Basisfunktionen der symmetrischen Funktionen. Beschränkt man sich also auf Invarianten \(f(x)\) mit \srcspaced{ganzen rationalen} Zahlkoeffizienten, so besitzen auch die Basisfunktionen
\[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\]
ganze rationale Zahlkoeffizienten. Es gilt also unter dieser speziellen, im allgemeinen für die Gruppen \(\frH\) nicht erfüllten Voraussetzung, die ganzzahlige Endlichkeit auch für den Teilbereich der ganzrationalzahligen Invarianten.

\makeatletter\tagsleft@false\makeatother

\PaperStart{16}{1920}{Zur Reihenentwicklung in der Formentheorie}\NFolio{16}{25}
\setcounter{footnote}{0}
\relax
\begin{center}
{\large Zur Reihenentwicklung in der Formentheorie.}\\[0.5em]
\textbf{(Zusatz und Berichtigung zu Nr. III der Arbeit \glqq{}Über ganze rationale\\
Darstellung der Invarianten eines Systems von beliebig vielen Grundformen\grqq{},\\
Math. Ann. 77, S. 93.)}\\[0.65em]
Von\\[0.25em]
Emmy Noether in Göttingen.\\[0.65em]
Math. Ann. 81 (1920), S. 25--30
\end{center}

Unter \glqq{}Reihenentwicklung der Formentheorie\grqq{} versteht man bekanntlich einerseits die Verallgemeinerung der Clebsch-Gordanschen Reihenentwicklung -- d. h. der Entwicklung einer zwei binäre Reihen enthaltenden Form nach Potenzen der Determinante dieser Reihen, wobei die Koeffizienten Polaren von Formen von nur \emph{einer} Variabelnreihe sind, oder, was damit identisch ist, bei Anwendung des $\Omega$-Prozesses verschwinden -- auf Formen von beliebig vielen Serien von je $n$ Variabeln; anderseits als Verallgemeinerung der bei \glqq{}Komplexkoordinaten\grqq{} $t_{ik}$ auftretenden Normalformen eine Entwicklung nach Normalformen für Formen, die die Größen verschiedener Stufen $t_i, t_{ik}, t_{ikl}\ldots$ gleichzeitig enthalten. Diese zweite Art der Entwicklung läßt sich aber aus der ersten durch invariante Differentiationsprozesse gewinnen, wie dies vor allem Mertens und Deruyts ausgeführt haben.\srcfn{1)}{F. Mertens, Über invariante Gebilde quaternärer Formen (Sitzber. d. Ak. d. Wiss. Wien 98, Abt. IIa (1889)) für den quaternären Fall. Die allgemeinen Normalformen finden sich bei J. Deruyts: Sur la réduction des fonctions invariantes dans le système des variables géométriques, Bulletins de l'Ac. R. de Belgique 24 (1892). Ohne Kenntnis dieser Arbeit habe ich in genauer Anlehnung an Mertens die allgemeine Entwicklung nach Normalformen angegeben in \S~7 der Arbeit: Zur Invariantentheorie der Formen von $n$ Variabeln, J. f. M. 139 (1910).}

Die verschiedenen Entwicklungen erster Art ergeben sich alle -- wie dies etwa Math. Ann. 77 a. a. O. III kurz skizziert -- als Folgerung der Entwicklung einer Form von $n$ Reihen von je $n$ Variabeln nach Potenzen der Determinante dieser Reihen, wobei die Koeffizienten \emph{Polaren von Formen von nur $(n-1)$ Reihen sind, die selbst aus der Ausgangsform durch Polarenbildung und $\Omega$-Prozeß abgeleitet sind}.\srcfn{2)}{Vgl. die Literaturangaben a. a. O. Seitdem erschienen und auch auf der formalen Methode beruhend: Schouten, Over reeksontwikkelingen van algebraische vormen net\Sic{136} verschillende rijen van variabelen van verschillenden graad, Verslag Ak. Amsterdam 27 (1919), S. 1481.} Die ursprüngliche Clebsch-Gordansche \NFolio{16}{26}Entwicklung $(n=2)$ war noch einen Schritt weiter gegangen; die speziellen auftretenden Polarprozesse sind dort \emph{explizite} angegeben, sogar unter Einschluß der numerischen Koeffizienten.

Was ich nun der angegebenen Note -- wo die Reihenentwicklung mehr begrifflich, als ein Problem der linearen Formenscharen aufgefaßt ist -- zufügen möchte, ist eine bis auf Zahlenkoeffizienten \emph{explizite Darstellung}, die sich durch Spezialisierung der auf allgemeine Modulsysteme bezüglichen Untersuchungen von E. Fischer\srcfn{3)}{E. Fischer, Über die Differentiationsprozesse der Algebra, J. f. M. 148 (1917).} ergibt.

Zu dieser Einordnung führt die Deutung der Normalform in den $t_{ik}$. Ersetzt man nämlich die \glqq{}Komplexkoordinaten\grqq{} $t_{ik}$ durch die \glqq{}Linienkoordinaten\grqq{}
$
        p_{ik}=(x_i y_k-x_k y_i),
$
so ist vermöge der zwischen den $p_{ik}$ bestehenden identischen Relationen die Darstellung einer Form $F(p_{ik})$ nicht mehr eindeutig. Eindeutigkeit läßt sich erzielen, wenn man verlangt, daß zwischen den Koeffizienten von $F$ \emph{dieselben} linearen Relationen bestehen wie zwischen den in $F$ auftretenden Potenzprodukten der $p_{ik}$.\srcfn{4)}{Vgl. Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie, \S~4, Abh. d. K. G. d. Wissensch. zu Göttingen 17 (1872).} Für diese Normalform $\Phi$ gilt also:
\srcnumdisplay[4.0em]{[1]}{%
\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[\text{identisch in }x,y],\quad\text{oder}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}}
\noindent wo $M$ den Modul aller identischen Relationen zwischen den $p_{ik}$ bedeutet, d. h. aus der Gesamtheit aller Formen $G(t_{ik})$ besteht, für die $G(p_{ik})$ identisch in $x,y$ verschwindet. $\Phi(t_{ik})$ ist die \glqq{}Normalform\grqq{} in Komplexkoordinaten, während die Basisfunktionen von $M$ quadratische Formen in den $t_{ik}$ werden. Durch Iteration des Verfahrens in bezug auf die Faktoren dieser Basisfunktionen entsteht die vollständige Reihenentwicklung. Entsprechende Überlegungen gelten bei gleichzeitigem Auftreten der $t_i,t_{ik},t_{ikl},\ldots$.

Auf einen analogen Gedankengang läßt sich die \protect\Example{20}Entwicklung nach Polaren zurückführen. Ersetzt man nämlich etwa in einer Form $F(x,y,z)$ die drei ternären Reihen $x=(x_1,x_2,x_3),y,z$ durch solche Reihen $\xi,\eta,\zeta$, die sich linear aus nur zwei zusammensetzen lassen (etwa $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$), so wird die Darstellung von $F(\xi,\eta,\zeta)$ wieder nicht eindeutig. Man kann wieder für die Koeffizienten dieselben linearen Relationen vorschreiben, wie für die in $F$ auftretenden Potenzprodukte der $\xi,\eta,\zeta$. Da nun hier der Modul $M$ aller identischen Relationen als Basisfunktion die Determinante $\Delta=(xyz)$ \NFolio{16}{27}der drei Reihen besitzt (a. a. O. III, Hilfssatz a)), so tritt hier an Stelle von [1]:
\srcnumdisplay[4.0em]{[2]}{%
\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[\text{identisch in }x,y],\quad\text{oder}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}}
Es zeigt sich, daß $\Phi$ durch Polarenbildung entsteht (vgl. Formel (2) a. a. O.); die vollständige Reihenentwicklung ergibt sich wieder durch Iteration.

Die Bildung der Normalformen $\Phi$ ordnet sich also beidemal folgendem Problem unter: Ersetzt man in $F(z)$ die Unbestimmten $z_i$ durch Polynome $f_i(\xi)$ von Parametern $\xi$, so daß also die Darstellung $F(f_i(\xi))$ nicht mehr eindeutig wird, so soll die Eindeutigkeit dadurch festgelegt werden, daß zwischen den Koeffizienten dieselben linearen Relationen bestehen wie zwischen den in $F$ auftretenden Potenzprodukten der $f_i(\xi)$. Es wird also
\srcnumdisplay[4.0em]{[3]}{%
\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\text{identisch in }\xi],\quad\text{oder}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}}
\noindent wo $M$ den Modul aller identischen Relationen zwischen den $f_i(\xi)$ bedeutet.

Für diese Normalform $\Phi(z)$ hat nun E. Fischer in \S~11, I seiner zitierten Arbeit eine bis auf Zahlkoeffizienten \emph{explizite} Entwicklung, und zwar vermöge linearer Operationen angegeben. Zugleich hat er aber auch in der Einleitung III und in \S~6 II für die zu $M$ gehörige Differenz $F-\Phi$ -- unter Voraussetzung der Kenntnis einer Modulbasis -- einen im selben Sinn expliziten Ausdruck angegeben; und in Verbindung dieser Entwicklungen in \S~11 II die Formel [3] somit durch eine explizite Darstellung ersetzt. Dabei ist die noch offene Frage nach den Zahlkoeffizienten nach \S~12 derselben Arbeit identisch mit dem Aufsuchen der Eigenwerte und Eigenfunktionen der linearen Operationen (Formel 82).

Ich spezialisiere nun in 1. die Fischerschen Formeln auf den Fall der Reihenentwicklung nach Polaren und gewinne daraus durch Iteration die Reihenentwicklung. Die Operation zur Bestimmung von $\Phi$ geht dabei in \emph{bestimmte} Polarprozesse über, was erheblich genauer ist als die oben angegebene, bisher bekannte Fassung. Bei der Operation zur Bestimmung von $F-\Phi$ tritt die Multiplikation mit der Determinante $\Delta$ und der $\Omega$-Prozeß gemischt auf. Um auf die gewöhnliche, nicht explizite Form zu kommen, ist noch die Bemerkung zu machen, daß $\Omega\Delta$ sich durch Polarprozesse ausdrücken läßt.

An dieser Stelle sei noch eine Berichtigung zugefügt. Ich habe a. a. O. (S. 101, Z. 6 v. o.) versehentlich die nur im binären Gebiet geltende identische Umformung
        -- $\Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$ --
\NFolio{16}{28}als allgemeingültig angenommen und damit den Übergang von der Fundamentalformel (2), die den Ausdruck für die Normalform $\Phi$ in [2] gibt, auf die Reihenentwicklung (3) gemacht. Die dortigen Überlegungen ergeben also nur die Formel (2), und als Spezialfall davon den Reduktionssatz (1); reichen aber, da ein expliziter Ausdruck für die Differenz $F-\Phi$ fehlt, zur Begründung der Reihenentwicklung nicht aus.

In 2. erhalte ich ebenso durch Spezialisierung die Normalform $\Phi(t_{ik})$ von [1]; allgemeiner die Normalform $\Phi(t_i,t_{ik},t_{ikl},\ldots)$, was auf bekannte explizite Formeln führt. Da aber die Aufstellung der vollständigen Reihenentwicklung die Kenntnis einer Modulbasis von $M$ verlangt, ist hier der invariantentheoretische Weg (vgl. die angeführte Literatur) vorzuziehen, der diese Kenntnis nicht verlangt, sondern im Gegenteil vermöge der Reihenentwicklung eine Modulbasis liefert.

1. Nach Fischer, \S~11 (Formel (19) und folgende Zeilen) wird die Normalform $\Phi(z)$ von [3] -- (dort $N(\zeta)$) -- gegeben durch:
\srcnumdisplay[4.0em]{[4]}{%
        \Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),}
\noindent wo die Konstanten $a_1\ldots a_r$ dem Koeffizientenbereich der $f(\xi)$ angehören und nur vom \emph{Grade} von $F(z)$ abhängen; der Operator $S$ ist definiert durch
\srcnumdisplay[4.0em]{[5]}{%
\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}}
\srcfntext{5)}{Vgl. Formel (75). Im Falle von [3] läuft die Summe $\alpha$ über \emph{alle} Potenzprodukte $p$-ter Dimensionen, und (75) spezialisiert sich daher zu [5].}
Faßt man in [2] $F$ als Form $p$-ter Dimension in $z$ allein auf, so spezialisiert sich $f_i(\xi)$ zu $\lambda_1x_i+\lambda_2y_i$; somit kommt:
\[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y);\quad
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\]
oder in Polarprozessen geschrieben (vgl. a. a. O. II, 2. u. 3.; auch für die abkürzende Bezeichnung):
\srcnumdisplay[4.0em]{[6]}{%
        SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_3y)\frac{\p}{\p z}\right]^p\Sic{137} F(x,y,z),}
\emph{Durch} [4] \emph{und} [6] \emph{ist der gewünschte explizite Ausdruck für} $\Phi(x,y,z)$ \emph{gegeben}; $\Phi(x,y,z)$ ordnet sich zugleich der am Anfang erwähnten allgemeinen Form ($\sum PH$ in (2), a. a. O.) -- Polaren von Ausdrücken, die nur von 2 Reihen abhängen und aus $F$ durch Polarprozesse gewonnen werden -- unter. Die noch unbestimmten Koeffizienten $a_i$ sind \emph{rationale} Zahlen; da hier die $f_i(\xi)$ ganzrationale Zahlkoeffizienten besitzen. Schreibt man [2] in der Form:
\srcnumdisplay[4.0em]{[2a]}{%
        F=\Phi+\Delta F_1,}
\noindent so kommt durch Spezialisierung der bei Fischer in der Einleitung III und in \S~6 II (S. 41) angegebenen Formel
\srcnumdisplay[4.0em]{[7]}{%
        F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],}
\srcfntext{6)}{Diese spezialisierte Formel benutzt Kerim in seiner demnächst erscheinenden Erlanger Dissertation in der Anwendung auf \glqq{}Trägheitsformen\grqq{}.}
wo wieder die $\alpha_i$ \NFolio{16}{29}rationale, nur vom Grad von $F$ abhängende Zahlen sind.

Die Iteration führt zu:
\[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\]
wo jeweils die $\Phi_i$ die den $F_i$ entsprechenden Normalformen sind. Da die $F_i$ in $z$ vom Grade $(p-i)$ sind, kommt nach [4] und [6]:
\srcnumdisplay[4.0em]{\vspace*{1.45em}[8]}{%
\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i;\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_3y)\frac{\p}{\p z}\right]^{p-i}\Sic{138}F_i.
\end{gathered}}
Der Formel [7] entspricht:
\[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{und durch Iteration}
\]
\srcnumdisplay[4.0em]{[9]}{%
\begin{gathered}
{}=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        \beta_\rho\Sic{139}\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F\\
(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\end{gathered}}
\emph{Vermöge} [8] \emph{und} [9] \emph{ist in der Reihenentwicklung}
\[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots\Delta^p\Phi_p\Sic{140}
\]
\emph{die im angegebenen Sinn explizite Darstellung erreicht.}

Wendet man auf [7] die identische Umformung: --- $\Omega\Delta F=PF$ --- an, wo $P$ Polarprozesse bedeuten,\srcfn{7)}{Vgl. etwa F. Mertens, Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten, Monatsh. f. Math. u. Phys. 4, Formel (5).} so kommt, wegen der Vertauschbarkeit dieser Prozesse mit dem $\Omega$-Prozeß, die bekannte Formel:
\[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF,
\]
und daraus folgt in Verbindung mit [8] oder mit den Überlegungen a. a. O. die bekannte Fassung der Reihenentwicklung, wie etwa in (3) a. a. O. Handelt es sich um $n$ Reihen von $n$ Variabeln, $x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$; so wird entsprechend:
$
        f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)};
$
und ebenso ist $\Delta$ und $\Omega$ für $n$ Reihen zu definieren.

2. Für die Normalform der $F(t_i,t_{ik},t_{ikl},\ldots)$ sind die $f_i(\xi),f_{ik}(\xi),\ldots$ gegeben durch die ein-, zwei- bis $(n-1)$-reihigen Determinanten
\[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\]
Somit kommt als Spezialisierung von [5]:
\[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr);\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\]
wo $\lambda_1,\lambda_2\ldots$ die Gradzahlen in $t_i,t_{ik},\ldots$ bedeuten.

Aus \NFolio{16}{30}invariantentheoretischen Überlegungen (es lassen sich nämlich alle Invarianten von $F$, die linear in den Koeffizienten sind, linear zusammensetzen aus $F$ und aus Formen aus $M$, also insbesondere auch das nicht zu $M$ gehörende $SF$)\srcfn{8)}{Dies folgt etwa aus \S~6 und \S~7, 2. meiner zitierten Arbeit \glqq{}Zur Invariantentheorie der Formen von $n$ Variabeln\grqq{}.} folgt hier die Kongruenz: $\Phi\equiv a_1SF\modu{M}$, und wegen der Normalformeigenschaft daraus anstelle von [4] die einfache Relation:
\srcnumdisplay[4.0em]{[10]}{\Phi=a_1SF=a_1S\Phi.}
Die zweite Gleichung gilt, da die Anwendung von $S$ jede Form aus $M$ zum Verschwinden bringt. Formel [10] zeigt, daß die Normalform $\Phi$ selbst zugleich Eigenfunktion ist; und zwar gibt es nach der obigen Invariantenüberlegung keine weiteren Eigenfunktionen, die zugleich Invarianten von $F$ sind (vgl. zu [10] Deruyts, Formel (10) und (10')).

\begin{center}
\textbf{Berichtigungen.}
\end{center}

1. In der Arbeit \glqq{}Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen\grqq{} (Math. Ann. 77) ist Seite 121, Zeile 8 von oben, Z. 9 v. o. und Z. 11 v. u. der Körper $(H,Y)$ zu ersetzen durch den \glqq{}Körper $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$, wo $Y',\ldots,Y^{(\lambda_0-1)}$ die Konjugierten von $Y$ inbezug auf $H$ bedeuten.\grqq{} Entsprechend ist S. 120, Z. 5 v. o. u. S. 121, Z. 9 von o. $(H,y)$ zu ersetzen durch $(H,y,y',\ldots,y^{(\lambda_0-1)})$.

2. In der Arbeit \glqq{}Gleichungen mit vorgeschriebener Gruppe\grqq{} (Math. Ann. 78) muß es bei der Formulierung des Hilbertschen Irreduzibilitätssatzes -- S. 222, Z. 3 v. u. -- anstatt \glqq{}Zahlkörper $\Omega$\grqq{} genauer heißen: \glqq{}\emph{endlicher algebraischer} Zahlkörper $\Omega$\grqq{}, worauf mich Herr Ostrowski aufmerksam macht. In der Tat ist ja etwa in bezug auf den Körper \emph{aller} algebraischen Zahlen die Gruppe jeder Gleichung mit algebraischen Zahlkoeffizienten die identische. -- Entsprechend ist in der Einleitung unter \glqq{}beliebiger Rationalitätsbereich\grqq{} zu verstehen ein endlicher algebraischer Zahlkörper, dem noch endlich viele Parameter adjungiert werden können, oder einer der so entstehenden Zwischenkörper.

\begin{center}
(Angenommen September 1919.)
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{11. Sitzung Freitag, den 23. September 1921, vormittags 11 Uhr.}\\
(Vorsitz Loewy.)
\end{center}

\begin{center}
\textbf{1. E. Noether: Über eine Arbeit des im Kriege gefallenen K. Hentzelt zur Eliminationstheorie.}
\end{center}

Kurt Hentzelt ist seit Oktober 1914 vor Dixmuiden vermißt und muß zu den Toten gezählt werden. Die wesentlichsten Teile seiner Erlanger Dissertation -- die er lückenlos aufgebaut, aber fast unverständlich dargestellt, hinterlassen hat -- will ich demnächst in freier Bearbeitung in den Mathematischen Annalen veröffentlichen.

Es handelt sich um das \srcspaced{allgemeine Problem der Eliminationstheorie}, die gemeinsamen Nullstellen aller Polynome eines Ideals $\mathfrak M$ aus Polynomen zu bestimmen. Unterwirft man die Veränderlichen vorher einer linearen Transformation mit unbestimmten Koeffizienten, so läßt das Hauptresultat sich so aussprechen:

\srcspaced{Dem Ideal $\mathfrak M$ läßt sich eindeutig eine Resultantenform zuordnen:
$
R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\ldots R^{(i)}(x_i\ldots x_n)\ldots R^{(n)}(x_n)\equiv 0(\mathfrak M)$,
derart, daß $R_{\mathfrak M}$ für alle Nullstellen von $\mathfrak M$ und nur für diese verschwindet. Ist $\mathfrak N$ ein Teiler von $\mathfrak M$, und stimmen $R_{\mathfrak N}$ und $R_{\mathfrak M}$ überein, so stimmen auch $\mathfrak N$ und $\mathfrak M$ selbst überein.}

Der zweite Teil des Satzes zeigt, daß die Resultantenform die Nullstellen in \srcspaced{charakteristischer Multiplizität} liefert. Er beruht darauf, daß sich $\mathfrak M$ als Linearformenmodul in den Potenzprodukten von $x_1,\ldots x_{i-1}$ auffassen läßt; die einzelnen Faktoren $R^{(i)}(x_i\ldots x_n)$ von $R_{\mathfrak M}$ werden dann die Normen des jeweiligen \glqq{}Grundmoduls\grqq{} nach diesem Modul, wenn $x_{i+1},\ldots x_n$ dem Koeffizientenbereich adjungiert ist. Zieht man die abstrakte Idealtheorie heran, so ergibt sich hierfür die folgende Deutung: Ist $\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots\mathfrak Q_r]=[\mathfrak Q,\mathfrak L]$ eine Zerlegung von $\mathfrak M$ in primäre Ideale $\mathfrak Q_\lambda$, $\mathfrak L$ das Komplement von $\mathfrak Q$, so entspricht dem Ideal $\mathfrak Q$ ein primärer Faktor $Q^{(i)}(x_i\ldots x_n)$ von $R^{(i)}(x_i\ldots x_n)$, der im oben angegebenen Sinn die Norm von $\mathfrak L$ nach $\mathfrak Q$ darstellt.

\PaperStart{19}{1921}{Idealtheorie in Ringbereichen}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries Idealtheorie in Ringbereichen.\par}
\vspace{0.7em}
Von\par
\vspace{0.25em}
Emmy Noether in Göttingen.\par\smallskip\emph{Math. Ann. 83 (1921), S.~24--66}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries Inhaltsverzeichnis.}
\end{center}
\noindent \Historic{19-0}{Einleitung.}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{\S~1. \textbf{Ringbereich, Ideal, Endlichkeitsbedingung.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{\S~2. \textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{\S~3. \textbf{Anzahlgleichheit der Komponenten bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{\S~4. \textbf{\protect\Example{78}Primäre Ideale. Eindeutigkeit der zugehörigen \protect\Example{77}Primideale bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{\S~5. \textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen. Eindeutigkeit der zugehörigen Primideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{\S~6. \textbf{Eindeutige Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von relativprim-irreduziblen Idealen.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{\S~7. \textbf{Eindeutigkeit der isolierten Ideale.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{\S~8. \textbf{Eindeutige Darstellung eines Ideals als Produkt von teilerfremd-irreduziblen Idealen.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{\S~9. \textbf{Ausdehnung der Untersuchung auf Moduln. Anzahlgleichheit der Komponenten bei Zerlegungen in irreduzible Moduln.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{\S~10. \textbf{Spezialfall des Polynombereiches.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{\S~11. \textbf{Beispiele aus der Zahlentheorie und der Theorie der Differentialausdrücke.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{\S~12. \textbf{Beispiel aus der Elementarteilertheorie.}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}Einleitung.}\end{center}\nopagebreak[4]
Den Inhalt der vorliegenden Arbeit bildet die \emph{Übertragung der Zerlegungssätze der ganzen rationalen Zahlen, bzw. der Ideale in algebraischen Zahlkörpern, auf Ideale in beliebigen Integritäts-, allgemeiner Ringbereichen}. Zum Verständnis \NFolio{19}{25}dieser Übertragung seien vorerst für die ganzen rationalen Zahlen die Zerlegungssätze etwas abweichend von der üblichen Formulierung angegeben.

Faßt man in
\[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\]
die Primzahlpotenzen $q_i$ als Komponenten der Zerlegung auf, so kommen diesen Komponenten die folgenden charakteristischen Eigenschaften zu:

1. Sie sind \emph{paarweise teilerfremd}; aber kein $q$ ist als Produkt paarweise teilerfremder Zahlen darstellbar, also besteht in diesem Sinne Irreduzibilität. Aus der paarweisen Teilerfremdheit folgt noch, daß das Produkt $q_1\cdots q_\sigma$ gleich dem kleinsten gemeinsamen Vielfachen $[q_1\cdots q_\sigma]$ wird.

2. Je zwei der Komponenten, $q_i$ und $q_k$, sind \emph{relativprim}; d.~h. ist $b\cdot q_i$ durch $q_k$ teilbar, so ist $b$ durch $q_k$ teilbar. Auch in diesem Sinne besteht Irreduzibilität.

3. Jedes $q$ ist \emph{primär}; d.~h. ist ein Produkt $b\cdot c$ durch $q$ teilbar, aber $b$ nicht teilbar, so ist eine Potenz\footnote{Ist diese Potenz stets die erste, so handelt es sich bekanntlich um Primzahlen.} von $c$ teilbar. Die Darstellung ist ferner eine solche durch \emph{größte primäre Komponenten}, da das Produkt zweier verschiedener $q$ nicht mehr primär ist. Auch in bezug auf die Zerlegung in größte primäre Komponenten sind die $q$ irreduzibel.

4. Jedes $q$ ist \emph{irreduzibel} in dem Sinne, daß es sich nicht als kleinstes gemeinsames Vielfaches von zwei echten Teilern darstellen läßt.

Der Zusammenhang dieser primären Zahlen $q$ mit den Primzahlen $p$ besteht darin, daß es zu jedem $q$ ein und (vom Vorzeichen abgesehen) nur ein $p$ gibt, das \protect\Example{99}Teiler von $q$ ist und von dem eine Potenz durch $q$ teilbar ist: die zugehörige Primzahl. Ist $p^\varrho$ die niedrigste derartige Potenz -- $\varrho$ der Exponent von $q$ --, so wird hier insbesondere $p^\varrho$ gleich $q$. Der \emph{Eindeutigkeitssatz} läßt sich nun so aussprechen:

\emph{Bei zwei verschiedenen Zerlegungen einer ganzen rationalen Zahl in die irreduziblen, größten \protect\Example{79}primären Komponenten $q$ stimmen die Anzahl der Komponenten, die zugehörigen Primzahlen (bis auf das Vorzeichen) und die Exponenten überein. Wegen $p^\varrho=q$ folgt hieraus auch das Übereinstimmen der $q$ selbst (bis auf das Vorzeichen).}

Die durch das Vorzeichen gegebene Unbestimmtheit wird bekanntlich aufgehoben, wenn man statt der Zahlen die aus ihnen abgeleiteten Ideale (alle \NFolio{19}{26}durch $a$ teilbaren Zahlen) betrachtet; dann gilt die Formulierung genau so für die eindeutige Zerlegung der Ideale der (endlichen) algebraischen Zahlkörper in Primidealpotenzen.

Im folgenden wird nun (\S~1) ein allgemeiner Ringbereich zugrunde gelegt, der nur der \emph{Endlichkeitsbedingung} genügen muß, daß jedes Ideal des Bereichs eine endliche Idealbasis besitzt. Ohne eine solche Endlichkeitsbedingung brauchten nämlich keine irreduziblen und Prim-Ideale zu existieren, wie der Bereich \emph{aller} ganzen algebraischen Zahlen zeigt, in dem es keine Zerlegung in Primideale gibt.

Es zeigt sich, daß -- entsprechend den vier charakteristischen Eigenschaften der Komponenten $q$ -- im allgemeinen \emph{vier getrennte Zerlegungen existieren, die jeweils durch Unterspaltung auseinander hervorgehen}. Dabei handelt es sich bei der Zerlegung in teilerfremd-irreduzible Ideale um eine Produktdarstellung, bei den übrigen drei Zerlegungen um eine reduzierte (\S~2) Darstellung als kleinstes gemeinsames Vielfaches. Auch der Zusammenhang zwischen primärem Ideal -- auch die irreduziblen Ideale sind primär -- und zugehörigem Primideal bleibt erhalten: Zu jedem primären Ideal $\ideal Q$ ist eindeutig ein zugehöriges Primideal $\ideal P$ bestimmt, das Teiler von $\ideal Q$ ist, und von dem eine Potenz durch $\ideal Q$ teilbar wird. Ist $\ideal P^\varrho$ die niedrigste derartige Potenz -- $\varrho$ der Exponent von $\ideal Q$ --, so braucht aber hier $\ideal P^\varrho$ nicht mit $\ideal Q$ übereinzustimmen. Der \emph{Eindeutigkeitssatz} spricht sich nun so aus:

\emph{Die Zerlegungen 1 und 2 sind eindeutig; bei zwei verschiedenen Zerlegungen 3 oder 4 stimmen die Anzahl der Komponenten und die zugehörigen Primideale überein}\footnote{Vermutlich gilt darüber hinaus auch das Übereinstimmen der Exponenten, und noch allgemeiner die Isomorphie entsprechender Komponenten.}\emph{; die unter den Komponenten auftretenden isolierten Ideale (\S~7) sind eindeutig bestimmt.}

Zum Beweise der Zerlegungssätze wird aus der Endlichkeitsbedingung der zuerst von Dedekind für endliche Zahlenmoduln ausgesprochene \glqq{}Satz von der endlichen Kette\grqq{} gefolgert und daraus die Darstellung 4 eines jeden Ideals als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen abgeleitet. Durch Umformung des Begriffs der Reduzibilität einer Komponente ergibt sich daraus der grundlegende \emph{Eindeutigkeitssatz für die Zerlegung 4 in irreduzible Ideale}. Durch Zusammenfassen von je endlich vielen Komponenten wird zu den übrigen Zerlegungen aufgestiegen, deren Eindeutigkeitssätze sich als Folge von Eindeutigkeitssatz 4 ergeben.

Schließlich wird gezeigt (\S~9), daß die Darstellung durch endlich viele irreduzible \NFolio{19}{27}Komponenten auch unter geringeren Voraussetzungen statthat; die Kommutativität des Ringbereiches ist nicht erforderlich, und es genügt, an Stelle eines Ideals einen \protect\Example{66}Modul in bezug auf den Bereich zu betrachten. In diesem allgemeineren Fall gilt noch die \emph{Anzahlgleichheit der Komponenten} bei zwei verschiedenen Zerlegungen, während die Begriffe prim und primär an Kommutativität und Idealbegriff gebunden sind; dagegen bleibt der Begriff teilerfremd bei Idealen in nichtkommutativen Bereichen erhalten.

Der einfachste Ringbereich, für den tatsächlich die vier getrennten Zerlegungen auftreten, ist der Bereich aller Polynome von $n$ Variablen mit beliebigen komplexen Koeffizienten. Die einzelnen Zerlegungen lassen sich hier irrational durch das Verhalten der algebraischen Gebilde deuten, und der Eindeutigkeitssatz für die zugehörigen Primideale entspricht dem Fundamentalsatz der Eliminationstheorie von der eindeutigen Zerlegbarkeit der algebraischen Gebilde in irreduzible. Weitere Beispiele sind gegeben durch alle endlichen Integritätsbereiche aus Polynomen (\S~10). Aber auch der einfache Bereich aller geraden Zahlen, allgemeiner aller durch eine feste Zahl teilbaren Zahlen, bietet schon ein Beispiel von teilweise getrennten Zerlegungen (\S~11). Ein Beispiel der Idealtheorie in nichtkommutativen Bereichen liefert die Elementarteilertheorie (\S~12), wo eindeutige Zerlegung in irreduzible Ideale, bzw. Klassen besteht. Diese irreduziblen Klassen charakterisieren vollständig die irreduziblen Bestandteile der Elementarteiler, können vielleicht für Bereiche, wo die gewöhnliche Elementarteilertheorie versagt, als deren Äquivalent angesehen werden.

Über die vorhandene Literatur ist das Folgende zu bemerken: Die Zerlegung in \emph{größte primäre Ideale} ist für den Polynombereich mit beliebigen komplexen bzw. ganzzahligen Koeffizienten von Lasker gegeben, von Macaulay in einzelnen Punkten weitergeführt.\footnote{E. Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), S. 20, Satz VII und XIII. -- F. S. Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), S. 66.} Beide stützen sich auf die Eliminationstheorie, benutzen also die Tatsache, daß ein Polynom sich eindeutig als Produkt von irreduziblen Polynomen darstellen läßt. Tatsächlich sind die Zerlegungssätze für Ideale von dieser Voraussetzung unabhängig, wie die Idealtheorie in algebraischen Zahlkörpern vermuten läßt und wie die vorliegende Arbeit zeigt. Auch das primäre Ideal ist bei Lasker und Macaulay unter Zugrundelegung von Begriffen aus der Eliminationstheorie definiert.

Die Zerlegung in \emph{irreduzible} Ideale und die in \emph{relativprim-irreduzible} \NFolio{19}{28}scheint in der Literatur auch für den Polynombereich nicht bemerkt; nur bei Macaulay findet sich eine Bemerkung über die Eindeutigkeit der isolierten primären Ideale.

Die Zerlegung in \emph{teilerfremd-irreduzible} Ideale ist für den Polynombereich von Schmeidler\footnote{W. Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), S. 29.} gegeben, unter Benutzung der Eliminationstheorie für den Endlichkeitsnachweis. Doch ist hier der Eindeutigkeitssatz nur für Klassen von Idealen, nicht für die Ideale selbst ausgesprochen. Dieser letztere Eindeutigkeitssatz findet sich in einer gemeinsamen Arbeit,\footnote{E. Noether -- W. Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), S. 1.} wo es sich um Ideale in nichtkommutativen Polynombereichen handelt. Hier wird nur von der endlichen Idealbasis Gebrauch gemacht, Sätze und Methoden bleiben also für allgemeine Ringbereiche bestehen, lassen sich durch die vorliegende Arbeit in bezug auf die Anzahlgleichheit verschärfen (\S~11). Die vorliegenden Untersuchungen stellen eine starke Verallgemeinerung und Weiterentwicklung der diesen beiden Arbeiten zugrunde liegenden Begriffsbildungen dar. Das Wesentliche der beiden Arbeiten ist der Übergang von der Darstellung als kleinstes gemeinsames Vielfaches zu einer additiven Zerlegung des Systems der Restklassen. Hier wird der einfacheren Darstellung halber wieder beim kleinsten gemeinsamen Vielfachen geblieben; der additiven Zerlegung entspricht dann die Umformung des Begriffs der Reduzibilität in eine Eigenschaft des Komplements (\S~3). Doch lassen sich nach Überlegungen, die wesentlich denen der gemeinsamen Arbeit entsprechen, alle angegebenen Sätze auch als additive Zerlegungssätze für das System der Restklassen und gewisser Teilsysteme auffassen. Dieses System der Restklassen bildet einen Ring von gleicher Allgemeinheit wie der ursprünglich zugrunde gelegte; es kann nämlich jeder Ring aufgefaßt werden als System der Restklassen desjenigen Ideals, das der Gesamtheit der identischen Relationen zwischen den Ringelementen entspricht; oder auch einem Teilsystem dieser Relationen, indem man die übrigen Relationen auch im Bereich als erfüllt annimmt.

Diese Bemerkung gibt auch die Einordnung der Arbeiten von Fraenkel.\footnote{A. Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), S. 139. Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitationsschrift, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), S. 121.} Fraenkel betrachtet additive Zerlegungen von Ringen, die solchen einschränkenden Bedingungen unterworfen werden (Existenz regulärer Elemente, Division durch diese, Zerlegbarkeitsbedingung), daß für das entsprechende Ideal die vier Zerlegungen zusammenfallen. Wegen dieses Zusammenfallens \NFolio{19}{29}bedeutet auch seine Endlichkeitsbedingung, daß das Ideal nur endlich viele echte Teiler besitzen soll -- von der übrigens teilweise abgesehen wird --, keine stärkere Einschränkung als unsere. Der Ausgangspunkt Fraenkels ist durch die andersartigen, im wesentlichen algebraischen Ziele seiner Arbeiten bedingt; durch algebraische Erweiterung gelangt er dann zu allgemeineren Ringen mit weniger einschränkenden Bedingungen.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{Ringbereich, Ideal, Endlichkeitsbedingung.}
\end{center}\nopagebreak[4]

\textbf{1.} Der zugrunde gelegte Bereich $\Sigma$ sei ein (kommutativer) \emph{Ring} in abstrakter Definition\footnote{Die Definition ist der Fraenkelschen Habilitationsschrift entnommen, unter Weglassung dessen einschränkender Bedingungen 6, I und II; dafür mußte das kommutative Gesetz der Addition mit aufgenommen werden. Es handelt sich also um die den Körper definierenden Gesetze unter Weglassung der Umkehrbarkeit der Multiplikation.}; d.~h. $\Sigma$ bestehe aus einem System von Elementen $a,b,c,\ldots,f,g,h,\ldots$, in dem eine den üblichen Bedingungen genügende Relation als \emph{Gleichheit} definiert ist; und in dem durch zwei Operationen (Verknüpfungsarten), \emph{Addition} und \emph{Multiplikation}, aus je zwei Ringelementen $a$ und $b$ stets eindeutig je ein drittes als Summe $a+b$ und als Produkt $a\cdot b$ gewonnen wird. Der Ring und die sonst ganz willkürlichen Operationen müssen dabei den folgenden Gesetzen genügen:
\begin{enumerate}
\item \emph{Dem assoziativen Gesetz der Addition: $(a+b)+c=a+(b+c)$.}
\item \emph{Dem kommutativen Gesetz der Addition: $a+b=b+a$.}
\item \emph{Dem assoziativen Gesetz der Multiplikation: $(a\cdot b)\cdot c=a\cdot(b\cdot c)$.}
\item \emph{Dem kommutativen Gesetz der Multiplikation: $a\cdot b=b\cdot a$.}
\item \emph{Dem distributiven Gesetz: $a\cdot(b+c)=a\cdot b+a\cdot c$.}
\item \emph{Dem Gesetz der unbeschränkten und eindeutigen Subtraktion.} Es gibt in $\Sigma$ ein einziges Element $x$, das die Gleichung $a+x=b$ befriedigt. (Man bezeichnet $x=b-a$.)
\end{enumerate}
Aus diesen Eigenschaften folgt die Existenz der Null; ein Ring braucht aber keine Einheit zu besitzen; und es kann das Produkt zweier Elemente verschwinden, ohne daß ein Faktor verschwindet. Ringe, für die aus dem Verschwinden eines Produktes stets das Verschwinden eines Faktors folgt, und die außerdem eine Einheit besitzen, werden als \emph{eigentliche Integritätsbereiche} bezeichnet. Für die endliche Summe $a+a\ldots+a$ führen wir die übliche abkürzende Bezeichnung $na$ ein, wobei die ganzen Zahlen $n$ lediglich als abkürzende Zeichen, nicht als Ringelemente zu betrachten sind, und durch $a=1\cdot a$, $na+a=(n+1)a$ rekurrierend definiert sind.

\textbf{2.} Unter einem \emph{Ideal} $\ideal M$\footnote{Ideale werden mit großen deutschen Buchstaben bezeichnet. $\ideal M$ soll an das Beispiel des gewöhnlich als \glqq{}Modul\grqq{} oder Formenmodul bezeichneten Ideals aus Polynomen erinnern. Übrigens benutzen die \S\S~1--3 nur die Modul- und nicht die Idealeigenschaft; vgl. dazu \S~9.} in $\Sigma$ \NFolio{19}{30}werde ein System von Elementen aus $\Sigma$ verstanden, das den beiden Bedingungen genügt:
\begin{enumerate}
\item \emph{$\ideal M$ enthält neben $f$ auch $a\cdot f$, wo $a$ ein beliebiges Element aus $\Sigma$ ist.}
\item \emph{$\ideal M$ enthält neben $f$ und $g$ auch die Differenz $f-g$}; also neben $f$ auch $nf$ für jede ganze Zahl $n$.
\end{enumerate}
Ist $f$ Element von $\ideal M$, so drücken wir das wie üblich durch $f\equiv0(\ideal M)$ aus; und sagen, \emph{$f$ ist durch $\ideal M$ teilbar}. Ist jedes Element von $\ideal N$ zugleich Element von $\ideal M$, also teilbar durch $\ideal M$, so sagen wir: \emph{$\ideal N$ ist durch $\ideal M$ teilbar}; in Zeichen: $\ideal N\equiv0(\ideal M)$. $\ideal M$ heißt \emph{echter Teiler} von $\ideal N$, wenn es von $\ideal N$ verschiedene Elemente enthält, also nicht umgekehrt durch $\ideal N$ teilbar ist. Aus $\ideal N\equiv0(\ideal M)$; $\ideal M\equiv0(\ideal N)$ folgt $\ideal N=\ideal M$.

Auch die übrigen bekannten Begriffe bleiben wörtlich erhalten. Unter dem \emph{\protect\Example{40}größten gemeinsamen Teiler} zweier Ideale $\ideal A$ und $\ideal B$ -- $\ideal D=(\ideal A,\ideal B)$ -- verstehen wir die Gesamtheit der Elemente, die sich in der Form $a+b$ darstellen lassen, wo $a$ alle Elemente aus $\ideal A$, $b$ alle aus $\ideal B$ durchläuft; $\ideal D$ wird wieder ein Ideal. Ebenso ist der größte gemeinsame Teiler von unendlich vielen Idealen -- $\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$ -- definiert als Gesamtheit der Elemente $d$, die sich darstellen lassen als Summe der Elemente von jeweils endlich vielen Idealen: $d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$; auch hier wird $\ideal D$ wieder ein Ideal.

Enthält das Ideal $\ideal M$ insbesondere eine endliche Anzahl von Elementen $f_1,f_2,\ldots,f_\varrho$ derart, daß
\[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{d. h.}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\]
wird für jedes $f\equiv0(\ideal M)$, wobei die $a_i$ Größen des \emph{Ringbereiches}, die $n_i$ ganze Zahlen sind, so wird $\ideal M$ als \emph{endliches Ideal} bezeichnet; $f_1,\ldots,f_\varrho$ als eine \emph{\protect\Example{45}Idealbasis}.

Wir legen nun im folgenden nur \emph{solche Ringe $\Sigma$ zugrunde, die die {\textls[25]{Endlichkeitsbedingung}} erfüllen: Jedes Ideal in $\Sigma$ ist ein endliches, besitzt also eine Idealbasis.}

\textbf{3.} Aus der Endlichkeitsbedingung folgt direkt der allen folgenden Überlegungen zugrunde liegende

\textbf{Satz I} (\emph{\protect\Example{93}Satz von der endlichen Kette})\footnote{Zuerst ausgesprochen für Zahlenmoduln von Dedekind: Zahlentheorie, Suppl. XI, \S~172, Satz VIII (4. Auflage); unser Beweis und die Bezeichnung \glqq{}Kette\grqq{} ist von dort übernommen. Für Ideale aus Polynomen bei Lasker, a.~a.~O. S. 56 (Hilfssatz). Der Satz findet aber in beiden Fällen nur vereinzelte Anwendung. Unsere Anwenwendungen\Sic{141} beruhen durchweg auf dem \emph{Auswahlpostulat}.}: \emph{Ist $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ ein abzählbar unendliches System von Idealen in $\Sigma$, von denen jedes durch das folgende teilbar ist, so sind von einem endlichen Index $n$ an alle Ideale identisch, $\ideal M_n=\ideal M_{n+1}=\cdots$. \textup{M.~a.~W.:} Bildet $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ eine einfach geordnete Kette von Idealen derart, daß jedes Ideal ein echter Teiler des unmittelbar vorangehenden ist, so bricht die Kette im Endlichen ab.}

Es sei nämlich $\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$ \NFolio{19}{31}der größte gemeinsame Teiler des Systems und $f_1\ldots f_k$ eine infolge der Endlichkeitsbedingung stets existierende Basis von $\ideal D$. Dann folgt aus der Teilbarkeitsvoraussetzung, daß jedes Element von $\ideal D$ zugleich Element eines Ideals der Kette ist; denn aus
\[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\]
folgt $g\equiv0(\ideal M_s)$ und also $f\equiv0(\ideal M_s)$. Entsprechendes gilt, wenn $f$ Summe von mehreren Bestandteilen ist. Es gibt also auch einen endlichen Index $n$, derart, daß
\[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\]
Da umgekehrt $\ideal M_n\equiv0(\ideal D)$, so wird $\ideal M_n=\ideal D$; und da weiter
\[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\]
so wird auch $\ideal M_{n+i}=\ideal D=\ideal M_n$ für jedes $i$, womit der Satz bewiesen ist.

Es sei bemerkt, daß aus diesem Satz umgekehrt wieder die Existenz der Idealbasis folgt, so daß die \emph{Endlichkeitsbedingung auch in dieser basisfreien Form} hätte ausgesprochen werden können.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen.}
\end{center}\nopagebreak[4]

Das \emph{\protect\Example{56}kleinste gemeinsame Vielfache} $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$ der Ideale $\ideal B_1,\ideal B_2,\ldots,\ideal B_k$ sei wie üblich definiert als Gesamtheit der Elemente, die sowohl durch $\ideal B_1$, wie durch $\ideal B_2$, $\ldots$ wie durch $\ideal B_k$ teilbar sind; in Zeichen:
\[
 \text{aus } f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{folgt: }\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k])
\]
und umgekehrt. Das kleinste gemeinsame Vielfache wird wieder ein Ideal; die Ideale $\ideal B_i$ bezeichnen wir auch als \emph{Komponenten der Zerlegung}.

\textbf{Definition I.} \emph{Eine Darstellung $\ideal M=[\ideal B_1\cdots\ideal B_k]$ heißt reduzierte Darstellung, wenn kein $\ideal B_i$ im kleinsten gemeinsamen Vielfachen $\ideal A_i$ der übrigen Ideale aufgeht, und wenn kein $\ideal B_i$ sich durch einen echten Teiler ersetzen läßt\footnote{Ein Beispiel einer nicht reduzierten Darstellung ist: $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$ für jeden Exponenten $\lambda\ge2$; die $\lambda=1$ entsprechende Darstellung $[(x),(x^2,y)]$ ist eine zugehörige reduzierte. (Diese Darstellung gab mir der im Krieg gefallene K. Hentzelt als einfachstes Beispiel einer nicht eindeutigen Zerlegung in primäre Ideale an.)}. Sind die Bedingungen nur für das Ideal $\ideal B_i$ erfüllt, so \NFolio{19}{32}heißt die Darstellung reduziert in bezug auf $\ideal B_i$. Das kleinste gemeinsame Vielfache $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$ wird als Komplement von $\ideal B_i$ bezeichnet. Darstellungen, bei denen nur die erste Bedingung erfüllt ist, heißen kürzeste Darstellungen.}

Es genügt nun, sich bei der Darstellung eines Ideals als kleinstes gemeinsames Vielfaches auf reduzierte Darstellungen zu beschränken, nach

\textbf{Hilfssatz I.} \emph{Jede Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich vielen Idealen läßt sich auf mindestens eine Art durch eine reduzierte Darstellung ersetzen; eine solche Darstellung läßt sich insbesondere erreichen durch sukzessive Zerlegung.}

Sei nämlich $\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$ eine beliebige Darstellung von $\ideal M$, so lassen wir der Reihe nach diejenigen $\ideal B_i^*$ fort, die im kleinsten gemeinsamen Vielfachen der stehen gelassenen aufgehen. Da die übrigen Ideale noch $\ideal M$ ergeben, ist in der so entstehenden Darstellung:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i]
\]
dann die erste Bedingung erfüllt, sie ist also eine kürzeste Darstellung; und diese Bedingung bleibt erfüllt, wenn man irgendein $\ideal B_i$ durch einen echten Teiler ersetzt. Die zweite Bedingung aber ist nach dem Satz von der endlichen Kette (Satz I) stets erfüllbar. Denn sei gesetzt:
\[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\]
wo jedes $\ideal B_i^{(\nu)}$ ein echter Teiler des unmittelbar vorangehenden ist, so muß nach diesem Satz die Kette $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$ im Endlichen abbrechen; in der Darstellung: $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$ läßt sich also $\ideal B_i^{(n)}$ durch seinen\Sic{142} echten Teiler ersetzen; und dies gilt a fortiori, wenn man $\ideal A_i$ durch einen echten Teiler ersetzt. Wendet man also das Verfahren der Reihe nach auf jedes $\ideal B_i$ an, indem man jeweils das Komplement mit den schon reduzierten $\ideal B$ bildet, so entsteht eine reduzierte Darstellung.\footnote{Daß eine solche durch die gegebene Darstellung nicht eindeutig definiert ist, zeigt das vorige Beispiel. Für $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$, wo $\lambda\ge2$, ist neben $[(x),(x^2,y)]$ auch $[(x),(x^2,\mu x+y)]$ für beliebiges $\mu$ eine reduzierte Darstellung.}

Um eine solche Darstellung sukzessiv zu gewinnen, ist zu zeigen, daß aus den einzelnen reduzierten Darstellungen:
\[
 \ideal M=[\ideal B_1,\ideal C_1],\quad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\]
folgt, daß auch die daraus entstehende Darstellung: $\ideal M=[\ideal B_1\cdots\ideal B_l\ideal C_l]$ reduziert ist. Dazu genügt es zu zeigen, daß mit den reduzierten Darstellungen:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C];\qquad
 \ideal C=[\ideal C_1,\ideal C_2]
\]
auch $\ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C_1\ideal C_2]$ reduziert ist. In der Tat geht hier nach Voraussetzung kein $\ideal B$ in \NFolio{19}{33}seinem Komplement auf; wäre dies für ein $\ideal C_i$ der Fall, so wäre gegen die Voraussetzung in der ersten Darstellung $\ideal C$ durch einen echten Teiler ersetzbar, da wegen der zweiten reduzierten Darstellung $\ideal C_1$ und $\ideal C_2$ echte Teiler von $\ideal C$ sind; die Darstellung wird also eine kürzeste. Ferner läßt sich nach Voraussetzung kein $\ideal B$ durch einen echten Teiler ersetzen; wäre dies für ein $\ideal C_i$ der Fall, so entspräche dies gegen Voraussetzung dem Ersetzen von $\ideal C$ durch einen echten Teiler, da die Darstellung für $\ideal C$ reduziert ist. Somit ist der \emph{Hilfssatz bewiesen}.

\textbf{Definition II.} \emph{Ein Ideal $\ideal M$ heißt reduzibel, wenn es als kleinstes gemeinsames Vielfaches von zwei echten Teilern darstellbar ist; im entgegengesetzten Fall heißt $\ideal M$ irreduzibel.}

Wir beweisen jetzt vermöge des Satzes I von der endlichen Kette unter Benutzung der reduzierten Darstellung

\textbf{Satz II.} \emph{Jedes Ideal ist darstellbar als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen.}\footnote{Daß eine solche Darstellung im allgemeinen nicht eindeutig ist, zeigt das vorige Beispiel: $(x^2,xy)=[(x),(x^2,\mu x+y)]$. Die beiden Komponenten sind bei beliebigem $\mu$ irreduzibel. Alle Teiler von $(x)$ sind nämlich von der Form $(x,g(y))$, wo $g(y)$ ein Polynom in $y$ bedeutet; also hat auch das kleinste gemeinsame Vielfache von zweien diese Form, wird also ein echter Teiler von $(x)$; $(x^2,\mu x+y)$ besitzt nur den \emph{einen} Teiler $(x,y)$, ist also notwendigerweise ebenfalls irreduzibel.}

Es ist nämlich ein beliebiges Ideal $\ideal M$ entweder irreduzibel; dann ist $\ideal M=[\ideal M]$ eine Darstellung, wie Satz II verlangt; oder aber es wird $\ideal M=[\ideal B_1,\ideal C_1]$, wo $\ideal B_1,\ideal C_1$ echte Teiler von $\ideal M$ sind, und wo die Darstellung nach Hilfssatz I als reduziert angenommen werden kann. Für $\ideal C_1$ gilt die gleiche Alternative; entweder es ist irreduzibel oder es gibt eine reduzierte Darstellung: $\ideal C_1=[\ideal B_2,\ideal C_2]$.

So fortfahrend erhält man die Reihe reduzierter Darstellungen:
\srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}}
In der Kette $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$ ist also jeweils $\ideal C_i$ ein echter Teiler des unmittelbar vorangehenden, und folglich bricht die Kette im Endlichen ab; es gibt einen Index $n$, so daß $\ideal C_n$ irreduzibel wird. Nach Hilfssatz I ist ferner die Darstellung $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$ reduziert; $\ideal C_n$ kann also nicht in seinem Komplement $\ideal A_n$ aufgehen, und in der Darstellung: $\ideal M=[\ideal A_n,\ideal C_n]$ ist $\ideal C_n$ durch keinen echten Teiler ersetzbar. Ersetzt man \NFolio{19}{34}nötigenfalls $\ideal A_n$ durch einen echten Teiler\footnote{Tatsächlich ist die Darstellung auch in bezug auf $\ideal A_n$ reduziert, wie in \S~3 (Hilfssatz IV) als Umkehrung von Hilfssatz I gezeigt werden wird.}, so daß die Darstellung reduziert wird, so ist damit gezeigt, daß jedes \emph{reduzible Ideal eine reduzierte Darstellung als kleinstes gemeinsames Vielfaches eines irreduziblen und eines dazu komplementären Ideals zuläßt}. In der Reihe (1) können also ohne Beschränkung der Allgemeinheit alle $\ideal B_i$ als irreduzibel angenommen werden; die Wiederholung der obigen Schlußweise ergibt die Existenz eines irreduziblen $\ideal C_n$, womit \emph{Satz} II \emph{bewiesen ist}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{Anzahlgleichheit der Komponenten bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}
\end{center}\nopagebreak[4]

Zum Beweise der Anzahlgleichheit ist vorerst die Reduzibilität bzw. Irreduzibilität eines Ideals durch Eigenschaften seines Komplementes auszudrücken nach

\textbf{Satz III}\footnote{Satz III entspricht dem Übergang von den Moduln zu den Restgruppen in den Arbeiten von Schmeidler und Noether-Schmeidler (vgl. die Einleitung). Es entspricht $\ideal A$ der Restgruppe, $\ideal N_1$ und $\ideal N_2$ den Untergruppen, in welche die Restgruppe zerlegt wird.}. \emph{Die kürzeste Darstellung $\ideal M=[\ideal A,\ideal C]$ sei reduziert in bezug auf $\ideal C$. Dann ist die notwendige und hinreichende Bedingung dafür, daß $\ideal C$ reduzibel ist, die Existenz von zwei Idealen $\ideal N_1$ und $\ideal N_2$, die echte Teiler von $\ideal M$ sind, derart, daß}
\srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.}
Hieraus folgt noch: \emph{Sind die Bedingungen (2) erfüllt, und $\ideal C$ irreduzibel, so ist mindestens ein $\ideal N_i$ kein echter Teiler von $\ideal M$; $\ideal N_i=\ideal M$.}

Es sei $\ideal C=[\ideal C_1,\ideal C_2]$, wo $\ideal C_1,\ideal C_2$ echte Teiler von $\ideal C$ seien. Dann kommt:
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\]
Hier sind die Ideale $[\ideal A,\ideal C_i]$ echte Teiler von $\ideal M$, da sonst $[\ideal A,\ideal C]$ nicht reduziert in bezug auf $\ideal C$ wäre. Da auch die Teilbarkeit durch $\ideal A$ erfüllt ist, ist die \emph{Bedingung} (2) \emph{als notwendig erwiesen}. (Die Darstellung (2) ist nicht reduziert, da ein $[\ideal A,\ideal C_i]$ durch $\ideal C_i$ ersetzbar ist.)

Sei nun umgekehrt (2) erfüllt. Wir bilden die Ideale:
\[
 \ideal C_1=(\ideal C,\ideal N_1);\qquad
 \ideal C_2=(\ideal C,\ideal N_2);\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\]
Dann ist $\ideal C$ sowohl durch $\ideal C_1$, wie durch $\ideal C_2$, also auch durch das kleinste gemeinsame Vielfache $\ideal C^*$ teilbar. Um die Teilbarkeit von $\ideal C^*$ durch $\ideal C$ zu zeigen, sei
\[
 f\equiv0(\ideal C^*);\ \text{also}\ f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2)
 \quad\text{oder auch}\quad f=c+n_1;\quad f=\bar c+n_2,
\]
wo $c,\bar c,n_1,n_2$ Größen aus $\ideal C,\ideal N_1,\ideal N_2$ sind, also insbesondere $n_i$ durch $\ideal A$ teilbar ist. Somit ist die Differenz
\[
 g=c-\bar c=n_2-n_1
\]
\NFolio{19}{35}sowohl durch $\ideal C$ wie durch $\ideal A$, also durch $\ideal M$ teilbar. Wegen $n_1=n_2+m$ ist ferner $n_1$ (ebenso $n_2$) sowohl durch $\ideal N_1$ wie durch $\ideal N_2$, also durch $\ideal M$ teilbar. Also wird
\[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\]
$\ideal C_1$ und $\ideal C_2$ sind dabei echte Teiler von $\ideal C$; denn für $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$ wäre $\ideal N_i$ durch $\ideal C$ teilbar, also wäre $\ideal N_i$ wegen der Teilbarkeit durch $\ideal A$ gleich $\ideal M$ gegen die Voraussetzung. Somit ist $\ideal C=[\ideal C_1,\ideal C_2]$ als reduzibel erkannt; \emph{Satz} III \emph{bewiesen}.

Es sei bemerkt, daß fast die gleiche Überlegung noch das folgende zeigt:

\textbf{Hilfssatz II.} \emph{Läßt sich in einer kürzesten Darstellung $\ideal M=[\ideal A,\ideal C]$, das Ideal $\ideal C$ durch einen echten Teiler ersetzen, so ist $\ideal C$ reduzibel.}

Sei also:
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\]
und sei gesetzt:
\[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\]
dann ist wieder $\ideal C$ durch $\ideal C^*$ teilbar. Aus $f\equiv0(\ideal C^*)$ folgt ferner:
\[
 f=c_1=a+c.
\]
Die Differenz $a=c_1-c$ ist also sowohl durch $\ideal A$, wie durch $\ideal C_1$, folglich durch $\ideal M$ teilbar; also wird $c_1=c+m$; $f\equiv0(\ideal C)$; $\ideal C^*=\ideal C$.\par Da sowohl $\ideal C_1$ wie $(\ideal A,\ideal C)$ nach Voraussetzung echte Teiler von $\ideal C$ sind, ist somit $\ideal C=\ideal C^*$ als reduzibel erkannt.

Ein \emph{irreduzibles} $\ideal C$ läßt sich also nicht durch einen echten Teiler ersetzen.

Es seien jetzt \emph{zwei verschiedene kürzeste Darstellungen von $\ideal M$ als kleinstes gemeinsames Vielfaches von} (\emph{endlich}) \emph{vielen irreduziblen Idealen gegeben}:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\]
Diese Darstellungen sind nach der Bemerkung zu Hilfssatz II zugleich \emph{reduziert}. Dann beweisen wir vorerst

\textbf{Hilfssatz III.} \emph{Zu jedem Komplement $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$ gibt es ein Ideal $\ideal D_j$ derart, daß $\ideal M=[\ideal A_i,\ideal D_j]$ wird.}

Setzt man nämlich: $\ideal M=[\ideal D_1,\ideal C_1]$, $\ideal C_1=[\ideal D_2,\ideal C_{12}]$ usf., so kommt:
\[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\]
\NFolio{19}{36}Hier sind für $\ideal N_1=[\ideal A_i,\ideal D_1]$, $\ideal N_2=[\ideal A_i,\ideal C_1]$ die Bedingungen (2) von Satz III erfüllt, da $\ideal M=[\ideal A_i,\ideal B_i]$ reduziert in bezug auf $\ideal B_i$ ist und die Darstellung eine kürzeste ist. Da nun $\ideal B_i$ als \emph{irreduzibel} vorausgesetzt war, muß notwendig ein $\ideal N_i$ gleich $\ideal M$ werden.

Für $\ideal N_1=\ideal M$ wäre der Hilfssatz bewiesen; für $\ideal N_2=\ideal M$ kommt entsprechend: $\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$, wo nach dem gleichen Schluß wieder eine Komponente gleich $\ideal M$ werden muß. So fortfahrend, kommt entweder: $\ideal M=[\ideal A_i,\ideal D_j]$, wo $j<l$; oder es wird $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$; wegen $\ideal C_{1\ldots l-1}=\ideal D_l$ ist damit der \emph{Hilfssatz bewiesen}.

Hieraus ergibt sich nun

\textbf{Satz IV.} \emph{Bei zwei verschiedenen kürzesten Darstellungen eines Ideals als kleinstes gemeinsames Vielfaches von irreduziblen ist die Anzahl der Komponenten die gleiche.}

Aus dem Hilfssatz ergibt sich nämlich für $i=1$:
\[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 =[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\]
Betrachtet man nun die beiden Zerlegungen:
\[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l],
\]
und wiederholt den obigen Schluß in bezug auf das Komplement $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$ von $\ideal B_2$, so kommt:
\[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
           =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k];
\]
und durch Fortsetzung des Verfahrens:
\[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\]
Da nun nach Voraussetzung die Darstellung $\ideal M=[\ideal D_1\cdots\ideal D_l]$ eine kürzeste ist, also kein $\ideal D$ weggelassen werden kann, müssen die \emph{verschiedenen} unter den $\ideal D_{j_i}$ alle $\ideal D$ erschöpfen; somit kommt: $k\ge l$. Vertauscht man im Hilfssatz und den anschließenden Schlüssen durchweg die $\ideal B$ mit den $\ideal D$, so kommt entsprechend: $l\ge k$, und somit $k=l$, womit die \emph{Anzahlgleichheit} bewiesen ist. -- Daraus ergibt sich noch, daß die Ideale $\ideal D_{j_i}$ alle untereinander verschieden sind, da sonst in einer kürzesten Darstellung durch die $\ideal D_{j_i}$ weniger als $k$ Komponenten auftreten würden; man kann also die Bezeichnung so wählen, daß $\ideal D_{j_i}=\ideal D_i$ wird. Aus dem gleichen Grunde sind auch alle Zwischendarstellungen $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$ kürzeste und nach der Bemerkung zu Hilfssatz II somit reduzierte.

Die Anzahlgleichheit führt zu einer Umkehrung von Hilfssatz I durch

\textbf{Hilfssatz IV.} \emph{Faßt man in einer reduzierten Darstellung die Komponenten zu Gruppen zusammen und bildet deren kleinstes gemeinsames Vielfaches, so wird die entstehende Darstellung reduziert. \textup{M.~a.~W.:} Aus einer reduzierten Darstellung}
\[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\]
\emph{folgt, daß auch $\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$ reduziert ist, wenn $\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$ gesetzt ist.}

Zuerst ist zu bemerken, daß $\ideal N_i$ nicht in seinem Komplement $\ideal L_i$ aufgehen \NFolio{19}{37}kann, da dies für keinen seiner Teiler $\ideal C_{ij}$ der Fall ist; die Darstellung ist also eine kürzeste. Um zu zeigen, daß $\ideal N_i$ durch keinen echten Teiler ersetzbar ist, lösen wir die $\ideal C$ in ihre irreduziblen Ideale $\ideal B$ auf\footnote{Darunter ist immer eine kürzeste, also reduzierte Darstellung durch die $\ideal B$ zu verstehen.}, so daß die (nach Hilfssatz I) reduzierten Darstellungen enstehen\Sic{143}:
\[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\]
Es sei nun $\ideal M=[\ideal N_i^*,\ideal L_i]$ reduziert in bezug auf $\ideal N_i^*$, und $\ideal N_i^*$ ein \emph{echter} Teiler von $\ideal N_i$. Nach Hilfssatz II wird:
\[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)];
\]
und diese Darstellung ist notwendig reduziert in bezug auf $\ideal N_i^*$, da sich sonst $\ideal N_i^*$ auch in $\ideal M$ durch einen echten Teiler ersetzen ließe. Man ersetze nun gegebenenfalls auch $(\ideal N_i,\ideal L_i)$ durch einen echten Teiler, so daß eine reduzierte Darstellung für $\ideal N_i$ entsteht. Löst man jetzt die beiden Komponenten von $\ideal N_i$ in irreduzible Ideale auf, so setzt sich die Anzahl $\lambda_i$ der irreduziblen Ideale von $\ideal N_i$ additiv aus der der Komponenten zusammen; die Anzahl der dem echten Teiler $\ideal N_i^*$ entsprechenden irreduziblen Ideale wird also notwendig kleiner als $\lambda_i$. Dann führt aber auch die Auflösung von $\ideal M=[\ideal N_i^*,\ideal L\Sic{144}]$ in irreduzible Ideale zu weniger als $\sum_i\lambda_i$ Ideale\Sic{145}, im \emph{Widerspruch mit der Anzahlgleichheit}. Als Spezialfall $\sigma=2$ folgt noch, daß die Darstellung $\ideal M=[\ideal N_i,\ideal L_i]$ auch in bezug auf das Komplement $\ideal L_i$ reduziert ist.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{Primäre Ideale. Eindeutigkeit der zugehörigen Primideale bei zwei verschiedenen Zerlegungen in irreduzible Ideale.}
\end{center}\nopagebreak[4]

Es handelt sich im folgenden um den Zusammenhang zwischen primären und irreduziblen Idealen.

\textbf{Definition III.} \emph{Ein Ideal $\ideal Q$ heißt primär, wenn aus $a\cdot b\equiv0(\ideal Q)$; $a\not\equiv0(\ideal Q)$ notwendig folgt: $b^\varkappa\equiv0(\ideal Q)$, wo der Exponent $\varkappa$ eine endliche Zahl ist.}

Die Definition läßt sich auch so aussprechen: Ist ein Produkt $a\cdot b$ durch $\ideal Q$ teilbar, so ist entweder ein Faktor teilbar oder eine Potenz jedes Faktors. \emph{Ist insbesondere $\varkappa$ stets gleich 1, so heißt das Ideal ein Primideal.}

Aus der Definition des primären (bzw. \NFolio{19}{38}Prim-) Ideals folgt vermöge der Basisexistenz die nur von Produkten von Idealen\footnote{Unter dem Produkte $\ideal A\cdot\ideal B$ zweier Ideale wird, wie üblich, das aus der Gesamtheit der Größen $a\cdot b$ und ihren endlichen Summen bestehende Ideal verstanden.} handelnde

\textbf{Definition IIIa.} \emph{Ein Ideal $\ideal Q$ heißt primär, wenn aus $\ideal A\cdot\ideal B\equiv0(\ideal Q)$; $\ideal A\not\equiv0(\ideal Q)$ notwendig folgt: $\ideal B^\lambda\equiv0(\ideal Q)$. Ist $\lambda$ stets gleich 1, so heißt das Ideal ein Primideal. Für ein Primideal $\ideal P$ folgt also aus $\ideal A\cdot\ideal B\equiv0(\ideal P)$, $\ideal A\not\equiv0(\ideal P)$ stets $\ideal B\equiv0(\ideal P)$.}

Da nämlich in IIIa für $\ideal A=(a)$, $\ideal B=(b)$ die Definition III als Spezialfall enthalten ist, ist jedes nach IIIa primäre Ideal auch primär nach III. Sei umgekehrt $\ideal Q$ primär nach III, und sei die Voraussetzung von IIIa erfüllt: $\ideal A\cdot\ideal B\equiv0(\ideal Q)$, so daß also entweder $\ideal A\equiv0(\ideal Q)$ folgt, oder aber daß es mindestens eine Größe $a\equiv0(\ideal A)$ gibt, so daß $a\cdot\ideal B\equiv0(\ideal Q)$, $a\not\equiv0(\ideal Q)$ wird. Ist nun $b_1\ldots b_r$ eine Idealbasis von $\ideal B$, so kommt nach Definition III, da $a\cdot b_i\equiv0(\ideal Q)$ wird:
\[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\]
Wegen
$
 b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r
$
wird also für $\lambda=\varkappa_1+\cdots+\varkappa_r$ das Produkt von je $\lambda$ Größen $b$ durch $\ideal Q$ teilbar, womit für nach III primäre Ideale das Erfülltsein der Definition IIIa bewiesen ist. Speziell für Primideale $\ideal P$ folgt aber aus: $a\cdot\ideal B\equiv0(\ideal P)$, also auch $a\cdot b\equiv0(\ideal P)$ für jedes $b\equiv0(\ideal B)$ und $a\not\equiv0(\ideal P)$, daß $b\equiv0(\ideal P)$ und damit $\ideal B\equiv0(\ideal P)$. Damit ist die Äquivalenz der beiden Definitionen gezeigt.

Der Zusammenhang zwischen primären und Prim-Idealen wird hergestellt durch die Bemerkung, daß die Gesamtheit $\ideal P$ aller Elemente $p$ von der Eigenschaft, daß eine Potenz von $p$ durch $\ideal Q$ teilbar ist, ein \emph{Primideal} bildet. Zunächst ist klar, daß $\ideal P$ ein Ideal ist; da neben $p_1$ und $p_2$ auch $a p_1$ und $(p_1-p_2)$ die genannte Eigenschaft zukommt. Nach dem bei der Definition von IIIa angewandten Basisschluß ergibt sich ferner die Existenz einer Zahl $\lambda$, derart, daß $\ideal P^\lambda\equiv0(\ideal Q)$ wird.

Sei jetzt:
\[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P),
\]
so kommt nach der Definition von $\ideal P$:
\[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q);
\]
also nach der Definition von $\ideal Q$:
\[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{und folglich}\qquad b\equiv0(\ideal P),
\]
womit $\ideal P$ \emph{als Primideal nachgewiesen ist}. $\ideal P$ ist auch definiert als größter gemeinsamer Teiler aller Ideale $\ideal B$ von der Eigenschaft, daß eine Potenz von $\ideal B$ durch $\ideal Q$ teilbar ist. Denn jedes solche $\ideal B$ ist nach Definition durch $\ideal P$ teilbar; also auch der größte gemeinsame Teiler $\ideal D$ dieser $\ideal B$. Umgekehrt ist $\ideal P$ selbst ein Ideal $\ideal B$, also durch $\ideal D$ teilbar, womit $\ideal P=\ideal D$ erwiesen ist. $\ideal P$ ist also \NFolio{19}{39}ein Primideal, das Teiler von $\ideal Q$ ist und von dem eine Potenz durch $\ideal Q$ teilbar ist; durch diese Eigenschaft ist es eindeutig definiert. Denn aus:
\[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q);
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\]
folgt:
\[
 \ideal P^\lambda\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P);
\]
also nach der Eigenschaft der Primideale:
\[
 \ideal P\equiv0(\bar{\ideal P});\qquad
 \bar{\ideal P}\equiv0(\ideal P);\qquad
 \ideal P=\bar{\ideal P}.
\]
Zusammenfassend haben wir

\textbf{Satz V.} \emph{Zu jedem primären Ideal $\ideal Q$ existiert ein und nur ein Primideal $\ideal P$, das Teiler von $\ideal Q$ ist und von dem eine Potenz durch $\ideal Q$ teilbar ist; $\ideal P$ soll als \glqq{}zugehöriges Primideal\grqq{} bezeichnet werden}\footnote{Daß die Umkehrung nicht gilt, zeigt das Beispiel $\ideal M=(x^2,xy)$. Das Primideal $(x)$ erfüllt alle Bedingungen, aber $\ideal M$ ist nicht primär.}. \emph{$\ideal P$ ist definiert als größter gemeinsamer Teiler aller Ideale $\ideal B$ von der Eigenschaft, daß eine Potenz von $\ideal B$ durch $\ideal Q$ teilbar ist. Ist $\varrho$ die kleinste Zahl derart, daß $\ideal P^\varrho\equiv0(\ideal Q)$, so soll $\varrho$ als Exponent von $\ideal Q$ bezeichnet werden}\footnote{Daß im allgemeinen nicht, wie im Bereich der ganzen rationalen, bzw. algebraischen Zahlen, $\ideal P^\varrho=\ideal Q$ wird, zeigt das Beispiel: $\ideal Q=(x^2,y)$; $\ideal P=(x,y)$; $\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$; aber $\ideal Q\not\equiv0(\ideal P^2)$; also $\ideal Q$ von $\ideal P^2$ verschieden.}.

Wir beweisen jetzt, als Zusammenhang zwischen primär und irreduzibel:

\textbf{Satz VI.} \emph{Jedes nichtprimäre Ideal ist reduzibel; m.~a.~W.: jedes irreduzible Ideal ist primär}\footnote{Daß hier die Umkehrung nicht gilt, zeigt etwa das Beispiel: $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, wo $\lambda\ge2$. Hier ist $\ideal Q$ primär, aber reduzibel. (Daß $\ideal Q$ primär ist, folgt daraus, daß es alle Potenzprodukte $\lambda$-ter Dimension von $x,y$ enthält; für jedes Polynom ohne konstantes Glied ist also eine Potenz durch $\ideal Q$ teilbar. Enthält aber in $a\cdot b\equiv0(\ideal Q)$ das Polynom $b$ ein konstantes Glied -- also $b^\varkappa\not\equiv0(\ideal Q)$ für jedes $\varkappa$ --, so muß, da wegen der Homogenität der Basispolynome von $\ideal Q$ jeder homogene Bestandteil von $a\cdot b$ durch $\ideal Q$ teilbar ist, $a$ durch $\ideal Q$ teilbar sein.)}.

Es sei $\ideal K$ ein \emph{nichtprimäres} Ideal, so daß nach Definition III mindestens ein Größenpaar $a,b$ existiert, derart, daß
\srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{für jedes }\varkappa.}
Wir bilden nun die beiden Ideale:
\[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\]
die nach (3) echte Teiler von $\ideal K$ sind und für die nach (3) gilt:
\srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).}
Für die Elemente $f$ des kleinsten gemeinsamen Vielfachen $\ideal K_0=[\ideal L_0,\ideal N_0]$ gilt nun die Alternative:

\emph{Entweder} es folgt aus
\[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{d. h.}\qquad f\equiv a_1\cdot b\;(\ideal K)
\]
\NFolio{19}{40}stets eine Darstellung:
\[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0);
\]
also nach (4): $f\equiv0(\ideal K)$, somit $\ideal K_0\equiv0(\ideal K)$, und wegen $\ideal K\equiv0(\ideal K_0)$ auch $\ideal K=\ideal K_0$, womit $\ideal K$ als \emph{reduzibel} nachgewiesen ist.

\emph{Oder} es gibt mindestens ein $f\equiv0(\ideal K_0)$, für das kein solches $l_0$ existiert. Wir bilden dann mit dem zu diesem $f$ gehörigen $a_1$:
\[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\]
Dann wird wegen $a_1\cdot b\equiv0(\ideal L_0)$ nach (4) auch:
\srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K);}
\noindent und $\ideal L_1$ wird ein \emph{echter} Teiler von $\ideal L_0$.

Für die Elemente $f$ von $\ideal K_1=[\ideal L_1,\ideal N_1]$ gilt die gleiche Alternative:

\emph{Entweder} es folgt aus
\[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\]
\[
 \text{d. h.:}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{stets:}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1);
\]
und damit nach (4'): $\ideal K=\ideal K_1$.

\emph{Oder} für mindestens ein $f$ gibt es kein solches $l_1$, was zur Bildung von $\ideal L_2=(\ideal L_1,a_2)$, $\ideal N_2=(\ideal K,b^{2^2})$ führt; mit $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$, wo $\ideal L_2$ ein \emph{echter} Teiler von $\ideal L_1$ ist. -- So fortfahrend, definieren wir allgemein:
\[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots;
\]
\[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\]
wo die $a_i$ dadurch definiert sind, daß es ein $f$ gibt, derart, daß
\[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\]
\[
 \text{d. h.}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{aber}\qquad a_i\not\equiv0(\ideal L_{i-1})
\]
wird. Danach wird allgemein $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$, $\ideal N_i$ nach (3) ein \emph{echter} Teiler von $\ideal K$, und $\ideal L_i$ ein \emph{echter} Teiler von $\ideal L_{i-1}$. Nach Satz I von der endlichen Kette muß also die \emph{Kette der $\ideal L$ im Endlichen, etwa mit $\ideal L_n$, abbrechen}. Für jedes $f\equiv0(\ideal L_n)$; $f\equiv0(\ideal N_n)$ wird also $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$ \NFolio{19}{41}mit $l_n\equiv0(\ideal L_n)$, und folglich kommt nach dem obigen Schluß: $\ideal K=[\ideal L_n,\ideal N_n]$, \emph{womit $\ideal K$ als reduzibel nachgewiesen ist}.

Aus dem eben Bewiesenen ergibt sich die \emph{Eindeutigkeit der zugehörigen Primideale} wie folgt:

Es seien
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\]
zwei kürzeste, also reduzierte Darstellungen von $\ideal M$ als kleinstes gemeinsames Vielfaches von irreduziblen Idealen, deren Anzahl nach Satz IV übereinstimmt. Dann sind nach diesem Satz auch die dort auftretenden Zwischendarstellungen (wo, wie dort bemerkt, der Index $j_i=i$ gesetzt werden kann):
\[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i]
\]
kürzeste Darstellungen. Es kommt also:
\[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i);
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\]
Da nun nach Satz VI die irreduziblen Ideale $\ideal B_i$ und $\ideal D_i$ primär sind, folgt daraus die Existenz zweier Zahlen $\lambda_i$ und $\mu_i$, derart, daß
\srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).}
Bezeichnen nun $\ideal P_i$ bzw. $\bar{\ideal P}_i$ die zugehörigen Primideale von $\ideal B_i$ bzw. $\ideal D_i$; also $\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$; $\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$, so kommt nach (5):
\[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\]
und daraus nach der Eigenschaft der Primideale:
\[
 \ideal P_i\equiv0(\bar{\ideal P}_i);
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i);
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\]
Damit ist bewiesen:

\textbf{Satz VII.} \emph{Bei zwei verschiedenen kürzesten Darstellungen eines Ideals als kleinstes gemeinsames Vielfaches von irreduziblen Idealen stimmen die zugehörigen Primideale, unter denen auch gleiche\footnote{Das zeigt etwa das Beispiel von ${}^{19})$: $(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, wo $\lambda\ge2$. Die beiden zugehörigen Primideale sind hier: $(x,y)$.} und zwar bei jeder Zerlegung gleich oft auftreten können, überein. Die Ideale selbst lassen sich folglich auf mindestens eine Art derart paarweise zuordnen, daß jeweils eine Potenz des einen Ideals $\ideal B_i$ durch das zugeordnete $\ideal D_i$ \NFolio{19}{42}teilbar ist und umgekehrt. Ihre Anzahl stimmt nach Satz IV überein}\footnote{Für die Eindeutigkeit der unter den irreduziblen Idealen enthaltenen \glqq{}isolierten\grqq{} Ideale vgl. \S~7.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen. Eindeutigkeit der zugehörigen Primideale.}
\end{center}\nopagebreak[4]

\textbf{Definition IV.} \emph{Eine kürzeste Darstellung $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ soll als kleinstes gemeinsames Vielfaches von größten primären Idealen bezeichnet werden, wenn alle $\ideal Q$ primär sind, aber das kleinste gemeinsame Vielfache zweier $\ideal Q$ nicht mehr primär ist.}

Daß mindestens eine solche Darstellung stets existiert, folgt aus der Darstellung von $\ideal M$ als kleinstes gemeinsames Vielfaches von irreduziblen Idealen. Denn diese Ideale sind primär; entweder liegt nun schon eine Darstellung durch größte primäre vor, oder aber das kleinste gemeinsame Vielfache irgend zweier Ideale wird wieder primär. Da hier die Anzahl der Ideale um eins abgenommen hat, führt die Wiederholung des Verfahrens nach endlich vielen Schritten zu der gewünschten Darstellung.

Diese Darstellung ist nach Hilfssatz IV reduziert. Umgekehrt entsteht jede reduzierte Darstellung durch größte primäre Ideale auf diese Art, wie die Auflösung der $\ideal Q$ in irreduzible Ideale zeigt.

Um hier aus Satz VII einen entsprechenden Eindeutigkeitssatz zu folgern, ist der Zusammenhang mit den zugehörigen Primidealen zu untersuchen nach

\textbf{Satz VIII.} \emph{Besitzen die primären Ideale $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$ alle dasselbe zugehörige Primideal $\ideal P$, so ist auch ihr kleinstes gemeinsames Vielfaches $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$ primär und hat $\ideal P$ zum zugehörigen Primideal. Ist umgekehrt $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ eine reduzierte Darstellung für das primäre Ideal $\ideal Q$, so sind alle $\ideal N_i$ primär und besitzen als zugehöriges Primideal das zugehörige Primideal $\ideal P$ von $\ideal Q$.}

Zum Nachweis des ersten Teiles der Behauptung sei zunächst bemerkt, daß aus $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$ für jedes $i$ auch folgt: $\ideal P^\tau\equiv0(\ideal Q)$, wo $\tau$ den größten der Indizes $\varrho_i$ bedeutet. Da $\ideal P$ ferner auch Teiler von $\ideal Q$ ist, ist $\ideal P$ notwendig das zugehörige Primideal, wenn $\ideal Q$ primär ist. Aus
\[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);\qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{(für jedes }k)
\]
folgt somit
\[
 \ideal B\not\equiv0(\ideal P);
 \quad\text{also}\quad
 \ideal B^k\not\equiv(\ideal N_i)\Sic{146}\quad\text{(für jedes }k);
\]
und somit $\ideal A\equiv0(\ideal N_i)$; also $\ideal A\equiv0(\ideal Q)$, womit $\ideal Q$ als primär, $\ideal P$ als zugehöriges Primideal erwiesen ist.

Sei umgekehrt vorerst
\[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\]
eine kürzeste Darstellung von $\ideal Q$ durch \emph{primäre} Ideale $\ideal N_i$ und seien jeweils $\ideal P_i$ die zugehörigen Primideale. Aus
\[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q);\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\]
(wegen der kürzesten Darstellung) kommt dann:
\[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q);\qquad
 \text{oder}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\]
Da $\ideal P_i$ \NFolio{19}{43}zugleich Teiler von $\ideal Q$ ist, stimmt also $\ideal P_i$ für jedes $i$ mit dem zugehörigen Primideal $\ideal P$ von $\ideal Q$ überein.

Es ist noch zu zeigen, daß bei \emph{jeder reduzierten} Darstellung $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ die $\ideal N_i$ primär sind\footnote{Daß hier die reduzierte Darstellung wesentlich ist, zeigt das Beispiel der nicht-reduzierten Darstellung: $\ideal Q=[x^2,xy,y^\lambda]\Sic{147}=[(x^2,xy,y^2,yz),(x,y^\lambda)]$, wo $\lambda\ge2$. Hier ist $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$ nach dem oben Bewiesenen nicht primär; denn letztere Darstellung ist eine kürzeste durch primäre Ideale, aber die zugehörigen Primideale $(x,y)$ und $(x,y,z)$ sind verschieden. ($\ideal Q$ ist nach ${}^{19})$ primär.)}. Dazu löse man die $\ideal N_i$ in ihre irreduziblen Ideale $\ideal B$ auf; in der so entstehenden \emph{kürzesten} Darstellung $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$ ist dann jedes Ideal primär und besitzt nach dem eben Bewiesenen $\ideal P$ als zugehöriges Primideal. Dann gilt aber nach dem oben bewiesenen ersten Teil des Satzes das gleiche für jedes $\ideal N_i$, womit \emph{Satz} VIII \emph{vollständig bewiesen ist}.

\textbf{Zusatz.} Hieraus folgt noch, daß ein \emph{Primideal notwendig irreduzibel} ist. Denn aus der reduzierten Darstellung $\ideal P=[\ideal N,\ideal L]$ kommt nach Satz VIII: $\ideal N\equiv0(\ideal P)$; also wegen $\ideal P\equiv0(\ideal N)$ auch $\ideal P=\ideal N$ und ebenso $\ideal P=\ideal L$. Die Irreduzibilität von $\ideal P$ ergibt sich auch direkt: denn aus $\ideal P=[\ideal N,\ideal L]$ folgt: $\ideal N\cdot\ideal L\equiv0(\ideal P)$; $\ideal N\not\equiv(\ideal P)\Sic{148}$; $\ideal L\not\equiv0(\ideal P)$ im Widerspruch zu der Definitionseigenschaft des Primideals.

Seien jetzt
\[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\]
zwei reduzierte Darstellungen von $\ideal M$ als kleinstes gemeinsames Vielfaches von größten primären Idealen. Indem man die $\ideal Q$ in ihre irreduziblen Ideale $\ideal B$, die $\bar{\ideal Q}$ entsprechend in die irreduziblen Ideale $\ideal D$ auflöst, kommen zwei reduzierte Darstellungen für $\ideal M$ als kleinstes gemeinsames Vielfaches von irreduziblen Idealen, bei denen nach Satz VII sowohl die Anzahl der Komponenten wie die zugehörigen Primideale übereinstimmen. Nach Satz VIII besitzen dabei alle bei einem festem\Sic{149} $\ideal Q_i$ auftretenden irreduziblen Ideale $\ideal B$ \emph{dasselbe zugehörige Primideal} $\ideal P_i$; während das zu $\ideal Q_k$ gehörige $\ideal P_k$ notwendig davon verschieden ist, da sonst nach Satz VIII keine Darstellung durch größte primäre Ideale vorläge. Die Anzahl $\alpha$ der $\ideal Q$ ist also gleich der Anzahl der verschiedenen zugehörigen Primideale $\ideal P$ der $\ideal B$; diese verschiedenen $\ideal P$ \NFolio{19}{44}bilden die zugehörigen Primideale der $\ideal Q$. Das gleiche gilt von den $\bar{\ideal Q}$ in bezug auf ihre Auflösung in die $\ideal D$. Aus Satz VII folgt also die \emph{Anzahlgleichheit der $\ideal Q$ und $\bar{\ideal Q}$}, und das \emph{Übereinstimmen ihrer zugehörigen Primideale}. Zugleich zeigt sich, daß die am Anfang des Paragraphen angegebene Zusammenfassung der irreduziblen Ideale zu größten primären darin besteht, alle mit demselben zugehörigen Primideal, und nur diese, zusammenzufassen. Satz VIII zeigt weiter die Irreduzibilitätseigenschaft der größten primären Ideale: Sie lassen keine reduzierte Darstellung als kleinstes gemeinsames Vielfaches von größten primären zu.

Zusamenfassend\Sic{150} ist bewiesen:

\textbf{Satz IX.} \emph{Bei zwei reduzierten Darstellungen eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen stimmen die Anzahl der Komponenten und die zugehörigen Primideale, die alle voneinander verschieden sind, überein. \textup{M.~a.~W.:} Jedem $\ideal Q$ läßt sich eineindeutig ein $\bar{\ideal Q}$ zuordnen, derart, daß eine Potenz von $\ideal Q$ durch $\bar{\ideal Q}$ teilbar ist, und umgekehrt}\footnote{Ein Beispiel verschiedener Darstellungen ist das in ${}^{12})$ zu Satz II gegebene: $(x^2,xy)=[(x),(x^2,\mu x+y)]$ für beliebiges $\mu$. Da die zugehörigen Primideale $\ideal P_1=(x)$; $\ideal P_2=(x,y)$ voneinander verschieden sind, handelt es sich um größte primäre Ideale. -- Für die Eindeutigkeit der \glqq{}isolierten\grqq{} größten primären Ideale vgl. \S~7.}. \emph{-- Die $\ideal Q$ und $\bar{\ideal Q}$ haben Irreduzibilitätseigenschaft in bezug auf die Zerlegung in größte primäre Ideale.}

\textbf{Zusatz.} Es sei bemerkt, daß Satz IX im wesentlichen erhalten bleibt, wenn man anstatt reduzierter nur \emph{kürzeste} Darstellung voraussetzt. Ist dann etwa
$
 \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha]
$
reduziert in bezug auf $\ideal Q_i^*$, und $\ideal Q_i^*$ ein echter Teiler von $\ideal Q_i$, $\ideal L_i$ das Komplement von $\ideal Q_i$, so kommt nach Hilfssatz IV\Sic{151}:
$
 \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)];
$
und diese Darstellung ist reduziert in bezug auf $\ideal Q_i^*$. Nach Satz VIII, bei dessen Anwendung nötigenfalls $(\ideal L_i,\ideal Q_i)$ durch einen echten Teiler zu ersetzen ist, ist also $\ideal Q_i^*$ primär und hat dasselbe zugehörige Primideal $\ideal P_i$ wie $\ideal Q_i$. Die Fortsetzung des Verfahrens zeigt, daß jeder solchen Darstellung eine reduzierte durch größte primäre Ideale zugeordnet werden kann, derart, daß die Anzahl der Komponenten und die zugehörigen Primideale übereinstimmen. \emph{Es gilt also auch bei kürzester Darstellung, daß bei zwei verschiedenen Darstellungen die Anzahl der Komponenten und die zugehörigen Primideale übereinstimmen.}

Die derart \emph{eindeutig} definierten zugehörigen, voneinander verschiedenen Primideale sollen kurz als \glqq{}\emph{die zugehörigen Primideale von $\ideal M$}\grqq{} bezeichnet werden.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{Eindeutige Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von relativprim-irreduziblen Idealen.}
\end{center}\nopagebreak[4]

\textbf{Definition V.} \emph{Ein Ideal $\ideal R$ heißt relativprim zu $\ideal S$, wenn aus $\ideal T\cdot\ideal R\equiv0(\ideal S)$ notwendig folgt: $\ideal T\equiv0(\ideal S)$. Ist sowohl $\ideal R$ zu $\ideal S$, wie $\ideal S$ zu $\ideal R$ relativprim, so heißen $\ideal R$ und $\ideal S$ gegenseitig relativprim}\footnote{Die Bedingung des relativprim ist nicht symmetrisch. Z. B. ist $\ideal R=(x^2,y)$ relativprim zu $\ideal S=(x)$; aber $\ideal S$ ist nicht relativprim zu $\ideal R$, da $\ideal S^2\equiv0(\ideal R)$, aber $\ideal T=\ideal S\not\equiv0(\ideal R)$ wird.}.
\emph{Ein Ideal heißt relativprim-irreduzibel, wenn es sich nicht als kleinstes gemeinsames Vielfaches von gegenseitig relativprimen echten Teilern darstellen läßt.}

Nimmt man insbesondere anstatt $\ideal T$ \NFolio{19}{45}den größten gemeinsamen Teiler $\ideal T_0$ aller $\ideal T$, für die $\ideal T\cdot\ideal R\equiv0(\ideal S)$, so wird auch $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$ und $\ideal S\equiv0(\ideal T_0)$. Es wird also $\ideal T_0=\ideal S$, wenn $\ideal R$ relativprim zu $\ideal S$; $\ideal T_0$ ein echter Teiler von $\ideal S$, wenn $\ideal R$ nicht relativprim zu $\ideal S$\footnote{Dieses so definierte $\ideal T_0$ stimmt überein mit dem \glqq{}Residualmodul\grqq{} von Lasker; und in seiner Ausdehnung auf Zahlenmoduln statt Ideale mit dem \glqq{}Quotient\grqq{} zweier Moduln bei Dedekind. Lasker, a. a. O. S. 49, Dedekind (Zahlentheorie), S. 504.}.

Dem Eindeutigkeitsbeweis liegt zugrunde

\textbf{Satz X.} 1. \emph{Ist $\ideal R$ relativprim zu den Idealen $\ideal S_1\ldots\ideal S_\lambda$, so ist $\ideal R$ auch relativprim zu ihrem kleinsten gemeinsamen Vielfachen $\ideal S$.}

2. \emph{Sind die Ideale $\ideal S_1,
\ldots\ideal S_\lambda$ relativprim zu $\ideal R$, so ist auch ihr kleinstes gemeinsames Vielfaches $\ideal S$ relativprim zu $\ideal R$.}

3. \emph{Ist $\ideal R$ relativprim zu $\ideal S$ und ist $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$ eine reduzierte Darstellung für $\ideal S$, so ist $\ideal R$ auch relativprim zu jedem $\ideal S_i$.}

4. \emph{Ist $\ideal S$ relativprim zu $\ideal R$, so ist auch jeder Teiler $\ideal S_i$ von $\ideal S$ relativprim zu $\ideal R$.}

1. Da aus $\ideal T\cdot\ideal R\equiv0(\ideal S)$ notwendig folgt: $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$, so wird nach Voraussetzung: $\ideal T\equiv0(\ideal S_i)$ und damit $\ideal T\equiv0(\ideal S)$.

2. Es sei
\[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda];
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots;
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda
\]
gesetzt. Aus $\ideal T\cdot\ideal S\equiv0(\ideal R)$ folgt dann $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$; also nach Voraussetzung: $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$. Daraus folgt wieder: $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$; also nach Voraussetzung $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$, und schließlich: $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$; also $\ideal T\equiv0(\ideal R)$.

3. Es bedeute $\ideal C_i$ das Komplement von $\ideal S_i$; aus $\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$ folgt dann wegen $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$ auch $[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$.\par Wäre nun $\ideal T_0$ ein echter Teiler von $\ideal S_i$, so wäre wegen der reduzierten Darstellung $\ideal S=[\ideal S_i,\ideal C_i]$ auch $[\ideal T_0,
\ideal C_i]$ ein echter Teiler von $\ideal S$ gegen die Voraussetzung.

4. Aus $\ideal T_0\cdot\ideal S_i\equiv0(\ideal R)$, wo $\ideal T_0$ \NFolio{19}{46}ein echter Teiler von $\ideal R$, folgt auch $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$; also wäre $\ideal T_0$ echter Teiler von $\ideal R$ gegen die Voraussetzung.

Definition V zeigt insbesondere, daß jedes Ideal relativprim zu dem aus \emph{allen} Elementen von $\Sigma$ bestehenden \emph{Einheitsideal} $\ideal O$ wird;\footnote{$\ideal O$ spielt nur in bezug auf Teilbarkeit und kleinstes gemeinsames Vielfaches, nicht in bezug auf Produktbildung die Rolle der Einheit. Es wird etwa $\ideal O=(x)$ für den Bereich aller ganzzahligen Polynome von $x$ ohne konstantes Glied; $\ideal O=(2)$ für den Bereich aller geraden Zahlen.} die folgenden Sätze gelten aber nur für von $\ideal O$ verschiedene Ideale.

Aus dem eben bewiesenen Satz X ergibt sich zunächst

\textbf{Hilfssatz V.} \emph{Jede Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von gegenseitig relativprimen, von $\ideal O$ verschiedenen Idealen ist reduziert.}

Sei
\[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,\ideal L_i]
\]
eine solche Darstellung. Nach Satz X, 2 ist dann auch $\ideal L_i$ relativprim zu $\ideal R_i$; $\ideal R_i$ kann also nicht in $\ideal L_i$ aufgehen; die Darstellung wird eine kürzeste. Denn aus $\ideal L_i\equiv0(\ideal R_i)$, wo $\ideal L_i$ relativprim zu $\ideal R_i$, würde wegen $\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$ auch folgen: $\ideal O\equiv0(\ideal R_i)$; also $\ideal R_i=\ideal O$, was nach Voraussetzung ausgeschlossen ist.

Sei nun $\ideal R_i$ durch den echten Teiler $\ideal R_i^*$ ersetzbar, dann wird nach Hilfssatz II $\ideal R_i$ reduzibel und es kommt:
\[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,\ideal L_i)].
\]
Ersetzt man hier gegebenenfalls $(\ideal R_i,\ideal L_i)$ durch einen echten Teiler $(\ideal R_i,\ideal L_i)^*$, ebenso $\ideal R_i^*$ durch einen echten Teiler, so daß eine reduzierte Darstellung für $\ideal R_i$ entsteht, so zeigt Satz X, 3, daß $\ideal L_i$ auch relativprim zu $(\ideal R_i,\ideal L_i)^*$ wird, und dieses ist wegen der kürzesten Darstellung von $\ideal O$ verschieden. Da aber $(\ideal R_i,\ideal L_i)^*$ in $(\ideal R_i,\ideal L_i)$ und $(\ideal R_i,\ideal L_i)$ in $\ideal L_i$ aufgeht, ist damit ein Widerspruch nachgewiesen.

Aus Satz X ergibt sich ferner der den Zusammenhang mit den zugehörigen Primidealen vermittelnde

\textbf{Satz XI.} \emph{Ist $\ideal R$ relativprim zu $\ideal S$ und $\ideal S$ von $\ideal O$ verschieden, so ist kein zugehöriges Primideal von $\ideal R$\footnote{Definition der zugehörigen Primideale von $\ideal R$ in \S~5, Schluß.} durch ein zugehöriges Primideal von $\ideal S$ teilbar. Findet umgekehrt keine solche Teilbarkeit statt, so ist $\ideal R$ relativprim zu $\ideal S$, und natürlich $\ideal S$ von $\ideal O$ verschieden.}

Seien
\[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],\qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\]
reduzierte Darstellungen von $\ideal R$ und $\ideal S$ durch größte primäre Ideale; $\ideal P_1
\ldots\ideal P_\alpha$, $\ideal P_1^*
\ldots\ideal P_\beta^*$ die zugehörigen Primideale. Wir zeigen die Behauptung in der Form: Ist ein $\ideal P$ durch ein $\ideal P^*$ teilbar, so kann $\ideal R$ nicht relativprim zu $\ideal S$ sein, und umgekehrt.

Sei also $\ideal P_\mu\equiv0(\ideal P_\nu^*)$ und folglich auch: $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$, woraus nach Definition von $\ideal P_\nu^*$ folgt: $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$, also auch $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$. Es sei nun $\ideal R^\tau$ die niedrigste Potenz von $\ideal R$, die durch $\ideal Q_\nu^*$ teilbar ist. Für $\tau=1$ wird $\ideal R$ durch $\ideal Q_\nu^*$ teilbar; da aber nach Voraussetzung $\ideal S$ von $\ideal O$ verschieden, wird $\ideal R$ also nicht relativprim zu $\ideal Q_\nu^*$. Für $\tau\ge2$ wird $\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$, $\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$, also $\ideal R$ nicht relativprim zu $\ideal Q_\nu^*$;\footnote{$\ideal R^0$ ist nicht definiert, da $\Sigma$ die Einheit nicht zu enthalten braucht; daher mußte der Fall $\tau=1$ vorweggenommen werden. $\tau=0$ ist auch in dem Fall, wo $\Sigma$ eine Einheit enthält, durch die Voraussetzung über $\ideal S$ ausgeschlossen.} und folglich ist in beiden Fällen nach Satz X, 3 auch $\ideal R$ nicht relativprim zu $\ideal S$.

Ist umgekehrt $\ideal R$ \NFolio{19}{47}nicht relativprim zu $\ideal S$, so ist nach Satz X, 1 auch $\ideal R$ nicht relativprim zu mindestens einem $\ideal Q_\nu^*$. Es gilt also:
\[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*);
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\]
und daraus, da $\ideal Q_\nu^*$ primär ist:
\[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{also auch}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\]
Daraus folgt aber für die zugehörigen Primideale:
\[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*);
\]
und nach der Eigenschaft der Primideale geht folglich $\ideal P_\nu^*$ in mindestens einem $\ideal P$ auf, womit \emph{Satz XI bewiesen} ist.

Aus Satz X und XI ergibt sich nun die \emph{Existenz}\footnote{Die Existenz der Zerlegung läßt sich auch direkt beweisen, in genauer Analogie mit der in \S~2 nachgewiesenen Existenz der Zerlegung in endlich viele irreduzible Ideale.} \emph{und Eindeutigkeit der Zerlegung in relativprim-irreduzible Ideale} wie folgt:

Sei $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ eine reduzierte (oder wenigstens kürzeste) Darstellung von $\ideal M$ durch größte primäre Ideale; $\ideal P_1,
\ldots,\ideal P_\alpha$ die zugehörigen Primideale. Wir fassen die $\ideal P$ derart in Gruppen zusammen, daß \emph{kein Ideal einer Gruppe teilbar wird durch ein Ideal einer davon verschiedenen Gruppe, während die einzelne Gruppe sich nicht in zwei Teilgruppen spalten läßt, denen beiden diese Eigenschaft zukommt}.

Um eine solche Gruppeneinteilung zu konstruieren, ist zu bemerken, daß nach Definition die einzelne Gruppe $G$ neben jedem Ideal $\ideal P$ auch alle seine in $\ideal P_1,
\ldots,\ideal P_\alpha$ vorkommenden Teiler und Vielfachen (d. h. durch $\ideal P$ teilbaren) enthalten muß. Seien etwa $\ideal P^{(i_1)}$ alle Vielfachen von $\ideal P$, $\ideal P_{j_1}^{(i_1)}$ alle Teiler von $\ideal P^{(i_1)}$, $\ideal P_{j_1}^{(i_1 i_2)}$ alle Vielfachen von $\ideal P_{j_1}^{(i_1)}$ usf.; allgemein $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ alle Vielfachen von $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ alle Teiler von $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$. Da es sich im ganzen nur um endlich viele Ideale $\ideal P$ handelt, muß das Verfahren nach endlich vielen Schritten abbrechen; d. h. kein von allen vorangehenden verschiedenes Ideal liefern. Der so gewonnene Inbegriff von Idealen $\ideal P$ bildet nun tatsächlich eine Gruppe $G$ von den gewünschten Eigenschaften.

Denn nach Definition enthält $G$ neben jedem $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ auch alle Vielfachen $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$, neben jedem $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ auch alle Teiler $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$. Darunter sind aber auch alle Teiler der $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$ enthalten, während die Vielfachen der $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ selbst wieder $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ sind. Die nicht in $G$ enthaltenen Ideale können also \NFolio{19}{48}weder Teiler noch Vielfache der in $G$ enthaltenen sein.

$G$ erfüllt aber auch die Irreduzibilitätsbedingung. Denn liegt eine Einteilung in zwei Teilgruppen $G^{(1)}$ und $G^{(2)}$ vor, und enthält $G^{(1)}$ etwa $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (bzw. $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$), so enthält es auch alle vorangehenden, da diese abwechselnd Vielfache und Teiler (bzw. Teiler und Vielfache) sind, also auch $\ideal P$ und damit die ganze Gruppe $G$. Verfährt man mit den nicht in $G$ enthaltenen Idealen entsprechend, so kommt damit eine Gruppeneinteilung $G_1
\ldots G_\sigma$ aller $\ideal P$, der die gewünschten Eigenschaften zukommen. Eine solche \emph{Gruppeneinteilung ist eindeutig}; denn sei $G'_1
\ldots G'_\tau$ eine zweite Einteilung und $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (bzw. $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$) ein Element von $G'_i$, so enthält nach dem obigen $G'_i$ die ganze Gruppe $G$ und ist also wegen der Irreduzibilitätseigenschaft mit $G$ identisch.

Bedeuten nun $\ideal P_{i\mu}$ (wo $\mu$ von $1$ bis $\lambda_i$ läuft), die in einer Gruppe $G_i$ zusammengefaßten Ideale $\ideal P$, so sind, da die $\ideal P$ alle voneinander verschieden sind, die einer kürzesten Darstellung entsprechenden primären Ideale $\ideal Q_{i\mu}$ eindeutig bestimmt. Setzen wir
\[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{so kommt}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma];
\]
wir zeigen, daß dadurch eine \emph{Zerlegung von $\ideal M$ in relativprim-irreduzible Ideale} erreicht ist. Zunächst ist zu bemerken, daß Satz XI anwendbar bleibt, auch wenn $\ideal R_i=[\ideal Q_{i_1}\Sic{152}\cdots\ideal Q_{i\lambda_i}]$ nur eine kürzeste Darstellung ist, da nach dem Zusatz zu Satz IX die zugehörigen Primideale dadurch schon eindeutig definiert sind. Da nun kein zugehöriges Primideal $\ideal P_{i\mu}$ von $\ideal R_i$ durch ein zugehöriges Primideal $\ideal P_{j\nu}$ von $\ideal R_j$ teilbar ist, und umgekehrt, sind nach Satz XI $\ideal R_i$ und $\ideal R_j$ gegenseitig relativprim; und jedes einzelne $\ideal R_i$ ist nach Satz XI wegen der Irreduzibilitätseigenschaft der Gruppe $G_i$ relativprim-irreduzibel, da bei Reduzibilität stets von $\ideal O$ verschiedene Ideale in Betracht kommen. Nach Hilfssatz V handelt es sich ferner um eine reduzierte Darstellung, auch wenn man ursprünglich nur von einer kürzesten Darstellung durch die $\ideal Q$ ausgegangen war. Umgekehrt führt nach Satz XI jede Zerlegung in relativprim-irreduzible Ideale auf die angegebene Gruppeneinteilung der $\ideal P_{i\mu}$.

Sei nun
\[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\]
eine \emph{zweite Darstellung von $\ideal M$ durch relativprim-irreduzible Ideale}, die nach Hilfssatz V reduziert ist. Da dann, wie die Auflösung der $\bar{\ideal R}$ in größte primäre Ideale zeigt, die zugehörigen Primideale übereinstimmen, stimmen also auch die Gruppeneinteilungen dieser Primideale, deren Eindeutigkeit oben bewiesen, überein. Es wird somit $\tau=\sigma$; und die Bezeichnung läßt sich so wählen, daß $\ideal R_i,
\bar{\ideal R}_i$ zu \NFolio{19}{49}derselben Gruppe gehören. Sei dann
\[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\]
die Darstellung durch Ideal und Komplement. Dann wird, da $\bar{\ideal R}_i$ derselben Gruppe zugeordnet ist wie $\ideal R_i$, nach Satz XI auch $\ideal L_i$ \emph{relativprim} zu $\bar{\ideal R}_i$, und $\bar{\ideal L}_i$ relativprim zu $\ideal R_i$. Wegen
\[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\]
kommt somit
\[
 \ideal R_i\equiv0(\bar{\ideal R}_i);
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i);
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\]
Damit ist bewiesen:

\textbf{Satz XII.} \emph{Jedes Ideal läßt sich eindeutig darstellen als kleinstes gemeinsames Vielfaches von endlich vielen gegenseitig relativprimen und relativprim-irreduziblen Idealen.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{Eindeutigkeit der isolierten Ideale.}
\end{center}\nopagebreak[4]

\textbf{Definition VI.} \emph{Ist die kürzeste Darstellung $\ideal M=[\ideal R,\ideal L]$ reduziert in bezug auf $\ideal L$, so heißt $\ideal R$ isoliertes Ideal, wenn kein zugehöriges Primideal von $\ideal R$ in einem zugehörigen Primideal von $\ideal L$ aufgeht, m.~a.~W., wenn $\ideal L$ relativprim zu $\ideal R$ ist.}

Danach erfüllt die Darstellung $\ideal M=[\ideal R,\ideal L]$ die Bedingungen der Darstellung $\ideal M=[\ideal R_i,\ideal L_i]$ in Hilfssatz V, und mit Hilfssatz V ist bewiesen:

\textbf{Hilfssatz VI.} \emph{Ist $\ideal R$ isoliertes Ideal der in bezug auf $\ideal L$ reduzierten, kürzesten Darstellung $\ideal M=[\ideal R,\ideal L]$, so ist die Darstellung auch reduziert in bezug auf $\ideal R$.}

Da es sich also bei isolierten Idealen um reduzierte Darstellung handelt, ergänzen sich die bei der Zerlegung von $\ideal R$ und $\ideal L$ in \emph{irreduzible} Ideale auftretenden zugehörigen Primideale zu den eindeutig bestimmten, bei der entsprechenden Zerlegung von $\ideal M$ auftretenden zugehörigen Primidealen. Es geht somit kein zu der Zerlegung in irreduzible Ideale gehöriges Primideal von $\ideal R$ in den übrigen, zu der entsprechenden Zerlegung von $\ideal M$ gehörigen Primidealen auf. Ist umgekehrt diese Bedingung erfüllt, und tritt $\ideal R$ in mindestens einer in bezug auf $\ideal R$ reduzierten Darstellung $\ideal M=[\ideal R,\ideal L]$, also auch in einer reduzierten Darstellung $\ideal M=[\ideal R,\ideal L^*]$ auf, so ist $\ideal R$ nach Definition VI isoliert. Daraus ergibt sich die von dem speziellen Komplement $\ideal L$ unabhängige

\textbf{Definition VIa.} \emph{$\ideal R$ heißt isoliertes Ideal, wenn die zu der Zerlegung in irreduzible Ideale gehörigen Primideale von $\ideal R$ nicht in den übrigen, zu der entsprechenden Zerlegung von $\ideal M$ gehörigen Primidealen aufgehen, und wenn $\ideal R$ in mindestens einer in bezug auf $\ideal R$ reduzierten Darstellung $\ideal M=[\ideal R,\ideal L]$ auftritt.}\footnote{Würde man gewöhnliche zugehörige Primideale (\S~5 Schluß) einführen, so wäre als besondere Bedingung zuzufügen, daß diejenigen von $\ideal L$ alle von denen von $\ideal R$ verschieden sind. Nach der Definition VIa braucht also die Darstellung nicht mehr reduziert in bezug auf das Komplement vorausgesetzt zu werden.}

Seien nun
\[
 \ideal M=[\ideal R,\ideal L]=[\bar{\ideal R},\bar{\ideal L}]
\]
zwei Darstellungen von $\ideal M$ durch isolierte Ideale $\ideal R$ und $\bar{\ideal R}$ und Komplemente $\ideal L$ \NFolio{19}{50}und $\bar{\ideal L}$; derart, daß die zugehörigen Primideale von $\ideal R$ und $\bar{\ideal R}$ übereinstimmen. Ersetzt man $\ideal L$ und $\bar{\ideal L}$ durch solche Teiler $\ideal L^*$ und $\bar{\ideal L}^{*}$, daß die Darstellungen reduziert werden, so stimmen also auch die zugehörigen Primideale von $\ideal L^*$ und $\bar{\ideal L}^{*}$ überein; nach Satz XI wird also $\ideal L^*$ relativprim zu $\bar{\ideal R}$, $\bar{\ideal L}^{*}$ relativprim zu $\ideal R$. Wegen
\[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R)
\]
kommt somit
\[
 \ideal R\equiv0(\bar{\ideal R});
 \qquad
 \bar{\ideal R}\equiv0(\ideal R);
 \qquad
 \ideal R=\bar{\ideal R};
\]
isolierte Ideale sind also \emph{eindeutig} durch die zugehörigen Primideale bestimmt. Dies ergibt insbesondere eine Verschärfung der Sätze VII und IX über die Zerlegung in irreduzible bzw. größte primäre Ideale, wobei nach dem Zusatz zu Satz IX nur kürzeste Darstellung vorausgesetzt zu werden braucht. Zusammenfassend kommt:

\textbf{Satz XIII.} \emph{Bei jeder kürzesten Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von irreduziblen bzw. größten primären Idealen sind die isolierten irreduziblen bzw. größten primären Ideale eindeutig bestimmt; die Vieldeutigkeit bezieht sich nur auf die nicht-isolierten irreduziblen bzw. größten primären Ideale.}\footnote{Dieser Satz ist für Ideale aus Polynomen im Fall der Zerlegung in größte primäre schon ohne Beweis von Macaulay mitgeteilt; seine Definition der isolierten und nicht-isolierten (imbedded) primären Ideale kann als irrationale Fassung der unten mitgeteilten angesehen werden.} \emph{Allgemein sind die isolierten Ideale eindeutig durch die zugehörigen Primideale bestimmt.}

Sind in einer solchen kürzesten Darstellung durch irreduzible, bzw. größte primäre Ideale die Ideale $\ideal B_i$ bzw. $\ideal Q_j$ nicht-isoliert, so sind nach Definition die Komplemente $\ideal A_i$ bzw. $\ideal L_j$ durch $\ideal P_i$ bzw. $\ideal P_j$ teilbar. Es kommt also
\[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{bzw.} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\]
Aus dem Erfülltsein dieser Relationen folgt umgekehrt, daß $\ideal P_i$ bzw. $\ideal P_j$ in mindestens einem zugehörigen Primideal des Komplements, also nach Zusatz zu Satz IX auch in einem zugehörigen Primideal des eine reduzierte Darstellung in bezug auf $\ideal L_j^*$ vermittelnden Teilers $\ideal L_j^*$ von $\ideal L_j$, aufgeht; $\ideal B_i$ bzw. $\ideal Q_j$ sind also nicht-isoliert. \NFolio{19}{51}Insbesondere sind irreduzible Ideale $\ideal B_i$, deren zugehöriges Primideal öfter als einmal bei der Zerlegung von $\ideal M$ auftritt, stets nicht-isoliert. \emph{Nicht-isolierte primäre Ideale sind also auch dadurch charakterisiert, daß eine Potenz jedes Komplements durch sie teilbar wird; isolierte primäre dadurch, daß dies nicht erfüllt sein kann.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{Eindeutige Darstellung eines Ideals als Produkt von teilerfremd-irreduziblen Idealen.}
\end{center}\nopagebreak[4]

Besitzt der zugrunde gelegte Ringbereich $\Sigma$ eine Einheit, d. h. ein Element $\varepsilon$, derart, daß $\varepsilon\cdot a=a$ wird für jedes Element aus $\Sigma$\footnote{$\Sigma$ kann bekanntlich wegen der Kommutativität der Multiplikation nicht mehr als eine Einheit besitzen, denn für irgend zwei Einheiten, $\varepsilon_1$ und $\varepsilon_2$, gilt: $\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$.}, so lassen sich die teilerfremden Ideale definieren durch

\textbf{Definition VIII.} \emph{Zwei Ideale $\ideal R$ und $\ideal S$ heißen teilerfremd, wenn ihr größter gemeinsamer Teiler gleich dem aus allen Elementen von $\Sigma$ bestehenden \protect\Example{16}Einheitsideal $\ideal O=(\varepsilon)$ ist. Ein Ideal heißt teilerfremd-irreduzibel, wenn es sich nicht als kleinstes gemeinsames Vielfaches von paarweise teilerfremden Idealen darstellen läßt.}

Es sei bemerkt, daß zwei teilerfremde Ideale immer gegenseitig relativprim sind. Nach Definition gibt es nämlich zwei Elemente: $r\equiv0(\ideal R)$, $s\equiv0(\ideal S)$ derart, daß $\varepsilon=r+s$ wird. Aus $\ideal T\cdot\ideal R\equiv0(\ideal S)$ folgt aber: $\ideal T\cdot r\equiv0(\ideal S)$, also $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$; und entsprechend kommt aus $\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$ auch $\bar{\ideal T}\equiv0(\ideal R)$\footnote{Die Umkehrung gilt dagegen nicht; z. B. sind die Ideale $\ideal R=(x)$, $\ideal S=(y)$ gegenseitig relativprim, aber nicht teilerfremd.}. Aus Hilfssatz V folgt also, daß jede Darstellung durch paarweise teilerfremde Ideale zugleich \emph{reduziert} ist.

Dem Eindeutigkeitsbeweise liegt zugrunde der Satz X entsprechende

\textbf{Satz XIV.} \emph{Ist $\ideal R$ teilerfremd zu jedem der Ideale $\ideal S_1
\ldots\ideal S_\lambda$, so ist $\ideal R$ auch teilerfremd zu $\ideal S=[\ideal S_1\ldots\ideal S_\lambda]$. Umgekehrt folgt aus der Teilerfremdheit von $\ideal R$ und $\ideal S$ auch die von $\ideal R$ mit jedem $\ideal S_j$. Ist $\ideal R=[\ideal R_1\ldots\ideal R_\mu]$ und jedes $\ideal R_i$ teilerfremd zu jedem $\ideal S_j$, so sind $\ideal R$ und $\ideal S$ teilerfremd; auch hier gilt die Umkehrung.}

Ist nämlich $\ideal R$ teilerfremd zu jedem $\ideal S_j$, so existieren Elemente $s_j$, derart, daß
\[
 s_j\equiv0(\ideal S_j);
 \qquad
 s_j\equiv\varepsilon(\ideal R)
\]
wird. Folglich wird
\[
 s_1\cdot s_2\cdots s_\lambda\equiv0(\ideal S);
 \qquad
 s_1\cdot s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,\ideal S)=(\varepsilon).
\]
Da aber $(\ideal R,\ideal S)$ \NFolio{19}{52}durch jedes $(\ideal R,\ideal S_j)$ teilbar ist, gilt auch die Umkehrung. Die mehrfache Anwendung des Schlusses ergibt den zweiten Teil der Behauptung. Ist nämlich $\ideal R_i$ für festes $i$ teilerfremd zu $\ideal S_1,
\ldots,\ideal S_\lambda$, so wird $\ideal R_i$ teilerfremd zu $\ideal S$. Gilt dies für jedes $i$, so wird, da der Begriff der Teilerfremdheit ein gegenseitiger ist, $\ideal S$ teilerfremd zu $\ideal R$. Umgekehrt folgt aus der Teilerfremdheit von $\ideal R$ und $\ideal S$ die Teilerfremdheit von $\ideal S$ zu $\ideal R_i$, und folglich von $\ideal R_i$ zu $\ideal S_j$.

Der Beweis für Existenz und Eindeutigkeit\footnote{Die Existenz der Zerlegung läßt sich wieder in Analogie zu \S~2 direkt beweisen; auch der Eindeutigkeitsbeweis läßt sich direkt führen (vgl. das in der Einleitung über Schmeidler und Noether-Schmeidler Gesagte). Der hier gegebene Beweis gibt zugleich Einblick in die Struktur der teilerfremd-irreduziblen Ideale.} der Zerlegung in teilerfremd-irreduzible Ideale kommt, wie der entsprechende Beweis bei den relativprimen Idealen, auf eine \emph{eindeutige} Gruppeneinteilung heraus. Da aber die relativprim-irreduziblen Ideale $\ideal R_1,
\ldots,\ideal R_\sigma$ von $\ideal M$ nach Satz XII \emph{eindeutig} definiert sind, ist hier ein Zurückgehen auf die zugehörigen Primideale unnötig.

Wir fassen die eindeutig definierten relativprim-irreduziblen Ideale $\ideal R_1,
\ldots,\ideal R_\sigma$ von $\ideal M$ derart in Gruppen zusammen, daß \emph{jedes Ideal einer Gruppe teilerfremd zu jedem Ideal einer davon verschiedenen Gruppe wird, während die einzelne Gruppe sich nicht in zwei Teilgruppen spalten läßt, derart daß jedes Ideal einer Teilgruppe teilerfremd zu jedem Ideal der andern Teilgruppe wird}. Eine solche Gruppeneinteilung ergibt sich wie folgt: Nach Definition muß die einzelne Gruppe $G$ neben jedem Ideal $\ideal R$ auch alle zu $\ideal R$ nicht teilerfremden Ideale enthalten. Seien diese etwa gegeben durch $\ideal R_{i_1}$; zu diesen seien $\ideal R_{i_1i_2}$ nicht teilerfremd; sei allgemein $\ideal R_{i_1\ldots i_\lambda}$ nicht teilerfremd zu $\ideal R_{i_1\ldots i_{\lambda-1}}$. Da es sich im ganzen nur um endlich viele Ideale handelt, muß das Verfahren nach endlich vielen Schritten abbrechen, d. h. keine von allen vorangehenden verschiedenen Ideale liefern; der so gewonnene Inbegriff von Idealen bildet eine Gruppe $G$ von den gewünschten Eigenschaften. Denn alle nicht in $G$ enthaltenen Ideale sind nach Konstruktion von $G$ teilerfremd zu allen in $G$ enthaltenen. Liegt ferner eine Einteilung in zwei Teilgruppen $G^{(1)}$ und $G^{(2)}$ vor; und sei etwa $\ideal R_{i_1\ldots i_\lambda}$ Element von $G^{(1)}$. Da die Eigenschaft der Teilerfremdheit eine gegenseitige ist, muß $G^{(1)}$ dann auch $\ideal R_{i_1\ldots i_{\lambda-1}},
\ldots,\ideal R_{i_1}$, also auch $\ideal R$ und folglich die ganze Gruppe $G$ enthalten, womit die Irreduzibilität bewiesen ist. Verfährt man mit den nicht in $G$ enthaltenen Gruppen\Sic{153} entsprechend, so kommt somit eine Gruppeneinteilung $G_1,
\ldots G_\tau$ aller $\ideal R$.

Diese \NFolio{19}{53}Gruppeneinteilung ist \emph{eindeutig}; denn sei $G'_1,
\ldots G'_{\tau'}$ eine zweite Einteilung und $\ideal R_{i_1\ldots i_\lambda}$ ein Element von $G'_i$. Dann enthält $G'_i$ auch $\ideal R$ und folglich $G_1$ und kann wegen der Irreduzibilitätsbedingung keine von $G_1$ verschiedenen Elemente enthalten; es wird $G'_i$ gleich $G_1$.

Es sei jetzt $\ideal T_i$ das kleinste gemeinsame Vielfache der in einer Gruppe $G_i$ vereinigten Ideale $\ideal R$. Wir zeigen, daß
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\]
\emph{eine Darstellung von $\ideal M$ durch teilerfremd-irreduzible Ideale wird}. Vorerst zeigt die Auflösung der $\ideal T$ in die $\ideal R$, daß $[\ideal T_1\cdots\ideal T_\tau]$ wirklich $\ideal M$ darstellt. Nach Satz XIV sind ferner die $\ideal T$ paarweise teilerfremd, und jedes $\ideal T$ ist teilerfremd-irreduzibel. Damit ist also die \emph{Existenz} einer solchen Darstellung bewiesen.

Zum Eindeutigkeitsbeweis sei $\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$ eine zweite derartige Darstellung. Löst man die $\bar{\ideal T}$ in ihre relativprim-irreduziblen Ideale $\ideal R$ auf, so sind die bei verschiedenen $\bar{\ideal T}$ auftretenden $\ideal R$ nach Satz XIV zueinander teilerfremd, also auch gegenseitig relativprim; sie stimmen also mit den eindeutig definierten relativprim-irreduziblen Idealen $\ideal R$ von $\ideal M$ überein. Die $\bar{\ideal T}_i$ erzeugen ferner nach Satz XIV eine Gruppeneinteilung $G'_i$ der $\ideal R$ mit den angegebenen Eigenschaften. Da aber diese Gruppeneinteilung \emph{eindeutig} ist und jedes $\bar{\ideal T}_i$ durch die Gruppe $G'_i=G_i$ \emph{eindeutig} bestimmt ist, wird $\bar{\ideal T}_i=\ideal T_i$, womit die \emph{Eindeutigkeit bewiesen} ist.

Für paarweise teilerfremde Ideale wird ferner das \emph{kleinste gemeinsame Vielfache gleich dem Produkt}. Denn nach Satz XIV ist für $\ideal M=[\ideal T_1\cdots\ideal T_\tau]$ auch das Komplement $\ideal L_i$ teilerfremd zu $\ideal T_i$; es gibt also Elemente
\[
 t_i\equiv0(\ideal T_i);
 \qquad
 l_i\equiv0(\ideal L_i);
 \qquad
 \varepsilon=t_i+l_i.
\]
Aus $f\equiv0(\ideal T_i)$; $f\equiv0(\ideal L_i)$ folgt also wegen
\[
 f=f\varepsilon=ft_i+fl_i
 \quad\text{auch}\quad
 f\equiv0(\ideal L_i\cdot\ideal T_i).
\]
Da umgekehrt $\ideal L_i\cdot\ideal T_i$ durch $[\ideal L_i,\ideal T_i]$ teilbar, kommt $[\ideal L_i,\ideal T_i]=\ideal L_i\cdot\ideal T_i$; und durch Fortsetzung des Verfahrens auf $\ideal L_i$ schließlich:
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\]
Damit ist bewiesen:

\textbf{Satz XV.} \emph{Jedes Ideal läßt sich eindeutig darstellen als Produkt von endlich vielen paarweise teilerfremden und teilerfremd-irreduziblen Idealen.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{Ausdehnung der Untersuchung auf Moduln. Anzahlgleichheit der Komponenten bei Zerlegungen in irreduzible Moduln.}
\end{center}\nopagebreak[4]

Wir zeigen jetzt, \NFolio{19}{54}daß der Inhalt der drei ersten Paragraphen, der sich auf \emph{irreduzible}, nicht auf primäre und Prim-Ideale bezieht, unter geringeren Voraussetzungen bestehen bleibt. Diese Paragraphen benutzen nämlich das kommutative Gesetz der Multiplikation nicht und beziehen sich nur auf die Eigenschaft der Ideale, Moduln zu sein, bleiben also erhalten für Moduln in bezug auf nicht-kommutative Bereiche, die jetzt zu definieren sind. Der Definition der Moduln ist ein \emph{Doppelbereich $(\Sigma,T)$} zugrunde zu legen von folgenden Eigenschaften:

\emph{$\Sigma$ ist ein abstrakt-definierter nicht-kommutativer Ring}, d. h. $\Sigma$ ist ein System von Elementen $a,b,c,\ldots$, für die zwei Verknüpfungsarten definiert sind, die Ringaddition $(\#)$ und die Ringmultiplikation $(\times)$, die den in \S~1 aufgestellten Gesetzen genügen, mit Ausnahme des kommutativen Gesetzes 4. der Ringmultiplikation.

$T$ ist ein System von Elementen $\alpha,\beta,\gamma,\ldots$, für das in Verbindung mit $\Sigma$ ebenfalls zwei Verknüpfungen definiert sind, die \emph{Addition}, die aus je zwei Elementen $\alpha,\beta$ eindeutig ein drittes $\alpha+\beta$ erzeugt; die \emph{Multiplikation eines Elementes $\alpha$ aus $T$ mit einem Element $c$ aus $\Sigma$}, die eindeutig ein Element $c\cdot\alpha$ aus $T$ erzeugt.\footnote{Es handelt sich also hier um eine \glqq{}rechtsseitige\grqq{} Multiplikation, einen \glqq{}rechtsseitigen\grqq{} Bereich $T$ und folglich um \glqq{}rechtsseitige\grqq{} Moduln und Ideale. Würde man für $T$ eine linksseitige Multiplikation $\alpha\cdot c$ zugrunde legen, so käme eine entsprechende Theorie der linksseitigen Moduln und Ideale; $M$ enthält neben $\alpha$ auch $\alpha\cdot c$. Das assoziative Gesetz wäre hier von der Form $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$.}

Für diese Verknüpfungen gelten die folgenden Gesetze:
\begin{enumerate}
\item Das assoziative Gesetz der Addition: $(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$.
\item Das kommutative Gesetz der Addition: $\alpha+\beta=\beta+\alpha$.
\item Das Gesetz der unbeschränkten und eindeutigen Subtraktion: es gibt in $T$ ein und nur ein Element $\xi$, das die Gleichung $\alpha+\xi=\beta$ befriedigt (man bezeichnet $\xi=\beta-\alpha$).
\item Das assoziative Gesetz der Multiplikation: $a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$.
\item Das distributive Gesetz:
\[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate}
Aus diesen Bedingungen folgt bekanntlich die Existenz des Nullelements, und die Gültigkeit des distributiven Gesetzes auch für die Verknüpfung von Subtraktion und Multiplikation:
\[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta;
\]
wo $(\dot{-})$ die Subtraktion in $\Sigma$ bedeutet. Enthält $\Sigma$ eine Einheit $\varepsilon$, so soll $\varepsilon\cdot\alpha=\alpha$ gelten für jedes Element $\alpha$ aus $T$.

Unter einem Modul $M$ in $(\Sigma,T)$ \NFolio{19}{55}sei ein System von Elementen aus $T$ verstanden, das den beiden Bedingungen genügt:
\begin{enumerate}
\item \emph{$M$ enthält neben $\alpha$ auch $c\cdot\alpha$, wo $c$ ein beliebiges Element aus $\Sigma$ ist.}
\item \emph{$M$ enthält neben $\alpha$ und $\beta$ auch die Differenz $\alpha-\beta$}; also neben $\alpha$ auch $n\alpha$ für jede ganze Zahl $n$.\footnote{Die ganzen Zahlen sind wieder als abkürzende Zeichen, nicht als Ringelemente zu betrachten.}
\end{enumerate}
Nach dieser Definition \emph{bildet $T$ selbst einen Modul in $(\Sigma,T)$}. Fällt insbesondere der Bereich $T$ und die dort festgelegten Verknüpfungen mit dem Bereich $\Sigma$ und den dort geltenden Verknüpfungen zusammen, so geht der Modul $M$ über in ein (rechtsseitiges) Ideal $\ideal M$ in $\Sigma$. Wird $\Sigma$ noch als kommutativ angenommen, so entsteht der gewöhnliche Idealbegriff, der sich somit als Spezialfall des Modulbegriffs ergibt.\footnote{Das einfachste Beispiel eines Moduls bildet der Modul aus ganzzahligen Linearformen; $\Sigma$ besteht hier aus allen ganzen rationalen Zahlen, $T$ aus allen ganzzahligen Linearformen. Ein etwas allgemeinerer Modul entsteht, wenn man in $\Sigma$ und $T$ ganze algebraische Zahlen statt der ganzrationalen Zahlen nimmt, oder etwa alle geraden Zahlen. Betrachtet man statt der Linearformen jeweils den Komplex aller Koeffizienten als ein Element, so sind die Verknüpfungen in $\Sigma$ und $T$ tatsächlich verschiedene. Ideale in nicht-kommutativen Ringbereichen aus Polynomen bilden den Gegenstand der gemeinsamen Arbeit Noether-Schmeidler. Von Idealen in weiteren speziellen nichtkommutativen Bereichen handeln die Vorlesungen über die Zahlentheorie der Quaternionen von Hurwitz (Berlin, Springer 1919) und die dort zitierten Arbeiten von Du Pasquier.}

Für Moduln bleiben alle Definitionen des \S~1 erhalten: So bedeutet $\alpha\eqzero{M}$ bzw. $N\eqzero{M}$, daß $\alpha$ bzw. jedes Element von $N$ Element von $M$ ist; anders ausgedrückt, $\alpha$ bzw. $N$ ist durch $M$ teilbar. $M$ wird ein echter Teiler von $N$, wenn $M$ von $N$ verschiedene Elemente enthält; aus $N\eqzero{M}$, $M\eqzero{N}$ folgt $M=N$. Auch die Definition des größten gemeinsamen Teilers und des kleinsten gemeinsamen Vielfachen bleibt wörtlich erhalten. Enthält der Modul $M$ insbesondere eine endliche Anzahl von Elementen $\alpha_1\ldots\alpha_\varrho$, derart, daß $M=(\alpha_1\ldots\alpha_\varrho)$, d. h.
\[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\]
wird für jedes $\alpha\eqzero{M}$, wobei die $c_i$ Größen aus $\Sigma$, die $n_i$ ganze Zahlen sind, so heißt $M$ ein \emph{endlicher Modul}, $\alpha_1\ldots\alpha_\varrho$ eine \emph{Modulbasis}.

Wir legen nun im folgenden, analog wie in \S~1, nur \emph{solche Bereiche $(\Sigma,T)$ zugrunde, die die Endlichkeitsbedingung erfüllen: Jeder Modul in $(\Sigma,T)$ ist ein endlicher, besitzt also eine Modulbasis.}

Dann gilt für diesen Bereich $(\Sigma,T)$ Satz I von der endlichen Kette auch für Moduln, wie der dortige Beweis zeigt, und damit sind alle Voraussetzungen für die \S\S~2 und 3 erfüllt. Es läßt sich Definition I und Hilfssatz I über kürzeste und reduzierte Darstellung direkt übertragen; ebenso Satz II über die Darstellbarkeit jedes Moduls als kleinstes gemeinsames Vielfaches von endlich \NFolio{19}{56}vielen irreduziblen Moduln, wobei Hilfssatz II zeigt, daß jede solche kürzeste Darstellung zugleich reduziert ist. Weiter bleibt Satz III erhalten, der die Reduzibilität eines Moduls durch Eigenschaften seines Komplements ausdrückt; und daraus folgt Hilfssatz III und schließlich Satz IV, der die \emph{Anzahlgleichheit der Komponenten bei zwei verschiedenen kürzesten Darstellungen eines Moduls als kleinstes gemeinsames Vielfaches von irreduziblen Moduln} aussagt. Satz IV ergibt noch den Hilfssatz IV als Umkehrung von Hilfssatz I über reduzierte Darstellung.

\emph{Zusatz.} Dieselbe Überlegung zeigt, daß alle diese Sätze und Definitionen erhalten bleiben, wenn man für zweiseitige Bereiche $T$, d. h. solche, die sowohl rechts- wie linksseitig sind, unter Modul durchweg einen \emph{zweiseitigen Modul} versteht, d. h. einen solchen, der neben $\alpha$ auch $c\cdot\alpha$ und $\alpha\cdot c$ enthält; neben $\alpha$ und $\beta$ auch $\alpha-\beta$.

Während all diese Sätze sich nur auf den Begriff der \emph{Teilbarkeit} und des \emph{kleinsten gemeinsamen Vielfachen} stützen, beruhen die weiteren Eindeutigkeitssätze wesentlich auf dem \emph{Produktbegriff} und lassen deshalb eine direkte Übertragung nicht zu. So läßt sich die Definition des primären und Prim-Ideals nicht auf Moduln übertragen, da das Produkt zweier Größen aus $T$ nicht definiert ist. Die formal mögliche Übertragung auf nicht-kommutative Ringe verliert aber ihren Sinn, da hier die Existenz des zugehörigen Primideals sich nicht beweisen läßt\footnote{Es folgt nämlich aus $p_1^{\lambda_1}\eqzero{\ideal Q}$; $p_2^{\lambda_2}\eqzero{\ideal Q}$ hier nicht: $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$, und ebenso folgt aus $(a\cdot b)^\lambda\eqzero{\ideal Q}$ nicht: $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$. Dadurch läßt sich also $\ideal P$ weder als Ideal nachweisen, noch kommt ihm die Eigenschaft der Primideale zu. --- Für zweiseitige Ideale läßt $\ideal P$ sich zwar als Ideal, nicht aber als Primideal nachweisen.} und auch der Beweis, daß ein \protect\Example{54}irreduzibles Ideal primär ist, versagt. Diese beiden Tatsachen bilden aber die Grundlage der folgenden Eindeutigkeitssätze. --- Dagegen lassen sich, wenn der nichtkommutative Ring eine Einheit besitzt, die teilerfremden und teilerfremd-irreduziblen Ideale definieren, und die zum Beweise von Satz II benutzten Überlegungen lassen erkennen, daß jedes Ideal sich als kleinstes gemeinsames Vielfaches von \emph{endlich vielen} paarweise teilerfremden und teilerfremd-irreduziblen Idealen darstellen läßt\footnote{Für spezielle, \glqq{}vollständig reduzible\grqq{} Ideale lassen sich auch hier Eindeutigkeitssätze aufstellen; vgl. gemeinsame Arbeit Noether-Schmeidler.}.

Schließlich sei noch ein hinreichendes Kriterium dafür erwähnt, daß in $(\Sigma,T)$ die Endlichkeitsbedingung erfüllt ist: \emph{Enthält $\Sigma$ eine Einheit und erfüllt die Endlichkeitsbedingung, und ist $T$ selbst ein endlicher Modul in $(\Sigma,T)$, so ist jeder Modul in $(\Sigma,T)$ ein endlicher.}

Aus \NFolio{19}{57}der Existenz der Einheit in $\Sigma$ folgt nämlich für
\[
 \ideal M=(f_1
 \ldots f_\varrho);\qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\]
wo $\bar b_i$ Elemente aus $\Sigma$, $n_i$ ganze Zahlen sind, auch eine Darstellung:
\[
 f=b_1f_1+\cdots+b_\varrho f_\varrho,
\]
wo $b_i$ Elemente aus $\Sigma$ sind. Denn wegen $f_i=\varepsilon f_i$ wird $n_if_i=n_i\varepsilon f_i$, und da $n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$ zu $\Sigma$ gehört, wird $b_i=\bar b_i+n_i\varepsilon$ ein Element aus $\Sigma$. Die Voraussetzung über $T$ sagt nun aus, daß jedes Element $\alpha$ aus $T$ eine Darstellung zuläßt:
\[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\]
und folglich:
\[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\]
wo die zweite Darstellung wegen $\varepsilon\tau_i=\tau_i$ sich wie oben aus der ersten ergibt.

Durchlaufen nun die $\alpha$ die Elemente eines Moduls $M$ aus $(\Sigma,T)$, so durchlaufen die Koeffizienten $a_k$ von $\tau_k$ ein Ideal $\ideal M_k$ aus $\Sigma$; nach dem Obigen wird also für jedes $a_k\eqzero{\ideal M_k}$ auch
\[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\]
Bezeichnet $\alpha^{(i)}$ ein Element aus $M$, für das der Koeffizient von $\tau_k$ gleich $a_k^{(i)}$ wird, so wird $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$ ein zu $M$ gehöriges Element, das nur von $\tau_1,
\ldots,\tau_{k-1}$ abhängt. Auf die Gesamtheit dieser $\tau_k$ nicht mehr enthaltenden Elemente, die einen Modul $M'$ bilden, läßt sich das Verfahren wiederholen, so daß durch endlich oftmalige Wiederholung die \emph{Behauptung bewiesen} ist.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{Spezialfall des Polynombereichs.}
\end{center}\nopagebreak[4]

1. Der zugrunde gelegte Ringbereich $\Sigma$ bestehe aus allen Polynomen von $x_1
\ldots x_n$ mit beliebigen komplexen Koeffizienten, für den nach dem Hilbertschen Theorem von der Modulbasis (Ann. 36) die Endlichkeitsbedingung erfüllt ist. Es handelt sich um den \emph{Zusammenhang unserer Sätze mit den bekannten Sätzen der Eliminations- und Modultheorie}.

Dieser Zusammenhang wird hergestellt durch den folgenden Spezialfall eines bekannten Hilbertschen Satzes\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), \S~3, S. 313.}:

Verschwindet $f$ für jedes (endliche) Wertsystem von $x_1
\ldots x_n$, das Nullstelle aller Polynome eines Primideals $\ideal P$ (Nullstelle von $\ideal P$) ist, so ist $f$ durch $\ideal P$ teilbar. M. a. W.: Ein Primideal $\ideal P$ besteht aus der \emph{Gesamtheit} der Polynome, die in seinen Nullstellen verschwinden\footnote{Dieser Spezialfall läßt sich, wie Lasker [Math. Ann. 60 (1905), S. 607] gezeigt hat, im Fall homogener Formen auch direkt beweisen, und es folgt dann umgekehrt hieraus wieder der Hilbertsche Satz (im homogenen und inhomogenen Fall), den wir so aussprechen können: Verschwindet ein Ideal $\ideal R$ in allen Nullstellen von $\ideal M$, so ist eine Potenz von $\ideal R$ durch $\ideal M$ teilbar. Dieser Satz, und ebenso der Spezialfall, gilt aber nur, wenn der Wertevorrat der $x$ \emph{algebraisch abgeschlossen} ist, kann daher aus unsern Sätzen allein nicht folgen, sondern muß die Wurzelexistenz benutzen; etwa an der Stelle, daß ein Ideal, dessen Nullstellen nur aus $x_1=0,
\ldots,x_n=0$ bestehen, alle Potenzprodukte der $x$ von einer gewissen Dimension an enthält. Der übrige Beweis läßt sich unter Benutzung unserer Sätze gegenüber Lasker etwas vereinfachen. Lasker muß nämlich auch zum Nachweis der Zerlegung eines Ideals in größte primäre den Hilbertschen Satz heranziehen.}.

Verschwindet somit ein Produkt $f\cdot g$ für alle Nullstellen von $\ideal P$, so verschwindet mindestens ein Faktor; die Nullstellen bilden ein \emph{irreduzibles algebraisches Gebilde}. Legt man umgekehrt diese Definition des irreduziblen \NFolio{19}{58}Gebildes zugrunde, so zeigt sich, daß die Gesamtheit der in einem irreduziblen Gebilde verschwindenden Polynome ein Primideal bilden; Primideal und irreduzibles Gebilde entsprechen sich somit eineindeutig. Wegen $\ideal Q\eqzero{\ideal P}$, $\ideal P^\varrho\eqzero{\ideal Q}$ stimmen ferner die Nullstellen eines primären Ideals mit denen seines zugehörigen Primideals überein\footnote{Diese Eigenschaft eines primären Ideals, ein irreduzibles Gebilde zu besitzen, nimmt Macaulay (vgl. Einleitung) zur Definition, während Lasker nur den Begriff der Mannigfaltigkeit eines Gebildes in die Definition aufnimmt, im übrigen abstrakt definiert. Die nur für $x_1=0,
\ldots,x_n=0$ verschwindenden primären Ideale nehmen bei Lasker eine Sonderstellung ein.}. Die Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von größten primären Idealen ergibt also eine Auflösung aller Nullstellen des Ideals in irreduzible Gebilde; und wie Lasker gezeigt hat, gilt auch das Umgekehrte. \emph{Der Eindeutigkeitsnachweis der zugehörigen Primideale entspricht also hier dem Fundamentalsatz der Eliminationstheorie von der eindeutigen Zerlegbarkeit eines algebraischen Gebildes in irreduzible Gebilde}; kann für spezielle Polynombereiche, wo keine eindeutige Produktdarstellung der Polynome durch irreduzible Polynome des Bereichs und folglich auch keine Eliminationstheorie besteht, als Äquivalent dieses Satzes der Eliminationstheorie gelten.

Die den isolierten primären Idealen entsprechenden irreduziblen Gebilde sind genau die bei der \glqq{}Minimalresolvente\grqq{}\footnote{Vgl. etwa J. König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), S. 235.} auftretenden; denn die Nullstellen jedes nicht-isolierten größten primären Ideals sind zugleich Nullstellen mindestens eines isolierten; nämlich eines solchen, dessen zugehöriges Primideal durch das des nicht-isolierten Ideals teilbar ist. Die Eindeutigkeit der isolierten primären Ideale ergibt also in den Exponenten neue invariante Multiplizitätszahlen. Auch die Eindeutigkeitssätze bei der Auflösung der primären Ideale in irreduzible können als Ergänzung der Eliminationstheorie im Sinn der Multiplizität angesehen werden.

Nach \NFolio{19}{59}diesen Bemerkungen lassen sich die verschiedenen Zerlegungen in ihrem Verhalten zu den algebraischen Gebilden deuten. Den paarweise teilerfremden Idealen entsprechen solche Gebilde, die keine gemeinsame Nullstelle besitzen; bei den gegenseitig relativprimen Idealen ist kein irreduzibles Gebilde des einen Ideals zugleich gemeinsame Nullstelle; die größten primären Ideale verschwinden nur in irreduzibeln Gebilden, die alle voneinander verschieden sind; bei der Zerlegung in irreduzible Ideale können dieselben irreduziblen Gebilde auch mehrfach auftreten.

Bemerkt sei noch, daß an Stelle des allgemeinen Polynombereichs auch der Bereich aller homogenen Formen zugrunde gelegt werden kann, denn man überzeugt sich leicht, daß auch bei den dort geltenden Verknüpfungen --- die Addition ist nur für Formen gleicher Dimensionen definiert --- die allgemeinen Sätze erhalten bleiben\footnote{Daß hier aber im Falle der Mehrdeutigkeit neben homogenen auch inhomogene Zerlegungen existieren können, zeigt das Beispiel: $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$.}.

Ein einfachstes Beispiel der vier verschiedenen Zerlegungen --- für das die Formeln unten folgen --- ist nach dem obigen etwa gegeben durch eine Gerade und zwei dazu windschiefe, sich schneidende Gerade, von denen eine einen vom Schnittpunkt verschiedenen Punkt in höherer Multiplizität enthält. Der Zerlegung in teilerfremd-irreduzible Ideale entspricht die Zerlegung in die Gerade und das dazu windschiefe Gebilde; dies Gebilde zerfällt bei der Zerlegung in relativprim-irreduzible Ideale in die beiden Geraden; der Zerlegung in größte primäre Ideale entspricht eine Ablösung des Punktes höherer Multiplizität, während die Zerlegung in irreduzible Ideale eine Auflösung dieses Punktes bedingt.

Nimmt man diesen Punkt zum Anfangspunkt, die durchlaufende Gerade zur $y$-Achse, die diese schneidende Gerade der $x$-Achse parallel, die dazu windschiefe Gerade der $z$-Achse parallel, so wird eine solche Konfiguration etwa dargestellt durch die folgenden \emph{irreduziblen Ideale}\footnote{Davon sind die drei ersten als Primideale irreduzibel; $\ideal B_4$ da es nur die Teiler $(x^2,y,z)$ und $(x,y,z)$ besitzt; $\ideal B_5$ da \emph{jeder} Teiler das Polynom $xy$ enthält.}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
Die \emph{zugehörigen Primideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
Die \emph{größten primären Ideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
Die \emph{relativprim-irreduziblen Ideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
Die \emph{teilerfremd-irreduzibeln Ideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
Daraus kommt das \emph{Gesamtideal}:
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
wobei & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
Dabei sind die Ideale $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ \NFolio{19}{60}isolierte, also auch bei den Zerlegungen in irreduzible und größte primäre Ideale eindeutig bestimmt. Die Ideale $\ideal B_4$ und $\ideal B_5$ bzw. $\ideal Q_4$ sind nicht-isolierte; sie sind nicht eindeutig bestimmt, sondern etwa ersetzbar durch
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z),\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z);
\)}\par
 ebenso ist $\ideal Q_4$ ersetzbar durch
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. Ebenso wie der allgemeine (und der ganzzahlige) Polynombereich erfüllt auch jeder \emph{endliche Integritätsbereich aus Polynomen} --- wie das Hilbertsche Theorem von der Modulbasis zeigt --- die Endlichkeitsbedingung\footnote{Ist umgekehrt für einen Polynombereich die Endlichkeitsbedingung erfüllt, und läßt jedes Polynom mindestens eine Darstellung zu, wo die Multiplikatoren von geringerem Grad in $x$ sind, so ist der Bereich ein endlicher Integritätsbereich.}, wobei die Koeffizienten einem beliebigen Körper zugewiesen werden können. Wir geben noch ein Beispiel für den \emph{Bereich aller geraden Polynome}, als dem einfachsten Bereich, wo wegen $x^2\cdot y^2=(xy)^2$ keine eindeutige Produktdarstellung der Polynome durch irreduzible Polynome des Bereichs existiert. Es handelt sich um die gleiche Konfiguration wie in dem obigen Beispiel, die jetzt gegeben wird durch die \emph{irreduziblen Ideale}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x^2-1,xy,y^2,yz);\qquad
 \ideal B_2=(y^2-1,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_3=(x^2,xy,xz,yz,z^2);\qquad
 \ideal B_4=(x^4,xy,y^2,xz,yz,z^2);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,xz,yz,z^2).
\)}\par\medskip
Die \emph{zugehörigen Primideale} werden:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2).
\)}\par\medskip
Daß $\ideal P_1$ Primideal wird, folgt daraus, daß jedes Polynom des Bereichs von der Form wird:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1).
\)}\par\smallskip
Sei also
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2);\qquad
 f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2),
\)}\par\smallskip
\NFolio{19}{61}so folgt aus $f_1\cdot f_2\eqzero{\ideal P_1}$ das Bestehen der Gleichungen:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \varphi_1\varphi_2+z^2\psi_1\psi_2=0;\qquad
 \varphi_2\psi_1+\varphi_1\psi_2=0
\)}\par
und daraus $f_1\eqzero{\ideal P_1}$ oder $f_2\eqzero{\ideal P_1}$. Genau so zeigt sich, daß $\ideal P_2$ Primideal wird; $\ideal P_3$ wird Primideal, da jedes Polynom des Bereichs mod $\ideal P_3$ einem Polynom von $y^2$ kongruent wird; $\ideal P_4$ besteht aus allen Polynomen des Bereichs. Es werden also auch $\ideal B_1$; $\ideal B_2$ und $\ideal B_3$ als Primideale irreduzibel; $\ideal B_4$ und $\ideal B_5$ besitzen aber je nur den einzigen echten Teiler $\ideal P_4$, sind also notwendig irreduzibel.

Aus den irreduziblen Idealen ergeben sich die \emph{größten primären}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2);
\)}\par\medskip
 die \emph{relativprim-irreduziblen Ideale}:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2),
\)}\par\medskip
 die \emph{teilerfremd-irreduziblen Ideale}:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,(y^2-1)xy^3,xz,yz,z^2).
\)}\par\medskip
Es wird wie im ersten Beispiel:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal T_5]\Sic{154};
\)}\par
\noindent wo \(\displaystyle
 \ideal D_4=(x^4,xy+\lambda x^2,\ldots);\qquad
 \ideal D_5=(x^2+\mu xy,\ldots)\qquad \lambda\cdot\mu\ne1;
\)\par
\noindent \(\displaystyle [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,\overline{\ideal Q}_4];\)\quad
wo \(\displaystyle \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).\)\par
Die übrigen irreduziblen bzw. größten primären Ideale $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ sind als isolierte Ideale eindeutig bestimmt.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{Beispiele aus der Zahlentheorie und der Theorie der Differentialausdrücke.}
\end{center}\nopagebreak[4]

1. Der zugrunde gelegte Bereich $\Sigma$ bestehe aus allen \emph{geraden, ganzen rationalen Zahlen}. $\Sigma$ läßt sich also eineindeutig dem Bereich aller ganzen rationalen Zahlen zuordnen, indem man jeder Zahl $2a$ aus $\Sigma$ die Zahl $a$ entsprechen läßt. Daraus folgt sofort, daß jedes Ideal in $\Sigma$ ein Hauptideal $(2a)$ ist, wobei in der Basisdarstellung $2c=n\cdot2a$ für jedes Element $2c$ des Ideals die ungeraden $n$ nur Abkürzungen für die endlichen Summen bedeuten.

Die \emph{Primideale} des Bereichs sind gegeben durch $\ideal P_0=\ideal O=(2)$ und $\ideal P=(2p)$, wo $p$ eine ungerade Primzahl bedeutet; es ist also jedes Primideal durch $\ideal P_0$, aber durch kein weiteres Primideal teilbar. Die \emph{primären Ideale} sind gegeben durch
\[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{und}\qquad
 \ideal Q_\varrho=(2p^\varrho);
\]
sie sind zugleich \emph{irreduzible Ideale}, und nach dem über die Primideale Gesagten sind je zwei zu verschiedenen ungeraden Primzahlen gehörige gegenseitig relativprim, aber kein $\ideal Q$ ist zu irgendeinem $\ideal Q_{\varrho_0}$ relativprim\footnote{In der Tat folgt aus: $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$ für ungerade $p_1\ne p_2$ stets: $2b\eqzero{2p_2^{\varrho_2}}$; aus $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$ aber nur $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$.}, die $\ideal Q_{\varrho_0}$ sind also die einzigen nicht-isolierten primären Ideale. Der eindeutigen Zerlegung von $a$ in Primzahlpotenzen entspricht die \emph{eindeutige} Darstellung \NFolio{19}{62}des Ideals $(2a)$ durch größte primäre, zugleich irreduzible Ideale:
\[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1)^{\varrho_1}\Sic{155},\ldots,(2p_a)^{\varrho_a}\Sic{156}];
\]
es sind also hier im Gegensatz zu den Beispielen aus dem Polynombereich auch die \emph{nicht-isolierten} größten primären Ideale \emph{eindeutig} bestimmt. Für $\varrho_0=0$ handelt es sich zugleich um eine Darstellung durch gegenseitig relativprime Ideale, während für $\varrho_0>0$ das Ideal relativprim-irreduzibel ist.

Während also im Bereich aller ganzen Zahlen die vier verschiedenen Zerlegungen zusammenfallen, ist dies hier nur der Fall für die beiden Zerlegungen in größte primäre und irreduzible einerseits, und bei $\varrho_0>0$ für teilerfremd-irreduzible (jedes Ideal ist teilerfremd-irreduzibel, da der Bereich keine Einheit besitzt) und relativprim-irreduzible andererseits, während bei $\varrho_0=0$ die teilerfremd-irreduziblen und relativprim-irreduziblen Zerlegungen voneinander verschieden werden. Zugleich bietet sich hier schon ein Beispiel dafür, daß ein Primideal durch ein anderes teilbar sein kann, ohne damit identisch zu sein; allgemeiner dafür, daß \emph{aus der Teilbarkeit nicht die Produktdarstellung folgt}. Das letztere --- eine Folge davon, daß der Bereich keine Einheit enthält --- ist auch der Grund dafür, daß keine eindeutige Produktdarstellung der Zahlen des Bereichs durch irreduzible Zahlen des Bereichs existiert, obwohl jedes Ideal ein Hauptideal wird; die Einführung des kleinsten gemeinsamen Vielfachen erweist sich also hier als notwendig. Es sei noch bemerkt, daß die Verhältnisse genau die \emph{gleichen} bleiben, wenn statt aller geraden Zahlen alle durch eine \emph{feste Primzahl oder Primzahlpotenz teilbaren Zahlen} zugrunde gelegt werden.

Dagegen werden auch noch \emph{irreduzible und primäre Ideale verschieden}, wenn $\Sigma$ aus \emph{allen durch eine zusammengesetzte Zahl} $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$ \emph{teilbaren Zahlen} besteht. Es wird wieder jedes Ideal ein Hauptideal $(g\cdot a)$, und die \emph{Primideale} sind wieder gegeben durch $\ideal P_0=\ideal O=(g)$; $\ideal P=(g\cdot p)$, wo $p$ eine von den in $g$ aufgehenden Primzahlen $\mathfrak p$ verschiedene Primzahl bedeutet. Dagegen sind die \emph{irreduziblen Ideale} gegeben durch $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$; $\ideal B_\varrho=(g\cdot p^\varrho)$; die \emph{primären Ideale} durch $\ideal Q_\varrho=\ideal B_\varrho$ und durch die von den irreduziblen verschiedenen
$
 \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu})
$,
wobei die $\ideal B_{\lambda_i}$ und $\ideal Q_{\lambda_1\ldots\lambda_\nu}$ alle dasselbe zugehörige Primideal $\ideal P_0=(g)$ besitzen. Auch hier besteht Eindeutigkeit der Zerlegung in irreduzible Ideale, und folglich auch für die Zerlegung in größte primäre Ideale, es sind also wieder auch die nicht-isolierten Ideale eindeutig bestimmt.

2. Ein Beispiel eines \emph{nicht-kommutativen Ringbereichs} bietet die in der Arbeit Noether-Schmeidler behandelte Idealtheorie in nicht-kommutativen Polynombereichen. Es handelt sich insbesondere um \glqq{}vollständig-reduzible\grqq{} \NFolio{19}{63}Ideale, d. h. solche, bei denen die Komponenten der Zerleguug\Sic{157} paarweise teilerfremd sind und keine echten Teiler besitzen; die Komponenten sind also a fortiori irreduzibel. Es ergibt sich somit in Ergänzung der dort bewiesenen Isomorphie nach \S~9 noch die \emph{Anzahlgleichheit der Komponenten} bei zwei verschiedenen Zerlegungen. Damit ist für die als Spezialfall der Arbeit sich ergebende Zerlegung der Systeme partieller oder gewöhnlicher linearer Differentialausdrücke ein Resultat gewonnen, das selbst in dem bekannten Fall eines gewöhnlichen linearen Differentialausdrucks nicht bemerkt gewesen zu sein scheint.

Zugleich liefert das System $T$ aller Restklassen eines festen Ideals $\ideal M$ zusammen mit dem nicht-kommutativen Polynombereich $\Sigma$ einen Doppelbereich $(\Sigma,T)$, wo $T$ Moduleigenschaft in bezug auf $\Sigma$ hat. Denn die Differenz zweier Restklassen ist wieder eine Restklasse, und ebenso das Produkt einer Restklasse mit einem beliebigen Polynom, während das Produkt zweier Restklassen nicht existiert (a. a. O. \S~3). Die dort als \glqq{}Untergruppen\grqq{} bezeichneten Systeme von Restklassen bilden somit Beispiele von Moduln in Doppelbereichen $(\Sigma,T)$, wo der zugrunde gelegte Ringbereich $\Sigma$ nicht-kommutativ ist.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{Beispiel aus der Elementarteilertheorie.}
\end{center}\nopagebreak[4]

Es handelt sich um eine durch die allgemeinen Entwicklungen bedingte Auffassung der Elementarteilertheorie, die aber selbst als \emph{bekannt} vorausgesetzt wird.

Sei $\Sigma$ der Bereich aller ganzzahligen Matrizen aus $n^2$ Elementen, für die Addition und Multiplikation in dem für Matrizen gebräuchlichen Sinn definiert sei. $\Sigma$ wird also ein \emph{nicht-kommutativer Ringbereich}; die Ideale sind somit im allgemeinen einseitig, die zweiseitigen nur als Spezialfall darin enthalten\footnote{Die Idealtheorie dieser Bereiche bildet den Gegenstand der Arbeiten von Du Pasquier: Zahlentheorie der Tettarionen, Dissertation Zürich, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906). Zur Theorie der Tettarionenideale, ibid., 52 (1907). Der Inhalt der zweiten Arbeit ist der Nachweis, daß jedes Ideal ein Hauptideal wird.}.

Wir zeigen zuerst, daß \emph{jedes Ideal} ein \emph{Hauptideal} wird. Dazu ordnen wir (bei rechtsseitigen Idealen) jeder Matrix $A=(a_{ik})$ \NFolio{19}{64}einen Modul
\[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,\ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\]
aus ganzzahligen Linearformen zu. Umgekehrt entspricht diesem Modul jede Matrix, die eine Basis von $\mathsf{A}$ liefert, also neben $A$ auch $UA$, wo $U$ unimodular ist. Allgemeiner entspricht dem Produkt $PA$ ein Modul $\mathsf{B}$, der Vielfaches von $\mathsf{A}$ wird. Eine einzelne Linearform aus $\mathsf{A}$ wird durch solche $P$ gegeben, die nur eine von Null verschiedene Zeile enthalten.

Seien nun $A_1,A_2,\ldots,A_\nu,\ldots$ alle Elemente eines Ideals $\ideal M$; $\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$ die ihnen zugeordneten Moduln, $\mathsf{A}$ deren größter gemeinsamer Teiler und $UA$ die allgemeinste, diesem Modul $\mathsf{A}$ zugeordnete Matrix. Jeder einzelnen Linearform aus $\mathsf{A}$ entspricht dann nach der Definition des größten gemeinsamen Teilers eine Matrix $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$, wo nach dem obigen die $P$ nur eine von Null verschiedene Zeile besitzen. Daraus folgt, daß auch die einer Basis von $\mathsf{A}$ entsprechende Matrix $A$ eine solche Darstellung, jetzt mit allgemeinem $P$, zuläßt und folglich ein Element aus $\ideal M$ wird. Da ferner jeder Modul $\mathsf{A}_i$ durch $\mathsf{A}$ teilbar ist, wird jede Matrix $A_i$ durch $A$ teilbar; \emph{$A$ und allgemein $UA$ bildet eine Basis von $\ideal M$.} Handelt es sich um linksseitige Ideale, so sind entsprechend die Spalten jeder Matrix als Basis eines Moduls zu betrachten; jedes Ideal wird ein Hauptideal, für das neben $A$ auch $AV$ eine Basis wird, unter $V$ eine beliebige unimodulare Matrix verstanden.

Wir legen nun im folgenden zum Zusammenhang mit der Elementarteilertheorie \emph{zweiseitige Ideale} zugrunde, bei denen also insbesondere neben $A$ auch $PAQ$ zum Ideal gehört. Dann ist die allgemeinste Basis eines solchen Ideals nach dem obigen gegeben durch $UAV$, wo $U$ und $V$ unimodular sind. Die Basiselemente erschöpfen also eine \emph{Klasse äquivalenter Matrizen}\footnote{Den Basiselementen der einseitigen Ideale entsprechen Rechts- bzw. Linksklassen.}, und es besteht eineindeutige Beziehung zwischen Ideal und Klasse, folglich auch zwischen Ideal und Elementarteilersystem $(a_1\mid a_2\mid\cdots\mid a_n)$ der Klasse, wo die $a_i$ bekanntlich nicht-negative ganze Zahlen sind, von denen jede in der folgenden aufgeht. Die in der durch die Elementarteiler bedingten Normalform auftretende Matrix der Klasse läßt sich somit als spezielle Basis des Ideals auffassen; aus der Teilbarkeit der Ideale, bzw. Klassen folgt die der Elementarteiler, und umgekehrt.

Nun hat aber Du Pasquier a. a. O. \S~11 gezeigt, daß bei jedem zweiseitigen Ideal der Rang $n$ ist und alle Elementarteiler übereinstimmen. Um den Fall allgemeiner Elementarteiler betrachten zu können, müssen wir daher nicht von den Idealen, sondern direkt von den zweiseitigen Klassen ausgehen (die ebenfalls durch große deutsche Buchstaben bezeichnet werden sollen). Eine Klasse $\mathfrak A=UAV$ \NFolio{19}{65}ist dabei also durch eine andere $\mathfrak B$ teilbar, wenn $A=PBQ$ wird.

Allgemein gilt: \emph{Das kleinste gemeinsame Vielfache (der größte gemeinsame Teiler) zweier Klassen wird erhalten durch Bildung des kleinsten gemeinsamen Vielfachen (des größten gemeinsamen Teilers) der entsprechenden Elementarteilersysteme}\footnote{In der Arbeit: Zur Theorie der Moduln, Math. Ann. 52 (1899), S. 1 definiert E. Steinitz das kleinste gemeinsame Vielfache (den größten gemeinsamen Teiler) von Klassen durch kleinste gemeinsame Vielfache und größte gemeinsame Teiler der Elementarsysteme. Unabhängig davon findet sich das kleinste gemeinsame Vielfache von Klassen als \glqq{}Kongruenzkomposition\grqq{} bei H. Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), S. 1.}. Denn seien $(a_1\mid a_2\mid\cdots\mid a_n)$; $(b_1\mid b_2\mid\cdots\mid b_n)$; $(c_1\mid c_2\mid\cdots\mid c_n)$, wo $c_i=[a_i,b_i]$, bzw.\ die Elementarteilersysteme von $\mathfrak A$, $\mathfrak B$, $\mathfrak C^*$, und sei $\mathfrak C=[\mathfrak A,\mathfrak B]$. Dann ist $\mathfrak C^*$ durch $\mathfrak A$ und $\mathfrak B$, also durch $\mathfrak C$ teilbar, umgekehrt sind die Elementarteiler von $\mathfrak C$ durch die von $\mathfrak C^*$ teilbar, also ist $\mathfrak C$ durch $\mathfrak C^*$ teilbar und somit $\mathfrak C=\mathfrak C^*$. Entsprechend ergibt sich der Beweis für den größten gemeinsamen Teiler,

Der eindeutigen Darstellung der \protect\Example{17}Elementarteiler $a_i$ als kleinstes gemeinsames Vielfaches von Primzahlpotenzen entspricht somit eine Darstellung von $\mathfrak A$ als kleinstes gemeinsames Vielfaches von Klassen $\mathfrak Q$, deren Elementarteiler gegeben sind durch die Potenzen \emph{einer} Primzahl, in Zeichen
\[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0);
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\]
Ist insbesondere der Rang $\varrho$ gleich $n$, so hat man hier eine Zerlegung in teilerfremde und teilerfremd-irreduzible Klassen, die trotz des nicht-kommutativen Bereichs eindeutig ist.

Die Klassen $\mathfrak Q$ lassen sich weiter zerlegen in Klassen, die dem Elementarteilersystem ensprechen\Sic{158}:
\[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1});\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots;\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\]
wo in $\mathfrak B_\nu$ jeweils $(\nu-1)$-mal die Zahl $1$ auftritt. Ist dabei etwa $r_1=r_2=\cdots=r_\mu=0$, so werden $\mathfrak B_1\ldots \mathfrak B_\mu$ gleich der Einheitsklasse und sind folglich bei der Zerlegung wegzulassen; das gleiche gilt für $\mathfrak B_{\varrho+1}$, wenn $\varrho=n$ ist. Ist ferner etwa $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$, so werden $\mathfrak B_{\nu+1},\ldots \mathfrak B_{\nu+\lambda}$ echte Teiler von $\mathfrak B_\nu$, sind also gleichfalls auszuscheiden. Bezeichnen $\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}$ die übrigbleibenden, die jetzt eine kürzeste Darstellung ergeben, so wird $\mathfrak Q=[\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}]$ \emph{die eindeutige Zerlegung von $\mathfrak Q$ in irreduzible Klassen.} Sei nämlich $\mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})$ darstellbar als kleinstes gemeinsames Vielfaches von $\mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})$ und $\mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu})$: dann muß im Elementarteilersystem von $\mathfrak C$ und $\mathfrak D$ an den ersten $(\nu-1)$ Stellen die Zahl $1$ stehen; an $\nu$-ter \NFolio{19}{66}Stelle muß der Exponent $s_1$ oder $t_1$, etwa $s_1$, gleich $r_\nu$ werden. Da aber $r_\nu=s_1\leqq s_2\leqq s_\lambda\leqq r_\nu\Sic{159}$ wird, so kommt $\mathfrak C=\mathfrak B_\nu$, also ist $\mathfrak B_\nu$ \emph{irreduzibel}\footnote{Dagegen sind die $\mathfrak B$ noch in einseitige Klassen reduzibel; hier besteht keine eindeutige Beziehung mehr zwischen Elementarteilern und Klasse, und damit auch keine eindeutige Zerlegung in irreduzible einseitige Klassen. Das zeigt etwa das folgende mir von H. Brandt angegebene Beispiel der Zerlegung in rechtsseitige Klassen (wo die Klassen durch eine Basismatrix dargestellt sind, bzw. durch den entsprechenden Modul):
\[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\]
In der Tat besitzen die Moduln $(\xi,p\eta)$; $(p\xi,\eta)$; $(p\xi,(p-1)\xi+\eta)$ jeweils als echten Teiler nur den Modul $(\xi,\eta)$, sind also irreduzibel und sind ferner voneinander verschieden.}. Dasselbe gilt für $\mathfrak B_{\varrho+1}$, wo $p$ durch $0$ zu ersetzen ist. Jede dieser irreduziblen Klassen gibt aber, wie die Bildung des kleinsten gemeinsamen Vielfachen zeigt, einen bestimmten Exponenten, und die Stelle, wo dieser Exponent im Elementarteilersystem von $\mathfrak Q$, bzw. $\mathfrak A$ zum erstenmal auftritt, während $\mathfrak B_{\varrho+1}$ den Rang angibt. Da diese Zahlen durch das Elementarteilersystem von $\mathfrak Q$, bzw. $\mathfrak A$ eindeutig festgelegt sind, und da die Beziehung zwischen Elementarteilern und Klasse eineindeutig ist, ist somit die Zerlegung von $\mathfrak Q$, und ebenso die einer beliebigen Klasse, in irrreduzible\Sic{160} Klassen, \emph{eindeutig}.

Zusammenfassend läßt sich sagen: \emph{Jede zweiseitige Klasse $\mathfrak A$ aus ganzzahligen Matrizen von beschränkter Elementenzahl läßt sich eindeutig darstellen als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen zweiseitigen Klassen. Jede irreduzible Klasse repräsentiert dabei einen festen Primteiler des Elementarteilersystems von $\mathfrak A$, einen zugehörigen Exponenten und die Stelle, wo dieser Exponent zum erstenmal auftritt. Die dem Teiler $0$ entsprechende irreduzible Klasse gibt den Rang von $\mathfrak A$ an.}

\begin{flushleft}
Erlangen, Oktober 1920.
\end{flushleft}
\begin{center}
(Eingegangen am 16. 10. 1920.)
\end{center}

\PaperStart{20}{1922}{Ein algebraisches Kriterium für absolute Irreduzibilität}\NFolio{20}{26}
\setcounter{footnote}{0}
\section*{Ein algebraisches Kriterium für absolute Irreduzibilität.}
\begin{center}
Von\\[0.25em]
Emmy Noether in Göttingen.\\[0.6em]
Math. Ann. 85 (1922), S. 26--33
\end{center}

Ein Polynom --- mit Koeffizienten aus einem beliebigen, abstrakt definierten Körper --- heißt \emph{\protect\Example{1}absolut irreduzibel}, wenn es irreduzibel bleibt in dem algebraisch-abgeschlossenen Körper, zu dem der Koeffizientenbereich sich erweitern läßt\srcfnmark{1)}.\srcfntext{1)}{Daß sich jeder Körper, und zwar im wesentlichen eindeutig, zu einem algebraisch-abgeschlossenen erweitern läßt, d.~h. zu einem solchen, in dem jedes Polynom \emph{einer} Veränderlichen in Linearfaktoren zerfällt, hat E. Steinitz in seiner \glqq{}Algebraischen Theorie der Körper\grqq{} (J. f. M. \textbf{137} (1910), S.~167) gezeigt; und hat damit das rationale Äquivalent für den Fundamentalsatz der Algebra gegeben.}\addtocounter{footnote}{1} Ich zeige im folgenden, daß die absolute Irreduzibilität, im Gegensatz zu der Irreduzibilität in bezug auf einen vorgegebenen Körper, sich \emph{algebraisch} fassen läßt; genauer gilt der Satz:

\emph{Jedem Polynom von $n\geqq2$ Veränderlichen mit unbestimmten Koeffizienten läßt sich eine ganze rationale, ganzzahlige Funktion dieser Koeffizienten und weiterer Unbestimmten zuordnen, die Reduzibilitätsform; derart, daß für jedes spezielle Polynom gleichen Grades die notwendige und hinreichende Bedingung für absolute Irreduzibilität im Nichtverschwinden der Reduzibilitätsform gegeben ist.} Mit anderen Worten: \emph{Für jedes spezielle Wertsystem der Koeffizienten, für das die Reduzibilitätsform identisch in den Unbestimmten verschwindet und das keine Graderniedrigung bedingt, wird das spezielle Polynom reduzibel, und umgekehrt.}

Betrachtet man statt der Polynome homogene Formen in einer Veränderlichen mehr, so tritt an Stelle der Gradbedingung die einfachere, daß das Koeffizientensystem nicht identisch verschwindet.

Als direkte Folgerung des Satzes ergibt sich noch der zuerst von A. Ostrowski aufgestellte\srcfn{2)}{Zur arithmetischen Theorie der algebraischen Größen. Gött. Nachr. 1919, S.~279 (Hilfssatz S.~296). --- Für den Fall der aus gewöhnlichen Zahlen bestehenden Körper ist Ostrowski, wie mir bekannt ist, auch auf den obigen Hauptsatz gekommen; er wird seine diesbezüglichen Untersuchungen demnächst veröffentlichen. Daß bei meiner Beweisanordnung der Hauptsatz für beliebige, abstrakt definierte Körper gilt, beruht darauf, daß die für Unbestimmte gebildete Reduzibilitätsform von dem \emph{speziell zugrunde gelegten Körper unabhängige Zahlkoeffizienten} besitzt.}:

\emph{\leavevmode\NFolio{20}{27}Jedes absolut irreduzible Polynom mit algebraischen Zahlen als Koeffizienten bleibt irreduzibel modulo jedes Primideals eines endlichen algebraischen Körpers $\frK$, der den Koeffizientenbereich enthält, mit Ausnahme höchstens einer endlichen Anzahl von Primidealen aus $\frK$. Insbesondere kann $\frK$ auch der Körper der rationalen Zahlen sein.}

Auf weitere Anwendungen zur Theorie der relativ ganzen Funktionen\srcfn{3)}{D. Hilbert, Mathematische Probleme. Gött. Nachr. 1900, S.~253, Problem 14.} gedenke ich an anderer Stelle einzugehen.

1. Es sei vorerst gezeigt, daß \emph{jedes Polynom von $n\geqq2$ Veränderlichen mit unbestimmten Koeffizienten absolut irreduzibel} ist. Sei nämlich gesetzt:
\srcnumdisplay{(1)}{%
\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
}
\noindent wo die $A$ und $B$ Unbestimmte bedeuten, und die $C(A,B)$ ganzzahlige, bilineare Verbindungen der $A$ und $B$ werden. Es werden daher die Quotienten $D=C(A,B)/C_{0\ldots0}(A,B)$
rationale Funktionen der Quotienten $A/A_{0\ldots0}$ und $B/B_{0\ldots0}$; die Anzahl dieser Funktionen wird aber größer als die ihrer Argumente; denn sie beträgt bzw.\ $\binom{l+m+n}{n}-1,\ \binom{l+n}{n}-1,\ \binom{m+n}{n}-1,$ und es gilt.
\[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad\text{für } n\geqq2,\ l>0,\ m>0.
\]
Somit besteht mindestens \emph{eine} algebraische Relation zwischen den $D(A,B)$ und folglich auch zwischen den $C(A,B)$:
\srcnumdisplay{(2)}{%
\varPhi(Z)\ne0\quad[\text{identisch in }Z_{k_1\ldots k_n}],\
\varPhi(C(A,B))=0\quad[\text{identisch in }A,B],
}
\noindent wo $\varPhi$ ein ganzzahliges Polynom bedeutet.

Ein Polynom mit \emph{Unbestimmten $Z$} als Koeffizienten:
\srcnumdisplay{(3)}{%
E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m)
}
\noindent ist also für $n\geqq2$ notwendig \emph{absolut irreduzibel}\srcfnmark{4)}.\srcfntext{4)}{Denn die Unbestimmten $Z$ sind nach der Ausdrucksweise von 2. nicht Nullstellen von $\mathfrak P$.}\addtocounter{footnote}{1}

2. Die Gesamtheit dieser Polynome $\varPhi(Z)$, die bei der Substitution $Z=C(A,B)$ identisch in $A,B$ verschwinden, bildet ein \emph{Ideal aus Polynomen}\srcfnmark{5)},\srcfntext{5)}{Diese Gesamtheiten werden gewöhnlich als Moduln bezeichnet; tatsächlich ist aber die sie charakterisierende Eigenschaft --- sie enthalten neben $\varPhi_1$ und $\varPhi_2$ auch $\varPhi_1-\varPhi_2$, neben $\varPhi$ auch $\varPsi\cdot\varPhi$, wo $\varPsi$ ein beliebiges ganzzahliges Polynom in $Z$ bedeutet --- die Idealeigenschaft.}\addtocounter{footnote}{1} genauer ein \emph{Primideal $\mathfrak P$}; denn verschwindet vermöge der Substitution ein Produkt $\varPhi_1\varPhi_2$, so verschwindet mindestens ein Faktor. Da (2) identisch in $A,B$ erfüllt \NFolio{20}{28}ist, bleibt es bestehen für jedes spezielle Wertsystem $\mathsf{A},\mathsf{B}$; wo $\mathsf{A},\mathsf{B}$ und folglich auch $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ Größen irgendeines Körpers bedeuten. \emph{Die Koeffizienten $\mathsf{\Gamma}$ jedes in einem Erweiterungskörper reduziblen Polynoms genügen also den Bedingungen $\varPhi(\mathsf{\Gamma})=0$}, sind Nullstellen von $\mathfrak P$, oder auch der endlich vielen Basispolynome von $\mathfrak P$; es handelt sich jetzt um den \emph{Nachweis der Umkehrung}.

Dazu ist zu bemerken, daß alle Beziehungen zwischen $A,B,C$ erhalten bleiben, wenn man die Polynome (1) durch Einführung einer neuen Veränderlichen $y$ in \emph{homogene Formen} $F(x,y)$, $G(x,y)$, $H(x,y)$ der Dimensionen $l,m,l+m$ verwandelt. Es werden also auch solche Koeffizienten $\mathsf{\Gamma}$ Nullstellen von $\mathfrak P$, bei denen etwa $F(x,y)$\srcfn{6)}{Polynome und Formen, die dadurch entstehen, daß die Unbestimmten in $F,G,\ldots,f,g,\ldots$ durch spezielle Wertsysteme ersetzt werden, bezeichne ich durchweg durch \emph{Überstreichen}: $\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$.} eine Potenz von $y$ wird, denen also durch den Übergang zu inhomogenen Polynomen eine Graderniedrigung von $\bar H(x)$ und kein Zerfallen entspricht. Es wird sich zeigen, daß mit Ausnahme dieser Graderniedrigung die Umkehrung immer gilt; daß also insbesondere für \emph{homogene Formen die Umkehrung ausnahmslos gilt}, sobald nicht alle $\mathsf{\Gamma}$ verschwinden; mit anderen Worten, daß \emph{jede Nullstelle von $\mathfrak P$ durch die Parameterdarstellung $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ mit Größen $\mathsf{A},\mathsf{B}$ eines Erweiterungskörpers geliefert wird}\srcfnmark{7)}.\srcfntext{7)}{Daß \glqq{}im allgemeinen\grqq{} die Nullstellen von $\mathfrak P$ durch die Parameterdarstellung geliefert werden, folgt aus der Eigenschaft des Primideals $\mathfrak P$, ein irreduzibles algebraisches Gebilde zu definieren. Daraus folgt aber bekanntlich nicht --- was ich ursprünglich übersehen hatte und worauf mich A. Ostrowski vor längerer Zeit aufmerksam machte ---, daß die Parameterdarstellung für kein spezielles Wertsystem versagt. --- Der hier gegebene Beweis stützt sich auf elementarere Begriffe.}\addtocounter{footnote}{1}

Diesen Nachweis führe ich durch direkte Bildung von endlich vielen Funktionen $\varPhi(Z)$; ich ordne nämlich vermöge der Kroneckerschen Substitution
\begingroup\postdisplaypenalty=10000\relax\[
 x_\lambda=\xi^{d^{\,n-\lambda}}\text{\srcfnmark{8)}}
\]\srcfntext{8)}{Festschrift, S.~11.}\endgroup
den Polynomen (1) solche von \emph{einer} Veränderlichen zu; zeige, daß hier Lücken in den Exponenten auftreten, und komme durch Bildung der Norm der entsprechenden Koeffizienten zu den Funktionen $\varPhi(Z)$ und zu dem gesuchten Kriterium.

\addtocounter{footnote}{1}

3. Es sei gesetzt:
\srcnumdisplay{(4)}{%
\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
}
Dann entsprechen vermöge \NFolio{20}{29}der Kroneckerschen Substitution den Polynomen $F,G,H$ in (1) bzw. die Polynome
\srcnumdisplay{(5)}{%
\begin{aligned}
 f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
 g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
 h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
}
Dies Entsprechen ist bekanntlich \emph{ein-eindeutig}, da für alle in (5) auftretenden \emph{(induzierten)} Exponenten aus $k=0$ auch $k_1=0,\ldots,k_n=0$ folgt; und somit aus $i+j=i'+j'$ auch: $i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$. Es können also nur dann verschiedene Produkte $\xi^i\xi^j$ den gleichen Exponenten $\xi^k$ liefern, wenn auch die entsprechenden $x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ zum gleichen Exponenten führen. Somit kommt:
\srcnumdisplay{(6)}{%
h(\xi)=f(\xi)g(\xi),
}
\noindent und aus dem Erfülltsein einer Relation (6), derart daß in $f(\xi)$ und $g(\xi)$ keine von den induzierten Exponenten verschiedene auftreten, folgt rückwärts
\srcnumdisplay{(7)}{%
H(x)=F(x)G(x).
}
Dabei \emph{treten bei den induzierten Exponenten in $f(\xi)$ und $g(\xi)$ tatsächlich Lücken auf}. Denn es wird der höchste Exponent von $f(\xi)$ gleich $l\cdot d^{n-1}$, der zweithöchste gleich $(l-1)d^{n-1}+d^{n-2}$; die Differenz $d^{n-2}\cdot(d-1)>1$ wegen $d=l+m+1\geqq3$; $n\geqq2$; und dasselbe gilt für $g(\xi)$.

Die für die Unbestimmten $A,B$ geltenden Relationen (6) und (7) bleiben erhalten für jedes spezielle Wertsystem $\mathsf{A},\mathsf{B}$. Damit dabei die Gradzahlen erhalten bleiben, homogenisiere ich (6) und (7) vermöge der Veränderlichen $\eta$ und $y$. \emph{Eine homogene Form $\bar{H}(x,y)$ zerfällt also dann und nur dann in einem algebraischen Erweiterungskörper, wenn in diesem die entsprechende binäre Form $\bar{h}(\xi,\eta)$ sich so in zwei Faktoren spalten läßt, daß keine von den induzierten Exponenten verschiedene in den Faktoren auftreten.}

4. Um die am Schluß von 2. erwähnte Bildung der Norm durchzuführen, mögen
\[
 a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\]
neue Unbestimmte bedeuten. Es sei gesetzt
\srcnumdisplay{(8)}{%
\begin{aligned}
 \varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
     =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
 \psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
     =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
 \chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
     =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q},
\end{aligned}
}
\noindent wo also $r,s,t$ jeweils die homogen gemachten symmetrischen Elementarfunktionen bedeuten; d.~h. diejenigen in jeder einzelnen Reihe linearen symmetrischen Funktionen der Reihen $a,b$, aus denen sich jeweils alle ganzzahligen \NFolio{20}{30}symmetrischen Funktionen, die in jeder einzelnen Reihe homogen und gleicher Dimension sind, ganz und ganzzahlig --- und zwar nur auf eine Art --- zusammensetzen lassen.

Ich bilde nun mit weiteren Unbestimmten $u_{\mu\nu}$ die Linearform
\srcnumdisplay{(9)}{%
\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
}
\noindent die Summation über vorgegebene Indizes $\mu$ und $\nu$ erstreckt. Das Produkt von $\zeta(u)$ mit allen, durch die Permutation der Reihe\Sic{161} $a,b$ entstehenden, von $\zeta(u)$ und unter sich verschiedenen Konjugierten --- die Norm $N(\zeta(u))$ von $\zeta(u)$ in bezug auf den Körper der $t(a,b)$, wenn $\zeta(u)$ als Funktion des Körpers der $r_\mu(a,b)$ und $s_\nu(a,b)$ aufgefaßt wird --- wird dann eine ganzzahlige symmetrische Funktion aller Reihen $a,b$, in jeder Reihe homogen und gleicher Dimension, also nach dem obigen eine eindeutig bestimmte, ganze ganzzahlige Funktion der $t(a,b)$ und $u_{\mu\nu}$:
\srcnumdisplay{(10)}{%
N(\zeta(u,a,b))=T(t(a,b),u)\qquad[\text{identisch in }a,b,u].
}
Dieselbe Überlegung zeigt, daß auch
\[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[\text{identisch in }a,b,u,z]
\]
wird, wo alle $T$ ganze, ganzzahlige Funktionen der $t$ und $u$ bedeuten. Beide Seiten dieser Identität verschwinden für $z=\zeta(u)$; und zwar wegen der algebraischen Unabhängigkeit der symmetrischen Elementarfunktionen $r(a,b)$, $s(a,b)$ identisch in $r,s$, wenn man $t(a,b)$ nach (8) gleich einer ganzzahligen bilinearen Verbindung $w(r,s)$ der $r$ und $s$ setzt, und $\zeta(u)$ als Funktion von $r$ und $s$ auffaßt. Somit kommt
\srcnumdisplay{(11)}{%
\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[\text{identisch in }r,s,u].\ \text{\srcfnmark{9)}}\end{gathered}
}
\srcfntext{9)}{(11) stellt, wenn die Summation in (9) über alle Indizes erstreckt wird, die Kroneckersche Erweiterung des Gaußschen Satzes dar, und zwar im wesentlichen in der Kroneckerschen Beweisanordnung (Zur Theorie der Formen höherer Stufen, Berliner Ber. 1883, Werke, 2, S.~417).}
\addtocounter{footnote}{1}

Die Identitäten (10) und (11) bleiben erhalten für alle speziellen Wertsysteme $\alpha,\beta$ von $a,b$; bzw. $\varrho,\sigma$ von $r,s$. Sind $\varrho,\sigma$ insbesondere so gewählt, daß alle Produkte $\varrho_\mu\sigma_\nu$ verschwinden --- wo $\mu,\nu$ die in (9) auftretenden Indizes bedeuten --- so daß also $\zeta(u)$ durch die Substitution verschwindet, so kommt, wenn $w(\varrho,\sigma)=\tau$ gesetzt wird, nach (11):
\srcnumdisplay{(12)}{%
T(\tau,u)=0\qquad[\text{identisch in }u].
}

Seien umgekehrt $\tau_0,\ldots,\tau_{p+q}$ solche nicht sämtlich verschwindende \emph{Wertsysteme, daß} (12) \emph{erfüllt ist.} Da in einem algebraischen Erweiterungskörper eine Zerlegung existiert\Sic{162}
\srcnumdisplay{(12)}{%
\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
}
\noindent wo in keinem Faktor $\alpha$ \NFolio{20}{31}und $\beta$ gleichzeitig verschwinden\srcfnmark{10)},\srcfntext{10)}{Dieser (rationale) \glqq{}Fundamentalsatz der Algebra\grqq{} ist der Existenzsatz, auf dem die am Schlusse von 2. ausgesprochene ausnahmslose Gültigkeit der Umkehrung beruht.}\addtocounter{footnote}{1} wohl aber einige $\alpha$ oder $\beta$ verschwinden können, wird $\tau=t(\alpha,\beta)$. Das Einsetzen dieser Werte in (10) zeigt vermöge (12), daß $\zeta(u,\alpha,\beta)$ oder ein konjugierter Faktor identisch in $u$ verschwindet. Setzt man also, nach geeigneter Numerierung von $\alpha,\beta$, jetzt $r(\alpha,\beta)=\varrho$, $s(\alpha,\beta)=\sigma$, so heißt das, daß $\bar\chi(\xi,\eta)$ \emph{mindestens eine Zerlegung zuläßt.}
\srcnumdisplay{(13)}{%
\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
}
\noindent \emph{derart daß alle in $\zeta(u)$ auftretenden Produkte $\varrho_\mu\sigma_\nu$ verschwinden, nicht aber sämtliche} $\varrho$ oder $\sigma$.

5. Die Gradzahlen $p,q$ in (8) seien jetzt gleich $ld^{n-1}$ und $md^{n-1}$; d.~h. gleich den Graden von $f(\xi)$ und $g(\xi)$ in (5). Die Indizes $\mu,\nu$ seien zerlegt in $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$; dabei durchlaufe $\mu^{(1)}$ alle in $f(\xi)$ fehlenden Exponenten, $\nu^{(1)}$ alle Exponenten von $\xi$ in $\psi(\xi,\eta)$; und entsprechend $\nu^{(2)}$ alle in $g(\xi)$ fehlenden Exponenten, $\mu^{(2)}$ alle Exponenten von $\xi$ in $\varphi(\xi,\eta)$. Es bedeute ferner
\[
 e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\]
das dem Polynom (3) entsprechende Polynom in einer Veränderlichen;
\[
 S(Z,u)
\]
das ganzzahlige Polynom in $Z$ und $u$, das aus $T(t,u)$ --- der eindeutig bestimmten rechten Seite von (10), wo die Summation in (9) über die angegebenen Indizes $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$ erstreckt wird --- dadurch entsteht, daß die $t$ durch die Koeffizienten $Z$ und die entsprechenden Nullen von $e(\xi)$ ersetzt werden.

Ersetzt man jetzt die $r,s$ durch die Koeffizienten $A,B$ und die entsprechenden Nullen von $f(\xi)$ und $g(\xi)$, so \emph{verschwindet} durch diese Substitution $\zeta(u)$ bei der angegebenen Summation. Es geht ferner $t=w(r,s)$ über in die Koeffizienten $C(A,B)$ und die entsprechenden Nullen von $h(\xi)$; also geht $T(t,u)$ über in $S(C(A,B),u)$. Nach der Identität (11) kommt somit
\srcnumdisplay{(14)}{%
S(C(A,B),u)=0\qquad[\text{identisch in }A,B,u].
}
Da (14) \NFolio{20}{32}erhalten bleibt für jedes spezielle Wertsystem, genügen also die Koeffizienten $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ solcher spezieller $\bar H(x)$ oder allgemeiner $\bar H(x,y)$, die in einem \emph{Erweiterungskörper in zwei Faktoren zerfallen}, der Bedingung
\srcnumdisplay{(15)}{%
S(\mathsf{\Gamma},u)=0\qquad[\text{identisch in }u].
}

Ist umgekehrt für die, nicht sämtlich verschwindenden Koeffizienten $\mathsf{\Gamma}$ eines Polynoms $\bar H(x)$, bzw. Form $\bar H(x,y)$, die Bedingung (15) erfüllt, so ist das nach dem obigen gleichbedeutend mit $T(\tau,u)=0$, unter $\tau$ alle Koeffizienten von $\bar h(\xi,\eta)$ verstanden. Nach (13) existiert somit in einem Erweiterungskörper der $\mathsf{\Gamma}$ eine Zerlegung:
\[
 \bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\]
wo in $\bar f$ und $\bar g$ wegen der angegebenen Summation keine von den induzierten Exponenten verschiedene auftreten; und folglich besteht eine Relation
\[
 \bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y).
\]
Hieraus folgt, sobald für $y=1$ kein Faktor nullten Grades wird, also insbesondere, wenn die $\mathsf{\Gamma}$ keine Graderniedrigung von $\bar H(x)$ bedingen, die weitere Relation
\[
 \bar H(x)=\bar F(x)\cdot\bar G(x).
\]

\emph{Die Bedingung} (15) \emph{ist also notwendig und hinreichend dafür, daß $\bar H(x,y)$, und bei Ausschluß von Graderniedrigung auch $\bar H(x)$, in einem Erweiterungskörper in zwei Faktoren zerfällt.}

Daraus folgt noch, daß $S(Z,u)$ nicht identisch in $Z$ und $u$ verschwinden kann, da in 1. gezeigt ist, daß für $n\geqq2$ die Polynome mit Unbestimmten als Koeffizienten, also auch die entsprechenden homogenen Formen in einer Veränderlichen mehr, absolut irreduzibel sind. Es kommt also, unter $U$ Potenzprodukte der $u$ verstanden:
\[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\]
wo die $\varPhi_\lambda(Z)$ nach (14) Polynome aus $\mathfrak P$ werden. Damit ist \emph{gezeigt, daß $\mathfrak P$ keine weiteren Nullstellen besitzt als die durch die Parameterdarstellung $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ gegebenen, wo $\mathsf{A}$ und $\mathsf{B}$ einen\Sic{163} algebraischen Erweiterungskörper der $\mathsf{\Gamma}$ angehören.} Die am Schluß von 2. ausgesprochene Umkehrung ist somit bewiesen.

6. \emph{Die Bedingung der absoluten Irreduzibilität} läßt sich nun direkt formulieren. Dazu ist die Gradzahl von $E(x)$ in (3) nur auf alle möglichen Arten in zwei positive Summanden $l+m$ zu zerlegen, und zu jeder Zerlegung die Form $S(Z,u)$ zu bilden. Das Produkt über diese Formen
\srcnumdisplay{(16)}{%
R(Z,u)=\prod S(Z,u)
}
\noindent bildet dann die \emph{Reduzibilitätsform von $E(x)$}; \NFolio{20}{33}denn nach dem obigen entspricht jedem Zerfallen von $\bar E(x)$ bzw. $\bar E(x,y)$ das Verschwinden eines Faktors von (16), und umgekehrt. Damit ist der \emph{in der Einleitung aufgestellte Hauptsatz bewiesen} und zugleich gezeigt, wie die Reduzibilitätsform sich in endlich vielen Schritten wirklich aufstellen läßt.

7. Aus der \emph{Existenz der Reduzibilitätsform} (16) ergibt sich unmittelbar der in der Einleitung erwähnte \emph{Satz von Ostrowski}. Es sei
\[
 \bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
 \qquad(k_1+\ldots+k_n\leqq v)
\]
ein absolut irreduzibles Polynom mit ganzen algebraischen Zahlen $\mathsf{\Gamma}$ als Koeffizienten; $\frK$ bezeichne einen endlichen algebraischen Zahlkörper, der alle $\mathsf{\Gamma}$ enthält, $\mathfrak p$ ein Primideal aus $\frK$.

Dann bleibt die für den genauen Grad von $\bar E(x)$ gebildete Reduzibilitätsform $R(Z,u)$ von $E(x)$ bei der Substitution $Z=\mathsf{\Gamma}$ \emph{von Null verschieden}; es wird
\[
 R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[\text{identisch in }u].
\]
Das Ideal $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$ wird also nur durch eine \emph{endliche} Anzahl von Primidealen aus $\frK$ teilbar. Ist somit $\mathfrak p$ von diesen endlich vielen verschieden, so verschwindet $R(\mathsf{\Gamma},u)$ modulo $\mathfrak p$ nicht identisch; und da die Restklassen modulo $\mathfrak p$ wieder einen Körper bilden, so folgt, daß $\bar E(x)$ \emph{modulo $\mathfrak p$ irreduzibel}, genauer absolut irreduzibel ist. Dasselbe gilt von $\bar E(x,y)$, so daß auch keine Graderniedrigung modulo $\mathfrak p$ eintritt.

Sind die Koeffizienten von $\bar E(x)$ algebraisch gebrochene Zahlen, so ist $\mathfrak p$ auch von den endlich vielen, im gemeinsamen Nenner $\varDelta$ aufgehenden Primidealen verschieden anzunehmen; modulo aller übrigen Primideale kann $\bar E(x)$ durch $\varDelta\cdot\bar E(x)$ ersetzt werden, so daß die obigen Voraussetzungen erfüllt sind. Damit ist der Satz bewiesen.

\medskip
\srcspaced{Erlangen}, August 1921.

\begin{center}
(Eingegangen am 28. 8. 1921.)
\end{center}

\PaperStart{21}{1922}{Formale Variationsrechnung und Differentialinvarianten}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyklopädie d. math. Wiss. III, 3 (1922), S. 68--71 (in: R. Weitzenböck, Differentialinvarianten)
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. Formale Variationsrechnung und Differentialinvarianten.\footnote{Diese Nr. rührt von E. Noether her.}}

Die Erzeugung aller Differentialinvarianten und die Ableitung der Hauptsätze läßt sich am einheitlichsten mit den formalen Methoden der Variationsrechnung durchführen. Dieses Prinzip geht auf \emph{Riemann}\textsuperscript{78)} zurück und hat seine hauptsächlichste formentheoretische Durchbildung durch \emph{Lipschitz}\textsuperscript{73)} erfahren.

Geht man aus von dem zu einer homogenen Form $f(dx)$ -- wo
\[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\]
sei -- gehörigen Variationsproblem:
\srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right)}
\noindent so wird man durch partielle Integration zu dem invarianten Gleichungssystem geführt:
\[
 2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\]
wo die \emph{Lagrange}schen Ausdrücke $\psi_i$ zu den $dx$ kontragredient sind. Dies zeigt sich formal am einfachsten, wenn man die $\psi_i$ durch die der partiellen Integration entsprechende integralfreie formale Identität definiert (\emph{Lagrange}sche Zentralgleichung\footnote{Die Bezeichnung rührt für spezielles $f$ von \emph{Heun} her; vgl. dessen Artikel IV, 1 II, p. 447.})
\[
 \delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
 \qquad
 \left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right)
\]
wo sowohl $f$ wie $df_\delta$ Invarianten sind, und folglich auch die rechte Seite. Speziell für eine quadratische Form kommt:
\[
 \delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
 =-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\]
Ersetzt man hier $d$ durch das kogrediente $(d+\lambda\delta)$ und vergleicht die Potenzen in $\lambda$, so kommt das entsprechende System von Identitäten:
\srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.}
\noindent woraus $\psi_\mu(d,\delta)$, also speziell auch $\psi_\mu(d,d)$ und $\psi_\mu(\delta,\delta)$ sich als kontragrediente Vektoren ergeben. Aus (141) berechnet sich $\psi_\mu(d,\delta)$ zu
\[
 \psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
 \sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\]
und daraus ergibt sich der kogrediente Vektor:
\srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.}
$p^\sigma(d,d)=0$ \NFolio{21}{69}gesetzt stellt ersichtlich die Gleichungen der geodätischen Linien dar.

Die Kenntnis des kogredienten Vektors $p^\sigma(d,\delta)$ führt direkt zur \emph{kovarianten Ableitung} (vgl. Nr. 19). Ist etwa $h(d,\delta)$ eine Form der beiden Reihen $dx$ und $\delta x$, so wird der Ausdruck
\srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta)}
\noindent als Differenz von Invarianten selbst eine Invariante, die so gebildet ist, daß die zweiten Differentiale sich wegheben. $h^{(1)}(dx,\delta x)$ stellt also eine Form mit nur ersten Differentialen dar, die kovariante Ableitung von $h$. Entsprechendes gilt, wenn $h$ mehr Reihen $d^{(1)}x,\ldots,d^{(\lambda)}x$ enthält.\footnote{Lipschitz, J. f. Math. 72 (1870), p. 17.}

Auf demselben Prinzip beruht die Bildung der \emph{Krümmungsform} bei \emph{Riemann} und \emph{Lipschitz}. Man geht von $\delta^2 f$ über zu der \glqq{}Normalform der zweiten Variation\grqq{}
\srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,}
\noindent die als Aggregat von Invarianten selbst wieder eine Invariante darstellt, und bei der jetzt, in Verallgemeinerung der \emph{Lagrange}schen Zentralgleichung, die dritten Differentiale eliminiert sind. Die Elimination der zweiten Differentiale geschieht in Analogie mit der kovarianten Ableitung durch Bildung der Differenz
\srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},}
\noindent was sich auch schreiben läßt als\footnote{Lipschitz, J. f. Math. 82 (1876), \S~1.}
\srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}}
Das Bildungsgesetz von $K$ läßt sich auch so aussprechen, daß in $\Omega$ durch Nullsetzen von $p(d,\delta)$ und $p(\delta,\delta)$ -- bzw. der rechten Seiten von (141) -- die zweiten Differentiale eliminiert werden. Das ist die Definition der Krümmungsform durch \emph{Riemann} (vgl. Nr. 21), wobei aber ausdrücklich zu bemerken ist -- was (146) besonders deutlich zeigt --, daß erst nach erfolgter Differentiation dies Nullsetzen \NFolio{21}{70}geschehen darf; die formale Bildungsweise von \emph{Lipschitz} umgeht diese Schwierigkeit. Entsprechend ließe sich auch die kovariante Ableitung $h^{(1)}$ (143) dadurch definieren, daß in $\delta h$ die zweiten Differentiale durch Nullsetzen von $p(d,\delta)\ldots$ eliminiert sind.

Aus der Krümmungsform ergibt sich durch sukzessive Bildung der kovarianten Ableitungen eine Formenreihe $[\Phi_4,\Phi_5,\ldots\text{ bei \emph{Christoffel}}]$, deren projektive Invarianten nach Zufügung von $f$ nach \emph{Christoffel} und \emph{Ricci} die Gesamtheit der Differentialinvarianten der quadratischen Form erschöpfen, und deren Äquivalenz gegenüber linearen Transformationen ohne weitere Integrabilitätsbedingung die Äquivalenz zweier quadratischer Differentialformen aussagt (vgl. Nr. 22). Der innere Grund dieses Reduktionssatzes beruht auf der Existenz der aus dem \emph{Variationsproblem} (140) entspringenden \emph{Riemann}schen Normalkoordinaten (vgl. Nr. 20), welche die durch einen Punkt laufenden geodätischen Linien in Gerade transformieren, und sich folglich bei beliebiger Transformation der $x$ linear transformieren. Die Bildung aller Invarianten und die Äquivalenzfrage sind daher zurückgeführt auf die entsprechende Frage für die einzelnen homogenen Bestandteile in der Entwicklung von $f$ nach Normalkoordinaten, und man zeigt, daß diese Bestandteile sich aus $f,\Phi_4,\Phi_5,\ldots$ linear zusammensetzen. Für quadratische Formen ist das im einzelnen bei Vermeil\textsuperscript{92)} durchgeführt, in Anlehnung an eine Note von \emph{E. Noether}\textsuperscript{93)}. Nach dieser Note bleiben Sätze und Methoden bei Zugrundelegung eines beliebigen Differentialausdruckes erhalten (vgl. Nr. 22 u. 23); es zeigt sich somit die Tragweite der Methoden der formalen Variationsrechnung gegenüber denjenigen der reinen Eliminationstheorie.\footnote{Vgl. zu diesen Ausführungen und für weitere geometrische Deutungen die unter \glqq{}Literatur\grqq{} angegebenen Seminarvorträge von \emph{F. Klein}.}

Das Nullsetzen von $p(d,\delta)$ hat Levi-Civit\`a\textsuperscript{134)} geometrisch gedeutet als \glqq{}Parallelverschiebung eines Vektors\grqq{} (vgl. auch \emph{Hessenberg}\textsuperscript{133)}). Dieser von \emph{Weyl} axiomatisch gefaßte Begriff ist im wesentlichen auf quadratische Formen beschränkt, läßt aber eine Verallgemeinerung anderer Art zu. Er bleibt bei Erweiterung der Gruppe (Multiplikation der $g_{ik}$ mit willkürlicher Funktion) erhalten, sobald außer der quadratischen noch eine Linearform zugrunde gelegt wird. $p(d,\delta)$ ist dann eindeutig bestimmt, und es lassen sich Invariantenbildungen entsprechend den obigen durchführen und geodätische Koordinaten definieren; $p(d,d)=0$ entspringt aber jetzt nicht mehr aus einem Variationsproblem\footnote{H. \emph{Weyl}, Reine Infinitesimalgeometrie, Math. Ztschr. 2 (1918), p. 384 bis 411 und Raum, Zeit, Materie (3. u. 4. Aufl.).}. Fragen nach Reduktionssatz und Äquivalenz \NFolio{21}{71}sind hier noch nicht allgemein angegriffen; nur für Invarianten niedrigster Ordnung hat R. Weitzenböck einen Reduktionssatz gegeben.\footnote{Wien. Ber. 129 (1920), p. 683 u. 697.}

Schließlich sei hingewiesen auf die allgemeinen \glqq{}invarianten Variationsprobleme\grqq{}, d.~h. auf solche, bei denen das (einfache oder mehrfache) Integral $J$ invariant ist gegenüber irgendeiner Gruppe im Lieschen Sinne. Mit speziellen, physikalisch interessanten Fällen beschäftigen sich Arbeiten von \emph{Hamel}\footnote{Math. Ann. 59 (1904), p. 416--434; Ztschr. Math. Phys. 50 (1904), p. 1--54.}, \emph{Herglotz}\footnote{Ann. d. Phys. (4) 36 (1911), p. 511, bes. \S~9.}, \emph{Lorentz}\footnote{Verslag der Amsterd. Akad., April, Sept. 1916, Okt. 1916, Mai 1917.}, \emph{Fokker}\footnote{Ebenda, Jan. 1917.}, \emph{Weyl}\footnote{Ann. d. Phys. (4) 54 (1917), p. 117, \S~2.} und \emph{Klein}\footnote{Gött. Nachr. 1917, p. 469--482; ebenda 1918, p. 171--189.}. Die prinzipielle Fassung bei \emph{E. Noether}\footnote{Gött. Nachr. 1918, p. 235--257.} zeigt, daß der Invarianz von $J$ gegenüber einer $G_\varrho$ (endliche Gruppe mit $\varrho$ wesentlichen Parametern) $\varrho$ linear-unabhängige Divergenzen entsprechen; der Invarianz gegenüber einer unendlichen Gruppe, die $\varrho$ willkürliche Funktionen bis zur $\sigma^{\text{ten}}$ Ableitung enthält, entsprechen $\varrho$ Abhängigkeiten zwischen den \emph{Lagrange}schen Ausdrücken und ihren Ableitungen bis zur $\sigma^{\text{ten}}$ Ordnung. In beiden Fällen gilt die Umkehrung. Da die \emph{Lagrange}schen Ausdrücke (relative) Invarianten der Gruppe werden, hat man zugleich einen Invarianten erzeugenden Prozeß.

\begin{center}
(Abgeschlossen im März 1921.)
\end{center}
\endgroup

\PaperStart{22}{1923}{Bearbeitung von K. Hentzelt : Zur Theorie der Polynomideale und Resultanten}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923), S. 53--79\\[0.9em]
{\Large\bfseries Zur Theorie der Polynomideale und Resultanten.}\\[1.0em]
Von\\[0.45em]
Kurt Hentzelt \(\dagger\).\\[0.8em]
Bearbeitet von Emmy Noether in Göttingen\srcfnmark{1)}.\\[0.6em]
\rule{4em}{0.4pt}
\end{center}\srcfntext{1)}{Kurt Hentzelt ist seit Oktober 1914 vor Dixmuiden vermißt und muß zu den Toten gezählt werden. Die hier gegebene Abhandlung ist eine vollständig freie Bearbeitung des wesentlichsten Teiles seiner Dissertation \glqq{}Zur Theorie der Formenmoduln und Resultanten\grqq{}, mit der er im Sommer 1914 bei E. Fischer in Erlangen promovierte. Diese ganz auf Grund eigener Ideen verfaßte Dissertation ist lückenlos aufgebaut; aber Hilfssatz reiht sich an Hilfssatz, alle Begriffe sind durch Formeln mit vier und fünf Indizes umschrieben, der Text fehlt fast vollständig, so daß dem Verständnis die größten Schwierigkeiten bereitet werden. Zu der geplanten Umarbeitung ist er selbst nicht mehr gekommen.\par Ich gebe die Arbeit in rein begrifflicher Fassung wieder, wodurch eine große Vereinfachung der durchweg in den Grundgedanken auf Hentzelt zurückgehenden Beweise erzielt wird, und, wie ich hoffe, die Schönheit der Arbeit offenbar wird. -- Die Teile der Dissertation, die sich -- bei gegebener Basis -- auf die Frage der Bildung der auftretenden Funktionen durch endlich viele Schritte beziehen, sollen einer gesonderten Veröffentlichung vorbehalten bleiben. (E. N.)}

Es handelt sich im folgenden um das \emph{allgemeine Problem der Eliminationstheorie, die gemeinsamen Nullstellen aller Polynome eines Ideals aus Polynomen zu bestimmen}; oder was damit identisch ist, die Nullstellen irgendeiner endlichen Anzahl von Polynomen, die eine Basis des Ideals bilden; dabei wird sich zugleich eine begriffliche Deutung der auftretenden Multiplizitäten ergeben. Die Koeffizienten der Polynome können irgendeinem Körper zugewiesen werden, die Nullstellen gehören dann dem daraus abgeleiteten algebraisch abgeschlossenen Körper an. Außerdem kann das Ideal ohne Beschränkung der Allgemeinheit als transformiertes (\S~3) angenommen werden. Dann ist das wesentliche Resultat das folgende:

\emph{Jedem Ideal $\mideal$ aus Polynomen läßt sich eine Resultantenform zuordnen:}
\[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal}
\]

\emph{derart, daß $R_{\mideal}$ für alle Nullstellen von $\mideal$ und nur für diese verschwindet. Ist $\nideal$ ein Teiler von $\mideal$, und stimmen die Resultantenformen $R_{\nideal}$ und $R_{\mideal}$ überein, so stimmen auch die Ideale $\nideal$ und $\mideal$ überein.}

Der zweite Teil des Hauptsatzes zeigt, daß \NFolio{22}{54}die Resultantenform die Nullstellen in charakteristischer Multiplizität liefert. Dieser zweite Teil ist ein Analogon dazu, daß zwei Ideale eines algebraischen Zahlkörpers, von denen eines ein Teiler des andern ist, dann und nur dann übereinstimmen, wenn ihre \emph{Normen} übereinstimmen; auch der innere Grund beider Sätze ist der gleiche.

Es läßt sich nämlich $\mideal$ als Linearformenmodul $\mathfrak M_{i-1}$ auffassen, indem man jedes Polynom als Linearform in den Potenzprodukten von $x_1\ldots x_{i-1}$ auffaßt und $x_{i+1}\ldots x_n$ dem Koeffizientenbereich adjungiert. Der Resultantenfaktor $R^{(i)}$ wird dann gleich der \emph{Norm} des zugehörigen Grundmoduls (\S~1) $\Gmod_{i-1}$ nach $\mathfrak M_{i-1}$, wodurch sich auch sofort eine \emph{Deutung der Multiplizität -- Produkt von Grad und Exponent eines Faktors von $R^{(i)}$ -- durch die Anzahl linear unabhängiger Restklassen} ergibt\srcfn{2)}{Diese letzteren Resultate zeigen ihre eigentliche Bedeutung, wenn man die Zerlegung der Ideale in primäre heranzieht; die einem primären Ideal entsprechende Multiplizität ist dann definiert als Anzahl der linear unabhängigen Restklassen des Komplements nach diesem Ideal; darauf soll an anderer Stelle eingegangen werden. (E. N.)}, eine Tatsache, die bis jetzt nur in dem speziellen Fall bekannt war, wo die Resultante sich für unbestimmte Koeffizienten definieren läßt\srcfn{3)}{Vgl. Macaulay, The algebraic theory of modular systems, Cambridge Tracts 19 (Cambridge University Press, 1916); Nr. 67; auch Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), S. 20--116; S. 98. Daß in diesem Fall Resultante und Resultantenform übereinstimmt, ist in den unter 1) erwähnten, noch nicht veröffentlichten Sätzen von Hentzelt gezeigt. (E. N.)}.

Zur Ableitung dieser Resultate werden in \S~1 und 2 Sätze über Moduln aus Linearformen gegeben, deren Koeffizienten ganze rationale Zahlen oder Polynome einer Unbestimmten sind. Den Zusammenhang mit den in \S~3 eingeführten Idealen aus Polynomen vermittelt der Isomorphiesatz des \S~4. \S~5 gibt den oben erwähnten zweiten Teil des Hauptsatzes, \S~7 den Satz über die Nullstellen, dem in \S~6 eine allgemeine Eliminationstheorie vorausgeht. Hier wird zugleich, bei Einführung neuer Unbestimmten, die Zerlegung der Resolvente in Linearformen dieser Unbestimmten bewiesen; und damit bei der hier gegebenen Elimination ein einwandfreier Beweis für eine Kroneckersche Behauptung erbracht\srcfn{4)}{Der versuchte Beweis bei König, Algebraische Größen (Leipzig 1903, Teubner), V, \S~4 -- für die Kroneckersche Eliminationstheorie -- ist bekanntlich nicht gelungen. Daß auch bei den von König in die Kroneckersche Eliminationstheorie eingeführten Multiplizitäten der zweite Teil des Hentzeltschen Hauptsatzes nicht gilt, zeigt Macaulay a. a. O. S. 23, wo weiter gezeigt wird, daß die Kroneckersche Eliminationstheorie nicht der Zerlegung in primäre Ideale entspricht. (E. N.)}.

\section*{\S~1. Moduln aus Linearformen.}

Unter ganzen Größen $a,b,c,\ldots$ \NFolio{22}{55}werden in den beiden ersten Paragraphen ganze rationale Zahlen oder Polynome einer Unbestimmten mit Koeffizienten aus einem beliebigen, abstrakt definierten Körper $\mathsf{P}$ verstanden; unter Linearformen $a(\xi),b(\xi),\ldots$ solche in endlich viel Unbestimmten $\xi_1\ldots\xi_k$ mit ganzen Größen als Koeffizienten.

Ein \emph{Modul $\Amod$ aus Linearformen} ist definiert durch die Bedingungen: $\Amod$ enthält neben $a(\xi)$ und $b(\xi)$ auch die Differenz $a(\xi)-b(\xi)$; neben $a(\xi)$ auch $c\cdot a(\xi)$, unter $c$ eine beliebige ganze Größe verstanden.

Unter dem \emph{Rang von $\Amod$} verstehen wir, wie üblich, die Maximalzahl von linear unabhängigen Linearformen aus $\Amod$; unter dem \emph{$\lambda$-ten Determinantenteiler $d_\lambda$ von} $\Amod$ den größten gemeinsamen Teiler aller Determinanten $\lambda$-ten Grades aus $\Amod$ (d. h. aller Determinanten $\lambda$-ten Grades, die sich aus der Koeffizientenmatrix von je $\lambda$ Linearformen aus $\Amod$ bilden lassen). Ist $\varrho$ der Rang von $\Amod$, also $d_1,\ldots,d_\varrho$ die von Null verschiedenen Determinantenteiler, so sind die \emph{Elementarteiler von} $\Amod$ definiert durch $e_1=d_1$; $e_2=d_2/d_1$; \ldots; $e_\varrho=d_\varrho/d_{\varrho-1}$; $e_{\varrho+i}=0$. $\Amod$ ist bekanntlich ein endlicher Modul, der eine Modulbasis aus genau $\varrho$ Linearformen $a_1(\xi),\ldots,a_\varrho(\xi)$ besitzt, durch die sich jede Linearform aus $\Amod$ linear, mit ganzen Größen als Koeffizienten, darstellen läßt: $\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$. Bedeutet $A$ die Koeffizientenmatrix dieser Linearformen, so stimmen daher die Determinanten- und Elementarteiler von $\Amod$ mit denen von $A$ überein, woraus zunächst folgt, daß \emph{jeder Elementarteiler $e_\lambda$ im folgenden $e_{\lambda+1}$ aufgeht}. Die nach der Elementarteilertheorie bestehende Matrizengleichung
\[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho
 \end{pmatrix}
\]
zeigt weiter -- wenn durch unimodulare Transformation $\xi=Q(\eta)$ neue Unbestimmten $\eta_1\ldots\eta_k$ eingeführt werden -- das Bestehen der Modulgleichung:
\begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

Der für das folgende wesentlichste Begriff ist der des Grundmoduls\srcfn{5)}{Vgl. Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II. Math. Ann. 72 (1912), S. 297--345, Nr. 36. Hentzelt scheint aber jedenfalls unabhängig von Steinitz, mit dem sich auch sonst Berührpunkte finden, für seinen einfacheren Fall zu dem Begriff, in der Fassung von Formel (4), gekommen zu sein. (E. N.)}, nach

\medskip
\noindent\textbf{Definition I.} \emph{Ein Modul $\Gmod$ heißt Grundmodul, wenn er keinen echten Teiler gleichen Ranges besitzt}\srcfn{6)}{Teiler im Modulsinn verstanden: $\Amod$ ist teilbar durch $\Bmod$, $\Amod\zero{\Bmod}$, wenn jedes Element aus $\Amod$ in $\Bmod$ enthalten ist; $\Bmod$ heißt echter Teiler, wenn es von $\Amod$ verschiedene Elemente enthält.}.

$\Gmod$ \NFolio{22}{56}ist also dann und nur dann Grundmodul, wenn aus
\begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{stets folgt:}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation}

Der Zusammenhang zwischen beliebigem Modul und Grundmodul wird gegeben durch

\medskip
\noindent\textbf{Satz I.} \emph{Jeder Modul $\Amod$ ist durch einen und nur einen Grundmodul $\Gmod$ gleichen Ranges teilbar; $\Gmod$ ist definiert als kleinster Teiler gleichen Ranges von $\Amod$ und dargestellt durch}
\begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation}
\emph{$\Gmod$ soll als Grundmodul von $\Amod$ bezeichnet werden.}

Die Bedingung, daß $\Gmod$ der kleinste Teiler gleichen Ranges sein soll, drückt sich nämlich so aus: $\Gmod$ enthält alle und nur die Linearformen $g(\xi)$, die einer Relation genügen
\begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation}
Daraus ergibt sich zunächst, daß $\Gmod$ Modul ist, da neben
\[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\]
auch
\[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\]
erfüllt ist; und natürlich auch $b_1\cdot c g_1(\xi)\zero{\Amod}$. $\Gmod$ ist aber auch Grundmodul; denn aus
\[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\]
folgt nach (4):
\[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\]
also wieder nach (4) auch $g(\xi)\zero{\Gmod}$.

Es gibt ferner keinen von dem kleinsten Teiler gleichen Ranges $\Gmod$ verschiedenen Grundmodul $\Gmod_1$, der den Bedingungen genügt. Denn $\Gmod_1$ müßte durch $\Gmod$ teilbar sein, besitzt aber als Grundmodul keinen echten Teiler gleichen Ranges, und ist somit mit $\Gmod$ identisch. Schließlich ist der durch die rechte Seite von (3) dargestellte Modul Grundmodul, da jeder echte Teiler eine weitere Unbestimmte $\eta$ enthalten muß, also höheren Rang besitzt; und somit ergibt (3) den eindeutig definierten Grundmodul von $\Amod$, womit \emph{Satz} I \emph{in allen Teilen bewiesen} ist.

Ein weiterer für \NFolio{22}{57}das folgende wesentlicher Begriff ist der Dedekindsche Begriff des Quotienten zweier Moduln\srcfn{7)}{Bei Dedekind handelt es sich um Zahlenmoduln, für die auch eine \emph{Multiplikation} definiert ist, so daß der Dedekindsche Quotient nicht mit dem hier definierten Quotienten übereinstimmt. (E. N.)} nach

\medskip
\noindent\textbf{Definition II.} \emph{Der Quotient $\cc=\Amod/\Bmod$ zweier Moduln aus Linearformen ist definiert als Gesamtheit der ganzen Größen $c$, die der Bedingung}
\[
 c\cdot\Bmod\zero{\Amod}
\]
\emph{genügen. $\cc$ stellt ein Ideal aus ganzen Größen, also ein Hauptideal dar. Entsprechend ist der Quotient $\mathfrak C=\Amod/\bb$ eines Moduls $\Amod$ aus Linearformen durch ein Ideal $\bb$ aus ganzen Größen definiert als Gesamtheit der Linearformen $c(\xi)$, die der Bedingung}
\[
 c(\xi)\cdot\bb\zero{\Amod}
\]
\emph{genügen. $\mathfrak C$ stellt wieder einen Modul aus Linearformen dar, und zwar, sobald $\bb$ vom Nullideal verschieden ist, einen Modul gleichen Ranges wie $\Amod$.}

Dazu ist nur zu bemerken, daß es nach der Definition klar ist, daß dem Quotienten jeweils die Moduleigenschaft zukommt; Systeme aus ganzen Größen mit Moduleigenschaft sind aber Ideale.

Der Quotientenbegriff führt zu einem Zusammenhang zwischen Grundmodul und höchstem Elementarteiler, nach

\medskip
\noindent\textbf{Satz II.} \emph{Zwischen Grundmodul und höchstem Elementarteiler von $\Amod$ besteht die reziproke Beziehung}
\begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation}
\emph{wo $(e_\varrho)$ das aus $e_\varrho$ abgeleitete Hauptideal bedeutet.}

Denn da jeder Elementarteiler in $e_\varrho$ aufgeht, so kommt nach (1) und (3):
\begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{und folglich}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation}
es wird also $(e_\varrho)$ durch den Quotienten $\Amod/\Gmod$ teilbar. Es gilt aber auch das Umgekehrte; denn aus
\[
 b\Gmod\zero{\Amod}
 \quad\text{folgt}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{und somit}\quad b\equiv 0(e_\varrho),
\]
womit die erste Formel (5) bewiesen ist\srcfn{8)}{Setzt man $\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$, wo also jeweils $\Amod_\lambda$ den höchsten Elementarteiler $e_{\varrho-\lambda}$ besitzt, so kommt nach denselben Schlüssen:
\[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\]
Sei allgemeiner: $\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$ gesetzt, sei $(b_{\lambda\lambda},e_\lambda)=1$ und bedeute
\[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}),
\]
so besitzt auch $\Bmod_\lambda$ den höchsten Elementarteiler $e_{\varrho-\lambda}$, und es kommt somit:
\[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
 \]}. (6) zeigt weiter, daß $\Gmod$ durch \NFolio{22}{58}den Quotienten $\Amod/(e_\varrho)$ teilbar ist; dieser Quotient ist ein Teiler gleichen Ranges von $\Amod$, also nach der Definition des Grundmoduls von $\Amod$ auch umgekehrt durch $\Gmod$ teilbar, womit auch die zweite Formel (5) bewiesen ist.

Bedeutet $d$ irgendeine nicht identisch verschwindende Determinante $\varrho$-ten Grades aus $\Amod$, so wird $d$ durch den $\varrho$-ten Determinantenteiler $d_\varrho$ und folglich durch $e_\varrho$ teilbar; es kommt also $d\Gmod\zero{\Amod}$ und nach dem obigen Schluß folgt daraus $\Gmod=\Amod/(d)$. Es ist aber für das Spätere wesentlich, daß diese letztere Quotientendarstellung für $\Gmod$ sich auch ohne Zurückgehen auf die Elementarteiler beweisen läßt, und daher allgemeinere Gültigkeit besitzt, nach

\medskip
\noindent\textbf{Satz III.} \emph{Versteht man unter ganzen Größen Polynome in mehreren Unbestimmten}\srcfn{9)}{Tatsächlich wird nur benutzt, daß die ganzen Größen sich durch Addition, Subtraktion und Multiplikation reproduzieren, unter Gültigkeit der gewöhnlichen Rechnungsregeln, daß sie also einen Ring bilden; und weiter, daß in diesem Ring ein Produkt nur verschwindet, wenn ein Faktor verschwindet, daß der Ring sich also durch Quotientenbildung (Adjunktion von Elementenpaaren) zu einem Körper erweitern läßt. Dagegen wird keine Basisdarstellung des Moduls benutzt, (7) gilt also z. B. auch für den Bereich aller ganzen algebraischen Zahlen als Koeffizienten. (E. N.)}, \emph{so gilt noch die Quotientendarstellung}
\begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation}
\emph{unter $d$ irgendeine nicht identisch verschwindende Determinante $\varrho$-ten Grades aus $\Amod$ verstanden.}

Vorerst ist klar, daß die Begriffe des Ranges, des Grundmoduls und des Modulquotienten -- der nur jetzt kein Hauptideal wird -- bei dieser Erweiterung erhalten bleiben, ferner Satz I mit Ausnahme der Basisdarstellung.

Es seien jetzt
\[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\]
$\varrho$ linear unabhängige Linearformen aus $\Amod$, die im allgemeinen keine Modulbasis bilden werden; die Unbestimmten $\xi$ seien so bezeichnet, daß
\[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\]
Hieraus folgt, daß $\varrho$ Linearformen von spezieller Gestalt zu $\Amod$ gehören:
\begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation}
$\Amod$ kann aber keine nur von $\xi_{\varrho+1}\ldots\xi_k$ abhängige Linearform $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$ enthalten, da sonst mindestens eine $(\varrho+1)$-reihige Determinante $d\cdot c_\sigma$ von Null verschieden wäre.

Nun ist der Quotient $\Amod/(d)$ als Teiler gleichen Ranges von $\Amod$ durch $\Gmod$ teilbar; es gilt aber auch das Umgekehrte. Denn für jedes $g(\xi)\zero{\Gmod}$ gilt nach Definition:
\[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{und folglich}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\]
Nach (8) wird aber
\[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\]
folglich kommt
\[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod},
\]
\NFolio{22}{59}also nach dem eben Bemerkten $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$ und damit, wegen $c\ne0$, auch $g_{\varrho+1}=0,\ldots,g_k=0$, also $d\cdot g(\xi)\zero{\Amod}$, womit (7) bewiesen ist.

Es sei bemerkt, daß $d\cdot g(\xi)\zero{\Amod}$ auch direkt daraus folgt, daß die beiden Moduln $(a_1(\xi),\ldots,a_\varrho(\xi))$ und $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ gleichen Rang $\varrho$ besitzen, so daß also -- $g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$ gesetzt -- die $(\varrho+1)$-reihige Determinante
\[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\]
verschwindet. Der oben gegebene Beweis kehrt aber in \S~4, im Anschluß an Formel (30), wieder.

\section*{\S~2. Zerlegungssätze für Normen und Moduln.}

Es handelt sich jetzt wieder um Linearformen-Moduln in bezug auf ganze rationale Zahlen oder Polynome einer Unbestimmten mit Koeffizienten aus $\mathsf{P}$.

\medskip
\noindent\textbf{Definition III.} \emph{Faßt man, wie üblich, alle diejenigen Linearformen in $\xi$, die \textup{modulo} $\Amod$ einander kongruent sind, in eine Restklasse zusammen, so bezeichne das Symbol $\Gmod\mid\Amod$ das System der Restklassen von $\Gmod$ nach $\Amod$, d. h. das System all derjenigen Restklassen nach $\Amod$, die aus Elementen von $\Gmod$ bestehen. Die Norm von $\Gmod$ nach $\Amod$ -- in Zeichen $\Norm(\Gmod\mid\Amod)$ -- ist definiert als Determinante der Übergangssubstitution von $\Gmod$ nach $\Amod$, d. h. als Determinante der Substitution, die irgendeine linear unabhängige Modulbasis von $\Amod$ durch eine ebensolche des Grundmoduls $\Gmod$ von $\Amod$ ausdrückt.}

Aus (1) und (3) bzw. der Bemerkung zu Satz II ergibt sich:
\begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

Aus (1), (3) und (9) folgt in bekannter Weise, daß $\Norm(\Gmod\mid\Amod)$ im \NFolio{22}{60}Fall ganzer rationaler Zahlen die Anzahl der Restklassen von $\Gmod$ nach $\Amod$ darstellt, während im Fall von Polynomen einer Unbestimmten -- wo die Anzahl der Restklassen im allgemeinen unendlich wird -- der Grad von $\Norm(\Gmod\mid\Amod)$ gleich der \emph{Anzahl der in bezug auf $\mathsf{P}$ linear unabhängigen Restklassen} wird. Ist $\Bmod$ ein Teiler gleichen Ranges von $\Amod$, so enthält $\Bmod$ neben einem Repräsentanten irgendeiner solchen Restklasse zugleich alle Elemente der Restklasse, entsteht also durch Zufügung von endlich vielen Restklassen bzw. ihrer linearen Verbindungen zu $\Amod$. Daraus folgt sofort:

\medskip
\noindent\textbf{Satz IV.} \emph{Ist $\Bmod$ ein Teiler gleichen Ranges von $\Amod$, so daß also die Grundmoduln übereinstimmen, und wird außerdem $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$, so wird auch $\Bmod=\Amod$.}

Über den Zusammenhang der Zerlegung von Normen und Moduln gilt

\medskip
\noindent\textbf{Satz V.} \emph{Es sei}
\begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation}
\emph{dann existiert ein und nur ein Modul $\Rmod$, ebenso ein und nur ein Modul $\Smod$, die beide Teiler gleichen Ranges von $\Amod$ sind, derart, daß}
\[
 r=\Norm(\Gmod\ \Rmod)\Sic{164},\qquad s=\Norm(\Gmod\mid\Smod)
\]
\emph{wird. $\Rmod$ und $\Smod$ sind definiert als}
\[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\]
\emph{und es wird $\Amod$ gleich dem kleinsten gemeinsamen Vielfachen von $\Rmod$ und $\Smod$.}\srcfn{10)}{Kleinstes gemeinsames Vielfaches $[\Rmod,\Smod]$ im Modulsinn verstanden: Gesamtheit der Linearformen, die sowohl durch $\Rmod$ wie durch $\Smod$ teilbar sind. Entsprechend ist der größte gemeinsame Teiler $(\Rmod,\Smod)$ im Modulsinn zu verstehen als Gesamtheit der Linearformen, die sich darstellen lassen als Summe eines Elementes aus $\Rmod$ und eines Elementes aus $\Smod$.}
\emph{Setzt man $r_\varrho=(r,e_\varrho)$; $s_\varrho=(s,e_\varrho)$, so gelten die Reziprozitäten}
\begin{equation}
 (s_\varrho)=\Amod/(\Rmod)\Sic{165};\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

Setzt man nämlich allgemein $r_i=(r,e_i)$, $s_i=(s,e_i)$, so kommt nach (9) und (10):
\[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\]
und jedes $r_i$ bzw. $s_i$ geht im folgenden $r_{i+1}$ bzw. $s_{i+1}$ auf. Setzt man also
\[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\]
so werden $\Rmod$ und $\Smod$ Teiler gleichen Ranges von $\Amod$; $\Amod$ wird wegen der Teilerfremdheit von $r_i$ und $s_i$ gleich dem kleinsten gemeinsamen Vielfachen von $\Rmod$ und $\Smod$, und es kommt ferner
\[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\]
\NFolio{22}{61}Weiter gilt
\[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod};
\]
aus $c\Rmod\zero{\Amod}$ folgt $cr_\varrho\eta_\varrho\zero{\Amod}$, also $c\zero{(s_\varrho)}$, womit $(s_\varrho)=\Amod/\Rmod$ und entsprechend $(r_\varrho)=\Amod/\Smod$ bewiesen ist. Aus
\[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\]
folgt wegen der Teilerfremdheit aller $r_i$ zur\Sic{166} $s_\varrho$ ferner $b_i\zero{(r_i)}$, also $\Rmod=\Amod/(s_\varrho)$ und entsprechend $\Smod=\Amod/(r_\varrho)$, womit die Reziprozitäten (11) bewiesen sind, die für den Speziallfall\Sic{167} $r=1$ in (5) übergehen.

Es ist noch die \emph{eindeutige Bestimmtheit} von $\Rmod$ und $\Smod$ zu zeigen. Seien $\overline{\Rmod}$ und $\overline{\Smod}$ den Bedingungen von Satz V genügende Moduln, $\bar r_i$ und $\bar s_i$ ihre Elementarteiler. Da $\bar r_i$ und $\bar s_i$ Teiler von $e_i$ sind, kommt wegen
\[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1
\]
auch
\[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i,
\]
$\overline{\Rmod}$ und $\overline{\Smod}$ stimmen also mit $\Rmod$ und $\Smod$ in Elementarteiler und Grundmodul überein. Führt man daher vermöge einer unimodularen Substitution $\eta=Q(\zeta)$ neue Unbestimmte $\zeta$ ein, so wird
\[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\]
\[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\]
Aus $\Amod\zero{\overline{\Rmod}}$ kommt somit
\[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}};
\]
also $r_is_iq_{ij}\zero{(r_j)}$. Wegen $(r,s)=1$ ergibt das $r_iq_{ij}\zero{(r_j)}$ oder $\Rmod\zero{\overline{\Rmod}}$. Da aber $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$ ist, so kommt $\Rmod=\overline{\Rmod}$ nach Satz IV, und entsprechend $\Smod=\overline{\Smod}$, womit Satz V in \emph{allen Teilen bewiesen} ist.

\section*{\S~3. Ideale aus Polynomen.}

Es sei $\overline{\mideal}$ ein \emph{Ideal aus Polynomen} der $n$ Unbestimmten $y_1\ldots y_n$, mit Koeffizienten aus einem beliebigen, abstrakt definierten Körper $\mathsf{P}$; d. h. $\overline{\mideal}$ enthält neben $\Phi_1(y)$ und $\Phi_2(y)$ auch die Differenz $\Phi_1(y)-\Phi_2(y)$, neben $\Phi(y)$ auch $A(y)\cdot\Phi(y)$, unter $A(y)$ ein beliebiges Polynom mit Koeffizienten aus $\mathsf{P}$ verstanden\srcfn{11)}{Die begrifflich sich ergebende Bezeichnung \glqq{}Ideal\grqq{} anstatt des früher allgemein üblichen \glqq{}Modul\grqq{} oder \glqq{}Formenmodul\grqq{} erweist sich hier schon zur Unterscheidung von den Moduln aus Linearformen als notwendig. (E. N.)}.

Die $y$ seien einer Transformation mit Unbestimmten als Koeffizienten unterworfen,
\begin{equation}
 y=U(x);\quad \text{etwa}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation}
und \NFolio{22}{62}die Unbestimmten $u_{\mu\nu}$ dem Koeffizientenbereich der Polynome adjungiert, der somit in einen Körper $\mathsf{P}(u)$ übergeht. Durch diese Adjunktion gehe $\overline{\mideal}$ über in $\overline{\mideal}_{(u)}$; $\overline{\mideal}_{(u)}$ enthält also neben den Polynomen $\Phi_\lambda(y)$ aus $\overline{\mideal}$ auch alle linearen Verbindungen $\sum \alpha_\lambda(u)\Phi_\lambda(y)$ je endlich vieler $\Phi_\lambda$, unter $\alpha_\lambda(u)$ rationale Funktionen der $u_{\mu\nu}$ mit Koeffizienten aus $\mathsf{P}$ verstanden. Die $\alpha_\lambda(u)$ können, durch Multiplikation mit einem geeigneten Polynom in $u$, ohne Beschränkung der Allgemeinheit als Potenzprodukte in $u$ angenommen werden. Es gilt also:
\begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\mideal_{(u)}}\Sic{168};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{und umgekehrt}.
\tag{13}
\end{equation}
Vermöge (12) geht $\overline{\mideal}_{(u)}$ über in ein Ideal $\mideal$ aus Polynomen in $x_1\ldots x_n$; mit Koeffizienten aus $\mathsf{P}(u)$:
\begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{vermöge}\quad y=U(x).
\tag{14}
\end{equation}
Die Verbindung der Relationen (14) und (13) sagen das folgende aus:
\begin{equation}
 \text{Aus } F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{ folgt } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation}
während aus (14) und (15) sich rückwärts wieder (13) ergibt.

\medskip
\noindent\textbf{Definition IV.} \emph{Ideale $\mideal$ aus Polynomen in $x_1\ldots x_n$ mit Koeffizienten aus $\mathsf{P}(u)$, die den Relationen (15) genügen, also vermöge $y=U(x)$ aus $\overline{\mideal}_{(u)}$ entstehen, seien als transformierte Ideale bezeichnet.}

Die transformierten Ideale sind durch die Existenz regulärer Polynome ausgezeichnet; \emph{ein Polynom vom Grade $r$ heißt regulär in bezug auf $x_i$, wenn es den Term $x_i^r$ mit von Null verschiedenem Koeffizienten enthält}; man sieht, daß die Polynome $F_\lambda(x)$ regulär in bezug auf $x_1$ sind. Es wird sich im folgenden wesentlich darum handeln, diese transformierten Ideale als Moduln aus Linearformen in gewissen Potenzprodukten der $x$ aufzufassen. Dazu ist der Begriff des Grundideals festzulegen, der später in den Grundmodul übergehen wird. Wir schicken eine von jetzt an durchweg festgehaltene Bezeichnung voraus:

\medskip
\noindent\textbf{Bezeichnung.} \emph{Unter $F^{(i)},f^{(i)},a^{(i)},\ldots$ seien durchweg Polynome der $x$ verstanden, die von $x_1
\ldots x_{i-1}$ frei sind.}

\medskip
\noindent\textbf{Definition V.} \emph{Zu jedem Ideal $\mideal$ sind $n$ Grundideale $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$ definiert durch die Festsetzung: das Grundideal $(i-1)$-ter Stufe $\gideal_{i-1}$ enthält alle und nur die Polynome $G(x)$, für die es ein -- im allgemeinen mit $G(x)$ sich änderndes -- Polynom $b^{(i)}$ gibt, derart, daß}
\begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation}

Daß die $\gideal$ tatsächlich Ideale sind, entspricht genau dem Nachweis der Moduleigenschaft für $\Gmod$ im Anschluß an Formel (4), wozu (16) das \NFolio{22}{63}Analogon bedeutet. Es wird $\gideal_i$ \emph{durch} $\gideal_{i-1}$ \emph{teilbar}, da jedes Polynom $b^{(i+1)}$ zugleich ein $b^{(i)}$ ist.

Für die Grundideale gilt:

\medskip
\noindent\textbf{Satz VI.} \emph{Die Grundideale von transformierten Idealen sind transformierte Ideale}\srcfn{12)}{Satz VI wird erst in \S~7 benützt.}.

Der Beweis beruht auf einem bekannten \emph{Dedekind-Mertensschen Satze}\srcfn{13)}{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F. Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), S. 1560--1566. -- Die Kroneckersche Erweiterung des Gaußschen Satzes auf Polynome mit unbestimmten Koeffizienten ist eine unmittelbare Folgerung dieses Satzes.}: \emph{Seien $a$ und $b$ Unbestimmte, sei gesetzt}
\[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\]
\[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu;
\]
\emph{bedeuten ferner $\Amod,\Bmod,\mathfrak C$ die jeweils aus den $a,b,c$ vermöge ganzer rationaler Zahlen abgeleiteten Moduln, so existiert ein Exponent $q$ derart, daß die Identität gilt}:
\begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation}
Dabei besteht $\Amod^q$ aus den Potenzprodukten $q$-ter Dimension der $a$ und deren ganzzahligen linearen Verbindungen.

Zum Beweise von Satz VI sei jetzt gesetzt:
\begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation}
wo also $\alpha_\lambda(u)$ und $\beta_\mu(u)$ Potenzprodukte der $u$ bedeuten. Dann gilt nach (16), (14) und (18):
\begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation}
Hier steht links das Produkt zweier Polynome in $u$, deren Koeffizienten die Polynome $\varphi_\mu(y)$ und $\Gamma_\lambda(y)$ sind; die Koeffizienten des Produktpolynoms in $u$ sind nach der rechten Seite von (19) Polynome aus $\overline{\mideal}$. Ersetzt man also in (17) die $a,b,c$ durch diese Polynome in $y$, so ergibt sich
\[
 \left\{\sum\beta_\mu(u)\varphi_\lambda(y)\right\}^q\Sic{169}\cdot \Gamma_\lambda(u)\Sic{170}\zero{\overline{\mideal}_{(u)}},
\]
was nach (18) gleichbedeutend ist mit:
\begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation}
Die Relationen (16), (18) und (20) zeigen, daß die \emph{Grundideale $\gideal_{i-1}$ tatsächlich transformierte Ideale} sind.

\section*{\S~4. Zusammenhang zwischen Idealen aus Polynomen und Moduln aus Linearformen.}

Um ein Ideal $\mideal$ \NFolio{22}{64}aus Polynomen, das stets als transformiertes vorausgesetzt wird, als Modul $\Mmod_{i-1}$ $(i=1\ldots n)$ aus Linearformen aufzufassen, sind die einzelnen Polynome $F(x)$ als Linearformen in den Potenzprodukten $\xi_\lambda$ von $x_1\ldots x_{i-1}$ zu betrachten:
\[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\]
unter $a^{(i)}_\lambda$ nach der Bezeichnung von \S~3 Polynome in $x_i\ldots x_n$ verstanden. Aus der Definition des Ideals folgt sofort, daß $\Mmod_{i-1}$ Moduleigenschaft in bezug auf diese ganzen Größen $a^{(i)}, b^{(i)},\ldots$ zukommt; da ferner die unendlich vielen Potenzprodukte $\xi$ der $x_1\ldots x_{i-1}$ nur \emph{linear} auftreten, spielen sie wegen ihrer linearen Unabhängigkeit für $\Mmod_{i-1}$ die Rolle von Unbestimmten. Jeder Modul $\Mmod_{i-1}$ enthält unendlich viele Unbestimmte $\xi$, aber in jeder einzelnen Linearform treten nur endlich viele Unbestimmte auf. Ebenso soll jedes Grundideal $\gideal_{i-1}$ als Linearformenmodul $\Gmod_{i-1}$ aufgefaßt werden, wo die Unbestimmten wieder die Potenzprodukte von $x_1\ldots x_{i-1}$ sind. Für $i=1$ handelt es sich nur um \emph{eine} Unbestimmte $\xi_0$, die der Einheit entspricht.

Man kann sich nun, worauf alles folgende beruht, trotz dieser unendlich vielen Unbestimmten $\xi$ auf Linearformenmoduln in endlich vielen Unbestimmten beschränken nach

\medskip
\noindent\textbf{Satz VII.} \emph{Das Restklassensystem $\Gmod_{i-1}\mid \Mmod_{i-1}$ ist isomorph einem Restklassensystem $\Gmod^*_{i-1}\mid \Mmod^*_{i-1}$, wo $\Mmod^*_{i-1}$ einen Modul in endlich vielen Unbestimmten und $\Gmod^*_{i-1}$ seinen Grundmodul bedeutet. Der Modul $\Mmod_{i-1}$ besitzt -- bei Adjunktion von $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ -- nur endlich viele von $1$ verschiedene Elementarteiler, die von $1$ verschiedenen Elementarteiler von $\Mmod^*_{i-1}$.}

Dabei sind die Elementarteiler von $\Mmod_{i-1}$ wie in Anmerkung~\textsuperscript{8)} zu definieren.\par Die in Satz VII auftretende Isomorphie beruht auf

\medskip
\noindent\textbf{Definition V.} \emph{Zwei Restklassensysteme heißen isomorph, wenn sie sich derart eineindeutig zuordnen lassen, daß der Differenz zweier Klassen die Differenz der entsprechenden Klassen zugeordnet ist; und dem Produkt einer Klasse mit einer ganzen Größe das Produkt der entsprechenden Klasse mit derselben ganzen Größe.}

Der Beweis von Satz VII ergibt sich durch \emph{volle Induktion}. Für $i=1$ ist Satz VII offenbar richtig; denn $\Mmod_0$ ist ein Linearformenmodul in \emph{einer} Unbestimmten $\xi_0$, \NFolio{22}{65}die dem Potenzprodukt nullter Dimension der $x$, also der Einheit entspricht; ganze Größen sind alle Polynome von $x_1\ldots x_n$. Das Grundideal $\gideal_0$ wird gleich dem aus allen Polynomen von $x_1\ldots x_n$ bestehenden Einheitsideal, $\Gmod_0$ also gleich dem Modul $(\xi_0)$, dem Grundmodul von $\Mmod_0$, so daß hier $\Gmod^*_0\mid\Mmod^*_0$ mit $\Gmod_0\mid\Mmod_0$ zusammenfällt. Schließlich kann $\Mmod_0$, als vom Rang $1$, höchstens einen von $1$ verschiedenen Elementarteiler besitzen.

Wir gehen vorerst von $i=1$ zu $i=2$ über, um mit der hier gewonnenen Einsicht in den Bau von $\Gmod_1\mid\Mmod_1$ den Induktionsschluß allgemein zu führen. Dazu zeigen wir zunächst, daß für $\Gmod_0\mid\Mmod_0$ ein \emph{in $x_1$ beschränktes Repräsentantensystem} genommen werden darf, was dann wegen der Teilbarkeit von $\gideal_1$ durch $\gideal_0$ zu den endlich vielen Unbestimmten von $\Gmod^*_1$ führen wird.

$\mideal$ besitzt nach \S~3 als transformiertes Ideal mindestens ein in $x_1$ reguläres Polynom $C^{(1)}(x)$, das etwa $k$-ter Dimension sei; also enthält $\Mmod_0$ die Linearform $C^{(1)}\xi_0$. Wegen der Regularität von $C^{(1)}(x)$ läßt jedes Polynom $H(x)$ eine Darstellung zu:
\begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x));
\tag{21}
\end{equation}
so daß sich also, wegen der Zugehörigkeit von $C^{(1)}\xi_0$ zu $\Mmod_0$, für $\Gmod_0\mid\Mmod_0$ tatsächlich ein Repräsentantensystem wählen läßt, das die $k$-te Dimension in $x_1$ nicht erreicht.

Wird jetzt insbesondere für die Polynome $G(x)$ aus $\gideal_1$ und $F(x)$ aus $\mideal$ gesetzt:
\begin{equation}
 \left\{\begin{aligned}
  G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
  F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation}
bedeutet ferner $\Gmod^*_1$ das System aller Linearformen $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$, entsprechend $\Mmod^*_1$ dasjenige der Linearformen $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$; so folgt aus der Idealeigenschaft von $\gideal_1$ und $\mideal$, daß $\Gmod^*_1$ \emph{und} $\Mmod^*_1$ \emph{Moduln aus Linearformen in} $\xi_0\ldots\xi_{k-1}$ in bezug auf die ganzen Größen $b^{(2)}, c^{(2)}\ldots$ sind. Ebenso ergibt das aus $C^{(1)}(x)$ abgeleitete Hauptideal einen Modul in bezug auf diese ganzen Größen:
\[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\]
wo $\zeta_\nu=x_1^\nu C^{(1)}(x)$ gesetzt ist. Die $\zeta_\nu$ \emph{sind linear unabhängig in bezug auf diese ganzen Größen $b^{(2)}, c^{(2)},\ldots$, und zwar sowohl unter sich wie von den endlich vielen} $\xi$. Aus der Teilbarkeit von $\mathfrak C_1$ durch $\Mmod_1$ und folglich durch $\Gmod_1$ folgt, daß auch $\Gmod^*_1$ durch $\Gmod_1$ bzw. $\Mmod^*_1$ durch $\Mmod_1$ teilbar ist. Unter Berücksichtigung von (22) kommt somit:
\begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation}

Aus (23) \NFolio{22}{66}und der Linearunabhängigkeit der $\xi$ und $\zeta$ ergibt sich Satz VII für $i=2$ wie folgt. Wegen der Teilbarkeit von $\mathfrak C_1$ durch $\Mmod_1$ kommt vorerst: $\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$. Um die Isomorphie mit $\Gmod^*_1\mid\Mmod^*_1$ nachzuweisen, möge durch gewisse Linearformen $g^*(\xi)$ aus $\Gmod^*_1$ ein Repräsentantensystem von $\Gmod^*_1\mid\Mmod^*_1$ gegeben sein. Wegen der Linearunabhängigkeit der $\xi$ und $\zeta$ folgt nun aus $g^*(\xi)\equiv 0(\Mmod_1)$ auch $g^*(\xi)\equiv 0(\Mmod^*_1)$; die $g^*(\xi)$ sind somit auch modulo $\Mmod_1$ inkongruent, bilden ein Repräsentantensystem von $\Gmod^*_1\mid\Mmod_1$; und die durch dieses Repräsentantensystem vermittelte \emph{Zuordnung von} $\Gmod^*_1\mid\Mmod_1$ \emph{zu} $\Gmod^*_1\mid\Mmod^*_1$ \emph{ist isomorph} nach Definition V.

Ganz entsprechend kommt:\par Aus $b^{(2)}g(\xi)\equiv0(\Mmod_1)$; $b^{(2)}\ne0$ folgt $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$, $b^{(2)}\ne0$.\par\noindent Da dies für alle $g(\xi)$ aus $\Gmod^*_1$ und nur für diese erfüllt ist -- denn $\Gmod^*_1$ besteht nach (23) aus der Gesamtheit der Polynome des Grundideals $\gideal_1$, die zugleich Linearformen in $\xi$ sind -- ist somit $\Gmod^*_1$ als Grundmodul von $\Mmod^*_1$ charakterisiert.

Adjungiert man schließlich $x_3\ldots x_n$ zu $\mathsf{P}(u)$, so kommt:
\begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho);\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots);
\end{aligned}\right.
\tag{24}
\end{equation}
und somit:
\[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho);\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{usw.}
\]
womit unter Berücksichtigung von Anmerkung~\textsuperscript{8)} $e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ als Elementarteiler von $\Mmod_1$ erkannt sind.\par Damit ist für $i=2$ \emph{Satz} VII \emph{in allen Teilen bewiesen}.

Es sei bemerkt, daß (22) und (23) nur benutzen, daß $C^{(1)}(x)$ in $x_1$ regulär ist. Diese Formeln und die daran geknüpften, zu Satz VII führenden Überlegungen bleiben somit erhalten, wenn an Stelle von (12) die spezielle Transformation
\begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n
\tag{25}
\end{equation}
zugrunde gelegt wird, die durch Zusammensetzen mit
\begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{oder}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n
\end{array}\right.
\tag{26}
\end{equation}
wieder (12) ergibt. Geht $\overline{\mideal}_{(u)}$ vermöge (25) in $\widetilde{\mideal}$ über und haben $\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$ die entsprechende Bedeutung für $\widetilde{\mideal}$ wie $\gideal_1,\Gmod_1\ldots$ für $\mideal$, so gilt also:
\begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation}

Dabei \emph{entsteht} (27) \emph{aus} (23) \emph{einfach vermöge der Umkehrung von} (26). Denn dies ist offenbar erfüllt für $\mideal$ und $C^{(1)}(x)$, also auch für $\widetilde{\mathfrak C}_1$ und $\widetilde\Mmod_1$. Es gilt aber auch für $\gideal_1$, denn
\[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{und}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\]
bedingen sich vermöge $z=U_1(x)$ \NFolio{22}{67}gegenseitig. Somit wird $\widetilde\gideal_1=\gideal_1$ vermöge (26); also auch $\widetilde\Gmod_1=\Gmod_1$, und damit gilt nach der durch (22) gegebenen Definition für $\Gmod_1^*$ und $\Mmod_1^*$ das gleiche für $\widetilde\Gmod_1^*$ und $\widetilde\Mmod_1^*$ und somit für die ganze Darstellung (27).

Zum \emph{allgemeinen Induktionsschluß} mögen die \emph{Voraussetzungen} gelten:
\begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag*{\glqq{}(28)}
\end{equation}
wo $\Gmod^*_{i-1}$ und $\Mmod^*_{i-1}$ Moduln -- in bezug auf die ganzen Größen $b^{(i)},c^{(i)},\ldots$ -- aus Linearformen in endlich vielen Unbestimmten $\xi$, gewissen Potenzprodukten von $x_1,\ldots,x_{i-1}$, bedeuten; und wo die $\zeta$ linear unabhängig sowohl unter sich wie von den $\xi$ in bezug auf diese ganzen Größen seien. Eine (28) entsprechende Darstellung und die Linearunabhängigkeit der $\xi$ und $\zeta$ soll auch gelten, wenn statt (12) die spezielle Transformation
\begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n
\end{aligned}
\tag{29}
\end{equation}
zugrunde gelegt wird, die sich zu (12) zusammensetzen läßt vermöge
\[
 z=U_{i-1}(x)\quad\hbox{oder}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n,
\]
und zwar soll diese spezielle Darstellung aus (28) einfach durch Umkehrung von $z=U_{i-1}(x)$ hervorgehen.\grqq{}

Aus den Voraussetzungen (28) und der Linearunabhängigkeit der $\xi$ und $\zeta$ folgt die Isomorphie von $\Gmod_{i-1}\mid\Mmod_{i-1}$ mit $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, vermöge Zuordnung zu dem gleichen Repräsentantensystem, durch genau die gleichen Überlegungen, die oben an (23) anknüpften; ebenso ergibt sich, daß $\Gmod^*_{i-1}$ Grundmodul von $\Mmod^*_{i-1}$ wird und daß $\Mmod_{i-1}$ nur endlich viele von 1 verschiedene Elementarteiler besitzt, die von 1 verschiedenen Elementarteiler von $\Mmod^*_{i-1}$.

Zur \emph{Durchführung des Induktionsschlusses} ist vorerst wieder zu zeigen, daß für $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, also auch für $\Gmod_{i-1}\mid\Mmod_{i-1}$, ein \emph{in $x_i$ beschränktes Repräsentantensystem} genommen werden darf. Dies ergibt sich aus der in (7), Satz III bewiesenen Quotientendarstellung:
\begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation}
unter $C^{(i)}$ irgendeine nicht identisch verschwindende Determinante $\rho$-ten Grades aus $\Mmod^*_{i-1}$ verstanden, wo $\rho$ den Rang von $\Mmod^*_{i-1}$ bedeutet. Aus dem auf die spezielle Transformation (29) bezüglichen Teil der Voraussetzungen ergibt sich, daß $C^{(i)}$ \emph{immer regulär in bezug auf $x_i$ angenommen werden darf}. Danach \NFolio{22}{68}hat nämlich der $\Mmod^*_{i-1}$ entsprechende Modul $\widetilde\Mmod^*_{i-1}$ gleichen Rang; bedeutet somit $\widetilde C^{(i)}$ irgendeine nicht identisch verschwindende Determinante $\rho$-ten Grades aus $\widetilde\Mmod^*_{i-1}$, die durch $z=U_{i-1}(x)$ in ein reguläres $C^{(i)}$ übergeht, so wird nach der Voraussetzung $C^{(i)}$ eine Determinante $\rho$-ten Grades aus $\Mmod^*_{i-1}$.

Aus der Existenz von $C^{(i)}$ folgt entsprechend (8), bei passender Numerierung der $\xi$, die Zugehörigkeit von $\rho$ Linearformen der speziellen Gestalt
\[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\]
zu $\Mmod^*_{i-1}$. Nun kann jede Linearform in $\xi$ auf die Form gebracht werden:
\begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation}
wo $a^{(i)}_1\ldots a^{(i)}_\rho$ in $x_i$ beschränkt sind, den Grad $k$ von $C^{(i)}$ nicht erreichen. Diese Darstellung ist \emph{eindeutig}; denn aus
\[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi))
\]
folgt durch Koeffizientenvergleichen in $\xi_1\ldots\xi_\rho$ unter Berücksichtigung der Grade in $x_i$ das identische Verschwinden aller $a^{(i)}$ und $b^{(i)}$.

Sei nun insbesondere
\[
 H(\xi)\equiv0(G^*_{i-1})\Sic{171};\qquad\hbox{also}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{nach (30).}
\]
Daraus kommt wie beim Beweis von Satz III:
\[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1})
\]
und somit, da wie bei Satz III die Koeffizienten von $\xi_{\rho+1}\ldots\xi_s$ verschwinden müssen:
\[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho),
\]
woraus folgt, daß auch die $b^{(i)}_\tau$ beschränkt sind, den Maximalgrad der $c^{(i)}_{\lambda,\tau}$ nicht erreichen. Die \emph{Existenz eines in $x_i$ beschränkten Repräsentantensystems} für $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, d. h. für $\Gmod_{i-1}\mid\Mmod_{i-1}$, das einen gewissen festen Grad $r$ nicht erreicht, ist damit \emph{bewiesen}.

Bezeichnet man jetzt mit $\vartheta_1\ldots\vartheta_t$ die endlich vielen Potenzprodukte
\[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho);\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho)
\]
und ordnet man die abzählbar unendlich vielen Ausdrücke
\[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ in inf.}\ldots;\ \lambda=1,2,\ldots,\rho);
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,\nu=0,1\ldots\text{ in inf.}\ldots)
\]
in eine einfach unendliche Reihe $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$, so sind die $\vartheta$ \emph{und} $\omega$ \emph{linear unabhängig, sowohl einzeln unter sich wie voneinander}, \emph{in bezug auf die ganzen Größen} $b^{(i+1)},c^{(i+1)},\ldots$. Denn aus
\[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\]
jede Summe erstreckt über \NFolio{22}{69}endlich viele Glieder, folgt wegen der vorausgesetzten Linearunabhängigkeit der $\xi$ und $\zeta$, und der $\zeta$ unter sich in bezug auf die ganzen Größen $b^{(i)},\ldots$, das Verschwinden aller $e^{(i+1)}_{\gamma\nu}$. Aus der Eindeutigkeit der Darstellung (31) ergibt sich weiter das Verschwinden der $c^{(i+1)}_{\alpha\lambda}$ und der $c^{(i+1)}_{\beta\tau}$, und daraus schließlich wegen der Linearunabhängigkeit der $L_\lambda(\xi)$ das Verschwinden der $d^{(i+1)}_{\gamma\lambda}$.

Faßt man jetzt den Modul $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$ auf als Modul $\mathfrak C_i$ in bezug auf die ganzen Größen $b^{(i+1)}$, so wird $\mathfrak C_i$ durch $\Mmod_i$ teilbar, wegen der Teilbarkeit von $\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$ durch $\Mmod_{i-1}$, und es kommt
\[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\]
Für jedes $H(x)\equiv0(\gideal_{i-1})$ gilt somit nach (28), (31) und dem oben Bewiesenen:
\[
 H(x)\equiv b^{(i+1)}\Sic{172}\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\]
als Modulgleichung in bezug auf die ganzen Größen $b^{(i+1)},c^{(i+1)}$. Nun ist aber $\gideal_i$ durch $\gideal_{i-1}$ teilbar, $\mideal$ teilbar durch $\gideal_i$; wird somit insbesondere für jedes $G(x)$ aus $\Gmod_i$ und jedes $F(x)$ aus $\Mmod_i$ gesetzt:
\[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),\qquad
 F(x)\equiv a^{(i+1)}\vartheta_1+\cdots+a^{(i+1)}\Sic{173}\vartheta_t\quad(\mathfrak C_i),
\]
und wird der aus allen $g(\vartheta)$ bestehende Modul mit $\Gmod_i^*$, der aus allen $a(\vartheta)$ bestehende mit $\Mmod_i^*$ bezeichnet, so kommt durch genau die Überlegungen, die zu (23) führten:
\begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation}
Dabei war bei der Herleitung von (32) wieder nur die Regularität von $C^{(i)}$ in $x_i$ benutzt, die ganze Überlegung bleibt also erhalten, wenn die spezielle Transformation (29) für einen Index höher zugrunde gelegt wird. Dabei zeigen genau die gleichen Überlegungen, die an (27) anknüpften, daß diese spezielle Darstellung aus (32) einfach durch die Umkehrung von $z=U_i(x)$ hervorgeht.

Dadurch sind alle Voraussetzungen (28) usw. des allgemeinen Induktionsschlusses für einen Index höher bewiesen, und da aus diesen Voraussetzungen, wie dort gezeigt ist, unmittelbar Satz VII folgt, ist \emph{Satz} VII \emph{somit allgemein bewiesen}. Damit ist zugleich gezeigt, daß die durch die Willkürlichkeit der $C^{(i)}$ gegebene Willkür \NFolio{22}{70}der $\Gmod^*_{i-1},\Mmod^*_{i-1}$ durch die Isomorphie des Restklassensystems $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ wieder aufgehoben wird.

Ist insbesondere der in \S~3 als Koeffizientenbereich zugrunde gelegte Körper $\mathsf{P}$ von der Charakteristik Null -- d. h. ist der in $\mathsf{P}$ enthaltene, aus der Einheit abgeleitete Primkörper vom Typus der rationalen Zahlen --, so lassen sich die Unbestimmten $u_{\mu\nu}$ so zu Größen $\bar u_{\mu\nu}$ aus $\mathsf{P}$ spezialisieren, daß für $i=1\ldots n$ jeweils $C^{(i)}$ regulär in $x_i$ bleibt. Die obigen Überlegungen zeigen, daß \emph{Satz} VII \emph{auch bei dieser Spezialisierung erhalten bleibt}\srcfn{14)}{Hentzelt nimmt statt eines beliebigen $\mathsf{P}$ nur den Körper aller komplexen Zahlen und betrachtet hauptsächlich diesen letzteren Fall, während er nur bei der eigentlichen Eliminationstheorie Unbestimmte zugrunde legt. Hentzelt zeigt dann weiter, und zwar wesentlich mit den hier gegebenen Schlüssen, daß es zur Bildung der Resultantenform genügt, jeweils in $\Mmod_{i-1}$ bis zu irgendeinem endlichen, eine feste Grenze überschreitenden Grad in den $x$ zu gehen. Es fehlt aber die in Satz VII gegebene Isomorphie von $\Gmod_{i-1}\mid\Mmod_{i-1}$ mit $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, die den Grund für diese Unabhängigkeit von den Gradzahlen darlegt. (E. N.)}. Grundmodul und Elementarteiler brauchen dabei aber nicht notwendig durch die Spezialisierung $u_{\mu\nu}=\bar u_{\mu\nu}$ aus dem allgemeinen Fall hervorzugehen\srcfn{15)}{Für $\mideal=(x^2,ux+y)$ kommt $\gideal_0=(1)$, $\gideal_1=(1)$. Wählt man $C^{(1)}=x^2$, so wird $\Gmod_1^*=(1,x)$; $\Mmod_1^*=(ux+y,xy)$, wobei $\Mmod_1^*$ die Elementarteiler $y^2$ und $1$ besitzt und $C^{(2)}=y^2$ gewählt werden kann. Für $u=0$ bleiben $C^{(1)}$ und $C^{(2)}$ regulär in $x$ bzw. $y$; aber $\widetilde{\Mmod}_1^*=(y,xy)$ besitzt die Elementarteiler $y,y$. Es wird also auch $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$ dem Restklassensystem eines endlichen Moduls isomorph, aber nicht isomorph zu $\Gmod_1\mid\Mmod_1$. Hätte man dagegen $C^{(1)}=ux+y$ gewählt und so spezialisiert, daß $C^{(1)}$ regulär geblieben wäre, so wäre auch die Isomorphie erhalten geblieben. (E. N.)}.

\section*{\S~5. Resultantenform und Elementarteilerform eines Ideals aus Polynomen.}

Es seien $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ adjungiert, so daß also $\Gmod_{i-1}$ und $\Mmod_{i-1}$ und folglich auch $\Gmod^*_{i-1}$ und $\Mmod^*_{i-1}$ in Linearformenmoduln übergehen, wo die ganzen Größen sich als Polynome \emph{einer} Unbestimmten $x_i$ auffassen lassen. Nach Satz VII stimmen in diesem Fall die von $1$ verschiedenen Elementarteiler von $\Mmod_{i-1}$, und höchstens endlich viele Elementarteiler $1$ von $\Mmod_{i-1}$ mit denen von $\Mmod^*_{i-1}$ überein. Das Produkt dieser Elementarteiler, der $\rho$-te Determinantenteiler von $\Mmod^*_{i-1}$, war gleich der Determinante der Übergangssubstitution von $\Gmod^*_{i-1}$ nach $\Mmod^*_{i-1}$, also gleich $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$ nach Definition III. Nach (24) bzw. der aus (28) sich ergebenden analogen Formel für allgemeines $i$ zeigt sich, daß das Produkt dieser Elementarteiler auch gleich der Determinante der Übergangssubstitution von $\Gmod_{i-1}$ nach $\Mmod_{i-1}$ \NFolio{22}{71}wird, also mit $N(\Gmod_{i-1}\cdot\Mmod_{i-1})\Sic{174}$ zu bezeichnen ist. Es kommt also
\[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\]
wo das Polynom $R^{(i)}(x)$, also der größte gemeinsame Teiler im Polynomsinne aller $\rho$-reihigen Determinanten aus $\Mmod^*_{i-1}$, als ganz und primitiv in $x_{i+1}\ldots x_n$ angenommen werden darf und folglich als Teiler von $C^{(i)}$ \emph{regulär} in $x_i$ wird. Ebenso darf der höchste Elementarteiler $E^{(i)}(x)$ von $\Mmod_{i-1}$ bzw. $\Mmod^*_{i-1}$ als ganz und primitiv in $x_{i+1}\ldots x_n$ und folglich als regulär in $x_i$ angenommen werden. Dies führt zu

\medskip
\noindent\textbf{Definition VI.} \emph{Das Polynom $R^{(i)}(x)$ wird als Resultante $i$-ter Stufe von $\mideal$ bezeichnet; $E^{(i)}(x)$ als Elementarteiler $i$-ter Stufe. Die Resultante $i$-ter Stufe wird also die Norm des Grundideals $\gideal_{i-1}$ nach $\mideal$, aufgefaßt als Norm des Moduls $\Gmod_{i-1}$ nach $\Mmod_{i-1}$, wobei $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ adjungiert sind; ebenso wird $(E^{(i)}(x))$ bei derselben Adjunktion gleich dem Quotienten $\Mmod_{i-1}/\Gmod_{i-1}$. Als Resultantenform bzw. Elementarteilerform von $\mideal$ werden die Produkte}
\[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}
\]
\emph{bezeichnet.}

Für Resultanten- und Elementarteilerform gilt

\medskip
\noindent\textbf{Satz VIII.} \emph{Die Resultantenform ist durch die Elementarform\Sic{175} teilbar; umgekekrt\Sic{176} ist eine Potenz von $E_\mideal$ durch $R_\mideal$ teilbar. $E_\mideal$ und $R_\mideal$ sind durch $\mideal$ teilbar; allgemeiner wird $E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$ und folglich $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$.}

Da nämlich die Norm durch den höchsten Elementarteiler teilbar ist und umgekehrt eine Potenz dieses höchsten Elementarteilers durch die Norm teilbar ist, folgt diese Teilbarkeit für $R^{(i)}(x)$ und $E^{(i)}(x)$ bei Adjunktion von $x_{i+1}\ldots x_n$. Da aber $R^{(i)}(x)$ und $E^{(i)}(x)$ als primitive Polynome in bezug auf $x_{i+1}\ldots x_n$ vorausgesetzt sind, gilt die Teilbarkeit in bezug auf alle Unbestimmten $x_i,x_{i+1},\ldots,x_n$, und somit gilt die Teilbarkeit von $R_\mideal$ durch $E_\mideal$ und einer Potenz von $E_\mideal$ durch $R_\mideal$ nach der Definition dieser Ausdrücke in bezug auf alle Unbestimmten $x$.

Der höchste Elementarteiler $E^{(i)}(x)$ ist ferner nach Satz VII und Satz II, bei Adjunktion von $x_{i+1}\ldots x_n$, definiert als Quotient $\Mmod_{i-1}/\Gmod_{i-1}$. Folglich gibt es, wenn man wieder zu Polynomen in allen Unbestimmten $x$ zurückgeht, zu jedem
\begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{ein}\quad b^{(i+1)}\ne0,
 \quad\hbox{so daß}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal)
\tag{33}
\end{equation}
wird. Nun wird insbesondere $\gideal_0$ gleich dem Einheitsideal, also kommt:
\[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0
 \qquad\hbox{und somit}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\]
Allgemein gibt es nach (33) zu
\[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1})
\]
ein $b^{(i+1)}\ne0$, so daß $b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$; also $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$ wird. Wegen $\gideal_n=\mideal$ ergibt sich also
\begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{und folglich}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

Läßt \NFolio{22}{72}man $G(x)$ in (33) die endlich vielen Polynome einer Idealbasis von $\gideal_{i-1}$ durchlaufen und bedeutet $c^{(i+1)}(x)$ das Produkt der diesen entsprechenden $b^{(i+1)}(x)$, so kommt
\[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0
 \quad\hbox{und also}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i)
\]
und daraus wie oben durch endlich oftmalige Wiederholung:
\[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal)
\]
und folglich auch
\[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal),
\]
womit \emph{Satz} VIII \emph{in allen Teilen bewiesen ist}.

Satz VIII beruht wesentlich auf Eigenschaften der Elementarteilerform; daß aber die \emph{Resultantenform eine charakteristische Bedeutung} für $\mideal$ hat, zeigt

\medskip
\noindent\textbf{Satz IX.} \emph{Ist $\nideal$ ein Teiler von $\mideal$ -- Teiler im Idealsinn verstanden -- und stimmen die Resultantenformen $R_\nideal$ und $R_\mideal$ überein, so stimmen die Ideale $\nideal$ und $\mideal$ überein.}

Bedeuten nämlich $\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$ und $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$ die Grundideale von $\mideal$ und $\nideal$, so werden vorerst $\gideal_0$ und $\hideal_0$ gleich dem Einheitsideal, also $\gideal_0=\hideal_0$. Setzt man jetzt $\gideal_{i-1}=\hideal_{i-1}$ voraus, so daß also $\Mmod_{i-1}$ und $\Nmod_{i-1}$ beide denselben Grundmodul $\Gmod_{i-1}$ besitzen, so läßt die Voraussetzung $R_\nideal=R_\mideal$ bei Adjunktion von $x_{i+1}\ldots x_n$ die Fassung zu:
\[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{oder auch}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}),
\]
dabei ist entsprechend (32) gesetzt: $\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$, so daß $\Nmod^*_{i-1}$ also auch ein Linearfotmenmodul\Sic{177} in $\xi$ wird und $\Gmod^*_{i-1}$ sein Grundmodul. Wegen der Teilbarkeit von $\Mmod_{i-1}$ durch $\Nmod_{i-1}$, die die Teilbarkeit von $\Mmod^*_{i-1}$ durch $\Nmod^*_{i-1}$ nach sich zieht, folgt daraus nach Satz IV, daß bei dieser Adjunktion die beiden Moduln $\Nmod^*_{i-1}$ und $\Mmod^*_{i-1}$ und folglich auch $\Nmod_{i-1}$ und $\Mmod_{i-1}$ übereinstimmen. Die Adjunktion von $x_{i+1}\ldots x_n$ bedeutet aber, daß zu $\Mmod_{i-1}$ bzw. $\mideal$ noch alle solche Polynome $G(x)$ hinzugefügt werden, für die
\[
 b^{(i+2)}\Sic{178}(x)G(x)\equiv0(\mideal);
 \qquad b^{(i+1)}\ne0
\]
wird, d. h. durch die Adjunktion geht $\Mmod_{i-1}$ bzw. $\mideal$ in $\gideal_i$, entsprechend $\nideal$ in $\hideal_i$ über; somit ist $\gideal_i=\hideal_i$ und folglich $\gideal_n=\hideal_n$, also $\mideal=\nideal$ bewiesen.

\NFolio{22}{73}Schließlich ergibt dasselbe Übertragungsprinzip, angewandt auf Satz V, noch

\medskip
\noindent\textbf{Satz X.} \emph{Es sei $R^{(i)}=S^{(i)}T^{(i)}$ eine Zerlegung von $R^{(i)}$ in -- im Polynomsinn -- teilerfremde Polynome $S^{(i)}$ und $T^{(i)}$. Dann existiert ein und nur ein Ideal $\fraks$, ebenso ein und nur ein Ideal $\tideal$, die beide Teiler von $\mideal$ mit gleichem Grundideal $(i-1)$-ter Stufe $\gideal_{i-1}$ sind, derart daß $S^{(i)}$ gleich $N(\Gmod_{i-1}\mid\Smod_{i-1})$, $T^{(i)}$ gleich $N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$ wird. $\fraks$ und $\tideal$ sind definiert als Gesamtheit der Polynome $S(x)$ bzw. $T(x)$ derart, daß}
\[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0
\]
\[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0
\]
\emph{wird und es wird $\gideal_i$ gleich dem kleinsten Vielfachen von $\fraks$ und $\tideal$,}
\[
 \gideal_i=[\fraks,\tideal].
\]

Dazu ist nur zu bemerken, daß $s^{(i+1)},t^{(i+1)}$ für $\fraks$ und $\tideal$ fest gewählt werden können, als Produkt der den Basiselementen von $\fraks$ bzw. $\tideal$ entsprechenden $s^{(i+1)},t^{(i+1)}$, und daß, wie oben bemerkt, bei Adjunktion von $x_{i+1}\ldots x_n$ sich $\mideal$ in $\gideal_i$ verwandelt. Insbesondere läßt sich die Zerlegung von $R^{(i)}$ bis auf Potenzen irreduzibler Polynome -- primäre Faktoren -- fortsetzen, was eine entsprechende Darstellung für $\gideal_i$ als kleinstes gemeinsames Vielfaches nach sich zieht.

\section*{\S~6. Eigentliche Eliminationstheorie.}

Nach Satz VIII bzw. Formel (34) sind \emph{Resultanten- und Elementarteilerform durch} $\mideal$ \emph{teilbar, verschwinden also für alle Nullstellen von} $\mideal$; dabei sind unter \glqq{}Nullstellen von $\mideal$\grqq{} solche -- dem aus $\mathsf{P}(u;x_{i+1}\ldots x_n)$ abgeleiteten algebraisch-abgeschlossenen Körper angehörigen\srcfn{16)}{Daß jeder Körper, und zwar im wesentlichen eindeutig, sich zu einem algebraisch-abgeschlossenen erweitern läßt, hat Steinitz in seiner Algebraischen Theorie der Körper (J. f. M. 137 (1910), S. 167--309) gezeigt und damit das rationale Äquivalent für den Fundamentalsatz der Algebra gegeben. Tatsächlich handelt es sich jeweils für $i=1,\ldots,n$ um einen endlichen Erweiterungskörper von $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. (E. N.)} -- Wertsysteme von $x_1\ldots x_i$ verstanden, daß für diese Wertsysteme jedes Polynom aus $\mideal$ verschwindet, wobei man sich $x_{i+1}\ldots x_n$ dem Koeffizientenbereich adjungiert denkt $(i=1,\ldots,n)$. Diese adjungierten $x_{i+1}\ldots x_n$ können, wie gezeigt werden wird, auch durch Größen aus $\mathsf{P}(u)$ ersetzt werden. \emph{Inhalt der Eliminationstheorie ist umgekehrt die Ableitung der Nullstellen von} $\mideal$ \emph{aus denjenigen der Resultantenform}. Diese Umkehrung beruht auf der in diesem Paragraphen zu entwickelnden \emph{sukzessiven Elimination}; indem im \NFolio{22}{74}nächsten Paragraphen die Teilbarkeit der dabei auftretenden Form $D^{(i)}(x)$ durch $E^{(i)}(x)$ nachgewiesen wird, folgt aus der Teilbarkeit einer Potenz von $E^{(i)}(x)$ durch $R^{(i)}(x)$ die gewünschte Umkehrung.

Die hier zu gebende Theorie der sukzessiven Elimination beruht auf

\medskip
\noindent\textbf{Satz XI.} \emph{Es bedeute $\bideal$ ein Ideal aus Polynomen in einer Unbestimmten $t$ mit Koeffizienten aus $\mathsf{P}$, also ein Hauptideal; $h(t)$ ein Polynom aus $\bideal$ vom Grade $k$, $\Bmod$ den Linearformenmodul in $1,t,\ldots,t^{k-1}$, in den $\bideal$ modulo $h(t)$ übergeht. Dann ist $\Bmod$ vom Range $k-p$, wenn $p$ den Grad des Basispolynoms $f(t)$ von $\bideal$ bedeutet.}

Nach Voraussetzung wird $h(t)=h_1(t)\cdot f(t)$, wo $h_1(t)$ vom Grade $k-p$ ist. Die durch die Polynome $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ repräsentierten Restklassen von $\bideal$ nach $h(t)$ sind also linear unabhängig; und jede Restklasse von $\bideal$ nach $h(t)$ läßt sich linear, mit Koeffizienten aus $\mathsf{P}$, durch diese $k-p$ speziellen darstellen. $\bideal$ geht aber modulo $h(t)$ in einen Linearformenmodul in $1,t,\ldots,t^{k-1}$ über, dessen Rang somit genau $k-p$ ist.

Sei jetzt $\aideal=\aideal_1$ ein transformiertes Ideal aus Polynomen, $A^{(1)}(x)$ ein in $x_1$ reguläres Polynom aus $\aideal_1$ vom Grade $k_1$; und $\mathfrak A_1$ der Linearformenmodul in $1,x_1,\ldots,x_1^{k_1-1}$, mit Polynomen $a^{(2)}(x)$ als Koeffizienten, in den $\aideal_1$ modulo $A^{(1)}(x)$ übergeht. Es bedeute ferner $\aideal_2$ \emph{das aus allen $k_1$-reihigen Determinanten aus $\mathfrak A_1$ abgeleitete Ideal in $x_2\ldots x_n$}. Nach Satz XI ist $\aideal_2$ \emph{dann und nur dann gleich dem Nullideal, wenn die Polynome aus} $\aideal_1$ \emph{einen gemeinsamen Teiler} -- Teiler im Polynomsinn verstanden -- \emph{vom Grade $p_1>0$ in $x_1$ besitzen}. Ist $\aideal_2$ vom Nullideal verschieden, so enthält es, da $\aideal$ als transformiertes Ideal vorausgesetzt war, ein in $x_2$ reguläres Polynom $A^{(2)}(x)$ vom Grade $k_2$, wie man durch Zusammensetzen der Transformation (12) aus den speziellen Transformationen (25) und (26) direkt sieht. Es bedeute wieder $\mathfrak A_2$ den Linearformenmodul in $1,x_2,\ldots,x_2^{k_2-1}$, in den $\aideal_2$ modulo $A^{(2)}(x)$ übergeht, $\aideal_3$ das aus allen $k_2$-reihigen Determinanten aus $\mathfrak A_2$ abgeleitete Ideal in $x_3\ldots x_n$, das ein in $x_3$ reguläres Polynom $A^{(3)}(x)$ enthalten muß.

Auf diese Art setze man das Verfahren fort, bis man zu einem Nullideal kommt oder bis $\aideal_{n+1}$ gleich dem Einheitsideal wird; denn da $\aideal_{n+1}$ von den $x$ frei ist, kann es nur das Nullideal oder Einheitsideal sein. Es zeigt sich, daß \emph{die Ideale $\aideal_1,\aideal_2,\ldots$ eindeutig durch $\aideal$ bestimmt} sind, unabhängig von den zugrunde gelegten Polynomen $A^{(\lambda)}(x)$. Das ist klar für $\aideal_1=\aideal$, kann also für $\aideal_1,\ldots,\aideal_\lambda$ vorausgesetzt werden. Geht jetzt $\aideal_\lambda$ modulo $A^{(\lambda)}(x)$ über in den Linearformenmodul $\mathfrak A_\lambda$, so läßt sich $\mathfrak A_\lambda$ auch charakterisieren als Gesamtheit der Polynome aus $\aideal_\lambda$, die in $x_\lambda$ den Grad $k_\lambda$ nicht erreichen; $\mathfrak A_\lambda$ hängt also nur vom \emph{Grade} $k_\lambda$ von $A^{(\lambda)}(x)$ ab. Sei jetzt $\bar A^{(\lambda)}(x)$ vom Grade $\bar k_\lambda>k_\lambda$ ein in $x_\lambda$ reguläres \NFolio{22}{75}Polynom aus $\aideal_\lambda$, $\overline{\mathfrak A}_\lambda$ der entsprechende Linearformenmodul, $\bar\aideal_{\lambda+1}$ das aus den $\bar k_\lambda$-reihigen Determinanten aus $\overline{\mathfrak A}_\lambda$ abgeleitete Ideal. Dann gilt die Modulgleichung
\[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x^{\bar k_\lambda-k_\lambda-1}\Sic{179}A^{(\lambda)}).
\]
Da nun wegen der Regularität von $A^{(\lambda)}(x)$ in $x_\lambda$ sich die Polynome $A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots$ als neue Unbestimmte der Linearformen einführen lassen, folgt daraus das Übereinstimmen der $k_\lambda$-reihigen Determinanten aus $\mathfrak A_\lambda$ mit den $\bar k_\lambda$-reihigen aus $\overline{\mathfrak A}_\lambda$; und somit kommt $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$.\srcfn{17)}{Es ist das im Prinzip derselbe Schluß, auf dem die Isomorphie von $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ mit $\Gmod_{i-1}\mid\Mmod_{i-1}$ beruhte.}

Es ist ferner stets $\aideal_{\lambda+1}$ \emph{durch} $\aideal_\lambda$ \emph{teilbar}. Das ist klar, wenn $\aideal_{\lambda+1}$ das Nullideal ist; im entgegengesetzten Fall ist $\mathfrak A_\lambda$ vom Range $k_\lambda$; also ist $\aideal_{\lambda+1}$, das nach Definition aus den $k_\lambda$-reihigen Determinanten aus $\mathfrak A_\lambda$ besteht, durch $\mathfrak A_\lambda$ und folglich durch $\aideal_\lambda$ teilbar. Jedes $\aideal_{\lambda+1}$ ist somit durch $\aideal$ teilbar; \emph{wird also $\aideal_{n+1}$ gleich dem Einheitsideal, so ist auch $\aideal$ gleich dem Einheitsideal}.

Es sei jetzt $\aideal$ \emph{vom Einheitsideal verschieden}; $\aideal_1\ne0,\ldots,\aideal_i\ne0;\ \aideal_{i+1}=0$. $D^{(i)}(x)$ sei der nach Satz XI existierende größte gemeinsame Teiler -- Teiler im Polynomsinn verstanden -- aller Polynome aus $\aideal_i$; als Teiler von $A^{(i)}(x)$ wird $D^{(i)}(x)$ selbst regulär in $x_i$, vom Grade $p_i>0$. Man adjungiere $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$; dann läßt $D^{(i)}(x)$ in einem algebraischen Erweiterungskörper von $\mathsf{P}(u;x_{i+1}\ldots x_n)$ eine Zerlegung in $p_i$ Linearfaktoren zu. Sei $x_i-\bar x_i$ ein solcher Linearfaktor, so daß für $x_i=\bar x_i$ alle Polynome aus $\aideal_i$ verschwinden und daß folglich nach Satz XI die Polynome aus $\aideal_{i-1}$ für diese Spezialisierung einen größten gemeinsamen Teiler $D^{(i-1)}(x)$ erhalten. Als Teiler von $A^{(i-1)}(x)$ wird $D^{(i-1)}(x)$ selbst wieder regulär in $x_{i-1}$ vom Grade $p_{i-1}>0$; kann also insbesondere nicht identisch verschwinden und läßt in einem Erweiterungskörper von $\mathsf{P}(u,\bar x_i,x_{i+1},\ldots,x_n)$ eine Zerlegung in $p_{i-1}$ Linearfaktoren zu. Ist $x_{i-1}-\bar x_{i-1}$ ein solcher Linearfaktor, so entspricht diesem ein größter gemeinsamer Teiler aus $\aideal_{i-2}$. So fortfahrend gelangt man zu \emph{endlich vielen} gemeinsamen Nullstellen von $\aideal$, die in einem algebraischen Erweiterungskörper von $\mathsf{P}(u;x_{i+1}\ldots x_n)$ liegen. Umgekehrt ist wegen der Teilbarkeit von $\aideal_\lambda$ durch $\aideal$ jede Nullstelle von $\aideal$ auch eine solche von $\aideal_\lambda$. Ist also insbesondere $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ Nullstelle von $\aideal$, so folgt daraus $\aideal_{i+1}=0$; und die Polynome aus $\aideal_i$ erhalten einen größten gemeinsamen Teiler mit dem Linearfaktor $x_i-\bar x_i$. Zusammenfassend kommt:

\medskip
\noindent\textbf{Satz XII.} \emph{Sei $\aideal$ vom Einheitsideal verschieden, $\aideal_1\ne0\ldots;\ \aideal_i\ne0;\ \aideal_{i+1}=0$, dann existieren bei Adjunktion von $x_{i+1}\ldots x_n$ zu $\mathsf{P}(u)$ \NFolio{22}{76}endlich viele zusammengehörige Wertsysteme $\bar x_1\ldots\bar x_i$, die in einem algebraischen Erweiterungskörper von $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ liegen, derart, daß alle Polynome aus $\aideal$ für $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ verschwinden. Liegt umgekehrt eine solche Nullstelle von $\aideal$ vor, so folgt daraus $\aideal_{i+1}=0$, und das Auftreten eines gemeinsamen Teilers $D^{(i)}(x)$ aller Polynome aus $\aideal_i$, der den Linearfaktor $x_i-\bar x_i$ besitzt.}

Satz XII zeigt insbesondere, daß jedes Ideal $\aideal$, das \emph{keine Nullstelle} besitzt, gleich dem \emph{Einheitsideal} wird.

Um eine Zerlegung durchzuführen, welche die Zusammengehörigkeit der Wertsysteme auch explizit zeigt, führt man neue Unbestimmte $v$ ein, die $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ adjungiert werden mögen. Sei gesetzt:
\begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation}
so daß die Zusammensetzung von (12) mit (35) wieder eine Substitution vom Typus (12) ergibt, wo jetzt nur die $u_{i\kappa}$ ersetzt sind durch $w_{i\kappa}=u_{i\kappa}-v_\kappa$, und allgemeiner $u_{i+\lambda,\kappa}$ durch $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$. Führt somit die Substitution (35) das nach Voraussetzung transformierte Ideal $\aideal$ über in $\bideal$, so entsteht $\bideal$ einfach aus $\aideal$ durch Ersetzen der $u_{\mu\nu}$ durch $w_{\mu\nu}$ und Adjunktion der $v$; und durch den gleichen Prozeß entstehen die vermöge $\bideal$ definierten Ideale $\bideal_1,\bideal_2,\ldots$ aus $\aideal_1,\aideal_2,\ldots$. Umgekehrt geht $\aideal_\lambda$ aus $\bideal_\lambda$ vermöge $v=0$ hervor; die Ideale $\aideal_\lambda$ und $\bideal_\lambda$ sind also gleichzeitig Nullideale, oder gleichzeitig vom Nullideal verschieden.

Sei jetzt wieder $\aideal_1\ne0;\ldots;\aideal_i\ne0;\aideal_{i+1}=0$; also auch $\bideal_1\ne0;\ldots;\bideal_i\ne0;\bideal_{i+1}=0$; sei $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ ein zusammengehöriges Nullstellensystem von $\aideal$. Definiert man $\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$, so wird $\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$ vermöge (35) Nullstelle von $\bideal$. Bedeutet also $H^{(i)}(z,x)$ den größten gemeinsamen Teiler aller Polynome aus $\bideal_i$, der als ganz und primitiv in den $v$ vorausgesetzt werden darf -- so erhält $H^{(i)}(z,x)$ nach dem letzten Teil von Satz XII den Faktor
$
 z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1})
$,
und jeder Nullstelle von $\aideal$, die bei Adjunktion von $x_{i+1},\ldots,x_n$ auftritt, entspricht ein solcher Faktor. Es ist zu zeigen, daß damit die \emph{Zerlegung von $H^{(i)}(z,x)$ erschöpft} ist; d. h. daß sich aus $H^{(i)}$ kein Faktor $H^{(i)}_1$ abspalten läßt, der sich nicht in Linearfaktoren in $z$ \emph{und} $v$ zerlegen läßt. Sei dies der Fall, so enthält $H^{(i)}_1$ wegen der vorausgesetzten Primitivität in $v$ mindestens einen Linearfaktor $z_i-\bar{\bar z}_i$, wo $\bar{\bar z}_i$ einem algebraischen Erweiterungskörper von $\mathsf{P}(u,v,x_{i+1}\ldots x_n)$ angehört. Ist $\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$ die entsprechende Nullstelle von $\aideal$, so muß diese mit einer der \emph{endlich} vielen Nullstellen von $\aideal$ zusammenfallen, die bei Adjunktion von $x_{i+1}\ldots x_n$ auftreten, also von $v$ unabhängig sein. Somit enthält $\bar{\bar z}_i$ die $v$ notwendig linear, nicht algebraisch oder rational-nichtlinear; aus $H^{(i)}_1$ läßt sich gegen die Annahme ein weiterer Linearfaktor $z_i-(\bar{\bar x}_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1})\Sic{180}$ in $z$ \emph{und} $v$ abspalten. Somit kommt als explizite Zerlegung:
\[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\]
Da \NFolio{22}{77}der Grad von $H^{(i)}$ und die einzelnen Exponenten $\alpha_\lambda$ mit den entsprechenden von $D^{(i)}(x)$ übereinstimmen müssen -- denn $H^{(i)}$ entsteht aus $D^{(i)}$ durch die Spezialisierung $u_{\mu\nu}=w_{\mu\nu}$, $D^{(i)}$ aus $H^{(i)}$ durch die Spezialisierung $v=0$ --, so zeigt diese Zerlegung noch, daß wegen der Adjunktion der Unbestimmten $u_{\mu\nu}$ zu $\mathsf{P}$ auch bei der von $\aideal$ ausgehenden Elimination jeder Nullstelle $\bar x_i$ von $D^{(i)}$ ein jeweils \emph{linearer} größter gemeinsamer Teiler aus $\aideal_{i-1}\ldots\aideal_1$ oder die Potenz eines solchen entspricht, sich also jeweils nur \emph{ein} zusammengehöriges Nullstellensystem $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ von $\aideal$ ergibt\srcfn{18)}{Es sei darauf hingewiesen, daß die hier gegebene sukzessive Elimination -- im Gegensatz zu der Kroneckerschen Methode -- nur von dem gegebenen Ideal $\aideal$ abhängt, unabhängig von jeder Idealbasis ist, was also insbesondere auch für die Exponenten $\alpha_\lambda$ gilt. Die vollständige Durchführung der Elimination nach dieser Methode würde nach Hentzelt die Fortsetzung des Verfahrens auf den Quotienten $\aideal_i/D^{(i)}$ verlangen, was mit Rücksicht auf den nächsten Paragraphen unterbleiben mag. (E. N.)}.

\section*{\S~7. Resultantenform und Eliminationstheorie.}

Zur Herstellung des Zusammenhanges zwischen Resultantenform und Eliminationstheorie werde die in \S~6 gegebene sukzessive Elimination speziell auf den \emph{Quotienten} $\aideal=\mideal/\gideal_{i-1}$ \emph{von Ideal durch Grundideal $i-1$-ter Stufe} angewandt. Es ist zuerst zu zeigen, daß dieser Quotient ein transformiertes Ideal darstellt. Nun ist $\mideal$ transformiert und folglich nach Satz VI, \S~3, auch $\gideal_{i-1}$. Aus
\[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\]
folgt also:
\[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)});
 \quad\hbox{also auch}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\]
oder
\[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{also}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal),
\]
womit die Teilbarkeit von $H_\lambda(x)$ durch $\mideal/\gideal_{i-1}$ und damit dieses Ideal als transformiert nachgewiesen ist, so daß die Eliminationsmethode des \S~6 anwendbar wird.

Nun zeigt aber (30), unter Berücksichtigung von (28) -- \S~4 --, daß $C^{(i)}(x)$ durch $\mideal/\gideal_{i-1}$ teilbar ist, unter $C^{(i)}(x)$ irgendeine nicht identisch verschwindende Determinante $\rho$-ten Grades aus $\Mmod^*_{i-1}$ verstanden. Da $C^{(i)}$ für $i>1$ \NFolio{22}{78}nullten Grades in $x_1$ ist, enthält also der dem Ideal $\aideal=\aideal_1$ entsprechende Modul $\mathfrak A_1$ die Polynome $C^{(i)},x_1C^{(i)},\ldots,x_1^{k_1-1}C^{(i)}$, und folglich ist $(C^{(i)})^{k_1}$ durch $\aideal_2$ teilbar; ebenso wird $(C^{(i)})^{k_1k_2}$ durch $\aideal_3$ teilbar, und schließlich $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ teilbar durch $\aideal_i$. Somit werden $\aideal_1,\ldots,\aideal_i$ \emph{vom Nullideal verschieden}, was auch für $i=1$ gilt. Sei jetzt $D^{(i)}(x)$ der größte gemeinsame Teiler aller Polynome aus $\aideal_i$, also nur dann von einem Grade $p_i>0$, wenn $\aideal_{i+1}$ gleich dem Nullideal wird. Nach der Definition von $D^{(i)}(x)$ kommt unter Berücksichtigung der Teilbarkeit von $\aideal_i$ durch $\aideal$:
\[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0;
\]
es wird also $d^{(i+1)}D^{(i)}$ ein von $x_1\ldots x_{i-1}$ freies Polynom aus $\mideal/\gideal_{i-1}$. Nun war aber $E^{(i)}(x)$ als höchster Elementarteiler von $\Mmod_{i-1}$ bzw. $\Mmod^*_{i-1}$ definiert (Satz II und \S~4) als größter gemeinsamer Teiler -- im Polynomsinn -- aller von $x_1\ldots x_{i-1}$ freien Polynome aus $\mideal/\gideal_{i-1}$. Somit wird $d^{(i+1)}D^{(i)}$, und wegen der Regularität von $E^{(i)}(x)$ in $x_i$, auch $D^{(i)}(x)$ \emph{durch} $E^{(i)}(x)$ \emph{teilbar}.

Dieselbe Überlegung läßt sich durchführen, wenn von vornherein die Transformation (12) mit (35) zusammengesetzt war, d. h. wenn die Unbestimmten $u_{\mu\nu}$ durch $w_{\mu\nu}$ ersetzt waren, was die Teilbarkeit von $H^{(i)}(z,x)$ durch das entsprechende $\bar E^{(i)}(z,x)$ ergibt. Da ebenso wie $D^{(i)}(x)$ und $H^{(i)}(z,x)$ auch $E^{(i)}(x)$ und $\bar E^{(i)}(z,x)$ und ebenso $R^{(i)}(x)$ und $\bar R^{(i)}(z,x)$ gegenseitig durch Spezialisierung auseinander hervorgehen, so müssen auch hier die Vielfachheitszahlen bei der Zerlegung in Linearfaktoren gegenseitig übereinstimmen. Berücksichtigt man noch, daß eine Potenz von $E^{(i)}(x)$ durch $R^{(i)}(x)$ teilbar ist, so kommt zusammenfassend:

\medskip
\noindent\textbf{Satz XIII.} \emph{Zerlegt man $R^{(i)}(x)$ in einem algebraischen Erweiterungskörper von $\mathsf{P}(u,x_{i+1}\ldots x_n)$ in Linearfaktoren $x_i-\bar x_i$, so läßt sich $\bar x_i$ auf eine und nur eine Art zu einem zusammengehörigen Wertsystem $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ ergänzen, das Nullstelle von $\mideal/\gideal_{i-1}$ und folglich von $\mideal$ wird. Die derart aus den Linearfaktoren von $R^{(i)}$ entspringenden, endlich vielen Nullstellen von $\mideal$ -- endlich viele nach Adjunktion von $x_{i+1}\ldots x_n$ -- werden zusammengefaßt durch die explizite Zerlegung:}
\begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation}
\emph{Diese Zerlegung bleibt wegen der Regularität von $\bar R^{(i)}(z,x)$ in $z_i$ erhalten, wenn die zu $\mathsf{P}(u)$ adjungierten $x_{i+1}\ldots x_n$ durch irgendwelche speziellen Wertsysteme $\bar x_{i+1}\ldots\bar x_n$ aus $\mathsf{P}(u)$ oder dem daraus abgeleiteten algebraisch-abgeschlossenen Körper ersetzt werden.}

Damit ist zugleich eine \emph{Trennung der Nullstellen von} $\mideal$ \emph{nach den einzelnen Faktoren der Resultantenform} durchgeführt; die Anzahl der zu $\mathsf{P}(u)$ adjungierten Unbestimmten $x$ wird auch als \emph{Dimension} des entsprechenden algebraischen Gebildes bezeichnet.

Faßt man in der Zerlegung von $\bar R^{(i)}(z,x)$ oder der entsprechenden von $R^{(i)}(x)$ \NFolio{22}{79}die in bezug auf $\mathsf{P}(u,x_{i+1}\ldots x_n)$ konjugierten Faktoren zusammen, die bei allgemeinem $\mathsf{P}$ ganz oder teilweise identisch sein können, so kommt eine Zerlegung von $R^{(i)}(x)$ in Potenzen von in bezug auf $\mathsf{P}(u,x_{i+1}\ldots x_n)$ irreduziblen Polynomen:
\[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\]
Dieser Zerlegung entspricht nach Satz X eine Darstellung $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$, derart, daß $S^{(i)}_\mu(x)^{\beta_\mu}$ gleich der Norm von $\gideal_{i-1}$ nach dem Ideal $\fraks_\mu$ wird, bzw. gleich der Norm des Moduls $\Gmod_{i-1}$ nach dem $\fraks_\mu$ ensprechenden\Sic{181} Modul. Damit ist also auch die \emph{Bedeutung der Exponenten} $\beta_\mu$ klargelegt; insbesondere wird -- unter $\gamma_\mu$ den Grad von $S^{(i)}_\mu$ verstanden -- die Multiplizität $\beta_\mu\gamma_\mu$ gleich der \emph{Anzahl der in bezug auf} $\mathsf{P}(u,x_{i+1}\ldots x_n)$ \emph{linear unabhängigen Restklassen von} $\gideal_{i-1}$ \emph{nach} $\fraks_\mu$.

Es sei noch kurz der spezielle Fall betrachtet, wo $\mathsf{P}$ von der Charakteristik Null ist. Spezialisiert man hier die $u_{\mu\nu}$ so zu Größen $\bar u_{\mu\nu}$ aus $\mathsf{P}$, daß die $n$ Determinanten $C^{(i)}(x)$ $(i=1,2,\ldots,n)$ jeweils in $x_i$ regulär bleiben\srcfn{19)}{Hentzelt nimmt von vornherein diese Spezialisierung für die $u_{\mu\nu}$ vor und muß deshalb auch zum Nachweis der Zerlegbarkeit von $H^{(i)}(z,x)$, bzw. $\bar R^{(i)}(z,x)$ in Linearfaktoren in $z$ \emph{und} $v$ viel kompliziertere Betrachtungen zu Hilfe nehmen. Die dabei auftretenden Exponenten brauchen nicht notwendig mit den obigen übereinzustimmen. (E. N.)}, so bleibt auch die Regularität von $R^{(i)}$ erhalten. Es wird $R^{(i)}$ und ebenso $R^{(i)}\Sic{182}(z,x)$ bei dieser Spezialisierung ein gemeinsamer Teiler aller $\rho$-reihigen Determinanten aus $\Mmod^*_{i-1}$, aber nicht notwendig der größte gemeinsame Teiler. Man kann aber die Spezialisierung immer so vornehmen, daß auch diese letztere Eigenschaft erhalten bleibt. Denn $\bar R^{(i)}(z,x)$ läßt sich -- wie die Existenz der Modulbasis zeigt -- auch charakterisieren als größter gemeinsamer Teiler von endlich vielen $\rho$-reihigen Determinanten aus $\Mmod^*_{i-1}$. Die Zerlegung des so spezialisierten $\bar R^{(i)}(z,x)$ ergibt sich dann einfach durch Ersetzen der $u_{\mu\nu}$ durch $\bar u_{\mu\nu}$ in (36), so daß die ganze Eliminationstheorie erhalten bleibt.

\begin{center}
(Eingegangen am 17.3.1922.)
\end{center}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}
\providecommand{\dd}{\mathrm d}
\providecommand{\D}{\Delta}
\providecommand{\Om}{\Omega}
\providecommand{\dx}{\dd x}
\providecommand{\dy}{\dd y}

\PaperStart{23}{1923}{Algebraische und Differentialinvarianten}\Example{11}\NFolio{23}{177}
\setcounter{footnote}{0}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923), S. 177--184
\end{center}

\begin{center}
{\Large\bfseries Algebraische und Differentialinvarianten.\par}
\vspace{0.45em}
Bericht nach dem Vortrag, Leipzig, 18. September 1922.\par
\vspace{1.0em}
Von \textsc{Emmy Noether} in Göttingen.
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

Wenn ich über die Entwicklung der algebraischen und Differentialinvarianten berichten soll, so möchte ich mich in beiden Gebieten auf die kritische Periode beschränken, die nach einer Bemerkung von \textsc{Hilbert} der naiven und formalen Periode folgt. Und diese kritische Periode ist für die algebraischen Invarianten charakterisiert durch den Namen \textsc{Hilbert} selbst, für die Differentialinvarianten durch den Namen \textsc{Riemann} --- oder in sachlicher Hinsicht: für die algebraischen Invarianten durch die arithmetischen Methoden der Algebra, die sich an diesen Fragestellungen im wesentlichen entwickelt haben und hier auch ihre ganze Schärfe zeigen konnten, für die Differentialinvarianten durch die Methoden der formalen Variationsrechnung. So möchte ich denn über die arithmetischen Methoden mit ihrer über den speziellen Gegenstand hinausgehenden Bedeutung berichten, während ich mich im zweiten Teil auf die Unterordnung der Differentialinvarianten unter die algebraischen beschränken kann, was gerade im Anschluß an die Methoden der Variationsrechnung geleistet wird.

\textbf{1.} Den \emph{algebraischen Invarianten} liegt bekanntlich die \emph{allgemeine lineare Gruppe} in $x_1,\ldots,x_n$ zugrunde:
\srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{oder kurz:}\qquad x=S(x'),}
\noindent wo die $s_{ik}$ Unbestimmte bedeuten, $\D=|s_{ik}|$ also von Null verschieden ist. Sind nun $f(a,x)$, $g(b,x),\ldots$ Formen in $x$, von den Dimensionen $\alpha,\beta,\ldots$, mit Unbestimmten $a,b,\ldots$ als Koeffizienten, so entsteht vermöge (1) die \emph{induzierte Transformation} der $a,b,\ldots$; denn aus
\[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots i_n}\Sic{183}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\]
ergibt sich, daß die $a',b',\ldots$ lineare homogene Funktionen der $a,b,\ldots$ werden, deren Koeffizienten von den Geraden\Sic{184} $\alpha,\beta,\ldots$ in den $s_{ik}$ sind:
\srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .}
Unter einer \emph{Invariante} versteht man nun eine Invariante gegenüber den Transformationen (1) und (2); d.\,h. eine ganze rationale Funktion der Unbestimmten $a,b,\ldots,x,y,\ldots$ --- wo \NFolio{23}{178}auch $y=S(y')$ wird ---, die sich bei Anwendung der Transformationen bis auf einen Faktor, eine Potenz der Substitutionsdeterminante, reproduziert:
\srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).}
Die Koeffizienten von $I$ können als rationale oder auch ganze rationale Zahlen vorausgesetzt werden, da jede Invariante mit Koeffizienten aus einem beliebigen Zahlkörper $P$ sich linear, mit Koeffizienten aus $P$, durch endlichviele solcher speziellen ausdrücken läßt. Ebenso bedeutet es keine Einschränkung, $I$ als einzeln homogen in jeder Reihe anzunehmen, da auch hier wieder jede Invariante sich als Summe von endlichvielen solcher speziellen zusammensetzen läßt.

Es sei bemerkt, daß durch die Forderung (3) umgekehrt wieder (1) und (2) rückbestimmt sind. Wie \textsc{Ostrowski} und \textsc{Schur} neuerdings gezeigt haben\footnote{A. \textsc{Ostrowski} und I. \textsc{Schur}, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922), und daran anschließende, noch nicht veröffentlichte Arbeiten von \textsc{Ostrowski}.}, lassen sich die induzierten Transformationen auch charakterisieren als Gesamtheit der in jeder einzelnen Reihe getrennten, linearen Transformationen, die --- von gewissen angebbaren Ausnahmen abgesehen --- eine beliebige, von den $x,y,\ldots$ freie Invariante $I$ gestattet.

Das Produkt zweier Invarianten wird wieder eine Invariante, die Summe aber dann und nur dann, wenn das Gewicht --- der Exponent $\varrho$ in (3) --- übereinstimmt. Beschränkt man sich aber auf Transformationen von der Determinante Eins, so wird auch eine beliebige Summe wieder eine Invariante und erschöpft auch alle Invarianten gegenüber der so eingeschränkten Gruppe. Man erhält also einen Integritätsbereich, und zwar einen \emph{homogenen Integritätsbereich}, d.\,h. einen Bereich, bei dem aus der Zugehörigkeit eines Polynoms die Zugehörigkeit der homogenen Bestandteile einzeln folgt --- was hier also wieder auf die einzeln homogenen Invarianten nach (3) zurückkommt.

Hier entsteht nun das fundamentale Problem, an dem sich die Invariantentheorie und die arithmetische Algebra überhaupt entwickelt hat: \emph{Ist dieser Integritätsbereich ein endlicher, d.\,h. besitzt er eine endliche Integritätsbasis $I_1,\ldots,I_k$ derart, daß jede Invariante sich ganz und rational durch $I_1,\ldots,I_k$ darstellen läßt, $I=G(I_1,\ldots,I_k)$.} Die \textsc{Hilbert}sche Lösung des Problems --- der \textsc{Gordan}sche Beweis für den binären Fall läßt wegen der unübersehbaren symbolischen Rechnungen eine Ausdehnung nicht zu, der \textsc{Mertens-Hilbert}sche wegen seiner Verwendung der Zerlegung einer binären Form in Linearformen --- beruht darauf, daß die Frage \NFolio{23}{179}der Integritätsbasis auf die der Idealbasis zurückgeführt wird. Ich möchte den Gedankengang hier kurz skizzieren, unter Betonung der arithmetischen Grundgedanken, und dann noch auf drei anschließende Fragenkreise eingehen: Wirkliche Bildung der Basis durch endlichviele Schritte, Endlichkeitsfragen bei Untergruppen, Endlichkeitsfragen unter Berücksichtigung der Ganzzahligkeit.

\textbf{2.} Ich erinnere an die \emph{Idealdefinition} bei (endlichen) algebraischen Zahlkörpern. Ein System $\ma$ von Zahlen des Körpers heißt Ideal, wenn
\PXXIIIitem{1}{$\ma$ dem Bereich $\mo$ aller ganzen Zahlen des Körpers angehört,}
\PXXIIIitem{2}{wenn neben $\alpha$ und $\beta$ auch die Differenz $\alpha-\beta$ zu $\ma$ gehört,}
\PXXIIIitem{3}{wenn neben $\alpha$ auch $\lambda\alpha$ zu $\ma$ gehört, unter $\lambda$ ein beliebiges Element aus $\mo$ verstanden.}
Und es gilt bekanntlich der Satz, daß jedes Ideal eine \emph{Idealbasis} besitzt, $\ma=(\alpha_1,\ldots,\alpha_k)$ wird; d.\,h. daß es endlichviele Elemente $\alpha_1,\ldots,\alpha_k$ aus $\ma$ gibt, derart, daß $\ma$ vermöge 2. und 3. aus $\alpha_1,\ldots,\alpha_k$ ableitbar wird; daß also $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$ alle Elemente aus $\ma$ erschöpft.\footnote{Daß sich $k$ auf zwei herabdrücken läßt, kommt für das Folgende nicht in Betracht.}

Diese Idealdefinition beruht nur darauf, daß $\mo$ einen Integritätsbereich bildet; der Idealbegriff und ebenso der Begriff der Idealbasis bleibt also wörtlich erhalten, wenn $\mo$ durch einen beliebigen Integritätsbereich ersetzt wird.

Nun zerfällt der \textsc{Hilbert}sche Endlichkeitsbeweis in die drei Sätze:
\PXXIIIitem{1}{Im Bereich aller Polynome von $n$ Unbestimmten mit Koeffizienten aus einem Rationalitätsbereich gilt der Satz von der Idealbasis für jedes Ideal --- und folglich auch für jedes beliebige System $\mS$.}
\PXXIIIitem{2}{Ein homogener Integritätsbereich $\mJ$ aus Polynomen ist dann und nur dann ein endlicher, wenn in $\mJ$ der Satz von der Idealbasis gilt.}
\PXXIIIitem{3}{Für den Invariantenbereich $\mJ$ gilt der Satz von der Idealbasis in der verschärften Fassung, daß jede in bezug auf den Bereich aller Polynome gebildete Idealbasis zugleich Idealbasis in $\mJ$ ist, daß also neben}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{stets}\qquad
 I=i_1I_1+\cdots+i_kI_k
\]
erfüllt ist, wo die $A$ Polynome der $a,b,\ldots,x,y,\ldots$, die $i$ Invarianten bedeuten.

Dabei beruht der Beweis von 1. im Prinzip auf denselben Schlüssen wie im algebraischen Zahlkörper; die Existenz der Idealbasis ergibt sich beidemal als direkte Folge eines allgemeinen Satzes über Moduln aus \NFolio{23}{180}Linearformen.\footnote{Vgl. dazu meinen vergleichenden Bericht über die arithmetische Theorie der algebraischen Funktionen. Jahresber. 28 (1920), S. 187 und Anm. 2), S. 188.} Aus 1. folgt direkt die Existenz der Idealbasis für jeden endlichen Integritätsbereich aus Polynomen; daß für homogene Bereiche auch die Umkehrung gilt, ist leicht einzusehen. Nur bei 3. werden spezielle Eigenschaften der Invarianten benutzt; und zwar ergibt sich 3. bei \textsc{Hilbert} als Folgerung eines bekannten Satzes über den $\Omega$-Prozeß, während neuerdings E. \textsc{Fischer} gezeigt hat, daß 3. sich --- unter Zugrundelegung anderer allgemeiner Sätze --- schon aus der Eigenschaft der allgemeinen linearen Gruppe entnehmen läßt, neben jeder Transformation auch die dazu kontragrediente bzw. deren konjugiert-komplexe zu enthalten.\footnote{E. \textsc{Fischer}, Über die Endlichkeit der Invarianten. Göttinger Nachrichten 1915, und Leipziger Vortrag.}

\textbf{3.} Die \emph{wirkliche Bildung der Basis} beruht auf einer weiteren arithmetischen Umformung des Endlichkeitsbegriffes durch Heranziehen der Theorie der \emph{Funktionenkörper}. Es gilt:
\PXXIIIitem{4}{Ein Integritätsbereich $\mJ$ aus Polynomen ist dann und nur dann ein endlicher, wenn in $\mJ$ ein endlicher Teilbereich $\mJ'$ enthalten ist, derart, daß $\mJ$ algebraisch ganz von $\mJ'$ abhängt; jede Integritätsbasis von $\mJ'$ wird dann durch ein Fundamentalsystem dieser algebraisch ganzen Größen zu einer Basis von $\mJ$ ergänzt.\footnote{\textsc{Hilbert} zeigt (Über die vollen Invariantensysteme, Math. Annalen 42 (1893), \S~1 und 2), daß aus der vorausgesetzten Endlichkeit diese Tatsachen folgen; daß umgekehrt aus der algebraisch-ganzen Abhängigkeit die Endlichkeit folgt, ergibt sich aus der Existenz der Rationalbasis (E. Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), \S~12).}}
Handelt es sich speziell, wie im Fall der Invarianten, um homogene Bereiche $\mJ$, für die der Satz von der Idealbasis in der schärferen Fassung 3. gilt, so ist ein solcher Bereich $\mJ'$ ableitbar aus irgendsolchen, stets existierenden endlichvielen Polynomen $I_1,\ldots,I_s$ als Integritätsbasis, aus deren Verschwinden das Verschwinden aller Polynome aus $\mJ$ folgt. Diese Tatsache gründet sich wieder auf einen allgemeinen Satz der Idealtheorie:
\PXXIIIitem{5}{Zu jedem Ideal $\ma$ aus Polynomen gehört eine ganze rationale Zahl $r$ derart, daß für jedes Ideal $\mb$, das in allen Nullstellen von $\ma$ verschwindet, $\mb^r$ durch $\ma$ teilbar wird.}

Im Fall der Invarianten läßt sich eine \emph{obere Grenze für die Gradzahlen} von $I_1,\ldots,I_s$, und somit auch für ihre Anzahl $s$ bestimmen, die allein von den Gradzahlen der zugrunde gelegten Grundformen abhängen. Und zwar werden an dieser Stelle wieder spezielle Eigenschaften der Invarianten \NFolio{23}{181}herangezogen; es handelt sich um den Satz, daß ein zahlenmäßig spezialisiertes Grundformensystem dann und nur dann eine von Null verschiedene Invariante besitzt, wenn $\D=|s_{ik}\Sic{185}$ algebraisch ganz von den transformierten Koeffizienten abhängt.

Aus dieser oberen Grenze hat K. \textsc{Hentzelt}\footnote{Ich werde die Arbeit demnächst aus dem Nachlaß herausgeben.} eine \emph{obere Grenze für die Gradzahlen der Invarianten der Integritätsbasis} bestimmt, die wieder nur von den Gradzahlen der Grundformen abhängt. Und zwar gelingt ihm das dadurch, daß er für den \emph{Exponenten} $r$ in 5. eine \emph{obere Grenze} angibt, die allein abhängt von der Anzahl und dem Höchstgrad der Polynome einer Idealbasis von $\ma$, unabhängig von den Koeffizienten dieser Polynome ist; und die sich aus den angegebenen Zahlen in endlichvielen Schritten berechnen läßt. Prinzipiell ist damit das aufgestellte Problem vollständig erledigt; allerdings ist die angegebene Schranke reichlich hoch; so kommt man etwa bei einer ternären quadratischen Form, wo die Diskriminante, also eine Invariante 3. Grades, schon die Basis aller von den $x$ freien Invarianten bildet, nach \textsc{Hilbert} und \textsc{Hentzelt} hoch in die Millionen.

\textbf{4.} In der Endlichkeitsfrage der Invarianten von \emph{Untergruppen} der allgemeinen linearen Gruppe ist man erst zu Teilresultaten vorgedrungen. Die Methode beruht fast ausschließlich darauf, nach dem von \textsc{Study} für die orthogonale Gruppe eingeschlagenen Verfahren, die Invarianten von Untergruppen auf Simultaninvarianten der allgemeinen linearen Gruppe zurückzuführen. Das haben \textsc{Weitzenböck} für Bewegungsinvarianten und affine Invarianten, \textsc{Deruyts} für Semiinvarianten und Schiebungsinvarianten durchgeführt\footnote{Für Literaturangaben vgl. den Encyklopädieartikel von \textsc{Weitzenböck} zur Invariantentheorie; III E 1.}; die Frage nach der Tragweite dieser Methode ist noch unentschieden. Die am Schlusse von 2. erwähnte \textsc{Fischer}sche Bemerkung löst ebenfalls das Endlichkeitsproblem für eine Reihe von Untergruppen; insbesondere ist damit für die orthogonale Gruppe der einfachste Beweis geliefert. Das Beispiel der Semiinvarianten zeigt aber --- worauf \textsc{Fischer} neuerdings hingewiesen hat\footnote{Leipziger Vortrag und Math. Zeitschrift.} --- daß bei Untergruppen trotz Endlichkeit die schärfere Fassung 3. für die Idealbasis nicht erfüllt zu sein braucht.

Die hier vorliegende Endlichkeitsfrage im Sinn der Körpertheorie gefaßt, führt zu der \textsc{Hilbert}schen Fragestellung der \emph{relativ-ganzen Funktionen}, d.\,h. zu der Frage, ob solche Integritätsbereiche, die aus der Gesamtheit der Polynome eines Körpers rationaler Funktionen bestehen, stets endliche seien. In dieser Richtung liegt die --- elementar beweisbare --- \NFolio{23}{182}Tatsache, daß für die Invarianten endlicher Gruppen eine ausgezeichnete Integritätsbasis direkt angebbar ist --- das System der Koeffizienten der Galoischen Resolvente.\footnote{E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916).}

\textbf{5.} Auch die Frage, ob der Endlichkeitssatz der Invarianten sich in bezug auf \emph{Ganzzahligkeit} verschärfen läßt, ist allgemein noch nicht erledigt. Zwar gilt der Satz von der Idealbasis, wie \textsc{Hilbert} gezeigt hat, auch für den Bereich aller ganzzahligen Polynome; und ebenso bleibt der Zusammenhang 2. zwischen Idealbasis und Integritätsbasis erhalten\footnote{Aus diesem Zusammenhang folgt insbesondere, daß für alle endlichen Integritätsbereiche die Zerlegungssätze der allgemeinen Idealtheorie gelten, wie ich sie Math. Ann. 83 (1921) entwickelt habe.}; aber der Beweis für die --- nicht notwendige --- verschärfte Fassung 3. versagt. Für den Fall der \emph{binären Invarianten} läßt die \emph{ganzzahlige Endlichkeit} sich beweisen\footnote{E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen. Göttinger Nachrichten 1919.}; der Beweis, der eine Ganzzahligkeitsverschärfung des binären \textsc{Mertens-Hilbert}schen Endlichkeitsbeweises darstellt, benützt aber neben dem Satz von der ganzzahligen Idealbasis auch die Zerlegung der binären Formen in Linearformen und läßt somit eine Übertragung auf mehr Unbestimmte nicht zu. Dagegen ergibt sich auf ähnlichen Grundlagen die \emph{ganzzahlige Endlichkeit} für die \emph{Invarianten endlicher Gruppen}, als Verschärfung des oben erwähnten Beweises, wobei allerdings jetzt wieder nur ein Existenzbeweis und keine wirkliche Angabe der Basis entsteht.\footnote{\S~4 der unter 11) zitierten Arbeit.} Auch hier wird wohl nur eine weitere Fortentwicklung der Theorie der Funktionenkörper und der allgemeinen Idealtheorie zum Ziele führen.

\textbf{6.} Ich gehe jetzt auf die \emph{Differentialinvarianten} und die in der Einleitung aufgeworfene Fragestellung ihrer Zurückführung auf die Theorie der algebraischen Invarianten über.\par Die zugrunde gelegte Gruppe ist hier bekanntlich vermöge $x_i=x_i(y)$ definiert als:
\srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .}
Um zu den durch (4) induzierten Transformationen überzugehen, kann man eine beliebige Funktion $f(x,d x)=g(y,d y)$ zugrunde legen; indem man die Invarianz von $\delta f,\delta^2f,\ldots$ gegenüber (4) verlangt, erhält man die Transformationen für die Ableitungen von $f$ nach $x$ und $d x$. Beschränkt man sich etwa auf in den $d x$ homogene Formen:
\[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\]
so werden die $a'$ linear in den $a$, die $\frac{\partial a'}{\partial y}$ linear in den $a$ \NFolio{23}{183}und $\frac{\partial a}{\partial x}$, \ldots:
\srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial 2a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial 2a}{\partial x^2}\right)\Sic{186},\ldots}
\noindent und es handelt sich um Invarianz gegenüber den Transformationen (4) und (5). Dabei sind alle auftretenden Größen
$
a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\
\frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots
$
als Unbestimmte zu betrachten, die Determinante der einzelnen Transformationen ist also sicher von Null verschieden. Erst bei der Anwendung der formal fertigen Theorie auf spezielle Funktionen tritt die Frage der Beschränkung auf solche Funktionen auf, daß die Transformationen in einem gewissen Gebiet eindeutig umkehrbar bleiben, und daß eine genügende Anzahl von Differentialquotienten existiert, ganz entsprechend wie im algebraischen Fall bei zahlenmäßiger Spezialisierung die Determinante $|s_{ik}|$ von Null verschieden vorausgesetzt werden muß.

Bei dieser Betrachtung aller auftretenden Argumente als Unbestimmte handelt es sich also um eine spezielle, den gewöhnlichen algebraischen Methoden nicht direkt zugängliche lineare Gruppe, bei der die Transformationen von $d x$ und $a'=A_0(a)$ mit (1) und der induzierten (2) übereinstimmen. Es entsteht die Frage, ob etwa allgemein durch \emph{Einführung neuer Argumente} sich die Transformationen (4) und (5) auf die allgemeine lineare Gruppe (1) und die dadurch \emph{induzierten Transformationen} (2) \emph{zurückführen} lassen.

Dies ist in der Tat der Fall; die höheren Differentiale $d^2x,\ d\delta x\ldots$ sind zu ersetzen durch die Lagrangeschen Ableitungen, die aus dem zu $f(x,d x)$ gehörigen Variationsproblem entspringen, und durch weitere, durch Polarenbildung daraus entstehende Verbindungen (Übertragungen nach \textsc{Weyl} und \textsc{Schouten}), die alle zu den $d x$ kogredient sind, deren Transformation also durch die allgemeine lineare Gruppe (1) gegeben ist. Die $\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$ (oder allgemeiner die Ableitungen des homogen angenommenen $f$ nach $x$ und $d x$) aber sind zu ersetzen durch die Koeffizienten gewisser aus den \glqq{}Normalformen der höheren Variationen\grqq{} durch die oben angegebene Elimination der $d^2x,\ d\delta x\ldots$ entspringenden Formen und ihrer \glqq{}kovarianten Ableitungen\grqq{}
\[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\]
und da die $[\Omega_i^{(k)}]$ Invarianten gegenüber (4) und (5) sind, die nur von den $d x$ und $\delta x$ abhängen, genügen diese Koeffizienten den algebraisch induzierten Transformationen (2).\footnote{E. Noether, Invarianten beliebiger Differentialausdrücke. Göttinger Nachrichten. 1918.} Durch diesen \emph{Reduktionssatz} \NFolio{23}{184}ist die Theorie der Differentialinvarianten der algebraischen Invariantentheorie untergeordnet.

Die Reihe der $[\Omega_i]$ bricht mit $[\Omega_\alpha]$ ab, wenn $f(x,d x)$ eine homogene Form $\alpha$-ter Dimension der $d x$ wird. Für quadratische Formen wird $[\Omega_2]$ identisch mit der \textsc{Riemann}schen Krümmungsform, und der hier angegebene Bildungsprozeß ist genau der von \textsc{Riemann} in der lateinischen Preisarbeit angegebene, den unabhängig davon im Anschluß an den \textsc{Riemann}schen Habilitationsvortrag auch \textsc{Lipschitz} entwickelt hat.\footnote{Vgl. auch meine Darstellung von \textsc{Riemann} und \textsc{Lipschitz} in Nr. 28 des zweiten Teils des unter 7) erwähnten Encyklopädieartikels von \textsc{Weitzenböck}.} Der Beweis des Reduktionssatzes, den \textsc{Christoffel} und \textsc{Ricci} für quadratische Differentialformen rechnerisch geführt hatten, beruht auf der Einführung der \glqq{}\textsc{Riemann}schen Normalkoordinaten\grqq{}, welche die von einem Punkt ausgehenden Extremalen in Gerade transformieren; da dadurch einer beliebigen Transformation der $x$ eine lineare Transformation der Normalkoordinaten entspricht, bedingen diese den Übergang zu der allgemeinen linearen Gruppe.

Es entsteht die Frage, ob auch ein solcher Reduktionssatz besteht, wenn nach dem Vorgang von \textsc{Weyl} und \textsc{Schouten} zur Definition der Gruppe kein Variationsproblem, sondern nur eine \emph{Übertragung} zugrunde gelegt wird; d.\,h. wenn entsprechend den Lagrangeschen Ableitungen Ausdrücke $\psi_i(d\delta x,d x,\delta x)$ aufgestellt werden, durch welche die Elimination der höheren Differentiale erreicht wird, wobei in Analogie mit den quadratischen Differentialformen die an sich unnötige Beschränkung zugefügt wird, daß die $\psi_i$ linear in den $d x$ sein sollen (bei beliebigem homogenen $f(x,d x)$ werden die polarisierten Lagrangeschen Ableitungen nur homogen erster Ordnung in $d x$). Durch die Forderung der Kogredienz der $\psi$ zu den $d x$ wird die Transformation ihrer Koeffizienten induziert und damit in Analogie zu (5) die Gruppe festgelegt. Für Invarianten der niedrigsten Ordnungen hat \textsc{Weitzenböck} im \textsc{Weyl}schen Fall den Reduktionssatz rechnerisch bestätigt; ein allgemeiner Ansatz fehlt noch.\footnote{Vgl. hierzu: \textsc{Weyl}, Raum, Zeit, Materie; \textsc{Schouten}, Math. Zeitschr. 13 (1922); \textsc{Weitzenböck}, Sitzungsber. d. Wiener Akademie, 1920 u. 1921.}

\begin{center}
(Eingegangen am 26. 10. 22.)
\end{center}
\endgroup

\PaperStart{24}{1923}{Eliminationstheorie und allgemeine Idealtheorie}\NFolio{24}{229}
\setcounter{footnote}{0}

\relax
\begin{center}
Math. Ann. 90 (1923), S. 229--261\\[0.9em]
{\Large\bfseries Eliminationstheorie und allgemeine Idealtheorie.}\\[1.0em]
Von\\[0.45em]
Emmy Noether in Göttingen\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

Es handelt sich im folgenden um eine Einordnung der Eliminationstheorie -- in der arithmetischen Fassung, die ich der Hentzeltschen Darstellung gegeben habe\footnote{Hentzelt, Kurt: Zur Theorie der Polynomideale und Resultanten. Bearbeitet von E. Noether. Math. Ann. 88 (1922), S. 53--79; zitiert H.-N.} und die sich als eine Idealtheorie im Polynombereich bezeichnen läßt -- in die allgemeine Idealtheorie\footnote{Noether, E.: Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), S. 24--66; zitiert Idealtheorie.}, zugleich um eine Neubegründung der auf die Nullstellen bezüglichen Teile. Die Grundbegriffe beider Theorien sind in \S~1 kurz zusammengestellt, ebenso die der Körpertheorie\footnote{Steinitz, E.: Algebraische Theorie der Körper, J. f. M. 137 (1910), S. 167--309; zitiert Steinitz.}, so daß ich mich hier darauf beziehen kann.

Einordnung und Neubegründung gruppieren sich um vier Fragestellungen: Arithmetische Fassung des Dimensionsbegriffes; Theorie der Nullstellen; Zusammenhang der Zerlegungssätze für Normen und Elementarteiler mit denen der allgemeinen Idealtheorie; Charakterisierung der Primideale und \protect\Example{81}Primärideale durch Norm und Elementarteilerform.

Die arithmetische Fassung des \emph{Dimensionsbegriffes} (\S~4) geschieht durch Ketten von Primidealen, das arithmetische Äquivalent dafür, daß es auf Flächen Kurven, auf Kurven Punkte gibt. Diese arithmetische Fassung, die mit der Parameterdefinition der Eliminationstheorie als identisch nachgewiesen wird, läßt sich mit leichter Modifikation auf beliebige Ringbereiche übertragen und gibt dort zusammen mit der Übertragung gewisser Teile der übrigen Fragestellungen eine genaue Einsicht in den Aufbau der Ideale, wie ich an anderer Stelle zeigen werde.

Die Frage der \emph{Nullstellen} wird bei H.-N. wie üblich für das gegebene Ideal direkt in Angriff genommen, und zwar durch Zurückgehen auf sukzessive \NFolio{24}{230}Elimination, wobei der Charakter des Verifizierens nicht ganz vermieden wird. Im Gegensatz dazu steht der für Polynome einer Veränderlichen stets begangene Weg; man stellt das gegebene Polynom als Produkt von Potenzen von Primfunktionen (Primärfunktionen) dar und konstruiert für jede einzelne Primfunktion den Nullstellenkörper als einen dem Restklassenkörper isomorphen Körper. Der Grad der Primfunktion gibt den Grad dieses Körpers; der Grad der Primärfunktion aber, deren Nullstellen mit denen der Primfunktion übereinstimmen, gibt den Grad des Ringes der Restklassen nach dieser Primärfunktion. Geht man bei jeder Primfunktion zum Galoisschen Körper über, so kommt die Zerlegung in Linearfaktoren; und damit ist für das ursprünglich gegebene Polynom die Frage der Nullstellen, Zerlegung in Linearfaktoren und Multiplizität erledigt. Ganz entsprechend wird hier (\S~3) das System der Restklassen nach einem Primideal durch Quotientenbildung zum Restklassenkörper erweitert und ein dazu isomorpher Nullstellenkörper konstruiert. Dieser Nullstellenkörper enthält einen durch Adjunktion von Unbestimmten -- etwa $x_{i+1},\ldots,x_n$ -- erzeugten Teilkörper; der Grad der Norm gibt den Grad in bezug auf diesen Teilkörper; zugleich ergibt sich durch Übergang zum Galoisschen Körper die Zerlegung der Elementarteilerform und damit der Norm in Linearfaktoren. Für das zugehörige Primärideal aber sind die Nullstellen die gleichen; die Zerlegung ist ebenfalls mitgegeben, da die Norm eine Potenz der Elementarteilerform des Primideals wird (\S~2); der Grad der Norm gibt den Grad des Ringes der Restklassen nach dem Primärideal in bezug auf den aus den Unbestimmten abgeleiteten Teilkörper.

Damit ist aber die Frage der Nullstellen eines beliebigen Ideals zurückgeführt auf den \emph{Zusammenhang der Zerlegungssätze für Normen und Elementarteiler mit denen der allgemeinen Idealtheorie} (\S~5). Der Tatsache, daß die Nullstellen des Ideals sich aus denen seiner einzelnen zugehörigen Primideale zusammensetzen, entspricht die Zerlegung der Norm in größte primäre Faktoren, die gleich Potenzen der Elementarteilerform der einzelnen zugehörigen Primideale werden\footnote{Dieses Parallelgehen der Eliminationstheorie mit der allgemeinen Idealtheorie ist bei der Kroneckerschen Eliminationstheorie nicht erfüllt; vgl. dazu H.-N., Anm. 4).}; damit ist die Zerlegung in Linearfaktoren für die Norm allgemein geleistet. Die Multiplizität aber findet bei H.-N. ihre Deutung vermöge der Grundideale und ihrer Komponenten; es wird der Grad eines größten primären Faktors der Norm gleich der Anzahl linear unabhängiger Restklassen -- bei Adjunktion von $x_{i+1},\ldots,x_n$ -- des Grundideals $(i-1)$-ter Stufe nach einer Komponente des Grundideals $i$-ter Stufe. Nun wird das Grundideal $(i-1)$-ter Stufe als \NFolio{24}{231}identisch nachgewiesen mit der isolierten Komponente der Zerlegung, die eindeutig definiert ist durch alle Primideale von höherer als der $(n-i)$-ten Dimension; eine Komponente des Grundideals $i$-ter Stufe aber als identisch mit der isolierten Komponente der Zerlegung, die definiert ist durch das dem Faktor der Norm entsprechende Primideal und alle Primideale höherer Dimension. Und der Grad des entsprechenden Faktors der Norm wird -- bei Adjunktion von $x_{i+1},\ldots,x_n$ -- gleich dem Grad desjenigen Teilringes der Restklassen dieser Komponente, der nur aus Klassen des Grundideals $(i-1)$-ter Stufe besteht.

Die \emph{Charakterisierung der Primideale und eigentlichen Primärideale} (\S~6) ergibt sich als direkte Folgerung der Betrachtung der Restklassenkörper. Ist der ursprüngliche Koeffizientenbereich ein vollkommener Körper, so entsprechen den Primidealen als Norm und Elementarteilerform Primfunktionen, den eigentlichen Primäridealen eigentliche Primärfunktionen, und umgekehrt. Bei unvollkommenem Körper als Koeffizientenbereich lassen sich nur Bedingungen angeben, die entweder notwendig oder hinreichend sind; es kann, wie an Beispielen gezeigt wird, die Norm eines Primideals eigentlich primär werden, die Elementarteilerform eines eigentlichen Primärideals eine Primfunktion. Genauer wird hier bei Charakteristik $p$ die Norm eines Primideals die $p^g$-te Potenz ($g\geqq0$) seiner Elementarteilerform; während bei eigentlichen Primäridealen, deren Elementarteilerform eine Primfunktion ist, die Norm eine beliebige Potenz werden kann, wie wieder Beispiele zeigen. Es werden schließlich noch \emph{absolute Primideale} betrachtet (\S~7), d. h. solche, die Primideale bleiben bei Erweiterung des Koeffizientenbereiches zu einem algebraisch abgeschlossenen Körper. Bei absoluten Primidealen mit Koeffizienten aus einem (endlichen) algebraischen Zahlkörper führt die Charakterisierung zur Übertragung eines zuerst von A. Ostrowski für absolute Primfunktionen aufgestellten Satzes: Es bleibt die Eigenschaft, Primideal zu sein, erhalten modulo jedes Primideals des Zahlkörpers, höchstens mit endlich vielen Ausnahmen.

Es sei noch auf die Analogie der letzten Fragestellung mit der Idealtheorie in algebraischen Zahlkörpern hingewiesen. Als Elementarteilerform eines solchen Ideals ist die kleinste durch das Ideal teilbare ganze rationale Zahl aufzufassen (Anm.~$^{10)}$), die also für ein Primideal stets Primzahl wird, während umgekehrt ein Ideal Primideal wird, sobald seine Norm Primzahl ist; auch die Beweise laufen ganz parallel. Die oben angeführten Beispiele zeigen also, daß bei unvollkommenem Körper das Analogon zu Primidealen höheren Grades und zu Verzweigungsidealen auftritt, während es bei vollkommenem Körper nur Primideale ersten Grades und keine Verzweigungsideale gibt.

\subsection*{\S~1. Grundbegriffe der Eliminationstheorie, allgemeinen Idealtheorie und Körpertheorie.}

1. \srcspaced{Der Bereich.} Es bezeichne $\bar{\mathfrak{J}}$ \NFolio{24}{232}den Integritätsbereich aller Polynome in $y_1,\ldots,y_n$ mit Koeffizienten aus einem abstrakt definierten Körper $\mathsf{P}$. Die $y$ seien einer Transformation mit Unbestimmten $u_{\mu\nu}$ als Koeffizienten unterworfen\footnote{Die Transformation ist im Hinblick auf \S~3 usw. etwas allgemeiner als bei H.-N., wodurch alle dortigen Resultate um so mehr erhalten bleiben.}:
\srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n}
\noindent mit der Umkehrung
\srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,}
\noindent und die $u_{\mu\nu}$ oder -- was wegen der gegenseitig rationalen Ausdrückbarkeit damit gleichbedeutend ist -- die $t_{\mu\nu}$ zu $\mathsf{P}$ adjungiert, so daß der Koeffizientenbereich $\mathsf{P}(u)=\mathsf{P}(t)$ entsteht; $\mathfrak{J}$ bezeichne den Integritätsbereich aller Polynome in $x_1,\ldots,x_n$ mit Koeffizienten aus $\mathsf{P}(u)$. Die Bereiche $\mathfrak{J}$ und $\bar{\mathfrak{J}}$ liegen der Eliminationstheorie zugrunde; es werden Ideale $\fraka,\frakb,\ldots$ in $\mathfrak{J}$ und $\bar{\fraka},\bar{\frakb},\ldots$ in $\bar{\mathfrak{J}}$ betrachtet. Ein Ideal in einem beliebigen Ring ist dabei wie üblich dadurch definiert, daß es neben $\alpha$ und $\beta$ auch $\alpha-\beta$ enthält, neben $\alpha$ auch $\lambda\alpha$, unter $\lambda$ ein beliebiges Ringelement verstanden; $\frako$ bedeute stets das aus allen Elementen bestehende Einheitsideal.

2. \srcspaced{Transformierte Ideale.} Ein Ideal $\frakm$ in $\mathfrak{J}$ heißt transformiert, wenn es aus einem Ideal $\barfrakm$ in $\bar{\mathfrak{J}}$ vermöge (1) bei Adjunktion der $u_{\mu\nu}$ oder $t_{\mu\nu}$ entsteht. $\frakm$ besteht also, wenn $\bar f(y)$ oder $\bar g(y)$ alle Polynome aus $\barfrakm$ durchlaufen, aus allen linearen Verbindungen
\[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\]
oder auch
\[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\]
hierin sind insbesondere alle $f_\lambda(x)=\bar f_\lambda(y)$ enthalten, oder, was auf dasselbe hinauskommt, alle $g_\lambda(x)=\bar g_\lambda(y)$. Da $f(x)$ bzw. $g(x)$ nur bis auf Größen aus $\mathsf{P}(u)=\mathsf{P}(t)$ festgelegt sind, dürfen die $U_\lambda,T_\lambda$ ohne Beschränkung der Allgemeinheit als Potenzprodukte der $u$ bzw. $t$ angenommen werden. $f(x),g(x)$ gehen wieder in Polynome aus $\frakm$ über, wenn $U,T$ durch irgendwelche anderen Potenzprodukte ersetzt werden, also insbesondere durch Vertauschen der Spalten von (1) bzw. der Zeilen von (1'); somit enthält $\frakm$ neben irgendeinem Polynom auch alle durch Vertauschung der $x$ daraus entstehenden, sofern nur in den von $u$ bzw. $t$ abhängenden \NFolio{24}{233}Koeffizienten die entsprechenden Vertauschungen vorgenommen werden. Alle im folgenden auftretenden Ideale sollen -- wenn nicht ausdrücklich das Gegenteil bemerkt ist -- als transformiert angenommen werden. Nichttransformierte Ideale gehen durch Zusammensetzen von (1) mit $x_i=v_{i1}z_1+\cdots+v_{in}z_n$ in transformierte im Polynombereich der $z$ mit Koeffizienten aus $\mathsf{P}(u,v)$ über, während dieses Zusammensetzen bei transformierten Idealen nur auf ein Ersetzen der $u_{\mu\nu}$ durch bilineare Verbindungen der $u,v$ herauskommt.

3. \srcspaced{Bezeichnung.} Unter $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$ seien durchweg Polynome in $\mathfrak{J}$ verstanden, die von $x_1,\ldots,x_{i-1}$ frei sind.

4. \srcspaced{Grundideale.} Jedem Ideal $\frakm$ sind $n$ Grundideale $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$ zugeordnet durch die Festsetzung: Das Grundideal $(i-1)$-ter Stufe $\frakg_{i-1}$ enthält alle und nur die Polynome $G(x)$, für die es ein -- im allgemeinen mit $G(x)$ sich änderndes -- Polynom $b^{(i)}\ne 0$ gibt, derart, daß $b^{(i)}G(x)\equiv0(\frakm)$ wird. Aus der Existenz der Idealbasis folgt daraus auch die Existenz mindestens eines für alle $G(x)$ festen $B^{(i)}$, so daß also
{\let\veqno\leqno\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 \tag{2}
\end{equation}}
wird. Die Grundideale transformierter Ideale werden selbst transformierte Ideale (H.-N. Satz VI). Das Grundideal $i$-ter Stufe $\frakg_i$ ist auch definiert als das Ideal, in das $\frakm$ bei Adjunktion von $x_{i+1},\ldots,x_n$ zu $\mathsf{P}(u)$ übergeht, wenn man sich -- was dann keine Beschränkung der Allgemeinheit bedeutet -- auf in $x_{i+1},\ldots,x_n$ ganze Polynome beschränkt; $\frakg_0$ wird stets gleich dem Einheitsideal $\frako$.

5. \srcspaced{Moduldarstellung der Ideale, Elementarteiler und Einzelnormen.} Faßt man jedes Polynom $f(x)$ auf als Linearform in den Potenzprodukten $\xi$ von $x_1,\ldots,x_{i-1}$, mit Polynomen $a^{(i)}$ als Koeffizienten, so geht das Ideal $\frakm$ über in einen Modul $\frakM_{i-1}$ aus Linearformen in bezug auf den Bereich der $a^{(i)}$; d. h. $\frakM_{i-1}$ enthält neben irgend zwei Linearformen auch ihre Differenz, neben einer Linearform $l(\xi)$ auch $a^{(i)}l(\xi)$ bei beliebigem $a^{(i)}$. Als Grundmodul eines solchen Moduls $\frakM$ wird die Gesamtheit der Linearformen $g(\xi)$ bezeichnet, für die $b^{(i)}g(\xi)\equiv0(\frakM)$, $b^{(i)}\ne0$ wird; das Grundideal $\frakg_{i-1}$ geht also bei der Moduldarstellung in den Grundmodul $\frakG_{i-1}$ von $\frakM_{i-1}$ über. $\frakM_{i-1}$ und $\frakG_{i-1}$ hängen von unendlich vielen Unbestimmten $\xi$ ab, derart, daß in jeder einzelnen Linearform nur endlich viele dieser Unbestimmten auftreten. $\frakM_{i-1}$ hat die charakteristische Eigenschaft, bei Adjunktion von $x_{i+1},\ldots,x_n$ zu $\mathsf{P}(u)$ nur \emph{endlich viele von der Einheit verschiedene Elementarteiler} zu besitzen; d. h. $\frakG_{i-1}$ und $\frakM_{i-1}$ lassen bei dieser Adjunktion eine Basisdarstellung zu -- unter $\zeta$ neue Unbestimmte verstanden, die mit den $\xi$ durch umkehrbar lineare, in $x_i$ ganze Transformation zusammenhängen, derart, daß in $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$ \NFolio{24}{234}nur jeweils endlich viele dieser Unbestimmten auftreten --
{\csname tagsleft@true\endcsname\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}}
wo jedes $E_\mu^{(i)}$ im vorangehenden aufgeht (H.-N. (24) und (28)).

Der \emph{höchste Elementarteiler} $E^{(i)}$ ist auch definiert als größter gemeinsamer Teiler -- im Polynomsinn -- aller in (2) auftretenden $B^{(i)}$; er kann als ganz und primitiv in $x_{i+1},\ldots,x_n$ angenommen werden und wird dann regulär in $x_i$, d. h. $E^{(i)}$ enthält den Term $x_i^\lambda$ mit von Null verschiedenem Koeffizienten, wenn es vom Grade $\lambda$ in den $x$ ist.

Das Produkt $R^{(i)}$ aller in (3) auftretenden Elementarteiler wird als Norm von $\frakG_{i-1}$ nach $\frakM_{i-1}$ oder auch als \emph{Einzelnorm} des Ideals $\frakm$ bezeichnet; in Zeichen und unter Berücksichtigung, daß $\frakm$ bei der Adjunktion von $x_{i+1},\ldots,x_n$ in $\frakg_i$ übergeht:
\begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*}
Wie (3) zeigt, wird $R^{(i)}$ bei Adjunktion von $x_{i+1},\ldots,x_n$ gleich der Determinante der Übergangssubstitution von $\frakG_{i-1}$ nach $\frakM_{i-1}$, und der Grad von $R^{(i)}$ gibt die Anzahl der in bezug auf $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ linear unabhängigen Restklassen von $\frakG_{i-1}$ nach $\frakM_{i-1}$, also von $\frakg_{i-1}$ nach $\frakg_i$ an; $R^{(i)}$ kann als ganz und primitiv in $x_{i+1},\ldots,x_n$ angenommen werden und wird dann regulär in $x_i$. $R^{(i)}$ läßt sich berechnen als größter gemeinsamer Teiler -- im Polynomsinn -- aller $\varrho$-reihigen Determinanten irgendeines stets existierenden Moduls $\frakM^*_{i-1}$ vom Range $\varrho$ von der Eigenschaft, daß das Restklassensystem $\frakG^*_{i-1}\mid\frakM^*_{i-1}$ isomorph wird zu $\frakG_{i-1}\mid\frakM_{i-1}$, unter $\frakG^*_{i-1}$ den Grundmodul von $\frakM^*_{i-1}$ verstanden (H.-N. Satz VII und \S~5).

6. \srcspaced{Elementarteilerform und Norm (Resultantenform) der Ideale.} Das Produkt $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$ aller höchsten Elementarteiler wird als \emph{Elementarteilerform}, das Produkt $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$ aller Einzelnormen als \emph{Norm} (Resultantenform)\footnote{Bei H.-N. wird nur die Bezeichnung Resultantenform gebraucht; die Bezeichnung Norm entspricht den arithmetischen Eigenschaften.} von $\frakm$ bezeichnet. Elementarteilerform und Norm werden durch das Ideal teilbar; die Norm wird durch die Elementarteilerform, eine Potenz der letzteren durch die Norm teilbar. Allgemeiner gilt noch:
{\csname tagsleft@true\endcsname\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm)\quad\text{und folglich}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i);
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{(H.-N. Satz VIII),} \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}}
und weiter: Ist $\frakm$ teilbar durch $\frakn$, und stimmen die Normen $R_\frakm$ und $R_\frakn$ überein, so \emph{stimmen auch die Ideale $\frakm$ und $\frakn$ überein} (H.-N. Satz IX). Beachtet man, daß für einen Teiler von $\frakm$ aus dem Übereinstimmen von $R^{(1)},R^{(2)},\ldots$ das Übereinstimmen der Grundideale $\frakg_1,\frakg_2,\ldots$ folgt und daß \NFolio{24}{235}stets $\frakg_0=\frako$ ist, so kommt ganz entsprechend: Ist $\frakn$ ein \emph{echter Teiler} von $\frakm$, so wird die erste Einzelnorm von $\frakn$, die von der entsprechenden von $\frakm$ verschieden ist, ein \emph{echter Teiler}\footnote{Dagegen können spätere Faktoren von $R_\frakn$ Vielfache der entsprechenden Faktoren von $R_\frakm$ werden; z. B. immer, wenn $\frakm$ Primideal ist und $\frakn$ nicht das Einheitsideal.}. \emph{Enthält $\frakm$ ein Polynom $G^{(i)}\ne0$}, so werden nach Definition $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$ gleich dem \emph{Einheitsideal}; und somit werden $R^{(1)},\ldots,R^{(i-1)}$ nach der in 5. angegebenen Eigenschaft der Einzelnormen, die Anzahl linear unabhängiger Restklassen zu bestimmen, gleich der \emph{Einheit}; folglich werden auch $E^{(1)},\ldots,E^{(i-1)}$ gleich der \emph{Einheit}.

7. \srcspaced{Zerlegung der Einzelnormen und Elementarteiler; Komponenten der Grundideale.} Unter einer Primfunktion wird ein in bezug auf $\mathsf{P}(u)$ irreduzibles Polynom verstanden, unter Primärfunktion die Potenz einer Primfunktion; eine eigentliche Primärfunktion ist eine solche, die nicht zugleich Primfunktion ist, wo es sich also um höhere als erste Potenz handelt. Eine Zerlegung eines Polynoms in größte primäre Faktoren ist eine solche, wo jeder Faktor Primärfunktion ist, das Produkt irgend zweier Faktoren aber nicht mehr primär\footnote{Die Definition von Primfunktion und Primärfunktion ließe sich auch in genauer Analogie mit 11. fassen, indem man nur das Wort Ideal durch Polynom ersetzt. Die größten primären Faktoren sind das Analogon zu den größten primären Komponenten der Zerlegung in 12.}. Der Zerlegung der Einzelnorm $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$ in größte primäre Faktoren $Q_\lambda^{(i)}$ entspricht eine Darstellung von $\frakg_i$ als kleinstes gemeinsames Vielfaches
$
\frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha]
$,
derart, daß $Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$ wird; $\frakr_\lambda$ besitzt dabei $\frakg_{i-1}$ als Grundideal $(i-1)$-ter Stufe, und stimmt mit seinem Grundideal $i$-ter Stufe überein; die $\frakr_\lambda$ werden als die \emph{Komponenten der Grundideale} bezeichnet. Der höchste Elementarteiler von $\frakr_\lambda$ wird gleich dem größten gemeinsamen Teiler -- im Polynomsinn -- von $Q_\lambda^{(i)}$ und $E^{(i)}$, also gleich einem größten primären Faktor von $E^{(i)}$. Die $\frakr_\lambda$ sind eindeutig bestimmt durch ihr oben angegebenes Verhalten in bezug auf die Grundideale und durch die Forderung, daß entweder Einzelnorm oder höchster Elementarteiler ein größter primärer Faktor von $R^{(i)}$ bzw. $E^{(i)}$ werden soll (H.-N. Satz X).

8. \srcspaced{Dimensionsbegriff.} Dem Ideal $\frakm$ wird die Höchstdimension $n-i$ zugeschrieben, wenn $R^{(i)}$ die erste von der Einheit verschiedene Einzelnorm ist -- oder was nach 6. damit gleichbedeutend ist, wenn $\frakg_i$ das erste vom Einheitsideal verschiedene Grundideal ist; dem Einheitsideal $\frako$ wird die Dimension $-1$ zugeschrieben. Ist nur \emph{eine} von der Einheit verschiedene Einzelnorm $R^{(i)}$ \NFolio{24}{236}vorhanden, wird also $\frakg_i=\frakg_{i+1}=\cdots=\frakm$, so wird die Höchstdimension auch als Dimension von $\frakm$ bezeichnet. Enthält $\frakm$ ein Polynom $G^{(i)}\ne0$, so ist es höchstens von der Höchstdimension $n-i$, wie die Bemerkung am Schluß von 6. zeigt. Ist $\frakm$ von der Höchstdimension $n-i$, $\frakn$ ein Teiler\Sic{187} $\frakm$, so ist $\frakn$ also höchstens von der Höchstdimension $n-i$.

9. \srcspaced{Norm (Resultantenform) und Nullstellen.} Unter Nullstellen eines Ideals $\frakm$ werden alle einem geeigneten algebraischen Erweiterungskörper von $\mathsf{P}(u;x_{i-1},\ldots,x_n)\Sic{188}$ angehörigen Wertsysteme von $x_1,\ldots,x_i$ verstanden ($i=1,2,\ldots,n$), für welche -- unter Adjunktion von $x_{i+1},\ldots,x_n$ zum Koeffizientenbereich -- alle Polynome aus $\frakm$ verschwinden. Jedem Faktor $R^{(i)}$ der Norm (Resultantenform) entsprechen bei dieser Adjunktion so viele Nullstellen von $\frakm$, wie der Grad von $R^{(i)}$ angibt; und es läßt $R^{(i)}$, geschrieben in bilinearen Verbindungen $w_{\mu\nu}$ der $u_{\mu\nu}$ und weiterer Unbestimmten $v$, die explizite Zerlegung zu:
\begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots-v_{i-1}\bar{x}_{i-1,\nu}-v_i\bar{x}_{i,\nu})\Sic{189}\}^{\lambda_\nu}, \notag
\end{equation}
wo $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$ ein System zusammengehöriger Nullstellen bedeutet (H.-N. Satz XIII; eine neue Begründung wird in \S~3 gegeben werden). Unter den Nullstellen eines Ideals von der Höchstdimension $n-i$ gibt es also solche, die von $(n-i)$ Parametern abhängen, aber keine, die von mehr Parametern abhängen; damit ist aber die Übereinstimmung des unter 8. gegebenen Dimensionsbegriffs mit der gewöhnlich üblichen Fassung gezeigt.

10. \srcspaced{Der Ringbereich der allgemeinen Idealtheorie.} Der zugrunde gelegte Bereich sei ein kommutativer Ring, in dem der \emph{Satz von der endlichen Kette} gilt: Jede Kette von Idealen $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$, wo jedes $\fraka_\lambda$ ein echter Teiler -- Teiler im Idealsinn -- des unmittelbar vorangehenden ist, bricht im Endlichen ab. Diese Forderung ist äquivalent mit der anderen, daß jedes Ideal eine Idealbasis besitzt (Idealtheorie, Satz I), ist also insbesondere für den Polynombereich erfüllt. In den folgenden Nummern 11., 12., 13. wird dieser allgemeine Ringbereich zugrunde gelegt.

11. \srcspaced{Primideale und Primärideale.} Ein Ideal $\frakp$ heißt Primideal, wenn aus der Teilbarkeit eines Produktes durch $\frakp$ die Teilbarkeit mindestens eines Faktors folgt; $\frakq$ heißt Primärideal -- oder primär --, wenn aus der Teilbarkeit eines Produktes durch $\frakq$ die Teilbarkeit eines Faktors oder einer Potenz jedes Faktors folgt. In Zeichen:
\[
 \hbox{aus }\quad \fraka\not\equiv0(\frakp),\quad \frakb\not\equiv0(\frakp)\quad\hbox{folgt}\quad \fraka\frakb\not\equiv0(\frakp);
\]
\[
 \hbox{aus }\quad \fraka\not\equiv0(\frakq),\quad \frakb^\varkappa\not\equiv0(\frakq)\ \hbox{für jede Potenz }\varkappa\quad\hbox{folgt}\quad \fraka\frakb\not\equiv0(\frakq).
\]
Zu jedem Primärideal $\frakq$ gibt es ein und nur ein zugehöriges Primideal $\frakp$, das Teiler von $\frakq$ ist und von dem eine Potenz durch $\frakq$ teilbar wird, $\frakq\equiv0(\frakp)$; $\frakp^\rho\equiv0(\frakq)$; dabei besteht $\frakp$ aus allen Ringelementen, von denen eine Potenz durch $\frakq$ teilbar wird. Wie die Definition zeigt, ist jedes Primideal zugleich Primärideal; unter eigentlichen Primäridealen werden solche verstanden, die nicht zugleich Primideal sind, für die also $\rho>1$ wird.

12. \srcspaced{Der Zerlegungssatz.} \NFolio{24}{237}Eine Darstellung $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$ eines Ideals als kleinstes gemeinsames Vielfaches heißt eine kürzeste, wenn kein $\frakq$ im kleinsten gemeinsamen Vielfachen der übrigen -- in seinem Komplement -- aufgeht; sie heißt eine solche durch größte primäre Komponenten, wenn jedes $\frakq$ primär ist, aber das kleinste gemeinsame Vielfache irgend zweier $\frakq$ nichtprimär ist. Jedes Ideal läßt eine kürzeste Darstellung durch \emph{endlich viele größte primäre Komponenten} zu; bei zwei verschiedenen solchen Darstellungen \emph{stimmen die Anzahl der Komponenten} und die \emph{zugehörigen Primideale}, die alle voneinander \emph{verschieden} sind, \emph{überein}. Die derart eindeutig bestimmten Primideale sollen als die Primideale oder zugehörigen Primideale des Ideals bezeichnet werden (Idealtheorie, Satz IX).

13. \srcspaced{Isolierte Komponenten der Zerlegung.} Ein Ideal $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$ wird isolierte Komponente der Zerlegung von $\fraka$ genannt, wenn die $\frakq_{i_\lambda}$ in mindestens einer kürzesten Darstellung von $\fraka$ durch größte primäre Komponenten auftreten und die Bedingung erfüllen, daß keines ihrer zugehörigen Primideale in einem der übrigen Primideale von $\fraka$ aufgeht. Die \emph{isolierten Komponenten} der Zerlegung sind \emph{eindeutig durch ihre Primideale bestimmt}; insbesondere sind also die isolierten größten primären Komponenten eindeutig bestimmt (Idealtheorie, Satz XIII).

14. \srcspaced{Charakteristik, vollkommene und unvollkommene Körper, Erweiterung erster Art.} Ein Körper $\Omega$ heißt von der Charakteristik Null, wenn der in $\Omega$ enthaltene, aus der Einheit abgeleitete Primkörper vom Typus des Körpers der rationalen Zahlen ist; von der Charakteristik $p$, wenn dieser Primkörper vom Typus des Restklassensystems nach einer Primzahl $p$ ist. Ein Körper $\Omega$ heißt vollkommen, wenn jede Primfunktion mit Koeffizienten aus $\Omega$ in einem geeigneten Erweiterungskörper in getrennte Linearfaktoren zerfällt, im entgegengesetzten Falle unvollkommen. Jeder Körper von der Charakteristik Null ist vollkommen; ein Körper von der Charakteristik $p$ aber dann und nur dann, wenn er neben jedem Element auch dessen $p$-te Wurzel enthält. Eine Primfunktion in einem unvollkommenen Körper ist eine ganze Funktion $r$-ten Grades von $x^{p^f}$, und zerfällt in einem geeigneten Erweiterungskörper in $p^f$-te Potenzen von $r$ verschiedenen Linearfaktoren; $f$ wird als Exponent bezeichnet. Eine Primfunktion heißt von erster Art, wenn sie in einem geeigneten Erweiterungskörper in \NFolio{24}{238}getrennte Linearfaktoren zerfällt, der Exponent $f$ Null wird; eine Erweiterung heißt erster Art, wenn jedes Element erster Art, d. h. Nullstelle einer Primfunktion erster Art wird. Jede Erweiterung, die durch Adjunktion eines Elementes erster Art entsteht, ist erster Art; bei vollkommenen Körpern gibt es nur Erweiterungen erster Art (Steinitz, \S~11 und \S~13).

15. \srcspaced{Reduzierter Grad und Exponent einer endlichen Erweiterung.} Ist $\mathfrak{L}$ eine endliche Erweiterung eines unvollkommenen Körpers $\Omega$, so ist in $\mathfrak{L}$ ein Teilkörper $\mathfrak{L}_0$ vom Grade $r$ enthalten, der erster Art in bezug auf $\Omega$ wird und der aus allen und nur den Elementen erster Art aus $\mathfrak{L}$ besteht. Die $p^f$-te Potenz jedes Elementes aus $\mathfrak{L}$ gehört zu $\mathfrak{L}_0$, und es gibt Elemente in $\mathfrak{L}$, die genau vom Grade $rp^f$ sind. $r$ wird als reduzierter Grad, $f$ als Exponent der endlichen Erweiterung bezeichnet (Steinitz, \S~14, 1 und \S~14, 5).

\subsection*{\S~2. Elementarteilerform und Norm der Primideale und Primärideale. Teiler der Primideale.}

Es handelt sich von jetzt an durchweg um den in \S~1, 1. definierten Polynombereich. Vorerst ist zu zeigen, daß man sich auch bei Primidealen und Primäridealen auf transformierte Ideale beschränken kann, nach

\srcspaced{Hilfssatz I.} \emph{Das transformierte Ideal $\frakp$ eines Primideals $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ wird Primideal, das transformierte $\frakq$ eines Primärideals $\bar{\frakq}$ in $\bar{\mathfrak{J}}$ wird Primärideal. \textup{M. a. W.} die Eigenschaft, Primideal oder Primärideal zu sein, bleibt bei Adjunktion der $u_{\mu\nu}$ zu $\mathsf{P}$ erhalten.}

Sei nämlich vorausgesetzt: $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$, wo $\fraka$ und $\frakb$ nicht notwendig transformierte Ideale zu sein brauchen; sei etwa $a(x)\not\equiv0(\frakp)$, $b(x)\not\equiv0(\frakp)$, wo $a(x)$ und $b(x)$ Polynome aus $\fraka$ und $\frakb$ bedeuten. Durch Umkehrung von (1) nach (1') kommt -- unter $T$ ohne Beschränkung der Allgemeinheit Potenzprodukte der $T_{\mu\nu}\Sic{190}$ verstanden --
\[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\]
und es muß mindestens ein $\bar a_j(y)$ und ein $\bar b_j(y)$ nicht durch $\bar{\frakp}$ teilbar sein. Seien etwa $\bar a_r(y)\not\equiv0(\bar{\frakp})$; $\bar b_s(y)\not\equiv0(\bar{\frakp})$ die jeweils höchsten Glieder bei irgendeiner lexikographischen Anordnung der $T$; dann wird auch $\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$ und somit kommt $a(x)b(x)\not\equiv0(\frakp)$ und also $\fraka\frakb\not\equiv0(\frakp)$, womit $\frakp$ als Primideal nachgewiesen ist. Der Beweis beruht offenbar darauf, daß das System der Restklassen nach einem Primideal einen Ring ohne Nullteiler bildet, eine Eigenschaft, die bei Adjunktion von Unbestimmten erhalten bleibt.

Sei entsprechend $\fraka\not\equiv0(\frakq)$, $\frakb^\varkappa\not\equiv0(\frakq)$ für \NFolio{24}{239}jede Potenz $\varkappa$; dann folgt aus der Existenz der Idealbasis, daß wieder ein $a(x)$ aus $\fraka$ und ein $b(x)$ aus $\frakb$ existieren muß, so daß $a(x)\not\equiv0(\frakq)$, $b(x)^\varkappa\not\equiv0(\frakq)$ für jede Potenz $\varkappa$ wird; denn bei der entgegengesetzten Annahme würde eine Potenz von $\frakb$ durch $\frakq$ teilbar.

Setzt man $a(x)b(x)=c(x)$, so mögen $\fraka^*,\frakb^*,\frakc^*$ die bzw. aus den Koeffizienten $\bar a_j(y),\bar b_j(y),\bar c_j(y)$ von $a(x),b(x),c(x)$ abgeleiteten Ideale bedeuten. Dann wird $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$ für jede Potenz $\varkappa$, da sonst $b(x)^\varkappa$ durch $\frakq$ teilbar würde; wegen $\fraka^*\not\equiv0(\bar{\frakq})$ muß daher auch $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$ für jede Potenz $\lambda$ werden. Nun existiert aber nach dem Dedekind-Mertensschen Satze\footnote{Vgl. H.-N., S. 63 und Anm. 13).} ein Exponent $h$ derart, daß $\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$ wird; also muß $\frakc^*\not\equiv0(\bar{\frakq})$ werden. Das ergibt aber $c(x)\not\equiv0(\frakq)$ und somit $\fraka\frakb\not\equiv0(\frakq)$, womit $\frakq$ als primär nachgewiesen ist.

Auch bei der Darstellung eines Ideals als kleinstes gemeinsames Vielfaches kann man sich auf transformierte Ideale beschränken, nach

\srcspaced{Hilfssatz II.} \emph{Aus einer Darstellung $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$ in $\bar{\mathfrak{J}}$ folgt eine Darstellung $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$ in $\mathfrak{J}$, wo $\frakc_\lambda$ die transformierten von $\bar{\frakc}_\lambda$ bedeuten. Insbesondere können also in jeder kürzesten Darstellung durch größte primäre Komponenten \textup{(\S~1, 12.)} diese als transformiert angenommen werden.}

Es wird nämlich $\frakm$ durch $[\frakc_1,\ldots,\frakc_\alpha]$ teilbar, da jedes Polynom $f(x)$ aus $\frakm$ -- eventuell nach Multiplikation mit einer geeigneten Potenz von $u_{\mu\nu}$ -- von der Form $\sum U_i\bar f_i(y)$ ist, wo jedes $\bar f_i(y)$ als Polynom aus $\barfrakm$ nach Voraussetzung durch alle $\bar{\frakc}_\lambda$ teilbar ist. Ist umgekehrt $f(x)$ durch jedes $\frakc_\lambda$ teilbar, so wird es von obiger Form, und somit durch $\frakm$ teilbar. Geht man also von einer Zerlegung in größte primäre Komponenten in $\bar{\mathfrak{J}}$ aus, so ergibt dies eine Zerlegung $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ in $\mathfrak{J}$; hier sind die $\frakq$ als transformierte von primären Idealen nach Hilfssatz I primär, und zwar handelt es sich um größte primäre Komponenten, da verschiedenen zugehörigen Primidealen $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ auch verschiedene $\frakp$ in $\mathfrak{J}$ entsprechen.

Es handelt sich jetzt um eine erste Charakterisierung von Primidealen und Primäridealen durch Elementarteilerform und Norm, noch ohne vollständige Trennung von prim und primär, und zwar gilt in genauer Analogie zu der Idealtheorie in algebraischen Zahlkörpern\footnote{Als höchsten Elementarteiler der Ideale in algebraischen Zahlkörpern hat man die kleinste durch das Ideal teilbare ganze rationale Zahl aufzufassen, also insbesondere die durch ein Primideal teilbare Primzahl oder die durch ein Primärideal (Primidealpotenz) teilbare Primzahlpotenz. In der Tat ist ja jedes Ideal $\fraka^*$ zugleich ein Modul $\mathfrak{A}^*$ aus Linearformen in den Elementen $\omega_1,\ldots,\omega_n$ einer Körperbasis, $(\omega_1,\ldots,\omega_n)$ Grundmodul von $\mathfrak{A}^*$; die kleinste durch $\fraka^*$ teilbare ganze rationale Zahl wird also der höchste Elementarteiler dieses Moduls $\mathfrak{A}^*$; die Norm von $\fraka^*$ aber wird das Produkt aller Elementarteiler von $\mathfrak{A}^*$.}

\NFolio{24}{240}\srcspaced{Satz I.} \emph{Die Elementarteilerform eines Primideals wird gleich einer Primfunktion, die Norm gleich einer Potenz dieser Primfunktion. Bei Primäridealen werden Elementarteilerform und Norm gleich Primärfunktionen, und zwar gleich Potenzen derselben Primfunktion, die selbst Elementarteilerform des zugehörigen Primideals ist. Bei Primidealen und Primäridealen fällt die Höchstdimension mit der Dimension schlechthin zusammen; diese Dimension stimmt für Primärideal und zugehöriges Primideal überein.}

Satz I ist offenbar erfüllt für das Einheitsideal, dessen Elementarteilerform und Norm gleich der Einheit werden. Sei jetzt das Primideal $\frakp$ von der Höchstdimension $(n-i)$; nach (4), \S~1, 6. kommt
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp);\quad\hbox{aber}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\]
da $\frakp$ sonst nach \S~1, 8. höchstens von der Höchstdimension $n-i-1$ würde. Somit wird $\frakg_i\equiv0(\frakp)$, also $\frakp$ mit seinem Grundideal $i$-ter Stufe und folglich auch mit $\frakg_{i+1},\frakg_{i+2},\ldots$ identisch. Es werden also $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$, $R^{(i+2)},\ldots$ gleich der Einheit, mithin auch $E^{(i+1)},E^{(i+2)},\ldots$ als Teiler von $R^{(i+1)},R^{(i+2)},\ldots$; und somit wird die Elementarteilerform gleich $E^{(i)}$, das gleich einer Primfunktion $P^{(i)}$ werden muß. Denn nach \S~1, 5. und unter Berücksichtigung, daß $\frakg_{i-1}$ gleich dem Einheitsideal wird, ist $E^{(i)}$ definiert als größter gemeinsamer Teiler -- im Polynomsinn -- aller durch $\frakp$ teilbaren $B^{(i)}$; aus $E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$ würde also folgen, daß $E^{(i)}$ in einem seiner Faktoren $C_1^{(i)}$ oder $C_2^{(i)}$ aufgehen muß. Da aber eine Potenz von $E^{(i)}$ durch $R^{(i)}$ teilbar wird, wird $R^{(i)}$ gleich einer Potenz -- die auch die erste sein kann -- dieser Primfunktion $P^{(i)}$; zugleich wird $R^{(i)}$ Norm von $\frakp$. Da nur eine von der Einheit verschiedene Einzelnorm $R^{(i)}$ auftritt, stimmt schließlich die Höchstdimension von $\frakp$ mit der Dimension schlechthin überein.

Sei entsprechend das Primärideal $\frakq$ von der Höchstdimension $n-i$; dann kommt wie oben
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq);\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\]
für jede Potenz $\varkappa$; und folglich wird wie oben $\frakq=\frakg_i$, seine Elementarteilerform gleich $E^{(i)}$, seine Norm gleich $R^{(i)}$, die Höchstdimension gleich der Dimension schlechthin. Diese Dimension stimmt mit der des zugehörigen Primideals überein; denn aus $\frakp^\rho\equiv0(\frakq)$; $\frakq\equiv0(\frakp)$ folgt, daß \NFolio{24}{241}die Dimension $(n-i)$ von $\frakp$ höchstens gleich der von $\frakq$, die von $\frakq$ höchstens gleich der von $\frakp^\rho$ ist; aus $(P^{(i)})^\rho\equiv0(\frakp^\rho)$, wo $P^{(i)}$ die Elementarteilerform von $\frakp$ bedeutet, ergibt sich letztere Höchstdimension als höchstens $n-i$, und somit wird $n-i$ die Dimension von $\frakp$ und $\frakq$. Aus $(P^{(i)})^\rho\equiv0(\frakq)$ folgt ferner, daß $E^{(i)}$ -- als größter gemeinsamer Teiler aller $B^{(i)}$ aus $\frakq$ -- eine Potenz von $P^{(i)}$ wird, die auch die erste sein kann, und daß somit das gleiche für $R^{(i)}$ gilt, womit Satz I in allen Teilen bewiesen ist.

Eine Charakterisierung der Primideale vermöge des Dimensionsbegriffs wird gegeben durch

\srcspaced{Satz II.} \emph{Ein Primideal besitzt keinen echten Teiler gleicher Höchstdimension; und umgekehrt wird jedes solche Ideal Primideal.}

Der Beweis beruht auf

\srcspaced{Hilfssatz III.} \emph{Besitzt ein Primideal $\frakp$ aus Polynomen mit Koeffizienten aus einem Körper $\Omega$ nur endlichviele in bezug auf $\Omega$ linear unabhängige Restklassen, so hat $\frakp$ keinen vom Einheitsideal verschiedenen echten Teiler; \textup{m. a. W.} das Restklassensystem nach $\frakp$ bildet einen Körper.}

Die Voraussetzung besagt, daß es eine endliche Zahl $k$ gibt derart, daß zwischen je $(k+1)$ Restklassen eine lineare Abhängigkeit mit Koeffizienten aus $\Omega$ besteht -- genauer mit Koeffizienten aus dem durch alle Elemente von $\Omega$ repräsentierten Restklassenkörper $(\Omega)$, daß aber mindestens ein System von $k$ in bezug auf $(\Omega)$ linear unabhängigen Restklassen existiert; daraus folgt sofort, daß sich alle Restklassen linear durch ein beliebiges System von $k$ linear unabhängigen ausdrücken lassen. -- Sei jetzt $\fraka$ ein echter Teiler von $\frakp$, $a(z)\not\equiv0(\frakp)$ ein Polynom aus $\fraka$; aus $c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$ folgt dann auch
$
 c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp)
$;
das heißt aber, daß neben den Restklassen von $f_1,\ldots,f_k$ auch die von $af_1,\ldots,af_k$ ein System von $k$ linear unabhängigen bilden, durch die sich also insbesondere die Einheitsklasse linear darstellen läßt. Es wird also $\fraka$ gleich dem Einheitsideal; anders ausgedrückt, das Restklassensystem bildet einen Körper, da es zu $a(z)\not\equiv0(\frakp)$ immer ein $f(z)$ gibt, so daß $1\equiv a(z)f(z)(\frakp)$ wird.

Zum Beweise des ersten Teiles von Satz II ist jetzt nur zu bemerken, daß jedes Primideal vor\Sic{191} der Dimension $(n-i)$ -- allgemeiner jedes Ideal von der Höchstdimension $(n-i)$ -- nur endlich viele in bezug auf $\mathsf{P}(u;x_{i+1},\ldots,x_n)$ linear unabhängige Restklassen besitzt, nämlich (\S~1, 5.) so viele wie der Grad von $R^{(i)}$ angibt, da $\frakg_{i-1}$ hier gleich dem Einheitsideal wird. Jeder echte Teiler $\fraka$ von $\frakp$ geht also bei Adjunktion von $x_{i+1},\ldots,x_n$ zu $\mathsf{P}(u)$ in das Einheitsideal über; anders ausgedrückt, das Grundideal $i$-ter Stufe von $\fraka$ wird gleich dem Einheitsideal; das heißt aber, daß die Höchstdimension von $\fraka$ höchstens gleich $n-i-1$ wird. Damit die Aussage auch für \NFolio{24}{242}ein nichttransformiertes Ideal $\fraka$ als Teiler gilt, hat man nur nach \S~1, 2. zu einem neuen transformierten Bereich überzugehen.

Besitze jetzt umgekehrt $\frakp$ keinen echten Teiler gleicher Höchstdimension $n-i$; und sei $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$, wo $\fraka$ und $\frakb$ wieder als transformierte Ideale angenommen sind. Dann kommt nach Voraussetzung, da $(\fraka,\frakp)$ und $(\frakb,\frakp)$ als größte gemeinsame Teiler -- im Idealsinn -- echte Teiler von $\frakp$ werden:
\[
 G^{(i+1)}\equiv0(\fraka,\frakp);\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp);\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\]
Das ergibt aber
\[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp);\qquad
 G^{(i+1)}H^{(i+1)}\neq0;
\]
und somit folgt notwendig $\fraka\frakb\not\equiv0(\frakp)$, da sonst $\frakp$ von geringerer Höchstdimension als $n-i$ wäre. Da $\fraka,\frakb$ transformierte Ideale sind, ergibt sich also $\bar{\frakp}$ und nach Hilfssatz I auch $\frakp$ als Primideal, womit Satz II bewiesen ist.

\subsection*{\S~3. Nullstellen der Primideale und Primärideale.}

Den Übergang zu einer direkten Begründung der Theorie der Nullstellen (\S~1, 9.), vorerst für Primideale, bildet der eine Erweiterung von Hilfssatz III darstellende und für Primideale in beliebigen Ringen gültige

\srcspaced{Hilfssatz IV.} \emph{Das Restklassensystem nach jedem vom Einheitsideal verschiedenen Primideal läßt sich durch Quotientenbildung zu einem Körper erweitern, dem Restklassenkörper des Primideals.}

Das Restklassensystem nach einem beliebigen Ideal bildet einen Ring, da Summe, Differenz und Produkt wieder dem System angehören, und assoziatives, kommutatives und distributives Gesetz beim Übergang zu den Restklassen erhalten bleiben. Handelt es sich speziell um Primideale, so besitzt dieser Ring keine Nullteiler; denn die Definition der Primideale (\S~1, 11.) sagt aus, daß das Produkt nicht verschwindender Restklassen ebenfalls nicht verschwindet. Ist das Primideal vom Einheitsideal verschieden, so enthält dieser Ring mindestens ein vom Nullelement verschiedenes Element, und läßt sich daher durch Quotientenbildung -- Adjunktion von Elementenpaaren -- zum Körper erweitern\footnote{Steinitz, \S~3. Die Annahme \emph{eines} von Null verschiedenen Elementes im ursprünglichen Integritätsbereich genügt, da dann die Existenz der Einheit durch Quotientenbildung gesichert ist, und somit der ursprüngliche Bereich ein Teilbereich des Körpers wird; Steinitz setzt Existenz der Einheit im Integritätsbereich voraus.}; somit ist der Restklassenkörper definiert.

Dem folgenden vorausgeschickt sei die durchweg festgehaltene

\srcspaced{Bezeichnung:} Restklassen sollen allgemein durch Klammersetzen irgendeines Elementes der Klasse bezeichnet werden, $(x)\ldots$, $(a(x))\ldots$; ebenso sollen Körper aus Restklassen durch Klammern bezeichnet werden. Insbesondere bezeichne $(\mathsf{P})$, $(\mathsf{P}(u))$, $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ \NFolio{24}{243}die Restklassenkörper, die aus allen und nur den Restklassen bestehen, die durch Elemente aus $\mathsf{P}$, $\mathsf{P}(u)$, $\mathsf{P}(u,x_{i+i},\ldots,x_n)\Sic{192}$ repräsentiert werden können.

Weiter vorausgeschickt sei noch das folgende: Ein Körper $\mathfrak{K}$ heißt vom \emph{algebraischen Rang (Transzendenzgrad)} $k$ in bezug auf einen Grundkörper $\Omega$, wenn $\mathfrak{K}$ mindestens ein System von $k$ in bezug auf $\Omega$ algebraisch unabhängigen Größen -- transzendenten Größen -- enthält, wenn aber je $k+1$ Größen aus $\mathfrak{K}$ algebraisch abhängig in bezug auf $\Omega$ sind. Läßt sich $\mathfrak{K}$ als algebraischer Erweiterungskörper eines Teilkörpers $\Omega(z_1,\ldots,z_s)$ darstellen, wo die $z$ algebraisch unabhängig -- transzendent -- in bezug auf $\Omega$ sind, so wird notwendig $s$ gleich $k$;\footnote{Für einen bei beliebiger Charakteristik gültigen Beweis dieser bekannten Tatsache vgl. Steinitz, \S~22, 9. -- Bei Adjunktion der $u$ kann der algebraische Rang nicht zunehmen, da es sich um rationale Verbindungen der ursprünglichen Elemente mit Koeffizienten aus $\Omega(u)$ handelt; nicht abnehmen, da jede Relation zwischen Elementen aus $\mathfrak{K}$ mit Koeffizienten aus $\Omega(u)$ in endlich viele Relationen mit Koeffizienten aus $\Omega$ zerfällt.} ebenso wird der algebraische Rang von $\mathfrak{K}(u)$ in bezug auf $\Omega(u)$ gleich $k$, wenn $u$ nicht in $\mathfrak{K}$ enthaltene Unbestimmte bedeuten.

Die Konstruktion des Nullstellenkörpers geschieht jetzt in voller Analogie mit dem bei Primfunktionen einer Unbestimmten üblichen Weg\footnote{Steinitz, \S~6.} nach

\srcspaced{Satz III.} \emph{Dem Restklassenkörper $(\mathfrak{K})$ eines Primideals $\frakp$ von der Dimension $n-i$ läßt sich isomorph ein Nullstellenkörper $\mathfrak{K}$ von $\frakp$ zuordnen, der vom algebraischen Rang $n-i$ wird -- von $n-i$ Parametern abhängt -- und insbesondere als endlicher Erweiterungskörper von $\mathsf{P}(u,x_{i-1},\ldots,x_n)\Sic{193}$ aufgefaßt werden kann. Der Isomorphismus zwischen $(\mathfrak{K})$ und $\mathfrak{K}$ umfaßt denjenigen zwischen $(\mathsf{P})$ und $\mathsf{P}$, $(\mathsf{P}(u))$ und $\mathsf{P}(u)$ und bei Zugrundelegung der $x_{i+1},\ldots,x_n$ als Parameter auch den zwischen $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ und $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. Umgekehrt ist jeder Nullstellenkörper vom algebraischen Rang $n-i$ -- von $n-i$ Parametern abhängend -- dem Restklassenkörper $(\mathfrak{K})$ isomorph.}

Satz III ergibt als \emph{Korollar} den bekannten Satz: \emph{Verschwindet ein Ideal $\fraka$ in allen Nullstellen eines Primideals $\frakp$, so wird $\fraka$ durch $\frakp$ teilbar.}

Zum Beweise ist vorerst zu bemerken, daß der Restklassenkörper $(\mathfrak{K})$ vom algebraischen Rang $n-i$ in bezug auf $(\mathsf{P}(u))$ wird. Denn die \NFolio{24}{244}Klassen $(x_{i+1}),\ldots,(x_n)$ sind in bezug auf $(\mathsf{P}(u))$ algebraisch unabhängig, da $\frakp$ als von der Dimension $n-i$ kein von $x_1,\ldots,x_i$ freies Polynom enthält; jede weitere Klasse aber ist von diesen abhängig. Denn aus der Zugehörigkeit der Elementarteilerform $P^{(i)}$ zu $\frakp$ folgt nach \S~1, 2. auch für $\lambda=1,2,\ldots,i$ die Zugehörigkeit von Polynomen, die jeweils von $x_\lambda,x_{i+1},\ldots,x_n$ abhängig sind. $(\mathfrak{K})$ wird also ein endlicher Erweiterungskörper von $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; der Grad in bezug auf diesen Teilkörper wird nach \S~1, 5. -- unter Berücksichtigung, daß $\frakg_{i-1}$ gleich dem Einheitsideal, $\frakg_i$ nach Satz I gleich $\frakp$ wird -- gleich dem Grad der Norm.

Um zu einem isomorphen Nullstellenkörper überzugehen, ist weiter zu bemerken, daß $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ isomorph aufeinander bezogen sind dadurch, daß jedem Element aus $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ die durch das Element repräsentierte Restklasse zugeordnet wird. Denn vorerst entsprechen sich bei dieser Zuordnung die aus den Polynomen in $x_{i+1},\ldots,x_n$ bzw. in $(x_{i+1}),\ldots,(x_n)$ bestehenden Integritätsbereiche isomorph, da in $\frakp$ kein von $x_1,\ldots,x_i$ freies Polynom enthalten ist, verschiedenen Polynomen aus $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ also auch verschiedene Klassen entsprechen; aus isomorphen Integritätsbereichen gehen aber durch Quotientenbildung isomorphe Körper hervor. Die isomorphe Beziehung zwischen $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ umfaßt diejenige zwischen $\mathsf{P}$ und $(\mathsf{P})$, $\mathsf{P}(u)$ und $(\mathsf{P}(u))$. Um diesen Isomorphismus zu einem solchen zwischen $(\mathfrak{K})$ und einem Nullstellenkörper $\mathfrak{K}$ zu erweitern, seien den Klassen $(x_1),\ldots,(x_i)$ gewisse neue Elemente $\bar{x}_1,\ldots,\bar{x}_i$ isomorph zugeordnet; d. h. jedem Polynom $(a(x))$ entspreche ein Polynom $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$; Summe und Produkt entspreche Summe und Produkt. Durch Quotientenbildung -- wobei man sich auf Nenner aus dem Teilkörper $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ bzw. $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ beschränken kann -- entspricht dann dem Restklassenkörper $(\mathfrak{K})$ ein Körper $\mathfrak{K}$, der endliche Erweiterung von $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ vom Grade der Norm wird, und der als Nullstellenkörper bezeichnet werden kann; denn die Zuordnung sagt aus, daß $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ verschwindet, sobald $f(x)\equiv0(\frakp)$ wird. An Stelle von $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ könnte bei der ganzen Überlegung auch irgendein anderer, durch Adjunktion von $n-i$ algebraisch unabhängigen Größen entstehender Teilkörper von $(\mathfrak{K})$ treten.

Umgekehrt ist leicht zu zeigen, daß jeder Nullstellenkörper $\mathfrak{K}$ vom algebraischen Rang $n-i$ dem Restklassenkörper isomorph wird. Da sich $\mathfrak{K}$ rational, mit Koeffizienten aus $\mathsf{P}(u)$, aus den Größen $\bar{x}_1,\ldots,\bar{x}_n$ ableiten läßt, müssen unter diesen Größen $n-i$ algebraisch unabhängige, also in bezug auf $\mathsf{P}(u)$ transzendente Elemente enthalten sein. Insbesondere muß dies für $\bar{x}_{i+1},\ldots,\bar{x}_n$ erfüllt sein, da wegen $P^{(i)}\equiv0(\frakp)$ wie oben folgt, daß $\mathfrak{K}$ ein algebraischer Erweiterungskörper von $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ wird. Da nach Voraussetzung $f(\bar{x})$ verschwindet für jedes Polynom $f(x)$ aus $\frakp$, entspricht jeder Klasse des in $(\mathfrak{K})$ enthaltenen Polynombereichs der $(x)$ ein und nur ein Element aus $\mathfrak{K}$, das ein \NFolio{24}{245}Polynom in den $\bar{x}$ wird; und Summe und Produkt entsprechen Summe und Produkt. Es entsprechen aber verschiedenen Klassen auch verschiedene Elemente aus $\mathfrak{K}$; denn sonst würde einer von Null verschiedenen Klasse, also nach geeigneter Multiplikation auch einer durch ein Polynom repräsentierten Klasse aus $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ das Element Null in $\mathfrak{K}$ entsprechen, zwischen den Größen $\bar{x}_{i+1},\ldots,\bar{x}_n$ bestünde entgegen der Voraussetzung eine algebraische Abhängigkeit. Durch diese Zuordnung werden alle in $\mathfrak{K}$ enthaltene Polynome der $\bar{x}$ erschöpft; durch Quotientenbildung -- wobei man sich wieder auf Nenner aus $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, bzw. $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$ beschränken kann -- gehen aber aus diesen isomorphen Integritätsbereichen isomorphe Körper hervor.

Das Ideal $\fraka$ verschwinde jetzt in allen Nullstellen von $\frakp$, also insbesondere auch in allen von $n-i$ Parametern abhängigen. Ist dann $a(x)$ ein beliebiges Polynom aus $\fraka$, so verschwindet also $a(\bar{x})$; wegen des Isomorphismus zwischen $\mathfrak{K}$ und $(\mathfrak{K})$ wird somit $(a(x))$ die Nullklasse, $a(x)$ und somit $\fraka$ durch $\frakp$ teilbar. Damit ist Satz III und Korollar bewiesen.

Um von Satz III zu der in \S~1, 9. gegebenen Zerlegung zunächst für Primideale überzugehen, und um genauere Aussagen über die Exponenten machen zu können, bedarf es einer weiteren Untersuchung der Elementarteilerform nach

\srcspaced{Hilfssatz V.} \emph{Ist bei Charakteristik $p$ die Elementarteilerform $E^{(i)}$ eines Primideals oder Primärideals -- allgemeiner eines Ideals $\fraka$, bei dem die Höchstdimension mit der Dimension schlechthin zusammenfällt -- vom Exponenten $f$ in bezug auf $x_i$, also ganze Funktion von $x_i^{p^f}$, so ist sie auch vom Exponenten $f$ in bezug auf $x_{i+1},\ldots,x_n$ und auf die in $E^{(i)}$ auftretenden Unbestimmten $u_{\mu\nu}$ bzw. $t_{\mu\nu}$. Insbesondere ist also bei vollkommenem Körper als Koeffizientenbereich die Elementarteilerform $P^{(i)}$ eines Primideals stets vom Exponenten Null in bezug auf $x_i$, also eine Primfunktion erster Art.}

Dazu ist zu bemerken, daß $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ unvollkommen wird, sobald $\mathsf{P}$ ein vollkommener Körper von der Charakteristik $p$ ist, so daß aus \S~1, 14. nicht direkt folgt, daß $P^{(i)}$ erster Art wird. Sei jetzt $E^{(i)}$ vom Exponenten $f$ in bezug auf $x_i$, enthalte aber eine andere Unbestimmte $x_{i+\lambda}$ zum Exponenten $f'<f$. Dann gibt es -- durch Vertauschen der $u_{\mu\nu}$ bzw. $t_{\mu\nu}$ -- nach \S~1, 2. auch ein von Null verschiedenes durch das Ideal teilbares Polynom $G^{(i)}$, das ganze Funktion von $x_i^{p^{f'}}$ wird, und das nach Definition der Elementarteilerform durch $E^{(i)}$ teilbar wird. Da aber $G^{(i)}$ von gleichem Grad wie $E^{(i)}$ wird, muß es bis auf eine Größe aus $\mathsf{P}(u)$ als Faktor mit $E^{(i)}$ übereinstimmen, und somit wird notwendig $f'$ gleich $f$. Damit wird aber $E^{(i)}$ -- das als ganz und primitiv in den $t_{\mu\nu}$ vorausgesetzt werden darf -- von der Form
\[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\]
wo \NFolio{24}{246}die $T_\mu$ Potenzprodukte der $t$ bedeuten, und die $\bar h$ durch $\bar{\fraka}$ teilbar werden. Daher erhält man ein ebenfalls zu $\fraka$ gehörendes Polynom, wenn in den $T_\mu$ jeder Exponent der einzelnen $t$ durch das größte darin enthaltene Vielfache von $p^f$ ersetzt wird; das kommt aber, wie die obige Darstellung ablesen läßt, darauf hinaus, in $c_\lambda(t)$ jeden Exponenten der $t$ durch das größte darin enthaltene Vielfache von $p^f$ zu ersetzen. Durch diese Substitution geht $E^{(i)}$ über in ein Polynom der $t,x_i,\ldots,x_n$, das nach Definition durch $E^{(i)}$ teilbar wird, und zwar wegen der vorausgesetzten Primitivität auch in bezug auf die $t$; es muß also mit $E^{(i)}$ identisch werden, da der Grad in keinem Argumente zugenommen hat. Ist insbesondere $\mathsf{P}$ ein vollkommener Körper, so wird also $E^{(i)}$ als ganze Funktion von $x^{p^f},t^{p^f}$ eine $p^f$-te Potenz; handelt es sich daher um ein Primideal, so muß notwendig $f$ gleich Null werden; die Elementarteilerform $P^{(i)}$ wird eine Primfunktion erster Art.

Die Zerlegung wird jetzt gegeben durch

\srcspaced{Satz IV.} \emph{Die Elementarteilerform $P^{(i)}$ eines Primideals läßt in dem aus dem Nullstellenkörper abgeleiteten Galoisschen Körper die explizite Zerlegung zu:}
\[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\]
\emph{wo $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ je ein zusammengehöriges von $t_{1i},\ldots,t_{ni}$ unabhängiges Nullstellensystem der ursprünglichen Unbestimmten $y$ darstellt, verschiedenen $\nu$ verschiedene Linearfaktoren entsprechen und wo der Exponent $\delta$ bei vollkommenem Körper $\mathsf{P}$ den Wert Eins, bei unvollkommenem den Wert $p^f$ ($f\geqq0$) hat. Dadurch ist bei Adjunktion neuer Unbestimmten $v$ die Zerlegung der in bilinearen Verbindungen der $u$ und $v$ an Stelle der $u_{\mu\nu}$ geschriebenen Elementarteilerform mitbestimmt:}
\[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\]
\emph{wo $\delta$ die gleiche Bedeutung wie oben hat. Ebenso ist die Zerlegung der Norm eines Primideals oder eines Primärideals mit $\frakp$ als zugehörigem Primideal -- als Potenz von $P^{(i)}$ -- mitgegeben.}

Als \emph{Korollar} aus Satz IV kommt noch: \emph{Stimmen zwei Primideale in ihrer Elementarteilerform $P^{(i)}$ überein, so sind sie identisch.}

Der \NFolio{24}{247}Beweis von Satz IV wird auf den Nachweis hinauskommen, daß die Elementarteilerform $P^{(i)}$ mit der Fundamentalgleichung des Erweiterungskörpers $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ von $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ identisch ist. Vorerst gehe man -- um Einblick in die Abhängigkeit von den Unbestimmten $u_{\mu\nu}$ bzw. $t_{\mu\nu}$ zu gewinnen -- auf den Restklassenkörper $(\bar{\mathfrak{K}})$ von $\bar{\frakp}$ über, der nach dem bei der Definition des algebraischen Rangs Gesagten vom algebraischen Rang $n-i$ in bezug auf $(\bar{\mathsf{P}})$ werden muß, wo $(\bar{\mathsf{P}})$ den durch Elemente aus $\mathsf{P}$ repräsentierten Teilkörper bedeutet. Denn $(\mathfrak{K})$ entsteht durch Adjunktion der Unbestimmten $u$ bzw. $t$ zu einem $(\bar{\mathfrak{K}})$ isomorphen Teilkörper, der durch Quotientenbildung aus allen und nur den Klassen hervorgeht, die durch Polynome aus $\bar{\mathfrak{J}}$ repräsentiert werden können, wobei $(\bar{\mathsf{P}})$ und $(\mathsf{P})$ einander entsprechen. Der algebraische Rang von $(\mathfrak{K})$ in bezug auf $(\mathsf{P}(u))$ ist also gleich dem dieses Teilkörpers in bezug auf $(\mathsf{P})$, und somit wegen des Isomorphismus gleich dem von $(\bar{\mathfrak{K}})$ in bezug auf $(\bar{\mathsf{P}})$. Da $(\bar{\mathfrak{K}})$ sich rational, mit Koeffizienten aus $(\bar{\mathsf{P}})$, aus den Klassen $(y_1),\ldots,(y_n)$ ableiten läßt, müssen also unter diesen Klassen $(n-i)$ algebraisch unabhängige sein, und $(\bar{\mathfrak{K}})$ entsteht als endlicher algebraischer Erweiterungskörper dieses durch Adjunktion der $(n-i)$ Klassen zu $(\bar{\mathsf{P}})$ erzeugten Teilkörpers\footnote{Diese Bemerkung zeigt, daß Satz III mit Korollar direkt für den Nullstellenkörper $\bar{\mathfrak{K}}$ von $\bar{\frakp}$ hätte ausgesprochen und bewiesen werden können. Durch den Übergang zum transformierten Ideal wird aber erst erreicht, daß in den größten primären Komponenten gleicher Dimension eines beliebigen Ideals bei den Nullstellen die gleichen Parameter auftreten; und damit ergibt sich erst der Zusammenhang mit Norm und Elementarteilerform eines beliebigen Ideals.}.

Adjungiert man nur die in $x_{i+1},\ldots,x_n$ auftretenden Unbestimmten $t_{\sigma\tau}$, so entsteht wieder ein Restklassenkörper, der die Klassen $(y_1),\ldots,(y_n)$ und $(x_{i+1}),\ldots,(x_n)$ enthält und endlicher algebraischer Erweiterungskörper von $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ wird -- es handelt sich dabei um Körper, die zu Teilkörpern von $(\mathfrak{K})$ isomorph sind, nicht damit identisch; da bei verschiedenen Unbestimmten die Restklassen zwar durch dieselben Elemente repräsentiert werden, aber nicht identisch sind, da sie nicht die gleichen Elemente enthalten. Bei der Abhängigkeit der Klassen $(y)$ von $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ gehen also nur die Unbestimmten $t_{\sigma\tau}$ ein; man bilde jetzt, durch Adjunktion von $t_{1i},\ldots,t_{ni}$, die Klasse $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$, und es seien $(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ die $r$ verschiedenen konjugierten Werte, welche in dem in bezug auf $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$ Galoisschen Körper gelegen sind. Dann wird -- je nachdem es sich um Erweiterungen erster Art handelt oder nicht -- das Produkt über die Faktoren $t-(x_{i\nu})$ oder über ihre $p^f$-ten Potenzen eine Primfunktion $(G)$ in bezug auf $(\mathsf{P}(t,x_{i+1},\ldots,x_n))$; denn da es Elemente vom Grade $r\cdot p^f$ gibt (\S~1, 15.), muß notwendig $(x_i)$ ein \NFolio{24}{248}solches sein, da jedes Element durch Spezialisierung der $t_{1i},\ldots,t_{ni}$ entsteht; $(x_i)$ wird aber Nullstelle von $(G)$. Geht man zu dem isomorphen Nullstellenkörper von $\frakp$ und dem daraus abgeleiteten Galoisschen Körper über, so läßt also hier $G$ eine Zerlegung in Linearfaktoren $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$ bzw. ihre $p^f$-ten Potenzen zu. Nun wird aber, da $(G)$ für $t=(x_i)$ verschwindet, $G(x_i)$ durch $\frakp$ und somit durch $P^{(i)}$ teilbar, und als Primfunktion in bezug auf $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ und als primitiv in $x_{i+1},\ldots,x_n$ mit $P^{(i)}$ identisch; somit ist die erste Zerlegung von Satz IV bewiesen.

Um zu der zweiten Zerlegung überzugehen, ist zu bemerken, daß die Eigenschaft, Erweiterung erster Art zu sein oder nicht, bei Adjunktion von Unbestimmten erhalten bleibt. Bildet man also, nach Adjunktion von $v_1,\ldots,v_i$ und aller $t_{\mu\nu}$, die Klasse $(z)=(v_1x_1+\cdots+v_ix_i)$ und die konjugierten Klassen $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$, so wird das Produkt über alle $t-(z_\nu)$ bzw. ihre $p^f$-ten Potenzen wieder eine Primfunktion $(H)$, die für $t=(z)$ verschwindet. Somit wird $H$ wie oben als Produkt von Linearfaktoren darstellbar und mit der Elementarteilerform des aus $\frakp$ durch Zusammensetzen der Transformation (1) mit $z=v_1x_1+\cdots+v_ix_i$ abgeleiteten Primideals identisch; diese Elementarteilerform entsteht aber -- wegen der gegenseitigen Spezialisierung -- aus $P^{(i)}$ dadurch, daß die $u_{\mu\nu}$ durch gewisse bilineare Verbindungen der $u$ und $v$ ersetzt werden\footnote{Vgl. H.-N., \S~7.}. Mit diesen Zerlegungen ist aber auch die Zerlegung der Norm als Potenz von $P^{(i)}$ mitgegeben\footnote{Es handelt sich bei Erweiterungen erster Art, also insbesondere bei vollkommenen Körpern, um die erste Potenz; bei unvollkommenen Körpern aber um die $p^g$-te Potenz, wie in \S~6, Satz XIII und XIV, gezeigt werden wird.}, ebenso die von Norm und Elementarteilerform eines Primärideals mit $\frakp$ als zugehörigem Primideal.

Stimmen schließlich zwei Primideale in der Elementarteilerform $P^{(i)}$ überein, so stimmen sie als Folge der obigen Zerlegung in ihren Nullstellen überein, sind also gegenseitig durch einander teilbar und somit identisch.

\subsection*{\S~4. Arithmetische Fassung des Dimensionsbegriffes.}

Eine erste von der Einführung transformierter Ideale unabhängige Fassung des Dimensionsbegriffes ist gegeben durch

\srcspaced{Satz V.} \emph{Die Dimension eines Primideals ist gegeben durch den algebraischen Rang seines Restklassenkörpers. Die Höchstdimension eines Ideals ist gleich der höchsten der Dimensionszahlen seiner zugehörigen Primideale.}

Der \NFolio{24}{249}erste Teil von Satz V war bewiesen in der ersten Bemerkung zu Satz IV, wo gezeigt war, daß der algebraische Rang des Restklassenkörpers $(\bar{\mathfrak{K}})$ von $\bar{\frakp}$ gleich dem des Restklassenkörpers $(\mathfrak{K})$ von $\frakp$ wird, also gleich der Dimension von $\frakp$ in Übereinstimmung mit \S~1, 8. Zum Beweis des zweiten Teiles sei $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ eine kürzeste Darstellung durch größte primäre Komponenten; dann kann vorerst kein $\frakq$, als Teiler von $\frakm$, höhere Dimension besitzen als $\frakm$. Das Produkt aller $\frakq$ wird aber durch $\frakm$ teilbar, und somit auch das Produkt aller Elementarteilerformen der einzelnen $\frakq$; ist somit $(n-i)$ die höchste der Dimensionszahlen der $\frakq$, so enthält $\frakm$ ein Polynom $G^{(i)}\ne0$, kann also auch nicht von höherer Dimension sein als $n-i$. Die Dimensionszahlen der $\frakq$ stimmen aber nach Satz I mit denen ihrer zugehörigen Primideale überein. Definiert man ohne Einführung transformierter Ideale die Dimension eines Primideals durch den algebraischen Rang des Restklassenkörpers, so gibt der zweite Teil von Satz V die Definition der Höchstdimension eines beliebigen Ideals.

Um den Dimensionsbegriff andererseits durch Ketten von Primidealen fassen zu können, was wieder unabhängig von der Einführung transformierter Ideale wird, ist in Ergänzung von Satz II zu zeigen:

\srcspaced{Satz VI.} \emph{Jedes vom Einheitsideal verschiedene Primideal besitzt -- nach eventueller Adjunktion von Unbestimmten -- mindestens ein Primideal als Teiler, dessen Dimension um genau eine Einheit abgenommen hat.}

Ist nämlich $\frakp$ von der Dimension $(n-i)>0$ und bedeutet $v$ eine neue Unbestimmte, so wird
$
 \frakc=(\frakp,x_i-v)
$
ein Ideal von der gesuchten Eigenschaft. Das folgt aus einer isomorphen Zuordnung; es kommt $\frakc=(\frakp^*,x_i-v)$, wo $\frakp^*$ aus $\frakp$ dadurch entstanden ist, daß $x_i$ durch die Unbestimmte $v$ ersetzt ist und $v$ dem Koeffizientenbereich adjungiert wird; ebenso entstehen die Restklassen durch Ersetzen der Klasse $(x_i)$ durch $(v)$. Nun geht aber $\frakp$ in sich über, wenn $x_i$ zu $\mathsf{P}(u)$ adjungiert wird; aus
$
 h(x_i)f(x)\equiv0(\frakp)$, $h(x_i)\ne0
$
folgt nämlich notwendig $f(x)\equiv0(\frakp)$; denn enthielte $\frakp$ ein nur von $x_i$ abhängiges Polynom, so enthielte es auch ein nur von $x_n$ abhängiges, wäre also gegen Voraussetzung höchstens von der Dimension Null. Bei der Zuordnung $v\sim x_i$ entspricht also der Nullklasse nach $\frakc$ notwendig die Nullklasse nach $\frakp$, und natürlich gilt auch das Umgekehrte. Somit ergibt sich eine isomorphe Zuordnung zwischen dem Restklassensystem nach $\frakp$ und $\frakc$; letzteres besitzt also keine Nullteiler, $\frakc$ wird Primideal. Vermöge dieser isomorphen Zuordnung entspricht der algebraischen Abhängigkeit zwischen $(x_i)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ eine Relation zwischen $(x_{i+1}),\ldots,(x_n)$ in bezug auf $(\mathsf{P}(u,v))$, während für $\lambda=1,\ldots,i-1$ \NFolio{24}{250}die Abhängigkeiten zwischen $(x_\lambda)$ und $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ als solche erhalten bleiben und daher den algebraischen Rang nicht weiter erniedrigen; der algebraische Rang hat um genau eine Einheit abgenommen. War $\frakp$ von der Dimension Null, so wird $\frakc$ das Einheitsideal; das obige Resultat bleibt also erhalten. Im ursprünglichen Bereich $\bar{\mathfrak{J}}$ wird somit
$
 \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n)
$,
wo $v_\lambda$ für $-t_{\lambda i}$ gesetzt ist, ein Ideal von der gesuchten Beschaffenheit. Enthält $\mathsf{P}$ insbesondere unendlich viele Elemente, so lassen sich $v,v_1,\ldots,v_n$ immer so zu Elementen aus $\mathsf{P}$ spezialisieren, daß Norm und Elementarteilerform und somit die Dimension von $\fraka\Sic{194}$ gleich wird der des spezialisierten Ideals $\frakb$\footnote{Vgl. H.-N., letzter Absatz von \S~7.}, wobei die Elementarteilerform allerdings nicht Primfunktion zu bleiben braucht. Nach Satz V besitzt aber $\frakb$ mindestens ein zugehöriges Primideal der gesuchten Dimension; geht man wieder zu $\bar{\mathfrak{J}}$ zurück, so gilt hier also Satz VI ohne Adjunktion irgendwelcher Unbestimmten.

Satz II und Satz VI ergeben unmittelbar die gewünschte Fassung nach

\srcspaced{Satz VII.} \emph{Ein Primideal $\frakp$ ist von der Dimension $n-i$, wenn es -- bei eventueller Adjunktion von Unbestimmten -- mindestens eine Kette von $1+(n-i)+1$ Primidealen gibt}
\[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\]
\emph{von denen jedes ein echter Teiler des unmittelbar vorangehenden ist, wenn aber keine derartige Kette von größerer Gliederzahl existiert. Diese Definition gilt auch im ursprünglichen Bereich, und zwar ohne Einführung irgendwelcher Unbestimmten, wenn $\mathsf{P}$ unendlich viele Elemente enthält}\footnote{Diese Kettendefinition der Dimension ergibt im Fall des algebraischen Zahlkörpers die Dimension Null für die gewöhnlichen Primideale, die Dimension $-1$ für das Einheitsideal und die Dimension $1$ für das Nullideal; tatsächlich genügt ja auch letzteres der Definition der Primideale -- im Körper ist ein Produkt von nicht verschwindenden Größen stets von Null verschieden. Satz II bleibt bei dieser Definition der Dimension im algebraischen Zahlkörper erhalten.}.

Vorerst ist klar, daß das letzte Element der Kette gleich dem Einheitsideal werden muß -- das der Definition des Primideals genügt --, da sich sonst die Kette durch Zufügung von $\frako$ verlängern ließe; für $\frako$ selbst ergibt sich nach Satz VII die Dimension $-1$ in Übereinstimmung mit \S~1, 8. Sei jetzt $\frakp$ von $\frako$ verschieden und von der Dimension $n-i$, so kann die Gliederzahl der Kette höchstens $1+(n-i)+1$ betragen, da nach Satz II nicht zwei Primideale gleicher Dimension auftreten können. Es existiert aber nach Satz VI -- bei eventueller Adjunktion neuer Unbestimmten -- mindestens eine Kette dieser Gliederzahl, indem die Dimension \NFolio{24}{251}bei jedem Glied der Kette um genau eine Einheit abgenommen hat. Legt man Satz VII als Definition der Dimension zugrunde -- eine Definition, die sich offenbar genau gerade so im ursprünglichen Bereich aussprechen läßt und bei der nach Satz VI die Einführung von Unbestimmten unnötig wird, wenn $\mathsf{P}$ unendlich viele Elemente besitzt --, so ist die Definition der Höchstdimension eines beliebigen Ideals wieder durch den zweiten Teil von Satz V gegeben.

\subsection*{\S~5. Einordnung der Grundideale und ihrer Komponenten in die allgemeine Idealtheorie. Nullstellen der Ideale.}

Es handelt sich um die Charakterisierung der Grundideale und ihrer Komponenten (\S~1, 7.) durch isolierte Komponenten der Zerlegung (\S~1, 13.) im Sinne der allgemeinen Idealtheorie. Diese Charakterisierung wird das Parallelgehen der Zerlegungssätze der Normen mit denen der allgemeinen Idealtheorie zeigen und wird gestatten, die in \S~3 für Primideale und Primärideale gegebene Theorie der Nullstellen für beliebige Ideale auszusprechen. Für die Grundideale gilt

\srcspaced{Satz VIII.} \emph{Die Grundideale $i$-ter Stufe $\frakg_i$ sind die isolierten Komponenten der Zerlegung, die eindeutig bestimmt sind durch die Gesamtheit der zugehörigen Primideale der Dimensionen $n-1,n-2,\ldots,n-i$. Sind alle zugehörigen Primideale von derselben Dimension, so wird auch das Ideal von dieser Dimension; d. h. es tritt nur ein Faktor $R^{(i)}$ der Norm auf; allgemein besitzt die Norm so viele von der Einheit verschiedene Faktoren $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$, als verschiedene Dimensionszahlen unter den zugehörigen Primidealen auftreten.}

Dem Beweise vorausgeschickt sei

\srcspaced{Hilfssatz VI.} \emph{Ist ein Ideal dargestellt als kleinstes gemeinsames Vielfaches, $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$, so wird sein Grundideal $\frakg_i$ kleinstes gemeinsames Vielfaches der Grundideale $i$-ter Stufe $\frakh_i$ der $\fraka$.}

Denn aus
\[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\qquad\hbox{folgt}\qquad
 b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0;
\]
es wird also $\frakg_i$ durch $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$ teilbar. Umgekehrt folgt aus
\[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c^{(i+1)}\Sic{195}\ne0
\]
auch
\[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\]
und damit die umgekehrte Teilbarkeit, womit der Hilfssatz bewiesen ist.

Seien jetzt die zugehörigen Primideale von $\frakm$ nach der Dimension angeordnet (wo natürlich gewisse Dimensionen auch fehlen können, $j_\lambda=0$)
\[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\]
wo \NFolio{24}{252}allgemein $\frakp_{\lambda,\kappa}$ ein Primideal der Dimension $n-\lambda$ bezeichnet; $\frakq_{\lambda,\kappa}$ sei das in einer festen gegebenen Zerlegung von $\frakm$ auftretende entsprechende primäre Ideal. Dann wird das Grundideal $i$-ter Stufe nach Definition gleich dem Einheitsideal für alle $\frakq_{\lambda,\kappa}$, für die $\lambda>i$ ist; für $\lambda\leqq i$ aber wird nach Satz I dieses Grundideal gleich $\frakq_{\lambda,\kappa}$. Somit kommt nach Hilfssatz VI:
{\let\veqno\leqno\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}}
und diese Darstellung läßt $\frakg_i$ als isolierte Komponente der Zerlegung erkennen, da keines der zu $\frakg_i$ gehörigen Primideale in einem der übrigen Primideale, die sämtlich von niedrigerer Dimension sind, aufgehen kann.

Treten speziell unter den zugehörigen Primidealen nur solche der Dimension $n-i$ auf, so wird $\frakg_0,\ldots,\frakg_{i-1}$ nach (5) gleich dem Einheitsideal, $\frakg_i=\frakg_{i+1}=\cdots=\frakm$; es wird also $R_\frakm=R^{(i)}$. Sind aber Primideale verschiedener Dimension vorhanden, ist etwa $j_i,j_{i+\sigma},j_{i+\tau},\ldots$ von Null verschieden, so wird nach (5):
\[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\]
aber
\[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots,
\]
es werden also die Faktoren $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$ und nur diese von der Einheit verschieden\footnote{Aus Satz VIII ergibt sich wieder unter Beachtung von Hilfssatz II, daß die Grundideale -- als kleinste gemeinsame Vielfache von transformierten Idealen -- transformierte Ideale werden. Da Satz VIII nur auf Sätzen aus H.-N. beruht, wo diese Tatsache nicht benutzt wird, so ergibt sich damit ein neuer Beweis, der zugleich den inneren Grund aufdeckt. Der Satz wird bei H.-N. nur bei der Theorie der Nullstellen verwendet, die ja hier neu entwickelt ist.}.

Vermöge Satz VIII läßt sich Satz I verschärfen zu

\srcspaced{Satz IX.} \emph{Ein Ideal ist dann und nur dann primär, wenn seine Elementarteilerform -- und folglich seine Norm -- eine Primärfunktion ist.}

Daß die Bedingung für primäre Ideale erfüllt ist, war in Satz I gezeigt. Sei jetzt umgekehrt die Elementarteilerform von $\frakm$ gegeben durch $Q^{(i)}=(P^{(i)})^\rho$, wo $P^{(i)}$ eine Primfunktion bedeutet. Dann sind nach Satz VIII alle Primideale von $\frakm$ von derselben Dimension $n-i$. Aus $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ ergibt sich:
\[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{also}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{und somit}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\]
Da nun alle $\frakp_\lambda$ von der Dimension $n-i$ sind, und $P^{(i)}$ eine Primfunktion bedeutet, so wird $P^{(i)}$ gleich der Elementarteilerform von jedem $\frakp_\lambda$. Somit stimmen nach dem Korollar zu Satz IV alle $\frakp_\lambda$ überein; es kann also, da es sich um größte primäre Komponenten handelt, nur ein $\frakp$ auftreten; $\frakm$ wird primär, wobei für $\rho=1$ \NFolio{24}{253}der Spezialfall prim nicht ausgeschlossen ist. Satz VIII und Satz IX führen zur Einordnung der Komponenten der Grundideale nach

\srcspaced{Satz X.} \emph{Die Komponente $\frakr_\lambda$ des Grundideals $\frakg_i$, die dem größten primären Faktor $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ von $R^{(i)}$ entspricht, ist gegeben durch die isolierte Komponente der Zerlegung, die eindeutig bestimmt ist durch die zugehörigen Primideale der Dimensionen $n-1,\ldots,n-i+1$ und durch dasjenige Primideal von der Dimension $n-i$, dessen Elementarteilerform gleich $P_\lambda^{(i)}$ wird. Zugehörige Primideale und größte primäre Faktoren der Norm entsprechen sich eineindeutig.}

Nach \S~1, 7. stimmen die $\frakr_\lambda$ mit ihrem Grundideal $i$-ter Stufe überein, und besitzen $\frakg_{i-1}$ als Grundideal $(i-1)$-ter Stufe; sie lassen also nach Satz VIII bzw. (5) eine kürzeste Darstellung zu:
$
 \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}]
$,
wo alle $\frakq$ von der Dimension $n-i$ sind und zu verschiedenen Primidealen gehören. Nach der Definition von $Q_\lambda^{(i)}$ kommt -- unter Berücksichtigung, daß $\frakr_\lambda$ mit seinem Grundideal $i$-ter Stufe übereinstimmt --:
\[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa});
 \quad(\kappa=1,\ldots,t_\lambda)
\quad\hbox{und folglich}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{also}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})
 \quad\hbox{und somit}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\]
woraus wie beim Beweise von Satz IX folgt, daß in der Darstellung von $\frakr_\lambda$ nur \emph{ein} $\frakq_\lambda$ und zugehöriges $\frakp_\lambda$ der Dimension $n-i$ auftreten kann; und daß die Elementarteilerform von $\frakp_\lambda$ durch $P_\lambda^{(i)}$ gegeben ist. Es ist $\frakp_\lambda$ als zugehöriges Primideal von $\frakm$ nachzuweisen und zu zeigen, daß $\frakq_\lambda$ in mindestens einer Darstellung von $\frakm$ durch größte primäre Komponenten wirklich auftritt; dann ist damit auch $\frakr_\lambda$ als isolierte Komponente der Zerlegung erkannt, da kein Primideal in einem von gleicher oder niedrigerer Dimension aufgehen kann und zwar als Komponente, die bestimmt ist durch $\frakp_\lambda$ und alle zugehörigen Primideale höherer Dimension. Zu diesem Nachweis ist nur zu zeigen, daß $\frakq_\lambda$ in einer kürzesten Darstellung von $\frakg_i$ auftritt, da sich eine solche nach Satz VIII immer zu einer kürzesten Darstellung von $\frakm$ ergänzen läßt; es ist also nur zu zeigen, daß die Darstellung
$
 \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha]
$
eine kürzeste wird. Ginge nun etwa $\frakq_\lambda$ in seinem Komplement auf, wäre also $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ durch $\frakq_\lambda$ teilbar, so würde daraus wegen $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$ die Teilbarkeit einer Potenz von $\frakq_\mu$ durch $\frakq_\lambda$ folgen für $\mu\ne\lambda$; es würden also, da die zugehörigen Primideale $\frakp_\mu$ und $\frakp_\lambda$ beide gleicher Dimension sind, diese Primideale nach Satz II übereinstimmen; das ist aber unmöglich, da ihre Elementarteilerformen $P_\mu^{(i)}$ \NFolio{24}{254}und $P_\lambda^{(i)}$ nach Definition verschieden sind. Die Darstellung von $\frakg_i$, der nach Satz VIII \emph{alle} zugehörigen Primideale der Dimension $n-i$ entsprechen, zeigt weiter, daß jedem solchen Primideal auch wirklich ein größter primärer Faktor der Norm entspricht; das eineindeutige Entsprechen ist somit bewiesen.

Satz X ergibt unmittelbar die Übertragung von Satz IV nach

\srcspaced{Satz XI.} \emph{Die einzelnen größten primären Faktoren $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ der Norm lassen eine Produktdarstellung zu:}
\[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\]
\emph{wo $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ je ein zusammengehöriges, von $t_{1i},\ldots,t_{ni}$ unabhängiges Nullstellensystem des zugehörigen Primideals $\frakp_\lambda$ in den ursprünglichen Unbestimmten $y$ darstellt, und $\delta_\lambda$ den Wert Eins oder $p^{f_\lambda}$ besitzt; dadurch ist die Zerlegung der Norm in Linearfaktoren vollständig gegeben. Der Grad von $Q_\lambda^{(i)}$ gibt den Grad des durch Restklassen aus $\frakg_{i-1}$ repräsentierten Teilrings der Restklassen nach der isolierten Komponente $\frakr_\lambda$, und zwar in bezug auf den durch Quotientenbildung abgeleiteten Restklassenteilkörper $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; bei primären Idealen handelt es sich also um den Ring aller Restklassen. Bei Adjunktion neuer Unbestimmten $v$ kommt noch die Zerlegung:}
\[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

Es handelt sich, da $P_\lambda^{(i)}$ nach Satz X als Elementarteilerform von $\frakp_\lambda$ erkannt, tatsächlich nur um das Einsetzen der Zerlegung von Satz IV; die Bemerkung über den Grad aber ist nur eine andere Fassung des in \S~1, 5. und 7. Gesagten\footnote{Ebenso ist auch die in Anm. 2) von H.-N. erwähnte Fassung der Multiplizität eine unmittelbare Folge von Satz X. Denn das Restklassensystem $\frakg_{i-1}\mid\frakr_\lambda$ ist -- bei Adjunktion von $x_{i+1},\ldots,x_n$ -- isomorph zu $\frakt_\lambda\mid\frakr_\lambda$, wo $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$ gesetzt ist, wie das Zurückgehen auf Moduln aus Linearformen (H.-N., Satz V) in Anbetracht der Teilerfremdheit der $Q_\mu^{(i)}$ unmittelbar zeigt; $\frakt_\lambda\mid\frakr_\lambda$ wird isomorph zu $\frakt_\lambda\mid\frakq_\lambda$. Dabei entsteht $\frakt_\lambda$ aus dem Komplement von $\frakq_\lambda$ bei Adjunktion von $x_{i+1},\ldots,x_n$.}.

\subsection*{\S~6. Charakterisierung der Primideale und eigentlichen Primärideale durch Elementarteilerform und Norm.}

In Satz IX waren die Primärideale durch Elementarteilerform und Norm charakterisiert, aber nur in der Art, daß prim als Spezialfall von \NFolio{24}{255}primär zu betrachten war. Es handelt sich jetzt um die Trennung von Primidealen und eigentlichen Primäridealen; die Überlegungen werden denen von \S~3 parallel laufen. Bedingungen, die entweder notwendig oder hinreichend sind, lassen sich leicht angeben nach

\srcspaced{Satz XII.} \emph{Eine notwendige Bedingung für ein Primideal ist, daß die Elementarteilerform Primfunktion ist, eine hinreichende, daß die Norm Primfunktion ist. \textup{M. a. W.} die Elementarteilerform eines Primideals ist stets eine Primfunktion, die Norm eines eigentlichen Primärideals stets eine eigentliche Primärfunktion.}

Daß die Elementarteilerform eines Primideals eine Primfunktion wird, war schon in Satz I gezeigt. Sei jetzt die Norm $R_\frakq$ gleich einer Primfunktion; es ist zu zeigen, daß bei dieser Voraussetzung jeder echte Teiler $\fraka$ von $\frakq$ von niedrigerer Höchstdimension wird, wodurch $\frakq$ nach Satz II als Primideal erkannt ist. In der Tat wird nach \S~1, 6. der erste Faktor der Norm $R_\fraka$, der von dem entsprechenden von $R_\frakq$ verschieden ist, ein echter Teiler; wegen $R_\frakq=P^{(i)}$ muß somit der Faktor $R^{(i)}$ von $R_\fraka$ gleich einem echten Teiler von $P^{(i)}$, also gleich der Einheit werden; $\fraka$ wird von niedrigerer Höchstdimension.

Ein zweiter einfacher Beweis beruht auf dem auch dem folgenden Satz zugrunde liegenden

\srcspaced{Hilfssatz VII.} \emph{Das durch Polynome $H^{(i)}$ repräsentierte System der Restklassen nach der Elementarteilerform $E^{(i)}$ eines Primärideals -- allgemeiner eines Ideals, das nur zugehörige Primideale der Dimension $n-i$ besitzt -- ist isomorph einem Teilsystem der Restklassen nach diesem Ideal. Der Grad der Elementarteilerform gibt den Grad dieses Restklassensystems in bezug auf den Quotientenkörper $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ an.}

In der Tat läßt sich eine Zuordnung herstellen dadurch, daß die durch gleiche Polynome $H^{(i)}$ repräsentierten Klassen einander zugeordnet werden; Summe und Produkt entsprechen dabei Summe und Produkt. Die Zuordnung ist aber auch eineindeutig; denn alle der Nullklasse nach dem Ideal angehörenden Polynome $H^{(i)}$ sind nach Definition durch $E^{(i)}$ teilbar; der Nullklasse entspricht also die Nullklasse nach $E^{(i)}$, und natürlich gilt auch das Umgekehrte.

Sei jetzt die Norm eines Ideals eine Primfunktion $P^{(i)}$, also mit der Elementarteilerform identisch. Folglich stimmen die Grade der Restklassensysteme nach der Elementarteilerform $P^{(i)}$ und nach $\frakq$ in bezug auf $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ überein; das dem Restklassensystem nach $P^{(i)}$ isomorphe Teilsystem erschöpft also die Restklassen nach $\frakq$; und da dies System keine Nullteiler besitzen kann, wird $\frakq$ Primideal.

Im allgemeinen läßt Satz XII \NFolio{24}{256}sich nicht zu notwendigen und hinreichenden Bedingungen verschärfen, wie weiter unten an Beispielen gezeigt werden wird. Dagegen ist dies der Fall, wenn der Koeffizientenbereich $\mathsf{P}$ ein vollkommener Körper (\S~1, 14.) ist, nach

\srcspaced{Satz XIII.} \emph{Ist der Koeffizientenbereich $\mathsf{P}$ ein vollkommener Körper, so werden Norm und Elementarteilerform eines Primideals Primfunktionen und folglich identisch, Norm und Elementarteilerform eines eigentlichen Primärideals eigentliche Primärfunktionen. Die Bedingung, daß die Elementarteilerform Primfunktion ist, ist also bei vollkommenem Körper eine notwendige und hinreichende für ein Primideal; statt der Elementarteilerform kann in der Bedingung auch die Norm stehen.}

Unter Berücksichtigung von Satz XII wird Satz XIII bewiesen sein, wenn gezeigt ist, daß bei vollkommenem Körper das Ideal Primideal wird, sobald die Elementarteilerform Primfunktion ist; und daß dann die Norm gleich dieser Primfunktion wird. Nun war in Hilfssatz V, \S~3 gezeigt, daß bei vollkommenem Körper die Elementarteilerform eine Primfunktion \emph{erster Art} wird, sobald sie überhaupt Primfunktion ist. Bedeutet daher $(\mR)$ den durch Adjunktion von $(x_i)$ zu $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ entstandenen Restklassenkörper $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ nach $P^{(i)}$, so wird $(x_i)$ Nullstelle der Primfunktion erster Art $(P^{(i)})$, und folglich sind, wie etwa die Lagrangesche Formel zeigt, $(y_1),\ldots,(y_n)$ in $(\mR)$ enthalten. Das nach Hilfssatz VII zu $(\mR)$ isomorphe Teilsystem der Restklassen nach dem betrachteten Ideal $\frakq$ -- wobei es sich nur um Auftreten von Nennern aus $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ handelt -- enthält also die Restklassen $(y_1),\ldots,(y_n)$ und erschöpft folglich das Restklassensystem nach $\frakq$; da es aber als zu $(\mR)$ isomorph keine Nullteiler besitzen kann, wird $\frakq$ Primideal. Der Grad dieses Restklassenkörpers $(\mathfrak{K})$ von $\frakq$ in bezug auf $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ wird gleich dem Grad der Norm von $\frakq$; andererseits wegen des Isomorphismus zu $(\mR)$ gleich dem Grad der Elementarteilerform $P^{(i)}$; somit müssen Norm und Elementarteilerform übereinstimmen.

Bei unvollkommenem Körper läßt Satz XII immerhin noch die Verschärfung zu:

\srcspaced{Satz XIV.} \emph{Ist der Koeffizientenbereich $\mathsf{P}$ ein unvollkommener Körper von der Charakteristik $p$, so wird die Norm eines Primideals die $p^g$-te Potenz der Elementarteilerform; es wird $0\leqq g\leqq(i-1)f$, wo $f$ den Exponenten der Elementarteilerform, $n-i$ die Dimension des Primideals bedeutet.}

Satz XIV kommt auf die Behauptung hinaus, daß der Restklassenkörper $(\mathfrak{K})$ von $\frakp$ vom Grade $p^g$ ($g\geqq0$) in bezug auf den zu $(\mR)$ isomorphen Teilkörper $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ wird. Das wird aber unmittelbar aus den in \S~1, 15. angegebenen Steinitzschen Sätzen folgen, genauer aus

\srcspaced{Hilfssatz VIII.} \emph{Ist $\mathfrak L$ eine endliche Erweiterung des unvollkommenen Körpers $\Omega$ vom reduzierten Grade $r$ und Exponenten $f$, $\mathfrak L_0$ der in $\mathfrak L$ enthaltene Körper erster Art, $\mathfrak M$ ein Zwischenkörper von $\mathfrak L_0$ und $\mathfrak L$, so wird der Grad jedes Elementes aus $\mathfrak L$ in bezug auf $\mathfrak M$ eine Potenz von $p$, wo $p$ die Charakteristik von $\Omega$ bedeutet.}

Denn es gehört die $p^{f'}$-te Potenz ($f'\leqq f$) jedes Elementes $z$ aus $\mathfrak L$ zu $\mathfrak L_0$; somit wird $z$ Nullstelle einer Primfunktion $G(t)=(t-z)^{p^{f'}}$ mit Koeffizienten aus $\mathfrak L_0$. Sei $H(t)=(t-z)^\delta$ die Primfunktion in $\mathfrak M$ mit \NFolio{24}{257}der Nullstelle $z$; dann hat $H(t)$ auch Koeffizienten aus $\mathfrak L_0(z)$ und somit gehören die Koeffizienten von $H(t)$ dem Durchschnittskörper von $\mathfrak M$ und $\mathfrak L_0(z)$ an, also einem Zwischenkörper von $\mathfrak L_0$ und $\mathfrak L_0(z)$. Der Grad von $z$ in bezug auf $\mathfrak M$ wird also gleich dem Grad in bezug auf diesen Zwischenkörper, somit als Teiler von $p^{f'}$ eine Potenz von $p$.

Zum Beweise von Satz XIV ist jetzt nur zu bemerken, daß der Körper $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ vom Grad $r\cdot p^f$ in bezug auf $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ sein muß, wenn $r$ den reduzierten Grad, $f$ den Exponenten von $(\mathfrak{K})$ bedeutet; und daß folglich der in $(\mathfrak{K})$ enthaltene Körper erster Art $(\mathfrak{K}_0)$ Teilkörper von $(\mR')$ sein muß. Denn da es Elemente vom Grade $r\cdot p^f$ in $(\mathfrak{K})$ gibt (\S~1, 15.), muß notwendig $(x_i)$ von diesem Grad sein, da alle Elemente aus $(\mathfrak{K})$ durch Spezialisierung der $t_{\mu\nu}$ in $(x_i)$ entstehen; der Exponent von $(\mathfrak{K})$ stimmt also mit dem Exponenten der Elementarteilerform überein und $(x_i)^{p^f}$ wird vom Grade $r$ und Element von $(\mathfrak{K}_0)$, somit primitives Element von $(\mathfrak{K}_0)$. Da aber $(\mathfrak{K})$ durch Adjunktion endlichvieler Elemente -- etwa $(x_1),\ldots,(x_{i-1})$ -- zu $(\mR')$ entsteht, ergibt die endlich oftmalige Anwendung von Hilfssatz VIII den gewünschten Beweis und zugleich die Abschätzung für $g$.\footnote{Vgl. hierzu die parallel laufenden Überlegungen bei A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, S. 279--298; insbesondere S. 288, wo der entsprechende Satz ohne Beweis ausgesprochen ist.}

Es seien jetzt noch die Beispiele nachgetragen, die zeigen, daß Satz XII sich im allgemeinen nicht über Satz XIV hinaus verschärfen läßt; es handelt sich um ein Primideal, dessen Norm gleich dem Quadrat der Elementarteilerform wird ($g>0$), und um eigentliche Primärideale, deren Elementarteilerform Primfunktionen werden; letzteres Beispiel zeigt zugleich, daß hier kein Analogon zu Satz XIV besteht, sondern daß die Norm eine beliebige Potenz der Elementarteilerform werden kann.

Der Koeffizientenbereich $\mathsf{P}$ entstehe durch Adjunktion zweier Unbestimmten $\lambda,\mu$ zu dem Körper der Restklassen modulo $2$, sei also ein unvollkommener Körper von der Charakteristik zwei. Es handle sich um das Ideal
$
 \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu)
$,
das Primideal sein muß, da das Restklassensystem $(\bar{\mathfrak{K}})$ dem Körper $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$ \NFolio{24}{258}isomorph wird. $(\bar{\mathfrak{K}})$ wird vom vierten Grad in bezug auf $(\bar{\mathsf{P}})$, vom reduzierten Grad $r=1$, vom Exponenten $f=2\Sic{196}$; die Elementarteilerform $P^{(2)}$ wird also zweiten Grades, die Norm vierten Grades und somit Quadrat von $P^{(2)}$, wie auch die Moduldarstellung (3), \S~1, 5. leicht nachrechnen läßt; es kommt
$
 P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda)
$
oder auch nach geeigneter Multiplikation:
$
 x_2^2+(t_{12}^2\lambda+t_{22}^2\mu)
$.

Es entstehe jetzt $\mathsf{P}$ durch Adjunktion der einen Unbestimmten $\lambda$ zu dem Körper der Restklassen modulo $2$, und es werde das Ideal
$
 \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2)
$
zugrunde gelegt. Als Elementarteilerform kommt durch die Spezialisierung $\mu=\lambda$ aus der oben angegebenen:
$
 P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2)
$,
also eine Primfunktion, da $t_{12}=(0)$, $t_{22}=(1)$ zu der Primfunktion $x_2^2+\lambda$ führt. $\bar{\frakq}$ wird aber eigentlich primär, da es $(y_1+y_2)^2$, aber nicht $(y_1+y_2)$ enthält. Die Norm muß gleich dem Quadrat, also gleich der $p$-ten Potenz, von $P^{(2)}$ werden, da die Anzahl der in bezug auf $\mathsf{P}$ linear unabhängigen Restklassen von $\bar{\frakq}$ gleich vier beträgt.

Daß dies letztere Analogon zu Satz XIV nicht immer erfüllt ist, zeige folgendes Beispiel: $\mathsf{P}$ entstehe durch Adjunktion der Unbestimmten $\lambda$ zu dem Restklassenkörper modulo $3$; es werde
$
 \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2)
$
zugrunde gelegt, so daß es sich also wie oben um ein eigentliches Primärideal handelt. Die Elementarteilerform wird -- unter Berücksichtigung, daß auch $y_2^3+\lambda$ durch $\bar{\frakq}$ teilbar -- gleich
$
 P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3
$,
 also Primfunktion; die Norm wird aber gleich dem Quadrat von $P^{(2)}$, da es sich um sechs linear unabhängige Restklassen nach $\bar{\frakq}$ handelt. Es tritt hier also nicht die $p^g$-te Potenz der Elementarteilerform auf.

Das erste Beispiel zeigt, daß bei unvollkommenem Körper als Koeffizientenbereich genau wie in algebraischen Zahlkörpern Primideale von höherem als dem ersten Grad auftreten können, wo $p^g$ als Grad des Primideals zu bezeichnen ist. Die weiteren Beispiele sind als Analogon zu Verzweigungsidealen aufzufassen, also dazu, daß eine Primzahl durch eine höhere Potenz eines Primideals, durch ein Primärideal teilbar wird; denn wie in Anmerkung~$^{10)}$ gezeigt, entspricht die Elementarteilerform der kleinsten ganzen rationalen Zahl, die durch ein Ideal in einem algebraischen Zahlkörper teilbar wird.

\subsection*{\S~7. Absolute Primideale.}

Ein Primideal mit Koeffizienten aus $\mathsf{P}$ wird als \emph{absolutes Primideal} bezeichnet, wenn es Primideal bleibt in dem algebraisch abgeschlossenen Körper $\mathsf{A}$, zu dem $\mathsf{P}$ sich erweitern läßt\footnote{Ein algebraisch abgeschlossener Körper ist bekanntlich ein solcher, in dem jedes Polynom \emph{einer} Unbestimmten in Linearfaktoren zerfällt. Existenz und wesentliche Eindeutigkeit des zu einem beliebigen Körper gehörenden algebraisch abgeschlossenen Körpers bei Steinitz.}. Entsprechend heißt eine Primfunktion ${P}$ mit Koeffizienten aus $\mathsf{P}$ \emph{absolute Primfunktion -- absolut irreduzibles Polynom} --, wenn ${P}$ \NFolio{24}{259}Primfunktion in $\mathsf{A}$ bleibt. Die Charakterisierung der absoluten Primideale wird geleistet durch

\srcspaced{Satz XV.} \emph{Eine notwendige und hinreichende Bedingung für ein absolutes Primideal besteht darin, daß seine Elementarteilerform -- die als ganz und primitiv in den $u$ vorausgesetzt werden darf -- eine absolute Primfunktion als Polynom der $x$ und $u$ wird. Die Elementarteilerform wird mit der Norm identisch, so daß die Bedingung sich auch für die Norm aussprechen läßt.}

Zum Beweise ist vorerst zu bemerken, daß allgemein Norm und Elementarteilerform bei algebraischer Erweiterung des Koeffizientenbereichs erhalten bleiben. Denn die einzelnen Faktoren $R^{(i)}$ bzw. $E^{(i)}$ sind definiert als größte gemeinsame Teiler im Polynomsinn, eine Eigenschaft, die bei algebraischer Erweiterung des Koeffizientenbereichs erhalten bleibt. Es bleibt also $P^{(i)}$ auch Elementarteilerform von $\frakp$ beim Übergang von $\mathsf{P}$ zu $\mathsf{A}$, also beim Übergang zu einem vollkommenen Körper als Koeffizientenbereich; denn jeder algebraisch abgeschlossene Körper ist vollkommen, wie die Definition unmittelbar zeigt. Nach Satz XIII ist daher eine notwendige und hinreichende Bedingung für $\frakp$ als absolutes Primideal, daß $P^{i)}\Sic{197}$ Primfunktion in bezug auf $\mathsf{A}(u)$ wird; also absolute Primfunktion als Polynom der $x$ und $u$, wenn $P^{(i)}$ als ganz und primitiv in den $u$ vorausgesetzt wird. Zugleich wird $P^{(i)}$ nach Satz XIII auch mit der Norm von $\frakp$ identisch, sobald $\mathsf{A}$ als Koeffizientenbereich zugrunde gelegt wird; also gilt nach dem oben Bemerkten das gleiche auch bei Zugrundelegung von $\mathsf{P}$, womit Satz XV bewiesen ist.

Für \emph{absolute Primfunktionen} ${P}$ mit Koeffizienten aus einem (endlichen) algebraischen Zahlkörper $\mathfrak K$ gilt nun der Satz\footnote{A. Ostrowski: a. a. O. (Anm.~$^{21)}$); Hilfssatz S. 296. -- Einfacherer Beweis bei E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), S. 26--33, Nr. 7.}, daß ${P}$ \emph{Primfunktion bleibt, genauer absolute Primfunktion modulo jedes Primideals aus} $\mathfrak K$, \emph{höchstens mit Ausnahme von endlich vielen Primidealen aus} $\mathfrak K$. Die Übertragung dieses Satzes auf absolute Primideale stützt sich auf

\srcspaced{Satz XVI.} \emph{Wird als Koeffizientenbereich an Stelle eines Körpers der Ring $\mathfrak o^*$ aller ganzen algebraischen Zahlen eines (endlichen) algebraischen Zahlkörpers $\mathfrak K$ zugrunde gelegt, so bleibt Norm und Elementarteilerform eines Polynomideals als Norm und Elementarteilerform erhalten modulo jedes Primideals aus $\mathfrak K$, höchstens mit Ausnahme von endlich vielen Primidealen aus $\mathfrak K$.}

Zum Beweise ist der zugrunde gelegte Polynombereich gegenüber \S~1, 1. zu modifizieren. Es bestehe $\bar{\mathfrak{J}}$ \NFolio{24}{260}aus allen Polynomen in $y_1,\ldots,y_n$ mit Koeffizienten aus $\mathfrak o^*$, also ganzen algebraischen Zahlen aus $\mathfrak K$; der Koeffizientenbereich von $\mathfrak{J}$ sei $\mathfrak o^*[u]$, d. h. alle Polynome in $u$ mit Koeffizienten aus $\mathfrak o^*$. Ist $\bar{\frakm}$ ein Ideal in $\bar{\mathfrak{J}}$, so geht es vermöge (1) in ein transformiertes Ideal $\frakm$ in $\mathfrak{J}$ über. Es ist nachzuweisen, daß zur Bildung der Norm nur eine endliche Anzahl von Polynomen aus $\mathfrak o^*[u]$ im Nenner auftritt, woraus Satz XVI direkt folgen wird.

Dazu ist vorerst zu bemerken, daß die Moduldarstellung (3) in \S~1, 5. zur Bildung der Einzelnorm hinauskommt auf eine Reduktion der Potenzen von $x_{i-1}$ modulo einem in $x_{i-1}$ regulären Polynom $C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{niedrigere Glieder}$\footnote{Vgl. dazu H.-N. \S~4.}; dabei dürfen alle Koeffizienten von $C^{(i-1)}$, insbesondere also $U_{i-1}$, als Größen aus $\mathfrak o^*[u]$ angenommen werden. Da es sich um sukzessive Reduktion von $x_1,\ldots,x_{i-1}$ handelt, wird also die in den $x$ ganze Moduldarstellung auch ganz in $\mathfrak o^*[u]$ bis auf Potenzprodukte $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ im Nenner. Das Produkt $U_1U_2\cdots U_n$, aufgefaßt als Polynom in den $u$, definiert aber durch seine Koeffizienten ein Ideal $\mathfrak r^*$ aus $\mathfrak K$, das mithin nur durch endlich viele Primideale aus $\mathfrak K$ teilbar wird. Nimmt man $\frakp^*$ verschieden von diesen endlich vielen an, und legt als Koeffizientenbereich den Restklassenkörper nach $\frakp^*$ zugrunde, so bleibt also die ursprüngliche Moduldarstellung erhalten, indem nur jede Zahl aus $\mathfrak o^*$ durch ihre Restklasse nach $\frakp^*$ ersetzt wird.

Es lassen sich ferner Norm und Elementarteilerform, da sie nur bis auf Faktoren aus $\mathfrak o^*[u]$ bestimmt sind, auch in bezug auf $\mathfrak o^*[u]$ durch $\frakm$ teilbar annehmen. Sei bei dieser Annahme etwa $R^{(i)}=V_i(u)x_i^{l}+\hbox{niedrigere Glieder}$, so daß bei der Teilbarkeit aller $\rho$-reihigen Determinanten des durch $C^{(i-1)}$ bestimmten Moduls $\mathfrak M_{i-1}^*$ vom Rang $\rho$ nur Potenzen von $V_i$ außer den $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ im Nenner auftreten. Wählt man daher $\frakp^*$ auch noch verschieden von den endlich vielen Primidealen aus $\mathfrak K$, die in dem durch $V_1V_2\cdots V_n$ bestimmten Ideal aus $\mathfrak K$ aufgehen, so bleibt $R^{(i)}$ gemeinsamer Teiler dieser Determinanten bei Zugrundelegung des Restklassenkörpers nach $\frakp^*$ als Koeffizientenbereich und der Rang von $\mathfrak M_{i-1}^*$ bleibt erhalten, da $C^{(i)}$ eine $\rho$-reihige Determinante aus $\mathfrak M_{i-1}^*$ war.
Schließlich ist $\frakp^*$ noch so zu wählen, daß $R^{(i)}$ jeweils größter gemeinsamer Teiler bleibt. Es durchlaufe $D^{(i)}$ alle $\rho$-reihigen Determinanten aus $\mathfrak M_{i-1}^*$, so daß nach Voraussetzung $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$ kommt, wo also \NFolio{24}{261}die $T^{(i)}$ keinen gemeinsamen, $x$ enthaltenden Teiler im Polynomsinn besitzen. Folglich enthält das aus allen $T^{(i)}$ abgeleitete Ideal ein Polynom $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{niedrigere Glieder},\ W_i\ne0$; daß dabei $G^{(i+1)}$ als regulär in $x_{i+1}$ angenommen werden darf, zeigt die Zusammensetzung der Transformation (1) mit einer solchen von $x_{i+1},\ldots,x_n$ mit neuen Unbestimmten als Koeffizienten. Wählt man also $\frakp^*$ auch noch verschieden von den endlich vielen Primidealen, die in dem durch $W_1W_2\cdots W_n$ bestimmten Ideal aus $\mathfrak K$ aufgehen, so bleibt bei Zugrundelegung des Restklassenkörpers nach $\frakp^*$ als Koeffizientenbereich tatsächlich $R_\frakm$ als Norm erhalten. Ganz entsprechend läßt sich $\frakp^*$ weiter noch so wählen, daß auch $E_\frakm$ als Elementarteilerform erhalten bleibt; Satz XVI ist damit bewiesen.

Aus Satz XV und XVI folgt als \emph{Verallgemeinerung des Satzes über die absoluten Primfunktionen} und unter Benutzung dieses Satzes

\srcspaced{Satz XVII.} \emph{Ist $\frakp$ ein absolutes Primideal mit ganzen Zahlen aus einem (endlichen) algebraischen Zahlkörper $\mathfrak K$ als Koeffizienten, so bleibt $\frakp$ Primideal, genauer absolutes Primideal modulo jedes Primideals aus $\mathfrak K$, höchstens mit Ausnahme von endlicn\Sic{198} vielen Primidealen aus $\mathfrak K$.}

Zum Beweise sei die Norm $R_\frakp$ von $\frakp$ wie in Satz XVI so gewählt, daß sie auch in bezug auf $\mathfrak o^*[u]$ durch $\frakp$ teilbar wird; es wird dann
$R_\frakp=T(u)P^{(i)}(x)$, wo $P^{(i)}(x)$ als ganz und primitiv in den $u$ angenommen werden darf. $P^{(i)}$ wird folglich nach Satz XV, aufgefaßt als Polynom in $u$ und $x$ mit Koeffizienten aus $\mathfrak K$, eine absolute Primfunktion. Nach dem Satz über die absoluten Primfunktionen behält $P^{(i)}$ diese Eigenschaft modulo jedes Primideals aus $\mathfrak K$, höchstens mit Ausnahme von endlich vielen Primidealen aus $\mathfrak K$. Wählt man also $\frakp^*$ verschieden von diesen endlich vielen Primidealen, und nach Satz XVI noch verschieden von endlich vielen weiteren Primidealen aus $\mathfrak K$, so wird $P^{(i)}$ -- dessen Koeffizienten aus $\mathfrak o^*$ durch die entsprechenden Restklassen nach $\frakp^*$ zu ersetzen sind -- Norm von $\frakp$ bei Zugrundelegung des Restklassenkörpers nach $\frakp^*$ als Koeffizientenbereich $\mathsf{P}$, und diese Norm wird absolute Primfunktion. Bei Zugrundelegung von $\mathsf{P}$ als Koeffizientenbereich bleibt also $\frakp$ nach Satz XV absolutes Primideal, womit Satz XVII bewiesen ist.

\begin{center}
Göttingen, 8. Mai 1923.\\[1em]
(Eingegangen am 9. 3. 1923.)
\end{center}

\PaperStart{25}{1924}{Eliminationstheorie und Idealtheorie}\NFolio{25}{116}
\section*{Eliminationstheorie und Idealtheorie.}

\begin{center}
J. Ber. d. DMV 33 (1924), S. 116--120
\end{center}

\setcounter{footnote}{0}

\begin{center}
Vortrag, gehalten in Marburg am 25. September 1923.\srcfn{1)}{Ausführliche Darstellung und Literaturangaben Math. Ann. 90 und in einer demnächst erscheinenden Arbeit.}\\[0.5em]
Von \textsc{Emmy Noether} in Göttingen.
\end{center}

Ich möchte im folgenden zeigen, wie sich die Eliminationstheorie ganz parallellaufend der Theorie der Nullstellen bei Polynomen einer Veränderlichen aufbauen läßt; und zwar beruht dieser Aufbau auf einer Verbindung der von \emph{Hentzelt} gegebenen Eliminationstheorie mit den Methoden der Körpertheorie, wie sie \emph{Steinitz}, und der Idealtheorie, wie ich sie selbst entwickelt habe.

Ich will die Fragestellung zuerst im Fall der Polynome einer Veränderlichen skizzieren. Als Koeffizientenbereich sei ein für allemal ein fester Körper $P$ zugrunde gelegt, auf den sich die Begriffe Primfunktion usw. beziehen. Dabei darf $P$ als abstrakt definiert im Steinitzschen Sinn angenommen werden, kann aber natürlich im Spezialfall mit dem Körper der rationalen Zahlen oder dem Körper aller komplexen Zahlen -- nach der in der Eliminationstheorie früher allgemein üblichen Annahme -- zusammenfallen. Die Theorie der Nullstellen zerfällt nun bei Polynomen einer Veränderlichen in vier Schritte:

1. \emph{Der Zerlegungssatz}, der die Zurückführung der Fragestellung auf eine solche für Primfunktionen -- in $P$ irreduzible Polynome -- gestattet. Denn aus
\[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\]
-- wo die $p(x)$ verschiedene Primfunktionen, die $q(x)$ also \glqq{}größte Primärfunktionen\grqq{} bedeuten -- folgt, daß $a(x)$ in allen und nur den Nullstellen der Primfunktionen $p(x)$ verschwindet.

2. \emph{Die Konstruktion des Nullstellenkörpers für eine Primfunktion $p(x)$.} Ein solcher Nullstellenkörper $\mathfrak K=P(\alpha)$ -- wo $\alpha$ eine Nullstelle von $p(x)$ bedeutet -- läßt sich nach \emph{Steinitz} stets konstruieren als ein dem Restklassenkörper $(\mathfrak K)$ von $p(x)$ isomorpher Erweiterungskörper von $P$. \NFolio{25}{117}Umgekehrt wird jeder in einem Erweiterungskörper von $P$ gelegene Nullstellenkörper dem Restklassenkörper $(\mathfrak K)$ isomorph; Nullstellenkörper und Restklassenkörper sind also abstrakt identisch.

3. \emph{Die Zerlegung von $p(x)$ in Linearfaktoren in dem durch $p(x)$ bestimmten Galoisschen Körper.} Durch Wiederholung der unter 2. gegebenen Konstruktion kommt man zu dem im wesentlichen eindeutig bestimmten Galoisschen Körper $P(\alpha_1,\ldots,\alpha_m)$, der gerade ausreicht, damit $p(x)$ in Linearfaktoren zerfällt.

4. \emph{Die Bedeutung der Multiplizität für das ursprüngliche Polynom $a(x)$.} Nach 1., 2., 3. ist für ein beliebiges Polynom $a(x)$ die Frage nach den Nullstellen und die entsprechende Zerlegung in Linearfaktoren erledigt. Als Multiplizität kann dabei der Grad der einzelnen Primärfunktion $q(x)$ -- also die Anzahl der inbezug auf $P$ linear unabhängigen Restklassen nach $q(x)$ -- angesehen werden; denn im Falle des algebraisch abgeschlossenen Koeffizientenbereichs $P$, wo die $p(x)$ linear werden, kommt diese Anzahl gerade auf die Vielfachheit der Nullstellen hinaus.

Ich gehe jetzt zur allgemeinen Eliminationstheorie über, lege also den Bereich $\mathfrak{J}$ aller Polynome in $x_1,\ldots,x_n$ mit Koeffizienten aus $P$ zugrunde; die Eliminationstheorie läßt sich dann definieren als die \emph{Theorie der Nullstellen eines Ideals} aus diesem Polynombereich. Unter einem Ideal $\mathfrak a$ verstehe ich dabei wie üblich ein System von Polynomen derart, daß neben $f$ und $g$ auch $f-g$, neben $f$ auch $Af$ zu $\mathfrak a$ gehört, unter $A$ ein beliebiges Polynom aus $\mathfrak{J}$ verstanden. Unter Nullstelle von $\mathfrak a$ verstehe ich jedes einem Erweiterungskörper von $P$ angehörige Wertsystem $\alpha_1,\ldots,\alpha_n$ derart, daß $f(\alpha)$ verschwindet für jedes dem Ideal angehörende Polynom $f$. Bedeutet $f_1,\ldots,f_t$ eine stets existierende Idealbasis von $\mathfrak a$ -- gilt also $f=A_1f_1+\cdots+A_tf_t$ für jedes $f$ aus $\mathfrak a$ --, so sind die Nullstellen von $\mathfrak a$ offenbar identisch mit den Nullstellen von $f_1,\ldots,f_t$; da sich umgekehrt jedes System von endlich vielen Polynomen als Basis des daraus abgeleiteten Ideals auffassen läßt, so ist die oben für die Eliminationstheorie gegebene Definition der Nullstellen identisch mit der gewöhnlich üblichen, vermeidet aber die Schwierigkeit, die in der willkürlichen Auszeichnung einer Basis liegt. Für Polynome einer Veränderlichen, wo es sich nur um Hauptideale handelt, tritt diese Schwierigkeit nicht auf, da das Basispolynom bis auf eine Einheit -- Größe aus $P$ als Faktor -- eindeutig bestimmt ist; doch wird die Idealauffassung auch dort eine genauere Einsicht ergeben.

Die Eliminationstheorie zerfällt nun entsprechend dem Fall einer Veränderlichen in vier Schritte:

I. \emph{Der Zerlegungssatz} -- \NFolio{25}{118}die Darstellung eines Ideals durch größte primäre Komponenten --, der die Zurückführung der Fragestellung auf eine solche für Primideale gestattet. Dabei heißt ein Ideal Primideal, wenn es nur dann in einem Produkt aufgeht, wenn es in mindestens einem Faktor aufgeht; \protect\Example{80}Primärideal, wenn es in mindestens einem Faktor oder einer Potenz jedes Faktors aufgeht. Zu jedem Primärideal $\mathfrak q$ gibt es ein und nur ein zugehöriges Primideal $\mathfrak p$, das Teiler von $\mathfrak q$ ist und von dem eine Potenz durch $\mathfrak q$ teilbar wird. Es gilt die Darstellung als kleinstes gemeinsames Vielfaches:
\[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\]
Dabei sind die $\mathfrak q$ größte primäre Komponenten; d. h. jedes $\mathfrak q$ ist primär, aber das kleinste gemeinsame Vielfache irgendzweier $\mathfrak q$ ist nichtprimär. Außerdem darf ohne Beschränkung der Allgemeinheit angenommen werden, daß kein $\mathfrak q$ im kleinsten gemeinsamen Vielfachen der übrigen aufgeht, daß also kein $\mathfrak q$ einfach weggelassen werden kann; die $\mathfrak p$ sind die zugehörigen Primideale der $\mathfrak q$. Nun sind zwar nicht die $\mathfrak q$, wohl aber -- und darin liegt das Analogon zum Fall einer Veränderlichen -- ihre zugehörigen Primideale $\mathfrak p$ eindeutig durch $\mathfrak a$ bestimmt; und da jedes $\mathfrak p$ ein Teiler von $\mathfrak a$ ist, und umgekehrt ein Potenzprodukt der $\mathfrak p$ durch $\mathfrak a$ teilbar wird, so stimmen also die Nullstellen des Ideals mit denen seiner zugehörigen Primideale überein.

II. \emph{Die Konstruktion des Nullstellenkörpers für ein Primideal $\mathfrak p$.} Die Restklassen nach einem Primideal bilden nach Definition einen Ring ohne Nullteiler, der mindestens ein vom Nullelement verschiedenes Element enthält, sobald $\mathfrak p$ vom Einheitsideal verschieden ist; durch Quotientenbildung kann dieser Ring also zum Restklassenkörper $(\mathfrak K)$ von $\mathfrak p$ erweitert werden. Es läßt sich stets ein zu $(\mathfrak K)$ isomorpher Erweiterungskörper $\mathfrak K$ von $P$ konstruieren, der Nullstellenkörper von $\mathfrak p$ wird; d. h. es wird $\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$, wo $\alpha_1,\ldots,\alpha_n$ eine Nullstelle von $\mathfrak p$ bedeutet. $\mathfrak K$ ist dabei vom Transzendenzgrad $k(0\leqq k<n)$ inbezug auf $P$, enthält also $k$ inbezug auf $P$ algebraisch unabhängige Elemente, während je $(k+1)$ Elemente algebraisch abhängig inbezug auf $P$ werden. Umgekehrt wird jeder in einem Erweiterungskörper von $P$ gelegene Nullstellenkörper vom Transzendenzgrad $k$ dem Restklassenkörper $(\mathfrak K)$ isomorph; Nullstellenkörper vom Transzendenzgrad $k$ und Restklassenkörper sind also abstrakt identisch.

III. \emph{Zerlegung der Norm von $\mathfrak p$ in Linearfaktoren in dem durch $\mathfrak p$ bestimmten Galoisschen Körper.} Nimmt man die Veränderlichen $x_1,\ldots,x_n$ aus ursprünglichen Veränderlichen $y_1,\ldots,y_n$ durch lineare Transformation mit Unbestimmten als Koeffizienten erzeugt an, so kann man den Nullstellenkörper $\mathfrak K$ vom Transzendenzgrad $k$ als endlichen algebraischen Erweiterungskörper von $P(x_{i+1},\ldots,x_n)$ auffassen $(k=n-i)$. \NFolio{25}{119}Man kann somit zum Galoisschen Körper $\overline{\mathfrak K}$ inbezug auf $P(x_{i+1},\ldots,x_n)$ übergehen, in dem die Primfunktion $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$ mit der Nullstelle $\alpha_i$ in Linearfaktoren zerfällt. Diese Primfunktion $P^{(i)}$ spielt, wenn man zu den ursprünglichen Veränderlichen $y$ zurückgeht, die Rolle der Fundamentalgleichung; denn $\alpha_i$ wird gleich der Fundamentalform $u_1\beta_1+\cdots+u_n\beta_n$, wo $\beta$ ein Nullstellensystem in den $y$ bedeutet, das von den Parametern $x_{i+1},\ldots,x_n$ algebraisch abhängt; die Zerlegung in Linearfaktoren ergibt also das Produkt über alle Nullstellen. Die Primfunktion $P^{(i)}$ oder eine Potenz davon läßt sich aber auch als Norm $N(\mathfrak p)$ von $\mathfrak p$ auffassen, indem man $\mathfrak p$ als Modul aus Linearformen in den Potenzprodukten von $x_1,\ldots,x_{i-1}$ betrachtet, $P(x_{i+1},\ldots,x_n)$ an Stelle von $P$ als Koeffizientenbereich zugrundelegt und die Norm als Produkt über alle Elementarteiler -- von denen nur endlich viele von der Einheit verschieden sind -- definiert. Bei vollkommenem Körper $P$ als Koeffizientenbereich wird dabei stets $N(\mathfrak p)$ gleich $P^{(i)}$, bei unvollkommenem Körper kann als Norm eine Potenz von $P^{(i)}$ auftreten.

IV. \emph{Die Norm des ursprünglichen Ideals und die Bedeutung der Multiplizität.} Faßt man entsprechend das Ideal $\mathfrak a$ sukzessive als Modul aus Linearformen in den Potenzprodukten von $x_1,\ldots,x_{i-1}$ auf $(i=1,2,\ldots n)$, so läßt sich zeigen, daß dieser Modul bei Zugrundelegung von $P(x_{i+1},\ldots,x_n)$ jeweils nur endlich viele von der Einheit verschiedene Elementarteiler besitzt, eine Endlichkeitsbedingung, die sich als Folge der Existenz der Idealbasis ergibt. Das Produkt über diese jeweils endlich vielen Elementarteiler ergibt die Einzelnormen; die Norm $N(\mathfrak a)$ ist als Produkt aller Einzelnormen definiert. Die größten primären Faktoren $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$ von $N(\mathfrak a)$ entsprechen eineindeutig den zugehörigen Primidealen $\mathfrak p$ von $\mathfrak a$, derart, daß $Q^{(i)}$ eine Potenz von $P^{(i)}$ wird, wo $P^{(i)}$ (oder gegebenenfalls eine Potenz von $P^{(i)}$) die Norm $N(\mathfrak p)$ von $\mathfrak p$ bedeutet. Somit kommt eine Zerlegung
\[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r,
\]
-- wo gegebenenfalls $N(\mathfrak p)$ durch den höchsten Elementarteiler $E(\mathfrak p)=P^{(i)}$ zu ersetzen ist -- und damit ist nach I, II, III für alle Nullstellen von $\mathfrak a$ die Zerlegung der Norm in Linearfaktoren geleistet. Als Multiplizität der dem einzelnen Primideal $\mathfrak p$ von $\mathfrak a$ entsprechenden Nullstellen kann der Grad von $Q^{(i)}$ angesehen werden, der sich als Anzahl von inbezug auf $P(x_{i+1},\ldots,x_n)$ linear unabhängigen Restklassen deuten läßt. Und zwar handelt es sich um die Restklassen gewisser durch $\mathfrak p$ und die Primideale höherer Dimension eindeutig bestimmten isolierten Komponenten der Zerlegung, nämlich die Restklassen des Grundideals $(i-1)$-ter Stufe nach der durch $\mathfrak p$ bestimmten Komponente des Grundideals $i$-ter \NFolio{25}{120}Stufe; letztere Komponente besitzt $\mathfrak p$ und alle Primideale höherer Dimension als zugehörige Primideale, ersteres nur die Primideale höherer Dimension.

Eine volle \emph{Einordnung des Falles einer Veränderlichen} ergibt sich, wenn man auch hier zum Hauptideal übergeht. Die unter 1. gegebene Zerlegung zerfällt dann -- je nach der Auffassung von $a(x)$ als Basispolynom oder Norm -- in zwei getrennte: in die Darstellung des Hauptideals als kleinstes gemeinsames Vielfaches größter primärer Komponenten nach I, was hier auf eine Darstellung als Potenzprodukt von Primidealen hinauskommt; oder in die Zerlegung der Norm als Potenzprodukt der Normen der einzelnen Primideale nach IV. Bei der Konstruktion des Nullstellenkörpers nach 2. handelt es sich in Wirklichkeit um den Nullstellenkörper des durch $p(x)$ definierten Primideals, während in 3. die Norm in Linearfaktoren zerlegt wird. Die Definition der Multiplizität nach 4. ordnet sich der in IV. gegebenen unter, da das Grundideal nullter Stufe gleich dem Einheitsideal, das Grundideal erster Stufe aber bei einer Veränderlichen schon gleich dem Ideal selbst wird.

Die \emph{Einordnung in die übliche Eliminationstheorie} ist dadurch gegeben, daß der Norm des Ideals Resultantenbedeutung zukommt; bei dieser Auffassung wird somit das alte Problem der Eliminationstheorie zu einem Teil der Idealtheorie des Polynombereichs, und zwar zu demjenigen Teil, der neben den Zerlegungssätzen der Ideale auch die Zerlegung ihrer Normen und den Zusammenhang beider Zerlegungen behandelt.

\begin{center}
(Eingegangen am 19. 10. 1923.)
\end{center}

\PaperStart{26}{1924}{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper}\NFolio{26}{102}
\section*{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper.}

\begin{center}
J. Ber. d. DMV 33 (1924), S. 102
\end{center}

4. E. \srcspaced{Noether}, Göttingen: \srcspaced{Abstrakter Aufbau der Idealtheorie im algebraischen Zahlkörper.}

Es wurden die abstrakten Eigenschaften angegeben, die der Idealtheorie im algebraischen Zahlkörper vollständig äquivalent sind und die somit alle Ringe charakterisieren, welche eine solche Idealtheorie besitzen. Es sind das die Ringe mit \protect\Example{15}Einheitselement und ohne Nullteiler, in denen der \protect\Example{14}Doppelkettensatz gilt -- jede \protect\Example{100}Teilerkette aus Idealen bricht im Endlichen ab, ebenso jede \protect\Example{109}Vielfachenkette modulo jedem vom Nullideal verschiedenen Ideal -- und die algebraisch ganz abgeschlossen in bezug auf ihren Quotientenkörper sind. Läßt man die letztere Annahme fallen, so ergeben sich Sätze über die Idealtheorie in einer endlichen Ordnung, die sich zum Teil schon ohne Beweis bei \srcspaced{Dedekind} (3. Aufl.) finden.

Eine ausführliche Darstellung wird in den Mathematischen Annalen erscheinen.

\PaperStart{27}{1925}{Hilbertsche Anzahlen in der Idealtheorie}\NFolio{27}{101}
\section*{Hilbertsche Anzahlen in der Idealtheorie.}

\begin{center}
J. Ber. d. DMV 34 (1925), S. 101
\end{center}

--- E. \srcspaced{Noether}: Hilbertsche Anzahlen in der Idealtheorie. Unter Hilbertschen Anzahlen werden allgemein solche Zahlen verstanden, die sich auf die Abzählung von Restklassen der Ideale beziehen. Hilbert selbst hat in seiner \glqq{}\protect\Example{7}charakteristischen Funktion\grqq{} eine Funktion gegeben, die für die Ideale des Polynombereichs jeweils von einer gewissen Schranke an die genaue Anzahl linear unabhängiger Restklassen liefert. Für die niedrigeren Gradzahlen hat Macaulay diese Funktion durch eine erzeugende Funktion ergänzt, die Ostrowski explizit auswerten konnte. Macaulay hat aber auch noch Anzahlen anderer Art angegeben, die sich als für die allgemeine Idealtheorie am wesentlichsten erwiesen haben, da sie sich abstrakt fassen lassen. Entsprechend den allgemeinen Zerlegungssätzen genügt die Definition für Primärideale $\mq$. Es handelt sich um die Anzahl linear unabhängiger Restklassen in bezug auf den Restklassenkörper des zugehörigen Primideals $\mpideal$. Diese Anzahlen zerfallen in Teilsysteme, die jeweils durch die Zahl der irreduziblen Komponenten von $\mq,\mq/\mpideal,\mq/\mpideal^2,\ldots$ gegeben sind. Die Anzahl des $i$-ten Teilsystems ist auch charakterisiert durch die Gliederanzahl einer Kompositionsreihe, die von $\mq/\mpideal^i$ nach $\mq/\mpideal^{i-1}$ läuft. Die Gesamtkompositionsreihe und ihre Hilbertschen Anzahlen bilden das Äquivalent für die im allgemeinen Fall -- z. B. in den endlichen Ordnungen eines algebraischen Zahlkörpers -- nicht mehr gültige Darstellung der Primärideale als Potenzen von Primidealen.

\PaperStart{28}{1925}{Gruppencharaktere und Idealtheorie}\Example{38}\NFolio{28}{144}
\section*{Gruppencharaktere und Idealtheorie.}

\begin{center}
J. Ber. d. DMV 34 (1925), S. 144
\end{center}

3. E. \srcspaced{Noether}, Göttingen: \srcspaced{Gruppencharaktere und Idealtheorie.}

Die Frobeniussche Theorie der Gruppencharaktere -- also der Darstellung endlicher Gruppen -- wird aufgefaßt als Idealtheorie eines vollständig reduzibeln Ringes, des Gruppenringes. Es werden daher allgemein die Isomorphiesätze bei der additiven Zerlegung eines vollständig reduzibeln Ringes entwickelt; die Darstellung als direkte Summe direkt unzerlegbarer, einfacher Ideale ist bis auf Isomorphie eindeutig, und die zu demselben zweiseitigen Ideal gehörigen unzerlegbaren einseitigen Ideale sind unter sich isomorph. Faßt man daher isomorphe Ideale in eine Klasse zusammen, so gibt es soviel verschiedene unzerlegbare Idealklassen wie zweiseitig unzerlegbare Ideale.

In der Spezialisierung auf vollständig reduzible Systeme hyperkomplexer Größen -- insbesondere auf den Gruppenring -- entsprechen unzerlegbare Idealklassen und irreduzible Darstellungsklassen sich gegenseitig eindeutig. Es entsprechen sich weiter zweiseitig unzerlegbare Ideale und Charaktere; und die Anzahl der additiven unzerlegbaren Komponenten eines zweiseitigen Ideals ist gleich dem Rang der unzerlegbaren Ideale. Damit ist aber die Frobeniussche Theorie eingeordnet.

Eine ausführliche Darstellung soll in den Math. Ann. erscheinen.

\PaperStart{29}{1926}{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik p}\NFolio{29}{28}
\section*{Der Endlichkeitssatz der Invarianten endlicher linearer Gruppen der Charakteristik $p$.}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926, S. 28--35
\end{center}

\setcounter{footnote}{0}

\begin{center}
Von\\[0.5em]
\textbf{Emmy Noether} in Göttingen.\\[1em]
Vorgelegt von R. \srcspaced{Courant} in der Sitzung vom 30. Juli 1926.
\end{center}

Ich zeige im folgenden, daß der bekannte Endlichkeitssatz der Invarianten endlicher Gruppen linearer Substitutionen\PairedNote{de-p29-p28-n1}{1)}{Für einen elementaren Endlichkeitsbeweis vergl. E. \srcspaced{Noether}, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann., 77 (1916), S. 89--92.} erhalten bleibt, wenn als Koeffizientenbereich statt eines gewöhnlichen Zahlkörpers ein beliebiger Körper -- also insbesondere der Charakteristik $p$\PairedNote{de-p29-p28-n2}{2)}{Für die Begriffe der Körpertheorie vergl. E. \srcspaced{Steinitz}, Algebraische Theorie der Körper. J. f. M., 137 (1910), S. 167--309. Charakteristik in \S~4, Wurzelkörper in \S~12, Quotientenkörper in \S~3.} zugrunde gelegt wird. Dabei versagen aber die bekannten Endlichkeitsbeweise, sobald die Ordnung der Gruppe durch $p$ teilbar wird; es müssen tieferliegende arithmetische Tatsachen herangezogen werden, nämlich das folgende bisher nur für Charakteristik Null bekannte

\srcspaced{Endlichkeitskriterium}\PairedNote{de-p29-p28-n3}{3)}{Vergl. E. \srcspaced{Noether}, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver., 32 (1923), S. 177--184, Nr. 3, Satz 4 und die dort angegebene Literatur. Im letzten Satz des Kriteriums steht dort fälschlich \glqq{}Modulbasis inbezug auf $\mathfrak R$\grqq{} (Fundamentalsystem der ganzen Größen) statt \glqq{}inbezug auf einen gewissen Unterring von $\mathfrak R$\grqq{}.}: Ein Integritätsbereich $\mathfrak J$ aus Polynomen -- allgemeiner aus rationalen Funktionen -- mit Koeffizienten aus einem Körper, ist dann und nur dann ein endlicher, wenn in $\mathfrak J$ ein endlicher Unterring $\mathfrak R$ enthalten ist derart, daß $\mathfrak J$ algebraisch ganz von $\mathfrak R$ abhängt. Jede Integritätsbasis von $\mathfrak R$ wird dann durch eine Modulbasis von $\mathfrak J$ inbezug auf einen gewissen Unterring von $\mathfrak R$ zu einer Integritätsbasis von $\mathfrak J$ ergänzt.

Dieses Kriterium -- das an sich von selbständigem Interesse ist -- beruht auf der Existenz der Rationalbasis und auf der Tatsache, daß der \protect\Example{101}Teilerkettensatz erhalten \NFolio{29}{29}bleibt beim Übergang zu den ganzen Größen einer endlichen Erweiterung. Dieser zweite Satz ist in der vorangehenden Note von \srcspaced{Artin} und v. d. \srcspaced{Waerden} für beliebige Charakteristik bewiesen nur unter Zugrundelegung einer gewissen, im Fall der endlichen Gruppen erfüllten Endlichkeitsvoraussetzung für den ursprünglichen Bereich (der Wurzelring stellt eine endliche Erweiterung dar). Für die Existenz der Rationalbasis gebe ich einen für beliebige Körper als Koeffizientenbereich giltigen Beweis; damit kann ich das Endlichkeitskriterium unter der obigen Einschränkung beweisen.

Daß für Invarianten endlicher Gruppen das Endlichkeitskriterium erfüllt ist, beruht auf dem Prinzip der symmetrischen Funktionen. Während aber bei Charakteristik Null die Koeffizienten der \srcspaced{Galois}'schen Resolvente schon die Integritätsbasis liefern, erzeugen sie im allgemeinen Fall nur den im Endlichkeitskriterium verlangten endlichen Unterring. Aus der Existenz dieses endlichen Unterrings folgt nach denselben Schlüssen die Endlichkeit der \glqq{}Relativ\grqq{}-Invarianten und der \glqq{}Modular\grqq{}-Invarianten.

Unter die hier betrachteten Invarianten fallen als Spezialfälle die von \srcspaced{Dickson} und seiner Schule\PairedNote{de-p29-p29-n1}{1)}{Vergl. \srcspaced{Dickson}, On Invariants and the theory of Numbers. The Madison Colloquium 1913. Neuere Literatur in den seitdem erschienenen Bänden der Transactions of the American Mathematical Society.} behandelten \glqq{}projektiven Invarianten mod $p$\grqq{}. Hier war zwar für Modular-Invarianten, nicht aber für allgemeine \glqq{}formale\grqq{} Invarianten, der Endlichkeitssatz bekannt.

\subsection*{\S~1. Das Endlichkeitskriterium.}

1. \srcspaced{Satz von der Existenz der Rationalbasis. Erste Fassung:} Jedes System $S$ rationaler Funktionen von $n$ Unbestimmten, mit Koeffizienten aus einem Körper $\mathsf{P}$, besitzt eine \srcspaced{endliche Rationalbasis}; d. h. es gibt endlich viele Funktionen des Systems derart, daß jede Funktion des Systems sich rational, mit Koeffizienten aus \(\mathsf{P}\), durch diese endlich vielen ausdrücken läßt.

\srcspaced{Zweite Fassung:} Sei $\mathfrak K$ \protect\Example{112}Zwischenkörper von $\mathsf{P}$ und $\mathsf{P}(x_1,\ldots,x_n)$ -- wo $x_1,\ldots,x_n$ Unbestimmte bedeuten -- von einem \protect\Example{103}Transzendenzgrad $t\leqq n$; sei $y_1,\ldots,y_t$ ein irreduzibles System\PairedNote{de-p29-p29-n2}{2)}{Ein System heißt nach \srcspaced{Steinitz} irreduzibel, wenn es aus algebraisch unabhängigen Funktionen besteht. Ein System heißt vom Transzendenzgrad $t$, wenn es mindestens ein irreduzibles System aus $t$ Elementen, aber keines aus mehr Elementen enthält. Für die im folgenden benutzten einfachen Sätze über irreduzible Systeme vergl. \srcspaced{Steinitz}, \S~22.} aus $\mathfrak K$. Dann wird $\mathfrak K$ \srcspaced{endliche} algebraische Erweiterung von $\mathsf{P}(y_1,\ldots,y_t)$.

Die beiden Fassungen sind tatsächlich äquivalent. Es genügt nämlich die Existenz der Rationalbasis für alle Zwischenkörper zu beweisen; denn der aus einem System $S$ \NFolio{29}{30}abgeleitete Körper wird ein solcher Zwischenkörper $\mathfrak K$, dessen Rationalbasis unmittelbar eine Rationalbasis von $S$ ergibt, da jedes Element aus $\mathfrak K$ rationale Verbindung von endlich vielen Funktionen aus $S$ wird. Aus der zweiten Fassung folgt aber, daß ein beliebiges irreduzibles System $y_1,\ldots,y_t$ aus $\mathfrak K$, vermehrt um die endlich vielen Funktionen, die $\mathfrak K$ als endliche Erweiterung von $\mathsf{P}(y_1,\ldots,y_t)$ charakterisieren, eine solche Rationalbasis ergibt. Ist umgekehrt nach der ersten Fassung eine Rationalbasis von $\mathfrak K$ gegeben, so muß nach Definition des Transzendenzgrades jedes Basiselement algebraisch abhängig von $\mathsf{P}(y_1,\ldots,y_t)$ sein; also wird dadurch $\mathfrak K$ als endliche algebraische Erweiterung von $\mathsf{P}(y_1,\ldots,y_t)$ charakterisiert.

Der Satz soll in der \srcspaced{zweiten Fassung} bewiesen werden. Sei vorerst $\mathfrak K$ vom selben Transzendenzgrad $n$ wie $\mathsf{P}(x_1,\ldots,x_n)$; sei $y_1,\ldots,y_n$ ein irreduzibles System aus $\mathfrak K$ und folglich aus $\mathsf{P}(x_1,\ldots,x_n)$. Wegen des Transzendenzgrades $n$ von $y_1,\ldots,y_n$ wird jedes $x_i$ algebraisch über $\mathsf{P}(y_1,\ldots,y_n)$; also wird $\mathsf{P}(x_1,\ldots,x_n)$ und damit $\mathfrak K$ als Zwischenkörper endliche algebraische Erweiterung von $\mathsf{P}(y_1,\ldots,y_n)$.

Sei jetzt $t<n$; sei die Numerierung der $x$ so gewählt, daß $y_1,\ldots,y_t,x_{t+1},\ldots,x_n$ ein irreduzibles System aus $\mathsf{P}(x_1,\ldots,x_n)$ bilden. Es wird also $x_{t+1},\ldots,x_n$ irreduzibel inbezug auf $\mathsf{P}(y_1,\ldots,y_t)$ und damit nach dem transitiven Gesetz der algebraischen Abhängigkeit auch irreduzibel inbezug auf $\mathfrak K$ und auf jeden Zwischenkörper $\mathfrak M$ von $\mathsf{P}(y_1,\ldots,y_t)$ und $\mathfrak K$. Das heißt aber, daß $\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$ bezw. $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$ rein transzendente Erweiterung von $\mathfrak K$ bezw. $\mathfrak M$ wird; daß also jedes nicht zu $\mathfrak K$ gehörige Element aus $\overline{\mathfrak K}$ transzendent inbezug auf $\mathfrak K$ wird, ebenso jedes nicht zu $\mathfrak M$ gehörige Element aus $\overline{\mathfrak M}$ transzendent inbezug auf $\mathfrak M$. Ebenso sei $\overline{\mathsf{P}}$ gleich der rein transzendenten Erweiterung $\mathsf{P}(x_{t+1},\ldots,x_n)$ gesetzt; dann wird $y_1,\ldots,y_t$ irreduzibel inbezug auf $\overline{\mathsf{P}}$.

Der Beweis wird sich jetzt auf den oben erledigten zurückführen lassen dadurch, daß $\overline{\mathsf{P}}$ als Koeffizientenbereich zugrunde gelegt wird. Aus $\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$\PairedNote{de-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$ heißt: $\mathsf{P}$ ist in $\mathfrak K$ enthalten, also Unterkörper von $\mathfrak K$.} folgt nämlich: $\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$, wobei $\overline{\mathfrak K}$ vom gleichen Transzendenzgrad $t$ inbezug auf $\overline{\mathsf{P}}$ wird wie $\overline{\mathsf{P}}(x_1,\ldots,x_t)$. Somit besitzt $\overline{\mathfrak K}$ inbezug auf $\overline{\mathsf{P}}$ als Koeffizientenbereich eine endliche Rationalbasis, etwa $y_1,\ldots,y_t; z_1,\ldots,z_s$. Dabei können die $z$ aus $\mathfrak K$ gewählt werden, da $\overline{\mathfrak K}$ Vereinigungskörper von $\mathfrak K$ und $\overline{\mathsf{P}}$ ist. Es ist zu zeigen, daß $\mathfrak K$ gleich $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$ wird. Es wird $\mathfrak M$ Zwischenkörper von $\mathsf{P}(y_1,\ldots,y_t)$ und $\mathfrak K$; also ist jedes Element von $\mathfrak K$ algebraisch inbezug \NFolio{29}{31}auf $\mathfrak M$. Andererseits wird $\overline{\mathfrak M}$ gleich $\overline{\mathfrak K}$ und somit ist $\mathfrak K$ in $\overline{\mathfrak M}$ enthalten. Es wird also $\mathfrak K$ Zwischenkörper von $\mathfrak M$ und $\overline{\mathfrak M}$, und da jedes nicht zu $\mathfrak M$ gehörige Element aus $\overline{\mathfrak M}$ transzendent inbezug auf $\mathfrak M$ ist, so wird notwendig $\mathfrak K$ mit $\mathfrak M$ identisch.

\srcspaced{Folgerung:} Ist $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$, und ist $\mathfrak L$ algebraisch inbezug auf $\mathfrak K$, so ist $\mathfrak L$ \srcspaced{endliche algebraische Erweiterung von \(\mathfrak K\)}. Denn jedes Element einer Rationalbasis von $\mathfrak L$ ist dann algebraisch inbezug auf $\mathfrak K$; somit wird $\mathfrak L$ als endliche Erweiterung von $\mathfrak K$ charakterisiert.

2. \srcspaced{Beweis des Endlichkeitskriteriums.} Die Bedingung ist offenbar notwendig; denn wenn $\mathfrak J$ endlicher \protect\Example{49}Integritätsbereich ist, so läßt sich $\mathfrak J$ selbst als der im Kriterium auftretende endliche Unterring $\mathfrak R$ auffassen.

Die Bedingung ist hinreichend unter der \srcspaced{Voraussetzung, daß der Wurzelkörper \(\mathsf{P}^{1/p}\) endliche Erweiterung des Koeffizientenkörpers}\PairedNote{de-p29-p31-n1}{1)}{\hyperlink{de-p29-p28-n2}{Siehe S. 28, Fußnote 2.}}, sobald dieser von Charakteristik $p$; für Charakteristik Null ist keine einschränkende Voraussetzung nötig. Zum Nachweis ist zu zeigen, daß $\mathfrak J$ eine endliche Modulbasis inbezug auf einen Unterring von $\mathfrak R$ besitzt.

Es bedeute $\mathfrak K$ den Quotientenkörper\hyperlink{de-p29-p31-n1}{\srcfnmark{1)}} von $\mathfrak R$ und $\mathfrak L$ den Quotientenkörper von $\mathfrak J$. Diese Quotientenkörper existieren, da es sich um Ringe ohne Nullteiler handelt; und es wird $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$. Also wird $\mathfrak L$ nach der Folgerung unter 1. \srcspaced{endlicher} algebraischer Erweiterungskörper von $\mathfrak K$; es ist weiter nach Voraussetzung jedes Element aus $\mathfrak J$ ganz inbezug auf $\mathfrak R$, und es wird somit $\mathfrak J$ Unterring des aus allen $\mathfrak R$-ganzen Elementen aus $\mathfrak L$ bestehenden Ringes $\mathfrak S$. Da aber nichts über die ganze Abgeschlossenheit von $\mathfrak R$ in $\mathfrak K$ vorausgesetzt ist, kann die Tatsache, daß bei endlicher Erweiterung der Teilerkettensatz erhalten bleibt, nicht direkt herangezogen werden. Es muß vielmehr erst zu einem gleichfalls endlichen Unterring $\mathfrak T$ von $\mathfrak R$ übergegangen werden, für den diese ganze Abgeschlossenheit erfüllt ist.

Es sei vorerst vorausgesetzt, daß der Koeffizientenbereich $\mathsf{P}$ unendlich viele Elemente enthält. Dann läßt sich aus $\mathfrak R$ ein irreduzibles System $g_1(x),\ldots,g_t(x)$ auswählen derart, daß $\mathfrak R$ und damit $\mathfrak J$ algebraisch ganz von $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$ abhängt. Bedeutet nämlich $f_1(x),\ldots,f_k(x)$ die nach Voraussetzung existierende Integritätsbasis von $\mathfrak R$, und bildet \NFolio{29}{32}diese kein irreduzibles System, so sei -- nach etwaiger Umnumerierung der Indizes -- $F(f_k;f_1,\ldots,f_{k-1})=0$ eine Relation, der $f_k$ genügt. Ersetzt man $f_1,\ldots,f_{k-1}$ durch
\[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k;
\]
so hängt $f_k$ und damit auch $f_1,\ldots,f_{k-1}$ algebraisch ganz von diesen neuen Funktionen ab, wenn die $t_i$ als Unbestimmte gewählt werden; da $\mathsf{P}$ unendlich viele Elemente besitzt, lassen die $t_i$ sich so zu Elementen aus $\mathsf{P}$ spezialisieren, daß diese ganze Abhängigkeit erhalten bleibt. Nach endlich vielen Schritten gelangt man also unter Beachtung des transitiven Gesetzes der ganzen Abhängigkeit zu dem gesuchten Ring $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{de-p29-p32-n1}{1)}{Vergl. \srcspaced{Hilbert}, Über die vollen Invariantensysteme, \S~1. Math. Ann., 42 (1893), S. 313--373.}. Es wird $\mathfrak L$ endlicher Erweiterungskörper des Quotientenkörpers $\mathsf{P}(g_1(x),\ldots,g_t(x))$ von $\mathfrak T$, und der aus allen $\mathfrak R$-ganzen Elementen aus $\mathfrak L$ bestehende Ring $\mathfrak S$ wird identisch mit dem aller $\mathfrak T$-ganzen Elemente aus $\mathfrak L$.

In $\mathfrak T$ gilt der Teilerkettensatz für das System aller Ideale und $\mathfrak T$ ist ganz abgeschlossen in seinem Quotientenkörper, beides da $\mathfrak T$ dem Polynombereich von $t$ Unbestimmten isomorph ist. Aus der Voraussetzung, daß $\mathsf{P}^{1/p}$ endlich inbezug auf $\mathsf{P}$, folgt weiter daß $\mathfrak T^{1/p}$ endlich inbezug auf $\mathfrak T$\PairedNote{de-p29-p32-n2}{2)}{Vergl. die in der Einleitung zitierte Note von \srcspaced{Artin}-v. d. \srcspaced{Waerden}.}. Somit gilt in $\mathfrak S$ der Teilerkettensatz für das System aller $\mathfrak T$-Moduln -- insbesondere besitzt $\mathfrak J$ als $\mathfrak T$ umfassenden Unterring von $\mathfrak S$ eine endliche $\mathfrak T$-Modulbasis\hyperlink{de-p29-p32-n2}{\srcfnmark{2)}}. Die Existenz der endlichen $\mathfrak T$-Modulbasis für $\mathfrak J$ gilt weiter ohne irgend einschränkende Voraussetzung über den Koeffizientenbereich $\mathsf{P}$, wenn $\mathfrak L$ Erweiterung erster Art von $\mathsf{P}(g_1(x),\ldots,g_t(x))$ wird, also insbesondere immer wenn $\mathsf{P}$ von der Charakteristik Null ist\PairedNote{de-p29-p32-n3}{3)}{Vergl. etwa E. \srcspaced{Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, \S~3. Math. Ann., 96 (1926), S. 26--61.}.

Es bedeute $h_1(x),\ldots,h_s(x)$ eine $\mathfrak T$-Modulbasis von $\mathfrak J$; dann zeigt die Darstellung: $f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)$ für beliebiges $f(x)$ aus $\mathfrak J$ -- wo die $A$ als Elemente aus $\mathfrak T$ Polynome in den $g$ bedeuten -- daß $g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$ die gesuchte Integritätsbasis bilden.

Enthält der Körper $\mathsf{P}$ nur endlich viele Elemente, so enthält doch der durch Adjunktion einer Unbestimmten $u$ -- d. h. eines inbezug auf $\mathfrak J$ transzendenten Elementes -- entstandene Körper $\mathsf{P}(u)$ unendlich viele Elemente. Also besitzt der Ring $\mathfrak J(u)$ eine \protect\Example{48}endliche Integritätsbasis inbezug auf $\mathsf{P}(u)$ als Koeffizientenbereich; und da $\mathfrak J(u)$ Vereinigungsring von $\mathfrak J$ und $\mathsf{P}(u)$ ist, kann diese Basis -- \NFolio{29}{33}durch Aufspalten nach den Potenzen von $u$ -- aus $\mathfrak J$ gewählt werden, wobei die Basiselemente $g_i$ von $\mathfrak T$ jetzt kein irreduzibles System mehr bilden werden. Damit läßt jedes Polynom $f(x)$ aus $\mathfrak J$ eine Darstellung zu: $C(u)f(x)=G(u,g_i,h_i)$, wo $C(u)$ ein von Null verschiedenes Polynom aus $\mathsf{P}[u]$ bedeutet und $G$ ganz in $u,g_i,h_i$ wird. Der Vergleich der Koeffizienten einer geeigneten Potenz von $u$ zeigt, daß in $g_i(x)$ und $h_i(x)$ eine Integritätsbasis von $\mathfrak J$ gegeben ist. Damit ist das \srcspaced{Endlichkeitskriterium allgemein bewiesen}.

\subsection*{\S~2. Die Invariantenendlichkeit.}

1. Unter einer \srcspaced{endlichen linearen Gruppe der Charakteristik \(p\)} sei verstanden eine Gruppe $\mathfrak H$ von $h$ linearen Substitutionen $A_1,\ldots,A_h$ (von nicht verschwindender Determinante) mit Koeffizienten aus einem Körper $\mathsf{P}$ der Charakteristik $p$. Dabei sei durch $A_k$ die lineare Substitution
\[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n
\]
oder abkürzend: $(x^{(k)})=A_k(x)$ dargestellt. Die Gruppe $\mathfrak H$ führt also die Reihe $(x)$ mit den Elementen $x_1,\ldots,x_n$ über in die Reihen $(x^{(k)})$ mit den Elementen $x_1^{(k)},\ldots,x_n^{(k)}$. Da unter $A_1,\ldots,A_h$ die Identität enthalten sein muß, ist auch unter den Reihen $(x^{(k)})$ die Reihe $(x)$ enthalten.

Unter einer \srcspaced{ganzen rationalen (absoluten) Invariante der Gruppe} sei verstanden eine solche ganze rationale Funktion von $x_1,\ldots,x_n$ -- mit Koeffizienten aus $\mathsf{P}$\PairedNote{de-p29-p33-n1}{1)}{Das stellt insofern keine Einschränkung der Allgemeinheit dar, als jede Invariante mit Koeffizienten aus einem Körper der Charakteristik $p$ -- der mit $\mathsf{P}$ einen gemeinsamen Umfassungskörper besitzen muß, damit die Invarianten definiert sind -- sich linear aus endlich vielen Invarianten mit Koeffizienten aus $\mathsf{P}$ zusammensetzen läßt. Man braucht im allgemeinen Fall nur die Koeffizienten durch solche auszudrücken, die inbezug auf $\mathsf{P}$ linear unabhängig sind; dann ist die Eigenschaft der Invarianz identisch in diesen unabhängigen erfüllt.}, -- die bei Anwendung von $A_1,\ldots,A_h$ identisch ungeändert bleibt. Zu diesen Invarianten gehören also alle symmetrischen Funktionen -- mit Koeffizienten aus $\mathsf{P}$ -- der Reihen $(x^{(k)})$. Umgekehrt gilt für jede solche Invariante:
\[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{oder}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\]
Hieraus folgt, daß für den Fall, wo die Ordnung $h$ der Gruppe nicht durch die Charakteristik teilbar ist -- also insbesondere im Fall der Charakteristik Null -- die symmetrischen Funktionen der Reihen $(x^{(k)})$, \NFolio{29}{34}mit Koeffizienten aus $\mathsf{P}$, auch die Gesamtheit der Invarianten erschöpfen. Da nun diese symmetrischen Funktionen eine endliche Integritätsbasis besitzen, ist in diesem Fall der Endlichkeitsbeweis erbracht; zugleich ergibt sich die Integritätsbasis als das System $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ der Koeffizienten der \srcspaced{Galois}schen Resolvente\PairedNote{de-p29-p34-n1}{1)}{\hyperlink{de-p29-p28-n1}{Siehe S. 28, Fußnote 1.}}:
\[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. Für den Fall, daß $h$ durch $p$ teilbar, braucht nicht notwendig jede Invariante der Gruppe eine symmetrische Funktion der Reihen $(x^{(k)})$ zu sein, da man jetzt von $h\cdot f(x)$ nicht mehr auf $f(x)$ schließen kann. Es bildet aber der aus den endlich vielen Invarianten $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ -- den Koeffizienten der \srcspaced{Galois}schen Resolvente -- abgeleitete Ring $\mathfrak R$ einen endlichen Unterring des Systems $\mathfrak J$ aller Invarianten, und es ist zu zeigen, daß $\mathfrak J$ inbezug auf $\mathfrak R$ die Voraussetzungen des Endlichkeitskriteriums erfüllt.

Vorerst kann ohne Beschränkung der Allgemeinheit\PairedNote{de-p29-p34-n2}{2)}{\hyperlink{de-p29-p33-n1}{Siehe S. 33, Fußnote.}} als Koeffizientenbereich der aus allen Substitutionskoeffizienten $a_{\mu\nu}^{(k)}$ abgeleitete Unterkörper $\overline{\mathsf{P}}$ von $\mathsf{P}$ zugrunde gelegt werden. Dieser aus endlich vielen Elementen abgeleitete Körper entsteht also durch Adjunktion endlich vieler algebraischer oder transzendenter Elemente zum Primkörper; und da der Primkörper vollkommen, so folgt daß $\overline{\mathsf{P}}^{1/p}$ endlich inbezug auf $\overline{\mathsf{P}}$ ist\PairedNote{de-p29-p34-n3}{3)}{\hyperlink{de-p29-p32-n2}{Siehe S. 32, Fußnote 2.}}.

Es ist weiter zu zeigen, daß $\mathfrak J$ algebraisch ganz von $\mathfrak R$ abhängt. Nach 1. tritt unter den $h$ Reihen $x^{(k)}$ auch die ursprüngliche $x_1,\ldots,x_n$ auf; also verschwindet die \srcspaced{Galois}sche Resolvente $\Phi(z,u)$ für $z=u_1x_1+\cdots+u_nx_n$ identisch in $u$. Spezialisiert man jeweils alle $u$ zu Null bis auf $u_i$, das gleich der Einheit gesetzt wird, so ergibt sich eine Relation:
\[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h),
\]
die zeigt, daß jedes $x_i$ algebraisch ganz von $\mathfrak R$ abhängt. Damit aber gilt das gleiche für jedes beliebige Polynom in $x$; insbesondere hängt also $\mathfrak J$ algebraisch ganz von $\mathfrak R$ ab. Damit sind die Voraussetzungen des Endlichkeitskriteriums erfüllt, die \srcspaced{Invariantenendlichkeit ist bewiesen}.

3. Es sei bemerkt, daß die gleichen Schlüsse die \srcspaced{Endlichkeit der Relativ- und der Modularinvarianten} ergeben. Ein Polynom $f(x)$ heißt \srcspaced{Relativinvariante} \NFolio{29}{35}der Gruppe, wenn alle $f(x^{(k)})$ sich von $f(x)$ nur durch einen von Null verschiedenen Faktor aus $\overline{\mathsf{P}}$ unterscheiden. Das System der absoluten Invarianten -- insbesondere also der aus den $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ abgeleitete Ring $\mathfrak R$ -- bildet also einen endlichen Unterring des aus allen Relativinvarianten abgeleiteten Rings; und wie oben sind die Voraussetzungen des Endlichkeitskriteriums inbezug auf $\mathfrak R$ erfüllt.

Ein Polynom $f(x)$ heißt \srcspaced{Modularinvariante} der Gruppe, wenn $f(x)$ gleich $f(x^{(k)})$ wird für jedes spezielle Wertsystem $x_1=\alpha_1,\ldots,x_n=\alpha_n$ aus $\overline{\mathsf{P}}$. Jede absolute Invariante ist zugleich Modularinvariante; wenn aber $\overline{\mathsf{P}}$ nur endlich viele Elemente enthält, so braucht des\Sic{199} Umgekehrte nicht zu gelten. Auch hier sind die Voraussetzungen des Endlichkeitskriteriums inbezug auf den aus den $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ abgeleiteten Unterring $\mathfrak R$ erfüllt.

\PaperStart{30}{1927}{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern}\NFolio{30}{26}

\section*{Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern.}
\noindent\emph{Math. Ann. 96 (1927), S. 26--61.}

\setcounter{footnote}{0}

\begin{center}
Von\\[0.5em]
Emmy Noether in Göttingen.
\end{center}

Im folgenden wird eine abstrakte Charakterisierung all derjenigen Ringe gegeben,
deren Idealtheorie übereinstimmt mit der Idealtheorie aller ganzen Größen des
algebraischen \protect\Example{111}Zahlkörpers --- deren Ideale sich also eindeutig als Potenzprodukte
von Primidealen darstellen lassen. Zu diesen Ringen gehören als bekannteste
Beispiele noch der Ring aller ganzen Größen eines algebraischen \protect\Example{28}Funktionenkörpers
von einer Unbestimmten --- allgemeiner von mehr Unbestimmten, sobald man sich
mit Kronecker auf Ideale höchster Dimension beschränkt, also den Übergang zu
einem gewissen \protect\Example{83}Quotientenring, dem Funktionalbereich, macht.

Die Axiome, die dieser Idealtheorie vollständig äquivalent sind, sind für den
zugrunde gelegten kommutativen Ring die folgenden\footnote{Für die Definition
der Grundbegriffe der Idealtheorie vgl. etwa E. Noether, Idealtheorie in
Ringbereichen, Math. Ann. \textbf{83} (1921), S. 24--66 (zitiert Idealtheorie).
Übrigens werden die wesentlichsten Begriffe auch in der vorliegenden Arbeit,
besonders in \S\S~1, 4 und 5, kurz formuliert. Der Vollständigkeit halber ist dabei
manches aufgenommen, was für die unmittelbaren Zwecke dieser Arbeit nicht
erforderlich ist.}:

\begin{description}
\item[\textmd{I. Teilerkettensatz:}] Jede Kette von Idealen, bei der jedes Ideal ein
echter Teiler des vorangehenden ist, bricht im Endlichen ab --- m.\,a.\,W.:
zu jeder Teilerkette von Idealen gibt es einen Index, von dem an alle Ideale
gleich werden.
\item[\textmd{II. Vielfachen-Kettensatz modulo jedem vom Nullideal verschiedenen Ideal:}]
Jede Kette von Idealen --- die sämtlich Teiler eines festen, vom Nullideal
verschiedenen Ideals sind ---, bei der jedes Ideal ein echtes Vielfaches des
vorangehenden ist, bricht im Endlichen ab.
\item[\textmd{III.}] Existenz des Einheitselementes der Multiplikation.
\item[\textmd{IV.}] Ring ohne Nullteiler.
\item[\textmd{V. Ganze Abgeschlossenheit im \protect\Example{82}Quotientenkörper:}] Jedes Element des
Quotientenkörpers, das \protect\Example{31}ganz in bezug auf den Ring ist, gehört dem Ring an.
\end{description}

Aus \NFolio{30}{27}diesen Axiomen entwickle ich schrittweise eine immer stärker eingeschränkte
Idealtheorie bis hin zu der gesuchten; und zeige umgekehrt, daß hier auch alle
Axiome tatsächlich erfüllt sind.

Aus dem Teilerkettensatz I folgt, wie ich (Idealtheorie \S~4) gezeigt habe,
die Darstellung eines Ideals als kleinstes gemeinsames Vielfaches von endlich
vielen, zu verschiedenen Primidealen gehörigen Primäridealen. Ich wiederhole
hier kurz diesen Beweis (\S~6), weil er sich unter Verwendung des Begriffs des
Idealquotienten vereinfachen läßt, und weil ich ein Versehen berichtigen will;
der ursprüngliche Beweis benutzt nämlich an einer Stelle die nicht vorausgesetzte
Existenz des Einheitselementes der Multiplikation\footnote{Auf dieses Versehen
machte mich P. Urysohn aufmerksam; meine Abänderung des Beweises war aber
etwas umständlicher als die hier mitgeteilte, die von E. Artin stammt. Dieser
hatte schon früher für sich die Lücke ausgefüllt und sich auch unabhängig von mir
die Vereinfachung mit dem Idealquotienten überlegt. --- Eine weitere Vereinfachung,
die die Einführung der \glqq{}reduzierten Darstellung\grqq{} vermeidet, entnehme ich einer
verwandten Fragestellung bei W. Krull: Algebraische Theorie der Ringe III,
Math. Ann. \textbf{92} (1924), S. 181--213, Satz I.}.

Die Voraussetzung des Vielfachen-Kettensatzes bewirkt (\S~7), daß im
Restklassenring nach jedem vom Nullideal verschiedenen Ideal ein Primideal keinen
echten Teiler besitzen kann, mit Ausnahme des alle Elemente umfassenden
Einheitsideales. Damit aber werden die Primärkomponenten dieser Ideale eindeutig
bestimmt, mit Ausnahme der zum Einheitsideal gehörigen. In etwas weniger
scharfer Fassung findet sich dies Resultat schon bei Masazo Sono\footnote{On the Reduction of Ideals. Memoirs of the College of Science,
Kyoto University, Series A, 7 (1924), S. 191--204.}; seine Voraussetzung der
Existenz einer Kompositionsreihe im Restklassenring ist dem \glqq{}Doppelkettensatz\grqq{}
in diesem Ring gleichwertig, wie ich zum Schluß (\S~10) kurz zeige. Dabei verstehe
ich unter Doppelkettensatz die Gültigkeit von Teilerketten- und Vielfachenkettensatz
ohne Beschränkung auf vom Nullideal verschiedene Ideale.

Ist noch Axiom III --- Existenz des Einheitselementes --- erfüllt, so tritt das
Einheitsideal nicht als zugehöriges Primideal auf; die Primärkomponenten sind also
eindeutig bestimmt; sie werden paarweise teilerfremd und ihr kleinstes gemeinsames
Vielfaches gleich dem Produkt. Die Axiome I, II, III sind für alle endlichen
Ordnungen eines algebraischen Zahlkörpers erfüllt; hier hat schon Dedekind
(Dirichlet-Dedekind, Zahlentheorie, 3. Aufl., 11. Suppl., \S~172) ohne
vollständig ausgeführten Beweis die eindeutige Darstellung eines Ideals als Produkt
von paarweise teilerfremden einartigen Idealen (Primärkomponenten) ausgesprochen.

Aus Voraussetzung IV --- Nichtauftreten von Nullteilern --- folgt, daß die
verschiedenen Potenzen eines von Null- und Einheitsideal verschiedenen Ideals alle
verschieden sind, und daß der Quotientenkörper existiert.\par Ist schließlich noch
Axiom V der ganzen Abgeschlossenheit im Quotientenkörper erfüllt, \NFolio{30}{28}so werden die
Primärideale --- wegen IV eindeutig bestimmte --- Potenzen von Primidealen,
womit der übliche Zerlegungssatz gewonnen ist (\S~8). Dieser letztere Nachweis beruht
auf einer, im Fall des Zahlkörpers schon von Dedekind (3. Aufl., \S~172) gezogenen
Folgerung aus der ganzen Abgeschlossenheit: Man kann ein echt gebrochenes Element
so als Quotient ganzer darstellen, daß auch das Quadrat des Zählers nicht durch
den Nenner teilbar wird. An Stelle dieser Folgerung tritt in den späteren
Darstellungen --- auch als Folge der ganzen Abgeschlossenheit --- der viel weniger
durchsichtige verallgemeinerte Gaußsche Satz oder entsprechende, etwas mehr
aussagende Modulsätze; alles Sätze, die zur Anwendung Basiselemente voraussetzen,
während hier mit den Idealen selbst gearbeitet wird.

In der Umkehrung (\S~9) ergeben sich die von Axiom V verschiedenen Axiome fast
direkt; letzteres aus dem Nachweis, daß ein echt gebrochenes Element sich stets so
darstellen läßt, daß keine Potenz des Zählers durch den Nenner teilbar wird, was
also noch eine Verschärfung der ursprünglich aus V gezogenen Folgerung bedeutet.
Dieser Nachweis gelingt aber erst, indem aus der Idealdarstellung die üblichen
Schlüsse gezogen werden, \protect\Example{41}Hauptidealdarstellung modulo einem festen Ideal und
Theorie der gebrochenen Ideale, also der Idealquotienten im Körper. Auch die
Tatsache, daß aus der Darstellung durch Primidealpotenzen die ganze
Abgeschlossenheit folgt, war schon Dedekind bekannt, wie eine Bemerkung
(3. Aufl., \S~172, S. 522 unten) zeigt.

Die Axiome I bis V ergeben, daß die vier im allgemeinen getrennten Zerlegungen
in kleinste paarweise teilerfremde Ideale, gegenseitig prime Ideale, größte
Primärkomponenten und irreduzible Ideale zusammenfallen; und umgekehrt ergibt
sich aus diesem Zusammenfallen und den Axiomen I--IV die ganze Abgeschlossenheit.
Für Ringe mit Nullteilern folgt aus dem Erfülltsein der übrigen Axiome --- wobei
V als ganze Abgeschlossenheit im Quotientenring zu definieren ist --- nicht notwendig
das Zusammenfallen der Zerlegungen, wie das Beispiel des Restklassenringes nach
gewissen Idealen einer endlichen Ordnung zeigt (\S~9).

In \S~1 skizziere ich die Theorie der in bezug auf einen Ring ganzen Größen, bis hin
zu der Dedekindschen Folgerung aus der ganzen Abgeschlossenheit. In \S~2 zeige ich,
wie die Kettensätze sich vom Ring übertragen auf Moduln aus Linearformen, mit
diesem Ring als \NFolio{30}{29}Koeffizienten- und Multiplikatorenbereich\footnote{Diese Fassung
der Modulsätze rührt von Prüfer her (Neue Begründung der algebraischen
Zahlentheorie, \S~2, Math. Ann. \textbf{94} (1924), S. 198--243) und ist durchsichtiger
als die übliche Übertragung der Basissätze.}. Hieraus ziehe ich (\S~3) die Folgerung,
daß beim Übergang zu den ganzen Größen eines algebraischen Erweiterungskörpers
(erster Art) die Axiome I bis IV für jede Ordnung erhalten bleiben, während für
die aus allen ganzen Größen bestehende Ordnung auch V gilt. Diese --- für den
algebraischen Zahlkörper natürlich bekannte --- Tatsache erlaubt die Unterordnung
der am Anfang erwähnten Funktionenkörper; insbesondere ist durch den einfachen
Nachweis, daß der aus den ganzzahligen Polynomen mehrerer Unbestimmter abgeleitete
Funktionalbereich den Axiomen genügt, auch die Kroneckersche Idealtheorie voll
eingeordnet\footnote{Die Verschiedenheit tritt also erst bei den Diskriminantensätzen
auf, dadurch bedingt, daß der Restklassenring des Funktionalbereiches nach einer
Primzahl ein unvollkommener Körper wird, und somit Erweiterungen zweiter Art
auftreten können.}.

Die dann entwickelte Idealtheorie setzt diese nur der Einordnung dienenden \S\S~2
und 3 nicht voraus. In \S~4 und \S~5 werden die von den Axiomen I bis V unabhängigen
Grundlagen gegeben; dadurch tritt schärfer als in der ursprünglichen Begründung
hervor, welche Teile der Theorie von Endlichkeitsvoraussetzungen unabhängig sind.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~1.\par}
\vspace{0.35em}
{\bfseries\large Theorie der ganzen Größen.\par}
\end{center}\nopagebreak[4]

Zugrunde gelegt sei ein kommutativer Ring\footnote{Ein Ring ist bekanntlich
definiert, wenn in einer Menge eine Gleichheitsrelation gegeben ist, und außerdem
zwei Verknüpfungen, Addition und Multiplikation, die den üblichen Gesetzen genügen:
die Addition ist assoziativ, kommutativ und eindeutig umkehrbar, die Multiplikation
ist assoziativ --- kommutativ, wenn es sich um einen kommutativen Ring handelt ---
und gegenüber der Addition distributiv.\par Ist dabei die zugrunde gelegte
Gleichheitsdefinition nicht die mengentheoretische Identität, so muß --- damit in
jedem Untersystem dieselbe Gleichheitsdefinition erhalten bleibt --- ein solches
Untersystem (Unterring, Modul, Ideal) neben irgendeinem Element auch alle ihm
gleichen enthalten. Ebenso muß bei jeder Erweiterung vorausgesetzt werden, daß
die neue Gleichheitsdefinition die alte umfaßt.\par Alle Begriffe wie \glqq{}endlich viele
Elemente\grqq{}, \glqq{}eindeutige Zuordnung\grqq{}, \dots{} sind im Sinne der Gleichheitsdefinition
gemeint; es gibt \glqq{}ein und nur ein Element\grqq{} heißt also beispielsweise, es gibt bis
auf gleiche nur ein Element. Übrigens kann man von der Gleichheit immer zu einer
mengentheoretischen Identität übergehen, indem man gleiche Elemente in eine Klasse
zusammenfaßt und diese Klassen als neue Elemente einführt.\par Die hier gegebenen
Bemerkungen zur Gleichheitsdefinition stammen von R. Hölzer.} $\mT$ \emph{ohne Nullteiler},
mit \emph{Einheitselement $e$ der Multiplikation} (Axiom III und IV); in $\mT$ sei ein
fester, das Einheitselement enthaltender \emph{Unterring} $\mR$ \NFolio{30}{30}ausgezeichnet. Die Begriffe
Modul, Ordnung, ganz sollen sich durchweg auf diesen festen Ring $\mR$ beziehen,
was der Kürze halber später in der Bezeichnung weggelassen wird\footnote{Die
Theorie der ganzen Größen bleibt bestehen, wenn Nullteiler zugelassen werden, und
wenn dafür in $\mR$ der Teilerkettensatz vorausgesetzt wird, was nach \S~2 auch den
Beweis des Hilfssatzes ermöglicht. Da diese Fassung der ganzen Größen aber später
nicht benutzt wird, soll nur in Fußnoten darauf hingewiesen werden. Alle in Rede
stehenden Definitionen bleiben bei Existenz von Nullteilern erhalten; die meisten
benötigen --- wie bekannt und leicht ersichtlich --- noch geringere Voraussetzungen.
Nicht erhalten bleibt die Dedekindsche Fassung: \glqq{}Eine Zahl ist ganz, wenn sie eine
Hülle besitzt.\grqq{} Denn beim Auftreten von Nullteilern braucht der Quotient zweier
endlicher Moduln nicht endlich zu bleiben; deshalb ist hier auch die Ordnung direkt
und nicht als Modulquotient definiert.}. (Die Elemente aus $\mR$ seien mit lateinischen,
die aus $\mT$ allgemein mit griechischen Buchstaben bezeichnet.)

1. Ein System $\mM$ von Elementen aus $\mT$ heißt wie üblich \emph{$\mR$-Modul} --- kurz
\emph{Modul} ---, wenn es neben zwei Elementen $\alpha$ und $\beta$ auch die Differenz,
neben $\alpha$ auch $r\alpha$ enthält, unter $r$ ein beliebiges Element aus $\mR$
verstanden. $\mM$ heißt durch $\mN$ teilbar,
$
        \mM\equiv 0(\mN)
$
und $\mM$ ein Vielfaches, $\mN$ ein Teiler, wenn jedes Element von $\mM$ auch in $\mN$
enthalten ist. $\mR$-Moduln, deren Elemente alle zu $\mR$ gehören, heißen \emph{Ideale} in $\mR$.

Offenbar ist der Durchschnitt --- das kleinste gemeinsame Vielfache $[\ldots\mM_i\ldots]$
--- beliebig vieler Moduln aus $\mT$ wieder ein Modul; ebenso ist $\mT$ Modul. Somit
existiert eindeutig der aus einem beliebigen System $\Sigma$ von Elementen aus $\mT$
\emph{abgeleitete Modul} als Durchschnitt aller Moduln, die $\Sigma$ umfassen. Die Summe
--- der größte gemeinsame Teiler $(\ldots\mM_i\ldots)$ --- eines beliebigen Systems von
Moduln ist der aus der Vereinigungsmenge abgeleitete Modul. Das Produkt $\mM\mN$
zweier Moduln ist definiert als der aus den Elementen $\mu\nu$ abgeleitete Modul,
wo $\mu$ alle Elemente aus $\mM$, $\nu$ alle aus $\mN$ durchläuft. Das Produkt genügt
also dem assoziativen und kommutativen Gesetz, da dies für die Ringelemente gilt.
Aus dem distributiven Gesetz in $\mT$ folgt weiter für Moduln das distributive Gesetz
$
        (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots)
$,
da es sich nach eben diesem Gesetz in $\mT$ rechts und links um den aus allen
Elementen $\mu_i\alpha$ abgeleiteten Modul handelt.

Da $\mR$ selbst Modul ist, läßt sich die Bedingung, daß $\mR$ Multiplikatorenbereich
ist, ausdrücken durch $\mR\mM\equiv0(\mM)$. Da $\mR$ nach Voraussetzung das
Einheitselement enthält, gilt auch $\mM\equiv0(\mR\mM)$ und damit $\mM=\mR\mM$.

Ein Modul $\mM$ heißt \emph{endlich}, wenn es mindestens ein aus \emph{endlich} vielen Elementen
bestehendes System $\Sigma$ gibt, aus dem $\mM$ abgeleitet ist; die Elemente
$\mu_1,\ldots,\mu_r$ von $\Sigma$ heißen eine Modulbasis von
$
        \mM=(\mu_1,\ldots,\mu_r)
$.
\NFolio{30}{31}Summe und Produkt von zwei --- und damit von endlich vielen --- endlichen Moduln
sind wieder endlich, da sie aus der Vereinigungsmenge bzw. den Produkten der
Basiselemente abgeleitet sind. Letzteres folgt aus der Darstellung
$r_1\mu_1+\ldots+r_k\mu_k$ aller Elemente $\mu$ aus $\mM$ durch die Basis\footnote{Enthält
$\mR$ kein Einheitselement, so wird die Basisdarstellung von der Form
$r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$, wo die ganzen Zahlen $n$
nicht Ringelemente, sondern Symbole für die wiederholte Addition bzw. Subtraktion
bedeuten.} und aus dem kommutativen Gesetz der Multiplikation in $\mT$, was beides
an dieser Stelle zum erstenmal benutzt wird.

2. Ein in $\mT$ gelegener Erweiterungsring von $\mR$ --- der also alle Elemente von
$\mR$ umfaßt --- heißt eine \emph{$\mR$-Ordnung}, kurz \emph{Ordnung}. Der Durchschnitt beliebig
vieler Ordnungen aus $\mT$ ist wieder eine Ordnung, ebenso ist $\mT$ Ordnung; es
existiert also eindeutig die aus einem beliebigen System $\Sigma$ von Elementen
aus $\mT$ abgeleitete Ordnung. Summe und Produkt von Ordnungen lassen sich
entsprechend wie für Moduln definieren; insbesondere wird $\mO^2=\mO$ für jede
Ordnung.

Jede Ordnung ist zugleich $\mR$-Modul; eine Ordnung heißt endlich, wenn sie
endlicher Modul ist. Da Summe und Produkt durch Bildung von Modulsumme
bzw. Produkt entstehen, werden nach 1. Summe und Produkt endlicher Ordnungen
wieder endliche Ordnungen; weiter gilt das \emph{transitive Gesetz}: Ist $\mA$ endliche
$\mR$-Ordnung, $\mB$ endliche $\mA$-Ordnung, so ist $\mB$ auch endliche $\mR$-Ordnung.
Denn $\mB$ wird zugleich $\mR$-Ordnung, also $\mR$-Modul. Bildet aber
$\alpha_1,\ldots,\alpha_r$ eine Modulbasis von $\mA$ in bezug auf $\mR$, und
$\beta_1,\ldots,\beta_s$ eine solche von $\mB$ in bezug auf $\mA$, so bilden
ersichtlich die Produkte $\alpha_i\beta_k$ eine Modulbasis von $\mB$ in bezug auf $\mR$.

3. Ein Element $\alpha$ aus $\mT$ heißt \emph{ganz in bezug auf} $\mR$, kurz \emph{ganz}, wenn die
\emph{aus $\alpha$ abgeleitetete\Sic{200} Ordnung $\mR_\alpha$ endlich} ist --- anders ausgedrückt, wenn
die Teilerkette der Moduln
$
        \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1})
$
im Endlichen abbricht, $\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$.
Die Definition läßt auch die in 4. zu benutzende \emph{zweite Fassung} zu: Ein Element
$\alpha$ aus $\mT$ heißt \emph{ganz}, wenn es mindestens einen vom Nullmodul verschiedenen
Hauptmodul $\mC$ --- d.\,h. $\mC$ ist aus \emph{einem} Element $\gamma\ne0$ abgeleitet --- gibt,
so daß das Produkt der Ordnung $\mR_\alpha$ mit $\mC$ ein endlicher Modul ist; anders
ausgedrückt, daß die Kette der Moduln $\mC\mA_\mu$ im Endlichen abbricht\footnote{Sind
in $\mR$ Nullteiler zugelassen, so muß die Existenz eines regulären Hauptmoduls
gefordert werden; d.\,h. $\gamma$ muß als Nicht-Nullteiler, als reguläres Element
vorausgesetzt werden, was für Ringe ohne Nullteiler auf $\gamma\ne0$ zurückkommt.}.

Schließlich ist die Definition auch identisch mit der \emph{üblichen Fassung}: Ein Element
$\alpha$ aus $\mT$ heißt ganz, wenn es mindestens einer Gleichung genügt:
$
        \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0
$,
wo die $r$ Elemente aus $\mR$ sind.

Die verschiedenen Definitionen sind tatsächlich identisch. Denn da $\mR_\alpha$
übereinstimmt mit dem aus allen Potenzen von $\alpha$ abgeleiteten Modul, läßt
sich für \NFolio{30}{32}endliches $\mR_\alpha$ immer eine Modulbasis aus diesen Potenzen wählen.
Ist eine solche etwa gegeben durch $e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$, so
bedeutet das, daß die Kette der $\mA_\mu$ mit $\mA_n$ abbricht, und umgekehrt ergibt
sich aus $\mA_n=\mA_{n+\nu}\ldots$ diese Basis. Das Abbrechen der Kette der $\mA_\mu$
ist aber auch identisch mit dem Bestehen der Gleichung
$
        \alpha^n+r_1\alpha^{n+1}\Sic{201}+\ldots+r_n=0
$.
Mit $\mR_\alpha$ ist auch $\mC\mR_\alpha$ endlich, also bricht die Kette der $\mC\mA_\mu$ ab;
anderseits folgt aus der Endlichkeit von $\mC\mR_\alpha$, also dem Abbrechen der
$\mC\mA_\mu$, auch das Abbrechen der $\mA_\mu$ und damit die Endlichkeit von $\mR_\alpha$.
Denn da $\mC$ als vom Nullmodul verschiedener Hauptmodul vorausgesetzt,
ergibt $\mC\mA_n=\mC\mA_{n+\nu}$ stets $\mA_n=\mA_{n+\nu}$.

Die Ringeigenschaft der ganzen Größen und das transitive Gesetz der ganzen
Abhängigkeit beruhen auf dem

\medskip
\srcspaced{Hilfssatz.} \emph{Ist $\mS$ eine endliche Ordnung aus $\mT$, $\alpha$ ein
beliebiges Element aus $\mS$, so ist die aus $\alpha$ abgeleitete Ordnung $\mR_\alpha$
endlich --- m.\,a.\,W.: alle Elemente einer endlichen Ordnung sind ganz.}

Der Beweis ergibt sich nach den üblichen Schlüssen. Ist $\sigma_1,\ldots,\sigma_n$
eine Modulbasis von $\mS$, so gehört wegen der Ringeigenschaft auch
$\alpha\sigma_i$ zu $\mS$. Also kommt
$
        \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n
$
und daraus
$
        \left|r_{ik}-\alpha e_{ik}\right|=0
$,
mit $e_{ik}=0$ für $i\ne k$; $e_{ii}=e$, womit $\alpha$ als ganz nachgewiesen ist.
Für das Verschwinden der Determinante wird benutzt, daß $\mT$ und damit $\mS$ ohne
Nullteiler vorausgesetzt ist\footnote{Ist in $\mR$ der Teilerkettensatz vorausgesetzt,
sind aber Nullteiler zugelassen, so wird der Hilfssatz eine unmittelbare Folge des
Modulsatzes in \S~2, demzufolge sich der Kettensatz auf die Moduln aus $\mS$
überträgt. Auch dieser Beweis stammt für den Zahlkörper von Dedekind
(4. Aufl., \S~173, III) und stellt die erste Anwendung von Kettensätzen in der
Literatur dar. In den unter 4. zu gebenden Folgerungen benutzt Dedekind statt
dessen noch die speziellere Tatsache, daß die Anzahl der Restklassen nach einem
Ideal im algebraischen Zahlkörper endlich ist.}.

\emph{Das System $\mS$ aller ganzen Größen aus $\mT$ bildet eine Ordnung.} $\mS$ umfaßt
$\mR$; denn die Elemente aus $\mR$ sind ganz, da $\mR$ einen endlichen $\mR$-Modul mit
dem Einheitselement als Basis bildet. $\mS$ hat aber auch Ringeigenschaft; denn die
aus zwei beliebigen ganzen Größen $\alpha,\beta$ abgeleitete Ordnung $\mR_{\alpha,\beta}$
wird gleich dem Produkt $\mR_\alpha\cdot\mR_\beta$, also endlich. Somit sind nach dem
Hilfssatz $\alpha\pm\beta$ und $\alpha\beta$ als Elemente einer endlichen Ordnung ganz.

\medskip
\srcspaced{Transitives Gesetz der ganzen Abhängigkeit:} Ist $\mS$ eine aus
ganzen Größen bestehende Ordnung, so ist jedes \emph{in bezug auf $\mS$ ganze Element
aus $\mT$} auch \emph{ganz in bezug auf} $\mR$. Nach Definition genügt $\alpha$ einer Gleichung:
$
        \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0
$,
ist also auch ganz in bezug auf die aus $\sigma_1,\ldots,\sigma_m$ abgeleitete
Ordnung $\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$, die als \NFolio{30}{33}Produkt
$\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$ endlich wird.
Nach dem unter 2. gegebenen
transitiven Gesetz wird somit die aus $\alpha$ abgeleitete endliche $\overline{\mS}$-Ordnung
$\overline{\mS}_\alpha$ auch eine endliche $\mR$-Ordnung, und $\alpha$ wird nach dem Hilfssatz
ganz als Element einer endlichen Ordnung.

4. Der Ring $\mR$ heißt \emph{ganz-abgeschlossen in $\mT$}, wenn jedes in bezug auf $\mR$ ganze
Element aus $\mT$ zu $\mR$ gehört. Nach der zweiten Fassung der Definition der ganzen
Größen in 3. gehört also ein Element $\alpha$ aus $\mT$ dann und nur dann zu $\mR$,
wenn es mindestens einen vom Nullmodul verschiedenen Hauptmodul $\mC$ gibt, so
daß $\mC\cdot\mR_\alpha$ einen endlichen Modul bildet\footnote{Sind in $\mR$ Nullteiler
zugelassen, so muß $\mC$ wieder als regulärer Hauptmodul vorausgesetzt werden;
ebenso muß das Element $c$ in Folgerung I als regulär vorausgesetzt werden.}.

Aus dem Begriff des ganz-abgeschlossenen Ringes hat Dedekind (3. Aufl., \S~172)
zwei wichtige Folgerungen gezogen, die es ermöglichen, diesen Begriff für die
Idealtheorie zu verwerten:

\medskip
\srcspaced{Dedekindsche Folgerung I.} \emph{$\mR$ sei ganz-abgeschlossen in $\mT$,
und außerdem sei als weitere Voraussetzung in $\mR$ der Teilerkettensatz für Ideale
(Axiom \textup{I}) erfüllt. Ist $\beta$ ein nichtganzes Element aus $\mT$, $c\ne0$ ein Element
aus $\mR$, so gibt es einen Exponenten $\sigma\geqq0$ derart, daß in der Reihe der Elemente
$
        c,\;c\beta,\ldots,c\beta^r,\ldots
$
die Elemente $c,\ldots,c\beta^\sigma$ ganz, alle übrigen nichtganz sind.}

Wären alle Elemente $c\beta^r$ ganz, so gehörten sie wegen der ganzen
Abgeschlossenheit von $\mR$ zu $\mR$. Damit aber ginge die Kette der Moduln
$\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$ --- wo $\mC$ den aus $c$, $\mB_r$ den aus
$\beta^0,\ldots,\beta^{r-1}$ abgeleiteten Modul bezeichnet --- über in eine Kette von
Idealen $\mc_1,\ldots,\mc_r,\ldots,$ mit $\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$, die nach Voraussetzung im Endlichen
abbricht. Damit aber wäre gegen die Voraussetzung $\mR_\beta$ endlich und $\beta$
ganz; es gibt somit nichtganze unter den Elementen $c\beta^r$. Weiter sind mit
irgendeinem nichtganzen Element auch alle folgenden nichtganz; denn ist
$c\beta^\tau$ ganz, also in $\mR$, so genügt $c\beta^\varrho$ für $\varrho<\tau$ der Gleichung
$
        (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0
$
und ist also auch ganz. Ist somit $c\beta^{\sigma+1}$ das erste nichtganze Element,
so wird --- da $c$ ganz --- $\sigma\geqq0$ und ist der gesuchte Exponent.

Spezialisiert man den Erweiterungsring $\mT$ zu dem Quotientenkörper von $\mR$ ---
d.\,h. zu dem durch Adjunktion aller Elementenpaare entstehenden Körper\footnote{
In bekannter Steinitzscher Fassung, J. f. M. \textbf{137}. Sind in $\mR$ Nullteiler zugelassen,
so muß an Stelle des Quotientenkörpers der Quotientenring treten, durch Adjunktion
aller Quotientenpaare, bei denen der Nenner ein reguläres Element aus $\mR$ ist.
Hier ist die \emph{Dedekindsche Folgerung II nicht mehr erfüllt}; denn $n$ wird im
allgemeinen kein reguläres Element sein.} ---, so folgt daraus die

\medskip
\srcspaced{Dedekindsche Folgerung II.} \emph{$\mR$ sei ganz abgeschlossen in seinem
Quotientenkörper $\mK$, und in $\mR$ sei der Teilerkettensatz für Ideale erfüllt. Ist
$\beta$ ein nichtganzes Element aus $\mK$, so läßt $\beta$ eine Darstellung als
Quotient von Elementen aus $\mR$ zu:
$
        \beta=m/n
$
derart, daß auch $m^2/n$ nichtganz ist.}

Setzt man $\beta=b/c$ \NFolio{30}{34}mit $c\ne0$, so werden in der Reihe
$c,c\beta=b,c\beta^2\ldots$ die beiden ersten Elemente sicher ganz, also $\sigma\geqq1$,
wo $\sigma$ den Exponenten aus Folgerung I bedeutet. Setzt man
$m=c\beta^\sigma$, $n=c\beta^{\sigma-1}$ --- wegen $\sigma\geqq1$ sind das
ganze Größen der Reihe ---, so werden $m/n=\beta$ und
$m^2/n=c\beta^{\sigma+1}$ nichtganz.

Das \emph{transitive Gesetz der ganzen Abgeschlossenheit} besteht in der Form: Ist $\mR$
ein beliebiger Ring aus $\mT$, bezeichnet $\mS$ das System aller in bezug auf $\mR$
ganzen Größen aus $\mT$, so besteht $\mS$ auch aus allen in bezug auf $\mS$ ganzen
Größen aus $\mT$. --- Denn jede in bezug auf $\mS$ ganze Größe ist auch ganz in bezug
auf $\mR$, nach dem transitiven Gesetz in 3., gehört also zu $\mS$.

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large \S~2.\par}\vspace{0.35em}{\bfseries\large Kettensätze in endlichen Modulbereichen.\par}\end{center}\nopagebreak[4]

Der Modulsatz, demzufolge sich die Kettensätze übertragen, tritt in der hier zu
gebenden Anwendung nur für Moduln eines Erweiterungsringes auf. Da der Beweis
aber im Fall eines allgemeinen Modulbereichs derselbe bleibt, soll ein solcher
zugrunde gelegt werden.

Ein System $\mathsf{M}$ von Elementen $\alpha,\beta\ldots$ heißt \emph{Modulbereich in bezug
auf einen Ring $\mR$}, wenn in $\mathsf{M}$ zwei Operationen gegeben sind, die eindeutig zu
Elementen aus $\mathsf{M}$ führen: eine additive Verknüpfung der Elemente und eine
Multiplikation der Elemente mit den Elementen aus $\mR$; wenn $\mathsf{M}$ gegenüber der
Addition eine Abelsche Gruppe bildet, während für die Multiplikation das
assoziative Gesetz erfüllt ist, und wenn das distributive Gesetz in beiden Fassungen
gilt.\footnote{Vgl. Idealtheorie, \S~9.}

Für einen Modulbereich bleiben offenbar alle unter \S~1, 1. gegebenen
Moduldefinitionen erhalten, die sich nicht auf die Multiplikation beziehen.
Insbesondere heißt $\mathsf{M}$ ein \emph{endlicher Modulbereich}, wenn es endlich viele Elemente
$\xi_1,\ldots,\xi_k$ aus $\mathsf{M}$ gibt derart, daß $\mathsf{M}$ gleich dem aus
$\xi_1,\ldots,\xi_k$ abgeleiteten Modul wird, also gleich dem System aller
Linearformen $r_1\xi_1+\ldots+r_k\xi_k$, wenn in $\mR$ ein Einheitselement
existiert, während sonst noch Zusatzglieder $n_\lambda\xi_\lambda$ hinzukommen (vgl. Anm.~$^{8)}$).

\medskip
\srcspaced{Modulsatz.} \emph{Ist $\mathsf{M}$ ein endlicher Modulbereich in bezug auf
einen kommutativen Ring $\mR$ mit Einheitselement, und gilt in $\mR$ der Teiler- bzw.
Vielfachenkettensatz der Ideale, so gilt in $\mathsf{M}$ Teiler- bzw.
Vielfachenkettensatz der Moduln.}

Der Beweis beruht darauf, daß jedem Modul aus $\mathsf{M}$ \NFolio{30}{35}eindeutig ein System von
endlich vielen Idealen aus $\mR$ zugeordnet wird derart, daß einem echten Teiler
bzw. Vielfachen des Moduls jeweils mindestens ein echtes Teiler- bzw.
Vielfachenideal entspricht.

Ein Element aus $\mathsf{M}$ heißt \emph{von der Länge $i$}, wenn es sich auf mindestens eine
Art als Linearform in $\xi_1,\ldots,\xi_i$ darstellen läßt, während es keine
Darstellung als Linearform in $\xi_1,\ldots,\xi_{i-1}$ zuläßt. Einem beliebigen
Modul $\mA$ aus $\mathsf{M}$ seien jetzt $k$ Ideale $\mathfrak a_1,\ldots,\mathfrak a_k$
aus $\mR$ zugeordnet: unter $\mA_i$ sei der Modul aller Elemente aus $\mA$ verstanden
von der Länge $\leqq i$, und $\mathfrak a_i$ bezeichne das System aller Koeffizienten
von $\xi_i$ in $\mA_i$. Dann folgt vorerst:
Ist $\mB$ ein \emph{echter Teiler} von $\mA$, sind $\mathfrak b_1,\ldots,\mathfrak b_k$ die
$\mB$ zugeordneten Ideale, so ist unter den $\mathfrak b$ mindestens ein \emph{echter
Teiler} des entsprechenden $\mathfrak a$. Aus $\mA\equiv0(\mB)$ folgt nämlich
$\mA_\lambda\equiv0(\mB_\lambda)$ und damit $\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$ für
$\lambda=1,2,\ldots,k$. Nach Voraussetzung muß es in $\mB$ nicht in $\mA$ enthaltene
Elemente geben, also auch solche kleinster Länge $i$. Dann aber wird
$\mathfrak b_i$ ein echter Teiler von $\mathfrak a_i$; denn es wird
$b_i\equiv0(\mathfrak b_i)$, $\not\equiv0(\mathfrak a_i)$, wenn
$
        \beta=b_1\xi_1+\ldots+b_i\xi_i
$
ein solches Element kleinster Länge aus $\mB$ ist. Aus
$b_i\equiv0(\mathfrak a_i)$ folgt nämlich die Existenz eines Elementes
$
        \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0(\mA)
$,
und damit die Existenz eines Elementes $\beta-\alpha\equiv0(\mB)$, $\not\equiv0(\mA)$
von kleinerer Länge als $\beta$.

Sei jetzt eine Teiler- bzw. Vielfachenkette
$
        \mA_1,\mA_2,\ldots,\mA_r,\ldots
$
vorgelegt; sei in $\mR$ der Teiler- bzw. Vielfachenkettensatz erfüllt. Bezeichnen
$\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$ die $\mA_r$ zugeordneten
Ideale, so bilden die Reihen
$
        \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,\mathfrak a_{r\lambda},\ldots
$
Teiler- bzw. Vielfachenketten für $\lambda=1,\ldots,k$; es gibt also nach Voraussetzung
einen Index $\mu$ derart, daß das Ideal $\mathfrak a_{\mu\lambda}$ gleich allen
folgenden wird für jedes $\lambda$. Dann aber wird der Modul $\mA_\mu$ nach dem
oben Bewiesenen gleich allen folgenden, womit die \emph{Kettensätze übertragen} sind.

Unmittelbar ergibt sich jetzt die

\medskip
\srcspaced{Folgerung des Modulsatzes.} \emph{Gilt in $\mR$ der
Vielfachenkettensatz modulo jedem vom Nullideal verschiedenen Ideal, so gilt in
$\mathsf{M}$ der Vielfachenkettensatz modulo jedem Modul $\mC$, dessen zugeordnete Ideale
$\mathfrak c_1,\ldots,\mathfrak c_k$ sämtlich vom Nullideal verschieden sind.}
\par Denn unter diesen Annahmen brechen die Vielfachenketten
$\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$ im Endlichen ab.

\medskip
\srcspaced{Zusatzbemerkung.} Ist $\mR$ ein Ring ohne Einheitselement, so
überträgt sich noch der Teilerkettensatz und der Vielfachenkettensatz modulo den
vom Nullideal verschiedenen Idealen. Man betrachte nämlich an Stelle von $\mA$ das
System $\overline{\mA}$ aller Elemente der Form
$
        a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k}
$,
das wieder in $\mA$ übergeht, \NFolio{30}{36}wenn man $\xi_{k+\lambda}$ durch $\xi_\lambda$ ersetzt. Diesem $\overline{\mA}$ lassen sich entsprechend
wie oben $2k$ Ideale $\mathfrak a_1,\ldots,\mathfrak a_k,\mathfrak n_1,\ldots,\mathfrak n_k$
zuordnen, wobei die $\mathfrak a_\lambda$ Ideale aus $\mR$, die
$\mathfrak n_\lambda$ Ideale aus ganzen Zahlen bedeuten. Da für die
$\mathfrak n_\lambda$ Teilerkettensatz und Vielfachenkettensatz modulo jedem
vom Nullideal verschiedenen Ideal erfüllt ist, bleibt für $\overline{\mA}$ und damit für $\mA$
der Beweis für den Teilerkettensatz erhalten, während man beim
Vielfachenkettensatz fordern muß, daß die $\mC$ bzw. $\overline{\mC}$ zugeordneten $2k$ Ideale
alle vom Nullideal verschieden sind.

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large \S~3.\par}\vspace{0.35em}{\bfseries\large Übergang zu endlichen Erweiterungskörpern.\par}\end{center}\nopagebreak[4]

Zur Einordnung der Zahl- und Funktionenkörper ist zu zeigen, wie die in der Einleitung formulierten Axiome I bis V sich beim Übergang zu endlichen Erweiterungskörpern übertragen.

1. \emph{In $\mR$ seien alle Axiome \textup{I} bis \textup{V} mit Ausnahme des Axioms \textup{II} -- Vielfachenkettensatz -- erfüllt. Es bedeute $\mK$ den Quotientenkörper von $\mR$, und $\mL$ einen endlichen Erweiterungskörper erster Art von $\mK$\footnote{Ein algebraischer Erweiterungskörper heißt nach Steinitz \glqq{}erster Art\grqq{}, wenn jedes Element Nullstelle einer Primfunktion ist, die in einem geeigneten Erweiterungskörper in lauter verschiedene Linearfaktoren zerfällt.}. Dann sind in dem System $\mS$ aller in bezug auf $\mR$ ganzen Größen aus $\mL$ dieselben Axiome erfüllt, in jeder Ordnung aus $\mS$ noch alle diese Axiome mit Ausnahme der ganzen Abgeschlossenheit.}

Nach \S~1, 3. bildet $\mS$ einen Ring, für den die Axiome III und IV -- Existenz des Einheitselementes und Ring ohne Nullteiler -- erfüllt sind. Nach \S~1, 4. Schluß ist $\mS$ \protect\Example{30}ganz abgeschlossen in $\mL$; zugleich wird $\mL$ Quotientenkörper von $\mS$, da jedes Element aus $\mL$ durch Multiplikation mit einem geeigneten Element aus $\mR$ in ein Element aus $\mS$ übergeht; Axiom V ist also erfüllt.

Der Nachweis von I ergibt sich nach bekannten Schlüssen: Als Erweiterung erster Art entsteht $\mL$ durch Adjunktion eines einzigen Elementes $\alpha$ zu $\mK$, das nach dem obigen als ganz in bezug auf $\mR$ angenommen werden darf. Neben $\alpha$ sind auch die im Galoisschen Körper von $\mL$ in bezug auf $\mK$ enthaltenen konjugierten Größen $\alpha',\alpha'',\ldots$ ganz; und somit auch ihr Differenzenprodukt und das Quadrat $D$ dieses Differenzenproduktes. Da $\alpha,\alpha',\ldots$ alle verschieden sind, wird $D$ eine von Null verschiedene Größe aus $\mK$, also wegen der ganzen Abgeschlossenheit von $\mR$ in $\mK$ eine Größe aus $\mR$. Nach den üblichen Schlüssen ist $\mS$ infolge der ganzen Abgeschlossenheit von $\mR$ enthalten in dem durch die Elemente $\xi_i=\alpha^i/D$ erzeugten in bezug auf $\mR$ endlichen Modulbereich $\mathsf{M}$; man hat dazu nur in der Darstellung eines Elementes aus $\mS$ durch die $\xi_i$ zu den konjugierten Elementen überzugehen und das lineare Gleichungssystem für die Koeffizienten der Darstellung aufzulösen. Nach dem Modulsatz in \S~2 gilt für alle $\mR$-Moduln aus $\mathsf{M}$, also insonderheit für \NFolio{30}{37}alle Ideale aus $\mS$, der Teilerkettensatz. Ebenso gilt der Teilerkettensatz für die Ideale einer beliebigen Ordnung aus $\mS$, da es sich auch hier um $\mR$-Moduln aus $\mathsf{M}$ handelt; für jede Ordnung ist aber auch Axiom III und IV erfüllt.

2. \emph{Sind in $\mR$ alle Axiome \textup{I} bis \textup{V} erfüllt, so gilt das gleiche für $\mS$. In jeder Ordnung aus $\mS$ sind noch alle Axiome mit Ausnahme der ganzen Abgeschlossenheit erfüllt.}

Unter Berücksichtigung von 1. ist nur noch das Erfülltsein von Axiom II nachzuweisen. Nach der Folgerung aus dem Modulsatz in \S~2 genügt der folgende Nachweis: Wird ein vom Nullideal verschiedenes Ideal aus $\mS$ als $\mR$-Modul $\mC$ in $\mathsf{M}$ aufgefaßt, so sind die $\mC$ zugeordneten Ideale $\mc_i$ aus $\mR$ alle vom Nullideal verschieden. Nun ist $\mC$ von gleichem endlichen linearen Rang in bezug auf $\mK$ wie $\mathsf{M}$; denn $\mC$ enthält neben irgendeinem Element $\gamma$ auch $\gamma\alpha^i$. Zu jedem $\xi_i$ gibt es also ein Element $c_i\ne0$ aus $\mR$, so daß $c_i\xi_i$ zu $\mC$ gehört; wegen der Eindeutigkeit der Darstellung durch die $\xi_i$ -- der Index soll nur die Werte kleiner als der Grad des Körpers durchlaufen -- gehört $c_i$ zu $\mc_i$, das somit vom Nullideal verschieden wird. Diese Überlegung bleibt erhalten für alle Ordnungen von gleichem Rang wie $\mathsf{M}$; für eine Ordnung von niedrigerem Rang geht man zum Quotientenkörper über, der als Zwischenkörper von $\mK$ und $\mL$ auch erster Art wird und dessen Grad in bezug auf $\mK$ mit dem linearen Rang der Ordnung übereinstimmt; für den somit die Überlegungen erhalten bleiben. Schließlich sei bemerkt, daß eine von $\mS$ verschiedene Ordnung aus $\mS$ nie ganz abgeschlossen ist; denn da jede Ordnung auch $\mR$ umfaßt, muß sie bei ganzer Abgeschlossenheit auch $\mS$ umfassen.

Zur Unterordnung von Zahl- und Funktionenkörpern genügt es somit das Erfülltsein der Axiome I bis V für die Grundbereiche -- ganze Zahlen, Polynome einer Unbestimmten, Funktionalbereich der Polynome mehrerer Unbestimmter -- nachzuweisen.

3. \emph{Für den Ring $\mR$ der ganzen rationalen Zahlen bzw. der Polynome einer Unbestimmten mit Koeffizienten aus einem Körper sind die Axiome \textup{I} bis \textup{V} erfüllt.} Dabei folgt I und II entweder daraus, daß es nach jeder von Null verschiedenen Zahl bzw. nach einem solchen Polynom einer Unbestimmten nur endlich viele bzw. endlich viele linear-unabhängige Restklassen gibt -- oder auch aus der Tatsache, daß jedes Ideal Hauptideal wird; denn daraus ergibt sich die eindeutige Zerlegbarkeit der Ideale als Potenzprodukt von Primidealen, demzufolge ein vom Nullideal verschiedenes \NFolio{30}{38}Ideal nur durch endlich viele teilbar wird. Axiom III und IV ist offenbar erfüllt, letzteres eine Folge der Gleichheitsdefinition; die ganze Abgeschlossenheit V folgt daraus, daß vermöge der bis auf Einheiten -- Teiler der Eins -- eindeutigen Zerlegbarkeit der Elemente aus $\mR$ in unzerlegbare jedes nicht in $\mR$ enthaltene Element des Quotientenkörpers sich als Quotient zweier teilerfremder Elemente aus $\mR$ darstellen läßt, so daß also keine Potenz des Zählers durch den Nenner teilbar wird. Ein solches Element kann mithin keiner Gleichung genügen, die es als ganz in bezug auf $\mR$ charakterisiert.

4. \emph{Es bedeute jetzt $\mR$ den Ring aller Polynome in mehreren Unbestimmten mit Koeffizienten aus einem Körper oder mit ganzen rationalen Zahlkoeffizienten.} Dann sind die Axiome III, IV, V wie unter 3. erfüllt; denn auch hier gilt die bis auf Einheiten eindeutige Zerlegbarkeit der Elemente in unzerlegbare. Daß der Teilerkettensatz I erfüllt ist, ist eine unmittelbare Folge des Hilbertschen Satzes von der Existenz der Idealbasis; während der Vielfachenkettensatz II hier nicht gilt.

Man kann aber durch Übergang zum \emph{Funktionalbereich}, was einer Beschränkung auf Ideale höchster Dimension entspricht, auch noch die Gültigkeit von Axiom II erreichen; die Gültigkeit von I läßt sich dann wie unter 3., ohne Heranziehung des Hilbertschen Satzes, nachweisen. Man adjungiere nämlich zu $\mR$ eine Unbestimmte $u$, betrachte also den \emph{Ring $\mR^*$ aller Polynome in $u$ mit Koeffizienten aus} $\mR$, wobei Gleichheit als Koeffizientengleichheit definiert ist. Bezeichnet man wie üblich ein Polynom aus $\mR^*$ als primitiv (in bezug auf $\mR$), wenn der größte gemeinsame Teiler seiner Koeffizienten -- Teiler im Sinn von Polynom aus $\mR$, nicht Idealteiler -- eine Einheit aus $\mR$ wird, so wird jedes Polynom aus $\mR^*$ Produkt eines Elementes aus $\mR$ mit einem primitiven Polynom aus $\mR^*$, und das Produkt primitiver Polynome aus $\mR^*$ wird wieder primitiv.

\emph{Die Gesamtheit der Elemente des Quotientenkörpers von $\mR^*$, deren Nenner primitive Polynome aus $\mR^*$ sind, bildet somit einen Ring, den Funktionalbereich $\mF$ von $\mR$.} In diesem Funktionalbereich $\mF$ sind alle und nur die Elemente Einheiten, deren Zähler und Nenner primitive Polynome aus $\mR^*$ sind; jedes Element aus $\mF$ läßt sich somit eindeutig als Produkt eines Elementes aus $\mR$ und einer Einheit aus $\mF$ darstellen. Damit überträgt sich der Zerlegungssatz der Elemente aus $\mR$ auf die Elemente aus $\mF$; für $\mF$ ist somit neben den Axiomen III und IV auch V wie unter 3. erfüllt.

In $\mF$ wird ferner jedes Ideal \emph{Hauptideal}. Ein Ideal enthält nämlich neben irgendeinem Element aus $\mF$ auch das durch Multiplikation mit einer Einheit daraus hervorgehende aus $\mR$; und neben irgend zwei Elementen aus $\mR$ auch ihren größten gemeinsamen Teiler. Denn neben $f(x)=t(x)\overline f(x)$ und $g(x)=t(x)\overline g(x)$ gehört \NFolio{30}{39}auch $t(x)(\overline f(x)+u\overline g(x))$ zum Ideal, also auch $t(x)$, wenn $\overline f$ und $\overline g$ teilerfremd sind und ihre lineare Kombination somit eine Einheit wird. Geht man also von einem beliebigen Element $f(x)$ des Ideals aus, und gibt es im Ideal ein durch dieses nicht teilbares $g(x)$, so gehört auch der größte gemeinsame Teiler $t(x)$ zum Ideal und wird ein echter Teiler von $f(x)$, so daß die endlich oftmalige Wiederholung auf ein Basiselement des Ideals führt, das Ideal also als Hauptideal erkannt ist. Damit gilt aber in $\mF$ die eindeutige Zerlegbarkeit der Ideale als Potenzprodukte von Primidealen, die der Zerlegung der Elemente aus $\mR$ entspricht; und hieraus folgt wie unter 3. das Erfülltsein der Axiome I und II. Bei den in Betracht kommenden Erweiterungskörpern des Quotientenkörpers von $\mF$ handelt es sich dabei nur um solche, die durch Adjunktion eines Elementes aus $\mS$ erzeugt werden können\footnote{Das System der in bezug auf $\mF$ ganzen Größen dieser Erweiterungskörper gewinnt man auch, indem man von $\mS$ entsprechend zu einem Funktionalbereich übergeht, wie von $\mR$ zu $\mF$. Vgl. etwa J. König, Algebraische Größen, Leipzig 1903, S. 468/69.}. Damit ist unter Berücksichtigung von 1. und 2. für \emph{Zahl- und Funktionenkörper die Gültigkeit der Axiome \textup{I} bis \textup{V} erkannt}.

\par\Needspace{5.8\baselineskip}\begin{center}{\bfseries\large \S~4.\par}\vspace{0.35em}{\bfseries\large Isomorphiesätze. Direkte Summen.\par}\end{center}\nopagebreak[4]

Im folgenden wird nur Ring- bzw. Moduleigenschaft aber kein weiteres Axiom vorausgesetzt.

1. Sind $\mathsf{M}$ und $\overline{\mathsf{M}}$ Modulbereiche in bezug auf $\mR$ (\S~2), so heißt $\mathsf{M}$ zu $\overline{\mathsf{M}}$ \emph{homomorph} (genauer: \emph{modul-homomorph}), $\mathsf{M}\sim\overline{\mathsf{M}}$, wenn jedem Element aus $\mathsf{M}$ ein und nur ein Element aus $\overline{\mathsf{M}}$ entspricht, derart, daß dadurch $\overline{\mathsf{M}}$ erschöpft wird\footnote{Alles im Sinne der in $\overline{\mathsf{M}}$ herrschenden Gleichheitsdefinition, vgl. Anmerkung~$^{6)}$.}; und wenn bei dieser Zuordnung die Differenz und die Multiplikation mit demselben Element aus $\mR$ sich entsprechen; wenn also aus $\beta\sim\overline\beta$ und $\gamma\sim\overline\gamma$ stets folgt: $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$ und $r\beta\sim r\overline\beta$.

Einem $\mR$-Modul $\mB$ aus $\mathsf{M}$ entspricht also homomorph ein $\mR$-Modul $\overline{\mB}$ aus $\overline{\mathsf{M}}$; und die \emph{Gesamtheit} $\mC^*$ der Elemente aus $\mathsf{M}$, denen Elemente eines $\mR$-Moduls $\overline{\mC}$ aus $\overline{\mathsf{M}}$ entsprechen, bildet einen durch $\overline{\mC}$ eindeutig bestimmten $\mR$-Modul in $\mathsf{M}$, den $\overline{\mC}$ zugeordneten Modul $\mC^*$ mit $\mC^*\sim\overline{\mC}$. Ist insbesondere $\mA$ der dem Nullelement aus $\overline{\mathsf{M}}$ zugeordnete Modul, so wird $\mC^*$ ein Teiler von $\mA$ und zerfällt in Klassen von modulo $\mA$ kongruenten Elementen aus $\mathsf{M}$, derart daß diese Klassen den Elementen aus $\mC\Sic{202}$ ein-eindeutig entsprechen. Geht man von $\mB$ in $\mathsf{M}$ über zu $\overline{\mB}$ in $\overline{\mathsf{M}}$, und von da zurück zu $\mB^*$, so wird $\mB^*=(\mB,\mA)$; also gleich dem größten \NFolio{30}{40}gemeinsamen Teiler von $\mB$ und $\mA$; es wird also $\mB^*=\mB$, wenn $\mB$ Teiler von $\mA$.

Ist das Entsprechen der Elemente aus $\mathsf{M}$ und $\overline{\mathsf{M}}$ umkehrbar eindeutig, so heißen die Bereiche \emph{isomorph} (genauer \emph{modul-isomorph}) $\mathsf{M}\simeq\overline{\mathsf{M}}$.

Ist $\mA$ ein beliebiger $\mR$-Modul aus $\mathsf{M}$, so entsteht ein zu $\mathsf{M}$ homomorpher Modulbereich $\overline{\mathsf{M}}$ -- der \emph{Restklassenmodul} $\mathsf{M}\mid\mA$ --, indem man die Kongruenz nach $\mA$ als neue Gleichheitsbeziehung auffaßt. Jedem Element aus $\mathsf{M}$ sind dabei alle und nur die ihm gleichen aus $\overline{\mathsf{M}}$ zugeordnet. Geht man in $\overline{\mathsf{M}}$ von der Gleichheitsdefinition zur Identität über, so heißt das, daß man alle in $\overline{\mathsf{M}}$ gleichen Elemente in einer Klasse -- \emph{Restklasse} -- zusammenfaßt und diese Restklassen als neue Elemente von $\overline{\mathsf{M}}$ auffaßt\footnote{Vgl. dazu Anmerkung~$^{6)}$.}.

Durch den \emph{Übergang zum Restklassenmodul wird jeder Homomorphismus erzeugt}; denn ist $\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$, und ist $\mA$ der dem Nullelement aus $\overline{\overline{\mathsf{M}}}$ zugeordnete Modul, so wird, wie oben gezeigt, $\overline{\overline{\mathsf{M}}}$ \emph{isomorph dem Restklassenmodul} $\mathsf{M}\mid\mA$.

2. \srcspaced{Erster Isomorphiesatz.} \emph{Bedeutet $\overline{\mathsf{M}}$ den Restklassenmodul $\mathsf{M}\mid\mA$, und ist $\mC$ Teiler von $\mA$, so gilt der Isomorphismus: $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$.} Denn die Kongruenz nach $\mA$ ist zugleich eine Kongruenz nach $\mC$; nach $\mA$ gleiche Elemente bleiben also gleich nach $\mC$, und man kann mithin den Restklassenmodul $\mathsf{M}\mid\mC$ -- also die Gleichheit nach $\mC$ -- bilden, indem man zuerst die Elemente nach $\mA$ gleichsetzt, also zu $\overline{\mathsf{M}}$ übergeht, und unter diesen die nach $\mC$ gleichen zusammenfaßt, was in $\overline{\mathsf{M}}$ dem Gleichsetzen nach $\overline{\mC}$, also der Bildung von $\overline{\mathsf{M}}\mid\overline{\mC}$ entspricht.

\srcspaced{Zweiter Isomorphiesatz.} \emph{Sind $\mB$ und $\mA$ Moduln aus $\mathsf{M}$, so gilt der Isomorphismus: $(\mB,\mA)\mid\mA\simeq \mB\mid[\mB,\mA]$.} Denn nach 1. wird $\mB$ homomorph zu $\overline{\mB}$, wenn $(\mB,\mA)\mid\mA$ gleich $\overline{\mB}$ gesetzt wird; und da hierbei allen Elementen aus $[\mB,\mA]$ und nur diesen das Nullelement in $\overline{\mB}$ entspricht, so kommt wieder nach 1. der obige Isomorphismus.

3. Sind $\mR$ und $\overline{\mR}$ (kommutative) Ringe, so heißt $\mR$ \emph{homomorph} zu $\overline{\mR}$ (genauer \emph{ring-homomorph}), $\mR\sim\overline{\mR}$, wenn jedem Element aus $\mR$ ein und nur ein Element aus $\overline{\mR}$ entspricht derart, daß dadurch $\overline{\mR}$ erschöpft wird; und wenn bei dieser Zuordnung Differenz und Produkt sich entsprechen. Ist das Entsprechen der Elemente umkehrbar eindeutig, so heißen die Ringe \emph{isomorph} (genauer \emph{ring-isomorph}), $\mR\simeq\overline{\mR}$.

Alle Überlegungen unter 1. und 2. bleiben erhalten, wenn man die Moduln durch Ideale in $\mR$ ersetzt\footnote{Bei nichtkommutativen Ringen müssen zweiseitige Ideale zugrunde gelegt werden.}, und wenn der Begriff des Modul-Homomorphismus und Modul-Isomorphismus durch Ring-Homomorphismus und Ring-Isomorphismus ersetzt wird. Insbesondere entsteht, wenn $\mc$ \NFolio{30}{41}ein Teiler von $\ma$ ist, der \emph{Restklassenring} $\mc\mid\ma$, indem die Kongruenz nach $\ma$ als neue Gleichheitsbeziehung eingeführt wird, wobei zu beachten ist, daß jetzt noch die Produkte von Restklassen definiert sind.

Es wird $\mc$ homomorph zu $\mc\mid\ma$; jeder Homomorphismus ist auf diese Art erzeugt, und es gelten wie unter 2. die Isomorphiesätze:

\srcspaced{Erster Isomorphiesatz.} Bedeutet $\overline{\mR}$ den Restklassenring $\mR\mid\ma$, und ist $\mc$ Teiler von $\ma$, so wird $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$ im Sinne des Ring-Isomorphismus.

\srcspaced{Zweiter Isomorphiesatz.} Sind $\mb$ und $\ma$ Ideale aus $\mR$, so gilt der Ring-Isomorphismus: $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$\footnote{Diese aus der Gruppentheorie bekannten Isomorphiesätze finden sich für Moduln in etwas speziellerer Fassung zuerst bei Dedekind (vgl. 3. Aufl., S. 484). Die obige Fassung für Ideale findet sich bei Masazo Sono: On Congruences. I., II., III., IV. Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919). Vgl. 2, S. 215. Explizit ausgesprochen ist jeweils nur der zweite Isomorphiesatz.}.

4. Im folgenden sollen die Rechenregeln über \emph{teilerfremde Ideale} zusammengestellt werden\footnote{Und zwar in der auf Dedekind zurückgehenden Form (4. Aufl., \S~178, III bis VIII). Das in neueren Darstellungen durchweg auftretende Rechnen mit dem Einheitselement ist viel umständlicher.}, aus denen sich in 5. die Sätze über direkte Summen ergeben werden. In dem kommutativen Ring $\mR$ werde die \emph{Existenz des Einheitselementes $e$} der Multiplikation vorausgesetzt. Es wird also $\ma=\mo\ma$ für jedes Ideal aus $\mR$, unter $\mo$ das Einheitsideal verstanden. Zwei Ideale $\ma,\mb$ heißen teilerfremd, wenn ihr größter gemeinsamer Teiler $(\ma,\mb)$ gleich $\mo$ wird.

4$\alpha$. \emph{Ist $(\ma,\mb)=\mo$, so wird $(\ma,\mb\mc)=(\ma,\mc)$.} Denn $(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ wird durch $(\ma,\mb\mc)$ teilbar und umgekehrt. Daraus folgt:

4$\beta$. \emph{Aus $\mc\mb\equiv0(\ma)$ und $(\ma,\mb)=\mo$ folgt $\mc\equiv0(\ma)$.} Denn $\mc\mb\equiv0(\ma)$ ist gleichbedeutend mit $(\ma,\mb\mc)=\ma$; also wird wegen $(\ma,\mb)=\mo$ auch $(\ma,\mc)=\ma$ oder $\mc\equiv0(\ma)$. Es folgt weiter:

4$\gamma$. \emph{Ist jedes der Ideale $\ma_1,\ldots,\ma_r$ teilerfremd zu jedem der Ideale $\mb_1,\ldots,\mb_s$, so wird das Produkt der $\ma_i$ teilerfremd zu dem Produkt der $\mb_i$.} Denn aus $(\ma,\mb)=\mo$ und $(\ma,\mc)=\mo$ kommt $(\ma,\mb\mc)=\mo$, woraus durch endlich oftmalige Wiederholung die Behauptung folgt.

Aus 4$\alpha$ und 4$\gamma$ ergibt sich:

4$\delta$. \emph{Sind die Ideale $\mb_1,\ldots,\mb_r$ paarweise teilerfremd, also $(\mb_i,\mb_k)=\mo$ für $i\ne k$, so wird ihr kleinstes gemeinsames Vielfaches gleich ihrem Produkt.} Sei $(\ma,\mb)=\mo$, $\mv=[\ma,\mb]$; dann wird $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0(\ma,\mb)\Sic{203}$; \NFolio{30}{42}wegen $\ma\mb\equiv0(\mv)$ kommt also $\mv=\ma\mb$, woraus durch endlich oftmalige Wiederholung unter Beachtung von 4$\gamma$ die Behauptung folgt.

4$\varepsilon$. \emph{Sind die Ideale $\mb_1,\ldots,\mb_r$ paarweise teilerfremd, wird $\ma_i=[\mb_1,
\ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\ldots\mb_{i-1}\mb_{i+1}\ldots\mb_r$ gesetzt, so wird $(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$ und also $(\ma_1,
\ldots,\ma_r)=\mo$.} Denn nach dem distributiven Gesetz wird $(\ma_1,\ma_2)=\mb_3\ldots\mb_r(\mb_2,\mb_1)=\mb_3\ldots\mb_r$; und also $(\ma_1,\ma_2,\ma_3)=\mb_4\ldots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\ldots\mb_r$, woraus durch endlich oftmalige Wiederholung bei passender Numerierung die Behauptung folgt.

Es wird $\ma_i$ als Komplement von $\mb_i$ in der Darstellung $\mm=[\mb_1,\ldots,\mb_r]$ bezeichnet.

5. In dem kommutativen Ring $\mR$ sei wieder die Existenz des Einheitselementes der Multiplikation vorausgesetzt. Der Ring $\mR$ heißt \emph{direkte Summe} der Ideale $\ma_1,\ldots,\ma_r$, -- in Zeichen: $\mR=\ma_1+\ma_2+\ldots+\ma_r$ -- wenn jedes Element $c$ aus $\mR$ sich auf eine und nur eine Art darstellen läßt in der Form: $c=a_1+a_2+\ldots+a_r$, wo jeweils $a_i$ Element aus $\ma_i$.

\emph{Ist das Nullideal kleinstes gemeinsames Vielfaches der paarweise teilerfremden Ideale $\mb_1,\ldots,\mb_r$, und ist $\ma_i$ das Komplement von $\mb_i$, so wird $\mR$ direkte Summe der Ideale $\ma_1,\ldots,\ma_r$.} Denn wegen $\mo=(\ma_1,\ldots,\ma_r)$ läßt jedes Element aus $\mR$ mindestens eine additive Darstellung durch die $\ma_i$ zu; wegen $[\ma_i,\mb_i]=(0)$ ist diese Darstellung eindeutig; denn aus $0=a_1+a_2+\ldots+a_r=a_i+b_i$ kommt $a_i=0$. Nach dem zweiten Isomorphiesatz werden die $\ma_i$ \emph{isomorph dem Restklassenring $\mR\mid\mb_i$}. Es gelten die \glqq{}Orthogonalitätsrelationen\grqq{} $\ma_i\ma_k=(0)$ für $i\ne k$ und $\ma_i^2=\ma_i$, letzteres wegen $\ma_i=\mo\ma_i$.

\emph{Existiert umgekehrt eine Darstellung von $\mR$ als direkte Summe -- $\mR=\ma_1+\ma_2+\ldots+\ma_r$ -- und setzt man $\mb_i=(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\ldots+\ma_{i-1}+\ma_{i+1}+\ldots+\ma_r$, so werden die $\mb_i$ paarweise teilerfremd und ihr kleinstes gemeinsames Vielfaches gleich dem Nullideal.} Denn aus $\mo=(\ma_i,\mb_i)$ folgt $\mo=(\mb_k,\mb_i)$ für $k\ne i$, da $\mb_k$ Teiler von $\ma_i$. Sei weiter $c$ teilbar durch alle $\mb_i$, so kommt
$
 c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)}
$,
wo jeweils $a_i^{(\lambda)}\equiv0(\ma_i)$. Aus der Eindeutigkeit der Darstellung folgt also, da jeweils eine Komponente zu Null wird: $0=a_1^{(\lambda)},\ldots,0=a_r^{(\lambda)}$ für jedes $\lambda$ und damit $c=0$.\footnote{Die unter 5. gegebenen Sätze sind Spezialfälle eines allgemeinen Satzes über den Zusammenhang zwischen direkter Summe und direktem Durchschnitt. Vgl. H. Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. \textbf{20} (1924), S. 165--187, \S~6. Die dort gegebenen Überlegungen bleiben auch bei so allgemeiner Fassung des Gruppenbegriffs erhalten, daß Moduln und Ideale sich als Spezialfall unterordnen.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~5.\par}
\vspace{0.35em}
{\bfseries\large Primideale und Primärideale.\par}
\end{center}\nopagebreak[4]

Es sei wieder $\mR$ ein kommutativer Ring, für \NFolio{30}{43}den kein weiteres Axiom -- auch nicht Existenz des Einheitselementes -- vorausgesetzt werde. Es sollen die Grundtatsachen über Primideale und Primärideale zusammengestellt werden\footnote{In Idealtheorie, \S~4, ist Axiom I des Teilerkettensatzes vorausgesetzt, und es tritt deshalb nicht scharf hervor, welche Eigenschaften der Prim- und Primärideale von diesem Axiom unabhängig sind.}.

1. Ein Ideal $\mpideal$ aus $\mR$ heißt \emph{schwaches Primideal}, wenn der Restklassenring $\mR\mid\mpideal$ ein Ring ohne Nullteiler ist; wenn also aus $a\not\equiv0(\mpideal)$ und $b\not\equiv0(\mpideal)$ stets folgt $ab\not\equiv0(\mpideal)$. Ein Ideal $\mpideal^*$ aus $\mR$ heißt \emph{starkes Primideal}, wenn der Restklassenring $\mR\mid\mpideal^*$ ein Ring ohne Nullteiler\emph{ideale} ist; wenn also aus $\ma\not\equiv0(\mpideal^*)$ und $\mb\not\equiv0(\mpideal^*)$ stets folgt $\ma\mb\not\equiv0(\mpideal^*)$.
\emph{Jedes starke Primideal ist zugleich schwaches Primideal}, wie die Spezialisierung von $\ma,\mb$ zu Hauptidealen zeigt. Umgekehrt ist auch \emph{jedes schwache Primideal zugleich starkes Primideal}; man kann also von \emph{Primidealen} schlechthin sprechen. Denn sei $\mpideal$ schwaches Primideal; sei $\ma\not\equiv0(\mpideal)$ und $\mb\not\equiv0(\mpideal)$; seien weiter $a$ und $b$ Elemente aus $\ma$ und $\mb$, so daß $a\not\equiv0(\mpideal)$ und $b\not\equiv0(\mpideal)$. Dann kommt $ab\not\equiv0(\mpideal)$ und damit $\ma\mb\not\equiv0(\mpideal)$; also ist $\mpideal$ auch starkes Primideal.

2. Ein Ideal $\mq$ aus $\mR$ heißt \emph{schwaches Primärideal}, wenn im Restklassenring $\mR\mid\mq$ eine Potenz jedes Nullteilers verschwindet; wenn also aus $a\not\equiv0(\mq)$ und $b^\varkappa\not\equiv0(\mq)$ für jedes $\varkappa$ stets folgt $ab\not\equiv0(\mq)$. Das System $\mpideal$ aller Elemente aus $\mR$, die Nullteiler aus $\mR\mid\mq$ werden, bildet ein Ideal, und zwar ein Primideal, das Teiler von $\mq$ wird, das \emph{zugehörige Primideal}. Denn neben $a$ wird auch $ra$ Nullteiler, neben $a$ und $b$ auch $a-b$; letzteres da mit $a^\varkappa$ und $b^\lambda$ stets $(a-b)^{\varkappa+\lambda}$ durch $\mq$ teilbar wird. Ist ferner $a$ kein Nullteiler, so wird nach Definition auch keine Potenz von $a$ Nullteiler; aus $a\not\equiv0(\mpideal)$ und $b\not\equiv0(\mpideal)$ folgt also $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$ und damit $ab\not\equiv0(\mpideal)$.

Ein Ideal $\mq^*$ aus $\mR$ heißt \emph{starkes Primärideal}, wenn im Restklassenring $\mR\mid\mq^*$ eine Potenz jedes Nullteiler\emph{ideals} verschwindet; wenn also aus $\ma\not\equiv0(\mq^*)$ und $\mb^\varkappa\not\equiv0(\mq^*)$ für jedes $\varkappa$ stets folgt $\ma\mb\not\equiv0(\mq^*)$. Wie bei schwachen Primäridealen zeigt man: Der größte gemeinsame Teiler aller Idale\Sic{204} aus $\mR$, die Nullteilerideale aus $\mR\mid\mq^*$ werden, bildet ein Primideal, das Teiler von $\mq^*$ wird, das \emph{zugehörige Primideal}. Umgekehrt sagt man von allen Primäridealen, die dasselbe zugehörige Primideal $\mpideal$ besitzen, sie \glqq{}gehören zu $\mpideal$\grqq{}.

\emph{Jedes starke Primärideal ist zugleich schwaches Primärideal}, \NFolio{30}{44}wie die Spezialisierung von $\ma,\mb$ zu Hauptidealen zeigt. Im allgemeinen \emph{gilt aber nicht die Umkehrung}\footnote{Das zeigt das folgende, mir von R. Hölzer mitgeteilte Beispiel. Sei $\mR$ der Polynombereich von abzählbar vielen Unbestimmten $x_i$ mit Koeffizienten aus einem Körper; sei $\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$. Nullteiler im Restklassenring sind alle und nur die durch $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$ teilbaren Polynome, und es wird jeweils eine Potenz dieser Nullteiler durch $\mq$ teilbar; $\mq$ ist also \emph{schwaches Primärideal} mit $\mpideal$ als zugehörigem Primideal. Dagegen ist $\mq$ \emph{kein starkes Primärideal}; denn setzt man $\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$ und $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$, so wird $\ma\mb\equiv0(\mq)$, aber keine Potenz von $\ma$ oder $\mb$ durch $\mq$ teilbar.}. \emph{Wird jedoch in $\mR$ das Axiom \textup{I} des Teilerkettensatzes vorausgesetzt, so wird jedes schwache Primärideal zugleich starkes Primärideal;} man kann also von \emph{Primäridealen} schlechthin sprechen. Dann sei $\mq$ schwaches Primärideal; sei $\ma\not\equiv0(\mq)$ und $\mb^\varkappa\not\equiv0(\mq)$ für jedes $\varkappa$. Dann \emph{gibt es Elemente} $a$ aus $\ma$ und $b$ aus $\mb$, so daß $a\not\equiv0(\mq)$ und $b^\varkappa\not\equiv0(\mq)$ für jedes $\varkappa$; mithin kommt $ab\not\equiv0(\mq)$ und damit $\ma\mb\not\equiv0(\mq)$. Denn wenn zu jedem $b$ aus $\mb$ ein Exponent $\lambda$ existiert, so daß $b^\lambda\equiv0(\mq)$ wird, so wird $\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$ unter $\lambda_1,\ldots,\lambda_r$ die Exponenten der endlich vielen Basiselemente verstanden\footnote{Um von Axiom I auf die endliche Idealbasis schließen zu können, muß eine feste Wohlordnung in $\mR$ zugrunde gelegt werden (vgl. \S~6).}. Diese letztere Überlegung zeigt noch: Es gibt einen (kleinsten) Exponenten $\varrho$ derart, daß $\mpideal^\varrho\equiv0(\mq)$ wird, wo $\mpideal$ das zugehörige Primideal bedeutet; $\varrho$ heißt der \emph{Exponent von $\mq$}.

3. Im folgenden sei der Teilerkettensatz wieder \emph{nicht vorausgesetzt}. Das kleinste gemeinsame Vielfache $[\ma_1,\ldots,\ma_r]$ von endlich vielen Idealen heißt eine \emph{kürzeste Darstellung}, wenn kein $\ma_i$ im kleinsten gemeinsamen Vielfachen der übrigen aufgeht, wenn also kein $\ma_i$ weggelassen werden kann.

\emph{Das kleinste gemeinsame Vielfache von endlich vielen, zu demselben Primideal $\mpideal$ gehörigen schwachen bzw. starken Primäridealen ist wieder schwaches Primärideal mit $\mpideal$ als zugehörigem Primideal. Eine kürzeste Darstellung durch endlich viele, zu verschiedenen Primidealen gehörigen schwache bzw. starke Primärideale ist kein schwaches bzw. starkes Primärideal.} Sei $\mathfrak{k}=[\mq_1,\ldots,\mq_r]$ und $\mpideal$ zugehöriges Primideal der schwachen Primärideale $\mq_i$; dann besteht $\mpideal$ auch aus der Gesamtheit der Elemente, von denen eine Potenz durch $\mathfrak{k}$ teilbar wird. Aus $a\not\equiv0(\mathfrak{k})$ und $b^\varkappa\not\equiv0(\mathfrak{k})$ für jedes $\varkappa$ folgt also $b\not\equiv0(\mpideal)$ und $a\not\equiv0(\mq_i)$ für mindestens einen Index $i$; also $ab\not\equiv0(\mq_i)$ und damit $ab\not\equiv0(\mathfrak{k})$. Ersetzt man durchweg die Elemente durch Ideale, so läßt sich nicht mehr $\mb\not\equiv0(\mpideal)$ schließen.

Sei jetzt $\mm=[\mq_1,
\ldots,\mq_r]$ mit $\mpideal_i\ne\mpideal_k$ für $i\ne k$ eine kürzeste Darstellung durch schwache Primärideale und sei $r\geqq2$. Dann gibt es mindestens ein zugehöriges Primideal, etwa $\mpideal_1$, das in keinem der übrigen aufgeht; denn jede echte Vielfachenkette der $\mpideal$ muß nach höchstens $r$ Schritten abbrechen. Somit gibt es Elemente $a_i$ aus $\mpideal_i$, derart, daß $a_i^{\varrho_i}\equiv0(\mq_i)$ \NFolio{30}{45}und $a_2\not\equiv0(\mpideal_1);\ \ldots\ a_r\not\equiv0(\mpideal_1)$ wird. Ist weiter $q_1\not\equiv0(\mm)$ ein Element aus $\mq_1$, so wird $q_1 a_2^{\varrho_2}\ldots a_r^{\varrho_r}\equiv0(\mm)$, aber keine Potenz von $(a_2^{\varrho_2}\ldots a_r^{\varrho_r})$ durch $\mm$ teilbar, da sonst Teilbarkeit durch $\mpideal_1$ folgen würde; $\mm$ ist also kein schwaches Primärideal. Ersetzt man durchweg die Elemente durch Ideale, also $q_1$ durch $\mq_1$ und $a_i$ durch $\ma_i[\not\equiv(\mpideal_1)\Sic{205}$, aber $\ma_i^{\varrho}\Sic{206}\equiv0(\mq_i)]$, so ergibt sich der Beweis für starke Primärideale\footnote{Diese Modifikation meines ursprünglichen Beweises, durch die der Teilerkettensatz entbehrlich wird, verdanke ich B. L. van der Waerden.}.

4. \emph{Modul- und Idealquotient.} Sei $\mT$ ein Erweiterungsring von $\mR$, seien $\mA,\mB,\mC,\ldots,$ $\mR$-Moduln in $\mT$. Der \emph{Quotient} $\mC=\mA:\mB$ ist definiert als ein Modul, der den Bedingungen genügt: $\mC\mB\equiv0(\mA)$ und aus $\mD\mB\equiv0(\mA)$ folgt $\mD\equiv0(\mC)$ -- es ist also $\mC$ der \glqq{}kleinste\grqq{} Modul, für den $\mC\mB\equiv0(\mA)$ wird. Dadurch ist der Quotient eindeutig bestimmt als größter gemeinsamer Teiler aller Moduln $\mD$, für die $\mD\mB\equiv0(\mA)$ gilt; solche $\mD$ existieren, da der Nullmodul sicher ein solcher Modul ist.

Aus der Definition folgt: Ist $\mB$ ein Vielfaches von $\overline{\mB}$, so wird $\mA:\overline{\mB}$ ein Vielfaches von $\mA:\mB$. Ist $\mA$ ein Vielfaches von $\overline{\mA}$, so wird $\mA:\mB$ ein Vielfaches von $\overline{\mA}:\mB$. Es wird
$
        \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB
$.
Fällt der Erweiterungsring $\mT$ mit $\mR$ zusammen, so geht der Modulquotient in den \emph{Idealquotient} $\ma:\mb$ über, für den somit auch die obigen Rechenregeln gelten. Wegen $\ma\mb\equiv0(\ma)$ folgt hier noch $\ma\equiv0(\ma:\mb)$.

5. \emph{Ist $\ma:\mb=\ma$, so heißt $\mb$ prim zu $\ma$.} Ein Ideal $\mb$ ist also dann und nur dann prim zu $\ma$, wenn aus $\md\mb\equiv0(\ma)$ stets folgt $\md\equiv0(\ma)$. Aus den Rechenregeln unter 4. folgt: \emph{Sind $\mb$ und $\mc$ prim zu $\ma$, so ist auch ihr Produkt nnd\Sic{207} ihr kleinstes gemeinsames Vielfaches prim zu $\ma$.} Ist sowohl $\mb$ prim zu $\ma$, wie $\ma$ prim zu $\mb$, so heißen $\ma$ und $\mb$ gegenseitig prim. Aus \S~4, 4$\beta$ folgt: Sind $\ma$ und $\mb$ teilerfremd, so sind sie auch gegenseitig prim.

\setcounter{footnote}{25}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~6.\par}
\vspace{0.35em}
{\bfseries\large Idealtheorie bei Voraussetzung des Teilerkettensatzes.\par}
\end{center}\nopagebreak[4]

Zugrunde gelegt sei ein (kommutativer) Ring $\mR$, für den \emph{Axiom I des Teilerkettensatzes erfüllt} ist; weiter sei im folgenden stets eine feste \emph{Wohlordnung aller Elemente} aus $\mR$ zugrunde gelegt. Damit ist aber zugleich auch eine \emph{Wohlordnung aller Ideale} aus $\mR$ gegeben. Denn die beiden Voraussetzungen ergeben sofort, daß jedes Ideal aus $\mR$ eine aus endlich vielen Elementen bestehende Idealbasis besitzt. Geht man also von der Wohlordnung der Elemente aus $\mR$ über zu einer quasi-lexikographischen Anordnung \NFolio{30}{46}aller endlichen Untermengen von $\mR$%
\footnote{Darunter ist folgendes zu verstehen: die Elemente $a_1,\ldots,a_n$ einer endlichen Untermenge $\mathfrak A_n$ seien so bezeichnet, daß die Anordnung der Indizes mit der in $\mR$ gegebenen Wohlordnung übereinstimmt. Jede Untermenge $\mathfrak A_n$ gehe einer solchen mit $m>n$ Elementen voran. Sind $\mathfrak A_n$ und $\mathfrak B_n$ Untermengen von gleich vielen Elementen, so heiße $\mathfrak A_n$ früher als $\mathfrak B_n$, wenn das erste Element $a_i$, das von dem entsprechenden $b_i$ verschieden ist, in der Wohlordnung von $\mR$ dem $b_i$ vorangeht. Damit ist jedem System endlicher Untermengen ein erstes Element $\mathfrak A_n$ zugeordnet.\par Bei gegebener Wohlordnung von $\mR$ bedarf es also keines weiteren Auswahlpostulats; ist insbesondere $\mR$ abzählbar --- wie etwa im Fall des algebraischen Zahlkörpers ---, so liegt überhaupt kein Auswahlpostulat zugrunde.\par Auf die Rolle des Auswahlpostulats in der Idealtheorie ist ohne nähere Ausführungen in Idealtheorie, Anmerkung~$^{9)}$, hingewiesen.},
und ordnet jedem Ideal als ausgezeichnete Basis die unter den verschiedenen möglichen Basen erste in der Wohlordnung der endlichen Untermengen zu, so sind mit den endlichen Untermengen auch die Ideale wohlgeordnet.

\srcspaced{Satz I.} \emph{Jedes Ideal aus $\mR$ läßt -- bei Voraussetzung des Teilerkettensatzes -- eine Darstellung als kleinstes gemeinsames Vielfaches von endlich vielen irreduziblen Idealen zu, d. h. von Idealen die sich nicht als kleinstes gemeinsames Vielfaches von zwei echten Teilern darstellen lassen.}

Zum Beweis ist zu zeigen: Ist Satz I für ein Ideal $\mm$ nicht erfüllt, so besitzt $\mm$ einen echten Teiler, für den Satz I ebenfalls nicht erfüllt ist; daraus läßt sich entgegen dem vorausgesetzten Teilerkettensatz eine nicht im Endlichen abbrechende Teilerkette konstruieren. In der Tat muß $\mm$ reduzibel sei\Sic{208}, da sonst $\mm=[\mm]$ die gewünschte Darstellung liefern würde. Wird $\mm=[\ma,\mb]$, so kann Satz I nicht für $\ma$ und $\mb$ gleichzeitig erfüllt sein, da sonst eine entsprechende Darstellung für $\mm$ folgen würde. Es gibt also echte Teiler von $\mm$, für die Satz I nicht erfüllt ist; sei $\ma_1$ der in der Wohlordnung der Ideale erste. Indem man entsprechend zu $\ma_1$ einen echten Teiler $\ma_2$ konstruiert, und allgemein zu $\ma_i$ einen echten Teiler $\ma_{i+1}$, kommt man zu einer wohlbestimmten, nicht im Endlichen abbrechenden Teilerkette, gegen die Voraussetzung%
\footnote{Satz I gilt offenbar genau so für Modulbereiche, wenn der Teilerkettensatz für das System aller Moduln vorausgesetzt wird. Satz I trägt nämlich rein mengentheoretischen Charakter --- er ist zugleich der einzige, bei dessen Beweis die Wohlordnung der Ideale benutzt wird. Es handelt sich, unabhängig von allen Verknüpfungen, um die folgenden mengentheoretischen Begriffe:\par In einer Menge \(\mathfrak M\) sei eine Untermenge \(\Sigma\) der Potenzmenge --- also ein System von Untermengen --- ausgezeichnet. \(\Sigma\) sei als wohlgeordnet angenommen; die Elemente von \(\Sigma\) seien etwa als \(\Sigma\)-Mengen bezeichnet. In \(\Sigma\) sei der \emph{Kettensatz} vorausgesetzt: Jede Kette von \(\Sigma\)-Mengen, \(\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots\), derart, daß \(\mathfrak A_\nu\) eine echte Obermenge von \(\mathfrak A_{\nu-1}\) ist, bricht im Endlichen ab. Eine \(\Sigma\)-Menge \(\mathfrak A\) heiße \emph{reduzibel}, wenn sie Durchschnitt von zwei \(\Sigma\)-Mengen ist, die beide echte Obermengen von \(\mathfrak A\) werden, im entgegengesetzten Fall irreduzibel. Dann ergeben die obigen Überlegungen: \emph{Jede \(\Sigma\)-Menge läßt sich als Durchschnitt von endlich vielen irreduziblen \(\Sigma\)-Mengen darstellen.}}.

Wegen \NFolio{30}{47}des vorausgesetzten Teilerkettensatzes kann nach \S~5, 2. von Primäridealen schlechthin gesprochen werden. Den Zusammenhang zwischen primär und irreduzibel ergibt

\srcspaced{Satz II.} \emph{Bei Voraussetzung des Teilerkettensatzes ist jedes irreduzible Ideal primär, m. a. W. jedes nichtprimäre Ideal ist reduzibel.}

Da beim Übergang zum Restklassenring $\mR\mid\mm$ wegen der Homomorphie der Teilerkettensatz erhalten bleibt, da der Darstellung von $\mm$ als kleinstem gemeinsamen Vielfachen die Darstellung des Nullideals entspricht und da wegen des ersten Isomorphiesatzes (\S~4, 3.) den primären Teilern von $\mm$ wieder solche in $\mR\mid\mm$ entsprechen und umgekehrt, kann man sich auf die Zerlegung des Nullideals im Restklassenring beschränken. Da dieser ein Ring gleicher Allgemeinheit ist, kann man von vornherein das zu zerlegende Ideal als Nullideal von $\mR$ voraussetzen.

Sei also das Nullideal von $\mR$ nichtprimär, so daß es mindestens ein Paar von Idealen $\ma,\mb$ gibt --- wobei noch $\mb$ als Hauptideal vorausgesetzt werden darf --- derart, daß $a\Sic{209}\ne(0)$, $\mb^\varkappa\ne(0)$ für jedes $\varkappa$, aber $\ma\mb=(0)$. Es sei die --- nach Voraussetzung im Endlichen abbrechende --- Teilerkette der Idealquotienten gebildet: $\ma,\ \ma:\mb,\ldots,\ma:\mb^\nu,\ldots;$
sei etwa $\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots$ gleich allen folgenden Idealen der Kette; also $\mt=\mt:\mb$ oder $\mb$ prim zu $\mt$. Weiter ist $\mt$ als Teiler von $\ma$ vom Nullideal verschieden, ebenso $\mb^\varkappa$ für jeden Exponenten $\varkappa$. Zum Beweise von Satz II genügt es also, eine Darstellung
$
(0)=[\mt,\mb^{m+1}]
$
nachzuweisen.\par Nach Definition ist:
\[
\mb^{m-1}\mt\equiv0(\ma),\qquad\text{also}\qquad \mb^m\mt=(0),
\]
es ist also nur zu zeigen:
\[
\mc=[\mt,\mb^{m+1}]\equiv0(\mb^m\mt).
\]
Dies folgt aus den Voraussetzungen, daß $\mb$ Hauptideal und zu $\mt$ prim ist. Jedes Element $c$ aus $\mc$ läßt wegen der Teilbarkeit durch $\mb^{m+1}$ eine Darstellung zu --- unter $n$ Symbol einer ganzen Zahl verstanden ---:
\[
 c=k b^{m+1}+n b^{m+1}=r b^m,
\]
wo $r$ jetzt wieder ein Element aus $\mR$ bedeutet. Aus $c\equiv0(\mt)$ folgt also $r b^m\equiv0(\mt)$ und damit $r\equiv0(\mt)$ wegen $\mt:\mb=\mt$. Damit ist aber $c\equiv0(\mt\mb^m)$ und Satz II bewiesen.

\srcspaced{Satz III.} \emph{Bei Voraussetzung des Teilerkettensatzes läßt jedes Ideal eine kürzeste Darstellung als kleinstes gemeinsames Vielfaches von endlich vielen, zu verschiedenen Primidealen gehörigen, also größten Primärkomponenten zu\footnote{Dabei sind die zugehörigen Primideale und die isolierten Komponenten eindeutig bestimmt. Vgl. Idealtheorie oder auch W. Krull, Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie. Math. Ann. \textbf{90} (1923), S. 55--64. In \S~7 wird ein direkter Beweis der Eindeutigkeit für den dort auftretenden einfachen Spezialfall gegeben werden. Die dort als eindeutig erkannten Primärideale sind isolierte Komponenten.}.}

Um zu \NFolio{30}{48}einer solchen Darstellung zu gelangen, hat man nur, was immer möglich, die nach Satz I existierende Darstellung durch irreduzible, also nach Satz II primäre Ideale durch eine kürzeste zu ersetzen. Faßt man die zu gleichen Primidealen gehörigen Primärideale zusammen, so ergibt sich die gesuchte Darstellung nach \S~5, 3. Die Primärkompouenten\Sic{210} können als größte bezeichnet werden, da das kleinste gemeinsame Vielfache von irgendwelchen unter ihnen nicht mehr primär ist.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~7.\par}
\vspace{0.35em}
{\bfseries\large Idealtheorie bei Voraussetzung des Doppelkettensatzes.\par}
\end{center}\nopagebreak[4]

Die Vereinfachungen gegenüber der bis jetzt entwickelten Theorie beruhen auf den unter 1. und 2. zu gebenden Hilfssätzen.

1. \emph{Ist in einem kommutativen Ring ohne Nullteiler der Vielfachenkettensatz erfüllt, so ist der Ring zugleich Körper.} Es ist zu zeigen, daß für $a\ne0$ die Gleichung $ax=b$ stets eine Lösung im Ring besitzt; daß sie nicht mehr als eine Lösung besitzen kann, folgt daraus, daß der Ring ohne Nullteiler vorausgesetzt ist.

Sei $\ma$ das aus $a$ abgeleitete Hauptideal; nach Voraussetzung bricht die Reihe der Potenzen im Endlichen ab; sei etwa $\ma^m$ gleich allen folgenden. Bezeichnet $\mb$ das aus $b$ abgeleitete Hauptideal, so kommt also:
\[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{mit}\quad \ma^{m+1}\mb=(a^{m+1}b).
\]
Das ergibt insbesondere für das Element $a^m b$ eine Darstellung --- unter $n$ Symbol für eine ganze Zahl verstanden ---
\[
 a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\]
wo $c$ wieder Element aus $\mR$. Da nach Voraussetzung keine Nullteiler existieren, kommt daraus $b=ac$, womit die Körpereigenschaft bewiesen ist.

2. Aus 1. folgt unmittelbar der\par \srcspaced{Hilfssatz:} \emph{Ist in einem kommutativen Ring der Vielfachenkettensatz erfüllt, so besitzt ein Primideal keinen von $\mo$ verschiedenen echten Teiler.}

Ebenso folgt der \srcspaced{Zusatz}. \emph{Ist nur Axiom \textup{II} erfüllt --- Vielfachenkettensatz modulo jedem vom Nullideal verschiedenen Ideal ---, so besitzt jedes vom Nullideal verschiedene Primideal keinen von $\mo$ verschiedenen echten Teiler.}

Denn \NFolio{30}{49}der Restklassenring nach einem Primideal $\mpideal$ wird nach Definition ein Ring ohne Nullteiler; und da wegen der Homomorphie auch hier der Vielfachenkettensatz erfüllt ist, nach 1. ein Körper. Wegen des eineindeutigen Entsprechens der Teiler von $\mpideal$ und der Ideale im Restklassenring besitzt also $\mpideal$ keinen von $\mo$ verschiedenen echten Teiler\footnote{Dabei braucht in $\mR$ und damit in $\mo$ -- dem aus allen Elementen von $\mR$ bestehenden Einheitsideal -- kein Einheitselement zu existieren, obwohl es nach 1. im Restklassenring eine Einheitsklasse gibt. Das einfachste Beispiel dieser Art -- wo es sich um den schwächeren Fall des Zusatzes handelt -- bildet das System aller geraden Zahlen.}.

\srcspaced{Satz IV.} \emph{Ist in einem kommutativen Ring der Doppelkettensatz erfüllt, so sind in jeder kürzesten Darstellung eines Ideals diejenigen primären Komponenten, die nicht zum Einheitsideal $\mo$ gehören, eindeutig bestimmt.}

\srcspaced{Zusatz.} \emph{Bei Voraussetzung von Axiom \textup{I} und \textup{II} gilt Satz \textup{IV} für jedes vom Nullideal verschiedene Ideal.}

Seien
$
\mm=[\mq,\mq_1,\ldots,\mq_r]=[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}]
$
kürzeste Darstellungen von $\mm$ durch größte Primärkomponenten, seien $\mo,\mpideal_1,\ldots,\mpideal_r$ bzw. $\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_r\Sic{211}$ die zugehörigen Primideale. Dabei soll $\mq$ bzw. $\mbar\mq$ fortgelassen werden, wenn kein zu $\mo$ gehöriges Primärideal auftritt. Wegen
$
\mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\equiv0(\mm)
$
muß jedes $\mbar\mpideal_i$ in einem $\mpideal_i$ aufgehen, also nach dem Hilfssatz mit diesem identisch sein. Da ebenso jedes $\mpideal_k$ mit einem $\mbar\mpideal_k$ übereinstimmen muß, stimmen also die von $\mo$ verschiedenen Primideale überein, $\mpideal_\lambda=\mbar\mpideal_\lambda$. Es wird weiter $\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$ und daraus $\mq_\lambda\equiv0(\mbar\mq_\lambda)$, da die übrigen Komponenten nicht durch $\mpideal_\lambda$ teilbar, also prim zu $\mbar\mq_\lambda$ sind. Da ebenso $\mbar\mq_\lambda\equiv0(\mq_\lambda)$ folgt, ist also die Eindeutigkeit der nicht zu $\mo$ gehörigen Primärkomponenten gezeigt. Tritt schließlich $\mq$ wirklich auf, so muß wegen der kürzesten Darstellung auch $\mbar\mq$ wirklich auftreten, womit noch die Eindeutigkeit der zugehörigen Primideale gezeigt ist. Weiter zeigt der Eindeutigkeitsbeweis noch, daß jede Darstellung, die keine zu $\mo$ gehörige Primärkomponente enthält, zugleich kürzeste ist.

3. Fügt man zu der Voraussetzung des Doppelkettensatzes noch die Existenz des Einheitselementes hinzu, so verschärft sich Satz IV zu

\srcspaced{Satz V.} \emph{Ist in einem kommutativen Ring mit Einheitselement der Doppelkettensatz erfüllt, so läßt sich jedes Ideal eindeutig als Produkt von endlich vielen, paarweise teilerfremden Primäridealen darstellen.}

\srcspaced{Zusatz.} \emph{Bei Voraussetzung von Axiom \textup{I}, \textup{II}, \textup{III} gilt Satz \textup{V} für jedes vom Nullideal verschiedene Ideal.}

Wegen der Existenz des Einheitselementes wird $\mo^2=\mo$, und damit wird jedes zu $\mo$ gehörige Primärideal gleich $\mo$, kann also in einer kürzesten Darstellung \NFolio{30}{50}eines von $\mo$ verschiedenen Ideals nicht auftreten; somit sind nach Satz IV die Primärkomponenten eindeutig bestimmt. Zugleich wird jede Darstellung durch Fortlassen von $\mo$ zu einer kürzesten. Zwei verschiedene Primideale werden ferner nach dem Hilfssatz unter 2. stets teilerfremd; also gilt nach den Rechenregeln aus \S~4, 4. dasselbe für die Primärkomponenten; das kleinste gemeinsame Vielfache wird somit zum Produkt.

Aus den Voraussetzungen folgt weiter der

\srcspaced{Hilfssatz.} \emph{In einem kommutativen Ring mit Einheitselement und Doppelkettensatz sind außer dem Einheitsideal alle und nur die Primideale prim zu einem Ideal $\mm$, die nicht in $\mm$ aufgehen. Die Begriffe prim und teilerfremd fallen zusammen.}

\srcspaced{Zusatz.} \emph{Bei Voraussetzung der Axiome \textup{I}, \textup{II}, \textup{III} muß $\mm$ vom Nullideal verschieden angenommen werden.}

Geht $\mpideal$ nicht in $\mm$ auf, so ist es von allen zu $\mm$ gehörigen Primidealen verschieden, also nach dem Hilfssatz unter 2. durch keines dieser -- von $\mo$ verschiedenen -- Primideale teilbar; somit wird $\mpideal$ prim zu jeder Primärkomponente und damit zu $\mm$. Zugleich wird $\mpideal$ teilerfremd zu jeder Primärkomponente und damit zu $\mm$.

Geht $\mpideal\ne\mo$ in $\mm$ auf, so muß es mit einem der zugehörigen Primideale übereinstimmen. Gehört es etwa zur Komponente $\mq=\mq_1$, so wird demnach $\mq:\mpideal$ ein echter Teiler von $\mq$ -- wegen $\mpideal^{\varrho-1}\equiv0(\mq:\mpideal)$; $\not\equiv0(\mq)$. Zugleich wird $\mq:\mpideal$ als Teiler von $\mpideal^{\varrho-1}$ nur durch ein Primideal $\ne\mo$ teilbar und also primär. Wegen der eindeutigen Zerlegbarkeit wird daher auch das durch $\mm:\mpideal$ teilbare Produkt $(\mq:\mpideal)\cdot\mq_2\ldots\mq_r$ ein echter Teiler von $\mm$; es wird also $\mpideal$ nicht prim zu $\mm$.

Somit wird ein Ideal $\mt\ne\mo$ dann und nur dann prim zu $\mm$, wenn keines der zu $\mt$ gehörigen Primideale in $\mm$ aufgeht; in diesem Fall wird aber $\mt$ auch teilerfremd zu $\mm$. Da umgekehrt zwei teilerfremde Ideale stets gegenseitig prim sind (\S~5, 5.), so fallen also unter den obigen Voraussetzungen die beiden Begriffe zusammen.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~8.\par}
\vspace{0.35em}
{\bfseries\large Idealtheorie bei ganzer Abgeschlossenheit im Quotientenkörper.\par}
\end{center}\nopagebreak[4]

Die bis hierher entwickelte Idealtheorie soll jetzt durch Hinzunahme der beiden letzten Axiome zu der üblichen verschärft werden.

1. \srcspaced{Hilfssatz.} \emph{Ist $\mR$ ein kommutativer Ring ohne Nullteiler mit Einheitselement, und wird in $\mR$ der Teilerkettensatz vorausgesetzt (Axiom \textup{\NFolio{30}{51}I, III, IV}), so folgt aus $\ma=\ma\mb$ und $\ma\ne(0)$ stets $\mb=\mo$. Es wird also
$
        \mc^\varrho\ne\mc^{\varrho+1}
$
für alle von Null- und Einheitsideal verschiedenen Ideale}%
\footnote{Dagegen kann bei den gleichen Voraussetzungen \emph{nicht} von $\ma\mb=\ma\mc$ auf $\mb=\mc$ geschlossen werden, wie das folgende Beispiel zeigt, wo $\mR$ als Polynombereich in $x,y$ mit Koeffizienten aus einem Körper angenommen ist: $\ma=(x,y)$; $\mb=(x^2,xy,y^2)$; $\mc=(x^2,y^2)$. Tatsächlich wird $\ma\mb=\ma\mc=\ma^3$; aber $\mb\ne\mc$.}.
\par Der Beweis ergibt sich wie bei dem Hilfssatz \S~1, 3., da man $\ma\mb$ als endlichen Modul in bezug auf $\mb$ auffassen kann. Bedeutet $\alpha_1,\ldots,\alpha_n$ eine wegen I existierende Idealbasis von $\ma$, so folgt aus $\ma=\ma\mb$ das Gleichungssystem
$
        \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n$
        mit $b_{ik}\equiv0(\mb)$ für $i=1,\ldots,n$.

Da $\mR$ ohne Nullteiler vorausgesetzt, folgt daraus $|b_{ik}-e_{ik}|=0$; mit $e_{ik}=0$ für $i\ne k$; $e_{ii}=e$. Aus der Gleichung
$
        e^n+b_1e^{n-1}+\ldots+b_n=0
$
mit $b_i\equiv0(\mb)$ folgt aber $e\equiv0(\mb)$ und damit $\mb=\mo$.

2. Es ist jetzt nur noch zu zeigen, daß durch Hinzunahme der Voraussetzung der \emph{ganzen Abgeschlossenheit im Quotientenkörper} (Axiom V) zu den Axiomen I bis IV folgt, daß jedes vom Nullideal verschiedene \emph{Primärideal eine Potenz seines zugehörigen Primideals} wird. Die \emph{Eindeutigkeit} der daraus folgenden Darstellung
$
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}
$
für alle vom Nullideal verschiedenen Ideale ist schon durch Satz V und den Hilfssatz unter 1. bewiesen; zugleich ist gezeigt, daß diese Primideale keinen vom Einheitsideal verschiedenen echten Teiler besitzen. Der Beweis soll für den Exponenten zwei unter Heranziehung der Dedekindschen Folgerung II (\S~1, 4.) geführt werden, allgemein durch volle Induktion.

\srcspaced{Hilfssatz.} \emph{Bei Voraussetzung der Axiome \textup{I} bis \textup{V} gibt es keine weiteren Primärideale vom Exponenten zwei als $\mq=\mpideal^2$.}

Zum Beweis ist zu zeigen, daß aus
$
        \mpideal^2\equiv0(\mq);
        \ \mq\equiv0(\mpideal);
        \ \text{aber }\mq\not\equiv0(\mpideal^2)
$
notwendig $\mq$ gleich $\mpideal$ folgt. Sei also
\[
        c\equiv0(\mq);
        \qquad\text{mithin } c\equiv0(\mpideal);
        \qquad\text{aber } c\not\equiv0(\mpideal^2).
\]
Dann folgt aus dem Hilfssatz \S~7, 3., daß $\mo c:\mpideal$ echter Teiler von $\mo c$ wird; also gibt es ein Element $b$, derart, daß
\[
        b\mpideal\equiv0(\mo c)\equiv0(\mq);
        \qquad \text{aber }b\not\equiv0(\mo c);
\]
mithin $\gamma=b/c$ nicht ganz wird, d. h. zum Quotientenkörper, aber nicht zu $\mR$ gehört.

Es ist $b\not\equiv0(\mpideal)$ nachzuweisen, woraus -- da $\mq$ primär und zu $\mpideal$ gehörig -- $\mpideal\equiv0(\mq)$ folgt.

Nach der Dedekindschen Folgerung II gibt es Elemente $m,n$ aus $\mR$ derart, daß
$
        \gamma=b/c=m/n
$
wird und auch $m^2/n$ nicht ganz; daß also
\[
        bn=mc;
        \qquad m\not\equiv0(\mo n);
        \qquad m^2\not\equiv0(\mo n)
\]
wird. Duch\Sic{212} Multiplikation von $b\mpideal$ mit $m$ folgt:
\[
        mb\mpideal\equiv0(\mo mc);
        \qquad\text{also}\qquad \equiv0(\mo nb)
        \qquad\text{und daraus}\qquad m\mpideal\equiv0(\mo n),
\]
\NFolio{30}{52}letzteres, da es sich um einen Ring ohne Nullteiler handelt. Hieraus folgt
\[
        m\not\equiv0(\mpideal)\quad\text{wegen}\quad m^2\not\equiv0(\mo n)\quad\text{und}\quad n\equiv0(\mpideal);
\]
letzteres nach dem Hilfssatz \S~7, 3; da $\mo n:\mpideal$ echter Teiler von $\mo n$ wegen $m\not\equiv0(\mo n)$. Die vier Relationen
\[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\]
ergeben aber $b\not\equiv0(\mpideal)$. Denn da $\mpideal^2$ primär, kommt vorerst $mc\not\equiv0(\mpideal^2)$, und damit folgt $b\not\equiv0(\mpideal)$ wegen $bn=mc$. Damit ist der Hilfssatz bewiesen.

3. \srcspaced{Hilfssatz.} \emph{Bei Voraussetzung der Axiome \textup{I} bis \textup{V} gibt es keine weiteren Primärideale vom Exponenten $\varrho$ als $\mq=\mpideal^\varrho$.}

Der Hilfssatz ergibt sich aus dem Hilfssatz unter 2. ohne Anwendung der Axiome\footnote{Der Beweis von Hilfssatz 3. unter Voraussetzung der Gültigkeit von Hilfssatz 2. findet sich bei Masazo Sono, On Congruences II, \S\S~9 und 10. Vgl. Anm.~$^{19)}$.}. Zum Beweise ist vorerst zu zeigen:

        \emph{Ist} $c\equiv0(\mpideal);\ \not\equiv0(\mpideal^2)$, \emph{so wird}
        $\mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})$ \emph{für jedes} $\sigma$.

Es wird $\mpideal=(\mo c,\mpideal^2)$ nach dem Hilfssatz unter 2. Setzt man also voraus
$
        \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma)
$,
so folgt durch Multiplikation mit $\mpideal$ nach dem distributiven Gesetz:
\[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\]
Der zu beweisende Hilfssatz kann auf die folgende zweite Fassung gebracht werden:

        \emph{Ist} $\mq\equiv0(\mpideal^\sigma);
        \ \not\equiv0(\mpideal^{\sigma+1})$
        \emph{und ist}
        $\mpideal^{\sigma+\lambda}\equiv0(\mq)$
        \emph{mit} $\lambda\geqq1$, \emph{so wird}
\emph{auch}
        $\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$.

Denn wegen $\mq\equiv0(\mpideal)$; $\not\equiv0(\mpideal^{\varrho+1})$ existiert für jedes Primärideal ein solcher Exponent $\sigma\geqq1$; dabei folgt $\mq\not\equiv0(\mpideal^{\varrho+1})$ aus $\mpideal^\varrho\equiv0(\mq)$ und $\mpideal^\varrho\ne\mpideal^{\varrho+1}$ nach dem Hilfssatz unter 1. Die endlich oftmalige Anwendung der zweiten Fassung ergibt aber $\mpideal^\sigma\equiv0(\mq)$ und damit $\mq=\mpideal^\sigma$.

Aus der Voraussetzung der zweiten Fassung folgt unter Berücksichtigung der Darstellung von $\mpideal^\sigma$ für jedes Element $q$ aus $\mq$:
\[
        q\equiv bc^\sigma(\mpideal^{\sigma+1})
        \qquad\text{mit } b\not\equiv0(\mpideal)
        \quad\text{oder}\quad
        bc^\sigma\equiv0(\mq,\mpideal^{\sigma+1}).
\]
Da $(\mq,\mpideal^{\sigma+1})$ primär, folgt daraus
$
        c^\sigma\equiv0(\mq,\mpideal^{\sigma+1})$ oder
        \[
        c^{\sigma+\lambda-1}\equiv0(\mq,\mpideal^{\sigma+\lambda})\quad\text{und damit}\quad\mpideal^{\sigma+\lambda-1}\equiv0(\mq).
\]

4. Zusammenfassend kommt

\srcspaced{Satz VI.} \emph{Sind in einem kommutativen Ring die Axiome \textup{I} bis \textup{V} erfüllt, so läßt sich jedes von Null- und Einheitsideal verschiedene Ideal eindeutig darstellen als Potenzprodukt von endlich vielen, von Null- und Einheitsideal verschiedenen Primidealen; diese Primideale besitzen keinen vom Einheitsideal verschiedenen echten Teiler.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~9.\par}
\vspace{0.35em}
{\bfseries\large Die Axiome als Folge der vorausgesetzten Zerlegung.\par}
\end{center}\nopagebreak[4]

Um aus der Existenz der üblichen Idealzerlegung --- \NFolio{30}{53}die nach Satz VI aus den Axiomen I bis V folgt --- auch umgekehrt diese Axiome erschließen zu können, ist die Zerlegung in der folgenden Fassung vorauszusetzen:

\srcspaced{Voraussetzung.} \emph{In dem kommutativen Ring $\mR$ ist jedes nicht vom Null- oder Einheitselement abgeleitete Ideal eindeutig als Potenzprodukt von Primidealen darstellbar. Diese Primideale sind nicht vom Einheitselement abgeleitete einfache Ideale --- d. h. sie besitzen keinen von $\mo$ verschiedenen echten Teiler; umgekehrt sind alle einfachen Ideale Primideale. Die Eindeutigkeit gilt in der scharfen Fassung, daß
$
        \ma^\varrho\ne\ma^{\varrho+1}
$
wird für jedes nicht vom Null- oder Einheitselement abgeleitete Ideal.}

Die Existenz des Einheitselementes ist dabei nicht vorausgesetzt; gibt es kein Einheitselement, so stellt die Bedingung \glqq{}nicht vom Einheitselement abgeleitet\grqq{} keine Einschränkung dar.

1. \srcspaced{Nachweis von Axiom III (Existenz des Einheitselementes).} Sei Axiom III nicht erfüllt; es ist zu zeigen, daß $\mo^2$ einfaches Ideal wird, ohne Primideal zu sein, gegen die Voraussetzung. Nach der Eindeutigkeitsvoraussetzung wird $\mo\ne\mo^2$; es wird also $\mo\not\equiv0(\mo^2)$, aber $\mo^2\equiv0(\mo^2)$, und mithin $\mo^2$ kein Primideal. Es wird aber $\mo^2$ einfach; denn $\mo^2$ kann durch kein von $\mo$ verschiedenes Primideal teilbar sein, besitzt also wegen der vorausgesetzten Produktdarstellung keine von $\mo$ oder $\mo^2$ verschiedenen Teiler.

2. \srcspaced{Nachweis von Axiom IV (Ring ohne Nullteiler).} Ist $a$ Nullteiler, also $ab=0$, aber $a\ne0$ und $b\ne0$, so kommt durch Multiplikation der Darstellungen der aus $a$ und $b$ abgeleiteten Hauptideale:
$
        (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k}
$,
wo die $\mpideal$ von Null- und Einheitsideal verschieden sind -- letzteres wegen Existenz des Einheitselementes. Die Darstellung soll als kürzeste vorausgesetzt werden in dem Sinne, daß durch Weglassen irgendeines Faktors ein echter Teiler der Null entsteht -- eine Bedingung, die nicht von selbst erfüllt zu sein braucht, da über das Nullideal keine Voraussetzung über \NFolio{30}{54}eindeutige Darstellung gemacht ist. Tritt in dieser Darstellung nur ein Primideal auf, so wird
$
        (0)=\mpideal^\varrho=\mpideal^{\varrho+1}
$,
entgegen der scharfen Eindeutigkeitsforderung. Tritt aber mehr als ein Primideal auf, so kommt
\[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\]
denn wegen der Existenz des Einheitselementes wird $\mpideal_1$ zu allen übrigen Primidealen teilerfremd; also ergibt sich auch hier ein Widerspruch gegen die scharfe Eindeutigkeitsforderung.

3. \srcspaced{Nachweis der Axiome I und II (Kettensätze).} Die Voraussetzungen ergeben für jedes vom Nullideal verschiedene Ideal: \emph{Aus Teilbarkeit folgt Produktdarstellung}; d. h. aus $\mm\equiv0(\ma)$ und $\ma\ne\mo$ folgt $\mm=\ma\mb$ mit $\mb\not\equiv0(\mm)$. Sei
\[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\quad\text{und}
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\]
dann folgt, daß jedes $\mbar\mpideal$ mit einem $\mpideal$ identisch ist, und daß $\sigma_i\leqq\varrho_i$ wird, also die Behauptung mit $\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$, wo natürlich einige der $\sigma_i$ Null werden können. Es gibt also nur die endlich vielen, den Kombinationen $0\leqq\sigma_i\leqq\varrho_i$ entsprechenden Teiler von $\mm$; somit gilt im Restklassenring nach $\mm$ der Doppelkettensatz. Damit ist aber Axiom I und II nachgewiesen: der Teilerkettensatz gilt auch in $\mR$ selbst, da jeder echte Teiler des Nullideals vom Nullideal verschieden ist.

\emph{Der Nachweis des Axioms} V \emph{der ganzen Abgeschlossenheit im Quotientenkörper} setzt die üblichen Folgerungen aus der Idealzerlegung voraus, die daher erst abzuleiten sind.

4. \emph{Der Restklassenring nach jedem vom Nullideal verschiedenen Ideal ist Hauptidealring.} Das Ideal darf vom Einheitsideal verschieden angenommen werden, da hier für den nur aus dem Nullelement bestehenden Restklassenring die Bedingung sicher erfüllt ist.

Ist das Ideal vorerst primär, $\mq=\mpideal^\varrho$, und ist $c\equiv0(\mpideal)$; $\not\equiv0(\mpideal^2)$, so folgt aus 3., daß $\mo c=\mpideal\ma$ wird mit $(\ma,\mpideal)=\mo$. Es kommt also
$
        \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)$
        für jedes $\sigma\leqq\varrho$;
im Restklassenring nach einem Primärideal wird somit jedes Ideal Hauptideal. Sei jetzt allgemein
\[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r
        \qquad\text{mit }\mq_i=\mpideal_i^{\varrho_i};
\qquad\text{sei}\quad\mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r
\]
die entsprechende Darstellung des Restklassenringes als direkter Summe (\S~4, 5.).
Es wird $\mbar\ma_i$ isomorph zu $\mR\mid\mq_i$, und folglich wird jedes Ideal aus $\mbar\ma_i$ Hauptideal. Ist $\mbar\mc$ ein beliebiges Ideal des Restklassenringes, so wird also $\mbar\ma_i\mbar\mc$ Hauptideal $\mbar\ma_i\mbar c_i$; es kommt
\[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\]
\NFolio{30}{55}wobei $\mbar c=\mbar c_1+\ldots+\mbar c_r$ gesetzt ist. Denn wegen $\mbar\ma_i\mbar\ma_k=(0)$ und wegen $\mbar c_i\equiv0(\mbar\ma_i)$ stimmen die Hauptideale $\mbar\ma_i\mbar c_i$ und $\mbar\ma_i\mbar c$ aus $\mbar\ma_i$ überein.

Der Satz vom Hauptidealring läßt bekanntlich noch die folgende Fassung zu:

\emph{Ist $\mc$ ein beliebiges Ideal, so läßt es sich in ein Hauptideal verwandeln durch Multiplikation mit einem zu einem gegebenen Ideal $\mb$ teilerfremden Ideal.}

Denn setzt man $\mm=\mb\mc$, so wird $\mc$ modulo $\mm$ zum Hauptideal, d. h. es wird
$
        \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb)$;
somit wird $\mo c=\mc\ma$ und $(\ma,\mb)=\mo$.

5. \srcspaced{Theorie der gebrochenen Ideale.} Als \emph{gebrochenes Ideal} bezeichnet man jeden endlichen $\mR$-Modul im Quotientenkörper $\mK$.

\srcspaced{Satz.} \emph{Die vom Nullmodul verschiedenen endlichen $\mR$-Moduln aus $\mK$ bilden gegenüber der Multiplikation eine Abelsche Gruppe.}

Das Produkt zweier endlicher $\mR$-Moduln ist wieder ein endlicher $\mR$-Modul; die Multiplikation ist assoziativ und kommutativ; wegen $\mA=\mo\mA$ wird das Einheitsideal Einheitselement des Systems. Es ist also nur noch zu zeigen, daß die Gleichung $\mathfrak A\mX=\mo$ stets eine Lösung im System der endlichen $\mR$-Moduln besitzt.

\srcspaced{Vorbemerkung.} Wenn die Gleichung $\mathfrak A\mT=\mathfrak B$ eine und nur eine Lösung hat, so wird $\mT$ gleich dem Modulquotient $\mathfrak B:\mathfrak A$ (\S~5, 4.). Denn es wird
\[
        \mT\equiv0(\mathfrak B:\mathfrak A);\quad
        \text{also }\mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A\cdot(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{oder}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\]
Sei jetzt vorerst $\mathfrak A$ \emph{Hauptmodul}, $\mathfrak A=(\alpha)$, so kommt $\mX=(e/\alpha)$ als Lösung von $\mathfrak A\mX=\mo$; es ist $\mX$ wieder endlicher $\mR$-Modul. Daraus folgt: \emph{Jeder endliche $\mR$-Modul ist Modulquotient zweier Ideale aus $\mR$}, wodurch sich die Bezeichnung gebrochenes Ideal rechtfertigt. Denn sei $\tau_1,\ldots,\tau_r$ eine Modulbasis von $\mT$, sei $\tau_i=t_i/a$ und sei $\mt$ das aus den $t_i$ abgeleitete Ideal in $\mR$. Dann wird $\mo a\cdot\mT=\mt$, woraus nach der Vorbemerkung $\mT=(\mt:\mo a)$ folgt, der Quotient in $\mK$ genommen.

Die Lösung von $\mathfrak A\mX=\mo$ läßt sich jetzt allgemein angeben. Sei gesetzt: $\mathfrak A=a\Sic{213}:\mo c$ und sei $\mb$ so bestimmt, daß $\ma\mb$ gleich einem Hauptideal $\mo a$ wird. Dann kommt:
$
        \mathfrak A c=\ma$
        und daraus $
        \mathfrak A\mb c=\mo a$
        oder $
        \mathfrak A\cdot(\mb c:\mo a)=\mo$;
dabei wird $\mX$ als Quotient eines Ideals durch ein Hauptideal wieder endlicher $\mR$-Modul. Aus der damit \emph{bewiesenen Gruppeneigenschaft} folgt noch, daß der \emph{Modulquotient irgend zweier Ideale $\ma:\mb$} als Lösung der Gleichung $\mb\mX=\ma$ \emph{endlicher $\mR$-Modul} wird.

6. Aus der Gruppeneigenschaft ergeben sich die weiteren Folgerungen:

\NFolio{30}{56}6$\alpha$. \emph{Man kann kürzen}, d. h. aus $\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$ folgt $\mathfrak T=\mathfrak A:\mathfrak B$ und umgekehrt. Denn aus $\mathfrak T\mathfrak B\mathfrak M=\mathfrak T\mathfrak A\mathfrak M\Sic{214}$ kommt $\mathfrak T\mathfrak B=\mathfrak T\mathfrak A\Sic{215}$ und umgekehrt.

6$\beta$. Jedes \emph{gebrochene Ideal} (endlicher $\mR$-Modul) \emph{läßt eine Darstellung zu}: $\mathfrak C=\ma:\mb$, \emph{wo} $\ma$ \emph{und} $\mb$ \emph{teilerfremd}; durch diese Bedingung sind $\ma$ und $\mb$ \emph{eindeutig bestimmt}. Die Möglichkeit der Darstellung ergibt sich aus 5. und 6$\alpha$; aus $\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ ergibt sich aber $\ma\mbar\mb=\mb\mbar\ma$ und damit Eindeutigkeit, wenn sowohl $\ma,\mb$, wie $\mbar\ma,\mbar\mb$ als zueinander teilerfremd vorausgesetzt werden.

6$\gamma$. Jeder \emph{aus einem nichtganzen} (d. h. zu $\mK$ und nicht zu $\mR$ gehörigen) \emph{Element abgeleitete Hauptmodul} $\mo\eta$ \emph{läßt eine Darstellung als Quotient von Hauptidealen zu derart, daß keine Potenz des Zählers durch den Nenner teilbar wird}. Sei in gekürzter Darstellung $\mo\eta=\mb:\mc$, wo also $(\mb,\mc)=\mo$; sei (nach 4.) $\mo b=\mb\ma$ und $(\ma,\mc)=\mo$. Dann kommt
$
        \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc
$,
und wegen $\ma\mc=\mo b:\mo\eta$ wird auch $\ma\mc$ Hauptideal, also
$
        \mo\eta=\mo b:\mo c
$.
Es wird aber keine Potenz von $\ma\mb$ durch $\mc$ teilbar, wegen $(\ma\,\mc)\Sic{216}=\mo$ und $(\mb,\mc)=\mo$.

7. \emph{Nachweis des Axioms} V \emph{der ganzen Abgeschlossenheit im Quotientenkörper}. Aus 6$\gamma$ folgt, daß jedes \emph{nichtganze Element aus $\mK$ eine Quotientendarstellung} zuläßt,
$
        \eta=a/c
$
derart, daß in $\mR$ \emph{keine Potenz des Zählers durch den Nenner teilbar} wird. Denn aus $\mo\eta=\mo b:\mo c$ folgt, daß $\eta$ sich nur bis auf eine Einheit aus $\mR$ von dem Quotienten $b/c$ unterscheidet. Ein solches Element $\eta$ kann mithin keiner Gleichung genügen, die es als ganz in bezug auf $\mR$ charakterisiert; denn aus
$
        \eta^n+r_1\eta^{n-1}+\ldots+r_n=0
$
folgt $a^n\equiv0(\mo c)$ in $\mR$.

8. Folgerung: \emph{Sind in einem kommutativen Ring $\mR$ die Axiome \textup{I} bis \textup{IV} erfüllt, und ist jedes primäre Ideal irreduzibel, so ist auch Axiom \textup{V} der ganzen Abgeschlossenheit im Quotientenkörper erfüllt.} Wegen der Axiome I bis III ist jede Primidealpotenz $\mpideal^\varrho$ zugleich Primärideal; das gilt insbesondere für $\mpideal^2$; es wird somit $\mpideal^2$ nach Voraussetzung ein irreduzibles Ideal. Hieraus ist die Darstellung
$
        \mpideal=(\mo c,\mpideal^2)
$
nachzuweisen; denn damit folgt nach dem Hilfssatz \S~8, 3, daß jedes Primärideal Primidealpotenz wird, was zusammen mit den andern Voraussetzungen nach 7. die ganze Abgeschlossenheit nach sich zieht.

Wegen des Teilerkettensatzes kommt
$
        \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2)
$,
wobei als Multiplikatoren der $c$ nur die Restklassen nach $\mpideal$ in Betracht kommen, und wobei die $c$ als linear unabhängig in bezug auf den Restklassenkörper nach $\mpideal$ vorausgesetzt werden dürfen. Aus dieser Linearunabhängigkeit folgt aber für $k>1$ eine Darstellung:
$
        \mpideal^2=[\mq_1,\mq_2]$,
        wo $\mq_1=(\mo c_1,\mpideal^2)$
        und $\mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2)$ gesetzt ist;
es werden somit $\mq_1$ und $\mq_2$ echte Teiler von $\mpideal^2$, und es wird $\mpideal^2$ gegen Voraussetzung reduzibel. Damit ist $\mpideal=(\mo c,\mpideal^2)$ mit der sich daraus ergebenden Folgerung bewiesen.

Daß umgekehrt als Folge der Axiome I bis V jedes Primärideal \NFolio{30}{57}irreduzibel wird, ist unmittelbar klar, da eine Primidealpotenz $\mpideal^\varrho$ sich nicht als kleinstes gemeinsames Vielfaches echter Teiler der Form $\mpideal^\sigma$ und $\mpideal^\tau$ darstellen lassen kann.

9. \emph{Sind Nullteiler im Ring zugelassen, so folgt aus den Axiomen \textup{I} bis \textup{III} und der ganzen Abgeschlossenheit im Quotientenring nicht, daß jedes Primärideal irreduzibel wird}\footnote{Vgl. Anm.~$^{12)}$.}. Denn es bedeute $\mT$ einen Ring, in dem alle Axiome I bis IV\Sic{217} außer der ganzen Abgeschlossenheit erfüllt sind; solche Ringe gibt es, z.\,B. sind die vom System aller in bezug auf $\mR$ ganzen Größen verschiedenen endlichen Ordnungen eines endlichen Erweiterungskörpers des Quotientenkörpers von $\mR$ solche Ringe, wenn in $\mR$ die Axiome I bis V gelten (\S~3, 2.). Nach der Folgerung 8. gibt es in $\mT$ \emph{reduzible} Primärideale $\mq$; es bedeute $\mpideal^\sigma$ ein echtes Vielfaches von $\mq$ und $\mbar\mR$ den Restklassenring $\mT|\mpideal^\sigma$, in dem also das $\mq$ zugeordnete Ideal $\mbar\mq$ ein vom Nullideal verschiedenes \emph{reduzibles} Primärideal wird. In $\mbar\mR$ sind die Axiome I bis III erfüllt, aber es gilt auch die ganze Abgeschlossenheit im Quotientenring. Denn da in $\mT$ jedes nicht durch $\mpideal$ teilbare Element zu $\mpideal^\sigma$ teilerfremd wird, sind in $\mbar\mR$ alle regulären Elemente Einheiten; es ist also $\mbar\mR$ mit seinem Quotientenring identisch.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~10.\par}
\vspace{0.35em}
{\bfseries\large Doppelkettensatz und Kompositionsreihe.\par}
\end{center}\nopagebreak[4]

Im folgenden soll gezeigt werden, daß für beliebige, als wohlgeordnet angenommene Modulbereiche (\S~2) die \emph{Voraussetzung der Gültigkeit des Doppelkettensatzes} --- jede Teilerkette und jede Vielfachenkette von Moduln bricht im Endlichen ab --- identisch ist mit der \emph{Voraussetzung, daß eine Kompositionsreihe existiert}\footnote{Die Moduln des Bereichs sind Abelsche Gruppen gegenüber der Addition, und zwar handelt es sich um \emph{verallgemeinerte} Abelsche Gruppen, da der Multiplikatorenbereich aus den Elementen aus $\mR$ besteht. Da es sich um Abelsche Gruppen handelt, fällt der Begriff der Kompositionsreihe mit dem der Hauptreihe zusammen. Die Sätze dieses Paragraphen bleiben bestehen, wenn unter \glqq{}Moduln\grqq{} die Gesamtheit der Normalteiler einer beliebigen nicht kommutativen, auch verallgemeinerten Gruppe verstanden wird. An die Gruppentheorie soll die von der früheren etwas abweichende Bezeichnung erinnern.}. Die Spezialisierung des Modulbereichs zu einem kommutativen Ring ergibt dann die entsprechenden Tatsachen für das System aller Ideale des Ringes; dabei ist unter 2. durchweg der Modulisomorphismus durch Ringisomorphismus zu ersetzen.

Ein Modulbereich $\mG$ heißt \emph{einfach}, wenn es in $\mG$ keine weiteren
$\mR$-Moduln \NFolio{30}{58}als $\mG$ selbst und den Nullmodul $\mE$ gibt. Ein Modul $\mA$ heißt
\emph{einfach in} $\mG$, wenn $\mG|\mA$ einfach ist (größter Normalteiler).

Eine \emph{Vielfachenkette}
$
        \mG,\mA_1,\ldots,\mA_r,\mE
$
\emph{heißt Kompositionsreihe von $\mG$ von der Länge $r$}, wenn alle Moduln der Kette
verschieden, und wenn jeder \emph{Modul einfach in dem vorangehenden} ist, wenn also die
Restklassenmoduln (die Quotientengruppen) $\mA_{i-1}|\mA_i$ einfache
Modulbereiche sind, ebenso $\mG|\mA_1$ und $\mA_r$. Durch Bildung des
Restklassenmoduls $\mG|\mA$ läßt sich der Fall, daß eine Kompositionsreihe von
$\mG$ bis $\mA\ne\mE$ existiert, auf den Fall der Kompositionsreihe schlechthin
zurückführen.

1. \emph{Wird in $\mG$ die Gültigkeit des Doppelkettensatzes vorausgesetzt, so
existiert in $\mG$ eine Kompositionsreihe} --- dabei ist $\mG\ne\mE$
vorausgesetzt. Aus der vorausgesetzten Wohlordnung von $\mG$ und aus der Existenz
des Teilerkettensatzes ergibt sich, wie in \S~6, durch quasi-lexikographische
Anordnung eine Wohlordnung des Systems aller Moduln. Vermöge dieser Wohlordnung
folgt aus der Voraussetzung des Teilerkettensatzes die Existenz von mindestens
einem \emph{in $\mG$ einfachen Modul}. Ist nämlich $\mE_1$ der in der Wohlordnung erste
echte Teiler von $\mE$, allgemein $\mE_i$ der erste echte Teiler von
$\mE_{i-1}$, so bricht die wohlbestimmte Kette
$
        \mE,\mE_1,\ldots,\mE_i,\ldots
$
im Endlichen ab, führt also notwendig zu einem in $\mG$ einfachen Modul $\mA_1$.
Ist $\mA_1\ne\mE$, so gibt es nach demselben Verfahren einen in $\mA_1$ einfachen
Modul $\mA_2$; ist allgemein $\mA_{i-1}\ne\mE$, so gibt es einen in
$\mA_{i-1}$ einfachen Modul $\mA_i$. Man kommt auf diese Art zu einer
wohlbestimmten Vielfachenkette
$
        \mG,\mA_1,\ldots,\mA_i,\ldots
$,
die nach der Voraussetzung des Vielfachenkettensatzes im Endlichen abbricht und
somit eine \emph{Kompositionsreihe von} $\mG$ ergibt.

2. \emph{Wird in $\mG$ die Existenz einer Kompositionsreihe vorausgesetzt, so
gilt in $\mG$ der Doppelkettensatz.} Der Beweis erfolgt durch volle Induktion,
wobei die Wohlordnung für $\mG$ nicht vorausgesetzt zu werden braucht. Im Laufe
des Induktionsschlusses ergibt sich zugleich ein Beweis des Jordan-Hölderschen
Satzes unter alleiniger Voraussetzung der Existenz einer
Kompositionsreihe\footnote{Vgl. Masazo Sono (Anm.~$^{19)}$), On Congruences I,
\S~11--13, für den Fall der Ringe. Es wird dort auch das Analogon zur
Kompositionsreihe in nicht kommutativen Gruppen behandelt, nämlich Reihen
$\mR,\mA_1,\ldots,\mA_r,\mE$, wo jeweils $\mA_i$ Ideal und einfach in
$\mA_{i-1}$ ist, nicht Ideal in $\mR$ zu sein braucht. Tatsächlich bleiben alle
obigen Überlegungen für nichtkommutative Gruppen erhalten, wenn man unter
Vielfachenkette eine solche $\mG,\mA_1,\ldots,\mA_i,\ldots$ versteht, wo jeweils
$\mA_i$ normal in $\mA_{i-1}$, und wenn Teilerketten entsprechend definiert
werden. Vgl. ferner Dedekind, Über die von drei Moduln erzeugte Dualgruppe
(Math. Ann. \textbf{53} (1900), S. 371--403). Hier ist für viel allgemeinere Bereiche
(Modulgruppen) ebenfalls nur unter der Existenzvoraussetzung der
Jordan-Höldersche Satz bewiesen (\S~6, XVI). An Stelle des zweiten
Isomorphiesatzes tritt hier eine etwas schwächere Zuordnungsbeziehung, und
infolgedessen ist auch die Aussage des Satzes etwas schwächer; der Beweis ist
aber im Prinzip mit dem oben gegebenen identisch.}.

Sei vorerst $\mG$ einfach, also $r=0$, so daß nur die einzige Kompositionsreihe
$\mG,\mE$ existiert. Es sind hier die Voraussetzungen erfüllt:

$\alpha$) Durch jeden in $\mG$ einfachen Modul läßt sich eine Kompositionsreihe ziehen.\par
$\beta$) Jordan-Hölderscher \NFolio{30}{59}Satz: Jede Kompositionsreihe ist von gleicher
        Länge und das System der Quotientengruppen (Restklassenmoduln) stimmt
        bis auf die Anordnung überein, d. h. entsprechende Quotientengruppen
        sind isomorph.\par
$\gamma$) Durch jeden beliebigen, von $\mG$ verschiedenen Modul läßt sich eine
        Kompositionsreihe ziehen.\par
$\delta$) Gültigkeit des Vielfachenkettensatzes.\par
$\varepsilon$) Gültigkeit des Teilerkettensatzes.

Die Voraussetzungen $\alpha)$ bis $\varepsilon)$ dürfen also für jeden
Modulbereich, der eine Kompositionsreihe von der Länge $\bar r<r+1$ besitzt, als
erfüllt angenommen werden. Sie sollen als erfüllt nachgewiesen werden unter der
\emph{Annahme, daß in $\mG$ eine Kompositionsreihe}
$
        \mG,\mA,\mA_1,\ldots,\mA_r,\mE
$
\emph{von der Länge $r+1$ existiert.}

2$\alpha$. Gibt es keinen von $\mA$ verschiedenen in $\mG$ einfachen
Modul, so ist nichts zu beweisen. Sei also $\mB$ ein in $\mG$ einfacher
Modul $\ne\mA$; es ist zu zeigen, daß in $\mG$ eine \emph{durch $\mB$ laufende
Kompositionsreihe} existiert. Da $\mA$ und $\mB$ beide in $\mG$ einfach und
voneinander verschieden, so wird notwendig $(\mA,\mB)=\mG$; setzt man noch
$\mM=[\mA,\mB]$, so kommt nach dem zweiten Isomorphiesatz (\S~4, 2.):
\[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{und}\qquad
        \mG|\mA\simeq\mB|\mM:
\]
es wird also $\mM$ einfach in $\mA$ und $\mB$. Da $\mA$ eine
Kompositionsreihe der Länge $r<r+1$ besitzt, gibt es somit nach den
Voraussetzungen $\alpha)$ und $\beta)$ in $\mA$ eine durch $\mM$ laufende
Kompositionsreihe der Länge $r$, etwa
$
        \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE$;
damit wird aber
$
        \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
$
eine durch $\mB$ laufende Kompositionsreihe von $\mG$.

2$\beta$. Zum \emph{Nachweis des Jordan-Hölderschen Satzes} seien
\[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{und}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE
 \quad\text{mit } s\geqq r
\]
zwei Kompositionsreihen von $\mG$. Wird hier $\mA$ gleich $\mB$, so ist nach der
für $r<r+1$ geltenden Voraussetzung alles erledigt. Im andern Fall zeigt der
Vergleich mit den unter 2$\alpha$ konstruierten Reihen
\[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{und}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE
\]
das Folgende: Nach der für $r<r+1$ \NFolio{30}{60}gemachten Voraussetzung stimmt das System der
Quotientengruppen von (1) und (3) überein; ebenso von (2) und (4), da die in (4)
durch $\mB$ laufende Kompositionsreihe von der Länge $r$ ist; es wird also $s$
gleich $r$. Wegen der unter 2$\alpha$ angegebenen Isomorphie besteht weiter
Übereinstimmung zwischen (3) und (4), womit die Übereinstimmung zwischen (1) und
(2) und damit der \emph{Jordan-Höldersche Satz bewiesen ist}.

2$\gamma$. \srcspaced{Vorbemerkung.} \emph{Seien $\mA,\mB,\mH$ Moduln aus $\mG$; sei
$\mB$ einfach in $\mA$; dann stimmen die Moduln} $(\mB,\mH)$ und $(\mA,\mH)$ \emph{
entweder überein, oder} $(\mB,\mH)$ \emph{ist einfach in} $(\mA,\mH)$. Nach dem zweiten
Isomorphiesatz (\S~4, 2.) kommt:
\[\begin{gathered}
        (\mA,\mB,\mH)|(\mB,\mH)\simeq
        \mA|[\mA,(\mB,\mH)]
\quad\text{oder --- wegen }\mB\equiv0(\mA)\text{ ---}\\
        (\mA,\mH)|(\mB,\mH)\simeq \mA|\mC
        \quad\text{für}\quad
        \mC=[\mA,(\mB,\mH)].
\end{gathered}\]
Dabei wird $\mC\equiv0(\mA)$; andererseits wird $\mB\equiv0(\mC)$ wegen
$\mB\equiv0(\mA)$ und $\mB\equiv0((\mB,\mH))$; es liegt also $\mC$ zwischen
$\mA$ und $\mB$ und ist somit nach Voraussetzung mit $\mA$ oder $\mB$ identisch,
woraus die Vorbemerkung folgt.

Sei jetzt wieder $\mG,\mA,\mA_1,\ldots,\mA_r,\mE$ eine Kompositionsreihe von
$\mG$ und $\mH$ ein beliebiger, von $\mG$ verschiedener Modul aus $\mG$. Um zu
zeigen, daß \emph{dnrch\Sic{218} $\mH$ eine Kompositionsreihe} läuft, sei die Reihe der Moduln
$
        \mG,(\mA,\mH),(\mA_1,\mH)\ldots(\mA_r,\mH),\mH
$
gebildet. Nach der Vorbemerkung bilden die verschiedenen unter diesen Moduln
$\mG,\mC,\mC_1,\ldots,\mC_s,\mH$ eine Kompositionsreihe von $\mG$ nach $\mH$;
es wird also $\mC$ --- was im Spezialfall 2$\alpha$ mit $\mH$ zusammenfällt ---
ein in $\mG$ einfacher Modul. Somit existiert nach 2$\alpha$ in $\mC$ eine
Kompositionsreihe der Länge $r<r+1$, und folglich läßt sich in $\mC$ nach
Voraussetzung eine Kompositionsreihe durch $\mH$ ziehen, was durch Zufügung von
$\mG$ \emph{in $\mG$ eine Kompositionsreihe durch $\mH$} ergibt. Die wiederholte
Anwendung dieser Überlegung zeigt noch, daß man eine solche Kompositionsreihe
insbesondere als Verlängerung der von $\mG$ nach $\mH$ konstruierten annehmen
kann.

2$\delta$. \srcspaced{Nachweis des Vielfachenkettensatzes.} Sei wieder in $\mG$ die
Existenz einer Kompositionsreihe der Länge $r+1$ vorausgesetzt, und sei
$\mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots$ eine Vielfachenkette; dabei sei jeder
Modul als echtes Vielfaches des vorangehenden vorausgesetzt. Daß die Kette mit
$\mG$ beginnt, ist keine Beschränkung der Allgemeinheit, da man immer $\mG$ als
erstes Glied zufügen kann. Nach 2$\gamma$ gibt es eine durch $\mB$ laufende
Kompositionsreihe in $\mG$, und somit besitzt $\mB$ eine Kompositionsreihe von
kürzerer Länge. Also bricht nach Voraussetzung die Kette
$\mB,\mB_1,\ldots,\mB_\nu,\ldots$ im Endlichen ab; es gilt also auch das gleiche
für die durch Hinzufügung von $\mG$ verlängerte.

2$\varepsilon$. \srcspaced{Nachweis des Teilerkettensatzes.} \NFolio{30}{61}Sei wieder in $\mG$ die
Existenz einer Kompositionsreihe der Länge $r+1$ vorausgesetzt, und sei
$\mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots$ eine Teilerkette; dabei sei jeder Modul
als echter Teiler des vorangehenden vorausgesetzt. Daß die Kette mit $\mE$
beginnt, ist wieder keine Beschränkung der Allgemeinheit. Nach 2$\gamma$ gibt
es eine durch $\mC$ laufende Kompositionsreihe in $\mG$, somit gibt es in
$\mG|\mC$ eine Kompositionsreihe von kürzerer Länge. Also bricht nach
Voraussetzung in $\mG|\mC$ die Teilerkette
$\mC|\mC,\mC_1|\mC,\ldots,\mC_\nu|\mC,\ldots$ im endlichen ab. Wegen des
eineindeutigen Entsprechens --- nach dem ersten Isomorphiesatz (\S~4, 2.) ---
gilt das gleiche für die ursprüngliche, mit $\mC$ beginnende Kette, und damit
auch für die durch Hinzufügung von $\mE$ verlängerte.

\emph{Die Äquivalenz der Voraussetzungen --- Kompositionsreihe oder
Doppelkettensatz --- ist damit bewiesen.}

\begin{center}
(Eingegangen am 13. 8. 1925.)
\end{center}

\PaperStart{31}{1927}{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers}\NFolio{31}{82}
\setcounter{footnote}{0}

\section*{Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl- oder Funktionenkörpers.}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927), S. 82--104

Von \emph{Emmy Noether} in Göttingen.\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

Der \emph{Dedekindsche} Diskriminantensatz sagt bekanntlich aus: Eine Primzahl geht dann und nur dann in der Körperdiskriminante auf, wenn sie mindestens durch das Quadrat eines Primideals teilbar ist.

Ich zeige im folgenden, daß dieser Satz für alle endlichen \protect\Example{72}Ordnungen eines (endlichen) algebraischen Zahlkörpers --- d. h. für alle solchen Ringe aus ganzen Zahlen, die den Ring der ganzen rationalen Zahlen umfassen --- erhalten bleibt in der folgenden Fassung: \emph{Eine Primzahl $p$ geht dann und nur dann in der \protect\Example{12}Diskriminante einer Ordnung auf, wenn in der --- in der Ordnung geltenden --- Idealzerlegung}\srcfn{1)}{Vergl. hierzu \emph{E. Noether}, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern. Math. Ann. 96, (1926), S. 26--61. Für alle Definitionen sei auf diese, als \glqq{}Idealtheorie\grqq{} zitierte Arbeit verwiesen. Unter \glqq{}Ordnung\grqq{} sei im folgenden stets \glqq{}endliche Ordnung\grqq{} verstanden, unter \glqq{}Ring\grqq{} ein kommutativer Ring.} \emph{des Hauptideals $(p)$ in größte primäre Komponenten mindestens ein eigentliches Primärideal auftritt, d. h. ein solches das nicht Primideal ist.}

Da es für die \protect\Example{42}Hauptordnung --- das System aller ganzen Zahlen des Körpers --- keine weiteren Primärideale gibt als Potenzen von Primidealen, so ergibt sich durch Spezialisierung der \emph{Dedekindsche} Satz.

Der Beweis des Satzes wird durch Übergang zum \protect\Example{90}Restklassenring der Ordnung nach $(p)$ zurückgeführt auf die Zerlegungstheorie derjenigen Ringe, die von endlichem Range inbezug auf einen im Ring enthaltenen Körper sind, die also ein kommutatives System hyperkomplexer Größen mit Haupteinheit und Koeffizienten aus eben diesem Körper bilden. Als Koeffizientenkörper tritt hier speziell der \protect\Example{89}Restklassenkörper der ganzen rationalen Zahlen modulo $p$ auf, und der Zerlegung von $(p)$ entspricht im Restklassenring die Zerlegung des Nullideals.

Nennt man also einen solchen Ring endlichen Ranges \emph{vollständig reduzibel}, wenn sein \protect\Example{69}Nullideal sich als kleinstes gemeinsames Vielfaches von (endlich vielen) Primidealen darstellen läßt, so handelt es sich um Kriterien für die vollständige Reduzibilität. Als ein solches Kriterium ergibt sich zunächst, daß bei \emph{\protect\Example{110}vollkommenem} Körper als Koeffizientenbereich der Ring dann und nur dann vollständig reduzibel ist, wenn der Erweiterungsring mit algebraisch-abgeschlossenem Koeffizientenbereich vollständig reduzibel ist. Für diesen Erweiterungsring aber läßt sich sehr \NFolio{31}{83}einfach das Nichtverschwinden der Diskriminante als ein notwendiges und hinreichendes Kriterium der vollständigen Reduzibilität erkennen\srcfn{1)}{In einem Spezialfall schließt \emph{Hilbert} ähnlich: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1896.}; und da die Diskriminante der Ordnung modulo jeder Primzahl in die Diskriminante des Restklassenrings übergeht, ist damit der Diskriminantensatz bewiesen\srcfn{2)}{Verwandte Untersuchungen, auch im nichtkommutativen Fall, die sich aber auf die \emph{Hauptordnung} (Maximalbereich) beschränken und ganze rationale Zahlkoeffizienten voraussetzen, finden sich in der eben erschienenen Arbeit von \emph{A. Speiser}: Allgemeine Zahlentheorie. Naturf. Gesellschaft Zürich, 71, (1926), S. 8--48. Vergl. auch die dort angegebene amerikanische Literatur.}.

Betrachtet man Funktionenkörper statt Zahlkörper --- die Ordnung muß jetzt den Grundbereich aller ganzen rationalen Funktionen, bzw., bei algebraischen Funktionen von mehr Unbestimmten oder bei ganzzahligen algebraischen Funktionen, den Grundbereich aller ganzen Funktionale mit ganzrationalen Koeffizienten umfassen --- so kann auch der Fall des \emph{unvollkommenen} Koeffizientenbereichs im Restklassenring auftreten; z. B. wenn es sich im Fall des ganzzahligen Funktionalbereichs um den Restklassenring nach einer Primzahl handelt. Bei unvollkommenem Körper als Koeffizientenbereich muß zwischen Primidealen erster und zweiter Art --- je nachdem der Restklassenkörper nach dem Primideal Erweiterungskörper erster oder zweiter Art ist\srcfn{3)}{In bekannter \emph{Steinitz}scher Fassung, J. f. M. 137. Vergl. Anmerkung zu \S~2, 4 dieser Arbeit.} --- und entsprechend zwischen vollständiger Reduzibilität erster und zweiter Art unterschieden werden. Die oben angegebenen Kriterien beziehen sich alle auf die im vollkommenen Fall allein auftretende vollständige Reduzibilität erster Art; und damit sagt im allgemeinsten Fall der \emph{Diskriminantensatz} aus, daß \emph{eine Primgröße des Grundbereichs dann und nur dann in der Diskriminante einer Ordnung aufgeht, wenn in der Idealzerlegung von $(p)$ mindestens eine eigentlich primäre Komponente oder ein Primideal zweiter Art auftritt.}

Diese Tatsache ist für die Hauptordnung zuerst von \emph{Kronecker} an Beispielen bemerkt worden, nachdem sich in der Festschrift noch irrtümlicherweise die für die Hauptordnung des Zahlkörpers geltende Fassung findet, allerdings ohne durchgeführten Beweis. Für die Hauptordnung hat \emph{Ostrowski}\srcfn{4)}{\emph{A. Ostrowski}: Zur arithmetischen Theorie der algebraischen Größen. Nachr. Gött. Ges. d. Wissensch. 1919.} einen Beweis des obigen Diskriminantensatzes und daran anknüpfende weitere Verzweigungssätze gegeben; zugleich findet sich dort ein ausführlicher Literaturnachweis. Schließlich ergibt sich als direkte Folge der \emph{Diskriminantensatz für alle Ordnungen von Relativkörpern}, und zwar durch Übergang zum Quotientenring inbezug auf jedes Primideal des Grundbereichs. Der Gedanke dieses Überganges --- der im Spezialfall bekannt ist --- ist prinzipiell von \emph{W. Krull}\srcfn{5)}{Vergl. dessen Danziger Vortrag: Jhrbr. d. D. Math. Ver. 34, S. \emph{121}.} betont worden, eine systematische Theorie des Quotientenringes im Rahmen allgemeinerer Untersuchungen gibt \emph{H. Grell}\PairedNote{de-p31-p83-n6}{6)}{Beziehungen zwischen den Idealen verschiedener Ringe (wird in den Math. Annalen erscheinen).}.

Die hier gegebene gleichmäßige Behandlung aller Ordnungen --- und des vollkommenen \NFolio{31}{84}und unvollkommenen Koeffizientenbereichs --- beruht neben der Kenntnis der Idealtheorie darauf, daß von vornherein die Theorie der Ringe endlichen Ranges und damit der allgemeine Begriff der endlichen Erweiterung zugrunde gelegt ist, und nicht der Begriff der durch ein primitives Element erzeugten Erweiterung. Die Modulbasis einer Ordnung --- mit den Relationen zwischen ihren Elementen --- vertritt also die Stelle der Potenzen eines primitiven Elementes des Körpers und der definierenden Gleichung\srcfn{1)}{Diese Auffassung berührt sich nahe mit der von \emph{Dedekind} über die höheren komplexen Zahlen vertretenen: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1885.}, bzw. die Stelle der Potenzen der Fundamentalform und der Fundamentalgleichung.

Eine solche Modulbasis geht modulo jeder Primgröße des Grundbereichs in eine Basis des Restklassenrings über, während dies schon für die Hauptordnung nicht der Fall zu sein braucht bei einer aus den Potenzen eines primitiven Elementes bestehenden Basis; auch nicht bei der Basis aus den Potenzen der Fundamentalform, sobald es sich um ganzzahlige algebraische Funktionen mehrerer Unbestimmten handelt\srcfn{2)}{Vergl. \emph{Ostrowski}, a. a. O. \glqq{}Irregularität erster Art.\grqq{}}. Anders ausgedrückt: Der Restklassenring des Polynombereichs einer Unbestimmten --- mit Koeffizienten aus dem Grundbereich --- nach einer beliebigen definierenden Gleichung oder auch nach der Fundamentalgleichung braucht modulo $p$ nicht isomorph zu sein dem Restklassenring der Hauptordnung nach $(p)$ --- und in diesem Aufhören des Isomorphismus liegen die Hauptschwierigkeiten bei den üblichen Darstellungen. Da dieser Hilfspolynombereich hier nicht auftritt, sind diese Schwierigkeiten damit von selbst umgangen; zugleich läßt die additive Zerlegungstheorie des Restklassenrings sich auffassen als Äquivalent der multiplikativen Zerlegung der Gleichung, der auch hier bei Zerlegung in teilerfremde Faktoren eine additive Zerlegung im Polynom-Restklassenring entspricht.

Es sei bemerkt, daß der Diskriminantensatz nur den ersten Satz einer allgemeinen Verzweigungstheorie der Ordnungen darstellen kann, ebenso wie in der Hauptordnung dem Diskriminantensatz sich die feinere Theorie des Verzweigungsideals an die Seite stellt, die dort eine genauere Exponentenbestimmung gestattet. Diese Exponentenbestimmung --- die auf der Potenzdarstellung der primären Faktoren der Gleichungen beruht --- läßt sich deuten als Bestimmung der Länge einer Kompositionsreihe (von $\mathfrak p$ nach $\mathfrak q=\mathfrak p^\varrho$) und wird voraussichtlich in dieser Form in der allgemeinen Verzweigungstheorie auftreten.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~1. Erweiterungsringe von Körpern.}
\end{center}\nopagebreak[4]

1. Vorausgeschickt seien einige \srcspaced{Bemerkungen über beliebige Ringe}. Ist $\mT$ ein Ring, $S$ ein System von Elementen aus $\mT$, so wird unter dem \glqq{}aus $S$ in $\mT$ abgeleiteten Ring\grqq{} der Durchschnitt aller Ringe aus $\mT$ verstanden, die $S$ umfassen. Entsprechend ist das \glqq{}aus $S$ in $\mT$ abgeleitete Ideal\grqq{} definiert, oder der \glqq{}aus $S$ in $\mT$ abgeleitete $\mathsf{P}$-Modul\grqq{}, wenn $\mathsf{P}$ Unterring von $\mT$\srcfn{3)}{Vergl. dazu Idealtheorie \S~1.}.

Ist $\mR$ \NFolio{31}{85}Unterring von $\mT$ und $S$ ein System von Elementen aus $\mT$, so wird der \emph{aus $\mR$ und $S$ in $\mT$ abgeleitete} Ring als der \emph{durch Ring-Adjunktion von $S$ zu $\mR$ entstandene Ring} $\mR[S]$ bezeichnet. Dieser Ring besteht aus allen Polynomen der Elemente aus $S$ mit Koeffizienten aus $\mR$, wobei die Gleichheits- und Verknüpfungsbeziehungen durch die Gleichheits- und Verknüpfungsbeziehungen in $\mT$ festgelegt sind. Vermöge dieser schon festgelegten Gleichheits- und Verknüpfungsbeziehungen wird es im Spezialfall genügen, nur ein Untersystem aller Polynome --- etwa nur alle Linearformen in $S$ mit Koeffizienten aus $\mR$ --- zu bilden. Ein solcher Spezialfall liegt beispielsweise vor (vgl. 2.), wenn $\mR$ ein Ring mit Einheitselement, $S$ ein Körper mit gleichem Einheitselement; alle linearen Kombinationen $\sum c_i\gamma_i$, wo $c_i$ aus $S$ und $\gamma_i$ aus $\mR$, bilden den Ring $\mR[S]$.

Man kann aber auch, wenn nur der Ring $\mR$ gegeben ist, und außerdem ein System $S$ von nicht in $\mR$ enthaltenen Elementen mit Gleichheits- oder auch gegenseitigen Verknüpfungsbeziehungen, \emph{den durch Adjunktion von $S$ zu $\mR$ entstandenen Erweiterungsring} $\mR[S]$ konstruieren, indem man zeigt, daß es immer einen $\mR$ und $S$ umfassenden Ring gibt, nämlich den formal aus allen Polynomen in $S$ mit Koeffizienten aus $\mR$ gebildeten, unter Festsetzung der üblichen Verknüpfungsregeln. Für die Gleichheitsdefinition ist dabei --- abgesehen von den Verknüpfungsregeln --- noch volle Freiheit möglich bis auf die Beschränkung, daß die in $\mR$ und $S$ geltenden Gleichheitsdefinitionen umfaßt werden. Es müssen also nur notwendig diejenigen Polynome gleich gesetzt werden, die sich --- vermöge der Gleichheit in $\mR$ und $S$ und vermöge der Verknüpfungen --- aus gleichen Elementen von $\mR$ und $S$ auf gleiche Art bilden lassen. Der solchermaßen konstruierte, $\mR$ und $S$ umfassende Ring $\mT$ wird dann identisch mit dem in $\mT$ aus $\mR$ und $S$ abgeleiteten\srcfn{1)}{Vergl. die \emph{Steinitz}sche Konstruktion des Quotientenkörpers.}.

2. \srcspaced{Erweiterungsringe von Körpern.} Von jetzt an seien \emph{Ringe $\mathfrak R$ mit Einheitselement vorausgesetzt}, die einen \emph{Körper} $\mathsf{P}$ \emph{als Unterring} enthalten, die also Oberringe von Körpern sind. Das Einheitselement $e$ von $\mathfrak R$ wird dann zugleich Einheitselement von $\mathsf{P}$; und der Ring wird $\mathsf{P}$-Modul.

Ist $\overline{\mathsf{P}}$ ein Oberkörper von $\mathsf{P}$, so soll der \emph{durch Ring-Adjunktion von} $\overline{\mathsf{P}}$ \emph{zu} $\mathfrak R$ \emph{entstandene Erweiterungsring} $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$ folgendermaßen erklärt werden:

\emph{Vorausgesetzt} sei, daß der mengentheoretische \emph{Durchschnitt} $[\mathfrak R,\overline{\mathsf{P}}]$ \emph{von} $\mathfrak R$ \emph{und} $\overline{\mathsf{P}}$ \emph{durch} $\mathsf{P}$ \emph{gegeben} ist und weiter, daß \emph{zwischen den nicht zu} $\mathsf{P}$ \emph{gehörigen Elementen von} $\mathfrak R$ \emph{und} $\overline{\mathsf{P}}$ \emph{keine Verknüpfungen} bestehen. Diese Voraussetzung kann immer erreicht werden, indem $\overline{\mathsf{P}}$ durch einen äquivalenten Erweiterungskörper von $\mathsf{P}$ ersetzt wird, oder auch $\mathfrak R$ durch einen äquivalenten Erweiterungsring\srcfn{2)}{Zwei Erweiterungskörper von $\mathsf{P}$ heißen nach \emph{Steinitz} \glqq{}äquivalent\grqq{}, wenn sie sich derart isomorph aufeinander beziehen lassen, daß $\mathsf{P}$ elementweise sich selbst entspricht, entsprechend sind äquivalente Erweiterungsringe von $\mathsf{P}$ zu definieren. Durch Einführung neuer Symbole lassen sich immer äquivalente Erweiterungen erzeugen; diese Freiheit in der Verwendung äquivalenter Erweiterungen ist für das folgende wesentlich.}.

Als \emph{Elemente von} $\overline{\mathfrak R}$ werden alle formal gebildeten linearen Verbindungen
$
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
$
erklärt, wobei $\bar c_{i_\lambda}$ \NFolio{31}{86}alle Elemente aus $\overline{\mathsf{P}}$ durchläuft, $\gamma_{i_\lambda}$ alle Elemente aus $\mathfrak R$\srcfn{1)}{Allgemein sollen Elemente aus $\mathfrak R$ oder $\overline{\mathfrak R}$ mit griechischen Buchstaben, Elemente aus $\mathsf{P}$ oder $\overline{\mathsf{P}}$ mit lateinischen Buchstaben bezeichnet werden.}. Die Definition soll eindeutig sein, d. h. werden die $\gamma$ durch ihnen gleiche in $\mathfrak R$, die $\bar c$ durch ihnen gleiche in $\overline{\mathsf{P}}$ ersetzt, so soll auch das Element in $\overline{\mathfrak R}$ als gleich erklärt werden.

Als \emph{Summe} wird eindeutig --- d. h. wird ein Summand in der festzulegenden Gleichheitsdefinition durch einen gleichen ersetzt, so sei das Resultat das gleiche --- erklärt:
$
   \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i
   =\sum(\bar c_i+\bar d_i)\gamma_i
$.
(Unter den $\bar c$ und $\bar d$ können Nullen auftreten, wodurch formal dieselben $\gamma_i$ auftreten).

Als \emph{Produkt} wird im gleichen Sinn eindeutig erklärt:
$
   \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k
   =\sum \bar c_i\bar d_k\gamma_i\gamma_k
$.\par
Zur \emph{Gleichheitsdefinition} wird erklärt: Sind $\gamma_{i_1},\ldots,\gamma_{i_\sigma}$ \emph{linear unabhängig} in bezug auf $\mathsf{P}$, so sollen zwei Elemente
$
   \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma}
   $ und $
   \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma}
$
nur dann (und stets dann) gleich sein, wenn $\bar c_{i_\lambda}$ gleich $\bar d_{i_\lambda}$ in $\overline{\mathsf{P}}$ wird. Anders ausgedrückt: In bezug auf $\mathsf{P}$ linear unabhängige Elemente aus $\mathfrak R$ werden als linear unabhängig in bezug auf $\overline{\mathsf{P}}$ erklärt.

Vermöge der Summen- und Produktdefinition ist damit die Gleichheitsdefinition für alle Elemente aus $\overline{\mathfrak R}$ gegeben; es folgt nämlich ihre Ausdrückbarkeit durch linear unabhängige Elemente aus $\mathfrak R$. Denn aus einer Relation
$
   \mu=c_1\gamma_1+\cdots+c_s\gamma_s$ in $\mathfrak R
$
kommt durch Multiplikation mit $\bar b=\bar b e$ nach der Produktdefinition:
$
   \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s)
      =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s
$,
und damit vermöge der Summendefinition die Ausdrückbarkeit aller Elemente durch linear unabhängige aus $\mathfrak R$.

Die Gleichheitsdefinition wird somit --- wenn alle Elemente durch linear unabhängige aus $\mathfrak R$ ausgedrückt sind --- zur Koeffizientengleichheit in $\overline{\mathsf{P}}$ und stimmt daher für die gleichzeitig zu $\mathfrak R$ und $\overline{\mathfrak R}$ oder zu $\overline{\mathsf{P}}$ und $\overline{\mathfrak R}$ gehörenden Elemente mit der dort gültigen überein, während die in $\mathfrak R$ und $\overline{\mathsf{P}}$ geltende Gleichheit für die übrigen Elemente aus $\overline{\mathfrak R}$ nichts weiter aussagt als die bei der Definition dieser Elemente geforderte Eindeutigkeit (wegen der Durchschnittsvoraussetzung und der weiteren Bestimmung)\srcfn{2)}{Ohne diese Voraussetzung gäbe es mindestens ein nicht zu $\mathsf{P}$ gehörendes Element $\bar c$ aus $\overline{\mathsf{P}}$, für das $\bar c=\bar c e=\gamma$ gilt. Es wären also --- vermöge der Gleichheitsdefinition in $\mathfrak R$ --- zwar $e$ und $\gamma$ linear unabhängig in bezug auf $\mathsf{P}$, aber abhängig in bezug auf $\overline{\mathsf{P}}$. Wegen der Relationen zwischen Elementen aus $\overline{\mathsf{P}}$ und $\mathfrak R$ wäre also die obige Gleichheitsdefinition nicht möglich; man denke etwa an die Graderniedrigung eines endlichen Erweiterungskörpers, wenn der Grundkörper durch einen Zwischenkörper ersetzt wird.\par Die obige Erweiterung ist dagegen gekennzeichnet durch die Möglichkeit des Auftretens neuer \protect\Example{70}Nullteiler; so ist etwa der Restklassenring des Polynombereichs mit rationalen Koeffizienten $\mathsf{P}$ nach $x^2+1$ ein Ring ohne Nullteiler --- dem Körper $\mathsf{P}(\sqrt{-1})$ isomorph --- während beim Übergang zum Polynombereich mit Koeffizienten aus $\mathsf{P}(\sqrt{-1})$ Nullteiler auftreten, entsprechend daß $(x+i)(x-i)=(x^2+1)$, aber kein Faktor teilbar durch $x^2+1$.\par Entsprechendes gilt etwa für jeden endlichen Zahlkörper; es ist das die zuerst von \emph{Dedekind} für die höheren komplexen Zahlen ausgesprochene Auffassung. Vergl. hierzu \S~6, 4. Schluß.}. Ebenso zieht auch die Forderung der Eindeutigkeit \NFolio{31}{87}von Summe und Produkt keine weiteren Relationen nach sich, da gleiche Elemente als koeffizientengleich angenommen werden dürfen, und somit formal die gleichen Summen- und Produktsausdrücke ergeben.

Man bestätigt jetzt sofort, daß alle Axiome der Ring-Verknüpfung erfüllt sind; es \emph{existiert also stets der durch Ring-Adjunktion erzeugte Erweiterungsring} $\mathfrak R[\overline{\mathsf{P}}]$.

3. \srcspaced{Ideale in $\mathfrak R$ und $\overline{\mathfrak R}$.} Ist $\mathfrak a$ ein Ideal in $\mathfrak R$, so wird das Modulprodukt $\overline{\mathfrak R}\mathfrak a$ ein Ideal $\overline{\mathfrak a}$ in $\overline{\mathfrak R}$, das \emph{Erweiterungsideal} von $\mathfrak a$. Zugleich wird $\overline{\mathfrak a}$ das aus $\mathfrak a$ in $\overline{\mathfrak R}$ abgeleitete Ideal; es besteht aus allen linearen Verbindungen $\sum \bar c_i \alpha_i$, die Summe jeweils über endlich viele Elemente genommen, wobei die $\alpha_i$ alle Elemente aus $\mathfrak a$, die $\bar c_i$ alle Elemente aus $\overline{\mathsf{P}}$ durchlaufen.

Ist $\overline{\mathfrak b}$ Ideal in $\overline{\mathfrak R}$, so wird der Durchschnitt $[\overline{\mathfrak b},\mathfrak R]$ ein Ideal $\mathfrak b$ in $\mathfrak R$, das \emph{Verengungsideal} von $\overline{\mathfrak b}$\srcfn{1)}{In der Bezeichnung von \emph{H. Grell} (in der \hyperlink{de-p31-p83-n6}{Anmerkung~\textsuperscript{6)}, S. 83} zitierten Arbeit).}. \emph{Jedes Ideal} $\mathfrak a$ \emph{aus} $\mathfrak R$ \emph{ist Verengungsideal}, und zwar seines Erweiterungsideals $\overline{\mathfrak a}$. Denn jedes Element $\alpha$ aus $[\mathfrak R,\overline{\mathfrak a}]$ ist von der Form $\sum \bar c_i \alpha_i$, wo die $\alpha_i$ als linear unabhängig in bezug auf $\mathsf{P}$ oder $\overline{\mathsf{P}}$ vorausgesetzt werden dürfen. Es werden also die Elemente $\alpha,\alpha_i$ linear abhängig in $\overline{\mathfrak R}$, und damit nach der Gleichheitsdefinition auch in $\mathfrak R$; somit gehört $\alpha$ \emph{zu} $\mathfrak a$. Da auch das Umgekehrte gilt, wird $\mathfrak a$ gleich $[\mathfrak R,\overline{\mathfrak a}]$.

\emph{Ist} $\overline{\mathfrak p}$ \emph{Primideal in} $\overline{\mathfrak R}$, \emph{so wird} $\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$ \emph{Primideal in} $\mathfrak R$. Denn nach dem zweiten Isomorphiesatz\srcfn{2)}{Idealtheorie, \S~4, 3. Der Satz ist dort nur für Ideale des gleichen Rings ausgesprochen; dieselbe Überlegung zeigt aber die Gültigkeit in der obigen Form, für beliebige Ideale $\overline{\mathfrak a}$ aus $\overline{\mathfrak R}$. Denn durch den Ring-Homomorphismus $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$ wird für den Unterring $\mathfrak R$ von $\overline{\mathfrak R}$ der Ring-Homomorphismus $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$ induziert. Bei diesem Homomorphismus entspricht allen und nur den Elementen aus $[\mathfrak R,\overline{\mathfrak a}]$ das Nullelement, und somit kommt der Ring-Isomorphismus: $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$. Die Klassen können dabei rechts und links durch dieselben Elemente aus $\mathfrak R$ repräsentiert werden; denn bei jedem Schritt des Beweises werden den Elementen die durch sie repräsentierten Klassen zugeordnet.} wird der Restklassenring $\mathfrak R\,|\,\mathfrak p$ einem Unterring von $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$ isomorph, und somit ein Ring ohne Nullteiler. Es gilt nämlich die Ringisomorphie:
$
   (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p}
     \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}]
$,
unter $(\mathfrak R,\overline{\mathfrak p})$ die Summe --- der größte gemeinsame Teiler --- der Moduln $\mathfrak R$ und $\overline{\mathfrak p}$ verstanden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~2. Ringe endlichen Ranges. Darstellung als direkte Summe.}
\end{center}\nopagebreak[4]

1. \srcspaced{Ringe endlichen Ranges.} Ist $\mathfrak A$ ein endlicher $\mathsf{P}$-Modul, so wird $\mathfrak A$ von endlichem Rang, etwa $k$ in bezug auf $\mathsf{P}$, d. h. es gibt $k$ und nicht mehr in bezug auf $\mathsf{P}$ linear unabhängige Elemente in $\mathfrak A$, und jedes System von $k$ in bezug auf $\mathsf{P}$ linear unabhängigen Elementen aus $\mathfrak A$ bildet folglich eine Modulbasis von $\mathfrak A$. Ist ein $\mathsf{P}$-Modul $\mathfrak B$ endlichen Ranges durch einen anderen $\mathfrak A$ \emph{gleichen} endlichen Ranges teilbar, $\mathfrak B\equiv0\,(\mathfrak A)$, so sind sie also identisch.

\emph{Von jetzt an sei} $\mathfrak R$ \emph{als vom endlichen Rang} $n$ \emph{in bezug auf} $\mathsf{P}$ \emph{vorausgesetzt}. Dann wird jeder $\mathsf{P}$-Modul aus $\mathfrak R$ von endlichem Rang; es muß also in jeder echten Teiler- oder Vielfachenkette von $\mathsf{P}$-Moduln aus $\mathfrak R$ der Rang jedes Moduls größer, \NFolio{31}{88}bzw. kleiner sein als der Rang des unmittelbar vorangehenden; die Ketten brechen im Endlichen ab. Insbesondere \emph{gilt also der \glqq{}Doppelkettensatz\grqq{} für das System aller Ideale aus} $\mathfrak R$.

Hieraus folgt\srcfn{1)}{Idealtheorie, \S~7, 2.}, daß ein Primideal $\mathfrak p$ aus $\mathfrak R$ keinen vom Einheitsideal verschiedenen echten Teiler besitzt, daß also der \emph{Restklassenring} $\mathfrak R\,|\,\mathfrak p$ \emph{nach einem vom Einheitsideal verschiedenen Primideal ein Körper wird}. Ist $\mathfrak q$ ein zu $\mathfrak p$ gehöriges Primärideal, also $\mathfrak q\equiv0\,(\mathfrak p)$ und $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$, so wird der \emph{Restklassenring} $\mathfrak R\,|\,\mathfrak q$ \emph{ein primärer Ring} --- d. h. ein Ring, in dem eine Potenz (und zwar hier jedenfalls schon die $\varrho$-te) jedes Nullteilers verschwindet, und \emph{es enthält} $\mathfrak R\,|\,\mathfrak q$ \emph{nur Nullteiler und Einheiten}. Letzteres folgt unmittelbar daraus, daß jedes nicht durch $\mathfrak p$ teilbare Ideal zu $\mathfrak p$, und damit zu $\mathfrak q$ teilerfremd wird.

Aus dem Doppelkettensatz und der Existenz des Einheitselementes folgt weiter\srcfn{2)}{Idealtheorie, \S~7, 3. Satz V.}, daß \emph{jedes Ideal} $\mathfrak a$ \emph{aus} $\mathfrak R$ \emph{sich eindeutig als Produkt von endlich vielen paarweise teilerfremden Primäridealen darstellen läßt}. Dies Produkt wird wegen der Teilerfremdheit gleich dem kleinsten gemeinsamen Vielfachen und entspricht einer Darstellung des Restklassenrings $\mathfrak R\,|\,\mathfrak a$ als direkter Summe von primären Ringen ---\srcfn{3)}{Idealtheorie, \S~4, 5. Was in der jetzigen Zusammenstellung zugefügt ist, findet sich vielfach zerstreut in der Literatur.}, d. h. $\mathfrak R\,|\,\mathfrak a$ wird der größte gemeinsame Teiler dieser Ringe, und die Summendarstellung jedes Elements aus $\mathfrak R\,|\,\mathfrak a$ ist eindeutig.

2. \srcspaced{Darstellung der Ringe endlichen Ranges als direkte Summe primärer Ringe.} Sei die Darstellung des Nullideals von $\mathfrak R$ gegeben durch
\[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
      =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r];
\]
und sei die entsprechende Darstellung als direkte Summe:
\[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\quad\hbox{für } i\ne k,
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i.
\]
Dabei wird $\mathfrak R_i$ Ideal aus $\mathfrak R$, und zwar wird
\[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\]
\[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots\mathfrak R_r\Sic{219},
\]
und es wird $\mathfrak R_i$ \emph{isomorph dem Restklassenring} $\mathfrak R\,|\,\mathfrak q_i$; und zwar entspricht jedem Element $\gamma_i$ aus $\mathfrak R_i$ die durch $\gamma_i$ repräsentierte Klasse in $\mathfrak R\,|\,\mathfrak q_i$\srcfn{4)}{Idealtheorie, \S~4, 5.}. Ist $\mathfrak a$ ein beliebiges Ideal aus $\mathfrak R$, so kommt nach dem distributiven Gesetz:
\[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r;
\]
dabei sind wegen $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$ die \emph{Komponenten} $\mathfrak a_i$ Ideale, sowohl in $\mathfrak R_i$ wie in $\mathfrak R$. Als Ideale sind die $\mathfrak a_i$ wie $\mathfrak R_i$ selbst endliche $\mathsf{P}$-Moduln; wegen der \emph{direkten} Summe addieren sich ihre Rangzahlen zum Rang von $\mathfrak a$ bzw. $\mathfrak R$.

Ist \NFolio{31}{89}die Summendarstellung des Einheitselementes gegeben durch
\[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\quad\hbox{für } i\ne k,
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\]
so ergibt sich die Darstellung jedes beliebigen Elementes $\gamma$ aus $\mathfrak R$ eindeutig durch
\[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
      =\gamma_1+\cdots+\gamma_r,
\]
wo also die \emph{Komponente} $\gamma_i=\gamma_i\varepsilon_i$ Element aus $\mathfrak R_i$; zugleich folgt $\mathfrak R_i=\mathfrak R\varepsilon_i$. Aus den \glqq{}Orthogonalitätsrelationen\grqq{} kommt:
\[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots\gamma_r\varepsilon_r)\Sic{220}
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r;
\]
es wird also $\gamma_i\delta_i$ die $i$-te Komponente des Produktes, und ebenso $\gamma_i+\delta_i$ die $i$-te Komponente der Summe, Tatsachen, die auch aus dem Homomorphismus von $\mathfrak R$ zu $\mathfrak R_i$ folgen.

Der Ring $\mathfrak R_i$ \emph{enthält einen zu} $\mathsf{P}$ \emph{isomorphen Unterkörper} $\mathsf{P}_i=\mathsf{P}\varepsilon_i$ und ist von \emph{endlichem Rang in bezug auf} $\mathsf{P}_i$; dieser Rang ist \emph{gleich dem Rang}, den $\mathfrak R_i$ \emph{als} $\mathsf{P}$\emph{-Modul} besitzt. Denn für jedes Element $c$ aus $\mathsf{P}$ wird $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$; also wird $c\varepsilon_i\ne 0$, sobald $c\ne0$; der Homomorphismus zwischen $\mathsf{P}$ und $\mathsf{P}_i$ wird zum Isomorphismus. Da weiter jede lineare Abhängigkeit in bezug auf $\mathsf{P}$ von Elementen aus $\mathfrak R_i$ durch Multiplikation mit $\varepsilon_i$ in eine solche in bezug auf $\mathsf{P}_i$ übergeht, und da umgekehrt --- wegen $\mathsf{P}_i=\mathsf{P}\varepsilon_i$ --- jede Relation in bezug auf $\mathsf{P}_i$ zugleich eine solche in bezug auf $\mathsf{P}$ darstellt, so stimmen die Rangzahlen in bezug auf $\mathsf{P}$ und $\mathsf{P}_i$ überein.

3. \srcspaced{Direkte Summendarstellung von Erweiterungsringen.} Ist
$
   \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r
$,
so gilt \emph{für} $\overline{\mathfrak R}$ \emph{eine Darstellung}:
$
   \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r
$,
wo $\overline{\mathfrak R}_i$ \emph{das Erweiterungsideal von} $\mathfrak R_i$ \emph{in} $\overline{\mathfrak R}$ bedeutet, zugleich den \emph{aus} $\mathfrak R_i$ \emph{in} $\overline{\mathfrak R}$ \emph{abgeleiteten Ring}. Denn aus $(0)=\mathfrak q_1\cdots\mathfrak q_r$ folgt durch Multiplikation mit $\overline{\mathfrak R}$ die Produktdarstellung: $(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$, wo somit die $\overline{\mathfrak q}_i$ wieder paarweise teilerfremd werden. Also ergibt sich eine Darstellung als direkte Summe für $\overline{\mathfrak R}$; und da die $i$-te Komponente dieser Darstellung durch
$
   \overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_{i-1}\,
   \overline{\mathfrak q}_{i+1}\cdots\overline{\mathfrak q}_r
$
gegeben ist, wird sie gleich dem Erweiterungsideal von $\mathfrak R_i$. Dieses Erweiterungsideal ist aber nach \S~1, 3 identisch mit dem aus $\mathfrak R_i$ in bezug auf $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$ gebildeten Erweiterungsring $\mathfrak R_i[\overline{\mathsf{P}}_i]$; es \emph{genügt also bei Erweiterungen die einzelnen Komponenten zu erweitern}. Dabei wird $\overline{\mathfrak R}_i$ im allgemeinen kein primärer Ring mehr sein.

4. \srcspaced{Primideale erster und zweiter Art.} Nach 1. wird der Restklassenring $\mathfrak R\,|\,\mathfrak p$ nach jedem vom Einheitsideal verschiedenen Primideal ein Körper; dieser besitzt einen zu $\mathsf{P}$ isomorphen Unterkörper $(\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq \mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq \mathsf{P}$, da $\mathfrak p$ kein von Null verschiedenes Element aus $\mathsf{P}$ enthalten kann; es besteht also $(\mathsf{P})$ aus allen und nur den Klassen, die durch Elemente aus $\mathsf{P}$ repräsentiert werden können\srcfn{1)}{Vgl. die Anmerkung zu \S~1, 3 über den zweiten Isomorphiesatz.}. Es wird $\mathfrak R\,|\,\mathfrak p$ von endlichem Rang in bezug auf $(\mathsf{P})$, also endlicher algebraischer Erweiterungskörper. Je nachdem diese Erweiterung erster oder zweiter Art ist\srcfn{2)}{In bekannter \emph{Steinitz}scher Bezeichnung: eine algebraische Erweiterung heißt erster Art, wenn jedes Element Nullstelle einer Primfunktion ist, die in einem geeigneten Erweiterungskörper in lauter verschiedene Linearfaktoren zerfällt, sonst zweiter Art.}, soll $\mathfrak p$ als Primideal erster oder zweiter Art bezeichnet werden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~3. Vollständig reduzible Ringe.}
\end{center}\nopagebreak[4]

1. Der Ring $\mR$ heißt \emph{vollständig reduzibel}, wenn in der Produktdarstellung seines Nullideals (\S~2, 2) alle Primärkomponenten \emph{Primideale} werden; oder --- \NFolio{31}{90}was nach \S~2, 1. und 2. damit identisch ist --- wenn $\mR$ sich darstellen läßt als \emph{direkte Summe von endlich vielen Körpern}. Der vollständig reduzible Ring heißt \emph{vollständig reduzibel erster Art}, wenn \emph{alle} Primideale von \emph{erster Art} (\S~2, 4.); im entgegengesetzten Fall \emph{vollständig reduzibel zweiter Art}.

Ist $\mathsf{P}$ ein vollkommener Körper, so gibt es also nur vollständige Reduzibilität erster Art; insbesondere ist dies stets der Fall bei algebraisch-abgeschlossenem Körper. Im folgenden bedeute speziell $\overline{\mathsf{P}}$ den aus $\mathsf{P}$ abgeleiteten algebraisch-abgeschlossenen Körper; und $\bR$ sei gleich $\mR[\overline{\mathsf{P}}]$.

2. \srcspaced{Satz. Der Ring $\mR$ ist dann und nur dann vollständig reduzibel erster Art, wenn der Erweiterungsring $\bR=\mR[\overline{\mathsf{P}}]$ mit algebraisch-abgeschlossenem $\overline{\mathsf{P}}$ vollständig reduzibel (erster Art) ist.}

Der Beweis erfolgt in drei Schritten:

2 a. \srcspaced{Aus vollständiger Reduzibilität von $\bR$ --- allgemeiner irgendeines Erweiterungsringes --- folgt vollständige Reduzibilität (erster oder zweiter Art) von $\mR$.}\par Denn nach Voraussetzung gilt für das Nullideal von $\bR$ eine Darstellung als kleinstes gemeinsames Vielfaches von Primidealen:
$
        (\overline{0})=[\bp_1,\ldots,\bp_s]
$.
Durch Durchschnittsbildung kommt in $\mR$ als Darstellung des Nullideals:
$
        (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]]
$;
die Ideale $[\mR,\bp_s]\Sic{221}$ sind aber nach \S~1, 3. Primideale.

2 b. \srcspaced{Aus vollständiger Reduzibilität erster Art von $\mR$ folgt vollständige Reduzibilität (erster Art) von $\bR$, allgemeiner vollständige Reduzibilität erster Art jedes Zwischenrings von $\mR$ und $\bR$.}

Da nach \S~2, 3. der Darstellung von $\mR$ als direkter Summe eine solche von $\bR$ entspricht, derart, daß jede Komponente $\bR_i$ Erweiterungsring $\mR_i[\overline{\mathsf{P}}_i]$ wird --- wo $\overline{\mathsf{P}}_i$ zu $\overline{\mathsf{P}}$ isomorpher Erweiterungskörper des zu $\mathsf{P}$ isomorphen Unterkörpers $\mathsf{P}_i$ der Komponente $\mR_i$ ist --- so genügt die Betrachtung der \emph{einzelnen} Komponente $\mR_i$. Es kann also ohne Beschränkung der Allgemeinheit angenommen werden, daß $\mR$ \emph{Körper}, und zwar \emph{endlicher Erweiterungskörper erster Art seines Unterkörpers} $\mathsf{P}$, ist. Somit wird $\mR$ erzeugt durch Adjunktion \emph{eines} primitiven Elementes (erster Art) zu $\mathsf{P}$; anders ausgedrückt: es wird $\mR$ \emph{isomorph dem Restklassenring} $\mathsf{P}[x]\,|\,f(x)$, wo $f(x)$ \emph{eine Primfunktion erster Art} in dem Polynombereich $\mathsf{P}[x]$ einer Unbestimmten $x$ bedeutet. Ist $\Omega$ ein Erweiterungskörper von $\mathsf{P}$, so wird $\Omega[x]\,|\,f(x)$ isomorph zu $\mR[\Omega]$; denn da beim Übergang von $\mathsf{P}[x]$ zu $\Omega[x]$ der Rang des Restklassenrings erhalten bleibt --- gleich dem Grad von $f(x)$ --- so handelt es sich genau um die in \S~1, 2. angegebene Konstruktion des Erweiterungsringes. In $\Omega[x]$ zerfällt $f(x)$ in paarweise teilerfremde Primfunktionen erster Art, deren jede ein Primideal in $\Omega[x]$ erzeugt; das heißt aber, daß $\Omega[x]\,|\,f(x)$ und damit \emph{wegen des Isomorphismus auch} $\mR[\Omega]$ \emph{vollständig reduzibel erster Art} wird. Da dies für jeden Erweiterungskörper $\Omega$, insbesondere auch für den algebraisch-abgeschlossenen $\overline{\mathsf{P}}$ gilt, ist damit 2 b. bewiesen.

2 c. \srcspaced{Ist $\mR$ vollständig reduzibel zweiter Art, so ist $\bR$ nicht vollständig reduzibel.}

Wie unter 2 b. genügt es, $\mR$ \emph{als Körper} und zwar als \emph{endlichen Erweiterungskörper zweiter Art} von $\mathsf{P}$ anzunehmen. Es ist zu zeigen, daß in \NFolio{31}{91}der Darstellung von $\bR$ als direkte Summe primärer Ringe mindestens \emph{eine eigentlich primäre Komponente} auftritt. Dazu genügt der Nachweis eines von Null verschiedenen Elementes aus $\bR$, von dem eine Potenz verschwindet. Denn wenn $\bar\beta\ne0$, muß mindestens \emph{eine} Komponente $\bar\beta_\lambda\ne0$ sein; wenn $\bar\beta^\sigma=0$, muß $\bar\beta_\lambda^\sigma=0$ sein (\S~2, 2., Homomorphismus von $\bR$ zu $\bR_\lambda$); und also wird $\bR_\lambda$ kein Körper.

Sei $\gamma$ ein Element zweiter Art aus $\mR$, vom Exponenten $f\geqq 1$; sei
$
        F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0
$
die Gleichung niedrigstens\Sic{222} Grades, der $\gamma$ in bezug auf $\mathsf{P}$ genügt, wo $p$ die \protect\Example{6}Charakteristik von $\mathsf{P}$ bedeutet; die Elemente
$
        e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1}
$
aus $\mR$ sind also linear unabhängig in bezug auf $\mathsf{P}$ und bleiben folglich nach der Gleichheitsdefinition auch in $\bR$ linear unabhängig in bezug auf $\overline{\mathsf{P}}$. Setzt man daher
$
        G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k}
$,
so wird $G(\gamma)$ ein \emph{von Null verschiedenes} Element aus $\bR$; denn wegen $p>1$ und $f\geqq1$ wird $kp^{f-1}$ stets kleiner als $kp^f$; es kann also keine Abhängigkeit zwischen den in $G(\gamma)$ auftretenden Potenzen von $\gamma$ bestehen. Es wird aber $(G(\gamma))^p$ gleich $F(\gamma)$ und verschwindet somit; damit ist 2 c. bewiesen.

Aus 2 a. und 2 c. folgt, daß die vollständige Reduzibilität (erster Art) von $\bR$ die vollständige Reduzibilität erster Art von $\mR$ nach sich zieht; aus 2 b. folgt die Umkehrung; damit ist der \emph{Satz} unter 2. \emph{bewiesen}.

3. \srcspaced{Folgerung. Ist $\mR$ vollständig reduzibel erster Art, so wird $\bR$ direkte Summe von Ringen vom Range eins, also von zu $\overline{\mathsf{P}}$ isomorphen Körpern. Eine solche Zerlegung in Ringe vom Rang eins existiert schon in einem Ring $\mR[\Omega]$, wo $\Omega$ endlicher Erweiterungskörper von $\mathsf{P}$.}

Denn $\bR$ wird nach 2 b. direkte Summe von \emph{Körpern}, die als endliche Erweiterungen von zu $\overline{\mathsf{P}}$ isomorphen Unterkörpern (\S~2, 2.) --- wegen der algebraischen Abgeschlossenheit von $\overline{\mathsf{P}}$ --- mit diesen Unterkörpern identisch werden. Es kommt somit
\[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n
        \quad\hbox{mit}\quad e=\bar\varepsilon_1+\cdots+\bar\varepsilon_n;
\]
die Komponenten $\bar\varepsilon_\lambda$ von $e$ bilden zugleich eine (linear unabhängige) Modulbasis von $\bR$.

Werden die $\bar\varepsilon_\lambda$ nach \S~1, 2. als lineare Kombinationen der $\gamma$ aus $\mR$ mit Koeffizienten aus $\overline{\mathsf{P}}$ dargestellt, so bestimmt das System aller Koeffizienten einen \emph{endlichen} Erweiterungskörper $\Omega$ von $\mathsf{P}$; es gehören also die $\bar\varepsilon_\lambda$ zu $\mR[\Omega]$ und aus der \NFolio{31}{92}Eigenschaft der Modulbasis kommt:
$
        \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n
$.
Es gilt somit schon in $\mR[\Omega]$ eine Zerlegung in Ringe vom Range eins, und in jedem Zwischenring von $\mR[\Omega]$ und $\bR$ entstehen die unzerlegbaren Komponenten als Erweiterungsringe von $\Omega\bar\varepsilon_\lambda$\srcfn{1)}{Man kann den kleinsten derartigen Erweiterungskörper $\Omega$ charakterisieren als Vereinigungskörper der durch die Komponenten $\mR_i=\mR\varepsilon_i$ von $\mR$ bestimmten \emph{Galois}schen Körper. Sei nämlich $f_i(x)$ nach 2 b. so gewählt, daß $\mathsf{P}[x]\,|\,f_i(x)$ jeweils zu der Komponente $\mR_i$ isomorph wird; sei $\Omega^{(i)}$ der in $\overline{\mathsf{P}}$ gelegene \emph{Galois}sche Erweiterungskörper, der zur Zerlegung von $f_i(x)$ in Linearfaktoren gerade hinreicht; und sei $\Omega$ der Vereinigungskörper aller $\Omega^{(i)}$. Der Zerfällung von $f_i(x)$ in Linearfaktoren entspricht eine Darstellung von $\Omega^{(i)}[x]\,|\,f_i(x)$ als direkte Summe von Körpern vom Rang eins; und zwar ist $\Omega^{(i)}$ der kleinste Erweiterungskörper, wo dies statthat. Somit gilt wegen der Isomorphie das gleiche für $\mR_i[\Omega^{(i)}\varepsilon_i]$ und damit für $\mR[\Omega]$.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~4. Matrizendarstellung,}\\
\textbf{Spuren und Diskriminanten bei Ringen endlichen Ranges.}
\end{center}\nopagebreak[4]

Die Voraussetzungen über den zugrunde liegenden Ring seien in diesem und dem nächsten Paragraphen etwas allgemeiner als bisher, um auch die Ordnungen in Zahl- und Funktionenkörpern zu umfassen. Es handelt sich um eine allgemeine und gleichmäßige Formulierung von im wesentlichen bekannten Dingen.

\emph{Voraussetzung:} $\mR$ sei Erweiterungsring eines Ringes $\Sigma$ ohne Nullteiler; das Einheitselement von $\mR$ sei schon in $\Sigma$ gelegen. Für jeden $\Sigma$-Modul aus $\mR$ --- also insbesondere für $\mR$ selbst --- existiere wenigstens eine endliche Modulbasis, die aus in bezug auf $\Sigma$ linear unabhängigen Elementen besteht. --- Neben $\alpha_1,\ldots,\alpha_s$ wird $\beta_1,\ldots,\beta_s$ dann und nur dann linear unabhängige Modulbasis desselben $\Sigma$-Moduls, wenn die Transformationsdeterminante eine Einheit aus $\Sigma$ ist.

Die Voraussetzung ist offenbar erfüllt für die bis jetzt betrachteten Ringe endlichen Ranges, wo $\Sigma$ zum Körper $\mathsf{P}$ wird. Sie ist ebenfalls erfüllt für die Ordnungen in Zahl- und Funktionenkörpern, wo $\Sigma$ der Ring der ganzen rationalen Zahlen, bzw. der Funktionalbereich wird\srcfn{2)}{Vergl. Idealtheorie, \S~3.}.

1. \srcspaced{Zu $\mR$ homomorphe Matrizenringe.} Sei $\alpha_1,\ldots,\alpha_s$ eine (linear unabhängige) $\Sigma$-Modulbasis des Ideals $\ma$, und $\gamma$ ein beliebiges Element aus $\mR$. Dann gehört auch $\gamma\alpha_i$ zu $\ma$, und es bestehen somit Gleichungen, mit Koeffizienten aus $\Sigma$\srcfn{3)}{Elemente aus $\Sigma$ werden mit lateinischen Buchstaben bezeichnet.}:
\[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s);
\]
oder in Matrizenform, wenn jeweils $(\tau_1,\ldots,\tau_s)$ die aus diesen Elementen bestehende einzeilige Matrix bedeutet:
\[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\]

\emph{Durchläuft $\gamma$ alle Elemente aus $\mR$, so bildet die Gesamtheit der vermöge der Basis $\alpha_i$ zugeordneten Matrizen $C$ einen homomorphen Ring $R_\alpha$; es wird $R_\alpha$ isomorph dem Restklassenring $\mR\,|\,((0):\ma)$, wo $(0):\ma$ den Idealquotienten des Nullideals durch $\ma$ bedeutet.} \NFolio{31}{93}Denn die Differenz $\beta-\gamma$ ist offenbar $B-C$ zugeordnet; dasselbe gilt vom Produkt. Denn es kommt:
\[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\text{\hyperlink{de-p31-p93-n1}{\textsuperscript{1)}}}.
\]
\srcfntext{1)}{\hypertarget{de-p31-p93-n1}{}Die Schreibweise ist so angeordnet, daß sie erhalten bleibt bei nichtkommutativen Ringen $\mR$, für die $\Sigma$ als mit allen Elementen vertauschbar vorausgesetzt ist.}
Den Elementen $c$ aus $\Sigma$ sind insbesondere die Diagonalmatrizen $cE$ zugeordnet, wo $E$ die dem Einheitselement $e$ entsprechende Matrix $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$ bedeutet. Da ferner allen und nur den Elementen $\gamma$, für die $\gamma\ma$ gleich dem Nullideal wird, die Nullmatrix zugeordnet ist, so kommt der angegebene Isomorphismus.

\emph{Eine Basis $\bar\alpha$ von $\ma$ erzeugt einen zu $R_\alpha$ isomorphen und zwar äquivalenten Matrizenring $R_{\bar\alpha}=P^{-1}R_\alpha P$.} Sei $\bar\alpha_1,\ldots,\bar\alpha_s$ eine weitere (linear unabhängige) $\Sigma$-Modulbasis; also
$
(\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P
$,
wo die Determinante der Matrix $P$ eine Einheit aus $\Sigma$ wird. Somit kommt:
\[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar\alpha_1,\ldots,\bar\alpha_s)P^{-1}CP\text{\hyperlink{de-p31-p93-n1}{\textsuperscript{1)}}}\quad\hbox{oder}\quad R_{\bar\alpha}=P^{-1}R_\alpha P.
\]

2. \srcspaced{Idealklassen und Darstellungsklassen.} Zwei Ideale $\ma$ und $\mb$ aus $\mR$ gehören \emph{derselben Idealklasse} an, wenn sie --- \emph{aufgefaßt als} $\mR$\emph{-Moduln} --- \emph{isomorph} sind, wenn also ihre Elemente sich derartig eineindeutig zuordnen lassen, daß Differenz und Multiplikation mit demselben Element aus $\mR$ sich entsprechen, so daß aus $\alpha\simeq\beta$ stets $\gamma\alpha\simeq\gamma\beta$ folgt für beliebiges $\gamma$ aus $\mR$.

Zwei durch Matrizendarstellung nach 1. erzeugte Ringe $R_\alpha$ und $R_{\bar\alpha}$ gehören \emph{derselben Darstellungsklasse} an, wenn sie \emph{äquivalent} sind, wenn es also eine (unimodulare) Matrix $P$ gibt, so daß $R_{\bar\alpha}=P^{-1}R_\alpha P$ wird\srcfn{2)}{Die in speziellen Fällen erledigte Frage, ob \emph{jeder} homomorphe Matrizenring durch ein Ideal aus $\mR$ nach 1. zu erzeugen ist --- eventuell bei Zulassung linear abhängiger Basen --- wird hier nicht berührt. Die Darstellungsklassen bestehen nach Definition nur aus Matrizenringen, die durch Ideale aus $\mR$ nach 1. erzeugt sind.}.

\emph{Die Idealklassen und die Darstellungsklassen entsprechen sich eineindeutig.} In 1. war gezeigt, daß die verschiedenen Modulbasen ein und desselben Ideals Ringe $R_\alpha$, $R_{\bar\alpha}$ erzeugen, die derselben Darstellungsklasse angehören; weiter erzeugen aber auch verschiedene Ideale $\ma$, $\mb$ derselben Idealklasse Ringe derselben Darstellungsklasse. Denn sei $\beta_1,\ldots,\beta_s$ die vermöge des Isomorphismus der Basis $\alpha_1,\ldots,\alpha_s$ von $\ma$ zugeordnete Basis von $\mb$; dann entsprechen sich $\gamma\alpha_i$ und $\gamma\beta_i$ und ebenso $c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$ und $c_{1i}\beta_1+\cdots+c_{si}\beta_s$; somit werden die Ringe $R_\alpha$ und $R_\beta$ identisch.

Gehören umgekehrt $R_\alpha$ und $R_{\bar\beta}$ derselben Darstellungsklasse an, wird also $R_{\bar\beta}=P^{-1}R_\alpha P$ --- wobei die $\alpha_i$ eine Basis von $\ma$, die $\bar\beta_i$ eine Basis von $\mb$ bilden --- so wird auch durch
$
(\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1}
$
eine Basis von $\mb$ gebildet, und es wird $R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$. Ordnet man also jedem Element $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$ aus $\ma$ das Element $\beta=c_1\beta_1+\cdots+c_s\beta_s$ aus $\mb$ zu, so ist die Zuordnung eineindeutig, und Summe und Differenz entsprechen sich. Aus $R_\alpha=R_\beta$ folgt aber weiter, daß $\gamma\alpha_i$ \NFolio{31}{94}und $\gamma\beta_i$ sich entsprechen, da sie sich durch dieselben Linearformen in den $\alpha_i$ bzw. $\beta_i$ ausdrücken lassen; somit entsprechen sich allgemein $\gamma\alpha$ und $\gamma\beta$; die Ideale $\ma$ und $\mb$ gehören derselben Idealklasse an. Als \emph{Hauptklasse} wird die Klasse des Einheitsideals bezeichnet; jede Basis von $\mR$ ergibt also als Darstellungsklasse die Hauptklasse.

3. \srcspaced{Spur eines Elementes bezüglich einer Klasse.} Sei $C$ die dem Element $\gamma$ aus $\mR$ in $R_\alpha$ zugeordnete Matrix; der Übergang von $R_\alpha$ zu $R_{\bar\alpha}$ zeigt, daß die Determinante $|C|$ und allgemeiner $|tE-C|$, wo $t$ eine Unbestimmte bedeutet, eine Invariante der Darstellungsklasse ist. Damit handelt es sich nach 2. zugleich um eine Invariante der Idealklasse, also um eine \emph{Klasseninvariante}, wie kurz gesagt werden soll. Es werden also die einzelnen Koeffizienten von $t$ in $|tE-C|$ Klasseninvarianten; insbesondere soll der Koeffizient von $(-t^{s-1})$ als \emph{Spur von $\gamma$ in bezug auf die Klasse} bezeichnet werden; in Zeichen: $S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}$. Der von $t$ freie Koeffizient $\pm|C|$ wird als \emph{Norm} von $\gamma$ in bezug auf die Klasse bezeichnet.

\emph{Die Spuren $S_{(\ma)}(\gamma)$ in bezug auf eine feste Klasse $(\ma)$ bilden einen $\Sigma$-Modul, zu dem $\mR$ --- aufgefaßt als $\Sigma$-Modul --- homomorph wird.} Denn nach dem unter 1. bewiesenen Ringhomomorphismus von $\mR$ zu $R_\alpha$ kommt: $(\beta-\gamma)\sim(B-C)$ und $c\beta\sim cEB=cB$. Daraus folgt aber für die Spuren: $S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma)$ und $S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta)$, also Moduleigenschaft und Homomorphismus.

\emph{Bemerkung: Ist $\mR$ ein Ring ohne Nullteiler, so ist die Spur eines Elementes unabhängig von der Klasse definiert; man kann also von Spur schlechthin reden; dasselbe gilt von der Norm.} Denn wenn es sich um Ringe ohne Nullteiler handelt, so ist jedes (vom Nullideal verschiedene) Ideal vom Range des Rings; somit wird jede Basis eines Ideals zugleich Basis des Einheitsideals im Quotientenkörper. Alle Spuren und Normen werden also zugleich im Quotientenkörper durch das Einheitsideal erzeugt und sind somit unabhängig von der Klasse in $\mR$.

4. \srcspaced{Diskriminante eines Ideals bezüglich einer Klasse.} Es wird sich nicht die Diskriminante selbst, sondern erst das daraus in $\Sigma$ abgeleitete Hauptideal als Invariante von Ideal und Klasse ergeben.

Denn seien $\varrho_1,\ldots,\varrho_r$ und $\bar\varrho_1,\ldots,\bar\varrho_r$ zwei (linear unabhängige) $\Sigma$-Modulbasen eines Ideals $\mathfrak r$ aus $\mR$. Die \emph{Determinanten} $|S_{(\ma)}(\varrho_i\varrho_k)|$ und $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$ \emph{unterscheiden sich nur um das Quadrat einer Einheit aus} $\Sigma$ \emph{als Faktor}. Dies gilt nämlich für die beiden Determinanten $|(\varrho_i\varrho_k)|$ und $|(\bar\varrho_i\bar\varrho_k)|$, die sich um das Quadrat der Transformationsdeterminante zwischen $\varrho$ und $\bar\varrho$ unterscheiden. Wegen des unter 3. bewiesenen Modulhomomorphismus bestehen zwischen $S_{(\ma)}(\varrho_i\varrho_k)$ und $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ dieselben linearen Beziehungen wie zwischen $\varrho_i\varrho_k$ und $\bar\varrho_i\bar\varrho_k$; also nimmt wegen der kogredienten Transformation die Determinante den gleichen Faktor an.

Als bis auf das Quadrat einer Einheit bestimmte \emph{Diskriminante von $\mathfrak r$ bezüglich der Klasse $(\ma)$} wird jede Determinante $|S_{(\ma)}(\varrho_i\varrho_k)|$ bezeichnet; als \emph{Diskriminantenideal} das daraus in $\Sigma$ abgeleitete Hauptideal.

\emph{Bemerkung: Ist $\mR$ ein Ring ohne Nullteiler, so wird die Diskriminante eines Ideals unabhängig von der zugrundegelegten Klasse.}

Denn diese Unabhängigkeit ist nach 3. für jedes einzelne Element der Determinante erfüllt.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~5. Direkte Summen der Klassen.}
\end{center}\nopagebreak[4]

1. \srcspaced{Direkte Summe der Idealklasse oder Darstellungsklasse.} Ist das Ideal $\ma$ direkte Summe, $\ma=\mb+\mc$, so folgt aus dem Isomorphismus, daß \NFolio{31}{95}jedes Ideal $\bar\ma$ der Klasse direkte Summe wird, $\bar\ma=\bar\mb+\bar\mc$. Dabei wird jeweils $\bar\mb$ zu $\mb$ und $\bar\mc$ zu $\mc$ isomorph, die Ideale als $\mR$-Moduln aufgefaßt; man kann also von \emph{direkter Summe der Idealklasse} und von den \emph{Komponentenklassen} reden.

Ist ein Ring $R_\alpha$ einer Darstellungsklasse direkte Summe von Unterringen, die zugleich Ideale in $R_\alpha$ sind, so gilt das wegen des Isomorphismus für jeden Ring $R_{\bar\alpha}$ der Darstellungsklasse, und zwar werden die Komponenten äquivalente Ringe. Man kann also von \emph{direkter Summe der Darstellungsklasse} und von den \emph{Komponentenklassen} reden.

\emph{Der direkten Summe der Idealklasse entspricht die direkte Summe der Darstellungsklasse; in diesem Sinn soll von direkter Summe der Klasse gesprochen werden}\srcfn{1)}{Auf die Frage, inwieweit alle direkten Summen der Darstellungsklassen durch direkte Summen der Idealklassen erzeugt werden können, soll wieder nicht eingegangen werden.}. Sei $\beta_1,\ldots,\beta_l$ eine Basis von $\mb$ und $\gamma_1,\ldots,\gamma_m$ eine Basis von $\mc$; wegen der direkten Summe bilden dann die $\beta$ und $\gamma$ zusammen eine (linear unabhängige) Basis $\alpha$ von $\ma$. Ist $R_\alpha$ der vermöge dieser Basis erzeugte Matrizenring, so wird die einem beliebigen Element $\delta$ aus $\mR$ in $R_\alpha$ zugeordnete Matrix von der Form $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$. Definiert man daher als $R^{(\beta)}$ das System aller Matrizen $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$ und ist $R^{(\gamma)}$ entsprechend definiert, so ist zu zeigen, daß $R^{(\beta)}$ und $R^{(\gamma)}$ Unterringe von $R_\alpha$ bilden, und daß $R_\alpha$ \emph{direkte Summe dieser} wird; zugleich werden $R^{(\beta)}$ bzw. $R^{(\gamma)}$ zu den aus $\mb$ bzw. $\mc$ erzeugten Ringen $\mR_\beta$ und $\mR_\gamma\Sic{223}$ \emph{isomorph}.

Denn $R^{(\beta)}$ entspricht durch Homomorphie allen solchen Elementen $\delta$ aus $\mR$, für die $\delta\mc$ verschwindet, die also dem Quotientenideal $(0):\mc$ angehören; wegen des Homomorphismus wird somit $R^{(\beta)}$ Ideal in $R_\alpha$, und das gleiche gilt für $R^{(\gamma)}$. Es wird $R_\alpha$ Summe dieser Ideale, und zwar direkte, da das Produkt $R^{(\beta)}R^{(\gamma)}$ der beiden Ringe verschwindet. Schließlich ergibt die Zuordnung der Matrix $D^{(\beta)}$ zu der $D^{(\beta)}$ und Nullen enthaltenen\Sic{224} Matrix aus $R^{(\beta)}$ einen Isomorphismus zwischen $R^{(\beta)}$ und $\mR_\beta\Sic{225}$; den Komponentenklassen $(\mb)$ und $(\mc)$ der Idealklasse von $\ma$ entsprechen in diesem Sinn die Komponentenklassen von $R_\alpha$.

2. \srcspaced{Verhalten von Spur und Diskriminante bei direkter Summe der Klassen.} Ist $\ma=\mb+\mc$ und legt man zur Bestimmung der Spur $S_{(\ma)}(\delta)$ die Matrix $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ zugrunde, so liest man daraus unter Berücksichtigung von 1. ab:

\emph{Die Spur eines Elementes, genommen in bezug auf eine Klasse, ist die Summe der Spuren, genommen in bezug auf die Komponentenklassen.}

Wegen des Verschwindens des Produktes $\mb\mc$ liest man weiter ab:

\emph{\NFolio{31}{96}Ist $\beta$ Element aus $\mb$, so wird $S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$; die Spur von $\beta$ genommen in bezug auf die Klasse $(\ma)$ ist gleich der Spur genommen in bezug auf die Klasse $(\mb)$.}

Daraus folgt unter Berücksichtigung von \S~4, 4. weiter:

\emph{Das Diskriminantenideal des Komponentenideals $\mb$, genommen in bezug auf die Klasse $(\ma)$, ist gleich dem Diskriminantenideal von $\mb$, genommen in bezug auf die Komponentenklasse $(\mb)$.}

Und schließlich kommt:

\emph{Das Diskriminantenideal von $\ma$, genommen in bezug auf die Klasse $(\ma)$, ist gleich dem Produkt der Diskriminantenideale der Komponenten, genommen in bezug auf die Komponentenklassen.} Denn legt man sowohl zur Diskriminantenbildung wie zur Bildung der Spur die der direkten Summe entsprechende Basis der $\beta,\gamma$ zugrunde, so ist eine Basis des Diskriminantenideals von $\ma$, genommen in bezug auf $(\ma)$, gegeben durch
\[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\]

3. \srcspaced{Übergang zu Erweiterungsringen.} Sei $\overline{\Sigma}$ ein Erweiterungsring ohne Nullteiler von $\Sigma$ derart, daß der Durchschnitt von $\mR$ und $\overline{\Sigma}$ durch $\Sigma$ gegeben ist; sei der durch Adjunktion von $\overline{\Sigma}$ entstandene Erweiterungsring $\bR=\mR[\overline{\Sigma}]$ wie in \S~1, 2. als Ring gleichen Ranges definiert.

\emph{Sind $\ma$ und $\mathfrak r$ Ideale in $\mR$ und $\bar\ma$ und $\bar{\mathfrak r}$ ihre Erweiterungsideale in $\bR$, so wird auch das Diskriminantenideal von $\bar{\mathfrak r}$, genommen in bezug auf $(\bar\ma)$, Erweiterungsideal in $\overline{\Sigma}$ des von $\mathfrak r$ in bezug auf $(\ma)$ genommenen.} Denn da jede Basis von $\ma$ oder $\mathfrak r$ auch $\overline{\Sigma}$-Modulbasis von $\bar\ma$ oder $\bar{\mathfrak r}$ ist, kann zur Diskriminantenkonstruktion von $\bar{\mathfrak r}$ in bezug auf $(\bar\ma)$ eine Basis von $\ma$ und $\mathfrak r$ zugrunde gelegt werden. Insbesondere wird also das Diskriminantenideal von $\bR$ in bezug auf die Hauptklasse $(\bR)$ Erweiterungsideal desjenigen von $\mR$ in bezug auf die Hauptklasse $(\mR)$; dieses so definierte Ideal in $\Sigma$, bzw. $\overline{\Sigma}$ soll kurz als das \emph{Diskriminantenideal des Ringes} bezeichnet werden.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~6. Diskriminantenkriterium der vollständigen Reduzibilität erster Art.}
\end{center}\nopagebreak[4]

Von jetzt an sei $\mR$ \emph{wieder als Erweiterungsring eines Körpers} $\mathsf{P}$ \emph{vorausgesetzt} und $\overline{\mathsf{P}}$ sei \emph{Erweiterungskörper} von $\mathsf{P}$. Als notwendige und hinreichende Bedingung für vollständige Reduzibilität erster Art wird sich das Nichtverschwinden der Diskriminante ergeben. Nach \S~5, 3. läßt sich das Diskriminantenideal von $\mR$ vermöge des Erweiterungsringes $\bR=\mR[\overline{\mathsf{P}}]$ bestimmen; und zwar genügt es nach \S~5, 2., sich auf die primären Ringe zu beschränken, aus denen sich $\bR$ additiv zusammensetzt. Es sollen daher vorerst Diskriminantenideale primärer Ringe betrachtet werden.

1. \srcspaced{Spezielle $\mathsf{P}$-Modulbasen.} Sind $\ma$ und $\mt$ Ideale aus $\mR$ und ist $\ma$ \emph{teilbar durch} $\mt$, so läßt sich \emph{jede Basis} $\alpha_1,\ldots,\alpha_s$ \emph{von} $\ma$ durch Hinzufügung von Elementen $\tau_{s+1},\ldots,\tau_t$ \emph{zu einer} (linear unabhängigen) \emph{Modulbasis von} $\mt$ \emph{ergänzen}\srcfn{1)}{Die durch diese Basis vermittelte Matrizendarstellung eines beliebigen Elementes $\gamma$ wird dann von der Form $(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix})$, und umgekehrt folgt aus einer solchen, durch $\mt$ vermittelten Matrizendarstellung die Existenz eines Vielfachen $\ma$ von $\mt$. Da bei vollständiger Reduzibilität die unzerlegbaren Komponenten kein vom Null- oder Einheitsideal verschiedenes Ideal besitzen, kann in der Darstellungsklasse dieser Komponentenideale eine solche Darstellung nicht auftreten. Nimmt man den in \S~5, 1. gegebenen Zusammenhang zwischen direkter Summe der Klassen hinzu, so \emph{kommt man auf die in der Literatur übliche Definition der vollständigen Reduzibilität}.}. Es ist das eine unmittelbare Folge des vorausgesetzten endlichen Ranges in bezug auf den Körper $\mathsf{P}$.

Es sei jetzt $\mR$ als \emph{primärer Ring vorausgesetzt}; sei $\mpideal$ das zum Nullideal gehörige Primideal, $\varrho$ der Exponent; also $\mpideal^{\varrho}=(0)$; $\mpideal^{\varrho-1}\ne(0)$. Dann ergibt sich eine spezielle $\mathsf{P}$-Modulbasis \NFolio{31}{97}von $\mR$, indem man sukzessive eine Basis von $\mpideal^{\varrho-1}$ zu einer solchen von $\mpideal^{\varrho-2}$ ergänzt, allgemein eine solche von $\mpideal^{\lambda}$ zu einer Basis von $\mpideal^{\lambda-1}$, wobei $\mR$ als $\mpideal^0$ zu zählen ist. Vermöge einer solchen Basis läßt sich zeigen:

Ist $\mR$ \emph{primärer Ring, so verschwindet die in bezug auf die Hauptklasse} (\S~4, 2.) \emph{genommene Spur jedes durch das zugehörige Primideal} $\mpideal$ \emph{teilbaren Elementes}. Sei nämlich $\pi_{0,1},\ldots,\pi_{0,i_0};\ \pi_{1,1},\ldots,\pi_{1,i_1};\ \ldots;\ \pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}$ eine solche spezielle $\mathsf{P}$-Modulbasis mit $\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda}),\ \not\equiv0\;(\mpideal^{\lambda+1})$. Aus $\pi\equiv0\;(\mpideal)$ folgt $\pi\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda+1})$; also enthält die $\pi$ vermöge dieser Basis zugeordnete Matrix in der Diagonale nur Nullen; die Spur von $\pi$ verschwindet.

2. \srcspaced{Diskriminantenideale primärer Ringe mit algebraisch-abgeschlossenem Unterring $\mathsf{P}$.} Ist das Nullideal von $\mR$ \emph{Primideal} und $\mathsf{P}$ algebraisch abgeschlossen, so wird $\mR$ vom Range eins, also mit $\mathsf{P}$ identisch (\S~3, 3.); das Einheitselement $e$ kann als Modulbasis genommen werden. Damit kommt aber: $S_{(\mR)}(e^2)=S_{(\mR)}(e)=e$; das \emph{Diskriminantenideal wird gleich dem Einheitsideal}.

Es läßt sich weiter zeigen, daß das \emph{Diskriminantenideal eines eigentlich primären Rings} mit algebraisch abgeschlossenem Unterring $\mathsf{P}$ \emph{gleich dem Nullideal} wird. Legt man für $\mR$ die unter 1. gegebene spezielle Modulbasis zugrunde --- oder ergänzt man nur irgendeine Basis von $\mpideal$ zu einer Basis von $\mR$ ---, so wird $i_0$ gleich eins, da der Restklassenring $\mR\,|\,\mpideal$ ein Ring vom Rang eins wird; als $\pi_{0,1}$ kann etwa das Einheitselement $e$ genommen werden. Damit werden aber alle von $e^2$ verschiedenen Basisprodukte durch $\mpideal$ teilbar, und ihre in bezug auf die Hauptklasse genommene Spur verschwindet. Damit verschwindet aber auch die Diskriminante als mindestens zweireihige Determinante --- $\mR$ war als eigentlich primär vorausgesetzt, muß also mindestens ein von $e$ verschiedenes Basiselement besitzen ---, für die alle von $S_{(\mR)}(e^2)$ verschiedenen Elemente verschwinden.

3. \srcspaced{Satz. Der Ring $\mR$ von endlichem Rang in bezug auf einen Unterkörper $\mathsf{P}$ ist dann und nur dann vollständig reduzibel erster Art, wenn sein Diskriminantenideal das Einheitsideal in $\mathsf{P}$ ist --- m. a. W. wenn die bis auf das Quadrat einer Einheit bestimmte Diskriminante von Null verschieden ist.}

Die vollständige Reduzibilität erster Art ist nach dem Satz \S~3, 2. identisch damit, daß der Erweiterungsring $\bR=\mR[\overline{\mathsf{P}}]$ vollständig reduzibel ist, daß also dessen unzerlegbare Komponenten zu $\overline{\mathsf{P}}$ isomorphe Körper werden. Nach \S~5, 3. ist das Diskriminantenideal von $\mR$ und $\bR$ gleichzeitig Null- bzw. \NFolio{31}{98}Einheitsideal, und es wird das Diskriminantenideal von $\bR$ nach \S~5, 2. das Produkt der Diskriminantenideale der Komponenten, genommen in bezug auf diese Komponenten. Diese einzelnen Diskriminantenideale entstehen aber aus den unter 2. betrachteten --- wo die Komponenten als für sich betrachtete Ringe und nicht als Ideale von $\bR$ auftreten --- indem jeweils der zu $\overline{\mathsf{P}}$ isomorphe Körper $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$ durch $\overline{\mathsf{P}}$ selbst ersetzt wird. Daraus folgt, daß bei vollständiger Reduzibilität von $\bR$ das Diskriminantenideal von $\bR$ als Produkt von Einheitsidealen selbst das Einheitsideal wird, während, wenn $\bR$ nicht vollständig reduzibel, für mindestens eine Komponente das Diskriminantenideal gleich dem Nullideal wird, wodurch auch für das Diskriminantenideal von $\bR$ sich das Nullideal ergibt. Damit ist der Satz bewiesen.

4. \srcspaced{Darstellung von Spur, Norm und Diskriminante durch konjugierte Elemente im Fall der vollständigen Reduzibilität erster Art.} Sei nach \S~3, 3. bei vollständiger Reduzibilität erster Art $\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n$ eine Darstellung als direkte Summe von Ringen vom Rang eins --- also von zu $\Omega$ isomorphen Körpern --- und sei $\Omega$ der kleinste Erweiterungskörper, in dem eine solche Darstellung möglich. Die $n$ Komponenten von $\mR$ sind dann gegeben durch $K_i\bar\varepsilon_i$, wo jeweils $K_i$ Unterkörper von $\Omega$ und wo $\mR$ homomorph zu $K_i$; es sollen Spur, Norm und Diskriminante (inbezug auf die Hauptklasse) durch \emph{Elemente aus} $K_i$ \emph{ausgedrückt} werden.

Legt man $\bar\varepsilon_1,\ldots,\bar\varepsilon_n$ als Modulbasis zugrunde, so wird jedem Element $\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n$ die Matrix $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$ zugeordnet, wobei also $c_\lambda$ Element aus $K_\lambda$, wenn $\gamma$ Element aus $\mR$. Somit kommt: $S(\gamma)=c_1+\cdots+c_n,\ N(\gamma)=c_1\cdots c_n$, unter $S(\gamma)$ die Spur, $N(\gamma)$ die Norm in bezug auf die Hauptklasse verstanden.

Bedeutet weiter $\alpha_1,\ldots,\alpha_n$ eine aus Elementen aus $\mR$ bestehende Modulbasis von $\mR$, so ist die Diskriminante $|S(\alpha_i\alpha_k)|$ durch Elemente aus allen $K_\lambda$ auszudrücken. Sei $\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n$, also $\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n$ und $S(\alpha_i\alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)}$, so kommt
\[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_n^{(1)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2\Sic{226}.
\]

Ist insbesondere $\mR$ \emph{selbst Körper}, also Erweiterungskörper erster Art des Unterkörpers $\mathsf{P}$, so geht der Homomorphismus von $\mR$ zu $K_i$ in einen \emph{Isomorphismus} über, wobei die Elemente aus $\mathsf{P}$ sich selbst entsprechen --- denn die Komponente von $\mathsf{P}$ ist gegeben durch $\mathsf{P}\varepsilon_i\Sic{227}$. Die $K_i$ werden somit --- da sie alle in dem gemeinsamen Umfassungskörper $\Omega$ gelegen sind --- in bezug auf $\mathsf{P}$ konjugierte Körper; und zwar sind die $n$ Isomorphismen alle unter sich verschieden, wie die obige Determinantendarstellung der von Null verschiedenen Diskriminante $|S(\alpha_i\alpha_k)|$ zeigt.

\emph{\NFolio{31}{99}Ist $\mR$ Körper, so ergibt also die Darstellung als direkte Summe in $K_1,\ldots,K_n$ die $n$ konjugierten, im Galoisschen Erweiterungskörper gelegenen und zu $\mR$ isomorphen Erweiterungskörper $n$-ten Grades über $\mathsf{P}$. Die Darstellung von \protect\Example{95}Spur, \protect\Example{68}Norm und Diskriminante geht in die bekannte Darstellung durch konjugierte Elemente über.} Dabei sei nochmals darauf hingewiesen, daß $\mR$ nur als zu den $K_i$ äquivalenter und nicht im Galoisschen Erweiterungskörper $\Omega$ gelegener Körper vorausgesetzt ist\srcfn{1)}{Vergl. hierzu letzte Anmerkung zu \S~1, 2.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~7. Der Diskriminantensatz für die Ordnungen eines algebraischen Zahl-}\\
\textbf{oder Funktionenkörpers.}
\end{center}\nopagebreak[4]

1. Die in Betracht kommenden Zahl- und Funktionenkörper --- wobei es sich bei algebraischen Funktionen von mehr als einer Unbestimmten und bei ganzzahligen algebraischen Funktionen um Erweiterung des Funktionalbereichs handelt --- ordnen sich alle dem folgenden Körpertypus mit Festlegung der ganzen Elemente unter\srcfn{2)}{Idealtheorie, \S~3, 3. und 4.}:

Sei $\mH$ ein \emph{Hauptidealring ohne Nullteiler} und \emph{mit Einheitselement} (Ring der ganzen rationalen Zahlen, Polynombereich einer Unbestimmten mit Koeffizienten aus einem Körper, Funktionalbereich) und $\mathfrak{K}$ sein \emph{Quotientenkörper}; sei $\mL$ eine \emph{endliche Erweiterung erster Art} von $\mathfrak{K}$ und $\mS$ der \emph{Ring aller in bezug auf $\mH$ ganzen Größen} aus $\mL$\srcfn{3)}{Zur Definition der in bezug auf einen Ring ganzen Größen vergl. Idealtheorie, \S~1, 3.}. \emph{Jeder Unterring von $\mS$, der $\mH$ umfaßt, wird eine Ordnung genannt; $\mS$ selbst wird als Hauptordnung bezeichnet.}

Jeder $\mH$-Modul in $\mS$, insbesondere alle Ideale einer Ordnung und die Ordnung selbst, besitzen eine \emph{linear unabhängige Modulbasis} in bezug auf $\mH$\srcfn{4)}{Idealtheorie, \S~3, 1.}. Ist $\mL$ vom Grade $n$ in bezug auf $\mathfrak{K}$, so genügt es sich auf Ordnungen vom Range $n$ in bezug auf $\mH$ zu beschränken, da jede Ordnung von niedrigerem Rang durch Quotientenbildung einen Zwischenkörper von $\mathfrak{K}$ und $\mL$ von eben diesem Grad erzeugt, für den alle Voraussetzungen erhalten bleiben.

Jede \emph{Ordnung} $\mT$ ist also ein Ring, für den die \emph{allgemeineren Voraussetzungen} von \S~4 und \S~5 \emph{zutreffen}, und zwar ein Ring ohne Nullteiler; somit ist die \emph{Diskriminante} $D_\mT$ \emph{der Ordnung} bis auf das Quadrat einer Einheit aus $\mH$ als Faktor \emph{eindeutig definiert}. Diese Diskriminante ist zugleich bis auf eine Einheit aus $\mathfrak{K}$ als Faktor mit der Diskriminante des Körpers $\mL$, dieser aufgefaßt als $\mathfrak{K}$-Modul, identisch und somit \emph{von Null verschieden}, da $\mL$ als Erweiterung erster Art vorausgesetzt war (\S~6, 3.). Die Diskriminante läßt zugleich die in \S~6, 4. gegebene Darstellung durch das Determinantenquadrat konjugierter Basiselemente zu.

Die Idealtheorie in $\mT$ ist gegeben durch den Satz\srcfn{5)}{Idealtheorie, \S~7, 3.}: \emph{In $\mT$ läßt sich jedes vom Nullideal verschiedene Ideal eindeutig darstellen als Produkt von endlich vielen paarweise teilerfremden Primäridealen, deren zugehörige Primideale keinen vom Einheitsideal verschiedenen echten Teiler besitzen.}

2. \srcspaced{Übergang von der Ordnung zu den Ringen endlichen Ranges in bezug auf einen Körper.} Sei $p$ eine Primgröße aus $\mH$, also das aus $p$ in $\mH$ abgeleitete Hauptideal ein von Null- und \NFolio{31}{100}Einheitsideal verschiedenes Primideal $\mH p$ aus $\mH$; bezeichne entsprechend $\mT p$ das aus $p$ in $\mT$ abgeleitete Hauptideal\srcfn{1)}{Diese Bezeichnung der Hauptideale wird von jetzt an gewählt, um zugleich den Ring anzugeben, in dem sie betrachtet werden.}. \emph{Der Restklassenring $\mR=\mT\,|\,\mT p$ wird ein Ring vom Range $n$ in bezug auf einen zu dem Körper $\mH\,|\,\mH p$ isomorphen Unterkörper $\mathsf{P}$; es wird $\mT$ homomorph zu $\mT\,|\,\mT p$.}
Die Homomorphie $\mT\sim\mT\,|\,\mT p$ gilt allgemein für jeden Restklassenring; daß $\mR$ einen zu $\mH\,|\,\mH p$ isomorphen Unterkörper $\mathsf{P}$ enthält, folgt aus dem zweiten Isomorphiesatz\srcfn{2)}{Vergl. letzte Anmerkung zu \S~1.}; denn der Unterring $(\mH,\mT p)\,|\,\mT p$ wird isomorph zu $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$.
Schließlich wird $\mR$ auch vom Range $n$ in bezug auf $\mathsf{P}$. Denn sei etwa $\alpha_1,\ldots,\alpha_n$ eine linear unabhängige Modulbasis von $\mT$ in bezug auf $\mH$ und seien $(\alpha_1),\ldots,(\alpha_n)$ die durch die Elemente $\alpha_i$ bestimmten Restklassen nach $\mT p$. Dann entsteht jede in bezug auf $\mathsf{P}$ lineare Abhängigkeit zwischen den $(\alpha_i)$ durch den Homomorphismus aus einer Kongruenz:
$c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\;(\mT p)$, also aus einer Relation: $c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma$, wo $\gamma$ Element aus $\mT$. Aus der Darstellbarkeit von $\gamma$ durch die Basis der $\alpha_i$ und aus der Eindeutigkeit dieser Darstellung folgt aber, daß jedes $c_i$ durch $p$ teilbar wird, daß also das Element $(c_i)$ aus $\mathsf{P}$ verschwindet, womit die Linearunabhängigkeit der $(\alpha_i)$ in bezug auf $\mathsf{P}$ gezeigt ist.

\emph{Durch den Homomorphismus geht die Diskriminante $D_\mT$ von $\mT$ in die Diskriminante von $\mR$ über, die Idealzerlegung von $\mT p$ in die Zerlegung des Nullideals von $\mR$.} Denn wegen der eben bewiesenen Linearunabhängigkeit der $(\alpha_i)$ kann die Diskriminante von $\mR$ vermöge dieser Basis und als $|S((\alpha_i)(\alpha_k))|$ gebildet werden, entsteht also vermöge des Homomorphismus aus der vermöge der Basis der $\alpha_i$ gebildeten Diskriminante $|S(\alpha_i\alpha_k)|$ von $\mT$. Zur Definition der Spur ist dabei die Matrizendarstellung zugrunde gelegt und nicht die für $\mT$, nicht aber notwendig für $\mR$ gültige Darstellung durch konjugierte Elemente; die Spur und damit die Diskriminante entsteht also durch Ringverknüpfungen aus Ringelementen.

Ist $\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]$ die Darstellung von $\mT p$ in $\mT$, so geht diese durch den Homomorphismus über in $(0)=[(\mq_1),\ldots,(\mq_r)]$ in $\mR$. Dabei wird nach dem ersten Isomorphiesatz\srcfn{3)}{Vergl. Idealtheorie, \S~4, 3 und \S~6 (nach Satz II).} $\mR\,|\,(\mq_i)$ isomorph zu $\mT\,|\,\mq_i$; es sind also gleichzeitig $\mq_i$ und $(\mq_i)$ eigentliche Primärideale oder Primideale; wegen des Homomorphismus sind die $(\mq_i)$ paarweise teilerfremd.

3. \srcspaced{Diskriminantensatz.} \emph{Eine Primgröße $p$ aus $\mH$ geht dann und nur dann in der Diskriminante $D_\mT$ einer Ordnung $\mT$ auf, wenn in der Zerlegung des Hauptideals $\mT p$ in paarweise teilerfremde Primärkomponenten aus $\mT$ mindestens eine eigentliche Primärkomponente oder mindestens ein Primideal zweiter Art auftritt}\srcfn{4)}{Ein Beispiel für das Auftreten von Primidealen zweiter Art ist das folgende: Sei $\mH$ der aus allen Polynomen in $x$ mit ganzen rationalen Zahlkoeffizienten abgeleitete Funktionalbereich, $\mathfrak{K}$ der Quotientenkörper und $\mL$ der durch Adjunktion von $\sqrt{x}$ entstehende Erweiterungskörper. Betrachtet wird die Ordnung $\mT$ mit der Modulbasis $1,\sqrt{x}$ in bezug auf $\mH$ (es handelt sich, wie die Substitution $x=y^2$ zeigt, um die Hauptordnung). Die Diskriminante ergibt sich zu $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$; das Hauptideal $\mT2$ bleibt Primideal in $\mT$, aber zweiter Art. Denn die Ordnung $\mT$ ist --- wegen der Modulbasis $1,\sqrt{x}$ --- isomorph dem Restklassenring $\mH[t]\,|\,t^2-x$, wo $t$ eine neue Unbestimmte bedeutet; damit aber wird $\mT\,|\,\mT2=\mR$ isomorph zu $\mathsf{P}[t]\,|\,t^2-x$, wo $\mathsf{P}$ den Körper aller rationalen Funktionen von $x$ und der im Funktionalbereich auftretenden Unbestimmten $u$ mit Koeffizienten modulo 2 bedeutet. Da $t^2-x$ Primfunktion in $\mathsf{P}[t]$ und zwar Primfunktion zweiter Art ist, wird $\mR$ Körper und zwar Erweiterungskörper zweiter Art von $\mathsf{P}$; somit wird $\mT2$ Primideal zweiter Art; dagegen wird $\mT x=(\mT\sqrt{x})^2$ eigentlich primär.\par Daß $\mR$ durch Adjunktion \emph{eines} Elementes zu $\mathsf{P}$ erzeugt wird, trifft im allgemeinen nicht zu; man braucht nur die eine Unbestimmte $x$ durch $x$ und $y$ zu ersetzen, um in der aus $1,\sqrt{x},\sqrt{y},\sqrt{xy}$ abgeleiteten Ordnung --- die wieder die Hauptordnung wird --- das Hauptideal $\mT2$ als Primideal zweiter Art zu erkennen, für das $\mR$ erst durch Adjunktion von zwei Elementen zu $\mathsf{P}$ erzeugt wird (vergl. zu den Beispielen \emph{Ostrowski}, a. a. O.).}.

\emph{\NFolio{31}{101}Ist der Restklassenkörper $\mH\,|\,\mH p$ ein vollkommener Körper, so besitzt also jede in $D_\mT$ aufgehende Primgröße $p$ (und nur diese) mindestens eine eigentliche Primärkomponente. Ist $\mH\,|\,\mH p$ vollkommen und wird für $\mT$ die Hauptordnung $\mS$ gewählt, so geht also $p$ dann und nur dann in der Diskriminante auf, wenn es mindestens durch das Quadrat eines Primideals aus $\mS$ teilbar ist.}

Denn wegen des Entsprechens der Idealzerlegung des Hauptideals $\mT p$ in $\mT$ und des Nullideals in $\mR=\mT\,|\,\mT p$ (vgl. 2.) bedeutet das Auftreten einer eigentlichen Primärkomponente oder eines Primideals zweiter Art von $\mT p$, daß $\mR$ \emph{nicht} vollständig reduzibel erster Art ist. Das ist aber nach dem Satz \S~6, 3. dann und nur dann der Fall, wenn die Diskriminante von $\mR$ verschwindet, was wegen des Homomorphismus nach 2. die Teilbarkeit von $D_\mT$ durch $p$ aussagt.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~8. Der Diskriminantensatz für die Ordnungen von Relativkörpern.}
\end{center}\nopagebreak[4]

Legt man statt des Hauptidealrings $\mH$ schon als \emph{Ausgangsring die Hauptordnung eines Zahl- oder Funktionenkörpers zugrunde} --- allgemeiner einen \emph{Multiplikationsring}\srcfn{1)}{Die kurze Bezeichnung \,\glqq{}Multiplikationsring\grqq{} entnehme ich der Note von \emph{W. Krull}: Über Multiplikationsringe. Heidelberger Berichte, 1925, 5. Abhandlung, Nr. 3. \emph{Krull} bezeichnet allerdings die hier auftretenden Ringe ohne Nullteiler als \,\glqq{}reguläre Multiplikationsringe\grqq{}.}, d. h. einen Ring, in dem die Idealtheorie der Hauptordnung gilt --- so tritt an Stelle der Diskriminante $D_\mT$ das \emph{Diskriminantenideal} von $\mT$ in bezug auf $\mH$\srcfn{2)}{In der Literatur tritt im Fall der \,\glqq{}Relativzahlkörper\grqq{} nur das Diskriminantenideal der Hauptordnung auf, die \,\glqq{}Relativdiskriminante\grqq{}. Vergl. \emph{Hilbert}, Zahlbericht, \S~14 und \emph{Hecke}, Theorie der algebraischen Zahlen, \S~38.}; der Diskriminantensatz überträgt sich vollständig vermöge der folgenden Überlegungen.

1. Sei $\mH$ ein \emph{Multiplikationsring}, also ein Ring ohne Nullteiler und mit Einheitselement, in dem jedes von Null- und Einheitsideal verschiedene Ideal sich eindeutig als Potenzprodukt von Primidealen darstellen läßt, und wo diese Primideale keinen vom Einheitsideal verschiedenen echten Teiler besitzen\srcfn{3)}{Zur Axiomatik der Multiplikationsringe vergl. Idealtheorie, etwa Einleitung.}. Seien weiter $\mathfrak{K},\mL,\mS,\mT$ wie unter \S~7, 1. definiert; dann gilt in $\mT$ die unter \S~7, 1. angegebene Idealtheorie\srcfn{4)}{Idealtheorie, \S~3, 2. und \S~7, 3.}.

Besitzt insbesondere ein \emph{Multiplikationsring} $\mH$ nur \emph{ein} vom Null- und Einheitsideal verschiedenes \emph{Primideal}, so wird $\mH$ \emph{Hauptidealring}. \NFolio{31}{102}Denn sei $\mpideal$ dieses Primideal; sei $p\equiv0\;(\mpideal)$, $\not\equiv0\;(\mpideal^2)$. Da nach Voraussetzung jedes vom Null- und Einheitsideal verschiedene Ideal eine Potenz von $\mpideal$ wird, gilt dies insbesondere für das Hauptideal $\mH p$. Somit wird wegen $p\not\equiv0\;(\mpideal^2)$ notwendig $\mH p$ gleich $\mpideal$, und damit auch jede Potenz von $\mpideal$ Hauptideal; ebenso sind Null- und Einheitsideal Hauptideale.

2. \srcspaced{Spur und Diskriminantenideal.} Die Spur jedes Elementes $\gamma$ aus $\mT$ ist \emph{definiert als Spur von $\gamma$ aus $\mL$}, wobei $\mL$ \emph{aufgefaßt ist als} $\mathfrak{K}$\emph{-Modul}; jedes System von $n$ in bezug auf $\mathfrak{K}$ linear unabhängigen Elementen aus $\mL$ kann somit als Basis zur Erzeugung einer die Spur definierenden Matrizendarstellung gewählt werden. Ist $\alpha_1,\ldots,\alpha_n$ ein solches System, so wird --- da $\mL$ als Erweiterung erster Art vorausgesetzt --- $|S(\alpha_i\alpha_k)|$ ein von Null verschiedenes Element aus $\mathfrak{K}$, und zwar das Determinantenquadrat der konjugierten Basiselemente (\S~6, 4.). Aus der ganzen Abgeschlossenheit von $\mH$ in $\mathfrak{K}$\srcfn{1)}{Idealtheorie, \S~9, 7.} folgt daraus, daß $|S(\alpha_i\alpha_k)|$ Element aus $\mH$, sobald alle $\alpha$ zu $\mS$ gehören.

\emph{Diskriminantenideal:} Es durchlaufe $\tau_1,\ldots,\tau_n$ alle Systeme von je $n$ Elementen aus $\mT$; zu jedem System sei die Determinante $|S(\tau_i\tau_k)|$ gebildet, die also Element aus $\mH$ wird, und zwar von Null verschieden, sobald die $\tau$ linear unabhängig. Das \emph{aus der Gesamtheit dieser Determinanten in} $\mH$ \emph{abgeleitete Ideal} wird als das \emph{Diskriminantenideal der Ordnung} $\mT$ \emph{in bezug auf} $\mH$ bezeichnet; es wird also vom Nullideal verschieden.

Bedeutet ferner $\beta_1,\ldots,\beta_m$ mit $m\geqq n$ eine (stets existierende)\srcfn{2)}{Idealtheorie, \S~9. und \S~3, 1.} $\mH$-Modulbasis von $\mT$, so ergeben die endlich vielen Determinanten, die je $n$ Elementen $\beta$ entsprechen, eine Idealbasis des Diskriminantenideals. Das folgt aus der Modulhomomorphie von $\mT$ zum System der Spuren aus $\mT$ (\S~4, 3.). Denn die aus den Produkten $\tau_i\tau_k$ gebildeten Determinanten $|(\tau_i\tau_k)|$ sind linear, mit Koeffizienten aus $\mH$, darstellbar durch die endlich vielen Determinanten $|(\beta_i\beta_k)|$, die je $n$ Elementen $\beta$ entsprechen; also gilt das gleiche für die $|S(\tau_i\tau_k)|$ in bezug auf die $|S(\beta_i\beta_k)|$. Besitzt insbesondere die Ordnung eine linear unabhängige Modulbasis $\alpha_1,\ldots,\alpha_n$, so kann die Determinante $|S(\alpha_i\alpha_k)|$ als Basis des Diskriminantenideals genommen werden; die Definition deckt sich mit der in \S~7, 1.

3. \srcspaced{Übergang zum Quotientenring}\srcfn{3)}{Für die Beweise aller angeführten Sätze dieser Nummer vergl. \emph{H. Grell} (in der \hyperlink{de-p31-p83-n6}{Anmerkung~\textsuperscript{6)}, S. 83} zitierten Arbeit).}. Ist $\ma$ ein beliebiges Ideal aus $\mT$, so ist der Quotientenring $\mT_\ma$ definiert als Gesamtheit der Elemente des Quotientenkörpers $\mL$ von $\mT$, die ein zu $\ma$ primes Element aus $\mT$ im Nenner haben\srcfn{4)}{Da die Primideale aus $\mT$ keinen vom Einheitsideal verschiedenen echten Teiler besitzen, wird hier prim mit teilerfremd --- im Idealsinn --- identisch.}. Der Ring $\mT_\ma$ besitzt außer Null- und Einheitsideal keine weiteren Primideale als die Erweiterungsideale der zu $\ma$ gehörigen Primideale. Es besteht eineindeutiges Entsprechen und Isomorphismus der Restklassenringe zwischen allen --- vom Null- und \NFolio{31}{103}Einheitsideal verschiedenen --- Idealen aus $\mT_\ma$ und denjenigen Idealen aus $\mT$, deren zugehörige Primideale unter den zu $\ma$ gehörigen enthalten sind; außerdem entsprechen Null- und Einheitsideal sich eineindeutig.

Dieselben Überlegungen gelten für den Multiplikationsring $\mH$. Ist insbesondere $\mpideal$ ein Primideal, so besitzt $\mH_\mpideal$ nur \emph{ein} von Null- und Einheitsideal verschiedenes Primideal; wegen des Isomorphismus der Restklassenringe ist mit $\mH$ auch $\mH_\mpideal$ Multiplikationsring, und nach 1. wird somit $\mH_\mpideal$ \emph{Hauptidealring}; die Basis des aus $\mpideal$ abgeleiteten Primideals wird eine Primgröße $p$ aus $\mH_\mpideal$. Das Erweiterungsideal eines beliebigen Ideals $\mc$ aus $\mH$ wird erzeugt durch die zu $\mpideal$ gehörige Primärkomponente von $\mc$, wird also gleich $(p)^\varrho$ oder dem Einheitsideal, je nachdem $\mpideal$ in $\mc$ aufgeht --- und zwar zur $\varrho$-ten Potenz --- oder nicht aufgeht. Daraus folgt noch: Stimmen die Erweiterungen zweier Ideale $\mb$ und $\mc$ aus $\mH$ in \emph{allen Quotientenringen} $\mH_\mpideal$ \emph{überein}, so sind $\mb$ und $\mc$ \emph{identisch}; denn sie sind durch dieselben Primideale $\mpideal$ und zur gleichen Potenz teilbar.

4. \srcspaced{Das Diskriminantenideal beim Übergang zum Quotientenring.} Sei $\mpideal$ ein Primideal aus $\mH$ und bezeichne $\mP=\mT\mpideal$ das Erweiterungsideal in $\mT$. \emph{Der Quotientenring $\mT_\mP$ besitzt eine aus linear unabhängigen Elementen bestehende Modulbasis in bezug auf den Hauptidealring $\mH_\mpideal$}; zugleich ist $\mT_\mP$ eine endliche $\mH_\mpideal$-Ordnung in dem Erweiterungskörper $\mL$ des Quotientenkörpers $\mathfrak{K}$ von $\mH_\mpideal$\srcfn{1)}{Zum Beweis vergl. \emph{H. Grell}.}. Somit ist in $\mT_\mP$ in bezug auf $\mH_\mpideal$ der \emph{Diskriminantensatz} (\S~7, 3.) \emph{erfüllt}.

Die Diskriminante $D_{\mT_\mP}$ bildet dabei eine Basis des in $\mH_\mpideal$ genommenen Erweiterungsideals des Diskriminantenideals von $\mT$ in bezug auf $\mH$. Man nehme nämlich, was immer möglich, als $\mH_\mpideal$-Modulbasis von $\mT_\mP$ Elemente $\alpha_1,\ldots,\alpha_n$ aus $\mT$; dann gehört $|S(\alpha_i \alpha_k)|$ zum Diskriminantenideal, und nach 1.\Sic{228} wird jede Determinante $|S(\tau_i\tau_k)|$ in $\mH_\mpideal$ durch $|S(\alpha_i\alpha_k)|$ teilbar\srcfn{2)}{Hieraus ergibt sich --- wenn $\mH$ die Hauptordnung eines algebraischen Zahlkörpers --- die Übereinstimmung mit der von \emph{Hilbert} definierten Relativdiskriminante (die mit der von \emph{Hecke} definierten bekanntlich übereinstimmt). Bedeutet nämlich $\omega_1,\ldots,\omega_m$ eine $\mH$-Modulbasis der Hauptordnung des Relativkörpers --- \emph{Hilbert} wählt insbesondere eine Modulbasis in bezug auf den Ring der ganzen rationalen Zahlen --- so bilde man nach \emph{Hilbert} alle Determinanten aus je $n$ Basiselementen und ihren Konjugierten; die \,\glqq{}Relativdiskriminante\grqq{} ist das aus dem Produkt je zwei (gleicher oder verschiedener) dieser Determinanten in $\mH$ abgeleitete Ideal.\par Somit geht die Relativdiskriminante in $\mH_\mpideal$ über in das Determinantenquadrat der Basis $\alpha_1,\ldots,\alpha_n$ und ihrer konjugierten Elemente, also in $|S(\alpha_i\alpha_k)|$. Es stimmen also die Erweiterungen von Relativdiskriminante und Diskriminantenideal (der Relativhauptordnung) in allen Quotientenringen $\mH_\mpideal$ überein; die beiden Ideale werden nach 3. Schluß identisch.}.

5. \srcspaced{Allgemeiner Diskriminantensatz.} \emph{Ein Primideal $\mpideal$ aus einem Multiplikationsring $\mH$ geht dann und nur dann in dem Diskriminantenideal einer Ordnung in bezug auf $\mH$ auf, wenn in der Idealzerlegung von $\mT\mpideal$ in paarweise teilerfremde Primärkomponenten aus $\mT$ mindestens eine eigentliche Primärkomponente oder mindestens ein Primideal zweiter Art auftritt.}

Aus 3. und 4. folgt, daß ein Primideal $\mpideal$ aus $\mH$ dann und nur\Sic{229} in dem Diskriminantenideal von $\mT$ aufgeht, wenn $p$ aus $\mH_\mpideal$ in der Diskriminante $D_{\mT_\mP}$ aufgeht. Das ist aber identisch damit, daß \NFolio{31}{104}der Restklassenring $\mT_\mP\,|\,\mT_\mP p$ nicht vollständig reduzibel erster Art ist; da nach 3. dieser Restklassenring isomorph ist zu $\mT\,|\,\mT\mpideal$, ist damit der allgemeine Diskriminantensatz bewiesen.

Als Spezialisierung auf Relativdiskriminanten von Zahlkörpern kommt:
\emph{Ein Primideal $\mpideal$ der Hauptordnung eines Zahlkörpers geht dann und nur dann in der Relativdiskriminante eines Erweiterungskörpers auf, wenn $\mpideal$ in der Hauptordnung des Erweiterungskörpers durch das Quadrat eines Primideals teilbar wird.}

Göttingen, 30. März 1926.

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{13}

\PaperStart{33}{1930}{Hyperkomplexe Größen und Darstellungstheorie in arithmetischer Auffassung}\NFolio{33}{71}
\setcounter{footnote}{0}

\medskip
\emph{Atti, Bologna 1928, II (1930), S. 71--73.}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
\textsc{Emmy Noether} (Göttingen - Germania)\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
HYPERKOMPLEXE GRÖSSEN UND DARSTELLUNGSTHEORIE\\
IN ARITHMETISCHER AUFFASSUNG\footnote{Eine ausführliche Darstellung wird in der Math. Zeitschr. erscheinen, wo in einer Fortsetzung auch auf nichtkommutative Galoissche Theorie eingegangen werden wird. Vgl. auch für \guillemotleft Zerfällungskörper\guillemotright: R. \textsc{Brauer} u. E. \textsc{Noether}, Ber. Berl. Ak. 1927 und für allgemeine Struktursätze den Vortrag von G. \textsc{Köthe} in diesen Atti.}
\end{center}

Ich möchte Ihnen zeigen, wie sich die \protect\Example{8}Darstellungstheorie --- insbesondere also die Darstellung der Gruppen --- auffassen lässt als eine Theorie der Modul- und Idealklassen; und wie diese letzteren sich wieder einem verallgemeinerten Gruppenbegriff unterordnen, den Gruppen mit Operatoren\footnote{Die Gruppen mit Operatoren gehen auf W. \textsc{Krull} (Math. Zeitschr. 23) und O. \textsc{Schmidt} (Math. Zeitschr. 29) zurück. Auch die hier gebrachte Behandlung des Problems der Reduktion einer gegebenen Darstellung rührt --- in der Beschränkung auf kommutative Darstellungskörper --- von W. \textsc{Krull} her (Theorie und Anwendung der verallgemeinerten Abelschen Gruppen, Heidelberger Ber. 1926).}.

Unter der \emph{Darstellung einer Gruppe} --- in einem vorgegebenen Körper $P$ --- versteht man behanntlich\Sic{230} das Folgende: Den Elementen $a,b,....$ der Gruppe $\mathfrak{G}$ werden Matrizen $A,B,....$ mit Koeffizienten aus $P$ zugeordnet, derart dass dem Produkt $ab$ das Produkt $AB$ entspricht; das System der Matrizen wird ein homomorphes Bild der Gruppe. Mit dieser Darstellung ist zugleich eine Darstellung des \guillemotleft \protect\Example{39}Gruppenrings\guillemotright{} gegeben, der aus allen \guillemotleft Gruppenzahlen\guillemotright, d. h. allen linearen Verbindungen $a\alpha+b\beta+....+c\gamma$ besteht, wo $a,b,....,c$ alle Kombinationen von je endlich vielen Gruppenelementen, $\alpha,\beta,....,\gamma$ entsprechend von je endlich vielen Elementen aus $P$ durchlaufen (wobei die $a,b,....,c$ als linear unabhängig betrachtet werden und die Multiplikation durch Gruppenmultiplikation und Rechengesetze definiert ist). Die Darstellung des Gruppenrings wird zugleich homomorph imbezug\Sic{231} auf Addition; die Darstellung der Gruppen ordnet sich so dem allgemeinen Problem der \emph{Darstellung der Ringe} unter, wobei Homomorphie inbezug auf Addition und Multiplikation verlangt wird.

Zwei Probleme sind hier wesentlich: das erste ist das der \emph{Reduktion} einer \emph{gegebenen} Darstellung, und die Frage nach der Eindeutigkeit der dabei auftretenden irreduziblen Bestandteile; das zweite besteht in der Frage nach der \emph{Gesamtheit} der mögliche\Sic{232} Darstellungen --- etwa nur der irreduzibeln --- eines gegebenen Ringes in einem gegebenen, nicht notwendig kommutativen \protect\Example{63}Körper.

Das \emph{erste Problem} ist das weitaus einfachere, was sich schon darin zeigt, dass über den darzustellenden Ring und über den --- im allgemeinen nichtkommutativen --- Darstellungskörper keinerlei spezielle Voraussetzungen nötig sind; die Tatsache, dass es sich bei der Darstellung um Matrizen eines festen Grades handelt, ergibt alle nötigen Endlichkeitsvoraussetzungen. Das Problem lässt sich vollständig behandeln vermöge der Theorie der Gruppen mit Operatoren, auf die ich daher kurz eingehen will:

Eine \NFolio{33}{72}Gruppe $\mathfrak{H}$ heisst eine \emph{Gruppe mit Operatorenbereich}, wenn zugleich ein System von Symbolen $\varTheta,H,....$ --- die Operatoren --- gegeben ist, derart dass die Verknüpfung $\varTheta(a),H(a),....$ für jedes $a$ aus $\mathfrak{H}$ eindeutig definiert ist und ein Element aus $\mathfrak{H}$ ergibt, und dass das distributive Gesetz erfüllt ist: $\varTheta(ab)=\varTheta(a)\varTheta(b)$. Zwei Gruppen mit gleichem Operatorenbereich heisen\Sic{233} operatorisomorph, wenn sie isomorph im üblichen Sinn sind, und wenn ausserdem aus dem Entsprechen von $a$ und $\bar a$ auch dasjenige von $\varTheta(a)$ und $\varTheta(\bar a)$, $H(a)$ und $H(\bar a)....$ folgt. Werden dann als Untergruppen nur solche zugelassen, die selbst den Operatorenbereich gestatten (so dass eine Gruppe also einfach heisst, wenn sie keinen zulässigen echten Normalteiler ausser der Einheit besitzt), so bleibt der Jordan-Höldersche Satz von der \protect\Example{57}Kompositionsreihe bestehen in der Fassung: Besitzt eine Gruppe mit Operatorenbereich überhaupt eine Kompositionsreihe, so ist das System der Faktorgruppen im Sinn der Operatorisomorphie bis auf die Anordnung eindeutig bestimmt. Und unter derselben Voraussetzung gilt der Satz von der im Sinn der Operatorisomorphie eindeutigen Zerlegung in direkt \protect\Example{106}unzerlegbare Faktoren.

Der \emph{Zusammenhang mit dem Darstellungsproblem} ist dadurch gegeben, dass zu den \protect\Example{37}Gruppen mit Operatoren insbesondere Ideale und Moduln gehören, diese aufgefasst als Abelsche Gruppen gegenüber der Addition, während die Operatoren durch die Multiplikation mit den Ringelementen gegeben sind. Jede Darstellung aber wird durch einen Darstellungsmodul erzeugt, d. h. durch einen Modul inbezug auf Ring und Darstellungskörper. Genauer erzeugt jede Modulklasse, d. h. Klasse von unter sich operatorisomorphen Darstellungsmoduln, dieselbe Darstellung. Damit aber wird die Frage nach der Eindeutigkeit der Reduktion einer Darstellung durch den Kompositionsreihensatz und den Satz über das direkte Produkt beantwortet. Die Kompositionsreihe ergibt, angewandt auf den Darstellungsmodul, für jede Matrix eine Reduktion der Form:
\[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r
\end{pmatrix}
\]
wobei die den Faktorgruppen entsprechenden Diagonalmatrizen eine \guillemotleft \protect\Example{53}irreduzible\guillemotright{} Darstellung erzeugen, d. h. nicht mehr selbst eine solche Reduktion zulassen.

Da \NFolio{33}{73}aber die Klassen dieser Faktorgruppen eindeutig bestimmt sind, gilt das gleiche von den Diagonaldarstellungen (eindeutig im Sinn der Aequivalenz von Darstellungen). Analog ergibt der Satz vom direkten Produkt die Eindeutigkeit des \guillemotleft Zerfallens\guillemotright{} in \guillemotleft unzerfällbare\guillemotright{} Bestandteile:
\[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\]
wobei dann jedes $C_i$ sich noch nach dem Kompositionsreihensatz eindeutig reduzieren lässt.

Das \emph{zweite Problem} möchte ich skizzieren im Fall der Darstellung von \protect\Example{44}hyperkomplexen Systemen, allgemeiner von Ringen, die dem \guillemotleft Doppelkettensatz\guillemotright{} genügen. Das Resultat ist, dass jede irreduzible (einfache) Modulklasse Idealklasse ist, dass also die Kompositionsreihen aus (einseitigen) Idealen durch ihre Faktorgruppen schon alle irreduzibeln Darstellungen liefern. Und zwar genügen genauer die Kompositionsreihen im Restklassenring nach dem Radikal, welch letzterer ein \guillemotleft vollständig reduzibler\guillemotright{} Ring wird. Das Problem ist damit zurückgeführt auf die Strukturuntersuchung der vollständig reduzibeln Ringe; und damit erweist es sich als dem Problem entsprechend, die Darstellungen in den Automorphismenkörpern als Ausgangspunkt zu nehmen. Darunter ist das Folgende zu verstehen: Alle einfachen (Rechts) Ideale einer zweiseitig einfachen Komponente eines solchen Ringes gehören derselben Klasse an, besitzen also denselben Automorphismenring, der wegen der Einfachheit der Ideale zum Körper wird, zugleich Automorphismenring der einfachen Linksideale ist. Der einfache Ring selbst wird dem System aller Matrizen im Automorphismenkörper isomorph; und aus dieser Darstellung entspringen alle Darstellungen inbezug auf einen Unterkörper, also insbesondere inbezug auf den Koeffizientenbereich des hyperkomplexen Systems, indem man die Elemente des Automorphismenkörpers selbst durch zugeordnete Matrizen ersetzt. So wird hier der im Fall der hyperkomplexen Systeme bekannte Wedderburnsche Struktursatz durch den der allgemeinen Gruppentheorie entstammenden Begriff des Automorphismenkörpers neu gedeutet, und zugleich als Quelle der Darstellungstheorie der hyperkomplexen Systeme erkannt. Es entstehen die neuen Fragen der Galoisschen Theorie nichtkommutativer Körper, die eng mit der Frage der \guillemotleft Zerfällungskörper\guillemotright{} zusammenhängen. Zugleich ergibt sich ein Ausblick auf Struktursätze allgemeiner, nicht vollständig reduzibler Ringe vermöge der Automorphismenringe der unzerlegbaren Ideale. Die Gruppentheorie erweist sich, in ihrer Ausdehnung auf allgemeinste Gruppen mit Operatoren, auch hier wieder als ordnendes Prinzip.

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{13}

\PaperStart{35}{1929}{Über Maximalbereiche aus ganzzahligen Funktionen}\NFolio{35}{65}
\section*{Über Maximalbereiche aus ganzzahligen Funktionen.}

\begin{center}
Von Emmy Noether (Göttingen).\par
\emph{Rec. Soc. Math. Moscou 36 (1929), S. 65--72}
\end{center}

Die folgenden Untersuchungen berühren sich nahe mit dem \srcspaced{Hilbert}'schen Problem der relativ-ganzen Funktionen \hyperlink{de-p35-note-1}{\textsuperscript{1)}}; sie gehen auf eine gelegentliche Frage von E.\ \srcspaced{Hecke} zurück, der einen Spezialfall --- den er als Hilfssatz brauchte --- direkt rechnerisch erledigen konnte \hyperlink{de-p35-note-2}{\textsuperscript{2)}}.

Die Fragestellung ist die folgende: Unter einem \textit{Maximalbereich} aus ganzzahligen Funktionen in $x_1,\ldots,x_n$ --- Polynomen, Potenzreihen oder Quotienten solcher --- innerhalb eines gegebenen Bereiches $\mathfrak{Z}$ verstehe ich einen solchen, der sich durch Zufügung von ganzzahligen Nennern nicht mehr erweitern lässt, bei dem also aus der Zugehörigkeit von $a \cdot g(x)$ --- wo $g(x)$ in $\mathfrak{Z}$ --- stets die Zugehörigkeit von $g(x)$ folgt, unter $a$ eine von Null verschiedene ganze rationale Zahl verstanden. Durch jeden Integritätsbereich $\mathfrak{I}$ in $\mathfrak{Z}$ wird eindeutig ein \textit{maximaler} $\mathfrak{M}(\mathfrak{I})$ \textit{erzeugt}, der aus allen Funktionen $g(x)$ aus $\mathfrak{Z}$ besteht, für die es mindestens ein $a \neq 0$ gibt, so dass $a \cdot g(x)$ zu $\mathfrak{I}$ gehört.

Es handelt sich um die \textit{Frage, was sich über die Nenner $a$ dieses maximalen $\mathfrak{M}(\mathfrak{I})$ aussagen lässt, wenn der ursprüngliche Integritätsbereich $\mathfrak{I}$ ein endlicher war} --- d.\,h.\ aus allen ganzzahligen Polynomen endlich vieler Funktionen $f_1(x),\ldots,f_r(x)$ aus $\mathfrak{I}$ bestand. Dabei sollen für $\mathfrak{Z}$ \textit{alle} ganzzahligen Polynome oder Potenzreihen in $x_1,\ldots,x_n$ genommen werden, bezw. solche Quotienten, die keine andern als die in den $f(x)$ auftretenden Nenner und deren Potenzen enthalten.

Ich zeige --- unter der im Fall von Potenzreihen oder ihren Quotienten zusätzlichen Voraussetzung von nur \textit{algebraischen} Abhängigkeiten zwischen den $f(x)$ ---, dass \textit{die $a$ sich dann stets so wählen lassen, dass nur eine endliche Anzahl verschiedener Primzahlen in ihnen aufgehen}, diese allerdings im allgemeinen zu jeder Potenz.
Dies letztere ist unmittelbar klar: wenn $a\cdot g(x)$ zu $\mathfrak{I}$ gehört, aber $a^{\varrho-1}g(x)^{\varrho}$ für keinen Exponenten $\varrho$, so treten alle Potenzen $a^{\varrho}$ auf (z.\,B. $\mathfrak{I}=[2x]$; $x^{\varrho}=(2x)^{\varrho}/2^{\varrho}$).
Die Frage nach der Beschränktheit lässt sich nur so fassen: Lässt sich ein, im allgemeinen unendliches, \protect\Example{22}Erzeugendensystem von $\mathfrak{M}(\mathfrak{I})$ angeben, derart dass in den zugehörigen Nennern die Exponenten der Primzahlen beschränkt bleiben? Diese Frage ist --- da es sich um endlich viele Primzahlen handelt --- nach bekannten Schlüssen \hyperlink{de-p35-note-3}{\textsuperscript{3)}} identisch mit derjenigen nach der Endlichkeit von $\mathfrak{M}(\mathfrak{I})$, also mit dem \srcspaced{Hilbert}'schen Problem der relativ-ganzen Funktionen in der ganzzahligen Fassung --- eine Frage, die ich mit den angewandten Methoden nicht entscheiden kann \hyperlink{de-p35-note-4}{\textsuperscript{4)}}.

Der Nachweis dafür, dass nur \textit{endlich} viele verschiedene Primzahlen $p$ in den Nennern $a$ aufgehen, beruht darauf, dass jedem solchen $p$ mindestens eine Relation modulo $p$ zwischen den $\mathfrak{I}$ erzeugenden $f(x)$ entspricht, eine Relation, die mit ganzzahligen Koeffizienten nicht identisch in $x$ erfüllt ist. Anders ausgedrückt: Bedeutet $\mathfrak{o}$ den ganzzahligen Polynombereich in Unbestimmten $u_1,\ldots,u_r$, so wird $\mathfrak{I}$ vermöge der Zuordnung $u_i \to f_i(x)$ homomorphes Bild von $\mathfrak{o}$; dieser Homomorphismus wird durch ein \NFolio{35}{66}Primideal $\mathfrak{a}$ aus $\mathfrak{o}$ vermittelt (d.\,h. $\mathfrak{I}$ wird isomorph dem Restklassenring $\mathfrak{o}/\mathfrak{a}$). Entsprechend wird $\mathfrak{I}_p$ homomorphes Bild von $\mathfrak{o}_p$ --- der Index bedeutet den Übergang zu den Restklassen mod.\ $p$, der möglich ist mit Ausnahme der endlich vielen in den Nennern von $\mathfrak{I}$ auftretenden Primzahlen. --- Dieser Homomorphismus wird wieder durch ein Primideal $\mathfrak{c}_p$ aus $\mathfrak{o}_p$ vermittelt, das $\mathfrak{a}_p$ umfasst. Dann und nur dann tritt $p$ im Nenner von $\mathfrak{M}(\mathfrak{I})$ auf, wenn $\mathfrak{c}_p$ echtes Oberideal (echter Teiler im Idealsinn) von $\mathfrak{a}_p$ wird. Das kann nur eintreten, wenn sich entweder der Transzendenzgrad von $\mathfrak{I}_p$ gegenüber $\mathfrak{I}$ erniedrigt oder $\mathfrak{a}_p$ seine Primidealeigenschaft verliert \hyperlink{de-p35-note-5}{\textsuperscript{5)}}. Dass dies nur für \textit{endlich} viele $p$ eintritt, folgt daraus, dass auch modulo $p$ eine algebraische Abhängigkeit das Verschwinden der Funktionaldeterminante nach sich zieht (\S~1) und dass sich weiter $\mathfrak{a}$ als absolutes Primideal ergibt und damit nur modulo endlich vieler $p$ seine Primidealeigenschaft verliert \hyperlink{de-p35-note-6}{\textsuperscript{6)}}.

Es sei noch bemerkt, dass alle Überlegungen mit geringen Modifikationen erhalten bleiben, wenn an Stelle der ganzen rationalen Zahlen ganze Zahlen eines (endlichen) algebraischen Zahlkörpers und dessen Primideale treten (\S~4).

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~1.
Funktionaldeterminanten bei Koeffizientenbereichen der\\ Charakteristik p.}}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.}
Es seien $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$ rationale Funktionen oder allgemeiner formal definierte Potenzreihen oder Quotienten solcher, mit Koeffizienten aus einem Körper $\mathrm{P}$ der Charakteristik $p$. Die Ableitungen $\partial f_i/\partial x_k$ seien ebenfalls formal definiert, wobei alle üblichen Rechengesetze erhalten bleiben. Unter $\varOmega$ sei ein algebraisch abgeschlossener Erweiterungskörper von $\mathrm{P}$ verstanden.
Dann gilt ebenso wie bei Charakteristik Null:

\textit{Wenn zwischen den $f(x)$ eine algebraische Abhängigkeit mit Koeffizienten aus $\varOmega$ besteht, so wird der Rang der Funktionalmatrix $(\partial f_i/\partial x_k)$ $\begin{pmatrix}i=1,\ldots,t\\ k=1,\ldots,n\end{pmatrix}$ kleiner als $t$} \hyperlink{de-p35-note-7}{\textsuperscript{7)}}.

Im Polynombereich $\varOmega[u_1,\ldots,u_t]$ bedeute $\mathfrak{m}$ das Primideal aller derjenigen Polynome $G(u)$, für die $G(f) = 0$ identisch in $x$. Nach Voraussetzung ist $\mathfrak{m}$ vom Nullideal verschieden; sei $G(u) \neq 0$ (und folglich $\neq \mathrm{const.}$) ein Polynom \textit{niedrigsten} Grades aus $\mathfrak{m}$, woraus insbesondere folgt, dass $G(u)$ unzerlegbar ist. Dann ergibt sich wie üblich:
\[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\]
woraus folgt, dass entweder der Rang der Funktionalmatrix kleiner als $t$ ist oder aber alle $\left(\partial G/\partial u_i\right)_{f}$ verschwinden. Da aber $G(u)$ als ein Polynom niedrigsten Grades vorausgesetzt war, folgt daraus das Verschwinden aller $\partial G/\partial u_i$.
Somit kommt: $G(u)=H(u_1^p,\ldots,u_t^p)$; und da der Koeffizientenbereich $\varOmega$ als algebraisch abgeschlossener, also vollkommener Körper vorausgesetzt war, weiter: $G(u)=H(u_i^p)=(T(u))^p$; entgegen der Wahl von $G(u)$. --- Der Beweis gilt natürlich auch für Charakteristik Null, wobei der letzte Schluss fortfällt.

\textbf{2.} \srcspaced{Folgerung.}
\textit{Es seien $F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$ --- ganzzahlige Funktionen} (Polynome, Potenzreihen oder Quotienten solcher) \textit{mit einer Funktionalmatrix genau vom Rang $t$. Die Primzahl $p$ sei so gewählt, dass sie nicht in den Nennern der $F_i(x)$ und nicht in allen $t$-reihigen Determinanten der Funktionalmatrix aufgeht.
Dann bleiben $F_1(x),\ldots,F_t(x)$ auch modulo $p$ algebraisch unabhängig.}

Denn es bedeute $\mathrm{P}$ den Restklassenkörper \NFolio{35}{67}nach $p$ und $f_1(x),\ldots,f_t(x)$ die Funktionen aus $\mathrm{P}$, die aus $F_1(x),\ldots,F_t(x)$ entstehen, wenn die ganzzahligen Koeffizienten durch ihre Restklassen nach $p$ ersetzt werden. Die $f_i(x)$ sind definiert, da $p$ nicht im Nenner der $F_i(x)$ aufging; ihre Funktionalmatrix $(\partial f_i/\partial x_k)$ entsteht aus $(\partial F_i/\partial x_k)$ ebenfalls durch Ersetzen der ganzzahligen Koeffizienten durch ihre Restklassen nach $p$ --- in $(\partial F_i/\partial x_k)$ treten keine andern Nenner als in den $F_i(x)$ auf ---. Wegen der Wahl von $p$ behält $(\partial f_i/\partial x_k)$ den Rang $t$; die $f_i(x)$ sind algebraisch unabhängig in $\varOmega$ und umsomehr in $\mathrm{P}$.

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~2.
Formulierung des Satzes.}}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.}
Wie in der Einleitung bezeichne $\mathfrak{I}$ einen Integritätsbereich (Ring ohne Nullteiler) aus ganzzahligen Funktionen in $x_1,\ldots,x_n$ --- Polynomen oder Potenzreihen mit ganzen rationalen Koeffizienten oder Quotienten solcher ---. Im Fall der Potenzreihen kann es sich um formal definierte handeln oder um solche, die in einem gewissen Bereich konvergieren; benutzt wird nur, dass die auftretenden Funktionen einen Integritätsbereich bilden.

Unter $\mathfrak{Q}$ sei der Quotientenkörper von $\mathfrak{I}$ verstanden; $\mathfrak{Z}$ bedeute einen Integritätsbereich zwischen $\mathfrak{I}$ und $\mathfrak{Q}$. Wie in der Einleitung heisse $\mathfrak{M}$ \textit{maximal} in $\mathfrak{Z}$, wenn aus der Zugehörigkeit von $a \cdot g(x)$ --- $a$ eine ganze Zahl $\neq 0$, $g(x)$ in $\mathfrak{Z}$ --- stets diejenige von $g(x)$ folgt. Zu $\mathfrak{I}$ existiert eindeutig der durch $\mathfrak{I}$ in $\mathfrak{Z}$ erzeugte Maximalbereich $\mathfrak{M}(\mathfrak{I})$ als Durchschnitt aller $\mathfrak{I}$ umfassenden Maximalbereiche in $\mathfrak{Z}$ --- denn $\mathfrak{Z}$ selbst ist ein solcher, und mit beliebig vielen ist auch der Durchschnitt maximal und $\mathfrak{I}$ umfassend. $\mathfrak{M}(\mathfrak{I})$ besteht aus allen Funktionen $g(x)$ aus $\mathfrak{Z}$, für die es mindestens ein $a \neq 0$ gibt, so dass $a \cdot g(x)$ in $\mathfrak{I}$ liegt.
Denn diese $g(x)$ bilden einen $\mathfrak{I}$ umfassenden Maximalbereich $\mathfrak{N}$ in $\mathfrak{Z}$, da für $b \cdot h(x)$ in $\mathfrak{N}$ mit $b \neq 0$ und $h(x)$ in $\mathfrak{Z}$ folgt, dass $ab \cdot h(x)$ in $\mathfrak{I}$ liegt und $ab \neq 0$ ist, also $h(x)$ in $\mathfrak{N}$ liegt. Jeder $\mathfrak{I}$ umfassende Maximalbereich $\mathfrak{M}$ in $\mathfrak{Z}$ aber umfasst $\mathfrak{N}$; denn liegt $a \cdot g(x)$ in $\mathfrak{I}$, so liegt $a \cdot g(x)$ in $\mathfrak{M}$, da $\mathfrak{I}$ in $\mathfrak{M}$ liegt; also $g(x)$ in $\mathfrak{M}$.

\textbf{2.}
Sei jetzt $\mathfrak{I}$ als \textit{endlicher Integritätsbereich} mit Einheitselement vorausgesetzt, mit $f_1(x),\ldots,f_r(x)$ als Integritätsbasis; d.\,h.\ $\mathfrak{I}$ bestehe aus allen ganzzahligen Polynomen der $f_i(x)$. Weiter bestehe $\mathfrak{Z}$ aus \textit{allen ganzzahligen Polynomen oder Potenzreihen} aus $\mathfrak{Q}$, bezw.\ aus solchen Quotienten, die \textit{keine andern als die in den endlich vielen $f_i(x)$ auftretenden Nenner} enthalten; diese natürlich zu jeder Potenz.
Ferner sei \textit{angenommen}, dass in mindestens einem $f_i(x)$ --- im allgemeinen in allen --- die \textit{$x$ wirklich auftreten}, da sonst einfach $\mathfrak{I}$ und $\mathfrak{Z}$ aus allen ganzzahligen Polynomen einer gebrochenen Zahl $1/c$ bestehen und nichts zu beweisen ist.

Handelt es sich um Polynome oder rationale Funktionen, so wird also der Quotientenkörper $\mathfrak{Q}$ vom Transzendenzgrad $t$ mit $1 \leqq t \leqq r$ in bezug auf den Körper $\mathbf{K}$ der rationalen Zahlen; und wenn etwa $f_1(x),\ldots,f_t(x)$ ein irreduzibles System (Anmerkung \hyperlink{de-p35-note-5}{\textsuperscript{5)}}\,) bilden, so wird $\mathfrak{Q}$ endliche algebraische Erweiterung der rein transzendenten $\mathbf{K}(f_1(x),\ldots,f_t(x))$. Zugleich hat die \textit{Funktionalmatrix} von $f_1(x),\ldots,f_r(x)$ und ebenso die von $f_1(x),\ldots,f_t(x)$ genau den \textit{Rang $t$} \hyperlink{de-p35-note-8}{\textsuperscript{8)}}.

Damit auch im Fall von Potenzreihen oder ihren Quotienten diese Struktur von $\mathfrak{Q}$ erhalten bleibt, ist eine \textit{Zusatzvoraussetzung} zu \NFolio{35}{68}machen: Ist $t$ der Rang der Funktionalmatrix der $f_i(x)$ und etwa zugleich der Rang der Funktionalmatrix von $f_1(x),\ldots,f_t(x)$ --- sodass diese nach \S~1, 1.\ ein irreduzibles System bilden ---, so soll wieder $\mathfrak{Q}$ endliche algebraische Erweiterung der rein transzendenten $\mathbf{K}(f_1(x),\ldots,f_t(x))$ sein; d.\,h.\ $f_{t+1}(x),\ldots,f_r(x)$ sollen \textit{algebraisch} in bezug auf $\mathbf{K}(f_1(x),\ldots,f_t(x))$ sein \hyperlink{de-p35-note-9}{\textsuperscript{9)}}. Dabei wird wieder $t \geqq 1$, da --- Charakteristik Null! --- nicht alle $\partial f_i/\partial x_k$ verschwinden.

Zugleich folgt die Bedingung für jedes System von $t$ Funktionen der Integritätsbasis, deren Funktionalmatrix genau vom Rang $t$ ist; denn diese bilden ein irreduzibles System, von dem also die übrigen algebraisch abhängen.

\textbf{3.}
Es bedeute jetzt $\mathfrak{o}$ den ganzzahligen Polynombereich in Unbestimmten $u_1,\ldots,u_r$; dann wird $\mathfrak{I}$ ringhomomorphes Bild von $\mathfrak{o}$, wie die Zuordnung $u_i \to f_i(x)$ unmittelbar zeigt. Also wird $\mathfrak{I}$ ringisomorph zu $\mathfrak{o}/\mathfrak{a}$, wo $\mathfrak{a}$ Primideal, da $\mathfrak{I}$ Ring ohne Nullteiler; $\mathfrak{a}$ besteht aus allen Polynomen $G(u)$, für welche $G(f)$ identisch in $x$ verschwindet.

Wie schon in der Einleitung erwähnt, handelt es sich um den

\srcspaced{Satz}:
\textit{Unter der Zusatzvoraussetzung von 2.\ mögen $\mathfrak{o}_p$, $\mathfrak{a}_p$, $\mathfrak{I}_p$ die Bereiche bedeuten, die aus $\mathfrak{o}$, $\mathfrak{a}$, $\mathfrak{I}$ dadurch hervorgehen, dass die ganzzahligen Koeffizienten durch ihre Restklassen modulo $p$ ersetzt werden. Dann folgt auch jetzt mit Ausnahme von höchstens endlich vielen Primzahlen --- zu denen die in den Nennern der $f_i(x)$ auftretenden gehören, damit $\mathfrak{I}_p$ definiert ist --- dass der Homomorphismus von $\mathfrak{o}_p$ zu $\mathfrak{I}_p$ durch $\mathfrak{a}_p$ vermittelt wird, also $\mathfrak{I}_p$ ringisomorph zu $\mathfrak{o}_p/\mathfrak{a}_p$ und damit zu $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$ wird.}

Aus dem Satz ergibt sich die Tatsache der nur endlich vielen Primzahlen in den Nennern $a$ von $\mathfrak{M}(\mathfrak{I})$ vermöge der

\srcspaced{Folgerung}:
\textit{Ist $p$ so gewählt, dass $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}_p/\mathfrak{a}_p$ ist, so liegt, wenn $p \cdot g(x)$ in $\mathfrak{I}$ und $g(x)$ in $\mathfrak{Z}$ liegt, stets $g(x)$ in $\mathfrak{I}$.
Anders ausgedrückt: $\mathfrak{I}$ ist maximal in $\mathfrak{Z}$ in bezug auf alle von den endlich vielen Ausnahmeprimzahlen verschiedenen Primzahlen.}

Es wird $\mathfrak{o}_p/\mathfrak{a}_p$ isomorph zu $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$. Denn nach Definition ist $\mathfrak{o}_p$ gleich dem Restklassenring $\mathfrak{o}/p\mathfrak{o}$, entsprechend $\mathfrak{a}_p$ gleich $(\mathfrak{a}, p\mathfrak{o})/p\mathfrak{o}$. Also wird --- erster Isomorphiesatz --- $\mathfrak{o}_p/\mathfrak{a}_p$ und damit nach Voraussetzung auch $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$.
Das bedeutet aber:\par
Aus $H(f_i(x))\equiv0\ (p)$ in $\mathfrak{Z}$
folgt
$H(u)\equiv0\ (\mathfrak{a}, p\mathfrak{o})$ in $\mathfrak{o}$.

Das lässt sich umformen zu:\par Aus $H(f_i(x)) = pg(x)$ [$H(f_i(x))$ in $\mathfrak{I}$; $g(x)$ in $\mathfrak{Z}$] folgt $H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$, also auch $H(f_i(x)) = pF(f_i(x))$ und damit $g(x) = F(f_i(x))$; also $g(x)$ in $\mathfrak{I}$.

Endlich oftmalige Wiederholung ergibt: \textit{Ist $a$ durch keine der Ausnahmeprimzahlen teilbar, so folgt für $a \cdot g(x)$ in $\mathfrak{I}$ und $g(x)$ in $\mathfrak{Z}$ stets, dass $g(x)$ in $\mathfrak{I}$ liegt, womit die Folgerung bewiesen ist.}

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~3.
Beweis des Satzes.}}\end{center}\nopagebreak[4]

\smallskip

\textbf{1.} \srcspaced{Hilfssatz}:
\textit{Das Primideal $\mathfrak{a}$, das den Homomorphismus zwischen $\mathfrak{I}$ und $\mathfrak{o}$ vermittelt} (\S~2, 3.), \textit{ist absolutes Primideal.}

Es bedeute $\mathfrak{o}^*$ den Polynombereich in $u_1,\ldots,u_r$ mit beliebigen --- auch gebrochenen --- algebraischen Zahlen als Koeffizienten, $\mathfrak{a}^*$ das in $\mathfrak{o}^*$ durch $\mathfrak{a}$ erzeugte Ideal; es besteht also $\mathfrak{a}^*$ aus allen linearen Verbindungen $a_1 G_1(u) + \cdots + a_s G_s(u)$, wo die $a_i$ beliebige algebraische Zahlen, die $G_i(u)$ Polynome aus $\mathfrak{a}$ sind. Es ist zu \textit{beweisen}, dass $a^*\Sic{234}$ \textit{Primideal} ist.
Das wird bewiesen sein, wenn gezeigt ist, dass durch $a^*\Sic{235}$ der Homomorphismus von $\mathfrak{o}^*$ zu $\mathfrak{I}^*$ vermittelt wird --- unter $\mathfrak{I}^*$ den Integritätsbereich \NFolio{35}{69}verstanden, der aus allen Polynomen der $f_i(x)$ mit beliebigen algebraischen Zahlen als Koeffizienten besteht ---, d.\,h.\ dass $H(u)$ zu $\mathfrak{a}^*$ gehört ($H(u)$ aus $\mathfrak{o}^*$), wenn $H(f_i(x))$ verschwindet.

Es bedeute $\omega_1,\ldots,\omega_s$ eine linear-unabhängige Basis des aus den endlich vielen Koeffizienten von $H(u)$ erzeugten endlichen Zahlkörpers. Es kommt dann:
\[
a \cdot H(u) = \omega_1 H_1(u) + \cdots + \omega_s H_s(u),
\]
wo $H_1(u),\ldots,H_s(u)$ in $\mathfrak{o}$ liegen und $a \neq 0$ eine ganze rationale Zahl ist. Aus $H(f) = 0$ folgt also $\omega_1 H_1(f) + \cdots + \omega_s H_s(f) = 0$ und damit $H_1(f) = 0,\ldots, H_s(f) = 0$. Also gehören $H_1(u),\ldots,H_s(u)$ zu $\mathfrak{a}$ und mithin $H(u)$ zu $\mathfrak{a}^*$.

\textbf{2.}
Der \textit{Beweis} des Satzes lässt sich jetzt in der folgenden Fassung erbringen:

\textit{Ist $p$ so gewählt, dass}
\begin{itemize}
\item[I.] $\mathfrak{I}_p$ \textit{definiert ist},
\item[II.] $\mathfrak{a}_p$ \textit{Primideal} (\textit{und zwar absolutes}) \textit{bleibt},
\item[III.] \textit{der Transzendenzgrad von $\mathfrak{I}_p$ gegenüber dem von $\mathfrak{I}$ nicht abgenommen hat},
\end{itemize}
\textit{so wird der Homomorphismus von $\mathfrak{o}_p$ zu $\mathfrak{I}_p$ durch $\mathfrak{a}_p$ vermittelt. Diese Bedingungen sind, abgesehen von höchstens endlich vielen Ausnahmeprimzahlen, für alle Primzahlen erfüllt.}

\smallskip Dass es sich nur um \textit{endlich viele} Ausnahmeprimzahlen in bezug auf die Bedingungen I, II, III handelt, folgt aus dem Vorangehenden unmittelbar.
I ist klar: Ausnahmeprimzahlen sind nur die endlich vielen in den Nennern der $f_i(x)$ aufgehenden; II ergibt sich daraus, dass $\mathfrak{a}$ nach dem Hilfssatz absolutes Primideal ist, diese Eigenschaft also modulo aller Primzahlen mit Ausnahme von höchstens endlich vielen behält (vergl.\ Anmerkung \hyperlink{de-p35-note-6}{\textsuperscript{6)}}\,). III schliesslich ist in der Folgerung \S~1, 2.\ gezeigt, da die Funktionalmatrix von $f_1(x),\ldots,f_t(x)$ nach \S~2, 2.\ genau vom Rang $t$ ist.

Sei jetzt $p$ von diesen Ausnahmeprimzahlen verschieden gewählt. Der Homomorphismus von $\mathfrak{o}_p$ zu $\mathfrak{I}_p$ wird durch ein Ideal $\mathfrak{c}_p$ vermittelt, das Primideal ist --- da auch $\mathfrak{I}_p$ Ring ohne Nullteiler --- und dessen Transzendenzgrad durch den von $\mathfrak{I}_p$ gegeben ist, also mindestens $t$ beträgt. Denn da $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}_p/\mathfrak{c}_p$, so wird der Restklassenkörper von $\mathfrak{c}_p$ dem Quotientenkörper von $\mathfrak{I}_p$ isomorph.

Da auch $\mathfrak{a}_p$ Primideal und Vielfaches (Unterideal) von $\mathfrak{c}_p$ ist, so stimmen $\mathfrak{a}_p$ und $\mathfrak{c}_p$ dann und nur dann überein, wenn ihr Transzendenzgrad übereinstimmt \hyperlink{de-p35-note-10}{\textsuperscript{10)}}. Der Transzendenzgrad von $\mathfrak{a}_p$ als einem Vielfachen von $\mathfrak{c}_p$ ist ebenfalls mindestens gleich $t$, und zwar bilden die Klassen modulo $\mathfrak{a}_p$ von $u_1,\ldots,u_t$ ein irreduzibles System. Es ist zu zeigen, dass dieser Transzendenzgrad genau gleich $t$ wird, womit alles bewiesen sein wird.

Hier wird im Fall der Potenzreihen oder ihrer Quotienten die \textit{Zusatzvoraussetzung} über die Struktur des Quotientenkörpers $\mathfrak{Q}$ von $\mathfrak{I}$ benutzt (\S~2, 2.). Danach war das Primideal $\mathfrak{a}$ in jedem Fall vom Transzendenzgrad $t$; und zwar war die Numerierung so gewählt, dass die Klassen modulo $\mathfrak{a}$ von $u_1,\ldots,u_t$ ein irreduzibles System bildeten, von dem die Klassen von $u_{t+1},\ldots,u_r$ algebraisch abhingen. In $\mathfrak{a}$ waren also --- ganzzahlige und primitive --- Polynome
\[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t)\tag{1}
\]
enthalten, die in --- wegen Primitivität nicht verschwindende --- Polynome
\[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\]
von $\mathfrak{a}_p$ übergehen. Hier muss aber in $G^*_\lambda$ \NFolio{35}{70}jeweils $u_{t+\lambda}$ wirklich auftreten, da sonst --- entgegen der Wahl von $p$ --- eine algebraische Abhängigkeit zwischen den Klassen modulo $\mathfrak{a}_p$ von $u_1,\ldots,u_t$ statthätte. Damit ist aber $\mathfrak{a}_p$ \textit{als vom Transzendenzgrad $t$ nachgewiesen}; es ist somit mit $\mathfrak{c}_p$ identisch und \textit{vermittelt den Homomorphismus}, womit alles bewiesen ist.

\bigskip
\par\Needspace{5.8\baselineskip}\begin{center}\textsf{\textbf{\S~4.
Ausdehnung auf ganz algebraische Koeffizienten.}}\end{center}\nopagebreak[4]

\smallskip

Wie schon am Schluss der Einleitung bemerkt, bleiben alle Überlegungen mit geringen Modifikationen erhalten, wenn statt der ganzen rationalen Zahlen ganze Zahlen eines (endlichen) algebraischen Zahlkörpers $\mathbf{K}$ und statt der Primzahlen $p$ Primideale $\mathfrak{p}$ dieses Zahlkörpers zugrunde gelegt werden. Dabei bleibt \S~1 vollständig erhalten, ebenso die zur Formulierung des Satzes in \S~2 führenden Überlegungen; beim Beweis (\S~3, 2.) und bei der Folgerung in \S~2, 3.\ sind einige Zufügungen nötig.

\textbf{1.}
In \S~3, 2.\ sind als Ausnahme-Primideale noch die endlich vielen hinzuzufügen, die in den Polynomen $G_1(u),\ldots,G_{r-t}(u)$ aufgehen,\Sic{236} \S~3, 2., (1)), da diese jetzt nicht mehr als primitiv vorausgesetzt werden können. Damit ist dann das Nichtverschwinden der Polynome $G^*_1(u),\ldots,G^*_{r-t}(u)$ (\S~3, 2., (2)) gewährleistet; es stellt dies eine Verschärfung der Bedingung III dar. Die Bedingung II bleibt erhalten, da der Satz über die absolute Irreduzibilität sich nicht ändert; ebenso bleibt natürlich I erhalten.

\textbf{2.}
Die das \textit{Schlussresultat} darstellende \textit{Folgerung} aus \S~2, 3.\ ist entsprechend der dortigen Schlussfassung so zu formulieren:

\textit{Ist die ganze Zahl $\alpha$ aus $\mathbf{K}$ durch keines der endlich vielen Ausnahme-Primideale teilbar, so folgt für $\alpha \cdot g(x)$ in $\mathfrak{I}$ und $g(x)$ in $\mathfrak{Z}$ stets, dass $g(x)$ in $\mathfrak{I}$ liegt.
Sind $\lambda_1,\ldots,\lambda_s$ als ganze Zahlen aus $\mathbf{K}$ so gewählt, dass sie jeweils durch ein Ausnahme-Primideal, aber nicht durch dessen Quadrat und nicht durch die übrigen teilbar werden, so genügen als Nenner $\alpha$ die Potenzprodukte dieser $\lambda$.}

\smallskip
Sei $(\alpha) = \mathfrak{p}_1^{\varrho_1} \ldots \mathfrak{p}_g^{\varrho_g}$ die Primidealzerlegung von $\alpha$ und $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ von den Ausnahme-Primidealen \textit{verschieden}, also $\mathfrak{I}_p$ isomorph zu $\mathfrak{o}_p/\mathfrak{a}_p$ für jedes der $\mathfrak{p}_i$. Vom Ring aller ganzen Zahlen aus $\mathbf{K}$ gehe man über zu dem durch $(\alpha)$ definierten Quotientenring $\mathfrak{R}$, durch Hinzunahme aller und nur der ganzen Zahlen im Nenner, die zu $(\alpha)$ prim, also durch keines der Primideale $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ teilbar sind. In $\mathfrak{R}$ bleiben die Primideale $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ Primideale, werden aber zu Hauptidealen; alle übrigen werden gleich dem Einheitsideal; die Zerlegung von $(\alpha)$ bleibt die gleiche \hyperlink{de-p35-note-11}{\textsuperscript{11)}}. Daher bleiben beim Übergang zu $\mathfrak{R}$ als Koeffizientenbereich die Folgerung und ihr Beweis genau in der Form von \S~2, 3.\ bestehen.
Das heisst aber: Liegt $\alpha \cdot g(x)$ in $\mathfrak{I}$, so folgt $g(x) = F(f_i(x))$, wo das Polynom $F(u)$ Koeffizienten aus $\mathfrak{R}$ hat. Ist $\delta$ ein gemeinsamer Nenner dieser Koeffizienten --- also $\delta$ prim zu $\alpha$ ---, so lässt das auch die Fassung zu: Für $\alpha \cdot g(x)$ in $\mathfrak{I}$ liegt $\delta \cdot g(x)$ in $\mathfrak{I}$ mit zu $\alpha$ primem $\delta$. Also wird $(\delta, \alpha)$ gleich dem Einheitsideal, und somit ergibt sich: Für $\alpha \cdot g(x)$ in $\mathfrak{I}$ folgt, dass $g(x)$ in $\mathfrak{I}$ liegt. Damit ist die erste Behauptung der obigen Schlussfolgerung bewiesen.

Zum \NFolio{35}{71}Beweis der zweiten Behauptung sei $\mathfrak{R}^*$ der durch die endlich vielen Ausnahme-Primideale definierte Quotientenring in $\mathbf{K}$, und $\lambda_1,\ldots,\lambda_s$ seien Basiselemente dieser Primideale in $\mathfrak{R}^*$, die als ganze Zahlen angenommen werden dürfen. In $\mathfrak{R}^*$ wird $\alpha$ bis auf eine Einheit aus $\mathfrak{R}^*$ ein Potenzprodukt der $\lambda$. Durch Zurückgehen zu ganzen Zahlen ergibt sich also $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda^{\sigma_s}\Sic{237}$, wo $\gamma$ und $\beta$ durch keines der Ausnahme-Primideale teilbar sind. Für $\alpha \cdot g(x)$ in $\mathfrak{I}$ folgt also, dass $\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ und damit nach der ersten Behauptung der Folgerung auch $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ in $\mathfrak{I}$ liegt.

\begin{center}
\rule{4cm}{0.4pt}\\[0.6em]
\textsf{\textbf{Anmerkungen.}}
\end{center}

{\small

\hypertarget{de-p35-note-1}{\textsuperscript{1)}} D. \srcspaced{Hilbert}, Mathematische Probleme (Gött. Nachr. 1900, S. 253--297), Problem 14.

\hypertarget{de-p35-note-2}{\textsuperscript{2)}} E. \srcspaced{Hecke}, Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln (Math. Ann. 74 (1913), S. 465--510), \S~2. Bei \srcspaced{Hecke} wird der endliche Integritätsbereich $\mathfrak{I}$ durch drei Quotienten von Potenzreihen in zwei Variabeln erzeugt, zwischen denen eine algebraische Relation statthat.

\hypertarget{de-p35-note-3}{\textsuperscript{3)}} Vergl. \srcspaced{Hilbert} a.\,a.\,O. oder die ausführlichere Darstellung bei E. \srcspaced{Noether}, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen (Gött. Nachr. 1919, S. 138--156), \S~1, IV.

\hypertarget{de-p35-note-4}{\textsuperscript{4)}} Es ist also z.\,B. im Fall der ganzzahligen (projektiven) Invarianten eines Grundformensystems gezeigt, dass sie sich durch ein volles Invariantensystem im üblichen Sinn darstellen lassen, mit nur \emph{endlich} vielen verschiedenen Primzahlen im Nenner --- ein Resultat, das aus der üblichen Methode des $\varOmega$-Prozesses nicht folgt ---; es ist aber nichts über die ganzzahlige Endlichkeit selbst ausgesagt, die bisher nur im Fall binärer Grundformen bekannt ist. (Vergl. die unter \hyperlink{de-p35-note-3}{\textsuperscript{3)}} zitierte Note.)

\hypertarget{de-p35-note-5}{\textsuperscript{5)}} Unter dem «Transzendenzgrad» eines Systems versteht man bekanntlich die --- invariante --- Anzahl algebraisch-unabhängiger Funktionen, von denen das System algebraisch abhängt; ein aus algebraisch-unabhängigen Funktionen bestehendes System wird als irreduzibles bezeichnet. Unter dem Transzendenzgrad (der Dimension) eines Primideals wird derjenige seines Restklassenkörpers verstanden. Ein Primideal besitzt keinen echten Primteiler vom gleichen Transzendenzgrad (vergl. etwa B.\,L.\,v.\,d. \srcspaced{Waerden}, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), S. 183--208).

\hypertarget{de-p35-note-6}{\textsuperscript{6)}} E. \srcspaced{Noether}, Eliminationstheorie und allgemeine Idealtheorie, Math. Ann. 90 (1923), S. 229--261, \S~7. Der Satz folgt vermöge Eliminationstheorie \hyperlink{de-p35-note-star}{*)} aus dem einfacheren Satz, dass ein absolut irreduzibles Polynom diese Eigenschaft nur modulo endlich vieler Primzahlen verliert (A. \srcspaced{Ostrowski}, Zur arithmetischen Theorie der algebraischen Grössen, Gött. Nachr. 1919, S. 279--298, dort S. 296. Einfacherer Beweis bei E. \srcspaced{Noether}, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), S. 26--33, № 7.) Besitzt $\mathfrak{I}$ eine Integritätsbasis, die genau \emph{eine} Funktion mehr enthält, als ihr Transzendenzgrad beträgt --- wie etwa in dem von \srcspaced{Hecke} (Anm. \hyperlink{de-p35-note-2}{\textsuperscript{2)}}) betrachteten Fall --- so dass $\mathfrak{a}$ Hauptideal wird, so genügt schon die Heranziehung dieses einfacheren Satzes unter Vermeidung der Eliminationstheorie. An Stelle der Primzahlen können überall Primideale eines (endlichen) algebraischen Zahlkörpers treten. Der Satz gilt offenbar auch, wenn $\mathfrak{a}$ das Nullideal ist.

\hypertarget{de-p35-note-7}{\textsuperscript{7)}} In der ursprünglichen Fassung hatte ich den Koeffizientenbereich $\mathrm{P}$ als vollkommenen Körper vorausgesetzt; die Ausdehnung auf beliebige, auch nicht vollkommene Körper --- durch Übergang von $\mathrm{P}$ zu $\varOmega$ --- verdanke ich B.\,L.\,v.\,d. \srcspaced{Waerden}. Dass die Umkehrung bei Charakteristik $p$ auch bei vollkommenem $\mathrm{P}$ nicht gilt, zeigt das Beispiel $f=x^p$, $df/dx=0$.

\medskip
\hrule width 2.7cm
\smallskip
\hypertarget{de-p35-note-star}{*)} Und zwar, da $\mathfrak{a}$ Koeffizienten der Charakteristik Null hat, unabhängig von Hilfssatz V dieser Arbeit. Der Beweis dieses Hilfssatzes ist nämlich nicht in Ordnung (bei der angegebenen Substitution könnte alles identisch verschwinden); ein richtiger Beweis findet sich erst bei B.\,L.\,v.\,d. \srcspaced{Waerden}: Eine Verallgemeinerung des Bézoutschen Theorems, Math. Ann. 99 (1928), S. 497--541. Vergl. dort Anmerk. \textsuperscript{37)}.

Eine weitere, leicht ersichtliche Korrektur ist auf S. 257 der Arbeit nötig (Satz XIV wird in \S~7 ebenfalls nicht benutzt). Dort steht, dass alle Elemente aus $(\mathfrak{R})$ durch Spezialisierung --- zu Elementen aus $(\mathfrak{R}')$ --- der $t_{\mu,\nu}$ in $(x_i)$ entstehen; in Wirklichkeit entstehen sie durch Spezialisierung aus einer allgemeineren Linearform
$
\sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\ldots(y_n)^{\lambda_n}$,
deren Exponent aber der gleiche wie der von $(x_i)$ ist.

\leavevmode\NFolio{35}{72}\hypertarget{de-p35-note-8}{\textsuperscript{8)}} Für einen rein algebraischen Beweis dieses Funktionaldeterminantensatzes --- es handelt sich um Charakteristik Null --- vergl. B.\,L.\,v.\,d. \srcspaced{Waerden}, Algebraische Theorie der Differentiation, Nieuw Archief v. Wiskunde (2) 15 (1926), S. 111--120.

\hypertarget{de-p35-note-9}{\textsuperscript{9)}} Diese Zusatzvoraussetzung ist erfüllt, wenn es sich --- wie in dem von \srcspaced{Hecke} betrachteten Fall (Anmerkung \hyperlink{de-p35-note-2}{\textsuperscript{2)}}\,) --- um analytische Funktionen handelt und $f_1(x),\ldots,f_t(x)$ \textit{analytisch unabhängig}, $f_{t+1}(x),\ldots,f_r(x)$ aber algebraisch von diesen abhängig sind. Die Voraussetzung ist aber absichtlich formal gefasst --- Rang einer Funktionalmatrix ---, damit sie auch im Fall formal definierter Potenzreihen einen klaren Sinn hat. Damit ist erreicht, dass alle Überlegungen im rein formal-Algebraischen bleiben und Sätze über analytische Funktionen nur nötig sind, um im Spezialfall nachzuweisen, dass die Voraussetzung erfüllt ist.

\hypertarget{de-p35-note-10}{\textsuperscript{10)}} Vergl. z.\,B. B.\,L.\,v.\,d. \srcspaced{Waerden}, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), S. 183--208, \S~3.

\hypertarget{de-p35-note-11}{\textsuperscript{11)}} Vergl. z.\,B. H. \srcspaced{Grell}, Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 97 (1927), S. 524--558, \S~2, 1.
}

\SummaryStart
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup

\begin{center}
{\Large\bfseries \textcyr{О максимальных областях целочисленных функций}.}\par
\vspace{0.7em}
{\bfseries \textcyr{Эмми Нетер}} (\textcyr{Геттинген}).\par
\vspace{0.5em}
\emph{(\textcyr{Резюме}.)}
\end{center}

\textcyr{Всякое кольцо без} «\textcyr{делителей нуля}» (Integritätsbereich) $\mathfrak{I}$ \textcyr{определяет некоторую максимальную область} $\mathfrak{M}(\mathfrak{I})$ \textcyr{того же типа}, \textcyr{которая состоит из всех функций} $g(x)$, \textcyr{для которых существует по крайней мере одно} $a\ne0$ \textcyr{такое}, \textcyr{что} $a\cdot g(x)$ \textcyr{содержится в} $\mathfrak{I}$.

\textcyr{В работе исследуется вопрос о} «\textcyr{знаменателях}» $a$ \textcyr{этой максимальной области} $\mathfrak{M}(\mathfrak{I})$ \textcyr{в предположении}, \textcyr{что область} $\mathfrak{I}$ \textcyr{была конечной}. \textcyr{В работе доказывается}, \textcyr{что эти} $a$ \textcyr{могут быть всегда выбраны таким образом}, \textcyr{что в них входит} (\textcyr{во всей совокупности}) \textcyr{лишь конечное число простых чисел в качестве множителей}. \textcyr{При этом в случае}, \textcyr{если} $g(x)$ \textcyr{суть степенные ряды или частные таких рядов}, \textcyr{предполагается}, \textcyr{что функции} $f_1(x),\ldots,f_r(x)$, \textcyr{определяющие область} $\mathfrak{I}$, \textcyr{могут быть связаны между собою лишь алгебраическими соотношениями}.

\textcyr{Доказательство основывается на свед\'{е}нии проблемы к некоторым вопросам общей теории идеалов}. \textcyr{Это свед\'{е}ние осуществляется тем}, \textcyr{что появление множителя} $p$ \textcyr{в знаменателе} $a$ \textcyr{рассматривается как соотношение по модулю} $p$ \textcyr{между функциями} $f_i$.

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{Idealdifferentiation und Differente}\NFolio{36}{17}

\section*{Idealdifferentiation und Differente.}

\begin{center}
\emph{J. Ber. d. DMV 39 (1930), S. 17}
\end{center}

2. E. \srcspaced{Noether}, Göttingen: \srcspaced{Idealdifferentiation und Differente.}

Es wird gezeigt, wie die \protect\Example{9}Differente eines algebraischen Zahlkörpers sich als \emph{Differentialquotient} eines definierenden \emph{Ideals} auffassen läßt. Daß diese Definition mit der üblichen übereinstimmt, folgt aus an sich interessanten Struktursätzen, die in analogem Sinn die Verallgemeinerung der \srcspaced{Lagrange}schen Interpolationsformel bedeuten.

Eine ausführliche Darstellung soll in den Math. Ann. erscheinen.

\clearpage\endgroup
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{de}\renewcommand{\HereName}{English}\renewcommand{\OtherName}{German}
\bookmark[dest=Noether-1907-1930-bi-en-1,level=0]{English AI translations}
\setcounter{footnote}{0}\selectlanguage{english}
\ifPDFTeX
\fi
\ifPDFTeX\else
\fi

\setlength{\parindent}{1.25em}
\setlength{\parskip}{0pt}
\makeatletter
\NoetherNewcommand\footnotesize{\@setfontsize\footnotesize{9}{11}\selectfont}
\makeatother
\providecommand{\srcfn}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnote{#2}%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfnmark}[1]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotemark%
  \addtocounter{footnote}{-1}%
  \endgroup}
\providecommand{\srcfntext}[2]{%
  \begingroup
  \NoetherNewcommand{\thefootnote}{#1}%
  \footnotetext{#2}%
  \endgroup}
\NoetherNewcommand{\NoetherRosetteGlyph}{%
  \begin{tikzpicture}[x=0.1363584905660377pt,y=-0.1363584905660377pt,baseline=(current bounding box.south)]
    \path[use as bounding box] (0,0) rectangle (108,108);
    \fill[even odd rule]
    (33.5,84) -- (32.5,83) -- (30.5,83) -- (29,81.5) -- (29,76.5) -- (30.5,75) -- (31.5,75) -- (32.5,74) -- (34.5,74) -- (36,72.5) -- (36,71.5) -- (35.5,71) -- (33.5,71) -- (33,70.5) -- (33,69.5) -- (30.5,67) -- (28.5,69) -- (26.5,69) -- (24.5,71) -- (23.5,71) -- (22.5,72) -- (21.5,72) -- (20.5,73) -- (18.5,73) -- (17.5,72) -- (16.5,73) -- (16,72.5) -- (16,68.5) -- (18.5,66) -- (19.5,66) -- (20,65.5) -- (20,64.5) -- (26,58.5) -- (26,56.5) -- (24,54.5) -- (24,53.5) -- (17,46.5) -- (17,45.5) -- (16.5,45) -- (15.5,45) -- (15,44.5) -- (15,42.5) -- (15.5,42) -- (17.5,42) -- (19.5,44) -- (20.5,44) -- (21,44.5) -- (20,45.5) -- (21,46.5) -- (21,47.5) -- (22,48.5) -- (22,49.5) -- (29,56.5) -- (29,57.5) -- (27,59.5) -- (27,60.5) -- (26,61.5) -- (26,62.5) -- (24,64.5) -- (24,65.5) -- (22,67.5) -- (22.5,68) -- (24.5,68) -- (25.5,67) -- (28.5,67) -- (29.5,66) -- (31.5,66) -- (32.5,65) -- (33.5,65) -- (34.5,64) -- (36.5,64) -- (37.5,63) -- (38.5,63) -- (39.5,62) -- (41.5,62) -- (42.5,61) -- (44.5,61) -- (45.5,60) -- (46.5,60) -- (47.5,59) -- (48.5,59) -- (49,58.5) -- (49,57.5) -- (49.5,57) -- (51.5,57) -- (52,56.5) -- (50.5,55) -- (49.5,55) -- (48.5,54) -- (47.5,54) -- (46.5,53) -- (45.5,53) -- (43,50.5) -- (43,49.5) -- (42,48.5) -- (42,47.5) -- (41.5,47) -- (40.5,47) -- (39.5,48) -- (33.5,48) -- (32,46.5) -- (32,44.5) -- (34,42.5) -- (34,40.5) -- (33.5,40) -- (32.5,40) -- (31.5,39) -- (26.5,39) -- (26,38.5) -- (26,35.5) -- (27.5,34) -- (31.5,34) -- (33,35.5) -- (33,36.5) -- (34.5,38) -- (37.5,38) -- (38,37.5) -- (38,36.5) -- (41,33.5) -- (41,31.5) -- (40,30.5) -- (40,27.5) -- (39,26.5) -- (39,25.5) -- (38,24.5) -- (38,23.5) -- (37,22.5) -- (37,19.5) -- (37.5,19) -- (38.5,20) -- (39.5,20) -- (41,21.5) -- (41,24.5) -- (42,25.5) -- (42,27.5) -- (43,28.5) -- (43,30.5) -- (44,31.5) -- (44,35.5) -- (45,36.5) -- (45,37.5) -- (45.5,38) -- (46.5,38) -- (47,38.5) -- (47,40.5) -- (48,41.5) -- (48,42.5) -- (49,43.5) -- (49,44.5) -- (50,45.5) -- (50,48.5) -- (53,51.5) -- (52,52.5) -- (52,55.5) -- (53.5,57) -- (56.5,57) -- (58.5,59) -- (59.5,59) -- (60.5,60) -- (61.5,60) -- (62,60.5) -- (62,61.5) -- (63,62.5) -- (63,64.5) -- (63.5,65) -- (64.5,65) -- (65.5,64) -- (68.5,64) -- (69.5,65) -- (73.5,65) -- (74,65.5) -- (74,66.5) -- (75,67.5) -- (75,68.5) -- (75.5,69) -- (76,68.5) -- (76,66.5) -- (76.5,66) -- (78.5,68) -- (80.5,68) -- (81.5,69) -- (84.5,69) -- (85,68.5) -- (84,67.5) -- (84,65.5) -- (83.5,65) -- (82.5,65) -- (82,64.5) -- (82.5,64) -- (84.5,64) -- (86,65.5) -- (86,66.5) -- (88.5,69) -- (89.5,69) -- (90,69.5) -- (90,70.5) -- (91,71.5) -- (91,72.5) -- (93,74.5) -- (91.5,76) -- (90.5,76) -- (88.5,74) -- (87.5,74) -- (86.5,73) -- (85.5,73) -- (83.5,71) -- (82.5,71) -- (81.5,70) -- (80.5,70) -- (79.5,69) -- (77.5,69) -- (74.5,72) -- (73.5,72) -- (73,72.5) -- (73,74.5) -- (73.5,75) -- (78.5,75) -- (79.5,74) -- (80.5,74) -- (81,74.5) -- (81,78.5) -- (80,79.5) -- (80,80.5) -- (78.5,82) -- (73.5,82) -- (73,81.5) -- (73,79.5) -- (72,78.5) -- (72,77.5) -- (71.5,77) -- (70.5,77) -- (69.5,76) -- (68.5,76) -- (68,76.5) -- (68,77.5) -- (67,78.5) -- (67,79.5) -- (66.5,80) -- (65.5,80) -- (65,80.5) -- (66,81.5) -- (64.5,83) -- (63,81.5) -- (63,79.5) -- (62,78.5) -- (62,77.5) -- (61,76.5) -- (61,74.5) -- (60,73.5) -- (60,72.5) -- (59,71.5) -- (59,68.5) -- (58,67.5) -- (58,64.5) -- (56,62.5) -- (56,61.5) -- (55.5,61) -- (54.5,62) -- (53.5,62) -- (52,63.5) -- (52,64.5) -- (51,65.5) -- (51,66.5) -- (50,67.5) -- (50,68.5) -- (49,69.5) -- (49,70.5) -- (48,71.5) -- (48,75.5) -- (46,77.5) -- (46,79.5) -- (44.5,81) -- (42.5,81) -- (42,80.5) -- (44,78.5) -- (44,77.5) -- (43.5,77) -- (41.5,77) -- (39.5,75) -- (38.5,76) -- (37.5,76) -- (37,76.5) -- (37,78.5) -- (36,79.5) -- (38,81.5) -- (38,82.5) -- (37.5,83) -- (34.5,83) -- cycle
    (65.5,22) -- (63.5,22) -- (63,21.5) -- (63.5,21) -- (65.5,21) -- (66,21.5) -- cycle
    (55.5,28) -- (53.5,28) -- (53,27.5) -- (53.5,27) -- (54.5,27) -- (57.5,24) -- (59.5,24) -- (60,24.5) -- (57.5,27) -- (56.5,27) -- cycle
    (64.5,26) -- (64,25.5) -- (64.5,25) -- (65,25.5) -- cycle
    (63.5,29) -- (63,28.5) -- (63,27.5) -- (63.5,27) -- (64.5,27) -- (65,27.5) -- cycle
    (58.5,55) -- (57,53.5) -- (57,52.5) -- (56,51.5) -- (56,49.5) -- (57,48.5) -- (57,46.5) -- (60,43.5) -- (60,42.5) -- (59.5,42) -- (58.5,42) -- (58,41.5) -- (59,40.5) -- (59,39.5) -- (61.5,37) -- (62.5,37) -- (63.5,36) -- (65.5,36) -- (66.5,37) -- (68.5,37) -- (70,35.5) -- (69,34.5) -- (69,32.5) -- (68,31.5) -- (68.5,31) -- (74.5,31) -- (75,31.5) -- (75,32.5) -- (76,33.5) -- (76,35.5) -- (75,36.5) -- (75,37.5) -- (72,40.5) -- (72,41.5) -- (71,42.5) -- (72,43.5) -- (72,44.5) -- (72.5,45) -- (73.5,45) -- (74.5,46) -- (75.5,46) -- (76.5,45) -- (78.5,45) -- (79.5,44) -- (80,44.5) -- (80,47.5) -- (79.5,48) -- (77.5,48) -- (76.5,49) -- (74.5,49) -- (73.5,50) -- (71.5,50) -- (70.5,51) -- (68.5,51) -- (67.5,52) -- (65.5,52) -- (64.5,53) -- (63.5,53) -- (62.5,54) -- (59.5,54) -- cycle
    (86.5,50) -- (85.5,50) -- (85,49.5) -- (86,48.5) -- (86,46.5) -- (85.5,46) -- (82.5,46) -- (81.5,47) -- (81,46.5) -- (82,45.5) -- (82,44.5) -- (82.5,44) -- (84.5,44) -- (86.5,42) -- (88.5,42) -- (89.5,41) -- (92.5,41) -- (93,41.5) -- (93,42.5) -- (94,43.5) -- (94,44.5) -- (93.5,45) -- (92.5,45) -- (88.5,49) -- (87.5,49) -- cycle
    (44,42.5) -- (43.5,42) -- (43,42.5) -- (43.5,43) -- cycle
    (45,43.5) -- (44.5,43) -- (44,43.5) -- (44.5,44) -- cycle
    (80.5,60) -- (79.5,60) -- (79,59.5) -- (79,56.5) -- (81,54.5) -- (81,53.5) -- (82.5,52) -- (83,52.5) -- (83,53.5) -- (82,54.5) -- (82,55.5) -- (81.5,56) -- (80.5,56) -- (80,56.5) -- (80,57.5) -- (81,58.5) -- (81,59.5) -- cycle
    (55.5,54) -- (55,53.5) -- (55.5,53) -- (56,53.5) -- cycle
    (43,65.5) -- (42.5,65) -- (42,65.5) -- (42.5,66) -- cycle
    (61,67.5) -- (60.5,67) -- (60,67.5) -- (60.5,68) -- cycle
    (47,69.5) -- (47,68.5) -- (46.5,68) -- (46,68.5) -- (46,69.5) -- (46.5,70) -- cycle
    (62,68.5) -- (61.5,68) -- (61,68.5) -- (61.5,69) -- cycle
    (67.5,97) -- (65.5,97) -- (64,95.5) -- (64,94.5) -- (61.5,92) -- (60.5,92) -- (54.5,86) -- (53.5,86) -- (49.5,90) -- (48.5,90) -- (47.5,91) -- (46.5,91) -- (45.5,92) -- (45,91.5) -- (45,90.5) -- (45.5,90) -- (46.5,90) -- (48.5,88) -- (49.5,88) -- (54.5,83) -- (55.5,83) -- (60.5,88) -- (61.5,88) -- (62.5,89) -- (63.5,89) -- (64,89.5) -- (64,90.5) -- (64.5,91) -- (66.5,91) -- (67,90.5) -- (66,89.5) -- (67,88.5) -- (65,86.5) -- (65,85.5) -- (65.5,85) -- (66.5,85) -- (67,85.5) -- (67,86.5) -- (68,87.5) -- (68,90.5) -- (69,91.5) -- (69,94.5) -- (70,95.5) -- (69.5,96) -- (68.5,96) -- cycle
    (40.5,96) -- (36.5,96) -- (36,95.5) -- (37,94.5) -- (37,91.5) -- (40.5,88) -- (41.5,88) -- (42,88.5) -- (41,89.5) -- (41,92.5) -- (42,93.5) -- (42,94.5) -- cycle;
  \end{tikzpicture}%
}
\providecommand{\noethpIIrosette}{\makebox[9.44444pt][c]{\raisebox{-3.85pt}[0pt][0pt]{\NoetherRosetteGlyph}}}
\providecommand{\NoetherRosetteInline}{\makebox[17.72671698pt][c]{\raisebox{-3.85pt}[10.87671698pt][3.85pt]{\NoetherRosetteGlyph}}}
\providecommand{\srcnumdisplay}[3][3.4em]{%
  \par\smallskip\noindent
  \begin{minipage}[t]{#1}\vspace*{0pt}#2\end{minipage}%
  \begin{minipage}[t]{\dimexpr\linewidth-#1\relax}\vspace*{0pt}\centering
  \(\displaystyle #3\)
  \end{minipage}\par\smallskip}
\providecommand{\qtext}[1]{``#1''}
\providecommand{\widebar}[1]{\overline{#1}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\providecommand{\A}{\Delta}
\providecommand{\D}{\Delta}
\allowdisplaybreaks
\setlength{\emergencystretch}{3em}
\tolerance=2800
\hbadness=5000
\vbadness=10000
\vfuzz=0pt
\raggedbottom
\providecommand{\R}{\varrho}
\providecommand{\hata}{\widehat{a}}
\providecommand{\hatv}{\widehat{v}}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mcell}[1]{\ensuremath{\begin{gathered}#1\end{gathered}}}
\providecommand{\pair}[2]{(#1\,|\,#2)}
\providecommand{\eps}{\varepsilon}
\providecommand{\rhoidx}{\varrho}
\providecommand{\dd}{\mathrm d}
\providecommand{\Div}{\operatorname{Div}}
\providecommand{\G}{\mathfrak G}
\providecommand{\bd}{\bar{\delta}}
\providecommand{\p}{\partial}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frp}{\mathfrak p}
\providecommand{\fra}{\mathfrak a}
\providecommand{\frb}{\mathfrak b}
\providecommand{\frc}{\mathfrak c}
\providecommand{\frf}{\mathfrak f}
\providecommand{\frr}{\mathfrak r}
\providecommand{\frm}{\mathfrak m}
\providecommand{\frD}{\mathfrak D}
\providecommand{\calA}{\mathcal A}
\providecommand{\calB}{\mathcal B}
\providecommand{\calN}{\mathcal N}
\providecommand{\p}{\partial}
\providecommand{\dd}{\mathrm d}
\providecommand{\modu}[1]{\;\operatorname{mod} #1}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mX}{\mathfrak{X}}
\providecommand{\mY}{\mathfrak{Y}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\my}{\mathfrak{y}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mbarA}{\overline{\mathfrak{A}}}
\providecommand{\mbarB}{\overline{\mathfrak{B}}}
\providecommand{\mbar}[1]{\overline{#1}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mW}{\mathfrak{W}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\bara}{\overline{\mathfrak{a}}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mQ}{\mathfrak{Q}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mV}{\mathfrak{V}}
\providecommand{\ideal}[1]{\mathfrak{#1}}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Rmod}{\mathfrak R}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\bb}{\mathfrak b}
\providecommand{\cc}{\mathfrak c}
\providecommand{\zero}[1]{\equiv 0(#1)}
\providecommand{\Norm}{N}
\providecommand{\Amod}{\mathfrak A}
\providecommand{\Bmod}{\mathfrak B}
\providecommand{\Gmod}{\mathfrak G}
\providecommand{\Mmod}{\mathfrak M}
\providecommand{\Nmod}{\mathfrak N}
\providecommand{\Smod}{\mathfrak S}
\providecommand{\mideal}{\mathfrak m}
\providecommand{\nideal}{\mathfrak n}
\providecommand{\gideal}{\mathfrak g}
\providecommand{\hideal}{\mathfrak h}
\providecommand{\jideal}{\mathfrak j}
\providecommand{\tideal}{\mathfrak t}
\providecommand{\aideal}{\mathfrak a}
\providecommand{\bideal}{\mathfrak b}
\providecommand{\zero}[1]{\equiv 0\pmod{#1}}
\providecommand{\Norm}{N}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakm}{\mathfrak m}
\providecommand{\frakn}{\mathfrak n}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakb}{\mathfrak b}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakd}{\mathfrak d}
\providecommand{\frake}{\mathfrak e}
\providecommand{\frakg}{\mathfrak g}
\providecommand{\fraks}{\mathfrak s}
\providecommand{\frako}{\mathfrak o}
\providecommand{\frK}{\mathfrak K}
\providecommand{\barfrakm}{\overline{\mathfrak m}}
\providecommand{\frakh}{\mathfrak h}
\providecommand{\frakt}{\mathfrak t}
\providecommand{\frakR}{\mathfrak R}
\providecommand{\frakT}{\mathfrak T}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakQ}{\mathfrak Q}
\providecommand{\frakZ}{\mathfrak Z}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakF}{\mathfrak F}
\providecommand{\frakL}{\mathfrak L}
\providecommand{\frakW}{\mathfrak W}
\providecommand{\frakGg}{\mathfrak G}
\providecommand{\Endl}{\operatorname{End}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Trdeg}{\operatorname{trdeg}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frF}{\mathfrak F}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frO}{\mathfrak O}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frA}{\mathfrak A}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\bR}{\overline{\mathfrak{R}}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mP}{\mathfrak{P}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mpideal}{\mathfrak{p}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mOmega}{\mathfrak{\Omega}}
\providecommand{\bP}{\overline{P}}
\providecommand{\bq}{\overline{\mathfrak{q}}}
\providecommand{\bp}{\overline{\mathfrak{p}}}
\providecommand{\ba}{\overline{\mathfrak{a}}}
\providecommand{\bb}{\overline{\mathfrak{b}}}
\providecommand{\tr}{\operatorname{Tr}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakM}{\mathfrak M}
\providecommand{\frakN}{\mathfrak N}
\providecommand{\frako}{\mathfrak o}
\providecommand{\fraka}{\mathfrak a}
\providecommand{\frakc}{\mathfrak c}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakO}{\mathfrak O}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakD}{\mathfrak D}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakK}{\mathfrak K}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\Trdeg}{\operatorname{Trdeg}}
\providecommand{\charac}{\operatorname{char}}
\providecommand{\Om}{\Omega}
\providecommand{\Omfrakp}{\Omega_{\mathfrak p}}
\providecommand{\frakA}{\mathfrak A}
\providecommand{\frakB}{\mathfrak B}
\providecommand{\frakC}{\mathfrak C}
\providecommand{\frakG}{\mathfrak G}
\providecommand{\frakH}{\mathfrak H}
\providecommand{\frakP}{\mathfrak P}
\providecommand{\frakp}{\mathfrak p}
\providecommand{\frakq}{\mathfrak q}
\providecommand{\frakr}{\mathfrak r}
\providecommand{\frakS}{\mathfrak S}
\providecommand{\Cl}{\operatorname{Cl}}
\providecommand{\ind}{\operatorname{ind}}
\providecommand{\N}{\operatorname{N}}
\providecommand{\Mat}{\operatorname{M}}
\providecommand{\Gal}{\operatorname{Gal}}
\providecommand{\Norm}{\operatorname{N}}
\providecommand{\nr}{\operatorname{nr}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\frR}{\mathfrak R}
\providecommand{\frS}{\mathfrak S}
\providecommand{\frT}{\mathfrak T}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frA}{\mathfrak A}
\providecommand{\frB}{\mathfrak B}
\providecommand{\frX}{\mathfrak X}
\providecommand{\frY}{\mathfrak Y}
\providecommand{\frZ}{\mathfrak Z}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frH}{\mathfrak H}
\providecommand{\frL}{\mathfrak L}
\providecommand{\frU}{\mathfrak U}
\providecommand{\frD}{\mathfrak D}
\providecommand{\frC}{\mathfrak C}
\providecommand{\frP}{\mathfrak P}
\providecommand{\Gcal}{\mathfrak G}
\providecommand{\Sp}{\operatorname{Sp}}
\providecommand{\Hh}{\mathfrak H}
\providecommand{\Ii}{\mathfrak I}
\providecommand{\Jj}{\mathfrak J}
\providecommand{\Aa}{\mathfrak A}
\providecommand{\Bb}{\mathfrak B}
\providecommand{\Cc}{\mathfrak C}
\providecommand{\Oo}{\mathfrak O}
\providecommand{\oo}{\mathfrak o}
\providecommand{\pp}{\mathfrak p}
\providecommand{\PP}{\mathfrak P}
\providecommand{\LL}{\mathfrak L}
\providecommand{\RR}{\mathfrak R}
\providecommand{\ZZ}{\mathfrak Z}
\providecommand{\ee}{\mathfrak e}
\providecommand{\Gg}{\mathfrak G}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}
\providecommand{\editionentry}[2]{}\providecommand{\editionpartentry}[2]{}\providecommand{\eqzero}[1]{\equiv 0\,(#1)}
\providecommand{\rcdots}{\,\cdots\,}
\PaperStart{1}{1907}{On the construction of the system of forms of the ternary quartic form}\NFolio{1}{176}

\begin{center}
{\Large\bfseries On the construction of the system of forms of the ternary quartic form.\par}
\vspace{1.2em}
By Emmy Noether.\par
\vspace{0.8em}
(Extract from the author's dissertation.)\par
\vspace{1.2em}
Sitz. Ber. d. Physikal.-mediz. Sozietät in Erlangen 39 (1907), pp. 176--179
\end{center}

Papers by Gordan, Maisano, and Pascal\srcfn{1)}{P. Gordan, Über das volle Formensystem der ternären biquadratischen Form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$ (Math. Annalen vol. XVII, pp. 217 to 233. 1880); G. Maisano, 1. Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado (Giorn. di Battaglini XIX). 2. Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria (Rend. Circ. Mat. di Palermo I. 1887); E. Pascal, Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905).} deal with the system of forms of the ternary quartic form. Mr. Gordan constructs the complete system of forms, consisting of 54 formations, for the special automorphic form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$, starting from principles like those he gave for systems of forms in the binary case.

For the general quartic \protect\Example{24}form, Mr. Maisano has constructed the forms through order 5\srcfn{2)}{By ``order'' we mean the degree in the coefficients, and by ``degree'' the degree in the variables.} inclusive, as well as some invariants, covariants, and contravariants of higher order, following the method Mr. Gordan used for the ternary cubic form in vol. I of Math. Annalen. Mr. Pascal, using \NFolio{1}{177}Maisano's results, is chiefly concerned with the question of the decomposition of the quartic form into factors\srcfn{1)}{In his second short note, Mr. Maisano tries to prove a linear dependence among the 3 covariants of order 6 and degree 6. In contrast to this not quite complete proof, Mr. Pascal believes he has proved the linear independence of the 3 covariants of order 6, as well as that of the 3 invariants of order 9. But in the course of my calculations I found that there is in fact a linear relation among the 3 covariants and another among the 3 invariants; in Pascal's notation the explicit formulas are:
\[
0=20\Omega_1+6\Omega_2-3\Omega_3+4f\cdot C_1-12f\cdot C_2-4A\cdot\Delta,
\]

\[
0=4A^3-15A\cdot B+30C-90D+9E.
\]}.

\emph{The aim of my investigations is to construct the system of forms for the general ternary quartic form; to begin with, only the main foundations are given: a so-called ``relatively complete system''}\srcfn{2)}{For the terminology, cf. Gordan-Kerschensteiner, Vorlesungen über Invariantentheorie, vol. II, p. 227.} \emph{is constructed.}

The basic idea in constructing systems of forms for ternary forms is the same as in the binary case. Starting from a first relatively complete system---the system of forms taken over from the binary case---we pass by a definite rule to systems with successively higher moduli, until the system of a modulus---taking the modulus as the ground form---is finite and known, or until a modulus can be reduced to forms that have invariants as factors. In the first case, transvection of the relatively complete system over the system of the modulus gives the absolutely complete system, while in the second case the relatively complete and absolutely complete systems coincide. Since Mr. Hilbert has proved the finiteness of systems of forms in general, this procedure must come to an end.

In our case the modulus $(abc)$ of the first relatively complete system can be reduced to the moduli
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{and}\quad \nu=(abu)^4;
\]
from this the relatively complete system mod $\nu$ follows easily. For the sequence of moduli we now choose the forms:
\[
\nu;\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,
\]

\[
\NFolio{1}{178}\nu(s)=(ss'u)^4\ldots,
\]
and adjoin as further moduli two quadratic forms, $u_\varrho^2$ and $t_x^2$, that occur in constructing the relatively complete system mod $s$. It can then be shown that the modulus $(ss'u)^4$ that follows $s$ is reducible to the modulus $(\varrho,t)$. But since the simultaneous system of two quadratic forms is finite and known, we have reached the stopping point described above. We find 331 formations for the relatively complete system mod $(\varrho,t)$.

I will add a few details about the method used.

The basic process for generating forms, the \emph{process of convolution}, can be defined in the ternary case as follows:

If, in a symbolic product
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu,
\]
we replace pairs of factors as follows:
\[
\begin{array}{@{}c@{\quad}c@{\quad}c@{\quad}c@{\quad}c@{}}
 & s_xt_x & u_\sigma u_\tau & s_xu_\sigma\ \text{or}\ s_xu_\tau & t_xu_\tau\ \text{or}\ t_xu_\sigma\\
\text{by} & (stu) & (\sigma\tau x) & s_\sigma\ \text{or}\ s_\tau & t_\tau\ \text{or}\ t_\sigma\\
\text{convolution} & \mathrm{I} & \mathrm{II} & \mathrm{III} & \mathrm{IV},
\end{array}
\]
the resulting forms arise from the original form by convolution\srcfn{1)}{Gordan. Math. Annalen, vol. XVII, p. 219.}.

Here we can always set $s_\sigma=0;\ t_\tau=0$ as well. The following theorem then holds for the relation between the different convolutions:

\emph{Convolutions I and II are fundamental convolutions from which convolutions III and IV can be formed by composition, regardless of the order of composition. In other words: to generate all the forms that arise from a given expression by convolution, we need only apply convolutions I and II}\srcfn{2)}{The theorem has an exception when $n$ and $\mu$, or $m$ and $\nu$, vanish together; the ``form sequence'' then reduces to the diagonal.}.

By a ``form sequence'' we mean an initial form together with all the forms that arise from it by convolution within it. By the theorem, a form sequence $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ can be arranged in a rectangular scheme. By moving \begin{enumerate} \item \NFolio{1}{179}one column to the right, we get all the forms that arise by convolution I from the forms beside them, \item one row down, we get all the forms that arise by convolution II from the forms above them, and thus all the forms that arise by convolution. \end{enumerate}

Under these assumptions, and with the definition
\begin{center}
``A reducent is a reducible form sequence,''
\end{center}
the theorems on reducents can be stated in their most general form:

\begin{center}
\emph{If the initial form of a form sequence is reducible because one of its terms arose by convolution with a reducent, and if the final form of the form sequence arose from that very term by convolution, then the full form sequence is reducible.}
\end{center}

Other methods of reduction are: \begin{enumerate} \item The so-called ``double reduction'', that is, reducing a form in two ways to arrive at a relation between the higher forms, \item ``convolution with decomposable forms'', which has in part the character of reduction by reducents and in part that of ``double reduction''. \end{enumerate}

\PaperStart{2}{1908}{On the construction of the system of forms of the ternary quartic form}\NFolio{2}{23}

\providecommand{\Afield}{\mathfrak A}
\providecommand{\Bfield}{\mathfrak B}
\providecommand{\Cfield}{\mathfrak C}
\providecommand{\Sdomain}{\mathfrak S}
\providecommand{\Kfield}{\mathfrak K}
\providecommand{\Rfield}{\mathfrak R}
\providecommand{\Xreal}{\mathfrak X}
\providecommand{\Yreal}{\mathfrak Y}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries On the construction of the system of forms of the ternary quartic form\srcfn{*)}{A short extract from the Introduction and Chapter I appeared in the \emph{Sitzungsber. der phys.-med. Sozietät Erlangen 1907}, pp. 176--179.}.\par}
\vspace{0.8em}
By Miss \emph{Emmy Noether} in Erlangen.\par
\vspace{1.5em}
Journal f. d. reine u. angew. Math. 134 (1908), pp. 23--90 and two tables
\end{center}

\vspace{3em}

\begin{center}
\textbf{Introduction.}
\end{center}

Papers by Gordan, Maisano, and Pascal\srcfn{**)}{P. Gordan, über das volle Formensystem der ternären biquadratischen Form
\[
f=x_1^3x_2+x_2^3x_3+x_3^3x_1.
\]
(Math. Annalen, vol. XVII (1880), pp. 217--233.) G. Maisano, 1) \emph{Sistemi completi dei primi cinque gradi della forma ternaria biquadratica e degl' invarianti, covarianti e contravarianti di sesto grado}. (Giorn. di Battaglini XIX.) 2) \emph{Sui covarianti indipendenti di $6^\circ$ grado nei coefficienti della forma biquadratica ternaria}. (Rend. Circ. Mat. di Palermo I, 1887.) E. Pascal, \emph{Contributo alla teoria della forma ternaria biquadratica e delle sue varie decomposizioni in fattori}. (Memoria premiata dalla R. Accademia delle scienze fisiche e matematiche di Napoli. 1905.)} deal with the \protect\Example{27}system of forms of the \protect\Example{102}ternary quartic form. Mr. Gordan constructs the complete system of forms, consisting of 54 formations, for the special automorphic form \(f\equiv x_1^3x_2+x_2^3x_3+x_3^3x_1\), starting from principles like those he gave for systems of forms in the binary case.

For the general quartic form, Mr. Maisano has constructed the forms through \protect\Example{71}order 5\srcfn{***)}{By ``order'' we mean the degree in the coefficients, and by ``\protect\Example{36}degree'' the degree in the variables.} inclusive, as well as some \protect\Example{51}invariants, covariants, and \protect\Example{60}contravariants of higher order, following the method Mr. Gordan used for the ternary cubic form in vol. I of Math. Annalen. Mr. Pascal, using Maisano's results, is chiefly concerned with the question of the decomposition of the quartic form into factors\srcfn{*)}{In his second short note, Mr. Maisano tries to prove a linear dependence among the three covariants of order 6 and degree 6. In contrast to this not quite complete proof, Mr. Pascal believes he has proved the linear independence of the three covariants of order 6, as well as that of the three invariants of order 9. But there is in fact a linear relation among the three \protect\Example{61}covariants and another among the three invariants, as formulas (13) in \S~11 and (22) in the note to \S~17 of this paper show by giving the relations explicitly. According to a communication from Mr. Pascal, the discrepancy is due to a numerical error in the expression for his contravariant $p$ (called $\varrho$ here) on p. 46 of his paper.}.

\emph{The aim of the following investigations is to construct the system of forms for the general ternary quartic form; in this paper, only the main foundations are given: a so-called ``\protect\Example{88}relatively complete system''}\srcfn{**)}{For the terminology, cf. \S~3a.} \emph{is constructed.}

This paper follows Gordan's \NFolio{2}{24}paper closely; but the principles given there only in the broadest terms had first to be worked out in detail. A theorem on the relation between convolutions and the introduction of the ``form sequence'' (\S~1) let us state the reduction theorems precisely and complete them (\S~3), while setting up special series expansions recursively (\S~2) gives us the means to carry out the reductions themselves by calculation.

The basic idea in constructing systems of forms for ternary forms is the same as in the binary case. Starting from a first relatively complete system---the system of forms taken over from the binary case---we pass by a definite rule to systems with successively higher moduli, until the system of a \protect\Example{65}modulus---taking the modulus as the ground form---is finite and known, or until a modulus can be reduced to forms that have invariants as factors. In the first case, \protect\Example{104}transvection of the relatively complete system over the system of the modulus gives the \protect\Example{2}absolutely complete system, while in the second case the relatively complete and absolutely complete systems coincide. Since Mr. Hilbert has proved the finiteness of systems of forms in general, this procedure must come to an end.

In our case the modulus $(abc)$ of the first relatively complete system (\S~4) is reduced to the moduli
\[
\Delta=(abc)^2a_x^2b_x^2c_x^2\quad\text{and}\quad \nu=(abu)^4
\]
(\S~5), and then the relatively complete system mod $\nu$ is found (\S~6). These results are already given in Gordan's paper for \NFolio{2}{25}the general quartic form; our way of deriving them, however, carries over more easily to forms of higher degree.

For our sequence of moduli we now choose the forms (\S~7):
\[
\nu,\qquad \nu(\nu)=(\nu\nu_1x)^4=s_x^4,\qquad \nu(s)=(ss'u)^4,\ldots .
\]

In forming the relatively complete system mod $s$, we adjoin two quadratic forms that occur in the system, $u_\varrho^2$ and $t_x^2$, as moduli (\S\S~9 and 10), and accordingly form the relatively complete system mod $(s,\varrho,t)$; we then show (\S~17) that the modulus $(ss'u)^4$ is reducible to the moduli $\varrho$ and $t$. The next higher system thus becomes a relatively complete system mod $(\varrho,t)$. But the \protect\Example{94}simultaneous system of two quadratic forms is finite and known, and consists of 20 formations in the general case\srcfn{*)}{Cf. Clebsch-Lindemann, Vorlesungen über Geometrie. (vol. I, pp. 288 ff.). System of two cogredient forms. Gordan, Über Büschel von Kegelschnitten. (Math. Ann. vol. XIX. p. 530). System of two contragredient forms.}; so in constructing the relatively complete system mod $(\varrho,t)$ we reach the stopping point described above. The transvection of this system over the system of $(\varrho,t)$ to form the absolutely complete system is left for later.

We find 331 formations for the relatively complete system mod $(\varrho,t)$, arranged in the accompanying table by their degree in the variables $x$ and $u$.

To close, we give a list of the symbols we have introduced:
\begin{align*}
f&=a_x^4,\\
\theta&=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\\
K&=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j&=u_j^6=(a\theta u)^4u_\vartheta^2,\\
\Delta&=\Delta_x^6=a_\vartheta^2a_x^2\theta_x^4=(abc)^2a_x^2b_x^2c_x^2,\\
N&=N_x^8u_n=(a\Delta u)a_x^3\Delta_x^5,\\
\nu&=u_\nu^4=(abu)^4,\\
H&=H_x^2u_\eta^4=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\\
L&=L_x^3u_l^6=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\\
g&=g_x^6=(\nu\eta x)^4H_x^2,\\
\sigma&=u_\sigma^6=H_\nu^2u_\nu^2u_\eta^4,\\
s&=s_x^4=(\nu\nu_1x)^4,\\
Z&=Z_x^4u_\zeta^2=(ss'u)^2s_x^2s_x'^2,\\
\varrho&=u_\varrho^2=\theta_\nu^4u_\vartheta^2,\\
t&=t_x^2=a_\eta^4H_x^2,\\
i&=a_\nu^4,\\
J&=s_\nu^4.
\end{align*}

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter I. \quad General theorems on ternary forms.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~1.}\quad\emph{The process of convolution. Form sequences.}
\end{center}\nopagebreak[4]

The basic \protect\Example{23}process for generating forms is the \emph{process of convolution}, which in the ternary case can be defined as follows. Let a symbolic product be given:
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu .
\]
\NFolio{2}{26}If we replace the pairs of factors
\[
s_xt_x\qquad u_\sigma u_\tau\qquad s_xu_\sigma\ \text{or}\ s_xu_\tau
\qquad t_xu_\tau\ \text{or}\ t_xu_\sigma
\]
by
\[
(stu)\qquad (\sigma\tau x)\qquad s_\sigma\ \text{or}\ s_\tau
\qquad t_\tau\ \text{or}\ t_\sigma,
\]
respectively, in convolutions
\[
\text{I}\qquad\text{II}\qquad\text{III}\qquad\text{IV},
\]
the resulting forms have arisen from the original form by convolution\srcfn{*)}{Gordan, Math. Annalen vol. XVII p. 219.}.

We can take the expression $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ either as an actual product of two forms $S\cdot T$ or as a single form with several symbol rows:
\[
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu=\Lambda_x^{m+n}u_\lambda^{\mu+\nu}.
\]
In the first case we speak of convolution of the form $S$ with $T$, in the second of ``convolution within the form $\Lambda$''. For brevity, we will always assume in what follows (as is in fact the case for all the forms we will consider later)
\[
\tag{a}
s_\sigma^\lambda=0,\qquad t_\tau^\varkappa=0
\]
for arbitrary nonzero $\lambda$ and $\varkappa$ and in combination with any other convolutions. This says that the form $s_x^m t_y^n u_\sigma^\mu v_\tau^\nu$ is a so-called ``normal form'', that is, it vanishes under the $\Omega$ process both in the variables $x$ and $u$ and in the variables $y$ and $v$.

So condition (a) is no restriction; we can always arrange for it to hold\srcfn{*)}{Cf. Gordan, Math. Annalen vol. V p. 104.}.

We now have the following theorem on \NFolio{2}{27}the relation between the individual convolutions:

\emph{Theorem I. Convolutions I and II are fundamental convolutions from which convolutions III and IV can be formed by composition, regardless of the order of composition. In other words: to generate all the forms that arise from a given expression by convolution, we need only apply convolutions I and II.}

\textbf{Proof:} Using the identity theorem or the product theorem for matrices, as appropriate, and taking (a) into account, we get:
\[
(\widehat{st}\sigma x)=-t_\sigma,\qquad
(\widehat{\sigma\tau}su)=-s_\tau,
\]

\[
(\widehat{st}\tau x)=s_\tau,\qquad
(\widehat{\sigma\tau}tu)=t_\sigma,
\]

\[
(stu)(\sigma\tau x)=s_\tau+t_\sigma-u_x\cdot s_\tau t_\sigma .
\]
So composing convolutions I and II gives convolutions III and IV, whether we apply convolution II to convolution I, that is, to the factors $(stu)u_\sigma u_\tau$, or convolution I to convolution II, to the factors $(\sigma\tau x)s_xt_x$.

By a \emph{form sequence}\srcfn{**)}{Cf. Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie (Abh. der Gött. Ges. d. Wiss. vol. XVII): \S~17 and the end of \S~18. The ``\protect\Example{26}form sequence'' differs from the ``properly reduced equivalent system'' introduced there in its principle of arrangement by higher forms.} we mean an initial form together with all the forms that arise from it by convolution within it, and we denote the form sequence by the initial form. By a ``higher form'' we mean here any form with more convolution within it, while of the two convolutions $s_\tau$ and $t_\sigma$, which are on an equal footing, one must be designated as higher. From the rule for forming the form sequence we get:

1) Each form in the form sequence is linear in the symbols of the initial form.

2) The form sequence is uniquely determined for initial forms with two symbol rows of each contragredient kind; for initial forms with more symbol rows, it can be uniquely normalized by singling out particular convolutions among those linked by the identity theorem.

\begingroup\small By Theorem I, a form sequence $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$ ($m>n;\ \mu>\nu$) can be arranged \NFolio{2}{28}in the following rectangular scheme: \begingroup\small
\[
\begin{array}{c|c|c|c|c}
s_x^m t_x^n u_\sigma^\mu u_\tau^\nu
& (stu)
& (stu)^2
& \cdot
& \noethpIIrosette\\[0.3em]
(\sigma\tau x)
& t_\sigma,\ s_\tau
& t_\sigma(stu),\ s_\tau(stu)
& \cdot
& \\[0.3em]
(\sigma\tau x)^2
& t_\sigma(\sigma\tau x),\ s_\tau(\sigma\tau x)
& t_\sigma^2,\ t_\sigma s_\tau,\ s_\tau^2
& \cdot
& \\[0.3em]
\cdot&\cdot\qquad\cdot&\cdot\qquad\cdot\qquad\cdot&\cdot&\cdot\\[0.3em]
(\sigma\tau x)^\nu
& t_\sigma(\sigma\tau x)^{\nu-1},\ s_\tau(\sigma\tau x)^{\nu-1}
& t_\sigma^2(\sigma\tau x)^{\nu-2},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-2},\ s_\tau^2(\sigma\tau x)^{\nu-2}
& \cdot
& \cdot\\[0.3em]
\cdot
& t_\sigma(\sigma\tau x)^\nu
& t_\sigma^2(\sigma\tau x)^{\nu-1},\ t_\sigma s_\tau(\sigma\tau x)^{\nu-1}
& \cdot
& \cdot\\[0.3em]
\cdot
& \cdot\qquad\cdot
& t_\sigma^2(\sigma\tau x)^\nu
& \cdot
& \cdot
\end{array}
\]
\endgroup \begingroup\small
\[
\begin{array}{r@{\quad}c}
\noethpIIrosette\srcfnmark{*)}
&
\begin{array}{c|c|c}
(stu)^n & \cdot\qquad\cdot & \cdot\\[0.3em]
t_\sigma(stu)^{n-1},\ s_\tau(stu)^{n-1}
& s_\tau(stu)^n & \cdot\\[0.3em]
t_\sigma^2(stu)^{n-2},\ t_\sigma s_\tau(stu)^{n-2},\ s_\tau^2(stu)^{n-2}
& t_\sigma s_\tau(stu)^{n-1},\ s_\tau^2(stu)^{n-1}
& s_\tau^2(stu)^n .
\end{array}
\end{array}
\]
\endgroup \srcfntext{*)}{Here, and similarly below, the part set below and marked \noethpIIrosette is to be fitted into the place at the upper right of the scheme marked with the same sign.}
\endgroup

Here we get, by going

1) one column to the right, all the forms that arise by convolution I from the forms beside them,

2) one row down, all the forms that arise by convolution II from the forms above them,

and thus all the forms that arise by convolution.

An arbitrary form of the full form sequence, $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ or $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$, is the start of a new form sequence. It consists of all the forms that have the factor $t_\sigma^\varkappa s_\tau^\lambda$ in the rectangular scheme whose upper left corner is the form $t_\sigma^\varkappa s_\tau^\lambda(stu)^\mu$ or $t_\sigma^\varkappa s_\tau^\lambda(\sigma\tau x)^\nu$.

Further remark. Theorem I has an exception when the numbers $n$ and $\mu$ (or $m$ and $\nu$) are both zero, so that convolutions I, II, and IV no longer exist, but convolution III (or IV) does. In this case, by the form sequence we mean the diagonal of the scheme:
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\begin{array}{ccccc}
s_x^m u_\tau^\nu &&&&\\
&s_\tau&&&\\
&&s_\tau^2&&\\
&&&\ddots&\\
&&&&s_\tau^\nu
\end{array}
&\text{respectively}&
\begin{array}{ccccc}
t_x^n u_\sigma^\mu &&&&\\
&t_\sigma&&&\\
&&t_\sigma^2&&\\
&&&\ddots&\\
&&&&t_\sigma^\mu.
\end{array}
\end{array}
\]
In \NFolio{2}{29}keeping with the absence of convolutions I and II, the expansion in polars of the form sequence always reduces in this case to the initial term; the theorems on reducents, however, still hold.

\begin{center}
\textbf{\S~2.}\quad\emph{Series expansions in polars of the form sequence}\srcfn{*)}{Cf. Study, \emph{Methoden zur Theorie der ternären Formen} (Teubner 1889) II. \S~7. In distinction to the derivation there, ours gives the method for the rapid computational determination of the numerical coefficients $C_{pr\varrho}$. The Clebsch--Study expansion, upon specialization a), a'), would read
\[
(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{\,n-\lambda}(tuv)^\lambda
=\sum_{p,r,\varrho} C'_{pr\varrho}
\bigl[s_\tau^\varrho(stu)^{\mu+r-\varrho}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho},\,w^p},\quad (w=\widehat{x\widehat{uv}}),
\]
and therefore does not permit the simplification that occurs already in the course of our calculation, once one knows that all terms with the factor $u_x$ are to be omitted.}.
\end{center}

For forms in $n$ variables, two kinds of series expansions have been given explicitly\srcfn{**)}{Cf. Gordan, Über Kombinanten. \S\S~2 and 5 (Math. Ann. vol. V).}:

1) for forms with one variable row of each contragredient kind, $s_x^m u_\tau^\nu$, a series in successive powers of $u_x$ whose coefficients are ``normal forms'';

2) for forms with two cogredient variable rows, $s_x^m t_x^{n-\lambda}t_y^\lambda$, an expansion in \protect\Example{74}polars of the elementary covariants (polars of the form sequence $s_x^m t_x^n$), which in the ternary case reads:
\[
\tag{I.}
s_x^m t_x^{n-\lambda}t_y^\lambda
=\sum_{\varrho}
\frac{\binom{m}{\varrho}\binom{\lambda}{\varrho}}
{\binom{m+n-\varrho+1}{\varrho}}\cdot
\bigl[(st\widehat{xy})^\varrho s_x^{m-\varrho}t_x^{n-\varrho}\bigr]_{y^{\lambda-\varrho}}.
\]

We combine the two expansions by setting up, for forms with two variable rows of each contragredient kind,
\[
s_x^m t_x^{n-\lambda}t_y^\lambda u_\sigma^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa,
\]
expansions in powers of $u_x$ \NFolio{2}{30}whose coefficients are composite polars of the form sequence $s_x^m t_x^n u_\sigma^\mu u_\tau^\nu$, taken in the variables $x$ and $u$.

It is enough to set up the series for two symbol rows (or variable rows) of each contragredient kind, since we can reduce forms with more symbol rows (or variable rows) to this case by grouping two symbol rows (variable rows) at a time into a single new row.

To have only two symbol rows or variable rows of each kind in every form of the form sequence, we specialize:
\[
\begin{array}{ll}
\text{a) } \sigma=\widehat{st}, & \text{a') } y=\widehat{uv},\\[0.3em]
\text{b) } s=\widehat{\sigma\tau}, & \text{b') } v=\widehat{xy},
\end{array}
\]
and carry out the expansion for the specialization a), a').

By carrying over expansion I directly, we get composite polars for forms $(stu)^\mu s_x^m t_x^{n-\lambda}t_y^\lambda$, whereas for forms $(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa s_x^m t_x^{n-\lambda}t_y^\lambda$ we get terms of such polars instead. To evaluate those terms we have to introduce more and more auxiliary variables and can set them equal only at the end, which complicates the calculation unnecessarily.

So we take an indirect route: we express the composite polars of all the forms of the form sequence, that is, expressions
\[
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{y^\lambda}^{v^\varkappa},
\]
in terms of the initial terms of these polars, and invert the resulting recursive system of equations to get the desired expansion in polars.

By the transfer principle, the following expansion\srcfn{*)}{Gordan, Die Resultante binärer Formen (chap. I, \S~5). Rend. Circ. Mat. di Palermo XXII. 1906.} holds for the $\lambda$th polar of a form $s_x^m t_x^n:[s_x^m t_x^n]_{y^\lambda}$ ($\lambda\le n$) (the case $\lambda>n$ reduces to the first case by expanding $[s_y^m t_y^n]_{x^{m+n-\lambda}}$):
\[
\NFolio{2}{31}\bigl[s_x^m t_x^n\bigr]_{y^\lambda}
=\sum_r (-1)^r\,
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
(st\widehat{xy})^r s_x^{m-r}t_x^{n-\lambda}t_y^{\lambda-r},
\]
and similarly for the $\varkappa$th polar of $u_\sigma^\mu u_\tau^\nu:[u_\sigma^\mu u_\tau^\nu]^{v^\varkappa}$:
\[
\bigl[u_\sigma^\mu u_\tau^\nu\bigr]^{v^\varkappa}
=\sum_\varrho (-1)^\varrho\,
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}\,
(\sigma\tau\widehat{uv})^\varrho u_\sigma^{\mu-\varrho}u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\]

Multiplying, with specializations a) and a'), gives
\[
\begin{aligned}
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}
={}&
\sum_{r,\varrho}c_{r\varrho}\cdot
(st\widehat{x\widehat{uv}})^r(\widehat{st}\tau\widehat{uv})^\varrho
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r}(stu)^{\mu-\varrho}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}.
\end{aligned}
\]
From this, by expanding in powers of $u_x$, singling out the first term ($\sum'_{r,\varrho}$ means that the term $r=0$, $\varrho=0$ is to be omitted), and taking (a) on p. 26 into account, we get
\[
\tag{II.}
\begin{aligned}
&s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\\
&\quad =
\bigl[s_x^m t_x^n(stu)^\mu u_\tau^\nu\bigr]_{\widehat{uv}^{\lambda}}^{v^\varkappa}\\
&\qquad
-\sum_{r,\varrho}' c_{r\varrho}\cdot s_\tau^\varrho(stu)^{\mu-\varrho+r}
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^r\\
&\qquad
+u_x\cdot\sum_{\varrho}\cdot\sum_{r=1}^{\lambda} r\cdot c_{r\varrho}\Sic{1}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho+r-1}(stv)
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-r}t_x^{n-\lambda}(tuv)^{\lambda-r+\varrho}\cdot v_x^{r-1}\\
&\qquad
\vdots\\
&\qquad
-(-1)^\lambda u_x^\lambda\cdot\sum_\varrho c_{\lambda\varrho}\cdot
s_\tau^\varrho(stu)^{\mu-\varrho}(stv)^\lambda
u_\tau^{\nu-\varkappa}v_\tau^{\varkappa-\varrho}
s_x^{m-\lambda}t_x^{n-\lambda}(tuv)^\varrho
\end{aligned}
\]
with
\[
c_{r\varrho}=(-1)^{r+\varrho}\cdot
\frac{\binom{m}{r}\binom{\lambda}{r}}{\binom{m+n}{r}}\cdot
\frac{\binom{\mu}{\varrho}\binom{\varkappa}{\varrho}}{\binom{\mu+\nu}{\varrho}}
\qquad
\begin{array}{l}
\text{for }\lambda\le n,\\
\varkappa\le\nu,
\end{array}
\]
and likewise for the other combinations of the numbers
\[\lambda,n;\varkappa,\nu.\]
The expression
\[s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa\]
is thus reduced to a compound polar and, using the identity
\[
(stv)u_\tau=(stu)v_\tau-s_\tau(tuv),
\]
to a sum of expressions formed in the same way that correspond to higher forms of the form sequence.

Iterating gives the expansion:
\[
\tag{III.}
s_x^m t_x^{n-\lambda}(tuv)^\lambda(stu)^\mu u_\tau^{\nu-\varkappa}v_\tau^\varkappa
=
\sum_{p,r,\varrho}u_x^p\cdot C_{pr\varrho}\cdot
\bigl[s_\tau^\varrho(stu)^{\mu-\varrho+r}\bigr]_{\widehat{uv}^{\lambda-r+\varrho}}^{v^{\varkappa-\varrho+p}}\cdot v_x^{r-p}.
\]
\NFolio{2}{32}The numerical coefficients $C_{pr\varrho}$ can be calculated uniquely and recursively from the coefficients $c_{r\varrho}$, $c'_{r\varrho}$ of the system of equations that results from iterating (II.) (cf. the example on p. 42). Analogous expansions follow for the other specializations.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~3.}\quad\emph{Reduction theorems.}
\end{center}\nopagebreak[4]

We now want to connect the known theorems on the reduction of forms and systems of forms with Sections 1 and 2; for this we need some definitions taken over from the theory of binary forms.

a) Given a list of forms, we call a system of forms a \emph{relatively complete system} modulo that list if all formations arising by convolution of an arbitrary product of forms in the system can be expressed as polynomials in the forms of the system, up to an additive term made up of expressions arising by convolution of the forms of the system with the system of the modulus\srcfn{*)}{Gordan-Kerschensteiner, Vorlesungen über Invariantentheorie. vol. II. p. 227.}.

b) We call a form \emph{reducible} if it can be expressed in terms of forms that have invariants as factors or in terms of ``higher forms''; that is, higher forms in the full form sequence to which the form belongs, or forms that contain the symbols of the modulus to higher order.

The theorems on reducents\srcfn{**)}{Gordan, Math. Annalen vol. XVII. p. 222.} can be stated in their most general form as follows:

\textbf{Definition:} \emph{A \protect\Example{86}reducent is a \protect\Example{87}reducible form sequence.}

\textbf{Theorem II.} \emph{If the initial form of a form sequence is reducible because one of its terms arose by convolution with a reducent (has a reducent as a factor), and if the final form of the form sequence arose from that very term by convolution, then the full form sequence is reducible}\srcfn{*)}{The following example shows how Theorem II simplifies the work: for the special form $f=x_1^3x_2+x_2^3x_3+x_3^3x_1$, $a_\nu^2a_x^2u_\nu^2$ is a reducent. Theorem II then gives the reduction of the form sequence
\[
\theta_\nu(\vartheta\nu x)\theta_x^3u_\vartheta u_\nu^2
=
a_\nu^2(abu)-a_\nu b_\nu\underbrace{(abu)}_{0},
\]
since $\theta_\nu^4=a_\nu^2b_\nu^2(abu)^2$ arose from the term $a_\nu^2(abu)$ by convolution. Gordan, loc. cit. p. 231, on the other hand, reduces the forms
\[
\theta_\nu(\vartheta\nu x),\quad \theta_\nu(\vartheta\nu x)^2,\quad
\theta_\nu^2,\quad \theta_\nu^2(\vartheta\nu x),\quad
\theta_\nu^2(\vartheta\nu x)^2
\]
one at a time.}.

\textbf{Proof:} The form sequence arises from the initial term by convolution within it, and so by higher convolution with the reducent on the one hand and by convolution within the reducent on the other. In both cases, by \S~2, all the forms of the form sequence can be represented as polars (transvectants) over the form sequence of the reducent.

The inference \NFolio{2}{33}from the initial form to the full form sequence no longer holds for the other methods of reduction. These are

1) what is known as \emph{``double reduction''}.

By this we mean reducing in two ways an expression that has two independent reducents as factors. This gives relations among the higher forms to which we have reduced it.

Applying ``double reduction'' systematically must give us all the relations\srcfn{**)}{By ``double reduction'', for example, we found the reduction of the form $a_\eta^3$ (\S~10), the only form that Maisano included in the system unnecessarily; we also found the relations mentioned in the note to the introduction among the 3 covariants and among the 3 invariants.}; on the other hand, if ``double reduction'' applied to different expressions gives no new relations, we have both a criterion for the independence of the higher forms and a check on the calculation.

2) \emph{Convolution with decomposable forms.}

By ``decomposable forms'' we mean---with a slight generalization of the usual notion---forms that can be expressed in terms of products of forms of lower degree and of ``higher'' forms. Products of forms pass into products under a single convolution; so do products of \emph{nonlinear} \NFolio{2}{34}forms under twofold convolution in the specializations a') and b') (\S~2), by the product theorem:
\[
a_yb_y a_xb_x=\frac12a_y^2\cdot b_x^2+\frac12b_y^2\cdot a_x^2-\frac12(ab\widehat{yx})^2.
\]
First polars (transvectants) and certain second polars of decomposable forms are thus again decomposable forms. It follows:

A \emph{term} of a single (twofold) transvectant over a decomposable form, produced by a single (or twofold) convolution with a decomposable form, is itself a decomposable form:

a) if the next higher forms in the form sequence of the decomposable form decompose or turn out to be reducible, or if, for a single convolution, the specializations $y=\widehat{uv}$ or $v=\widehat{xy}$ occur;

b) if the other single convolutions lead to higher forms (cf. \S~12, B. $H_k$ and $H_k(k\eta x)$).

Such a term of a transvectant can also decompose:

c) if the other single convolutions lead to lower forms that decompose independently of the convolution with the decomposable form, that is, can be expressed in terms of products and the form to be reduced; in each case, however, we must first check by calculation that the numerical coefficient of the term in question does not vanish identically. This is nothing more than ``double reduction'' of the lower form (cf. \S~23, C. $H_\vartheta(\theta H u)(\theta s u)$).

Decomposable forms arise from all single convolutions with functional determinants\srcfn{*)}{Cf. Gordan, loc. cit., \S~3.}, and also from certain higher convolutions. We have
\[
(st\widehat{yx})s_y=\frac12\,t\cdot s_y^2-\frac12\,s\cdot t_y^2+\frac12(st\widehat{yx})^2
\]
and
\[
(st\widehat{yx})s_y^2=\frac13\,t\cdot s_y^3-\frac13\,s\cdot t_y^3+s_y(st\widehat{yx})^2-\frac13(st\widehat{yx})^3.
\]
Analogous formulas hold for the dual forms
\[
(\sigma\tau\widehat{vu})v_\sigma
\quad\text{and}\quad
(\sigma\tau\widehat{vu})v_\sigma^2.
\]

The theorems of this section give the following rule for \NFolio{2}{35}constructing all the irreducible forms that arise by convolution of $S$ with $T$:

Starting with the lowest convolutions, proceed along any route fixed in advance (for example, row by row or symmetrically about the diagonal) in forming the form sequence $ST$ until you reach a form that has a reducent as a factor. Omit the form sequence defined by this form once the final form meets the condition in Theorem II. After discarding all reducible form sequences, use double reduction to remove all the remaining reducible forms and all the decomposable ones. Places in the full form sequence that are covered twice by independently reducible form sequences lead to the reduction of higher forms (cf. \S~11, D).

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter II.\quad Relatively complete fundamental systems.}

\textbf{\S~4.}\quad\emph{First relatively complete system.}
\end{center}\nopagebreak[4]

In what follows we restrict ourselves to the quartic form, except in the first theorem. But with a suitable choice of moduli, the results of \S\S~5 and 6 carry over easily to forms of higher degree, just as they hold for the cubic form\srcfn{*)}{For the cubic form the corresponding formulas, derived in the same way, are:
\[
(abc)a_x^2b_y^2c_z^2=\frac13(sxy)(sxz)(syz)+\frac23\Delta_x\Delta_y\Delta_z\cdot(xyz),\qquad (\mathrm{IV}.)
\]

\[
\begin{gathered}
s=(abc)(abu)(acu)(bcu),\qquad \Delta=(abc)^2a_xb_xc_x,\\
t=\Delta_\vartheta(\Delta\theta u)^2u_\vartheta=\theta_s^2u_su_\vartheta^2,
\qquad T=a_t^3,
\end{gathered}
\]

\[
\left.
\begin{aligned}
(a\theta u)^2&=\frac13 u_xs,\\
a_\vartheta&=\frac13u_x\cdot\Delta,
& a_\vartheta(a\theta u)&=0,
& a_\vartheta(a\theta u)^2&=s,\\
a_\vartheta^2&=\Delta,
& a_\vartheta^2(a\theta u)&=0.
\end{aligned}
\right\}\tag{1.}
\]

\[
a_s^2a_xu_s=\frac13 a_s^3u_x=\frac13 S\cdot u_x. \tag{2.}
\]

\[
\left.
\begin{aligned}
(a\A u)^2&=a_s-\frac{S}{6}u_x^2,\\
(a\A u)^3&=0.
\end{aligned}
\right\} \tag{3.}
\]

\[
\left.
\begin{aligned}
\theta(s)=(ss_1x)^2&=2a_t+\frac13 S\cdot\theta-\frac13 Tu_x^2,\\
\theta(t)=(tt_1x)^2&=-\frac13 S\cdot a_t+\frac23 T\cdot a_s+\frac1{18}S^2\cdot\theta-\frac1{18}u_x^2\cdot S\cdot T.
\end{aligned}
\right\}. \tag{4.}
\]
Sequence of moduli: $(abc)$; $\Delta$; $s$; $t$ (the system of the modulus $t$ consists of the single form $t$).}.

We get a first relatively complete system for forms of arbitrary degree by the well-known theorem:

\noindent\leavevmode \NFolio{2}{36}\textbf{Theorem III.} \emph{The forms taken over from the binary case, that is, those forms that arise from the forms of the system of the corresponding binary form by bordering according to Clebsch's transfer principle, make up a relatively complete system mod $(abc)$.}

\noindent\textbf{Proof:} A binary relation saying that the forms $Q'_1,\ldots Q'_n$ make up a complete system of a binary ground form,
\[
Q'-F(Q')=0=\sum_\lambda\bigl\{(ab)c_x+(bc)a_x+(ca)b_x\bigr\}\varphi_\lambda,\srcfnmark{*)}
\]
\srcfntext{*)}{Gordan--Kerschensteiner, loc. cit. p. 134.} corresponds by bordering to the ternary relation:
\[
Q-F(Q_i)=\sum_\lambda  u_x\cdot(abc)\varphi_\lambda  .
\]
But this is the defining equation for a relatively complete system mod $(abc)$. For the quartic form the system of transferred forms consists of the following forms:
\[
\begin{gathered}
f=a_x^4,\qquad
\theta=\theta_x^4u_\vartheta^2=(abu)^2a_x^2b_x^2,\qquad
K=K_x^6u_k^3=(a\theta u)u_\vartheta^2a_x^3\theta_x^3,\\
j=u_j^6=(a\theta u)^4u_\vartheta^2,\qquad
\nu=u_\nu^4=(abu)^4,
\end{gathered}
\]
the first four of which make up a relatively complete system mod $((abc),\nu)$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~5.}\quad\emph{Reduction of the modulus $(abc)$ to the moduli $\A$ and $\nu$.}
\end{center}\nopagebreak[4]

In keeping with the definition (\S~3, a), the modulus $(abc)$, given by a bracket factor alone, must be reduced to forms of the system. In other words, the form sequence $(abc)$ must be uniquely normalized (cf. \S~1).

It will turn out that the forms
\[
\A=(abc)^2a_x^2b_x^2c_x^2,\qquad \nu=(abu)^4
\]
suffice as moduli, that is, that the forms
\[
\begin{gathered}
\A=(abc)^2a_x^2b_x^2c_x^2,\qquad
a_\nu=(abc)(bcu)^3a_x^3,\\
a_\nu^2=(abc)^2(bcu)^2a_x^2,\qquad
i=a_\nu^4=(abc)^4
\end{gathered}
\]
\NFolio{2}{37}define the form sequence $(abc)$. In the form sequence $a_\nu$ the form $a_\nu^3$ is absent by the identity
\[
a_\nu^3=(abc)^3a_x(bcu)=\frac13 u_x\cdot(abc)^4=\frac13 i\cdot u_x.
\]

To reduce a modulus to a higher one, by definition we must reduce the most general convolutions with the modulus, or all the relevant special ones, to convolutions with the higher modulus.

The most general convolutions arise from the expressions
\[
(abc)a_x^3b_y^3c_z^3,\qquad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
\]
(taken over from the cubic forms) and
\[
(abc)a_xb_yc_za_x^2b_x^2c_x^2
\]
(taken over from the quadratic forms), and from polarizing these expressions.

To calculate these expressions in terms of the polars of $\Delta$ and of the form sequence $a_\nu$, or in terms of their initial terms, we take the indirect route, as in \S~2. We expand the terms of the polars
\[
(abc)^2a_x^2b_y^2c_z^2,\qquad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
=(abc)(bc\widehat{xy})(bc\widehat{yz})(bc\widehat{zx})a_xa_ya_z\quad\text{etc.}
\]
as linear aggregates of expressions with the symbolic factor $(abc)$ and invert the system of equations to get the desired relations, as well as a relation between the polars taken in different combinations \NFolio{2}{38}of the variables. For the evaluation we use the identity theorem and the product theorem for determinants.

For $(abc)a_x^3b_y^3c_z^3\Sic{3}$ the system of equations is: \begingroup\small
\[
\begin{aligned}
1)\quad
\sum_3 a_\nu(\nu yz)^3a_x^3
&=6(abc)a_x^3b_y^3c_z^3
-6\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\srcfnmark{*)},\\[0.4em]
2)\quad
3(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
-\frac12\sum_3 a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
&=2\sum_3(abc)a_x^3b_y^2b_zc_z^2c_y\\
&\quad-4\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
3)\quad
a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z
&=2\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x,\\[0.4em]
4)\quad
\sum_3 a_\nu(\nu yz)^3a_x^3
-\frac32\sum_3 a_\nu^2(\nu yz)^2a_x^2\cdot(xyz)
+\frac12 i\cdot(xyz)^3\Sic{4}
&=6\sum_3(abc)a_xa_ya_zb_y^2b_xc_z^2c_x.
\end{aligned}
\]
\endgroup \srcfntext{*)}{$\sum_3$ denotes the sum of the three terms obtained by cyclically permuting the variables in the initial term. The equations also hold for each term of the sum individually.}

From this we get the following for $(abc)a_x^3b_y^3c_z^3$, and by a similar calculation for $(abc)a_x^2b_y^2c_z^2a_xb_xc_x$, $(abc)a_xb_yc_za_x^2b_x^2c_x^2$:
\[
\begin{aligned}
(abc)a_x^3b_y^3c_z^3
&=\frac32(abc)^2a_x^2b_y^2c_z^2\cdot(xyz)
+\frac32 a_\nu(\nu xy)(\nu yz)(\nu zx)a_xa_ya_z\\
&\quad-\frac1{12}i\cdot(xyz)^3,\\[0.4em]
(\mathrm{IV}.)\quad
(abc)a_x^2b_y^2c_z^2a_xb_xc_x
&=\frac23(abc)^2a_x^2b_yb_xc_zc_x\cdot(xyz)\\
&\quad+\frac13a_\nu(\nu xy)(\nu yz)(\nu zx)a_x^3
-\frac16 a_\nu^2(\nu xy)(\nu zx)a_x^2\cdot(xyz),\\[0.4em]
(abc)a_xb_yc_za_x^2b_x^2c_x^2
&=\frac16(abc)^2a_x^2b_x^2c_x^2\cdot(xyz).
\end{aligned}
\]

We have thus obtained a relatively complete system mod $(\Delta,\nu)$, consisting of the four forms $f,\theta,K,j$.

It follows that all transvectants of $f$ over $\theta$ not taken over from the binary case, as well as the transvectant $(a\theta u)^2$, which in the binary case is reducible to $(ab)^4$, can be expressed in terms of the symbols $\Delta$ and $\nu$.

We get the reduction formulas on which \NFolio{2}{39}what follows rests by specializing expansion IV, or, more briefly, by direct calculation (interchanging the symbols). For $a_\vartheta(a\theta u)^2$, $a_\vartheta^2(a\theta u)^2$, $(a\theta u)^2$ we start from the following:
\[
\begin{aligned}
a_\vartheta(a\theta u)^2
&=(abc)(bcu)(abu)^2-\frac13(abc)(bcu)\{(bcu)a_x-u_x\cdot(abc)\}^2,\\
a_\vartheta^2(a\theta u)^2
&=(abc)^2(abu)^2-\frac13(abc)^2\{(bcu)a_x-u_x\cdot(abc)\}^2;
\end{aligned}
\]
for $(a\theta u)^2$\srcfn{*)}{Gordan--Kerschensteiner, loc. cit., p. 92.}:
\[
\begin{aligned}
(abu)a_y^3b_x^3&=\frac32u_\vartheta(\vartheta yx)\theta_y^2+\frac14(\nu yx)^3,\\
(abu)(acu)^3b_x^3&=\frac32u_\vartheta(\vartheta\widehat{au}x)(\theta au)^2+\frac14(\nu\widehat{au}x)^3:
\end{aligned}
\]
\begingroup\small
\[
\begin{array}{r@{\quad}|l@{\qquad}c|}
& \underline{(a\theta u)^2}=\frac16\nu\cdot f-\frac23u_x\cdot a_\nu+\frac23u_x^2\cdot a_\nu^2-\frac{i}{18}u_x^4
& \bigstar\\[0.55em]
\underline{a_\vartheta}=\frac13u_x\cdot\Delta
& \underline{a_\vartheta(a\theta u)}=0
& \\[0.55em]
& \underline{a_\vartheta^2}=\Delta
&
\end{array}
\]
\vspace{-0.5em}
\[
\begin{array}{r@{\quad}c@{\quad}|l@{\qquad}|l}
(1.) & \bigstar
& \underline{(a\theta u)^3}=0
& \underline{(a\theta u)^4}=j\\[0.55em]
&
& \underline{a_\vartheta(a\theta u)^2}=-\frac56a_\nu+\frac76u_x\cdot a_\nu^2-\frac{i}{9}u_x^3
& \underline{a_\vartheta(a\theta u)^3}=0\\[0.55em]
&
& \underline{a_\vartheta^2(a\theta u)}=0
& \underline{a_\vartheta^2(a\theta u)^2}=\frac23a_\nu^2-\frac{i}{9}u_x^2.
\end{array}
\]
\endgroup

We add the formula that also comes from reducing the modulus $(abc)$:
\[
a_\nu^3a_xu_\nu=\frac13 i\cdot u_x. \tag{2.}
\]

\emph{From formulas (1.) and (2.) and the formulas formed in the same way for the ground form $\nu$, all later reduction formulas follow by polarization}, except for the relations for decomposable forms. From formulas (1.) we see:

The form sequence leads as follows:
\[
\begin{array}{rcl}
a_\vartheta(a\theta u)^2 &\text{to}& \text{symbols }\nu\text{ alone},\\[0.2em]
a_\vartheta &\text{to}& \text{symbols }\A\text{ and }\nu,\\[0.2em]
(a\theta u)^2 &\text{to}& \text{symbols }j,\A\text{ and }\nu,\\[0.2em]
(a\theta u)^2\text{ under convolution I} &\text{to}& \text{symbols }j\text{ and }\nu,\\[0.2em]
(a\theta u)^2\text{ under convolution II} &\text{to}& \text{symbols }\A\text{ and }\nu.
\end{array}
\]

We can therefore replace: \begingroup \NoetherNewcommand{\labelenumi}{\arabic{enumi})} \begin{enumerate} \item mod $(\Delta,\nu)$: convolutions with $j$ by the corresponding ones with $(a\theta u)^2$ or $(a\theta u)^3$; \item \NFolio{2}{40}mod $(\nu)$: convolutions with $\Delta$ by the corresponding ones with $a_\vartheta$ or $a_\vartheta(a\theta u)$, or by certain ones with $(a\theta u)^2$ as well (those that lead only to a single convolution I). \end{enumerate} \endgroup In particular, we get:
\[
\begin{aligned}
(a\theta u)^2a_y^2\theta_x^2&=\frac13(jyx)^2\modu{\nu},&
(a\theta u)^2a_y\theta_y&=-\frac16(jyx)^2\modu{\nu},\\[0.4em]
(a\theta u)^2v_\vartheta^2&=\frac13(\Delta uv)^2\modu{\nu},&
(a\theta u)(a\theta v)u_\vartheta v_\vartheta&=-\frac16(\Delta uv)^2\modu{\nu},\\[0.4em]
(a\theta u)^2a_yv_\vartheta^2&=\frac13(\Delta uv)^2\Delta_y\modu{\nu}.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~6.}\quad\emph{Reduction of the modulus $(\A,\nu)$ to the modulus $(\nu)$.}
\end{center}\nopagebreak[4]The reduction formulas of the preceding section let us construct the relatively complete system mod $\nu$ directly; we will see that we need add only the forms $\Delta$ and $(a\Delta u)=N$ to the system of transferred forms (as in the cubic case, and indeed in general).

To reduce the modulus $\Delta$, we consider all the relevant special convolutions, that is, the convolutions of the relatively complete system mod $(\Delta,\nu)$ with the system of $\Delta$, starting with the forms of lowest order in the coefficients, the convolutions of $f$ with $\Delta$.

\leavevmode \NFolio{2}{41}To reduce the forms $(a\Delta u)^2$, $(a\Delta u)^3$, $(a\Delta u)^4$, we follow \S~5 and replace the symbols $\Delta$ by lower forms of the form sequence, that is, we expand the expressions
\[
a_\vartheta b_\vartheta(b\theta u)^2,\qquad
a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2,\qquad
a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3
\]
1) in polars of the form sequence $a_\vartheta$ (symbols $\Delta$ and $\nu$),

2) in polars of the form sequence $b_\vartheta(b\theta u)^2$ (symbols $\nu$)

and get the reduction formulas (see the calculation below):
\begin{align}
\text{a)}\quad \underline{(a\A u)^2}
&=\frac12(\vartheta\nu x)^2-\frac25 f\cdot a_\nu^2
-\frac45u_x\cdot\theta_\nu(\vartheta\nu x)^2 \notag\\
&\quad+u_x^2\left\{\frac16 i\cdot f-\frac1{40}s\right\},\notag\\
\text{b)}\quad \underline{(a\A u)^3}
&=-\frac3{10}\theta_\nu(\vartheta\nu x),\tag{3.}\\
\text{c)}\quad \underline{(a\A u)^4}
&=\frac{21}{10}\theta_\nu^2-\frac3{10}H
-\frac65u_x\cdot\theta_\nu^3+\frac1{10}u_x^2\cdot\varrho .\notag.
\end{align}

(Double reduction of the expressions $a_\vartheta^2(b\theta u)^2$, $a_\vartheta^2(b\theta u)^3$, $a_\vartheta^2(a\theta u)^2(b\theta u)^2$, and $a_\vartheta^2(a\theta u)(b\theta u)^3$, after eliminating $a_j^2$, also leads to the same results). From formulas (3.) it follows that $(a\Delta u)^2$ is a reducent with respect to the modulus $\nu$. This gives:

1) The reduction of the system of $\Delta$: the form sequence $(\Delta\Delta' u)^2\equiv a_\vartheta^2(a\Delta u)^2$ has the reducent $(a\Delta u)^2$ as a factor.

2) The reduction of the system formed by convolution with the modulus $\Delta$:

The form sequence $(\theta\Delta u)^2$ has the reducent $(a\Delta u)^2$ as a factor.

For the forms $(\theta\Delta u)$ and $\Delta_\vartheta$ we get:
\[
(a\A u)^2(abu)=(\theta\A u)-u_x\cdot\A_\vartheta(\theta\A u),
\]

\[
(a\A u)(a\A b)=-\frac12\A_\vartheta+\frac12u_x\cdot\A_\vartheta^2.
\]

The reducent $(\theta\Delta u)$ in turn gives the reduction of the system formed by convolution with the modulus $\Delta$.

\bigskip

Thus the relatively complete system mod $\nu$ consists of the six forms:
\[
f,\ \theta,\ K,\ j,\ \A,\ N.
\]

As an \NFolio{2}{42}example of the series expansion in \S~2, we give the derivation of formula (3.)a in detail; in later calculations we will give the final formula III directly. (Polars of vanishing forms have already been left out in the calculation; the first line gives the values entered according to expansion II, and the second the final values found recursively, starting with the last equation of the system.)

Expansion II gives:
\[
\begin{aligned}
\text{1)}\quad&m=3.\quad n=4.\quad \lambda=2.\quad \mu=0.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta b_\vartheta(b\theta u)^2}
&=[a_\vartheta]_{\widehat{ub}^2}b+\frac67\{a_\vartheta b_\vartheta(a\theta u)(b\theta u)-u_x\cdot a_\vartheta b_\vartheta(a\theta b)(b\theta u)\}\\
&\quad-\frac17\{a_\vartheta(a\theta u)^2b_\vartheta-2u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta+u_x^2\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac23(a\A u)^2+\frac15[a_\vartheta(a\theta u)^2]b+\frac1{30}f\cdot[a_\vartheta^2(a\theta u)^2]-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2\\
&\quad-\frac1{15}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac15u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{2)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta u)^2b_\vartheta-u_x\cdot a_\vartheta(a\theta u)(a\theta b)b_\vartheta\}+\frac12a_\vartheta^2(b\theta u)^2\\
&\quad-\frac15\{a_\vartheta^2(b\theta u)(a\theta u)-u_x\cdot a_\vartheta^2(a\theta b)(b\theta u)\}\\
&=\frac12(a\A u)^2+\frac25[a_\vartheta(a\theta u)^2]b+\frac1{15}[a_\vartheta^2(a\theta u)^2]\cdot f\\
&\quad-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac1{10}u_x\cdot[a_\vartheta^2(a\theta u)^2]b+\frac1{30}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{3)}\quad&m=2.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=1.\quad \varkappa=2,
\end{aligned}
\]

\[
\begin{aligned}
\underline{a_\vartheta(a\theta b)b_\vartheta(b\theta u)}
&=\frac25\{a_\vartheta(a\theta b)(a\theta u)b_\vartheta-u_x\cdot a_\vartheta(a\theta b)^2b_\vartheta\}\\
&=\frac25[a_\vartheta(a\theta u)^2]b^2+\frac1{30}[a_\vartheta^2(a\theta u)^2]b-\frac25u_x\cdot[a_\vartheta(a\theta u)^2]b^3\\
&\quad-\frac1{30}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\NFolio{2}{43}\text{4)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=\varkappa=1,\\[0.25em]
\underline{a_\vartheta(a\theta u)^2b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b+\frac23a_\vartheta^2(a\theta u)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b+\frac16[a_\vartheta^2(a\theta u)^2]\cdot f-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{5)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=2.\quad(\varkappa>\nu).\\[0.25em]
\underline{a_\vartheta(a\theta u)(a\theta b)b_\vartheta}
&=[a_\vartheta(a\theta u)^2]b^2+\frac13a_\vartheta^2(a\theta b)(b\theta u)\\
&=[a_\vartheta(a\theta u)^2]b^2+\frac1{12}[a_\vartheta^2(a\theta u)^2]b-\frac1{12}u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2;\\[0.7em]
\text{6)}\quad&m=1.\quad n=2.\quad \lambda=0.\quad \mu=2.\quad \nu=1.\quad \varkappa=3,\\[0.25em]
\underline{a_\vartheta(a\theta b)^2b_\vartheta}&=[a_\vartheta(a\theta u)^2]b^3;\\[0.7em]
\text{7)}\quad&m=2.\quad n=4.\quad \lambda=2.\quad \mu=\nu=\varkappa=0.\quad(\text{by expansion I}),\\[0.25em]
\underline{a_\vartheta^2(b\theta u)^2}&=[a_\vartheta^2]_{\widehat{ub}^2}+\frac1{10}\{[a_\vartheta^2(a\theta u)^2]\cdot f-2u_x\cdot[a_\vartheta^2(a\theta u)^2]b+u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2\};\\[0.7em]
\text{8)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=1.\quad \nu=\varkappa=0.\quad(\text{expansion I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta u)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]\cdot f-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b;\\[0.7em]
\text{9)}\quad&m=1.\quad n=3.\quad \lambda=1.\quad \mu=\varkappa=1.\quad \nu=0.\quad(\text{expansion I}),\\[0.25em]
\underline{a_\vartheta^2(a\theta b)(b\theta u)}&=\frac14[a_\vartheta^2(a\theta u)^2]b-\frac14u_x\cdot[a_\vartheta^2(a\theta u)^2]b^2.
\end{aligned}
\]

From 1) and 4) we get:
\[
\begin{aligned}
(a\Delta u)^2
&=\frac65[a_\vartheta(a\theta u)^2]b+\frac15f\cdot[a_\vartheta^2(a\theta u)^2]+\frac35u_x\cdot[a_\vartheta(a\theta u)^2]b^2-\frac3{20}u_x\cdot[a_\vartheta^2(a\theta u)^2]b\\
&\quad-\frac3{10}u_x^2\cdot[a_\vartheta(a\theta u)^2]b^3-\frac1{20}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]b^2,\\
(a\Delta u)^2
&=-a_\nu b_\nu+\frac35f\cdot a_\nu^2+\frac45u_x\cdot a_\nu^2b_\nu-\frac3{20}u_x^2\cdot a_\nu^2b_\nu^2-\frac1{12}u_x^2\cdot i\cdot f.
\end{aligned}
\]

(To convert to the symbols $\theta$, cf. \S\S~8 and 9.) Formula (3.)a could be calculated still more briefly by carrying over expansion I directly and introducing the auxiliary variable $w=x\widehat{ub}$, whereas \NFolio{2}{44}already for formulas (3.)b and (3.)c the route we have taken is the simpler one; in (3.)b we know in advance from \S~9 that all terms with the factor $u_x$ are to be left out. For the calculation of (3.)b and (3.)c we get:
\[
\begin{aligned}
(3.)\mathrm{b)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=\frac12(a\Delta u)^3+\frac45[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{77}{360}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}},\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^2=[a_\vartheta(a\theta u)^2]_{\widehat{ub}}b+\frac{13}{36}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}};\\[.5em]
(3.)\mathrm{c)}\quad 1)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac12(a\Delta u)^4+\frac65[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b+\frac{53}{120}[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}\\
&\qquad-\frac65u_x\cdot[a_\vartheta(a\theta u)^2]_{\widehat{ub}^2}b^2-\frac35u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}b+\frac{19}{120}u_x^2\cdot[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^3}b^2,\\
2)&\quad a_\vartheta(a\theta u)b_\vartheta(b\theta u)^3=\frac34[a_\vartheta^2(a\theta u)^2]_{\widehat{ub}^2}.
\end{aligned}
\]

Further remark: We calculate in the same way the transvectants of $f$ over $j$ that are reducible by \S~5. We get
\[
\tag{4.}
\begin{aligned}
a_j&=-\theta_\nu+u_x\cdot\left\{\frac92\theta_\nu^2-\frac12H\right\}-3u_x^2\cdot\theta_\nu^3+\frac12u_x^3\cdot\varrho,\\
a_j^2&=\frac{21}{10}\theta_\nu^2-\frac3{10}H-2u_x\cdot\theta_\nu^3+\frac12u_x^2\cdot\varrho,\\
\NFolio{2}{45}a_j^3&=-\frac7{10}\theta_\nu^3+\frac12u_x\cdot\varrho,\\
a_j^4&=\frac35\varrho.
\end{aligned}
\]

From (3.) and (4.), by transfer from the binary case, we get
\[
(\theta\theta'u)^2=\frac13\,j\cdot f\modu{\nu}\srcfnmark{*)}.
\]
\srcfntext{*)}{Gordan--Kerschensteiner, loc. cit., p.~181.} The remaining forms of the form sequence $(\theta\theta'u)^2$ and the form $\theta'_\vartheta$ are reducible to symbols $\nu$. We can therefore replace:
\[
\bmod\ \nu:\quad \text{convolutions with } f\cdot j
\text{ by the corresponding convolutions with }(\theta\theta'u)^2.
\]
We also have
\[
(\vartheta\vartheta'x)^2=\frac43 f\cdot\A,
\qquad
\theta_{\vartheta'}(\vartheta\vartheta'x)=-N.
\]

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter III.\quad The relatively complete system mod $(s,\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~7.}\quad\emph{Overview of the construction of the system.}
\end{center}\nopagebreak[4]

To pass from the relatively complete system mod $\nu$ to the relatively complete system with the next higher modulus, by the definition in \S~3 we have to form the system of $\nu$ with respect to this higher modulus and take its convolution with the forms of the relatively complete system mod $\nu$. Now $\nu=u_\nu^4$, as a contravariant of degree 4, is dual to the form $f$. So taking $\nu$ as the ground form, we get a relatively complete system of six forms mod $\nu(\nu)=(\nu\nu_1x)^4=s_x^4$.

To form the relatively complete system mod $s$ (System III), we must therefore perform the following transvection:
\[
\begin{array}{ll}
\text{System I:} & f,\ \theta,\ K,\ j,\ \A,\ N\quad \text{over}\vphantom{\dfrac11}\\[0.3em]
\text{System II:} & \nu,\ H=(\nu\nu_1x)^2u_\nu^2u_{\nu_1}^2,\ L=(\nu\eta x)H_x^2u_\nu^3u_\eta^3,\ g=(\nu\eta x)^4H_x^2,\\
& \sigma=H_\nu^2u_\nu^2u_\eta^4,\ (\nu\sigma x).
\end{array}
\]
It will turn out (formula (13.)) that the form $g$ is reducible, so that System II consists of only five forms.

In the \NFolio{2}{46}course of the calculation we adjoin the quadratic forms
\[
\varrho=u_\varrho^2=\theta_\nu^4u_\vartheta^2,
\qquad
 t=t_x^2=a_\eta^4H_x^2
\]
as moduli, so that we get a relatively complete system mod $(s,\varrho,t)$; the modulus $(\varrho,t)$ is to count as a higher modulus than $s$.

We arrange the individual forms by their order in the coefficients.

We rank the convolution
\[
\theta_\eta(K_\eta,\theta_l,\ldots)
\]
higher than the convolution
\[
H_\vartheta(H_k,L_\vartheta,\ldots).
\]
By \S~1 and \S~3b this uniquely fixes the sequence of the individual forms of the same order.

We construct the forms of the same order in tables:

I. Specify which forms of Systems I and II must be taken in convolution with one another to reach the given order in the coefficients.

II. List the irreducible forms according to the scheme for the form sequence.

III. Reduce the reducible or decomposable form sequences or forms, that is, the places where the full form sequence breaks off, and so show that the list exhausts all the irreducible formations.

IV. Consequences, namely 1) specify the new reducents that have arisen, 2) specify which forms do not enter into convolution with forms of the other system in products with forms of their own system.

It will turn out that only the following occur:

1) convolutions of one form from System I with one from System II.

2) Convolutions of powers of $\theta$ or $H$, or of two forms of one system, with a single form of the other system.

We \NFolio{2}{47}will get the following scheme for convolution:
\[
\begin{array}{r@{\ }c@{\ }l@{\qquad}c@{\qquad}r@{\ }c@{\ }l}
\multicolumn{3}{c}{\text{System I}} & \text{by convolution with} & \multicolumn{3}{c}{\text{System II}}\\[0.25em]
1. & \text{order} & f & & 2. & \text{order} & \nu\\
2. & ,, & \theta & & 4. & ,, & H\\
3. & ,, & K,j,\A & & 6. & ,, & L,\sigma\\
4. & ,, & N,\theta^2,f\cdot j & & 8. & ,, & (\nu\sigma x),H^2\\
5. & ,, & \theta\cdot K & & 10. & ,, & H\cdot L\\
6. & ,, & \theta^3,\A\cdot j & & 12. & ,, & H^3.
\end{array}
\]

Besides ``double reduction'', we use these two special forms to check the calculation:
\[
\begin{array}{ll}
\text{I.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^3x_2,& a_\nu^2&=\frac{i}{6}u_x^2,& s&=\frac{i}{3}f,\\
a_\eta^2&=-\frac19 i\theta,& \A_\nu^2&=\frac{i}{6}\theta,& \sigma&=-\frac{i}{6}j,\\
g&=-\frac23i\Delta,& \varrho&=0,& t&=0,
\end{array}\\[1.2em]
\text{II.}&\begin{array}{rlrlrl}
f&=\displaystyle\sum_3x_1^4,& s&=\frac43if,& a_\eta^2&=\frac29i\theta,\\
\Delta_\nu^2&=\frac1{15}i\theta,& \sigma&=\frac43ij,& g&=\frac43i\Delta,\\
\varrho&=0,& t&=0.
\end{array}
\end{array}
\]

Further remark: For the ground form $\nu$, the following formulas correspond to (1.), (2.), (3.), and (4.):
\[
\tag{5.}
\begin{array}{c|c|c}\cdot & \underline{H_\nu}=\frac13u_x\cdot\sigma & \cdot\\[0.4em]
\underline{(\nu\eta x)^2}=A & \underline{H_\nu(\nu\eta x)}=0 & \underline{H_\nu^2}=\sigma\\[0.4em]
\underline{(\nu\eta x)^3}=0 & \underline{H_\nu(\nu\eta x)^2}=B & \underline{H_\nu^2(\nu\eta x)}=0\\[0.4em]
\underline{(\nu\eta x)^4}=g & \underline{H_\nu(\nu\eta x)^3}=0 & \underline{H_\nu^2(\nu\eta x)^2}=C,
\end{array}
\]

\[
A=\frac16s\cdot\nu-\frac23u_x\cdot s_\nu+\frac23u_x^2\cdot s_\nu^2-\frac{J}{18}u_x^4,
\quad B=-\frac56s_\nu+\frac76u_x\cdot s_\nu^2-\frac{J}{9}u_x^3,
\quad C=\frac23s_\nu^2-\frac{J}{9}u_x^2.
\]

\[
\tag{6.}
s_\nu^3u_\nu s_x=\frac13u_x\cdot s_\nu^4=\frac13J\cdot u_x.
\]

\[
\tag{7.}
\begin{aligned}
\text{a)}\quad (\nu\sigma x)^2
&=\frac12(Hsu)^2-\frac25\nu\cdot s_\nu^2-
\frac45u_x\cdot\,s_\eta(Hsu)^2
+u_x^2\left\{\frac16J\cdot\nu-\frac1{40}(ss'u)^4\right\},\\
\text{b)}\quad (\nu\sigma x)^3&=-\frac3{10}s_\eta(Hsu),\\
\text{c)}\quad (\nu\sigma x)^4&=\frac{21}{10}s_\eta^2-\frac3{10}Z-
\frac65u_x\cdot s_\eta^3+\frac1{10}u_x^2\cdot s_\eta^4.
\end{aligned}
\]
\[
\tag{8.}
\begin{aligned}
\text{a)}\quad g_\nu&=-s_\eta+u_x\left\{\frac92s_\eta^2-\frac12Z\right\}-3u_x^2\cdot s_\eta^3+\frac12u_x^3\cdot s_\eta^4,\\
\text{b)}\quad g_\nu^2&=\frac{21}{10}s_\eta^2-\frac3{10}Z-2u_x\cdot s_\eta^3+\frac12u_x^2\cdot s_\eta^4,\\
\text{c)}\quad g_\nu^3&=-\frac7{10}s_\eta^3+\frac12u_x\cdot s_\eta^4,\\
\text{d)}\quad g_\nu^4&=\frac35s_\eta^4.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~8.}\quad\emph{Forms of the third order (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Convolution of $f$ with $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{cccc}
a_\nu&\cdot&\cdot&\cdot\\
\cdot&a_\nu^2&\cdot&\cdot\\
\cdot&\cdot&\cdot&\cdot\\
\cdot&\cdot&\cdot&a_\nu^4=i.
\end{array}
\]

\noindent\emph{Reduction:}
\[
a_\nu^3=\frac13 i u_x\qquad\text{(formula (2.)).}
\]
\noindent\emph{Consequences:} 1) $a_\nu^3$ \NFolio{2}{48}is a reducent. 2) $f$ enters into convolution with $\nu$ only in products with contragredient forms $(j)$. The same holds for $\nu$ with respect to $f$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~9.}\quad\emph{Forms of the fourth order (System III).}
\end{center}\nopagebreak[4]

\noindent\textbf{Convolution of $\theta$ with $\nu$.}

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{cccc}
(\vartheta\nu x)&\theta_\nu&\cdot&\cdot\\
(\vartheta\nu x)^2&\theta_\nu(\vartheta\nu x)&\theta_\nu^2&\cdot\\
\cdot&\theta_\nu(\vartheta\nu x)^2&\cdot&\theta_\nu^3.
\end{array}
\]

\noindent\emph{Reductions:} We use the reducent $a_\nu^3$ for double reduction of the expressions $a_\nu^3(abu)$, $a_\nu^3b_\nu$, $a_\nu^3b_\nu(abu)$, starting from:
\[
\begin{aligned}
\theta_\nu^2(\vartheta\nu x)
&=a_\nu^2(\widehat{ab}\nu x)(abu)-\frac13(\nu\nu_1x)^3=a_\nu b_\nu(\widehat{ab}\nu x)(abu)+\frac16(\nu\nu_1x)^3\\
&=a_\nu^3(abu)-a_\nu^2b_\nu(abu)=2a_\nu^2b_\nu(abu)=\frac23a_\nu^3(abu),\\[.4em]
\theta_\nu^2(\vartheta\nu x)^2
&=a_\nu^2(\widehat{ab}\nu x)^2-\frac13(\nu\nu_1x)^4=a_\nu b_\nu(\widehat{ab}\nu x)^2+\frac16(\nu\nu_1x)^4\\
&=i\cdot f-2a_\nu^3b_\nu+a_\nu^2b_\nu^2-\frac13s=2a_\nu^3b_\nu-2a_\nu^2b_\nu^2+\frac16s=\frac23i\cdot f-\frac23a_\nu^3b_\nu-\frac16s,\\[.4em]
\theta_\nu^3(\vartheta\nu x)&=a_\nu^2b_\nu(\widehat{ab}\nu x)(abu)=a_\nu^3b_\nu(abu).
\end{aligned}
\]

This gives the formulas:
\[
\tag{9.}
\begin{array}{c|c|c}
\underline{\theta_\nu^2(\vartheta\nu x)}=0
& \underline{\theta_\nu^3(\vartheta\nu x)}=0
& \underline{\theta_\nu^4u_\vartheta^2}=u_\varrho^2=\varrho\quad(\text{adjoined modulus, \S~7}),\\[0.6em]
\underline{\theta_\nu^2(\vartheta\nu x)^2}=\dfrac49 i f-\dfrac16s
& &.
\end{array}
\]

\noindent\emph{Consequences:} 1) $\theta_\nu^2(\vartheta\nu x)^2$ \NFolio{2}{49}is a reducent. 2) $\nu$ enters into convolution with $\theta$ only in products with contragredient forms $(g)$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~10.}\quad\emph{Forms of the fifth order (System III).}
\end{center}\nopagebreak[4]

\[
\text{Convolution of }\left\{\begin{array}{l}
K,j,\A \text{ with }\nu,\\
f\text{ with }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{A)} & \begin{array}{cccc}
\cdot&K_\nu&\cdot&\cdot\\
(k\nu x)^2&\cdot&K_\nu^2&\cdot\\
(k\nu x)^3&K_\nu(k\nu x)^2&\cdot&\cdot\\
\cdot&K_\nu(k\nu x)^3&\cdot&\cdot,
\end{array}
&
\text{B)}\ \begin{array}{c}(j\nu x)\\(j\nu x)^2\\(j\nu x)^3\\ \cdot\end{array}
&
\text{C)}\ \begin{array}{c}\A_\nu\\\cdot\\\cdot\\\cdot\end{array}
\end{array}
\]
\[
\text{D)}\qquad
\begin{array}{cccc}
(aHu)&(aHu)^2&\cdot&\\
a_\eta&a_\eta(aHu)&a_\eta(aHu)^2&\\
\cdot&a_\eta^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) Form sequence $K_\nu^3$: reducent $a_\nu^3$.

Form $K_\nu^2(k\nu x)^2$: reducent $\theta_\nu^2(\vartheta\nu x)^2$.
\[
(k\nu x),\quad K_\nu(k\nu x),\quad K_\nu^2(k\nu x)
\]
\NFolio{2}{50}are decomposable forms by \S~3.

\noindent B) Form
\[
\begin{aligned}
(j\nu x)^4&\equiv(\widehat{a\theta}\nu x)^4
=a_\nu^4\cdot\theta+\theta_\nu^4\cdot f-4a_\nu^3\theta_\nu
-4a_\nu\{a_\nu\cdot\theta_x-(\widehat{a\theta}\nu x)\}^3\\
&\quad+6a_\nu^2\{a_\nu\theta_x-(\widehat{a\theta}\nu x)\}^2
=\R\cdot f+\frac53 i\theta-6a_\nu^2(\widehat{a\theta}\nu x)^2
+4a_\nu(\widehat{a\theta}\nu x)^3,
\end{aligned}
\]

\[
(j\nu x)^4=\R\cdot f+\frac53 i\theta\cdot\modu{(\A,\nu)},\qquad (\text{cf. \S~5 end}).
\]

\noindent C) Form $\A_\nu^4$: reducent $\theta_\nu^4$.

Forms $\A_\nu^2$ and $\A_\nu^3$: reducent $a_\nu^3$ or $\theta_\nu^4$, by replacing the form $\A$ with lower forms of the form sequence (end of \S~5), that is, by double reduction of the expressions
\[
a_\vartheta a_\nu^3,
\qquad a_\vartheta a_\nu^3\theta_\nu,
\qquad a_\vartheta\theta_\nu^4.
\]
The two ways of calculating $\A_\nu^3$ lead to the reduction of the higher form $a_\eta^3$.

\noindent\NFolio{2}{51}\emph{Reduction formulas:}
\[
\tag{10.}
\begin{aligned}
\text{a)}\quad \A_\nu^2
&=\frac35a_\eta^2-\frac3{10}(asu)^2+\frac13 i\theta
+\frac15u_x^2\cdot(2a_\R^2-t),\\
\text{b)}\quad \A_\nu^3
&=-\frac3{10}a_\R+\frac35u_x\left\{\frac{13}{10}a_\R^2-\frac25t\right\},\\
\text{c)}\quad \A_\nu^4&=a_\R^2-\frac25t.
\end{aligned}
\]

\noindent\emph{Derivation of the formulas:}
\[
\begin{aligned}
\text{a)}\quad
 a_\vartheta a_\nu^3
&=\frac13 i\theta
=[a_\vartheta]_{\nu^3}+\frac67[a_\vartheta^2]_{\nu^2}
+\frac65[a_\vartheta(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2
+\frac{11}{30}[a_\vartheta^2(a\theta u)^2]\,\widehat{\nu x}^2\\
&\quad-\frac67u_x\cdot[a_\vartheta^2]_{\nu^3}\Sic{5}
-\frac16u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2,\\
\frac13 i\theta
&=\A_\nu^2-\frac23u_x\cdot\A_\nu^3-a_\nu a_{\nu_1}(\nu\nu_1x)^2
+\frac25a_\nu^2(\nu\nu_1x)^2
+\frac15u_x\cdot a_\nu^2a_{\nu_1}(\nu\nu_1x)^2;
\end{aligned}
\]
\[
\begin{aligned}
\text{b)}\quad
 a_\vartheta a_\nu^3\theta_\nu
&=0=[a_\vartheta]_{\nu^4}+\frac9{14}[a_\vartheta^2]_{\nu^3}
+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
+\frac{17}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad-\frac9{14}u_x\cdot[a_\vartheta^2]_{\nu^4}
-\frac1{24}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
0&=\frac56\A_\nu^3-\frac12u_x\cdot\A_\nu^4-\frac14a_\eta^3+\frac1{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{b')}\quad
 a_\vartheta\theta_\nu^4
&=a_\R=a_\vartheta\theta_\nu\{a_\nu-(a\theta\widehat{\nu x})\}^3\\
&=-\frac32[a_\vartheta^2]_{\nu^3}+\frac35[a_\vartheta(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2
-\frac{37}{120}[a_\vartheta^2(a\theta u)^2]_{\nu}\,\widehat{\nu x}^2\\
&\quad+\frac32u_x\cdot[a_\vartheta^2]_{\nu^4}
+\frac{49}{120}u_x\cdot[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R&=-\frac32\A_\nu^3+\frac32u_x\cdot\A_\nu^4-\frac{11}{20}a_\eta^3+\frac7{20}u_x\cdot a_\eta^4;
\end{aligned}
\]
\[
\begin{aligned}
\text{c)}\quad
 a_\vartheta^2\theta_\nu^4
&=a_\R^2=[a_\vartheta^2]_{\nu^4}+\frac35[a_\vartheta^2(a\theta u)^2]_{\nu^2}\,\widehat{\nu x}^2,\\
a_\R^2&=\A_\nu^4+\frac25a_\eta^4.
\end{aligned}
\]

\noindent D) Reduction of $a_\eta^3$ by double reduction of $\A_\nu^3$ (C).

The remaining \NFolio{2}{52}reductions are made by a calculation dual to that in \S~9.

\noindent\emph{Reduction formulas:}
\[
\tag{11.}
\begin{array}{rl|rl}
\underline{a_\eta^2(aHu)}&=-\dfrac16(asu)^3,&
 \underline{a_\eta^2(aHu)^2}&=\dfrac49 i\nu-\dfrac16(asu)^4,\\[0.7em]
\underline{a_\eta^3}&=-a_\R+\dfrac35u_x\cdot a_\R^2+\dfrac15u_x\cdot t,
& \underline{a_\eta^3(aHu)}&=0,\\[0.7em]
&&\underline{a_\eta^4}&=t\quad(\text{adjoined as a modulus}).
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $(j\nu x)^4$, $\A_\nu^2$, $a_\eta^2(aHu)$ are reducents.

2) $\nu$ enters into convolution with $K,j,\A$ only in products with contragredient forms; the same holds for $f$ with respect to $H$ and for $j$ with respect to $\nu$, since $\theta_\nu(\vartheta\cdot j,\nu,x)^3$ is reducible by \S~11 B.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~11.}\quad\emph{Forms of the sixth order (System III).}
\end{center}\nopagebreak[4]\[
\text{Convolution of }\left\{\begin{array}{l}
\theta^2,
 f\cdot j,
 N \text{ with }\nu,\\
\theta\text{ with }H.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{A)}&\begin{array}{cc}(\vartheta^2\nu x)^3&\cdot\\\cdot&\theta_\nu(\vartheta^2\nu x)^3,\end{array}&\text{B)}&\begin{array}{cc}a_\nu(j\nu x)&\cdot\\\cdot&a_\nu^2(j\nu x),\end{array}&\text{C)}&N_\nu,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.25}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&(\theta Hu)&(\theta Hu)^2&\cdot\\
\text{D)}&(\vartheta\eta x)&\theta_\eta&H_\vartheta(\theta Hu),\ \theta_\eta(\theta Hu)&\theta_\eta(\theta Hu)^2\\
&(\vartheta\eta x)^2&H_\vartheta(\vartheta\eta x),\ \theta_\eta(\vartheta\eta x)&\theta_\eta^2&\theta_\eta^2(\theta Hu)\\
&\cdot&\theta_\eta(\vartheta\eta x)^2&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) $(\vartheta^2\nu x)^4$ decomposes by formula (3.)a:
\[
(a\A\widehat{\vartheta x})^2=\frac12(\vartheta^2\nu x)^4-\frac35 f\cdot a_\nu^2(\nu\vartheta x)^2
=\frac13\A^2+f\cdot\A_\vartheta^2.
\]

\noindent B) $a_\nu(j\nu x)^2$ \NFolio{2}{53}decomposes by formula (9.)a if we replace $f\cdot j$ with $(\theta\theta'u)^2$ as at the end of \S~6 and take into account that $\theta_\vartheta'$ is reducible:
\[
\frac13a_\nu(j\nu x)^2=(\widehat{\theta\theta'}\nu x)^2\theta_\nu
=\theta_\nu^3\cdot\theta-\theta_\nu^2\theta_\nu'
=\theta_\nu^3\cdot\theta+\theta_\nu^2(\widehat{\vartheta\nu}\theta'u)
=\theta_\nu^3\cdot\theta-\frac23\theta_\nu^3\cdot\theta.
\]
Forms $a_\nu(j\nu x)^3$ and $a_\nu^2(j\nu x)^2$: reducents $a_j$ and $(j\nu x)^4$:
\[
a_\nu(j\nu x)^3=a_j(j\nu x)^3-(j\nu x)^3(j\nu\widehat{au}),
\]

\[
a_\nu^2(j\nu x)^2=a_j^2(j\nu x)^2-2a_j(j\nu x)^2(j\nu\widehat{au})+(j\nu x)^2(j\nu\widehat{au})^2.
\]

\noindent C) Form sequence $N_\nu^2$: reducent $\A_\nu^2$. $(n\nu x)$ and $N_\nu(n\nu x)$ decompose as transvectants over functional determinants, by \S~3.

\noindent D) \emph{Overview of the reductions:}

a) Form sequence $\theta_\eta^2H_\vartheta$: reducent $a_\eta^2(aHu)$. (Leads to forms with higher symbols.)

b) Form sequence $\theta_\eta H_\vartheta$: reducent $a_\eta^2(aHu)$ by double reduction. (Leads to forms with higher symbols and to higher forms of the full form sequence, that is, to the form sequence $\theta_\eta^2$.) In place of $\theta_\eta H_\vartheta$ we consider the form sequence
\[
\theta_\eta(\vartheta\eta x)(\theta Hu)=\theta_\eta H_\vartheta+\theta_\eta^2,
\]
replace the symbols $\theta$ in it with the lower form $(abu)$, and so come to the double reduction of the form sequence
\[
a_\eta^2(aHu)(abu)=\theta_\eta H_\vartheta+\frac32\theta_\eta^2\modu{s},
\]
all the way to the final form
\[
a_\eta^3b_\eta(bHu)(abu)=\theta_\eta^3H_\vartheta+\frac12\theta_\eta^4.
\]

c) Form sequence $\theta_\eta^3$: by double reduction of the forms that belong to both form sequences $\theta_\eta H_\vartheta$ and $\theta_\eta^2H_\vartheta$---that is, the forms of the form sequence $\theta_\eta^2H_\vartheta$---to forms with higher symbols on the one hand, and to forms with higher symbols and to the higher form sequence $\theta_\eta^3$ on the other.

d) Forms $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\vartheta\eta x)^2$, $\theta_\eta^3(\vartheta\eta x)$: by double reduction using the reducent $a_\eta^3$\Sic{6}, by a calculation like that in \S~9.

e) Forms $\theta_\eta^2(\theta Hu)^2$ and $\theta_\eta^2(\vartheta\eta x)^2$: by double reduction of the expressions $\A_\nu^2(a\A u)^4$ and $(a\A\widehat{\nu x})^4$, using the reducents $\A_\nu^2$ and $(a\A u)^4$.

f) Forms $H_\vartheta$ and $H_\vartheta^2$: decomposable forms. For $H_\vartheta^2$ this follows by double reduction of the expression $\A_\nu^2(a\A u)^2$, or by calculating the products $(a_\nu^2)^2$, $a_\nu^2\cdot b_{\nu_1}$ directly in terms of forms of the system. (The \NFolio{2}{54}analogous calculation of $(a_\nu)^2$ gives a relation between decomposable forms.)

g) Reduction of higher forms because forms of the form sequence $\theta\cdot H$ admit two reductions (belong to two reducible form sequences), as follows:
\[
\begin{array}{rl}
g&\text{by double reduction of }\theta_\eta^2(\vartheta\eta x)^2:\text{ allows reductions d) and e);}\\[0.3em]
s_\vartheta^2(\theta s u)&\text{by double reduction of }\theta_\eta^3(\vartheta\eta x):\text{ allows reductions c) and d);}\\[0.3em]
s_\vartheta^2(\theta s u)^2&\text{by double reduction of }\theta_\eta^2H_\vartheta^2:\text{ allows reduction a) and has}\\
&\text{the reducent }\theta_\nu^2(\vartheta\nu x)^2\text{ as a factor;}\\[0.3em]
s_\nu^2&\text{by double reduction of }\theta_\eta^3H_\vartheta:\text{ allows reductions a) and c).}
\end{array}
\]
We prove the independence of the remaining forms by double reduction of the form sequence $\A_\nu^2(a\A u)^2\equiv\theta_\eta^2$.

\noindent\emph{Carrying out the reductions:}

It is clear a priori that reductions a), b), c), d) exist, since by the stated rule of formation the relations that arise by double reduction are independent of one another. For reductions e), f), g) we must show by calculation that no identities arise.

We proceed symmetrically about the diagonal in the form sequence $\theta\cdot H$ as far as the form $\theta_\eta$, and give, sometimes indicating the calculation, the formulas found by reductions a), b), c), d) as well, since these are used in part in reductions e), f), g), and in part later.

\noindent1) $H_\vartheta$ and $H_\vartheta^2$ by f). We start from\srcfn{*)}{The sign $\sim$ in place of the equal sign means that products of $u_x$ with forms higher than those arising by convolutions III and IV have been left out.}
\[
\begin{aligned}
a_\nu\cdot b_{\nu_1}^2
&=\nu\cdot a_\nu b_\nu^2-(aHu)(bHu)b_\eta
\sim \nu\cdot a_\nu b_\nu^2-f\cdot a_\eta(aHu)^2-(abu)(aHu)b_\eta+(abu)^2b_\eta,\\
a_\nu^2\cdot b_{\nu_1}^2
&=b_{\nu_1}^2\{a_{\nu_1}u_\nu-(a\widehat{\nu\nu_1}u)\}^2
\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta b_\eta(aHu)(bHu)-\frac16(asu)^2(bsu)^2\\
&\sim \nu\cdot a_\nu^2b_\nu^2-2a_\eta^2(aHu)(abu)-\frac16(asu)^2(bsu)^2+(\vartheta\eta x)^2(\theta Hu)^2
\end{aligned}
\]
and, on substituting \NFolio{2}{55}the value of $\theta_\eta H_\vartheta$, get the formulas:
\[
\tag{12.}
\begin{aligned}
\text{a)}\quad H_\vartheta&\sim 2a_\nu\cdot a_\nu^2+2\nu\cdot\theta_\nu(\vartheta\nu x)^2+2f\cdot a_\eta(aHu)^2-2\theta_\eta,\\
\text{b)}\quad H_\vartheta^2&\sim (a_\nu^2)^2+2\theta_\eta^2+\frac23(\theta su)^2
+\frac1{12}s\cdot\nu-\frac19if\cdot\nu-\frac16f\cdot(asu)^4.
\end{aligned}
\]

\noindent2) $\theta_\eta H_\vartheta$ by b):
\[
\begin{aligned}
a_\eta^2(aHu)(abu)&\sim [a_\eta^2(aHu)]_{\widehat{bu}}+\frac12 f\cdot[a_\eta^2(aHu)^2]
=a_\eta b_\eta(aHu)(abu)\\
&\quad+a_\eta(\widehat{ab}\eta x)(abu)(aHu)
\sim \theta_\eta(\vartheta\eta x)(\theta Hu)+\frac12\theta_\eta^2+\frac14(\nu\eta x)^2.
\end{aligned}
\]
By formulas (5.) and (11.) we get:
\[
\theta_\eta H_\vartheta\sim-\frac32\theta_\eta^2-\frac14(\theta su)^2-\frac1{12}s\cdot\nu+\frac29 i f\cdot\nu.
\]

\noindent3) $\theta_\eta H_\vartheta(\theta Hu)$ is calculated by b) in the same way as $\theta_\eta H_\vartheta$:
\[
\theta_\eta H_\vartheta(\theta Hu)\sim-\theta_\eta^2(\theta Hu)-\frac16(\theta su)^3.
\]

\noindent 4) $\theta_\eta H_\vartheta(\vartheta\eta x)$ by b); $\theta_\eta^2(\vartheta\eta x)$ by d) (cf. \S~9):
\[
\theta_\eta H_\vartheta(\vartheta\eta x)\sim-\theta_\eta^2(\vartheta\eta x)-\frac16s_\vartheta(\theta su)
\sim\frac13(\vartheta\R x)-\frac16s_\vartheta(\theta su),
\]
\[
\theta_\eta^2(\vartheta\eta x)\sim\frac23a_\eta^3(abu)\sim-\frac13(\vartheta\R x).
\]

\noindent 5)
\[
\begin{array}{@{}c@{\quad}c@{\quad}c@{}}
\theta_\eta H_\vartheta^2\text{ by b)}&
\theta_\eta^2H_\vartheta\text{ by a)}&
\begin{array}{c}\theta_\eta^2H_\vartheta\text{ by b)}\\[-0.2em]\text{and thereby }\theta_\eta^3\text{ by c)}\end{array}\\
\text{from }a_\eta^2(aHb)(bHu)&
\text{from }a_\eta^2(Hab)(abu);&
\text{from }a_\eta^3(bHu)(abu)
\end{array}
\]
\[
\theta_\eta H_\vartheta^2\sim-\frac32\theta_\eta^2H_\vartheta-\frac14s_\vartheta(\theta su)^2+\frac16s_\nu-\frac49ia_\nu
\sim-\theta_\R-\frac16s_\nu-\frac19ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\R-\frac16s_\vartheta(\theta su)^2+\frac29s_\nu-\frac29ia_\nu,
\]
\[
\theta_\eta^2H_\vartheta\sim\frac23\theta_\R-\frac23\theta_\eta^3+\frac5{36}s_\nu\quad\text{and hence}
\qquad
\theta_\eta^3\sim\frac14s_\vartheta(\theta su)^2-\frac18s_\nu+\frac13i\cdot a_\nu.
\]

\noindent 6) $\theta_\eta^2(\theta Hu)^2$ by e):
\[
\A_\nu^2(a\A u)^4=[(a\A u)^4]_{\nu^2}
=-\frac{12}{5}\theta_\eta^2(\theta Hu)^2-\frac3{10}\sigma-\frac1{20}(\theta su)^4\Sic{7}+\nu\R
\quad(\text{by formula (3.)c}),
\]
\[
\A_\nu^2(a\A u)^4=[\A_\nu^2]^4_{\widehat{u a}}=\frac35\theta_\eta^2(\theta Hu)^2+\frac15\sigma-\frac3{10}(\theta su)^4+\frac13ij
\quad(\text{by formula (10.)a}),
\]
\[
\theta_\eta^2(\theta Hu)^2=-\frac16\sigma+\frac1{12}(\theta su)^4-\frac19ij+\frac13\nu\cdot\varrho.
\]

\noindent7) $\theta_\eta^2(\vartheta\eta x)^2$ by d) and e). From this, the reduction of the higher form $g$.

By \NFolio{2}{56}a calculation like that in \S~9 we get:
\[
\begin{aligned}
\theta_\eta^2(\vartheta\eta x)^2
&=\frac12t\cdot f-\frac12a_\eta^2b_\eta^2\Sic{8}-\frac1{12}g
=\frac23t\cdot f-\frac23a_\eta^3b_\eta-\frac16g\\
&=-\frac16g-\frac13(\vartheta\R x)^2+\frac4{15}f\cdot a_\R^2+\frac8{15}f\cdot t
\quad(\text{by formula (11.)}).
\end{aligned}
\]
\NFolio{2}{57}By a calculation corresponding to the one above we get:
\[
(a\A\widehat{\nu x})^4=[(a\A u)^4]\widehat{\nu x}^4
=\frac{21}{10}\theta_\eta^2(\vartheta\eta x)^2+\frac7{10}s_\vartheta^2-\frac3{10}g,
\quad(\text{by formula (3.)c}),
\]

\[
\begin{aligned}
(a\A\widehat{\nu x})^4&=-\frac13i\A+6[\A_\nu^2]a^2-4[\A_\nu^3]a+\A_\nu^4\cdot f\\
&= -\frac{36}{5}\theta_\eta^2(\vartheta\eta x)^2-\frac95s_\vartheta^2-\frac35g-\frac35(\vartheta\R x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,\quad(\text{by formula (10.)}),
\end{aligned}
\]

\[
\begin{aligned}
\frac{93}{10}\theta_\eta^2(\vartheta\eta x)^2
&=-\frac3{10}g-\frac52s_\vartheta^2-\frac35(\vartheta\R x)^2\\
&\quad+\frac53i\A+\frac{37}{25}f\cdot a_\varrho^2+\frac{74}{25}f\cdot t,
\end{aligned}
\]
and by comparing the two values of $\theta_\eta^2(\vartheta\eta x)^2$ as in g):
\srcnumdisplay{(13.)\srcfnmark{*)}}{%
0=g-2s_\vartheta^2+2(\vartheta\varrho x)^2+\frac43i\A-\frac45f\cdot a_\varrho^2-\frac85f\cdot t.
}

\srcfntext{*)}{This is the relation, mentioned in the note to the introduction, between the three covariants of order 6 and degree 6.}

\noindent8) $\theta_\eta^2H_\vartheta(\theta Hu)$ by a) and b), and from this $\theta_\eta^3(\theta Hu)$ by c) (forms with the factor $u_x$ vanish):
\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac16s_\vartheta(\theta su)^3-\frac13(\nu\R x),
\]

\[
\theta_\eta^2H_\vartheta(\theta Hu)=-\frac13\theta_\eta^3(\theta Hu)-\frac13(\nu\R x),
\]

\[
\theta_\eta^3(\theta Hu)=\frac12s_\vartheta(\theta su)^3.
\]

\noindent9) $\theta_\eta^2H_\vartheta(\vartheta\eta x)$ by a) and b), and from this $\theta_\eta^3(\vartheta\eta x)$ by c). $\theta_\eta^3(\vartheta\eta x)$ by d), and from this the reduction of the higher form $s_\vartheta^2(\theta su)$ by g) (forms with the factor $u_x$ vanish):
\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu),
\]

\[
\theta_\eta^2H_\vartheta(\vartheta\eta x)=\frac13(atu)+\frac13\theta_\eta^3(\vartheta\eta x)-\frac16s_\vartheta^2(\theta su),
\]

\[
\theta_\eta^3(\vartheta\eta x)=\frac12s_\vartheta^2(\theta su),
\]

\[
\theta_\eta^3(\vartheta\eta x)=\frac25\theta_\R(\vartheta\R x)+\frac15(atu),
\]

\[
\tag{14.}
s_\vartheta^2(\theta su)=\frac45\theta_\R(\vartheta\R x)+\frac25(atu).
\]

\noindent\leavevmode \NFolio{2}{58}10) $\theta_\eta^2H_\vartheta^2$ by a) and by means of the reducent $\theta_\nu^2(\vartheta\nu x)^2$, $\theta_\eta^3H_\vartheta$ by a) and c), $\theta_\eta^4$ by c); from these, the reduction of the higher forms $s_\vartheta^2(\theta su)^2$ and $s_\nu^2$ by g):
\[
\begin{aligned}
\text{By a)}\quad
\theta_\eta^2\Sic{9}H_\vartheta^2&=[a_\eta^2(aHu)^2]b^2+\frac13[a_\eta^4]_{\widehat{bu^2}}-\frac13H_\nu^2(\nu\eta x)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\vartheta^2(\theta su)^2-\frac5{18}s_\nu^2+\frac13(atu)^2+\frac1{54}J\cdot u_x^2,
\end{aligned}
\]

\[
\begin{aligned}
\text{By }\theta_\nu^2(\vartheta\nu x)^2:
\quad\theta_\eta^2H_\vartheta^2
&=[\theta_\nu^2(\vartheta\nu x)^2]_{\nu_1^2}+\frac13[\theta_\nu^4]\widehat{\nu_1 x}^2-\frac13s_\vartheta^2(\theta su)^2\\
&=\frac49i\cdot a_\nu^2-\frac16s_\nu^2-\frac13s_\vartheta^2(\theta su)^2+\frac13(\nu\R x)^2,
\end{aligned}
\]

\[
\begin{aligned}
\text{By a)}\quad
\theta_\eta^3H_\vartheta&=-[a_\eta^2(aHu)]_{\widehat{bu}}b^2-\frac12[a_\eta^2(aHu)^2]b^2-\frac13[a_\eta^3]_{\widehat{bu^2}}b+\frac1{18}[a_\eta^4]_{\widehat{bu^2}}\\
&\quad+\frac12u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&=-\frac29ia_\nu^2+\frac1{12}s_\nu^2+\frac4{15}\theta_\varrho^2-\frac7{90}(\nu\varrho x)^2+\frac1{30}(atu)^2+\frac2{27}i^2\cdot u_x^2-\frac1{36}J\cdot u_x^2,
\end{aligned}
\]

\[
\begin{aligned}
\text{According to c)}\quad
\theta_\eta^3H_\vartheta:
 a_\eta^3(Hab)(bHu)&=\frac12(atu)^2
=\theta_\eta^2H_\vartheta(\theta Hu)(\vartheta\eta x)+\frac14H_\nu^2(\nu\eta x)^2\\
&\quad+\frac12\theta_\eta^2H_\vartheta^2
=\frac32\theta_\eta^2H_\vartheta^2+\theta_\eta^3H_\vartheta-u_x\cdot[a_\eta^2(aHu)^2]b^3\\
&\quad+\frac14H_\nu^2(\nu\eta x)^2.
\end{aligned}
\]

\[
\begin{aligned}
\theta_\eta^3H_\vartheta&=-\frac23i\cdot a_\nu^2+\frac5{12}s_\nu^2+\frac12(\nu\R x)^2-\frac12(atu)^2\\
&\quad+\frac4{27}i^2\cdot u_x^2-\frac1{12}J\cdot u_x^2.
\end{aligned}
\]
By c)
\[
\begin{aligned}
\theta_\eta^4&=\frac49ia_\nu^2-\frac16s_\nu^2+\frac{16}{15}\theta_\R^2\\
&\quad-\frac{14}{45}(\nu\R x)^2+\frac2{15}(atu)^2.
\end{aligned}
\]
By g), from the two values for $\theta_\eta^2H_\vartheta^2$:
\[
\tag{15.}
\begin{aligned}
s_\vartheta^2(\theta su)^2
&=\frac23s_\nu^2-2(atu)^2+2(\nu\R x)^2-\frac19Ju_x^2\\
&=\frac89ia_\nu^2+\frac8{15}\theta_\R^2-\frac{14}{15}(atu)^2+\frac{38}{45}(\nu\R x)^2-\frac4{27}i^2u_x^2.
\end{aligned}
\]
By g), from the two values for $\theta_\eta^3H_\vartheta$:
\[
\tag{16.}
s_\nu^2=\frac43ia_\nu^2+\frac45\theta_\R^2+\frac85(atu)^2-\frac{26}{15}(\nu\R x)^2+\frac16Ju_x^2-\frac29i^2u_x^2.
\]
Formula (16.) is the basis for reducing the modulus $(ss'u)^4$, \NFolio{2}{59}formula (13.) for reducing the system of $s$. (\S~17.)

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $a_\nu(j\nu x)^3$, $\theta_\eta H_\vartheta$, $\theta_\eta^2(\vartheta\eta x)$, $\theta_\eta^2(\theta Hu)^2$ are reducents; $a_\nu(j\nu x)^2$, $H_\vartheta$ and $H_\vartheta^2$ are decomposable forms.

2) The form $j(\nu)=g=(\nu\eta x)^4H_x^2$ of System II is reducible.

3) Since the only contragredient form $g$ turns out to be reducible, $\nu$ never enters into convolution with System I in powers or in products with forms of its own system.

$\theta$ enters into convolution in products or powers only when taken as a contravariant, and likewise $H$ only when taken as a covariant (cf. \S~13 B).

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~12.}\quad\emph{Forms of the seventh order.}
\end{center}\nopagebreak[4]
\[
\text{Convolution of }\left\{\begin{array}{l}
\theta\cdot K\text{ with }\nu,\\
K,j,\A\text{ with }H,\\
f\text{ with }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c|c|c|c@{}}
&\cdot&\cdot&(KHu)^2&\cdot\\
&\cdot&K_\eta&\cdot&K_\eta(KHu)^2\\
\text{B)}&(k\eta x)^2&\cdot&K_\eta^2&\cdot\\
&(k\eta x)^3&H_k(k\eta x)^2,\ K_\eta(k\eta x)^2&\cdot&\cdot\\
&\cdot&K_\eta(k\eta x)^3&\cdot&\cdot
\end{array}\, ,
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(j\eta x)&H_j&\cdot&\text{D)}&(\A Hu)\\
&\cdot&H_j(j\eta x)&H_j^2,&&\A_\eta,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&(aLu)^2&(aLu)^3&\cdot\\
\text{E)}&a_l&\cdot&a_l(aLu)^2&a_l(aLu)^3\\
&\cdot&a_l^2&\cdot&\cdot
\end{array}\, .
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) $(\vartheta\cdot k,\nu,x)^4$ decomposes as a single transvectant over the decomposable form $(\vartheta^2\nu x)^4$.

\noindent B) Form sequence $H_kK_\eta$: reducent $H_\vartheta\theta_\eta$.

Form sequence $K_\eta^2(KHu)$: reducent $a_\eta^2(aHu)$.

Form sequence $K_\eta^2(k\eta x)$: reducent $\theta_\eta^2(\vartheta\eta x)$.

The \NFolio{2}{60}double reduction of the form sequence $K_\eta^3$ that follows from this leads to the reduction of the higher form sequence $(j\eta x)^3$.

$(KHu)$, $(k\eta x)$, $K_\eta(k\eta x)$ are decomposable forms by \S~3.

$H_k(KHu)$ and $K_\eta(KHu)$ decompose, because they arise by a single convolution with the decomposable form $K_\nu(k\nu x)$ and the functional determinant
\[
K_\nu^2\equiv\theta_\nu^2(a\theta u)\equiv a_\nu^2(a\theta u)\modu{\nu^2}.
\]
To the double representation of $K_\nu^2$ there corresponds a relation between decomposable forms. We get:
\[
\begin{aligned}H_k(KHu)&=2K_{\nu_1}(\nu\nu_1k)=2\theta_{\nu_1}(\nu\nu_1\widehat{a\theta})\\
&=2\theta_\nu^2\cdot a_\nu-a_\nu^2\cdot\theta_\nu+f\cdot\theta_\eta(\theta Hu)^2-f\cdot \nu\cdot\theta_\nu^3\quad(\text{product theorem})\modu{(\nu^3)},\end{aligned}
\]
\[
\begin{aligned}
K_\eta(KHu)&=-K_\nu^2(\nu\nu_1x)
=-a_\nu^2(a\theta u)(\nu\nu_1x)=-\theta_\nu^2(a\theta u)(\nu\nu_1x)\\
&=a_\eta(aHu)^2\cdot\theta+a_\nu^2\cdot\theta_\nu
=-\theta_\eta(\theta Hu)^2\cdot f-\theta_\nu^2\cdot a_\nu.
\end{aligned}
\]
\par\smallskip\noindent
\begin{minipage}[c]{4.8em}
\centering (17.)\srcfnmark{*)}
\end{minipage}%
\begin{minipage}[c]{\dimexpr\linewidth-4.8em\relax}
\centering
\(\displaystyle
0=a_\nu^2\cdot\theta_{\nu_1}+\theta_\nu^2\cdot a_{\nu_1}+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\modu{(\nu^3)}.
\)
\end{minipage}
\par\smallskip
\srcfntext{*)}{Products in which one of the forms is a contravariant, such as $f\cdot\theta_\nu^3\cdot\nu$ here, are left out of all relations between decomposable forms, because they have no bearing on the use of the formulas for system $s_{IV}$.}
The forms $H_k$, $H_k(k\eta x)$, $H_k^2$, $H_k^2(k\eta x)$ decompose, because they arise by a single convolution with the decomposable forms $H_\vartheta$ and $H_\vartheta^2$ (cf. \S~3. 2), a) and b)).

We have
\[
H_k=H_\vartheta(a\theta u)\sim [H_\vartheta]_{\widehat{ua}}-f\cdot H_\vartheta(\theta Hu)
\]
(specialization $y=\widehat{uv}$ of 2)a).
\[
H_k(k\eta x)=H_\vartheta a_\eta-H_\vartheta\theta_\eta\cdot f,
\qquad
H_\vartheta a_\eta=\frac54[H_\vartheta]a-\frac14H_\vartheta a_\vartheta
\quad(\S~3. 2)b),
\]
\[
H_\vartheta^2(a\theta u)=[H_\vartheta^2]_{\widehat{ua}},
\qquad
H_\vartheta^2a_\eta=[H_\vartheta^2]a=H_k^2(k\eta x)+H_\vartheta^2\theta_\eta\cdot f.
\]

\noindent C) \NFolio{2}{61}Form sequence $(j\eta x)^3$: reducible by double reduction of the form sequence $K_\eta^3$ as in B), starting from:
\[
\begin{aligned}
0&=a_\eta^3(a\theta u)=\theta_\eta^3(a\theta u)
=\{\theta_\eta+(\widehat{a\theta}\eta x)\}^3(a\theta u)-\theta_\eta^3(a\theta u)\\
&=\frac12(j\eta x)^3\modu{(\nu^3,s,\R,t,i,J)}.\qquad(\text{Cf. \S~5 end.})
\end{aligned}
\]
The analogous starting point applies all the way to the final form of the form sequence:
\[
0=H_\vartheta^2(\widehat{a\theta}\eta x)a_\eta^3
=H_\vartheta^2(\widehat{a\theta}\eta x)\theta_\eta^3=\frac12H_j^2(j\eta x)^4\modu{(\nu^3,s,\R,t,i,J)}.
\]
Form $(j\eta x)^2$: decomposes 1) by \protect\Example{75}polarizing the relation for the decomposable form $H_\vartheta^2$ twice ((12.) b);

2) by calculating the product $a_\nu\cdot\theta_\nu^3$ directly, which also makes the higher form $(\A Hu)^2$ decompose. We get:
\[
\tag{18.}
\left.\begin{array}{ll}
\text{a)}&\dfrac13(\A Hu)^2+\dfrac13(j\eta x)^2=\theta_\nu^2a_{\nu_1}^2,\\[0.6em]
\text{b)}&(j\eta x)^2=\dfrac43\theta_\nu^3a_{\nu_1},
\end{array}\right\}\modu{(\nu^3,s,\R,t,i,J)}.
\]
starting from:
\[
\begin{aligned}
H_\vartheta^2(a\theta u)^2=\frac13(\A Hu)^2
&=2\theta_\eta^2(a\theta u)(aHu)+\theta_\nu^2\cdot a_{\nu_1}^2\quad(\text{product theorem})\\
&=(a\theta u)(aHu)\{a_\eta-(\widehat{a\theta}\eta x)\}^2+\theta_\nu^2\cdot a_{\nu_1}^2,
\end{aligned}
\]
\[
\begin{aligned}
a_{\nu_1}\cdot\theta_\nu^3
&=-(a\widehat{\nu\nu_1}u)\theta_\nu^2(\theta\widehat{\nu\nu_1}u)-\frac12(a\widehat{\nu\nu_1}u)\theta_\nu\theta_{\nu_1}(\theta\widehat{\nu\nu_1}u)\\
&=-\frac32\theta_\eta^2(\theta Hu)(aHu)=-\frac32\theta_\eta^2(\theta Hu)(a\theta u)\\
&=-\frac32(a_\eta-(\widehat{a\theta}\eta x))^2\{(aHu)-(a\theta u)\}(a\theta u).
\end{aligned}
\]

\noindent D) Form sequence $\A_\eta(\A Hu)$: reducent $\A_\nu^2$.

$(\A Hu)^2$ is a decomposable form \NFolio{2}{62}by C).

\noindent E) Form sequence $a_l^2(aLu)$: reducent $a_\eta^2(aHu)$. The forms $(aLu)$ and $a_l(aLu)$ decompose as transvectants over functional determinants, by \S~3.

\noindent F) Form sequence $a_\sigma^3$: reducent $a_\eta^3$.

Forms $a_\sigma^2$ and $a_\sigma^3$: reducents $a_\nu^3$ and $a_\eta^3$ by double reduction of the corresponding expressions
\[
H_\nu a_\nu^3\quad\text{and}\quad H_\nu a_\eta^3,
\qquad
H_\nu a_\nu^3a_\eta\quad\text{and}\quad H_\nu a_\eta^4
\]
(cf. \S~10, C), reduction of $\A_\nu^2$ and $\A_\nu^3$).

This gives, once (16.) is taken into account, a reduction for the higher forms $a_\nu s_\nu(asu)^2$, $a_\nu^2s_\nu(asu)^2$ and for forms in the symbols $\R,t$ ($a_\nu a_\varrho^2$):
\[
\tag{19.}
\left.\begin{array}{rcl}
a_\nu s_\nu(asu)^2&=&\dfrac13 i\theta_\nu^2-\dfrac1{18}iH,\\[0.5em]
a_\nu^2s_\nu(asu)^2&=&0,
\end{array}\right\}\modu{(\R,t)}.
\]
Form $a_\sigma$: decomposes by polarizing (12.)b or, more briefly, by expanding the product $a_\nu^2\cdot\theta_\nu^3$ directly, starting from:
\[
a_\nu^2\cdot\theta_{\nu_1}^3=a_\nu^2\theta_{\nu_1}\{a_{\nu_1}-(\widehat{a\theta}\nu_1x)\}^2
=-2a_\eta(aHu)(a\theta H)(\widehat{a\theta}\eta x)+(\widehat{a\theta}\nu_1x)^2a_\nu^2\theta_{\nu_1}
\]
\NFolio{2}{63}and taking into account the reduction of $H_j\Sic{10}(j\eta x)^2$ (C):
\[
\tag{20.}a_\sigma=2a_\nu^2\cdot\theta_{\nu_1}^3\modu{(s,\R,t,i)}.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $(j\eta x)^3$, $\A_\eta(\A Hu)$, $a_\sigma^2$ are reducents; $(j\eta x)^2$, $(\A Hu)^2$, $a_\sigma$ are decomposable forms.

2) $f$ enters into convolution with $L$ only in products with contragredient forms; $f$, and so $K$ and $N$ as well, does not enter into convolution with $\sigma$ at all, and consequently not with $(\nu\sigma x)$ either. $j$ enters into convolution with $H$ and $L$ only in products with contragredient forms, and $\A$ not at all in products (this follows from $\A_\eta(\A Hu)$ and $(\A Hu)^2$). Likewise $\sigma$, and consequently $(\nu\sigma x)$, does not enter into convolution in products with any form of System I. Taking into account the consequences in \S~11, the only products left in System II are powers of $H$ and products of $H$ with $L$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~13.}\quad\emph{Forms of the eighth order (System III).}
\end{center}\nopagebreak[4]\[
\text{Convolution of }\left\{\begin{array}{l}
\A\cdot j\text{ with }\nu,\\
\theta^2,
 f\cdot j,
 N\text{ with }H,\\
\theta\text{ with }L,\sigma.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad\qquad}r@{\quad}c@{\qquad}c@{}}
\text{A)}&\A_\nu(j\nu x),&\text{B)}&(\vartheta^2\eta x)^3&\cdot\\
&&&(\vartheta^2\eta x)^4&H_\vartheta(\vartheta^2\eta x)^3,\ \theta_\eta(\vartheta^2\eta x)^3,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.28}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad\qquad}r@{\quad}c@{}}
\text{C)}&(aHu)H_j&\cdot&\text{D)}&H_n;\ N_\eta,\\
&\cdot&a_\eta(aHu)H_j,&&
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.30}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}c@{\qquad}c@{\qquad}c@{}}
&\cdot&\cdot&(\theta Lu)^2&(\theta Lu)^3&\cdot\\
&\cdot&\theta_l&\cdot&L_\vartheta(\theta Lu)^2,\ \theta_l(\theta Lu)^2&\theta_l(\theta Lu)^3\\
\text{E)}&(\vartheta lx)^2&\cdot&\theta_l^2&\cdot&\cdot\\
&\cdot&\theta_l(\vartheta lx)^2&\cdot&\cdot&\cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

\noindent A) $\A_\nu(j\nu x)^3$: reducent $a_\nu(j\nu x)^3$.

$\A_\nu(j\nu x)^2$ is reducible by the decomposable form $a_\nu(j\nu x)^2$ as in \S~3. 2)b, taking into account the reducent $\theta_{\vartheta'}$. For \S~11 B) gives:
\[
\frac3{10}\A_\nu(j\nu x)^2+\frac35a_\nu(j\nu\vartheta)a_\vartheta(j\nu x)
+\frac1{10}a_\nu(j\nu\vartheta)^2
=\frac35\theta_\nu^3\cdot\theta_{\vartheta''}^{\prime2}+\frac25\theta_\nu^3\theta_{\vartheta''}\theta_{\vartheta''}'.
\]
(Reducents $a_j$ \NFolio{2}{64}and $\theta_{\vartheta'}$.)

\noindent B) The forms $H_\vartheta(\vartheta'\eta x)^2$, $H_\vartheta^2(\vartheta'\eta x)$, $H_\vartheta^2(\vartheta'\eta x)^2$ decompose, since they arise by successive single convolutions with the decomposable forms $H_\vartheta$ and $H_\vartheta^2$, or with $H_\vartheta a_\eta$ and $H_\vartheta^2a_\eta$, as in \S~3. 2)b) and by the relation
\[
H_\vartheta(\vartheta'\eta x)^2=2H_\vartheta a_\eta^2\cdot f-2H_\vartheta a_\eta b_\eta.
\]

\noindent C) Form sequence $a_\eta(j\eta x)^2$: reducents $a_j$ and $(j\eta x)^3$.

The form $a_\eta(j\eta x)$ decomposes: reducent $a_j$ and a single convolution with the decomposable form $(j\eta x)^2$ as in \S~3, 2)a (specialization $y=uv$).

The form $a_\eta H_j$ decomposes: 1) by a single convolution with the decomposable form $a_\nu(j\nu x)^2$;

2) by a special twofold convolution with the decomposable form $(j\eta x)^2$; this gives a relation between decomposable forms.

From $a_\nu(j\nu x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu+2a_\eta H_j\modu{(s,\R,t,i,J)}.
\]
From $(j\eta x)^2$:
\[
0=\theta_\nu^3\cdot\theta_\nu-\frac32a_\eta H_j\modu{(s,\R,t,i,J)}
\]
(products with contravariants have been left out), starting from
\[
0=\frac12a_\nu(abu)^2\theta_\nu^3
+\frac12a_\nu(abu)\theta_{\nu_1}^3(\theta bu)
-\frac34(\widehat{j\eta}bu)^2+\frac34H_j(\widehat{j\eta}bu)
-\frac18f\cdot H_j^2
\]
and interchanging the symbols in $a_\nu(abu)(\theta bu)\theta_{\nu_1}^3$.

\noindent D) Form sequence $N_\eta(NHu)$: reducent $\A_\nu^2$.

$(NHu)$, $(n\eta x)$, $N_\eta(n\eta x)$, $H_n(NHu)$ are decomposable forms (cf. \S~12 B); $(NHu)^2$ decomposes by a single convolution with the form $(\A Hu)^2$.

\noindent E) Form sequences $\theta_lL_\vartheta$, $\theta_l^2(\theta Lu)^2$, $\theta_l^2(\vartheta lx)$:

Reducents: $\theta_\eta H_\vartheta$, $\theta_\eta^2(\theta Hu)^2$, $\theta_\eta^2(\vartheta\eta x)$.

The forms $(\theta Lu)$, $(\vartheta lx)$, $L_\vartheta$, $L_\vartheta(\theta Lu)$, $\theta_l(\theta Lu)$, $L_\vartheta(\vartheta lx)$, $\theta_l(\vartheta lx)$, $L_\vartheta^2$, $L_\vartheta^2(\theta Lu)$, $\theta_l^2(\theta Lu)$ decompose. (They are dual to the decomposable forms in \S~12 B.)

\noindent F) Form sequence $\theta_\sigma(\vartheta\sigma x)$: reducent $a_\sigma^2$.

The forms $(\vartheta\sigma x)$ and $(\vartheta\sigma x)^2$ decompose, since they arise by a single convolution with the decomposable form $a_\sigma$; $\theta_\sigma$, which arises by twofold convolution, decomposes, since for the form sequence we have
\[
a_\nu^2(a\theta u)\theta_{\nu_1}^3\equiv H_j^2(j\eta x)\equiv0\;\text{modulo }(s,\R,t,i,J);
\]
thus
\[
\theta_\sigma=a_\sigma(abu)^2=a_\nu^2(abu)^2\cdot\theta_\nu^3.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

Neither $\theta^3$ nor $\theta^2K$ \NFolio{2}{65}enters into convolution with $H$; $\theta$ enters into convolution with $L$ in powers or products only when taken as a contravariant, and does not enter into convolution with either $\sigma$ or $(\nu\sigma x)$ at all.

$N$ does not enter into convolution in products with any form of System II, nor does it enter into convolution with powers or products of forms of System II. Taking into account the consequences of the preceding sections, the only products left in System I are the products $f\cdot j$, $\A\cdot j$, powers of $\theta$, and products of the form $\theta\cdot K$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~14.}\quad\emph{Forms of the ninth order (System III).}
\end{center}\nopagebreak[4]\[
\text{Convolution of }\left\{\begin{array}{l}
\theta\cdot K\text{ with }H,\\
K,j,\A\text{ with }L,\\
j,\A\text{ with }\sigma,\\
f\text{ with }H^2.
\end{array}\right.
\]

\noindent\NFolio{2}{66}\emph{Irreducible forms:}
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\hspace{1.52em}}c@{\qquad\qquad}r@{\quad}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{\hspace{1.52em}}c@{}}
&&&&\cdot&\cdot&\cdot&(KLu)^3&\cdot\\
\text{A)}&(\vartheta\cdot k,\eta,x)^4&\cdot&\text{B)}&\cdot&\cdot&\cdot&\cdot&K_l(KLu)^3\\
&\cdot&H_k(\vartheta\cdot k,\eta,x)^4,&&\cdot&\cdot&K_l^2&\cdot&\cdot\\
&&&& (klx)^3&\cdot&\cdot&\cdot&\cdot\\
&&&&\cdot&K_l(Klx)^3&\cdot&\cdot&\cdot,
\end{array}
\]
\[
\NoetherNewcommand{\arraystretch}{1.35}
\begin{array}{@{}r@{\quad}c@{\qquad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}r@{\quad}c@{\qquad}c@{}}
\text{C)}&L_j&\cdot&\text{D)}&\A_l,&\text{E)}&(j\sigma x),&\text{G)}&(aH^2u)^3&(aH^2u)^4\\
&\cdot&L_j^2,&&&&&&\cdot&a_\eta(aH^2u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) The forms $H_\vartheta(k\eta x)^3$, $H_\vartheta^2(k\eta x)^2$, $H_\vartheta^2(k\eta x)^3$ decompose, since they arise by successive single convolutions with decomposable forms.

B) Form sequences $K_lL_k$, $K_l^2(KLu)$, $K_l^2(klx)$:

Reducents: $\theta_\eta H_\vartheta$, $a_\eta^2(aHu)$, $\theta_\eta^2(\vartheta\eta x)$.

The forms $K_l$, $K_l(KLu)$, $K_l(klx)$, $(KLu)^2$, $(klx)^2$ decompose as transvectants over functional determinants (\S~3).

The forms $L_k$, $L_k(KLu)$, $L_k(KLu)^2$, $L_k(klx)$, $L_k(klx)^2$, $L_k^2$, $L_k^2(KLu)$, $L_k^2(klx)$, $L_k^3$, $K_l(KLu)^2$, $K_l(klx)^2$ decompose, since they arise by a single convolution with the decomposable forms
\[
L_\vartheta,
\ H_k(KHu),
\ L_\vartheta(\vartheta lx),
\ H_k^2,
\ L_\vartheta^2,
\ L_\vartheta^2(\theta Lu),
\ K_\eta(KHu),
\ \theta_l(\vartheta lx),
\]
as in \S~3. 2), a) and b).

C) Form sequence $(jlx)^3$: reducent $(j\eta x)^3$.

The forms $(jlx)^2$ and $L_j(jlx)$ arise by a single convolution with the decomposable form $(j\eta x)^2$.

D) Form sequence $\A_l(\A Lu)$: reducent $\A_\nu^2$.

Forms $(\A Lu)^2$, $(\A Lu)^3$: single convolution with the decomposable form $(\A Hu)^2$.

E) Form sequence $(j\sigma x)^2$: reducent $a_\sigma^2$ by replacing $j$ with lower forms of the form sequence (\S~5):
\[
a_\sigma^2(a\theta u)^2=\frac13(j\sigma x)^2\ldots,
\qquad
a_\sigma^2(\widehat{a\theta}\sigma x)^2\Sic{11}=\frac13(j\sigma x)^4.
\]
F) Form sequence $\A_\sigma^2$: reducent $a_\sigma^2$.

Form $\A_\sigma$: reducent $a_\sigma^2$ by replacing $\A$ with lower forms of the form sequence:
\[
a_\vartheta a_\sigma^2=\frac23\A_\sigma\modu{\nu}.
\]

\noindent\emph{Consequences:} Only the form $j$ enters into convolution with $\sigma$ and $(\nu\sigma x)$\NFolio{2}{67}.

$N$ does not enter into convolution with $L$, since the form $N_l$ corresponding to $\A_l$ decomposes.

\Needspace{11\baselineskip}
\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~15.}\quad\emph{Forms of the tenth order (System III).}
\end{center}\nopagebreak[4]
\[
\text{Convolution of }\left\{\begin{array}{l}
\theta^2,
\ f\cdot j\text{ with }L,\\
\theta\text{ with }H^2.
\end{array}\right.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta^2lx)^4&\cdot\\ \cdot&
\theta_l(\vartheta^2lx)^4,\end{array}&
\text{B)}&\begin{array}{cc}(aLu)^2L_j&\cdot\\ \cdot&
a_l(aLu)^2L_j,\end{array}\\[0.8em]
\text{C)}&\begin{array}{ccc}(\theta H^2u)^3
&(\theta H^2u)^4&\cdot\\ \cdot
&H_\vartheta(\theta H^2u)^3,
&\theta_\eta(\theta H^2u)^3.\end{array}
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) and B): The remaining forms decompose by single convolution with decomposable forms.

C) The remaining forms decompose by the argument dual to that of \S~13 B).

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

$\theta^2\cdot K$ does not enter into convolution with $L$; likewise $H^2L$ does not enter into convolution with $K$. Neither $H^3$ nor $H^2L$ enters into convolution with $\theta$. This proves the scheme for convolution in \S~7.

\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{68}\textbf{\S~16.}\quad\emph{Forms of the 11th, 12th, 13th, and 15th orders (System III).}
\end{center}\nopagebreak[4]

\noindent\emph{11th order.}
\[
\text{Convolution of }\left\{\begin{array}{l}
\theta\cdot K\text{ with }L,\\
K,j\text{ with }H^2,\\
j\text{ with }(\nu\sigma x),\\
f\text{ with }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\quad}l@{\qquad}c@{\quad}l}
\text{A)}&\begin{array}{cc}(\vartheta\cdot k,l,x)^5&\cdot\\ \cdot&
\theta_l(\vartheta\cdot k,l,x)^5,\end{array}&
\text{B)}&\begin{array}{cc}(KH^2u)^4&\cdot\\ \cdot&
K_\eta(KH^2u)^4,\end{array}\\[0.8em]
\text{C)}&(\nu\sigma j),&
\text{D)}&(a,H\cdot L,u)^4.
\end{array}
\]

\noindent\emph{12th order.}
\[
\text{Convolution of }\left\{\begin{array}{l}
\theta^3\text{ with }L,\\
\theta\text{ with }H\cdot L.
\end{array}\right.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\text{E)}\ (\vartheta^3lx)^6,
\qquad
\text{F)}\quad\begin{array}{cc}(\theta,H\cdot L,u)^4&\cdot\\
\cdot&L_\vartheta(\theta,H\cdot L,u)^4\Sic{12}.\end{array}
\]

\noindent\emph{13th order.}
\[
\text{Convolution of }K\text{ with }H\cdot L.
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\text{G)}\quad\begin{array}{cc}(K,H\cdot L,u)^5&\cdot\\
\cdot&K_\eta(K,H\cdot L,u)^5.\end{array}
\]

\noindent\emph{15th order.}
\[
\text{Convolution of }K\text{ with }H^3\Sic{13}.
\]
\noindent\emph{Irreducible form:}
\[
\text{H)}\ (KH^3u)^6.
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

Forms $H_{j^3}^2$, $H_{j^4}^2$. Reducent $L_j^3$, from the relation
\[
(\nu lx)L_x^3=-\frac12H^2\modu{(\sigma,s)}.
\]
The remaining forms decompose or are reducible by the reasoning of the preceding sections.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

By the scheme \NFolio{2}{69}for convolution in \S~7 and the consequences of \S\S~8 to 15, this exhausts the irreducible forms of System III (117 forms).

\par\Needspace{10.5\baselineskip}\begin{center}
{\Large\bfseries Chapter IV.\quad The relatively complete system mod $(\varrho,t)$.}
\end{center}\nopagebreak[4]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~17.}\quad\emph{Reduction of the modulus $(ss'u)^4$ and of the system of $s$.}
\end{center}\nopagebreak[4]

To construct the next higher relatively complete system, we follow \S~7 and form the system of $s$ with respect to the next modulus
\[
\nu(s)=(ss'u)^4,
\]
and take its convolution with the forms of the relatively complete system mod $s$. We will show that if we introduce the modulus $(\varrho,t)$ as a higher modulus,
\[
\begin{array}{ll}
\text{A)}&\text{the modulus }(ss'u)^4\text{ becomes reducible,}\vphantom{\dfrac11}\\
\text{B)}&\text{the system of }s\text{ consists of the single form }s.
\end{array}
\]

A) The reduction of the modulus $(ss'u)^4$ follows at once from the reducent $s_\nu^2$ found by formula (16.) in \S~11. From
\[
 s_\nu^2=\frac43 i a_\nu^2+\frac45\theta_\varrho^2+\frac85(atu)^2-
 \frac{26}{15}(\nu\varrho x)^2+\frac16J\cdot u_x^2-
 \frac29i^2\cdot u_x^2
\]
we get, by polarizing $x$ in the direction of $\nu_1$:
\srcnumdisplay{(21.)\srcfnmark{*)}}{%
\begin{aligned}
(ss'u)^4&=-\frac23J\cdot \nu+6s_\nu^2s_{\nu_1}^2\\
&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2+
\frac{48}{5}a_\nu^2(atu)^2-
\frac{52}{5}H_\varrho^2+
\frac43i\cdot(asu)^4+\frac13J\cdot \nu-
\frac49i^2\cdot \nu,
\end{aligned}
}
\noindent and with it the reduction of the modulus $(ss'u)^4$.

\srcfntext{*)}{With formula (10.)c, formula (21.) gives the relation between the three invariants of order 9 that was mentioned in the note to the introduction:
\srcnumdisplay{(22.)}{%
\begin{aligned}
(ass')^4&=\frac{24}{5}\theta_\nu^2\theta_\varrho^2a_\nu^2a_\vartheta^2+
\frac{48}{5}a_\nu^2b_\nu^2(tab)^2-
\frac{52}{5}H_\varrho^2a_\eta^4+
\frac53J\cdot i-\frac49i^3,\\
(ass')^4&=\frac{24}{5}a_\varrho^2a_{\varrho'}^2-
\frac{12}{5}t_\varrho^2+\frac53J\cdot i-\frac49i^3.
\end{aligned}
}
}

B) The reduction of
\[
Z=(ss'u)^2=\theta(s),
\]
and hence of the system of $s$, follows by replacing the form $Z$ with the lower form $g_\nu^2$ as in formula (8.)b, \S~7, and taking the relation
\[
 s_\eta^2=s_\nu^2(\nu\nu_1x)^2-\frac13Z
\]
into account. \NFolio{2}{70}By formula (13.) of \S~11 the form $g_\nu^2$ has the reducent $s_\nu^2$ as a factor. By formulas (8.) and (16.) we get:
\[
 g_\nu^2=-Z+\frac{14}{5}ia_\eta^2+\frac{14}{15}i(asu)^2
 \modu{(\varrho,t)};
\]
by formulas (13.), (14.), (15.), (16.):
\[
\begin{aligned}
g_\nu^2&=2[s_\vartheta^2]_{\nu^2}-\frac43 i\A_\nu^2
      =2s_\vartheta^2s_\nu^2-\frac65[s_\vartheta^2(\theta su)^2]\widehat{\nu x}^{2}
        -\frac43i\A_\nu^2\\
&=\frac45i\cdot a_\eta^2-\frac25i\cdot(asu)^2+\frac13J\cdot\theta
\modu{(\varrho,t)};
\end{aligned}
\]
hence
\[
\tag{23.}
 Z=2i\cdot a_\eta^2+\frac43i\cdot(asu)^2-\frac13J\cdot\theta
 \modu{(\varrho,t)}.
\]

The relatively complete system mod $((ss'u)^4,\varrho,t)$ thus becomes a relatively complete system mod $(\varrho,t)$, and transvection of this system over the known system of two quadratic forms gives the absolutely complete system. To construct the relatively complete system mod $(\varrho,t)$, since by formula (23.) the system of $s$ reduces to the form $s$, we must take the transvection of the relatively complete system mod $(s,\varrho,t)$ over $s$ and powers of $s$. It will turn out that powers of $s$ enter into convolution only with System I.

By ``higher \NFolio{2}{71}forms'' among forms of the same order and degree, we mean those that arise by convolution with $s$ from higher forms of the relatively complete system mod $(s,\varrho,t)$, taking convolution with $s$ to be only a polarization of the original forms. This uniquely fixes the sequence of the individual forms [cf. \S~1. Form sequences 2)]. For example: \begingroup\postdisplaypenalty=10000\relax
\[
(\theta_\eta(\theta Hu),s,u)^2\text{ is higher than }s_\eta((\theta Hu)^2,s,u)\srcfnmark{*)},
\]
\srcfntext{*)}{For brevity of notation we include the term of the transvectant, rather than the full transvectant $[(\theta Hu)^2]_{\widehat{su}}s$, as a form of the system. When writing down formulas we replace all transvectants by their initial terms; for example, $(\theta_\eta(\theta Hu),s,u)^2$ by $\theta_\eta(\theta Hu)(\theta su)^2$.}\endgroup
\[
(\theta_\eta(\theta Hu)^2,s,u)\text{ is higher than }(\theta_\eta(\theta Hu),s,u)^2.
\]

We divide the resulting system into four subsystems:
\[
\begin{array}{ll}
\text{System }s_I:&\text{obtained by convolution of }s\text{ and powers of }s\text{ with System I;}\vphantom{\dfrac11}\\
\text{System }s_{II}:&\text{obtained by convolution of }s\text{ with System II;}\vphantom{\dfrac11}\\
\text{System }s_{III}:&\text{obtained by convolution of }s\text{ with the individual forms}\\
&\text{(without products) of System III and with products of one}\\
&\text{form each from Systems I and II;}\vphantom{\dfrac11}\\
\text{System }s_{IV}:&\text{obtained by convolution of }s\text{ with products of one form each}\\
&\text{from Systems I and III, II and III, III and III.}
\end{array}
\]
Note also that from now on all formulas are to be understood mod $(\varrho,t)$, and from formula (27.) on mod $(\varrho,t,i,J,\text{ higher forms})$, without this being stated each time.

For the reduction we collect the formulas found earlier:
\[
\tag{24.}
\begin{aligned}
s_\nu^2&=\frac43ia_\nu^2+\frac16J\cdot u_x^2-\frac29i^2\cdot u_x^2,
& s_\nu^3&=\frac13J\cdot u_x,
& s_\nu^4&=J,\\[0.3em]
g&=2s_\vartheta^2-\frac43i\A,
& s_\vartheta^2(\theta su)&=0,\\[0.3em]
s_\vartheta^2(\theta su)^2&=\frac89i\cdot a_\nu^2-\frac4{27}i^2\cdot u_x^2,\\[0.3em]
Z&=2i\cdot a_\eta^2+\frac43i(asu)^2-\frac13J\cdot\theta,\\[0.3em]
g_\nu&=-s_\eta+u_x\left\{2ia_\eta^2-\frac23i(asu)^2+\frac23J\cdot\theta\right\},\\[0.3em]
g_\nu^2&=\frac45ia_\eta^2-\frac25i(asu)^2+\frac13J\cdot\theta,
&g_\nu^3&=0,
&g_\nu^4&=0.
\end{aligned}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}
\[
 s_\nu^2,
\quad s_\vartheta^2(\theta su),
\quad s_\vartheta^2s_\nu,
\quad s_\vartheta^2\theta_\nu
\]
are reducents.

\begingroup
\abovedisplayskip=6.7pt plus 2pt minus 3pt
\belowdisplayskip=6.7pt plus 2pt minus 3pt
\belowdisplayshortskip=5pt plus 2pt minus 2pt
\par\Needspace{5.8\baselineskip}\begin{center}
\leavevmode\NFolio{2}{72}\textbf{\S~18.}\quad\emph{System $s_I$.}
\end{center}\nopagebreak[4]

\[
\text{Convolution of}\quad
\left\{\begin{array}{l}
s\text{ with } f;\ \theta;\ K,j,\A;\ f\cdot j,N;\ \A\cdot j,\\
s^2\text{ with }\theta,K.
\end{array}\right.
\]

\noindent\emph{Irreducible forms.}

\noindent Order 5:
\[
(asu);\qquad (asu)^2;\qquad (asu)^3;\qquad (asu)^4.
\]

\noindent Order 6:
\[
\begin{array}{cccc}
(\theta su)&(\theta su)^2&(\theta su)^3&(\theta su)^4\\
s_\vartheta&s_\vartheta(\theta su)&s_\vartheta(\theta su)^2&s_\vartheta(\theta su)^3\\
\cdot&s_\vartheta^2&\cdot&\cdot
\end{array}
\]

\noindent Order 7:
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\cdot&(Ksu)^2&(Ksu)^3&(Ksu)^4\\
\text{A)}\ s_k&s_k(Ksu)&s_k(Ksu)^2&s_k(Ksu)^3\\
\cdot&s_k^2&\cdot&\cdot
\end{array}
\qquad
\begin{array}{l}
\text{B)}\ s_j,\\[0.4em]
\text{C)}\ (\A su),\ (\A su)^2.
\end{array}
\]

\noindent Order 8:
\[
\begin{array}{ll}
\text{A)}\ s_j(asu),\ s_j(asu)^2,\ s_j(asu)^3,
&
\text{B)}\ \begin{array}[t]{cc}
\cdot&(Nsu)^2\\
s_n&s_n(Nsu).
\end{array}
\end{array}
\]

\noindent Order 10:
\[
\text{A)}\ s_j(\A su),\qquad \text{B)}\ s_\vartheta(\theta s'u)^4.
\]

\noindent Order 11:
\[
\begin{array}{cc}
(Ks^2u)^6&\cdot\\
s_k(Ks^2u)^5&s_k(Ks^2u)^6.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

The form sequences
\[
 s_\vartheta^2(\theta su),\quad s_k^2(Ksu),\quad s_j^2,\quad (\A su)^3,
 \quad (Nsu)^3
\]
have the reducent $s_\vartheta^2(\theta su)$ \NFolio{2}{73}as a factor; for $s_j^2$ and $(\Delta su)^3$ this follows by going back from $j$ and $\Delta$ to lower forms of the form sequence:
\[
\begin{aligned}
s_\vartheta^2(\theta su)(a\theta u)^3&=-\frac12s_j^2,\\
s_\vartheta^2(\theta su)(a\theta u)^2&=\frac13(\A su)^3,\\
s_\vartheta^2(\theta su)^2(a\theta u)^2&=\frac13(\A su)^4+\frac13s_j^2.
\end{aligned}
\]
Forms $s_\vartheta^2s_{\vartheta'}$ and $s_\vartheta^2s_{\vartheta'}^2$: reducents $s_\vartheta^2(\theta su)$ and $\theta_{\vartheta'}$:
\[
\begin{aligned}
s_\vartheta^2s_{\vartheta'}&=s_\vartheta^2\theta_{\vartheta'}-s_\vartheta^2(\theta s\widehat{\vartheta' x}),\\
s_\vartheta^2s_{\vartheta'}^2&=s_\vartheta^2s_{\vartheta'}\theta_{\vartheta'}-s_\vartheta^2s_{\vartheta'}(\theta s\widehat{\vartheta' x}).
\end{aligned}
\]
Form sequence $s_j(\Delta su)^2$: reducents $\Delta_j$ and $(\Delta su)^3$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

$s$ does not enter into convolution with $f,j,\Delta,N$ in powers. $f,j,\Delta,N$ enter into convolution only in products with contragredient forms, which may still be quadratic in $x$ for products with $f$ and linear in $x$ for products with $\Delta$; that is, we have to consider the following products of forms:
\[
 f\cdot(0,\lambda),\quad f\cdot(1,\lambda),\quad f\cdot(2,\lambda),\quad
 j\cdot(\mu,0),\quad N\ \text{and}\
 \Delta\cdot(0,\lambda)\quad \Delta\cdot(1,\lambda)\quad(\lambda>0),
\]
where $(\mu,\lambda)$ \NFolio{2}{74}denotes a form of $\mu$th degree in $x$ and $\lambda$th degree in $u$.

Neither $\theta$ nor $K$ enters into convolution with $s$ or $s^2$ in powers or in products with arbitrary forms. For products with the functional determinant $K$, $K\cdot\varphi_x$ ($\varphi\ne f$ or $\theta$), we have the following relation between decomposable forms:
\[
 K\cdot\varphi_x=(a\theta u)\varphi_x=f\cdot(\varphi\theta u)-\theta\cdot(\varphi au).
\]
This proves the scheme above for convolution in System $s_I$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~19.}\quad\emph{System $s_{II}$.}
\end{center}\nopagebreak[4]

Convolution of $s$ with $\nu;\ H;\ L;\ H^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\text{Order 6} & \text{Order 8} & \text{Order 10} & \text{Order 12}\\[0.3em]
s_\nu & (Hsu)\;(Hsu)^2 & \cdot\;(Lsu)^2\;(Lsu)^3 & (H^2su)^3.\\
\cdot & s_\eta\;\cdot\,; & s_l\;\cdot\;\cdot\,; & \\
\cdot & & & \\
s_\nu^4=J; & & &
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

Form sequences $s_\eta(Hsu)$ and $s_l(Lsu)$: reducent $s_\nu^2$.

Form sequence $s_\sigma$: reducent $s_\nu^2$ from $H_\nu s_\nu^2=\dfrac23s_\sigma$.

$(H^2su)^4$ decomposes by formula (7.)a (cf. \S~11, A). Hence $(H\cdot L,s,u)^4$ decomposes.

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

$s^2$ does not enter into convolution with System II.

In products, $\nu$ enters into convolution only with contragredient forms, and $H$, taken as a covariant, with forms $(1,\lambda)$, $(2,\lambda)$, $(3,\lambda)$ ($\lambda$ arbitrary).

$\sigma$ and $(\nu\sigma x)$ do not enter into convolution \NFolio{2}{75}at all, and $L$, as a functional determinant, does not enter into convolution in products (the full transvectants over covariants of System III turn out to be reducible).

The products remaining from Systems I and II are:
\[
 f\cdot\nu,\qquad \A\cdot\nu.
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~20.}\quad\emph{Forms of the seventh order (System $s_{III}$).}
\end{center}\nopagebreak[4]

Convolution of $s$ with $f\cdot\nu$, $a_\nu$, $a_\nu^2$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{gathered}
s_\nu(asu),\quad a_\nu(asu),\quad s_\nu(asu)^2,\quad a_\nu(asu)^2,
\quad s_\nu(asu)^3,\quad a_\nu(asu)^3,\\
a_\nu s_\nu,
\quad a_\nu s_\nu(asu),
\quad a_\nu^2(asu),
\quad a_\nu^2(asu)^2.
\end{gathered}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

We will not mention the obvious reductions that follow by direct convolution with the reducents $s_\nu^2$ and $s_\eta(Hsu)$, nor the decomposition of transvectants with functional determinants.

Forms $a_\nu s_\nu(asu)^2$ and $a_\nu^2s_\nu(asu)^2$: see formula (19.), \S~12;
\[
 a_\nu s_\nu(asu)^3=a_\nu(a\widehat{\nu_1\nu_2}u)^3(\nu_1\nu_2\nu)=0.
\]
Form sequence $a_\nu^2s_\nu$: reducent $s_\vartheta^2(\theta su)$ by going back from $a_\nu^2$ to lower forms, that is, by double reduction of the expressions
\[
 s_\vartheta^2(a\theta s)(a\theta u),
 \qquad s_\vartheta^2(a\theta s)(a\theta u)^2,
\]
starting from:
\[
\begin{aligned}
s_\vartheta^2(a\theta s)(a\theta u)
&=[(a\theta u)^2]s^3+\frac15[a_\vartheta(a\theta u)^2]s^2+\frac1{60}[a_\vartheta^2(a\theta u)^2]s\\
&=\frac12a_\nu^2s_\nu-\frac23a_\nu s_\nu^2,\\
s_\vartheta^2(a\theta s)(a\theta u)^2
&=\frac45[a_\vartheta(a\theta u)^2]_{\widehat{us}}s^2+\frac{23}{180}[a_\vartheta^2(a\theta u)^2]_{\widehat{us}}s\\
&=-\frac12a_\nu^2s_\nu(asu).
\end{aligned}
\]
$(a_\nu^2b_\nu(abu)=0)$.

This gives the formulas:
\[
\tag{25.}
\begin{array}{rcl@{\qquad}rcl}
\underline{a_\nu^2s_\nu}&=&\dfrac43i\cdot a_\nu^2b_\nu,
& \underline{a_\nu s_\nu(asu)^2}&=&\dfrac13i\cdot\theta_\nu^2-\dfrac1{18}iH,\\[0.7em]
\underline{a_\nu s_\nu(asu)^3}&=&0,
& \underline{a_\nu^2s_\nu(asu)}&=&0,\\[0.7em]
\underline{a_\nu^2s_\nu(asu)^2}&=&0.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $a_\nu s_\nu(asu)^2$ and $a_\nu^2s_\nu$ are reducents.

2) We get the values of the forms $(\Delta su)^3$, $(\Delta su)^4$ found to be reducible in \S~19, and likewise those for the corresponding form sequence $(agu)^2$, \NFolio{2}{76}which gives rise to double reduction on convolution with $\nu$ through the reducent $g_\nu$:
\[
\tag{26.}
\begin{aligned}
\text{a)}\quad (\Delta su)^3&=-\frac65a_\nu^2(asu)+3a_\nu s_\nu(asu)+2i\cdot\theta_\nu(\vartheta\nu x),\\
\text{b)}\quad (\A su)^4&=-\frac25a_\nu^2(asu)^2+\frac43i\theta_\nu^2+\frac19iH.
\end{aligned}
\]

From formulas (24.) and (26.), mod $(i,J)$ (cf. p. 71):
\[
\tag{27.}
\begin{aligned}
\text{a)}\quad (agu)^2&=\frac23(\A su)^2-\frac43a_\nu s_\nu+\frac35s\cdot a_\nu^2,\\
\text{b)}\quad (agu)^3&=2a_\nu s_\nu(asu)-a_\nu^2(asu)^2,\\
\text{c)}\quad (agu)^4&=-a_\nu^2(asu)^2.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~21.}\quad\emph{Forms of the eighth order (System $s_{III}$).}
\end{center}\nopagebreak[4]

Convolution of $s$ with the forms of 4th order (System III). (\S~9).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c|c|c}
\cdot
& ((\vartheta \nu x),s,u)^2,\ (\theta_\nu su)
& \bigstar\\[0.45em]
(\vartheta \nu x)s_\nu,\ ((\vartheta \nu x)^2\Sic{14},s,u)
& ((\vartheta \nu x)^2,s,u)^2,\ \theta_\nu s_\nu\Sic{15}
& \\[0.45em]
(\vartheta \nu x)^2s_\nu & ((\vartheta \nu x)^2,s,u)s_\nu,\ (\theta_\nu(\vartheta \nu x)^2,s,u)
&
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar
& ((\vartheta \nu x),s,u)^3,\ (\theta_\nu su)^2
& ((\vartheta \nu x),s,u)^4,\ (\theta_\nu su)^3
& \cdot\\[0.45em]
& ((\vartheta \nu x)^2,s,u)^3,\ (\theta_\nu(\vartheta \nu x),s,u)^2,\ (\theta_\nu^2su)
& (\theta_\nu(\vartheta \nu x),s,u)^3,\ (\theta_\nu^2su)^2
& (\theta_\nu(\vartheta\nu x),s,u)^4.\\[0.45em]
& \cdot
& (\theta_\nu^3su)
& \cdot
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

$((\vartheta \nu x),s,u)s_\nu$ \NFolio{2}{77}decomposes as a transvectant over functional determinants, by \S~3.

Form sequence $((\vartheta \nu x),s,u)^2s_\nu$: reducents $s_\nu^2$ and $s_\vartheta^2\theta_\nu$:
\[
(\widehat{\vartheta \nu}su)s_\nu(\theta su)=s_\nu s_\vartheta(\theta su)=-\frac12(\widehat{\vartheta \nu}su)^2(\theta su),
\]

\[
\theta_\nu(\widehat{\vartheta \nu}su)s_\nu=\theta_\nu s_\nu s_\vartheta=-\frac12\theta_\nu(\widehat{\vartheta \nu}su)^2.\qquad\text{(product theorem.)}
\]
Form sequence $\theta_\nu s_\nu(\theta su)$: reducent $a_\nu s_\nu(asu)^2$ by double reduction of the expressions
\[
a_\nu s_\nu(asu)^2(abu)\quad\text{and}\quad a_\nu s_\nu(asu)^2(abu)(sbu);
\]
$\theta_\nu s_\nu(\theta su)^3$ by double reduction of $(agu)^3(abu)(bgu)^3$.

Form sequence $\theta_\nu(\vartheta\nu x)s_\nu$: reducent $a_\nu^2s_\nu$ from $\theta_\nu(\vartheta\nu x)s_\nu=a_\nu^2(abu)s_\nu$.

Form sequence $(\theta_\nu(\vartheta \nu x)^2,s,u)$: double reduction of the forms of the form sequence $\theta_\nu(\widehat{\vartheta \nu}su)s_\nu$, which belong to both form sequences $((\vartheta \nu x)su)^2s_\nu$ and $\theta_\nu(\vartheta \nu x)s_\nu$.

The form $(\theta_\nu(\vartheta \nu x),s,u)$ decomposes as a single transvectant over the functional determinant $\theta_\nu(\vartheta \nu x)=a_\nu^2(abu)$.

Form $((\vartheta \nu x)^2\Sic{16},s,u)^4$: double reduction of the expression $(a\A u)^2(\A su)^4$, or else of $(\theta gu)^4$ from formulas (27.) and as in the reduction of $(j\eta x)^4$ (\S~12 C)).

Double reduction gives the formulas:
\[
\tag{28.}
\begin{aligned}
0&=\theta_\nu s_\nu(\theta su)-\frac16(\widehat{\vartheta \nu}su)^2(\theta su)-\frac1{12}(Hsu),\\
0&=\theta_\nu s_\nu\Sic{17}(\theta su)^2-\frac14(\widehat{\vartheta \nu}su)^2(\theta su)^2-\frac1{24}(Hsu)^2,\\
0&=(\widehat{\vartheta \nu}su)^2(\theta su)^2+2\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^2
  +3\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2\Sic{18},\\
0&=\theta_\nu s_\nu(\theta su)^3+\frac12\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)^3,\\
0&=\theta_\nu s_\nu s_\vartheta-\frac14s_\eta,
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su),
\quad 0=\theta_\nu s_\nu s_\vartheta(\theta su)^2
\end{aligned}
\]
(corresponding to $(\theta_\nu(\vartheta \nu x)^2,s,u)^2\ldots$).

\par\Needspace{3.4\baselineskip}\noindent\NFolio{2}{78}\emph{Consequences:}

1) $\theta_\nu(\vartheta\nu x)s_\nu$\Sic{19}, $(\widehat{\vartheta \nu}su)(\theta su)s_\nu$, $\theta_\nu(\widehat{\vartheta \nu}su)^2$, $(\widehat{\vartheta \nu}su)^2(\theta su)^2$ are reducents.

2) The forms of fourth order $(5,\lambda)$, $(6,\lambda)$ and so on do not enter into convolution with $s^2$.

3) For the form sequence $(\theta gu)^2$, (27.) gives the following formulas when we take the reductions of this section into account:
\[
\tag{29.}
\begin{aligned}
\text{a)}\quad (\theta gu)^2&=\frac43\theta_\nu s_\nu+\frac23s_\nu s_\vartheta-\frac13s\cdot\theta_\nu^2-\frac19s\cdot H-\frac13f\cdot a_\nu^2(asu)^2+\frac13a_\nu^2\cdot(asu)^2,\\
\text{b)}\quad (\theta gu)^3&=-\frac13(\widehat{\vartheta \nu}su)^2(\theta su)-\theta_\nu(\widehat{\vartheta \nu}su)(\theta su)-\theta_\nu^2(\theta su),\\
\text{c)}\quad (\theta gu)^4&=2\theta_\nu^2(\theta su)^2-\frac13(Hsu)^2,\\
g_\vartheta(\theta gu)&=(\widehat{\vartheta \nu}su)(\vartheta \nu x)s_\nu-\theta_\nu(\vartheta \nu x)(\widehat{\vartheta \nu}su),\\
g_\vartheta(\theta gu)^2&=\frac23s\cdot\theta_\nu^3,
\quad g_\vartheta(\theta gu)^3=\frac13\theta_\nu^3(\theta su),
\quad g_\vartheta(\theta gu)^4\Sic{20}=0.
\end{aligned}
\]

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~22.}\quad\emph{Forms of the ninth order (System $s_{III}$).}
\end{center}\nopagebreak[4]

Convolution of $s$ with the forms of fifth order (System III) and the product $\A\cdot \nu$ (\S~10).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{c@{\quad}c|c|c|c}
\text{A)}& \cdot & \cdot & (K_\nu su)^2 & \bigstar\\[0.45em]
& \cdot & ((k\nu x)^2,s,u)^2,\ K_\nu s_\nu & ((k\nu x)^2,s,u)^3 & \\[0.45em]
& (k\nu x)^2s_\nu,\ ((k\nu x)^3,s,u) & ((k\nu x)^3,s,u)^2 & \cdot & \cdot\\[0.45em]
& (k\nu x)^3s_\nu & ((k\nu x)^3,s,u)s_\nu,\ (K_\nu(k\nu x)^3,s,u) & \cdot & \cdot
\end{array}
\]
\[
\begin{array}{c|c|c|c}
\bigstar & (K_\nu su)^3 & (K_\nu su)^4 & \cdot\\[0.45em]
& \cdot & \cdot & (K_\nu^2su)^4,
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c@{\qquad}c@{\quad}c}
\text{B)}& (j\nu x)s_\nu,\ ((j\nu x)^2,s,u) & ((j\nu x)^2,s,u)^2 && \\
& ((j\nu x)^3\Sic{21},s,u) & \cdot, && \text{C)}\quad s_\nu(\A su),\ (\A_\nu su),
\end{array}
\]
\[
\begin{array}{c@{\quad}c|c|c}
\text{D)}& \cdot & ((aHu),s,u)^2,\ ((aHu)^2,s,u) & \bigstar\\[0.45em]
& (aHu)s_\eta,\ (a_\eta su) & (aHu)^2s_\eta,\ (a_\eta su)^2 & \\[0.45em]
& \cdot & (a_\eta^2su) &
\end{array}
\]
\[
\begin{array}{c|c|c}
\bigstar& ((aHu),s,u)^3,\ ((aHu)^2\Sic{22},s,u)^2 & ((aHu),s,u)^4\\
& (a_\eta su)^3,\ (a_\eta(aHu),s,u)^2,\ (a_\eta(aHu)^2,s,u) & (a_\eta(aHu),s,u)^3.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) \NFolio{2}{79}The reductions follow directly from the reductions in \S~21 by single convolution. The form sequence $K_\nu s_\nu(Ksu)^2$ has the reducents $a_\nu s_\nu(asu)^2$ and $\theta_\nu s_\nu(\theta su)^2$ as factors. From this the higher forms $K_\nu^2(Ksu)^2$, $K_\nu^2(Ksu)^3$ decompose, according to the ansatz:
\[
0=a_\nu s_\nu(asu)^2(a\theta u)=K_\nu s_\nu(Ksu)^2=\theta_\nu s_\nu(\theta su)^2(a\theta u).
\]

B) Form sequence $(j\nu x)^2s_\nu$: reducent $a_\nu^2s_\nu$, from
\[
(j\nu x)^2s_\nu=3a_\nu^2s_\nu(a\theta u)^2.
\]
$((j\nu x)^3,s,u)^2$: reducent $a_\nu^2s_\nu$, from
\[
((j\nu x)^3,s,u)^2=-6a_\nu^2s_\nu(a\theta u)^2(\theta su).
\]

C) Forms $\A_\nu(\A su)^2$ and $s_\nu(\A su)^2$: reducent $g_\nu$, from formula (27.)a.

Form $\A_\nu s_\nu$: 1) reducent $a_\nu^2s_\nu$, from $a_\vartheta a_\nu^2s_\nu=\frac23\A_\nu s_\nu$;

2) it decomposes by formula (27.)a, by double reduction of the expression $(\A s\widehat{\nu x})^2$.

Hence the higher form $a_\eta s_\eta$ decomposes.

D) Form sequence $(aHu)^2s_\eta(asu)$: reducent $a_\nu s_\nu(asu)^2$ by double reduction of the form sequence $[a_\nu s_\nu(asu)^2]\widehat{\nu_1x}$; reduction of $(aHu)^2s_\eta(asu)^2$ from $a_\nu s_\nu(asu)^2$ and $a_\nu s_\nu(asu)^3$. From this, reduction of $(a_\eta,s,u)^4$.

Form sequence $a_\eta(aHu)s_\eta$: reducent $a_\nu^2s_\nu$. $a_\eta^2s_\eta$ by double reduction of the expression $(\A s\widehat{\nu x})^3$, since $a_\eta^2s_\eta$ does not arise by convolution from the reducible term $a_\nu^2s_\nu(\nu\nu_1x)$ of the form $a_\eta(aHu)s_\eta$.

Form sequence $(a_\eta^2su)^2$: reducent $a_\nu^2s_\nu$, from
\[
a_\nu^2s_\nu s_{\nu_1}=-\frac12a_\eta^2(Hsu)^2.
\]
The form $(a_\eta(aHu),s,u)$ decomposes as a transvectant over a functional determinant.

This gives the reduction formulas:
\[
\tag{30.}
\begin{aligned}
\text{a)}\quad 0&=(aHu)^2(asu)s_\eta-a_\eta(asu)(Hsu)^2-a_\eta(aHu)(asu)(Hsu),\\
\text{b)}\quad 0&=(aHu)^2(asu)^2s_\eta-a_\eta(aHu)(asu)^2(Hsu),\\
\text{c)}\quad 0&=a_\eta(asu)^2(Hsu)^2,\\
0&=a_\eta s_\eta+\frac14a_\nu^2\cdot g-\frac14s\cdot a_\eta^2,\\
0&=a_\eta(aHu)s_\eta-\frac12a_\eta^2(Hsu),
\quad 0=a_\eta^2(Hsu)^2,\ldots,
\quad 0=a_\eta^2s_\eta.
\end{aligned}
\]

\noindent\NFolio{2}{80}\emph{Consequences:}

1) $(j\nu x)^2s_\nu$, $\A_\nu s_\nu$, $\A_\nu(\A su)^2$ and consequently $N_\nu(Nsu)^2$, $(aHu)^2(asu)s_\eta$, $a_\eta(aHu)s_\eta$, $a_\eta^2(Hsu)^2$ are reducents; $a_\eta s_\eta$ is a decomposable form that passes into decomposable forms under every single and twofold convolution.

2) The forms of order 5 $(5,\lambda)$, $(6,\lambda)$ and so on do not enter into convolution with $s^2$.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~23.}\quad\emph{Forms of the tenth order (System $s_{III}$).}\end{center}\nopagebreak[4]Convolution of $s$ with the forms of sixth order (System III). (\S~11).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{r@{\quad}c}
\text{A)}&
\begin{array}{c|c}
(\vartheta^2\nu x)^3s_\nu&\cdot\\[0.45em]
\cdot&(\vartheta^2\nu x)^3s_\nu s_\vartheta,\ \theta_\nu(\vartheta^2\nu x)^3s_\vartheta,
\end{array}
\end{array}
\]

\[
\begin{array}{r@{\quad}c}
\text{B)}&
\begin{array}{c|c|c|c}
\cdot&(a_\nu(j\nu x),s,u)^2&(a_\nu(j\nu x),s,u)^3&(a_\nu(j\nu x),s,u)^4\\[0.45em]
a_\nu(j\nu x)s_\nu&\cdot&(a_\nu^2(j\nu x),s,u)^2&(a_\nu^2(j\nu x),s,u)^3,
\end{array}
\end{array}
\]

\[
\begin{array}{r@{\quad}c}
\text{C)}&
\begin{array}{c|c|c|c}
\cdot&\cdot&((\theta Hu),s,u)^2,\ ((\theta Hu)^2,s,u)&\bigstar\\[0.35em]
\cdot&((\vartheta\eta x),s,u)^2,\ (\theta Hu)s_\eta,\ (\theta_\eta su)&((\vartheta\eta x),s,u)^3,\ (\theta_\eta su)^2&\\[0.35em]
((\vartheta\eta x)^2,s,u)&\cdot&(\theta_\eta^2su)&\\[0.35em]
\cdot&(\theta_\eta(\vartheta\eta x)^2,s,u)&\cdot&\cdot
\end{array}
\end{array}
\]

\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((\theta Hu),s,u)^3,\ ((\theta Hu)^2,s,u)^2&((\theta Hu),s,u)^4\\[0.45em]
&(H_\vartheta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu),s,u)^2,\ (\theta_\eta(\theta Hu)^2,s,u)&(\theta_\eta su)^4,\ (\theta_\eta(\theta Hu),s,u)^3\\[0.45em]
&\cdot&(\theta_\eta^2(\theta Hu),s,u)^2.
\end{array}
\]

\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) The forms $((\vartheta^2\nu x)^3,s,u)^2$, $((\vartheta^2\nu x)^3,s,u)^3$ decompose:
\[
(\vartheta \nu x)(\widehat{\vartheta\nu}su)(\widehat{\vartheta'\nu}\Sic{23}su)
=(\vartheta \nu x)s_\vartheta s_{\vartheta'}-(\vartheta\nu x)s_\nu s_{\vartheta'}
=-2\theta\cdot(\vartheta\nu x)s_\nu s_\vartheta+(\vartheta\nu x)\cdot s_\vartheta^2.
\]
The remaining forms either have reducents as factors or arise by a single convolution with decomposable forms.

B) Reducent $a_\nu^2s_\nu$ and $(\widehat{j\nu}su)s_\nu$.

C) 1. Form sequence $(\theta Hu)^2s_\eta$: a) reducent $(aHu)^2(asu)s_\eta$; b) double reduction of the form sequences $(\theta gu)^3g_\nu$ and $g_\nu(agu)^3(bgu)^2(abu)$.

From this, reduction of the higher forms $(\theta_\eta su)^3$, $(H_\vartheta(\theta Hu),s,u)^3$ and $(a_\nu\cdot b_{\nu_1}^2,s,u)^4$ [the last form in place of $(H_\vartheta su)^4$].

2. $((\vartheta\eta x),s,u)^4$: reducent $(a_\eta su)^4$.

3. $((\vartheta\eta x)^2,s,u)^3$: reducent $s_\vartheta^2s_\nu$, from $(\widehat{\vartheta\eta}su)^2(Hsu)$. The forms $(\vartheta\eta x)s_\eta$, $(\vartheta\eta x)^2s_\eta$, $((\vartheta\eta x)^2,s,u)^2$, $\theta_\eta s_\eta$ \NFolio{2}{81}decompose by convolution with the decomposable form $a_\eta s_\eta$.

4. Form sequences $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$: reducents $a_\eta(aHu)s_\eta$ and $a_\eta^2s_\eta$.

Form sequence $(\theta_\eta(\vartheta\eta x),s,u)^2$: reducent $a_\eta^2(Hsu)^2$ [except for $(\theta_\eta^2(\theta Hu),s,u)^2$, which arises by convolution from the term $a_\eta^2(bsu)(Hsu)$].

5. $(H_\vartheta(\vartheta\eta x),s,u)$, $(H_\vartheta(\vartheta\eta x),s,u)^2$: double reduction of $a_\eta(aHu)s_\eta(abu)$ and $g_\vartheta(\theta gu)g_\nu$.

The form sequence $(H_\vartheta(\vartheta\eta x),s,u)^3$: reducent $((\vartheta\nu x)^2,s,u)^2s_\nu$.

6. $(H_\vartheta(\theta Hu),s,u)$ decomposes by a single convolution with the decomposable form $(\theta_\nu(\vartheta \nu x),s,u)$ as in \S~3. 2), c); that is, by double reduction of the lower decomposable form $(H_\vartheta su)^2$:\srcfn{*)}{The sign $\equiv$ means that products of forms of lower degree have been left out.}
\begin{align*}
0&\equiv \theta_\nu(\vartheta\nu\nu_1)(\theta su)+\frac23\theta_\nu^2(\vartheta \nu_1 x)(\theta su)+\theta_\nu(\vartheta \nu x)(\theta su)s_{\nu_1}\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12H_\vartheta(\theta su)(Hsu)\\
&\equiv -\frac12H_\vartheta(\theta Hu)(\theta su)+\theta_\eta(\theta su)(Hsu)+\frac12[H_\vartheta]_{\widehat{su}^2}-\frac12\cdot\frac35H_\vartheta(\theta Hu)(\theta su)\\
&\equiv -\frac35H_\vartheta(\theta Hu)(\theta su).
\end{align*}
By \NFolio{2}{82}double reduction as in 1. and 5. we get the formulas:
\begin{equation}
\tag{31.}
\begin{aligned}
0&=\theta_\eta(\theta su)(Hsu)^2+\frac14H_\vartheta(\theta Hu)(\theta su)^2\\
&\quad-\frac34\theta_\eta(\theta Hu)(\theta su)(Hsu)-\frac54\theta_\eta(\theta Hu)^2(\theta su)\\
&\quad-(asu)^3\cdot b_\eta(bHu)^2-a_\nu(asu)^3\cdot b_{\nu_1}^2\Sic{24},\\
0&=H_\vartheta(\theta Hu)(\theta su)^3-7\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\
0&=a_\nu(asu)^2b_{\nu_1}^{2}(bsu)^2-\theta_\eta(\theta su)^2(Hsu)^2\\
&\quad+6\theta_\eta(\theta Hu)(\theta su)^2(Hsu),\\
0&\equiv (H_\vartheta(\vartheta\eta x),s,u),\qquad 0\equiv H_\vartheta(\widehat{\vartheta\eta} su)(Hsu)-4\theta_\eta^2(Hsu).
\end{aligned}
\end{equation}

\par\Needspace{3.4\baselineskip}\noindent\emph{Consequences:}

1) $(\theta Hu)^2s_\eta$, $H_\vartheta(\theta Hu)s_\eta$, $\theta_\eta(\theta Hu)s_\eta$, $H_\vartheta(\vartheta\eta x)s_\eta$, $\theta_\eta(\vartheta\eta x)s_\eta$, $(H_\vartheta(\vartheta\eta x),s,u)$, $(\theta_\eta(\vartheta\eta x),s,u)^2$ are reducents.

2) $s^2$ does not enter into convolution with the forms $(5,\lambda)$, etc., of order 6.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~24.}\quad\emph{Forms of the 11th order (System $s_{III}$).}\end{center}\nopagebreak[4]Convolution of $s$ with the forms of order 7 (System III) (\S~12).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\text{A)}\quad
\begin{array}{c|c|c|c|c}
\cdot&\cdot&\cdot&((KHu)^2su)^2&\bigstar\\[0.35em]
\cdot&\cdot&(K_\eta su)^2&\cdot&\\[0.35em]
\cdot&\cdot&\cdot&\cdot&\cdot\\[0.35em]
((k\eta x)^3,s,u)&\cdot&\cdot&\cdot&\cdot\\[0.35em]
\cdot&(K_\eta(k\eta x)^3,s,u)&\cdot&\cdot&\cdot
\end{array}
\]
\[
\begin{array}{c@{\quad}|c|c}
\bigstar&((KHu)^2,s,u)^3&((KHu)^2,s,u)^4\\[0.45em]
&\cdot&(K_\eta(KHu)^2,s,u)^3,
\end{array}
\]
\[
\text{B)}\quad ((j\eta x),s,u)^2,\ (H_jsu)\ \big|\ ((j\eta x),s,u)^3,
\qquad \text{C)}\quad (\D_\eta su),
\]
\[
\text{D)}\quad
\begin{array}{c|c|c}
\cdot&((aLu)^2,s,u)^2,\ ((aLu)^3,s,u)&((aLu)^2,s,u)^3\\[0.5em]
(aLu)^2s_l,\ (a_lsu)^2&(a_lsu)^3&(a_l(aLu)^2,s,u)^2.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

A) \NFolio{2}{83}Reduction or decomposition by single convolution with the corresponding forms in the symbols $\theta\cdot H$.

$(K_\eta(KHu)^2,s,u)$ and $(K_\eta(KHu)^2,s,u)^2$: decompose by convolution with $K_\nu^2(Ksu)$, $K_\nu^2(Ksu)^2$, as in \S~3. 2), a).

$(K_\eta(KHu),s,u)^4\equiv(a_\nu^2\cdot\theta_{\nu_1},s,u)^4$: decomposes by \S~3. 2), b), starting from the decomposable form $K_\nu^2(Ksu)^3$.

B) Form sequence $(j\eta x)s_\eta$: reducent $(j\nu x)^2s_\nu$.

Form $H_j(\widehat{j\eta}su)(Hsu)$: reducent $(j\nu x)(\widehat{j\nu}su)^2$.

The form $H_j(j\eta x)(Hsu)$ decomposes when we reduce the decomposable form $((j\eta x)^2,s,u)^2$ by the reducent $(j\nu x)^2s_\nu$ (formula (18.)a):
\[
0=-2(j\nu x)^2s_\nu s_{\nu_1}=[(j\eta x)^2]_{\widehat{su}^2}+H_j(j\eta x)(Hsu).
\]
C) Reducents $\D_\nu s_\nu$ and $\D_\nu(\D su)^2$.

D) Reduction and decomposition by single convolution with the corresponding forms in the symbols $f\cdot H$.

E) From (30.)c we get the reduction of the decomposable form sequence $(a_\sigma su)^2$:
\begin{align*}
0&=a_\eta(Hsu)^2(as\widehat{\nu x})^2
=a_\eta(Hsu)^2(a\widehat{\nu\eta}u)^2+2a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2
=\frac13a_\sigma(asu)^2,\\
0&=a_\eta a_\nu(Hsu)^2(as\widehat{\nu x})(asu)
=a_\eta(a\widehat{\nu\eta}u)^2(Hsu)^2(asu)+a_\eta(a\widehat{\nu\eta}u)(\widehat{\nu\eta}su)(Hsu)^2(asu)
=\frac13a_\sigma(asu)^3.
\end{align*}
\noindent\emph{Corollary:} $s^2$ does not enter into convolution with the forms of order 7.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~25.}\quad\emph{Forms of the 12th, 13th, 14th, and 15th orders (System $s_{III}$).}\end{center}\nopagebreak[4]Convolution of $s$ with the forms of orders 8, 9, 10, and 11 (System III) (\S\S~13--16).

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}

\noindent 12th order.
\[
\text{A)}\quad\begin{array}{c|c}
((\vartheta^2\eta x)^4,s,u)&\cdot\\[0.35em]
\cdot&\theta_\eta(\vartheta^2\eta x)^3s_\vartheta,
\end{array}
\]
\[
\text{B)}\quad ((aHu)H_j,s,u)^2\;\big|\;((aHu)H_j,s,u)^3,
\]
\[
\text{C)}\quad\begin{array}{c|c|c}
\cdot&((\theta Lu)^2,s,u)^2,\ ((\theta Lu)^3,s,u)&((\theta Lu)^2,s,u)^3\\[0.35em]
(\theta_lsu)^2&\cdot&(\theta_l(\theta Lu)^2,s,u)^2.
\end{array}
\]
\noindent\emph{Reductions:} The reductions \NFolio{2}{84}that arise by direct convolution with reducents or decomposable forms will no longer be mentioned.

B) The forms $((aHu)H_j,s,u)$ and $(a_\eta(aHu)H_j,s,u)$ decompose as transvectants over functional determinants.

$(a_\eta(aHu)H_j,s,u)^2$ decomposes by double reduction of the decomposable form $[\theta_\nu\cdot\theta_{\nu_1}^{\prime 3}]_{\widehat{su}^3}$ (\S~13. C):
\begin{align*}
0&\equiv[\theta_{\nu_1}^{\prime 3}\cdot\theta_\nu]_{\widehat{su}^3}
\equiv-\frac34\theta_\nu(\theta su)^2(\theta\theta'u)\theta_{\nu_1}^{\prime 3}\\
&\equiv-\frac98(\widehat{\theta\theta'}\eta\widehat{su})(\theta\theta'u)(\theta Hu)(\theta'Hu)\theta_\eta'(\theta su)
\equiv-\frac38a_\eta(aHu)H_j(asu)^2.
\end{align*}

C) Formulas (31.) give the reduction of the decomposable forms
\[
 [L_\vartheta(\theta Lu)]_{\widehat{su}^3}\quad\hbox{and}\quad [\theta_l(\theta Lu)]_{\widehat{su}^3},
\]
that is, of the products $[\theta_\nu^2\cdot H]_{\widehat{su}^3}$ and $[a_\nu^2\cdot(bHu)^2]_{\widehat{su}^3}$:
\begin{equation}
\tag{32.}
\begin{aligned}
0&\equiv\theta_\nu^2(\theta su)^2(Hsu),\\
0&\equiv [L_\vartheta(\theta Lu)]_{\widehat{su}^4}-7[\theta_l(\theta Lu)]_{\widehat{su}^4},\\
0&\equiv a_\nu^2(asu)^2(bHu)^2(bsu)\\
&\quad+6\theta_l(\theta Lu)^2(\theta su)(Lsu),\\
0&\equiv\theta_\nu^3(\theta su)(Hsu)^2\\
&\quad\hbox{from }0\equiv\theta_l^2(\theta Lu)(\theta su)(Lsu)^2\\
&\quad(\hbox{reducent }a_\eta^2(Hsu)^2).
\end{aligned}
\end{equation}

\noindent\emph{Irreducible forms.}

13th order.
\[
\text{A)}\ ((KLu)^3,s,u)^2,\ ((KLu)^3,s,u)^3,\qquad
\text{B)}\ (L_jsu)^2,
\qquad
\text{C)}\ ((aH^2u)^3,s,u)^2.
\]
\noindent 14th order.
\[
\text{A)}\ ((aLu)^2L_j,s,u)^2,
\qquad
\text{B)}\ ((\theta H^2u)^3,s,u)^2.
\]
\noindent 15th order.
\[
 ((KH^2u)^4,s,u)^2.
\]
\noindent\emph{Reductions:} $(K_l(KLu)^3,s,u)^2$, $(H_\vartheta(\theta H^2u)^3,s,u)$, $((K,H\cdot L,u)^5,s,u)$ decompose by \S~3. 2), c); that is, by considering at the same time the decomposable forms $(K_l(KLu)^2,s,u)^3$, $(H_\vartheta(\theta H'u)^2,s,u)^2$, $((K,H\cdot L,u)^4,s,u)^2$.

\noindent\emph{Corollary:} $s^2$ does not enter into convolution with individual forms of System III.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~26.}\quad\emph{System $s_{IV}$.}\end{center}\nopagebreak[4]
\noindent1) \emph{Convolution of $s$ with System I$\cdot$III.}

\noindent\emph{Reductions:} By the reductions of the preceding sections ($a_\nu^2s_\nu,\ (aHu)^2(asu)s_\eta$ \NFolio{2}{85}etc.), the forms $(0,\lambda)$, $(1,\lambda)$, $(2,\lambda)$ do not admit convolutions I and III at the same time; so, by \S~18, $f,\D,N$ do not enter into convolution in products when we form System $s_{IV}$.

$j$ does not enter into convolution, since by the same reductions the convolutions contragredient to $j$,
\[
(K_\nu(k\nu x)^3,s,u),\qquad ((\vartheta^2\eta x)^4,s,u)\quad\hbox{etc.},
\]
correspond to the convolutions cogredient to $j$:
\[
K_\nu(k\nu x)^2s_k,
\qquad (\vartheta^2\eta x)^3s_\vartheta\quad\hbox{etc.}
\]

\noindent2) \emph{Convolution of $s$ with System II$\cdot$III}, that is, of $s$ with $H\cdot(1,\lambda)$, $H\cdot(2,\lambda)$, $H\cdot(3,\lambda)$.

\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu\cdot H,s,u)^4,
((aHu)^2\cdot H,s,u)^3,
((aHu)^2\cdot H,s,u)^4,\\
&((aLu)^2\cdot H,s,u)^4,
((aLu)^3\cdot H,s,u)^3,
((aH^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{B)}&(a_\nu^2\cdot H,s,u)^3,
(a_\eta(aHu)^2\cdot H,s,u)^3,
(a_l(aLu)^2\cdot H,s,u)^4,\\[0.45em]
\text{C)}&(\theta_\nu\cdot H,s,u)^4,
((\theta Hu)^2\cdot H,s,u)^3,
((\theta Hu)^2\cdot H,s,u)^4,\\
&((\theta Lu)^2\cdot H,s,u)^4,
((\theta Lu)^3\cdot H,s,u)^3,
((\theta H^2u)^3\cdot H,s,u)^4,\\[0.45em]
\text{D)}&(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3,
(\theta_l(\theta Lu)^2\cdot H,s,u)^4,\\[0.45em]
\text{E)}&((KLu)^3\cdot H,s,u)^4,
((KH^2u)^4\cdot H,s,u)^4,\\[0.45em]
\text{F)}&((j\nu x)^2\cdot H,s,u)^3,
((j\nu x)^2\cdot H,s,u)^4,
((j\eta x)\cdot H,s,u)^4,\\
&(H_j\cdot H,s,u)^3,
(L_j\cdot H,s,u)^4.
\end{array}
\]
\noindent\emph{Reductions:} $\nu$ \NFolio{2}{86}, like $j$, does not enter into convolution.

B) and D). $(a_\nu^2\cdot H,s,u)^4$ and $(\theta_\nu^2\cdot H,s,u)^4$ decompose by formulas (27.)c) and (29.)c) if we take $(gHu)^2=-\frac13s\cdot\sigma$ into account:
\[
(a_\nu^2\cdot H,s,u)^4\equiv\frac13(asu)^4\cdot\sigma,
\qquad
(\theta_\nu^2\cdot H,s,u)^4\equiv-\frac16(\theta su)^4\cdot\sigma;
\]
hence $(a_\eta(aHu)\cdot H,s,u)^4$, $(\theta_\eta(\theta Hu)\cdot H,s,u)^4$ decompose.

$(\theta_\nu^2\cdot H,s,u)^3$, $(\theta_\nu^3\cdot H,s,u)^3$ and hence $(\theta_\eta^2(\theta Hu)\cdot H,s,u)^4$ decompose by \S~25, forms of 12th order, C).

\noindent3) \emph{Convolution of $s$ with System III$\cdot$III}, that is, of $s$ with forms of System \NFolio{2}{87}III:
\[
(3,\lambda)\cdot(3,\lambda),\quad (3,\lambda)\cdot(2,\lambda),\quad (3,\lambda)\cdot(1,\lambda),\quad
(2,\lambda)\cdot(2,\lambda),\quad (2,\lambda)\cdot(1,\lambda),\quad (1,\lambda)\cdot(1,\lambda).
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Irreducible forms:}
\[
\begin{array}{rl}
\text{A)}&(a_\nu^2\cdot a_\nu^2,s,u)^3,
(a_\nu^2\cdot a_\nu^2,s,u)^4,
(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3,\\[0.3em]
\text{B)}&(a_\nu\cdot H_j,s,u)^4,
((aHu)^2\cdot H_j,s,u)^3,
((aLu)^2\cdot H_j,s,u)^4,
((aLu)^3\cdot H_j,s,u)^2,
((aH^2u)^3\cdot H_j,s,u)^3.
\end{array}
\]
\par\Needspace{3.4\baselineskip}\noindent\emph{Reductions:}

For the same orders in the symbols $\nu$ and $f$, products II$\cdot$III are to count as higher than products III$\cdot$III.

The reductions come partly from relations between products (syzygies) and partly from replacing the products by the corresponding decomposable forms and reducing the convolution of these forms with $s$. (Products containing contravariants are always left out, since they pass into products.)

A) Quadratic in $f$, with symbols $\nu$ of arbitrary order. By \S~11, formulas (12.), and by a similar calculation, we have:
\begin{align*}
1)\quad 0&=a_\nu\cdot b_{\nu_1}+\frac12f\cdot(aHu)^2-\frac14\theta\cdot H+\frac12u_xH_\vartheta-\frac14u_x^2\cdot H_\vartheta^2,\\
2)\quad 0&=a_\nu\cdot b_{\nu_1}^2+f\cdot a_\eta(aHu)^2-\theta_\eta-\frac12H_\vartheta,\\
3)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2-H_\vartheta^2+2\theta_\eta^2.
\end{align*}
This gives:
\begin{align*}
4)\quad 0&=a_\nu^2\cdot b_{\nu_1}^2(j\nu_1x)\quad(\text{from }3)),\\
5)\quad L_\vartheta(\theta Lu)&=-a_\nu\cdot b_\eta(bHu)^2+\frac34a_\nu^2\cdot(bHu)^2+\frac34\theta_\nu^2\cdot H\quad(\text{from }2)),\\
6)\quad L_\vartheta(\theta Lu)&=-6a_\nu\cdot b_\eta(bHu)^2+2a_\nu^2\cdot(bHu)^2-\frac12\theta_\nu^2\cdot H\quad(\text{from }1)),\\
7)\quad 0&=a_\nu\cdot(bHu)^2+f\cdot(aLu)^3+\theta_\nu\cdot H\quad(\text{from }1)),\\
\end{align*}

\[
\left.
\begin{aligned}
8)\quad 0&=a_\nu\cdot(bLu)^3+\frac34(\theta Hu)^2\cdot H\\
9)\quad 0&=(aHu)^2\cdot(bHu)^2+2(\theta Hu)^2\cdot H
\end{aligned}
\right\}\quad\text{(from 7)),}
\]

\begin{align*}
10)\quad 0&=a_\eta(aHu)^2\cdot b_\eta(bHu)^2\quad(\text{from }5)\text{ and }6)),\\
11)\quad 0&= [a_\nu^2\cdot b_\eta(bHu)]_{\widehat{su}^4}\quad(\text{from formula (30.)b)}).
\end{align*}
The reductions of
\[
(H_\vartheta su)^4,
\qquad (L_\vartheta(\theta Lu),s,u)^3,
\qquad (L_\vartheta(\theta Lu),s,u)^4
\]
(formulas (31.) \NFolio{2}{88}and (32.)), together with formulas 1) through 11), give the reduction of all convolutions of $s$ with products that are quadratic in the symbols $f$ and of arbitrary order in $\nu$.

B) Products of two of the symbols $f,\theta,j$, with $\nu$ in any order. By formulas (17.), (18.), (20.) and by direct computation we have the relations:
\[
\left.
\begin{aligned}
1)\quad 0&=a_\nu\cdot\theta_{\nu_1}+\frac14\theta\cdot(aHu)^2+\frac14f\cdot(\theta Hu)^2,\\
2)\quad 0&=\theta_\nu\cdot\theta_{\nu_1}+\frac12\theta\cdot(\theta Hu)^2
\end{aligned}
\right\}\quad\text{(direct computation analogous to A 1)).}
\]
It follows that:
\[
\left.
\begin{aligned}
3)\quad 0&=3a_\nu\cdot(\theta Hu)^2+\theta\cdot(aLu)^3+2f\cdot(\theta Lu)^3\\
4)\quad 0&=3\theta_\nu\cdot(aHu)^2+f\cdot(\theta Lu)^3+2\theta\cdot(aLu)^3
\end{aligned}
\right\}\quad\text{(from 1) and A 6)),}
\]
\begin{align*}
5)\quad 0&=a_\nu\cdot(\theta Lu)^3,\quad 0=\theta_\nu\cdot(aLu)^3,\quad 0=(aHu)^2\cdot(\theta Hu)^2
\quad\text{(from 3), 4) and A 8)),}\\
6)\quad 0&=a_\nu\cdot\theta_\nu^2+\theta_\nu\cdot a_\nu^2+f\cdot\theta_\eta(\theta Hu)^2+\theta\cdot a_\eta(aHu)^2\quad(\text{formula (17.)}),\\
7)\quad 0&=\theta_\nu\cdot\theta_\nu^2+\theta\cdot\theta_\eta(\theta Hu)^2+\frac16f\cdot H_j\\
&\qquad [\text{derived analogously to }6)\text{ from }\theta_\nu^2(\theta\theta'\widehat{\nu_1x})].
\end{align*}
It follows that:
\begin{align*}
8)\quad 0&=a_\nu\cdot(j\nu x)^2+f\cdot H_j\quad(\text{from }6)),\\
9)\quad 0&=(aHu)^2\cdot(j\nu x)^2-2a_\nu\cdot H_j\quad(\text{from }8)),\\
10)\quad 0&=\theta_\nu\cdot(j\nu x)^2,\quad 0=\theta\cdot H_j\quad(\text{from }7)\text{ and }8)),
\end{align*}
\[
\left.
\begin{aligned}
11)\quad 0&=a_\nu\cdot\theta_\nu^3-\frac34(j\eta x)^2,\\
12)\quad 0&=a_\nu^2\cdot\theta_\nu^2-\frac13(j\eta x)^2-\frac13(\D Hu)^2
\end{aligned}
\right\}\quad\text{(formula (18.)),}
\]
\begin{align*}
13)\quad 0&=a_\nu^2\cdot\theta_\nu^3-\frac12a_\sigma\quad(\text{formula (20.)}),\\
14)\quad 0&=\theta_\nu\cdot\theta_\nu^3,
&0&=a_\eta H_j\quad(\S~13. C)).
\end{align*}
The formulas have been carried \NFolio{2}{89}far enough for the products to become polarizable; that is, convolution gives only \emph{one} new product, because a) the convolution of the product within itself becomes reducible, and b) the other products that arise by convolution become reducible or lead to contravariants (cf. \S~3. 2), a) and b)).

Formulas 1) to 5) give the reduction of all convolutions of $s$ with products arising from $a_\nu\cdot\theta_\nu$ by convolution,

formulas 6) to 10) the reduction of those products arising from $a_\nu\cdot\theta_\nu^2$ by convolution.

By \S~24 A), once we take formulas 6) to 10) into account, the convolutions of $s$ with products arising from $a_\nu^2\cdot\theta_\nu$ decompose.

\par\Needspace{25\baselineskip}We get:
\begin{align*}
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su)^2,
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^3-K_\eta(KHu)^2(Ksu)^3,\\
0&\equiv a_\nu^2(asu)^2\theta_{\nu_1}(\theta su),
&0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su)^2,\\
0&\equiv a_\nu^2(asu)\theta_{\nu_1}(\theta su).
\end{align*}
The reducents
\[
 ((j\eta x)^2,s,u)^3\ [\hbox{from }(\vartheta\eta\widehat{su})^2(Hsu),\ \S~23.\ C3],
\]

\[
(H_j(j\eta x),s,u)^2\ [\S~24,\ B],
\quad ((\D Hu)^2,s,u)^2\ [\S~24,\ C],
\]

\[
(a_\sigma su)^2\ [\S~24,\ E],
\]
together with formulas 11) through 14), give the reduction of all products arising from $a_\nu\cdot\theta_{\nu_1}^3$, $a_\nu^2\cdot\theta_{\nu_1}^2$, $a_\nu^2\cdot\theta_{\nu_1}^3$.

We can sum up our calculations so far in this \emph{conclusion}:

The relatively complete system $\modu{(\R,t)}$ consists of the following 331 forms and subsystems, which we also present below in tables:
\[
\NFolio{2}{90}\left.
\begin{array}{lr}
u_x&1\ \text{form}\\
\text{System I}&6\ \text{forms}\\
\text{System II}&5\ \text{forms}\\
\text{System III}&117\ \text{forms}
\end{array}
\right\}
\quad
\begin{gathered}
\text{Relatively complete system modulo }(s,\varrho,t)\\
[\text{\Go{\Here-table-1}{see Table I}}].
\end{gathered}
\]

\[
\left.
\begin{array}{lr}
s&1\ \text{form}\\
\text{System }s_I&35\ \text{forms}\\
\text{System }s_{II}&9\ \text{forms}\\
\text{System }s_{III}&125\ \text{forms}\\
\text{System }s_{IV}&32\ \text{forms}
\end{array}
\right\}
\quad [\text{\Go{\Here-table-2}{see Table II}}].
\]

\endgroup
\begin{landscape}
\thispagestyle{empty}\TableHead{1}{\(u\)\enspace \textbf{0--7}\qquad \Go{\Here-table-1-2}{8--21}}
\begin{center}\bfseries Table I (see p.~90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.493\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 \\ \hline
0 & \mcell{i} &  &  &  & \mcell{f} &  & \mcell{\A} &  & \mcell{K_{\nu}(k\nu x)^3} &  & \mcell{K_{\eta}(k\eta x)^3} \\ \hline
1 &  & \mcell{u_x} &  &  &  & \mcell{\theta_\nu(\vartheta\nu x)^2} &  & \mcell{\theta_\eta(\vartheta\eta x)^2} & \mcell{N} & \mcell{(k\nu x)^3} & \mcell{\theta_\nu(\vartheta^2\nu x)^3} \\ \hline
2 &  &  & \mcell{a_\nu^2} &  & \mcell{\theta\\ a_\eta^2} &  & \mcell{(\vartheta\nu x)^2} & \mcell{K_\nu(k\nu x)^2} & \mcell{(\vartheta\eta x)^2} & \mcell{H_k(k\eta x)^2\\K_\eta(k\eta x)^2} &  \\ \hline
3 &  & \mcell{\theta_\nu^3} &  & \mcell{a_\nu} & \mcell{\theta_\nu(\vartheta\nu x)} & \mcell{\A_\nu\\a_\eta} & \mcell{K\\H_{\vartheta}(\vartheta\eta x)\\\theta_\eta(\vartheta\eta x)} & \mcell{\A_\eta} & \mcell{(k\nu x)^2\\\theta_l(\vartheta lx)^2} &  & \mcell{(k\eta x)^2} \\ \hline
4 & \mcell{\nu} &  & \mcell{H\\\theta_\nu^2} & \mcell{(j\nu x)^3\\a_\eta(aHu)} & \mcell{\theta_\eta^2} & \mcell{(\vartheta\nu x)\\a_l^2} &  & \mcell{N_\nu\\(\vartheta\eta x)} &  & \mcell{H_n\\N_\eta\\(\vartheta lx)^2} &  \\ \hline
5 &  & \mcell{a_\eta(aHu)^2} & \mcell{\theta_\eta^2(\theta Hu)} & \mcell{\theta_\nu} & \mcell{K_\nu^2\\(aHu)} & \mcell{\theta_\eta} & \mcell{K_\eta^2\\(\A Hu)\\a_l} &  & \mcell{\A_l} &  &  \\ \hline
6 & \mcell{j\\\sigma} &  & \mcell{(j\nu x)^2\\(aHu)^2} & \mcell{L\\a_\nu^2(j\nu x)\\H_{\vartheta}(\theta Hu)\\\theta_\eta(\theta Hu)} &  & \mcell{K_\nu\\\theta_l^2} &  & \mcell{K_\eta} &  &  &  \\ \hline
7 &  & \mcell{\theta_\eta(\theta Hu)^2} & \mcell{H_j(j\eta x)\\a_l(aLu)^2} &  & \mcell{a_\nu(j\nu x)\\(\theta Hu)} &  & \mcell{\A_\nu(j\nu x)\\\theta_l} & \mcell{K_l^2} &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.306\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
0 &  &  &  & \mcell{(\vartheta^2\eta x)^4} & \mcell{H_k(k\cdot\vartheta,\eta x)^4} &  & \mcell{\theta_l(\vartheta\cdot k,lx)^5} &  &  &  & \mcell{(\vartheta^3lx)^6} \\ \hline
1 & \mcell{(k\eta x)^3} & \mcell{H_{\vartheta}(\vartheta^2\eta x)^3\\ \theta_\eta(\vartheta^2\eta x)^3} &  & \mcell{\theta_l(\vartheta^2lx)^4} &  & \mcell{(\vartheta k,\eta,x)^4} &  & \mcell{(\vartheta k,l,x)^5} &  &  &  \\ \hline
2 & \mcell{(\vartheta^2\nu x)^3\\ K_l(klx)^3} &  & \mcell{(\vartheta^2\eta x)^3} &  & \mcell{(\vartheta^2lx)^4} &  &  &  &  &  &  \\ \hline
3 &  & \mcell{(klx)^3} &  &  &  &  &  &  &  &  &  \\ \hline
4 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
6 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
7 &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the top row give the degree in the $x$, the numbers in the first column the degree in the $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{1-2}{\(u\)\enspace \Go{\Here-table-1}{0--7}\qquad \textbf{8--21}}
\begin{center}\bfseries Table I (see p.~90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & 21 \\ \hline
8 & \mcell{H_j^2\\a_l(aLu)^3} & \mcell{(\nu\sigma x)\\(j\nu x)} & \mcell{(\theta Hu)^2} & \mcell{K_\eta(KHu)^2\\(j\eta x)\\(aLu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
9 &  & \mcell{H_j\\(aLu)^3} & \mcell{a_\eta(aHu)H_j\\L_{\vartheta}(\theta Lu)^2\\\theta_l(\theta Lu)^2} &  & \mcell{(KHu)^2\Sic{25}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
10 & \mcell{\theta_l(\theta Lu)^3} & \mcell{L_j^2\\(j\sigma x)\\a_\eta(aH^2u)^3} &  & \mcell{H_j(aHu)\\(\theta Lu)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 &  & \mcell{(\theta Lu)^3} & \mcell{K_l(KLu)^3\\L_j\\(aH^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
12 & \mcell{(aH^2u)^4} & \mcell{a_l(aLu)^2L_j\\H_{\vartheta}(\theta H^2u)^3\\\theta_\eta(\theta H^2u)^3} &  & \mcell{(KLu)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{(\nu\sigma j)} &  & \mcell{(aLu)^2L_j\\(\theta H^2u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{(\theta H^2u)^4} & \mcell{K_\eta(KH^2u)^4\\(a,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{L_\vartheta(\theta,H\!\cdot L,u)^4} &  & \mcell{(KH^2u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 &  & \mcell{(\theta,H\!\cdot L,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{K_\eta(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{(K,H\!\cdot L,u)^5} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{(KH^3u)^6} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the top row give the degree in the $x$, the numbers in the first column the degree in the $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2}{\(u\)\enspace \textbf{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries Table II (see p.~90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.46\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\ \hline
0 & \mcell{J} &  &  &  & \mcell{s} &  & \mcell{s_\vartheta^2} &  &  \\ \hline
1 &  &  &  &  &  &  & \mcell{(asu)} & \mcell{s_\vartheta} & \mcell{s_k^2\\(\Delta su)} \\ \hline
2 &  &  &  &  & \mcell{(asu)^2} & \mcell{s_\vartheta(\theta su)} & \mcell{(\Delta su)^2\\a_\nu s_\nu} & \mcell{((\vartheta\nu x)^2,s,u)s_\nu\\(\theta_\nu(\vartheta\nu x)^2,s,u)} &  \\ \hline
3 &  &  & \mcell{(asu)^3} & \mcell{s_\vartheta(\theta su)^2\\s_\nu} & \mcell{a_\nu s_\nu(asu)\\a_\nu^2(asu)} & \mcell{s_\eta} & \mcell{(\theta su)\\(a_\eta^2su)} & \mcell{s_k(Ksu)} & \mcell{(Nsu)^2\\(\vartheta\nu x)s_\nu\\((\vartheta\nu x)^2,s,u)} \\ \hline
4 & \mcell{(asu)^4} & \mcell{s_\vartheta(\theta su)^3} & \mcell{a_\nu^2(asu)^2} & \mcell{(\theta_\nu^3su)} & \mcell{(\theta su)^2} & \mcell{s_k(Ksu)^2\\a_\nu(asu)\\s_\nu(asu)} & \mcell{((\vartheta\nu x)^2,s,u)^2\\\theta_\nu s_\nu} & \mcell{s_\nu(\Delta su)\\(\Delta_\nu su)\\(aHu)s_\eta\\(a_\eta su)} &  \\ \hline
5 &  &  & \mcell{(\theta su)^3} & \mcell{s_k(Ksu)^3,s_j,\\s_\vartheta(\theta s^\prime u)^4\\s_\nu(asu)^2\\a_\nu(asu)^2} & \mcell{(Hsu)\\((\vartheta\nu x)^2,s,u)^3\\(\theta_\nu(\vartheta\nu x),s,u)^2\\(\theta_\nu^2su)} & \mcell{((j\nu x)^3,s,u)\\(aHu)^2s_\eta\\(a_\eta su)^2} & \mcell{(Ksu)^2\\s_l\\(\theta_\eta^2su)} &  & \mcell{((k\nu x)^2,s,u)^2\\K_\nu s_\nu} \\ \hline
\end{tabular}
\end{adjustbox}\par
\par\vskip 7pt
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.339\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|}
\hline
{} & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
0 &  &  & \mcell{s_n} & \mcell{(k\nu x)^3s_\nu} & \mcell{(\vartheta^2\nu x)^3s_\nu s_\vartheta\\\theta_\nu(\vartheta^2\nu x)^3s_\vartheta} &  & \mcell{\theta_\eta(\vartheta^2\eta x)^3s_\vartheta} &  \\ \hline
1 & \mcell{s_n(Nsu)\\(\vartheta\nu x)^2s_\nu} & \mcell{((k\nu x)^3,s,u)s_\nu\\(K_\nu(k\nu x)^3,s,u)} &  & \mcell{(K_\eta(k\eta x)^3,s,u)} &  & \mcell{(\vartheta^2\nu x)^3s_\nu} &  & \mcell{((\vartheta^2\eta x)^4,s,u)} \\ \hline
2 & \mcell{s_k\\(\theta_\eta(\vartheta\eta x)^2,s,u)} &  & \mcell{(k\nu x)^2s_\nu\\((k\nu x)^3,s,u)} &  & \mcell{((k\eta x)^3,s,u)} &  &  &  \\ \hline
3 & \mcell{((k\nu x)^3,s,u)^2} & \mcell{((\vartheta\eta x)^2,s,u)} &  &  &  &  &  &  \\ \hline
4 & \mcell{(\Delta_\eta su)} &  &  &  &  &  &  &  \\ \hline
5 &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the top row give the degree in the $x$, the numbers in the first column the degree in the $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-2}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \textbf{6--11}\qquad \Go{\Here-table-2-3}{12--23}}
\begin{center}\bfseries Table II (see p.~90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
6 & \mcell{(\theta su)^4} & \mcell{s_\nu(asu)^3\\a_\nu(asu)^3} & \mcell{(Hsu)^2\\(\theta_\nu(\vartheta\nu x),s,u)^3\\(\theta_\nu^2su)^2} & \mcell{(a_\eta su)^3\\(a_\eta(aHu),s,u)^2\\(a_\eta(aHu)^2,s,u)} & \mcell{(Ksu)^3} & \mcell{s_j(asu)\\((\vartheta\nu x),s,u)^2\\(\theta_\nu su)} & \mcell{((k\nu x)^2,s,u)^3} & \mcell{s_j(\Delta su)\\a_\nu(j\nu x)s_\nu\\((\vartheta\eta x),s,u)^2\\(\theta Hu)s_\eta\\(\theta_\eta su)} &  &  &  &  &  &  &  &  &  \\ \hline
7 & \mcell{(\theta_\nu(\vartheta\nu x),s,u)^4} & \mcell{(a_\eta(aHu),s,u)^3} & \mcell{(Ksu)^4\\(\theta_\eta^2(\theta Hu),s,u)^2\\(a_\nu^2\cdot a_\nu^2,s,u)^3} & \mcell{s_j(asu)^2\\s_k(Ks^2u)^5\\((\vartheta\nu x),s,u)^3\\(\theta_\nu su)^2} & \mcell{(j\nu x)s_\nu\\((j\nu x)^2,s,u)\\((aHu),s,u)^2\\((aHu)^2,s,u)} & \mcell{((\vartheta\eta x),s,u)^3\\(\theta_\eta su)^2} & \mcell{(aLu)^2s_l\\(a_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
8 & \mcell{(a_\nu^2\cdot a_\nu^2,s,u)^4} & \mcell{s_j(asu)^3\\s_k(Ks^2u)^6\\((\vartheta\nu x),s,u)^4\\(\theta_\nu su)^3} & \mcell{((j\nu x)^2,s,u)^2\\((aHu),s,u)^3\\((aHu)^2,s,u)^2} & \mcell{(Lsu)^2\\(a_\nu^2(j\nu x),s,u)^2\\(H_\vartheta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu),s,u)^2\\(\theta_\eta(\theta Hu)^2,s,u)} & \mcell{(a_lsu)^3} & \mcell{(K_\nu su)^2} &  & \mcell{(K_\eta su)^2} &  &  &  &  &  &  &  &  &  \\ \hline
9 & \mcell{(K_\nu^2su)^4\\((aHu),s,u)^4} & \mcell{(Lsu)^3\\(a_\nu^2(j\nu x),s,u)^3\\(\theta_\eta su)^4\\(\theta_\eta(\theta Hu),s,u)^3} & \mcell{(Ks^2u)^6\\(a_l(aLu)^2,s,u)^2\\(a_\nu^2\cdot H,s,u)^3} & \mcell{(K_\nu su)^3} & \mcell{(a_\nu(j\nu x),s,u)^2\\((\theta Hu),s,u)^2\\((\theta Hu)^2,s,u)} &  & \mcell{(\theta_lsu)^2} &  &  &  &  &  &  &  &  &  &  \\ \hline
10 &  & \mcell{(K_\nu su)^4\\(a_\nu^2\cdot a_\eta(aHu)^2,s,u)^3} & \mcell{(a_\nu(j\nu x),s,u)^3\\((\theta Hu),s,u)^3\\((\theta Hu)^2,s,u)^2\Sic{26}} & \mcell{((j\eta x),s,u)^2\\(H_jsu)\\((aLu)^2,s,u)^2\\((aLu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
11 & \mcell{(a_\nu(j\nu x),s,u)^4\\((\theta Hu),s,u)^4} & \mcell{(K_\eta(KHu)^2,s,u)^3\\((j\eta x),s,u)^3\\((aLu)^2,s,u)^3\\(a_\nu\cdot H,s,u)^4} & \mcell{(H^2su)^3\\(\theta_l(\theta Lu)^2,s,u)^2} &  & \mcell{((KHu)^2,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the top row give the degree in the $x$, the numbers in the first column the degree in the $u$.)\end{center}
\endgroup
\end{landscape}
\begin{landscape}
\thispagestyle{empty}\TableHead{2-3}{\(u\)\enspace \Go{\Here-table-2}{0--5}\qquad \Go{\Here-table-2-2}{6--11}\qquad \textbf{12--23}}
\begin{center}\bfseries Table II (see p.~90).\end{center}
\begingroup\setlength{\tabcolsep}{2.6pt}\setlength{\jot}{1.8pt}
\renewcommand{\arraystretch}{1.14}\footnotesize\centering
\noindent\begin{adjustbox}{max width=0.988\linewidth,max totalheight=0.825\textheight,center}
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|c|}
\hline
{} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\ \hline
12 &  & \mcell{(a_\eta(aHu)^2\cdot H,s,u)^3} & \mcell{((KHu)^2,s,u)^3} & \mcell{((aHu)H_j,s,u)^2\\((\theta Lu)^2,s,u)^2\\((\theta Lu)^3,s,u)} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
13 & \mcell{((KHu)^2,s,u)^4} & \mcell{((aHu)H_j,s,u)^3\\((\theta Lu)^2,s,u)^3\\(\theta_\nu\cdot H,s,u)^4} & \mcell{(L_jsu)^2\\((aH^2u)^3,s,u)^2\\((j\nu x)^2\cdot H,s,u)^3\\((aHu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
14 & \mcell{((j\nu x)^2\cdot H,s,u)^4\\((aHu)^2\cdot H,s,u)^4} & \mcell{(\theta_\eta(\theta Hu)^2\cdot H,s,u)^3} &  & \mcell{((KLu)^3,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
15 & \mcell{(a_l(aLu)^2\cdot H,s,u)^4} & \mcell{((KLu)^3,s,u)^3} & \mcell{((aLu)^2L_j,s,u)^2\\((\theta H^2u)^3,s,u)^2\\((\theta Hu)^2\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
16 & \mcell{((\theta Hu)^2\cdot H,s,u)^4\\(a_\nu\cdot H_j,s,u)^4} & \mcell{((j\eta x)\cdot H,s,u)^4\\(H_j\cdot H,s,u)^3\\((aLu)^2\cdot H,s,u)^4\\((aLu)^3\cdot H,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
17 & \mcell{(\theta_l(\theta Lu)^2\cdot H,s,u)^4} &  & \mcell{((KH^2u)^4,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
18 &  & \mcell{((\theta Lu)^2\cdot H,s,u)^4\\((\theta Lu)^3\cdot H,s,u)^3\\((aHu)^2\cdot H_j,s,u)^3} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
19 & \mcell{((aH^2u)^3\cdot H,s,u)^4\\(L_j\cdot H,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
20 &  & \mcell{((KLu)^3\cdot H,s,u)^4} & \mcell{((aLu)^3\cdot H_j,s,u)^2} &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
21 & \mcell{((\theta H^2u)^3\cdot H,s,u)^4\\((aLu)^2\cdot H_j,s,u)^4} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
22 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
23 & \mcell{((KH^2u)^4\cdot H,s,u)^4} & \mcell{((aH^2u)^3\cdot H_j,s,u)^3\Sic{27}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  \\ \hline
\end{tabular}
\end{adjustbox}\par
\vskip 6pt
\begin{center}\footnotesize (The numbers in the top row give the degree in the $x$, the numbers in the first column the degree in the $u$.)\end{center}
\endgroup
\end{landscape}
\PaperStart{3}{1910}{On the invariant theory of forms in n variables}\NFolio{3}{101}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries On the invariant theory of forms in $n$ variables\srcfn{1)}{Lecture delivered at the Salzburg meeting of natural scientists, 1909.}\par}
\vspace{1.2em}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Jahresbericht der DMV 19 (1910), pp. 101--104
\end{center}

\vspace{1em}In the projective invariant theory of forms in $n$ variables the main problem has been solved: the finiteness of the system of forms has been proved. But a number of further questions have not been treated, namely those that concern methods for investigating the relations among forms. I would like to report briefly on the results I have obtained on such questions, but for clarity I will first sketch the questions for ternary forms, where they are well known.

\leavevmode \NFolio{3}{102}I have in mind first the two fundamental theorems of the \protect\Example{97}symbolic method: the theorem that all invariant formations can be represented symbolically, and the second, that we get all the relations between invariants by successively applying a small number of symbolic identities; thus the symbolic method gives all the relations without leaving the domain of invariants.\srcfn{1)}{Study: Methoden zur Theorie der ternären Formen. II. \S~6. (Leipzig, Teubner 1889.)} Built on these are the processes for generating forms---the symbolic process of convolution and the nonsymbolic processes of differentiation---the theory of series expansions, and the like. I would also like to mention here a theorem I proved in my dissertation\srcfn{2)}{Über die Bildung des Formensystems der ternären biquadratischen Form. \S~1. (Crelle's Journal vol. 134. 1908.)}: all convolutions can be generated by successively applying the two possible ``cogredient'' convolutions; by these I mean, for a symbolic product $s_x t_x u_\sigma u_\tau$, the two convolutions $(stu)$ and $(\sigma\tau x)$. On this theorem we can build the theory of reducents and of reduction of systems of forms, along the same lines as in the binary case, as I showed in my dissertation.

When we pass to the $n$-ary case, even the first theorem of the symbolic method holds only with qualifications. As we know, already for quaternary forms there are, besides the point and plane coordinates $x$ and $u$, line coordinates $p_{ik}$, the minors of two rows of point coordinates. Similarly, in the $n$-ary case we have variable rows $p_\varrho$ whose individual entries are minors of $\varrho$ rows $x$, and symbol rows $S^\varrho$ whose entries behave like minors of $\varrho$ rows $s$ cogredient to the $u$. As we know, symbolic representation by determinants holds only if the symbol rows $S^\varrho$ are resolved into the rows $s$, which are then distributed among different determinants; only those aggregates of determinants that depend on the $S^\varrho$ have any real meaning. But there is no way to survey all the aggregates of determinants that do so; and so all the other theorems mentioned in the ternary case are lost.

I would now like to give a simple principle for getting a \emph{symbolic representation explicit in the rows $S^\varrho$}, and so recovering the other theorems as well. It is an application of the well-known theorem on corresponding matrices: ``To each variable row $p_\varrho$ we can assign, in a one-to-one correspondence, another row $q_{n-\varrho}$ whose individual entries are minors of $n-\varrho$ rows $u$ linked to the $\varrho$ rows $x$ by equations $(u\mid x)=0$ \NFolio{3}{103}.'' Likewise, to each symbol row $S^\varrho$ there corresponds another row $S_{n-\varrho}$ that behaves as if it were made up of $n-\varrho$ rows cogredient to the $x$. The theorem can also be stated in a second form suited to applications: ``To each matrix product $(v^{(1)}\ldots v^{(\varrho)}\mid y^{(1)}\ldots y^{(\varrho)})$,\srcfn{1)}{That is, the sum of the products of corresponding determinants formed from the matrix of the $\varrho$ rows $v$ and that of the $\varrho$ rows $y$.} where the rows of the second matrix are \protect\Example{59}contragredient to those of the first, there corresponds a determinant; conversely, every determinant can be turned into a matrix product with a prescribed number $\varrho$ of rows.'' This makes determinants and matrix products completely equivalent, and the first theorem of the symbolic method takes the form: ``All invariant formations can be represented symbolically by matrix products.'' Now with the help of variable rows it is very easy to form, from two symbol rows $S^\sigma$, $T^\tau$, a matrix product that contains these symbol rows \emph{explicitly}, and so represents an invariant formation of the form $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$, namely the following:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
 \qquad (\lambda=1,2\ldots\tau\ \text{or}\ n-\sigma).
\tag{1}
\end{equation}

More important is the converse: \emph{that all invariant formations can be represented explicitly by matrix products}, so that the process just given extends the process of convolution for binary and ternary forms. To prove this converse we have to extend the second theorem of the symbolic method to the $n$-ary case, that is, list all the independent indecomposable identities in which all the rows $S^\varrho$, $p_\varrho$ are taken as indecomposable. These identities follow from the known ones, which contain only rows $x$ and $u$,\srcfn{2)}{E. Pascal in Memorie d. R. Acc. d. Lincei. (4) 5 (1888), p. 375.} by replacing the product theorem for determinants by a system of product theorems for matrices, and by combining several matrix products into a single one by those very product theorems. This gives two dual formulas, of which only one is given here:
\begin{equation}
\begin{aligned}
 \pair{S^{\varrho_1}S^{\varrho_2}\ldots S^{\varrho_k}}{x p_{\varrho-1}}
 &=\sum_{i=1}^{k}\eps\,\bigl(S^{\varrho_1}\ldots S^{\varrho_{i-1}}S^{\varrho_{i+1}}\ldots S^{\varrho_k}q_{n-\varrho+1}\mid S_{n-\varrho_i}x\bigr);\\
 \varrho&=\sum_{i=1}^{k}\varrho_i\leqq n;\qquad \eps=\pm1.
\end{aligned}
\tag{2}
\end{equation}

The only specialization in these formulas, namely that a row $x$ enters, cannot be avoided; with completely general symbol and variable rows we arrive at a ``decomposition identity'', an identity in which a row $p_\varrho$ is decomposed into the individual rows $x$. Clebsch already used the simplest special case of the decomposition identity in his ``Fundamentalaufgabe der Invariantentheorie'' [Fundamental problem of invariant theory] \NFolio{3}{104}to derive the elementary covariants in the series expansions. With these identities, which take us from determinant expressions that are not explicit to matrix products, we can indeed show that the matrix representation gives the desired explicit symbolic representation.

For the process of convolution, however, a theorem entirely analogous to the one in the ternary case holds, and the reduction theorems can be built on it in much the same way. If we call the number $\lambda$ in (1) the defect of the convolution, and call convolutions for which $\sigma=\tau$ cogredient, \emph{then all convolutions can be generated by successively applying the cogredient convolutions of defect 1}. The proof of this theorem depends essentially on being able to replace the most general forms by ``normal forms'', that is, by forms that vanish identically when any of the invariant differential operations is applied to them. Mr. Mertens\srcfn{1)}{Über invariante Gebilde quaternärer Formen. Wiener Berichte. vol. 98. 1889.} proved this last fact for quaternary forms; since we know the most general differential operations---which, as we know, arise from the processes of convolution when symbol rows are replaced by differential symbols---we can use the decomposition identity to carry Mertens's proof over to the $n$-ary case almost word for word.

\PaperStart{4}{1911}{On the invariant theory of forms in n variables}\NFolio{4}{118}
\begin{center}\setcounter{footnote}{0}
{\Large\bfseries On the invariant theory of forms in $n$ variables\footnote{Cf. a short communication to the Salzburg meeting of natural scientists. Jahresbericht d. deutsch. Math.-Vereinigung. Vol.\ 19, p.\ 101.}\par}
\vspace{1.2em}
By Miss \emph{Emmy Noether} in Erlangen.\par
\medskip
Journal für die reine und angewandte Mathematik 139 (1911), pp. 118--154
\end{center}

\section*{Introduction.}In the projective invariant theory of forms in $n$ variables, the questions that follow on the main problem---the proof of the finiteness of the system of forms---have hardly been treated beyond the binary and ternary cases. These are the questions of how the forms depend on one another and of the methods for mastering these relations among forms. As has been fully proved in the binary and ternary cases, these methods rest essentially on two theorems that Mr. Study calls the ``fundamental theorems of the symbolic method'': the theorem that forms can be represented symbolically and the theorem on symbolic identities.\footnote{E. Study, \emph{Methoden zur Theorie der ternären Formen} (Leipzig, Teubner, 1889). II. \S~6. --- On the occurrence of these fundamental theorems in the invariant theory of special transformation groups as well, cf. Study, \emph{Das Apollonische Problem} (Math. Ann. vol. 49 [1897]) and Study, \emph{Zur Differentialgeometrie der analytischen Kurven} (Transactions of the American Math. Society, vol.~\href{https://doi.org/10.1090/S0002-9947-1909-1500824-2}{10} [printing~1] [1909]).} The latter theorem says that we get all relations between polynomial invariant formations by successively applying a small number of symbolic identities; thus the symbolic method, and it alone, gives us knowledge of the relations among forms without leaving the domain of invariants.

Mr. Gordan already pointed out the source of the difficulty in passing to $n$ variables \NFolio{4}{119}in the program he published at Erlangen\footnote{P. Gordan, über das Formensystem binärer Formen. p. 46. (Leipzig, Teubner, 1875).}: the first theorem of the symbolic method no longer holds in its general form. As we know, in the $n$-ary case there are variable rows of higher grade $p_\rho$\footnote{For the notation, cf. \S~1.} and, analogously, symbol rows of higher grade $S^\rho$; we arrive at these rows whether we start, as Clebsch originally did,\footnote{A. Clebsch, über eine Fundamentalaufgabe der Invariantentheorie. (Abh. der Ges. d. Wiss. zu Göttingen, vol. XVII, 1872).} from forms with arbitrarily many rows $p_\rho$, or, following F. Deruyts and A. Capelli, from forms that contain only arbitrarily many cogredient rows $x$.\footnote{Cf. A. Capelli, \emph{Lezioni sulla teoria delle forme algebriche} (Napoli 1902), \S\S~22--24, and the literature cited there.} Now there is no symbolic representation that contains the rows $p_\rho$, $S^\rho$ explicitly\footnote{For a more precise definition of ``explicit representation'', see \S~2.}; we have to resolve the $p_\rho$, $S^\rho$ into the individual rows $x$ and the rows $s$ contragredient to them, and distribute these among different determinants. We can, to be sure, use differential conditions (cf. formula (19.)) to verify that a given aggregate of determinants depends only on the rows $p_\rho$, $S^\rho$; but this does not give us an overview of all the invariant formations or of the processes for generating them.\footnote{Nor is an extension of the symbolism due to Mr. Study, very valuable for calculation (reported by F. Engel, Ber. d. K. Sächs. Ges. d. Wiss., math.-phys. Kl., 1900, p. 126, and, for the quaternary case, by E. Study, \emph{Geometrie der Dynamen}, p. 135), an explicit representation in our sense. It would hardly lead, for example, to the \emph{nonsymbolic} processes of differentiation for generating forms.}

In \S\S~2 and 6 we now show how, by using the ``theorem on corresponding matrices''\footnote{Apart from Grassmann's Ausdehnungslehre of 1862, no. 112, first in A. Brill, über zwei Berührungsprobleme, \S~2 (Math. Ann. vol. 4. 1871).}, we recover the first fundamental theorem in its generality, replacing representation by determinants with representation by ``matrix products''. In \S~2 we show that every matrix product that contains the rows $S^\rho,p_\rho$ \NFolio{4}{120}explicitly is an invariant formation of the ground form; the converse given in \S~6, that every invariant formation can be represented explicitly by matrix products, can be established only once we have extended the second fundamental theorem (\S\S~3--5).

This theorem is known for forms that contain only variable rows $x$.\footnote{E. Pascal, Giorn. di mat. 26 (1888), pp. 33, 102; Rendic. d. Accad. d. Linc. (4) 4 (1888), p. 119; ib. Mem. (4) 5 (1888), p. 375.} The general problem of listing all the indecomposable identities in which all the rows $S^\rho,p_\rho$ are treated as indecomposable was formulated by Mr. Study;\footnote{``Methoden \dots'', p. 204, note 17).} he also takes the number of identities that arise as a measure of how difficult the methods are in the $n$-ary case. Now that we can combine all the identities in a single formula (36.), this difficulty is at least reduced to a minimum. In applying it, however, we will often meet certain distinguished special cases of (36.), such as (20.), (21.), which are characterized by allowing explicit representation without substituting new rows; or formula (31.), which is called the ``decomposition identity'' because a row $p_\rho$ appears to be decomposed into the rows $y$.

It is now easy to build the rest of the theory on the two fundamental theorems. The first theorem gives the processes for generating forms directly---the \protect\Example{96}symbolic process of convolution and the nonsymbolic processes of differentiation\footnote{In the paper ``Invariante Gebilde von Nullsystemen'' [Invariant formations of null systems] (Sitzungsber. d. Ak. d. Wiss. Wien, vol. 97, Abt. IIa, 1888), Mr. Mertens arrived at the quaternary process of convolution by a different route, one that does not generalize directly. The alternating invariant of 6 rows $S^2$ that occurs there differs by an aggregate of even invariants from the one we get by applying substitution (11.) once. For a special case we also find the quaternary process of convolution in Mr. P. Gordan, \emph{Das simultane System von zwei quadratischen quaternären Formen} (Math. Ann. vol. 56. 1903).}---while the decomposition identity eliminates all the equivalent ones among them (\S~6). Knowing the processes of differentiation lets us extend the concept of a ``normal form'' to the $n$-ary \NFolio{4}{121}case and, using a method of proof given for the quaternary case by Mr. Mertens\footnote{F. Mertens, Über invariante Gebilde quaternärer Formen. (Sitzungsber. d. Ak. d. Wiss. Wien. vol. 98. Abt. IIa. 1889.)}, prove the theorem that a system of invariant formations can be replaced by an equivalent system of normal forms (\S~7). Under this last assumption I showed in my dissertation\footnote{Über die Bildung des Formensystems der ternären biquadratischen Form. (This journal, vol. 134. 1908.)} that the ternary process of convolution can be generated by successively applying two fundamental convolutions. Building on this theorem and the theory of series expansions, I then developed the main reduction theorems for systems of forms, introducing the concept of a ``form sequence''. In just the same way, in the $n$-ary case the process of convolution can be generated from $n-1$ fundamental convolutions (\S~8), and the reduction theorems can be set up (\S~9).

\paragraph{Postscript.}At the time of the Salzburg report, Professor E. Müller of Vienna pointed out to me that the calculus of matrix products on which this paper rests is in principle identical to the calculus of Grassmann's Ausdehnungslehre.\footnote{Hermann Graßmanns gesammelte mathematische und physikalische Werke. Second part of the first volume: Die Ausdehnungslehre von 1862. Edited by Fr. Engel in collaboration with H. Grassmann the Younger (Leipzig, Teubner 1896).} Indeed, Grassmann's ``combinatorial product'' $[S^{\rho_1}S^{\rho_2}\cdots S^{\rho_i}]$ can be seen as a matrix given by these rows (cf. \S~2): the ``progressive product'' as the matrix of the rows themselves, the ``regressive product'' as the matrix of the associated rows $S_{n-\rho_1},S_{n-\rho_2},\ldots S_{n-\rho_i}$, while the matrix corresponding to the ``mixed product'' arises when we combine several rows $S$ into new rows $P,Q$ by substitution (9.). Our ``associated row'' corresponds to Grassmann's ``complement'', and our ``matrix product'' to a ``mixed product of grade 0''.

With this correspondence, the expansion given in the Ausdehnungslehre of 1862, no. 113, becomes identical to a formula dual to our formula (32.). In the special case $\rho=1$, (32.) becomes (17.), and the dual formula becomes (16.). From these special cases of Grassmann's \NFolio{4}{122}expansion, Mr. Müller\footnote{E. Müller, Beiträge zur Graßmannschen Ausdehnungslehre. 1. Mitteilung: Einige allgemeine Sätze. (Sitzungsber. d. Ak. d. Wiss. Wien; vol. 118. Abt. IIa. July 1909), Theorems 16 and 18.} has recently derived the identities (20.), (21.) mentioned above.

Unlike the derivation of Grassmann and Müller, ours at the same time proves that the identities are \emph{complete}, which seems to be what matters most for the questions at hand; and it goes beyond (20.), (21.) to the most general indecomposable identities (36.), which do not seem to have been noticed until now.

\section*{\S~1. Notation and definitions. Summary of known results.}As usual, by the variable row $x$ we mean the row of elements $x_1,x_2,\ldots,x_n$, and likewise by the variable row $p_\rho$ ($\rho=1,2,\ldots,n-1$) the row of the $\binom n\rho$ elements $p_{i_1i_2\ldots i_\rho}$, where the $p_{i_1i_2\ldots i_\rho}$ denote the $\binom n\rho$ determinants formed from the matrix of the $\rho$ rows $x^{(1)},x^{(2)},\ldots,x^{(\rho)}$:
\[
\left|\begin{array}{cccc}
 x_{i_1}^{(1)}&x_{i_2}^{(1)}&\cdots&x_{i_\rho}^{(1)}\\
 x_{i_1}^{(2)}&x_{i_2}^{(2)}&\cdots&x_{i_\rho}^{(2)}\\
 \vdots&\vdots&&\vdots\\
 x_{i_1}^{(\rho)}&x_{i_2}^{(\rho)}&\cdots&x_{i_\rho}^{(\rho)}
\end{array}\right|,
\qquad (i_1<i_2<\cdots<i_\rho=1,2,\ldots,n).
\]
By the theorem on corresponding matrices\footnote{Cf., for example, Gordan-Kerschensteiner, \emph{Vorlesungen über Invariantentheorie}, vol. I, p. 99.}, to each row $p_\rho$ we can assign a second row $q_{n-\rho}$ in a one-to-one correspondence by the relation that holds for each entry of the row:
\begin{equation}
 p_{i_1i_2\ldots i_\rho}=(-1)^{\frac{\rho(\rho+1)}{2}+i_1+i_2+\cdots+i_\rho}q_{j_1j_2\ldots j_{n-\rho}},
\tag{1.}
\end{equation}
where the $i$'s and the $j$'s are each in increasing order and together make up a full permutation of the numbers 1 through $n$. The row $q_{n-\rho}$ consists of the $\binom n\rho$ determinants $q_{j_1j_2\ldots j_{n-\rho}}$ of the $(n-\rho)$th degree, formed from the matrix of $n-\rho$ rows $u^{(1)},u^{(2)},\ldots,u^{(n-\rho)}$ contragredient to the $x$. These rows satisfy the $\rho\cdot(n-\rho)$ conditions:
\begin{equation}
 (u^{(k)}\mid x^{(l)})=\sum_{\alpha=1}^{n}u_\alpha^{(k)}x_\alpha^{(l)}=0;
 \qquad (k=1,2,\ldots,n-\rho;\ l=1,2,\ldots,\rho).
\tag{2.}
\end{equation}
We take them to be normalized (with Clebsch\footnote{loc. cit., \S~5.}) \NFolio{4}{123}so that the factor of proportionality that would otherwise occur in (1.) is set equal to one.

According to Clebsch\footnote{loc. cit., \S~12.} (and likewise according to the later investigations of F. Deruyts and A. Capelli, cf. the introduction), the most general forms can be reduced to forms that contain at most one of each of the $n-1$ rows $p_\rho$, and so can be represented symbolically as follows:
\begin{equation}
 (S^1\mid p_1)^{m_1}(S^2\mid p_2)^{m_2}\cdots(S^{n-1}\mid p_{n-1})^{m_{n-1}},
\tag{3.}
\end{equation}
where, by analogy with (2.), we have set:
\[
 (S^\rho\mid p_\rho)=\sum S^{i_1i_2\ldots i_\rho}p_{i_1i_2\ldots i_\rho}.
\]
Because of the nonlinear identities among the entries of a row $p_\rho$, the symbol rows $S^\rho$ can be normalized to satisfy those very same identities, so that they behave like the determinants of a matrix with $\rho$ rows $s^{(1)},s^{(2)},\ldots s^{(\rho)}$ contragredient to the $x$.\footnote{Clebsch, loc. cit. \S~4.} Thus to each row $S^\rho$ we can assign another row $S_{n-\rho}$ in a one-to-one correspondence by the relation:
\begin{equation}
 S_{i_1i_2\ldots i_{n-\rho}}=(-1)^{\frac{(n-\rho)(n-\rho+1)}2+i_1+i_2+\cdots+i_{n-\rho}}S^{j_1j_2\ldots j_\rho},
\tag{4.}
\end{equation}
where again the $i$'s and the $j$'s are each in increasing order and together exhaust exactly the numbers 1 through $n$. The elements $S_{i_1i_2\ldots i_{n-\rho}}$ of the row $S_{n-\rho}$ behave like the determinants formed from the $(n-\rho)$ rows $\sigma^{(1)},\sigma^{(2)},\ldots\sigma^{(n-\rho)}$ cogredient to the $x$, and the rows $s$ and $\sigma$ are linked by the $\rho\cdot(n-\rho)$ conditions:
\begin{equation}
 (s^{(k)}\mid \sigma^{(l)})=0.\qquad(k=1,2,\ldots\rho;\ l=1,2,\ldots n-\rho).
\tag{5.}
\end{equation}
From relations (1.) and (4.), each factor in (3.) admits four equivalent symbolic representations:
\begin{equation}
 (S^\rho\mid p_\rho)=(S^\rho q_{n-\rho})=(S_{n-\rho}p_\rho)=(-1)^{\rho(n-\rho)}(q_{n-\rho}\mid S_{n-\rho})\footnotemark,
\tag{6.}
\end{equation}
\footnotetext{Cf. Clebsch, loc. cit. \S~5.} where, as throughout what follows, $(S^\rho q_{n-\rho})$ and $(S_{n-\rho}p_\rho)$ stand for the determinants $(s^{(1)}\cdots s^{(\rho)}u^{(1)}\cdots u^{(n-\rho)})$ and $(\sigma^{(1)}\cdots\sigma^{(n-\rho)}x^{(1)}\cdots x^{(\rho)})$; Laplace expansion shows that these depend only on the rows $S^\rho,q_{n-\rho}$ \NFolio{4}{124}and $S_{n-\rho},p_\rho$, respectively, as the notation above is meant to indicate. As explained above, the expressions $(S^\rho\mid p_\rho)$ and $(q_{n-\rho}\mid S_{n-\rho})$ mean the products of the matrices of the rows $s$ and $x$, and of the rows $u$ and $\sigma$, respectively; by a matrix product we mean the sum of the products of corresponding determinants, that is, the value of the determinant of the product matrix.

We follow Clebsch in calling the characteristic number $\rho\cdot(n-\rho)$ attached to a symbol row (or variable row) its \emph{weight},\footnote{Clebsch, loc. cit., \S~11.} the number $\rho$, which gives the number of rows $s$, its \emph{upper weight index}, and the number $n-\rho$, which gives the number of rows $\sigma$, its \emph{lower weight index}. From relations (4.) it follows that a symbol row can occur in one and the same relation once with its upper and once with its lower weight index; the same holds for the occurrence of the corresponding rows $p_\rho$ and $q_{n-\rho}$. One more point about our general notation: we denote variable rows of higher grade whose associated matrix consists of rows $x$ by $p$, those whose matrix consists of rows $u$ by $q$; symbol rows cogredient to the $x$ by lowercase Greek letters: $\sigma,\tau,\alpha,\beta$; those cogredient to the $u$ by lowercase Latin letters: $s,t,a,b$; and all other symbol rows by uppercase Latin letters with a weight index: $S^\sigma$, $T^\tau$, $A^\rho$ or $S_{n-\sigma}$, $T_{n-\tau}$, $A_{n-\rho}$. To match the upper or lower weight index, we also write the individual entries of a row with upper or lower indices, as for example in (4.).

\section*{\S~2. Representation by matrix products.}In what follows, by ``\emph{matrix product}'' we always mean the sum of the products of corresponding determinants of two matrices with the same number of rows, where the rows of the second matrix are contragredient to those of the first. The rows of either matrix can be: 1. given individually, 2. grouped into a single row $S^\rho$ as in (6.), 3. grouped into several rows $S^{\rho_1},S^{\rho_2}\ldots$. We denote the matrix product by the symbol $(\ \mid\ )$ used in (6.). The representation (6.) \NFolio{4}{125}is a special application of a second version of the theorem on corresponding matrices: ``\emph{To every matrix product with $\rho$ rows $(v^{(1)}v^{(2)}\cdots v^{(\rho)}\mid y^{(1)}\cdots y^{(\rho)})$ there corresponds a determinant; and conversely, to every determinant we can assign a matrix product with a prescribed number $\rho$ of rows ($\rho=1,2,\ldots,n-1$)}''.\footnote{For $\rho>n$, as we know, the matrix product vanishes; for $\rho=n$ it becomes the product of two determinants.} Indeed, we need only group the rows $y$ into a row $p_\rho$ (or the rows $v$ into a row $q_\rho$) and perform the substitutions given by (1.) to go from a given matrix product to the determinant and back. The value of the determinant, however, is not given in terms of its individual entries; we get it only by Laplace expansion. Since determinant and matrix product thus turn out to be equivalent, the theorem that forms can be represented symbolically (the first fundamental theorem) can also be stated this way:

\emph{Theorem I:} ``\emph{All invariant formations can be represented symbolically by matrix products, and conversely all matrix products are invariant formations}''.\footnote{Of course, only those aggregates of matrix products that depend on the symbol rows $S^\rho\ldots$ are invariant formations of \emph{given} ground forms.}

Representation by matrix products lets us overcome the essential difficulty caused by representation by determinants: that the representation is not explicit.\footnote{Cf. the introduction.} \emph{By ``explicit representation'' we mean one in which only the rows $S^\sigma,T^\tau,\ldots$ themselves occur, or rows $R^\rho$ uniquely derivable from them, and in which the individual constituent rows $s,t,\ldots$ no longer appear}. In \S~6 we will get, for all invariant formations that depend only on the symbol rows $S^\sigma,T^\tau,\ldots$, a representation explicit in these symbol rows, and with it the extension of the generating processes, the process of convolution and the processes of differentiation, to the $n$-ary case. We can see why explicit representation is possible: only the simplest matrix products correspond exactly to the determinants that occur in representation by determinants, so all the other matrix products combine several determinants into a single expression. For if we resolve the symbol and variable rows into the individual rows $s,u,x$, the first fundamental theorem in its usual \NFolio{4}{126}form necessarily gives an aggregate of determinants. Conversely, we can use the second fundamental theorem (\S~6) to prove that all aggregates of determinants that represent invariant formations of given ground forms can be combined into explicit matrix products.

To get from two symbol rows $S^\sigma,T^\tau$, with the help of variable rows, an invariant formation of the ground form $(S^\sigma\mid p_\sigma)(T^\tau\mid p_\tau)$ that contains all the rows explicitly (the \emph{process of convolution}), we need only form a matrix product of the third kind in the definition at the start of the section:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}},
 \qquad (\lambda=1,2,\ldots,\tau,n-\sigma\footnotemark).
\tag{7.}
\end{equation}
\footnotetext{The number $\lambda$ always runs up to the smaller of the last two numbers given.} Expanded, (7.) gives: \begingroup \setlength{\arraycolsep}{2pt}
\begin{equation}
\begin{aligned}
&\pair{v^{(1)}\cdots v^{(n-\sigma-\lambda)}s^{(1)}\cdots s^{(\sigma)}}
       {\alpha^{(1)}\cdots\alpha^{(n-\tau)}y^{(1)}\cdots y^{(\tau-\lambda)}} \\
&=\sum
\left|\begin{array}{ccc}
 v_{i_1}^{(1)}&\cdots&v_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 v_{i_1}^{(n-\sigma-\lambda)}&\cdots&v_{i_{n-\lambda}}^{(n-\sigma-\lambda)}\\
 s_{i_1}^{(1)}&\cdots&s_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 s_{i_1}^{(\sigma)}&\cdots&s_{i_{n-\lambda}}^{(\sigma)}
\end{array}\right|
\left|\begin{array}{ccc}
 \alpha_{i_1}^{(1)}&\cdots&\alpha_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 \alpha_{i_1}^{(n-\tau)}&\cdots&\alpha_{i_{n-\lambda}}^{(n-\tau)}\\
 y_{i_1}^{(1)}&\cdots&y_{i_{n-\lambda}}^{(1)}\\
 \vdots&&\vdots\\
 y_{i_1}^{(\tau-\lambda)}&\cdots&y_{i_{n-\lambda}}^{(\tau-\lambda)}
\end{array}\right|\\
&=\sum_{i,k,l}\eps\,q_{k_1k_2\ldots k_{n-\sigma-\lambda}}
 S^{k_{n-\sigma-\lambda+1}\ldots k_{n-\lambda}}
 T_{l_1\ldots l_{n-\tau}}
 p_{l_{n-\tau+1}\ldots l_{n-\lambda}},
\end{aligned}
\tag{8.}
\end{equation}
\endgroup that is, an expression that depends only on the rows $S,T,q,p$. Here $\eps=\pm1$\footnote{We will keep this notation throughout.}, and the sum is to be understood as follows: the indices of each row $S\ldots$ are in increasing order, and for each combination $i_1i_2\ldots i_{n-\lambda}$ the $k$'s and the $l$'s each run through all the permutations of the numbers $i$ still possible. We call the number $\lambda$ entering (7.) the \emph{defect of the convolution} in the case $\sigma\geqq\tau$; the reason for this last restriction will become clear in \S~6.

We can take the determinants of the two matrices in (7.) as the entries of new rows $Q^{n-\lambda},P_{n-\lambda}$, and let $Q_\lambda,P^\lambda$ be their associated rows. By (8.) we can express these rows $Q,P$ in terms of the original $S$ \NFolio{4}{127}and $q$, and $T$ and $p$, respectively. We indicate this by the equations:
\begin{equation}
\begin{aligned}
 q_{n-\sigma-\lambda}S^\sigma&=Q^{n-\lambda}\sim Q_\lambda, &\quad\text{or also}\quad Q_\lambda&=[q_{n-\sigma-\lambda}S^\sigma]_\lambda,\\
 T_{n-\tau}p_{\tau-\lambda}&=P_{n-\lambda}\sim P^\lambda, &\quad\text{or also}\quad P^\lambda&=[T_{n-\tau}p_{\tau-\lambda}]^\lambda.
\end{aligned}
\tag{9.}
\end{equation}
Taking (4.) into account, we then have, as in (6.), four equivalent symbolic representations of the matrix product (7.):
\begin{equation}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
=(q_{n-\sigma-\lambda}S^\sigma P^\lambda)=(Q_\lambda T_{n-\tau}p_{\tau-\lambda})=(-1)^{\lambda(n-\lambda)}\pair{P^\lambda}{Q_\lambda}.
\tag{10.}
\end{equation}
We can make another substitution of new rows in (7.) by setting:
\begin{equation}
 \pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 =\pair{R^{\sigma+\lambda}}{p_{\sigma+\lambda}}\pair{R^{\tau-\lambda}}{p_{\tau-\lambda}}.
\tag{11.}
\end{equation}
Here too, (8.) shows that the products of the entries of the rows $R$ can be expressed uniquely in terms of the rows $S$ and $T$. We will use substitutions (9.) and (11.) especially when taking a further convolution of (7.) with other rows.

The matrix representation lets us state invariantly the quadratic relations among the entries of a row $p_\rho$ (from which, as we know, all the others follow), that is, by \S~1, the relations linear in the coefficients of the ground form that the rows $S^\rho$ satisfy. These are the identities:
\begin{equation}
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}=0\footnotemark,
 \qquad (\lambda=1,2,\ldots,\rho,n-\rho),
\tag{12.}
\end{equation}
\footnotetext{Cf. an addendum by Study in Grassmann's works, first volume, second part, p. 510 (the condition for a quantity $S^\rho$ to be simple).} where the $p$ and $q$ are to be taken as arbitrary quantities. We will see in \S~5 that the identities with odd defect $\lambda$ follow from those of higher defect. Relations (12.) follow directly from relations (5.); for we have:
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{S_{n-\rho}p_{\rho-\lambda}}
 =(v^{(1)}\cdots v^{(n-\rho-\lambda)}s^{(1)}\cdots s^{(\rho)}\mid \sigma^{(1)}\cdots\sigma^{(n-\rho)}y^{(1)}\cdots y^{(\rho-\lambda)}),
\]
and by (5.) the product theorem gives a vanishing determinant with $(n-\lambda)$ rows. The identities (12.) say that to find all types of convolutions it suffices to take convolutions of the product of forms linear in each variable row; or, by \S~6, that the normalized form $(S^\rho\mid p_\rho)^m$ has no invariant formation linear in the coefficients.

The \NFolio{4}{128}conditions (12.) are also \emph{sufficient} to characterize the rows $p_\rho$. For the property that the individual entries of $p_\rho$ are determinants of a matrix is invariant, and therefore must also be expressible invariantly; but by Theorem VI, conditions (12.) give the strongest possible invariant restriction on the $p_\rho$, namely that the linear form formed with the row $p_\rho$ as its coefficients has no invariant formations at all.

\section*{\S~3. The symbolic identities\footnotemark.}\footnotetext{On how the problem is stated and on its literature, cf. the introduction.}%
We must now extend the second fundamental theorem of the symbolic method, that is, list all the irreducible indecomposable identities in which all the rows $S^\rho,p_\rho$ are taken as indecomposable. We make one further convention: in keeping with the roles of symbol and variable rows, we count as composite those identities that arise when we specialize the variable row $p_\rho$ to $p_{\rho-1}y$ and apply one of the identities of the system to the resulting expressions; on the other hand, identities containing $k$ symbol rows are to count as indecomposable even if they arise by this process from identities with fewer symbol rows. The rows $S^\rho,p_\rho$ need not occur explicitly in the identities; to treat them as indecomposable quantities, it suffices to show that the matrix products that occur depend only on these rows. But we will show that in this case we can always get an explicit representation, sometimes by applying substitution (11.). Using the principle of matrix representation, we get the general identities from the special ones given by Mr. Pascal, which contain only rows $x$ and $u$ and directly extend those Mr. Study gave for the ternary case:
\begin{align}
\sum_{i=1}^n(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}u)&=(-1)^{n+1}\pair{u}{x}(a^{(1)}\cdots a^{(n)}),\tag{13.}\\
\sum\pm\pair{a^{(1)}}{x^{(1)}}\pair{a^{(2)}}{x^{(2)}}\cdots\pair{a^{(n)}}{x^{(n)}}&=(a^{(1)}\cdots a^{(n)})(x^{(1)}\cdots x^{(n)}),\tag{14.}\\
\sum_{i=1}^n(-1)^{i+1}\pair{u}{\alpha^{(i)}}(\alpha^{(1)}\cdots\alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(n)}\Sic{28}x)&=(-1)^{n+1}\pair{u}{x}(\alpha^{(1)}\cdots\alpha^{(n)}).\tag{15.}
\end{align}
Two \NFolio{4}{129}further identities follow from (13.) and (15.) by the substitutions $(a^{(i)}\mid x)=(a^{(i)}q_{n-1})$ and $(u\mid \alpha^{(i)})=(p_{n-1}\alpha^{(i)})$, respectively, so from our point of view they do not count as essentially different. (14.) is the product theorem for determinants; we want to show how to replace (13.) and (14.) (and, dually, (15.) and (14.)) by the system of suitably formed product theorems for matrices. First for matrices with $\rho$ rows and then for matrices with $(\rho-1)$ rows, the product theorem reads:
\[
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
=(a^{(1)}a^{(2)}\cdots a^{(\rho)}\mid xy^{(2)}\cdots y^{(\rho)})
=\sum\pm\pair{a^{(1)}}{x}\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}},
\]

\[
\begin{aligned}\sum\pm\pair{a^{(2)}}{y^{(2)}}\cdots\pair{a^{(\rho)}}{y^{(\rho)}}
&=(a^{(2)}\cdots a^{(\rho)}\mid y^{(2)}\cdots y^{(\rho)})
\\&=(a^{(2)}\cdots a^{(\rho)}\mid p_{\rho-1})=(a^{(2)}\cdots a^{(\rho)}q_{n-\rho+1}\Sic{29});\end{aligned}
\]
from this follows the system of product theorems, with $\rho=2,3,\ldots n$:
\begin{equation}
\begin{aligned}
\pair{a^{(1)}a^{(2)}\cdots a^{(\rho)}}{xp_{\rho-1}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\mid p_{\rho-1})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}q_{n-\rho+1}).\footnotemark
\end{aligned}
\tag{16.}
\end{equation}
\footnotetext{Identities (16.) can also be seen as identities (13.) taken over from the case of $\rho$ variables.} For $\rho=n$, (16.) becomes (13.); if we specialize further, setting $p_{n-1}=y^{(2)}p_{n-2}$, $p_{n-2}=y^{(3)}p_{n-3}$, and so on, and apply identities (16.) to the expressions $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(n)}\mid y^{(2)}p_{n-2})$, $(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(k-1)}a^{(k+1)}\cdots a^{(n)}\mid y^{(3)}p_{n-3})$, and so on, we get from (13.) to (14.). So by our definition identity (14.) is composed of identities (16.); or, the system (16.) is equivalent to identities (13.) and (14.). The system (16.) meets one of the conditions required of the general identities; it contains the row $p_{\rho-1}$ as an indecomposable quantity and at the same time explicitly. It is the only system that meets this requirement and no other. For we cannot form any further determinants or matrix products from the rows $a,x,p$; but there can be no relations between these independent of (16.), since otherwise eliminating $(a^{(1)}\cdots a^{(\rho)}\mid xp_{\rho-1})$ would give a relation among $\rho$ ($\rho\leqq n$) expressions $(a^{(i)}\mid x)(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho)}\Sic{31}q_{n-\rho+1})$, whereas by (13.) at least $n+1$ such expressions must occur in a relation. Analogous reasoning gives the system equivalent to (15.) and (14.):
\begin{equation}
\begin{aligned}
\pair{u q_{\rho-1}}{\alpha^{(1)}\cdots \alpha^{(\rho)}}
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(q_{\rho-1}\mid \alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)})\\
 &=\sum_{i=1}^{\rho}(-1)^{i+1}\pair{u}{\alpha^{(i)}}(p_{n-\rho+1}\alpha^{(1)}\cdots \alpha^{(i-1)}\alpha^{(i+1)}\cdots \alpha^{(\rho)}).
\end{aligned}
\tag{17.}
\end{equation}
To \NFolio{4}{130}pass from (16.) to identities between arbitrary rows $A^{\rho_1},B^{\rho_2},\ldots,x,p$, we note that these identities must become identical to (16.) as soon as we resolve the rows: $A^{\rho_1}=a^{(1)}a^{(2)}\cdots a^{(\rho_1)}$, $B^{\rho_2}=b^{(1)}b^{(2)}\cdots b^{(\rho_2)}$, and so on, and that they can be combined into final expressions only by the operations determined by (16.), once the individual expressions are of the type occurring in (16.). Thus, if we also set
\begin{equation}
 \rho=\rho_1+\rho_2+\cdots+\rho_k\Sic{32}\leqq n,
\tag{18.}
\end{equation}
we get:
\begin{align*}
&\pair{a^{(1)}\cdots a^{(\rho_1)}b^{(1)}\cdots b^{(\rho_2)}\cdots k^{(1)}\cdots k^{(\rho_k)}}{xp_{\rho-1}}
  =\pair{A^{\rho_1}B^{\rho_2}\cdots K^{\rho_k}}{xp_{\rho-1}} \\
&\quad=\sum_{i=1}^{\rho_1}(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad+(-1)^{\rho_1\rho_2}\sum_{i=1}^{\rho_2}(-1)^{i+1}\pair{b^{(i)}}{x}(b^{(1)}\cdots b^{(i-1)}b^{(i+1)}\cdots b^{(\rho_2)}\Sic{33}A^{\rho_1}\cdots K^{\rho_k}q_{n-\rho+1})\\
&\qquad\vdots\\
&\qquad+(-1)^{(\rho_1+\cdots+\rho_{k-1})\rho_k}\Sic{34}\sum_{i=1}^{\rho_k}(-1)^{i+1}\pair{k^{(i)}}{x}(k^{(1)}\cdots k^{(i-1)}k^{(i+1)}\cdots k^{(\rho_k)}A^{\rho_1}\cdots (K-1)^{\rho_{k-1}}q_{n-\rho+1}).
\end{align*}
Now each individual sum (but no part of it by itself) does indeed contain the rows $A^{\rho_1},B^{\rho_2}\ldots$ as indecomposable quantities; for it satisfies the necessary and sufficient conditions for this:\footnote{Capelli, loc. cit. \S~23, gives sufficient conditions: $\bigl(a^{(k)}\mid \frac{\partial}{\partial a^{(i)}}\bigr)=0$, $(k>i,\ i=1,2,\ldots,\rho_1-1)$. The easiest way to get the necessary and sufficient conditions from these is to apply the Poisson bracket process as in Wellstein, Von den Differentialgleichungen der projektiven Invarianten, Math. Ann. 67 (1909) \S~3.}
\begin{equation}
 \left(a^{(i+1)}\middle|\frac{\partial}{\partial a^{(i)}}\right)=0;\ \ldots\ ;
 \left(k^{(j+1)}\middle|\frac{\partial}{\partial k^{(j)}}\right)=0.
 \quad (i=1,2,\ldots,\rho_1-1;\ j=1,2,\ldots,\rho_k-1).
\tag{19.}
\end{equation}
We show that it also contains all the rows explicitly. For if we set $B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}=q_{n-\rho_1+1}$, then by (16.) and (10.) we get:
\begin{align*}
&\sum(-1)^{i+1}\pair{a^{(i)}}{x}(a^{(1)}\cdots a^{(i-1)}a^{(i+1)}\cdots a^{(\rho_1)}q_{n-\rho_1+1})\\
\qquad{}
&=\pair{A^{\rho_1}}{xp_{\rho_1-1}}\\
&=(A_{n-\rho_1}xp_{\rho_1-1})=(-1)^{(\rho_1+1)(n+1)}\pair{q_{n-\rho_1+1}}{A_{n-\rho_1}x}\\
&=(-1)^{(\rho_1+1)(n+1)}\pair{B^{\rho_2}\cdots K^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_1}x}.
\end{align*}
If we calculate \NFolio{4}{131}the other sums in the same way and then, since the weight indices already distinguish the rows, set $B^{\rho_2}=A^{\rho_2}$, $C^{\rho_3}=A^{\rho_3},\ldots$, we get the desired identities:
\begin{equation}
\begin{aligned}
\pair{A^{\rho_1}A^{\rho_2}\cdots A^{\rho_k}}{xp_{\rho-1}}
&=\sum_{i=1}^{k}(-1)^{\delta_i}\pair{A^{\rho_1}\cdots A^{\rho_{i-1}}A^{\rho_{i+1}}\cdots A^{\rho_k}q_{n-\rho+1}}{A_{n-\rho_i}x},\\
\delta_i&=(\rho_1+\rho_2+\cdots+\rho_{i-1})\rho_i+(\rho_i+1)(n+1),
\end{aligned}
\tag{20.}
\end{equation}
and from (17.) their duals:
\begin{equation}
\begin{aligned}
\pair{u q_{\sigma-1}}{A_{\sigma_1}A_{\sigma_2}\cdots A_{\sigma_k}}
&=\sum_{i=1}^{k}(-1)^{\eps_i}\pair{u A^{n-\sigma_i}}{p_{n-\sigma+1}A_{\sigma_1}\cdots A_{\sigma_{i-1}}A_{\sigma_{i+1}}\cdots A_{\sigma_k}},\\
\eps_i&=(\sigma_1+\sigma_2+\cdots+\sigma_{i-1})\sigma_i+(\sigma_i+1)(n+\sigma).
\end{aligned}
\tag{21.}
\end{equation}
\emph{Theorem II.} \emph{(20.) and (21.) exhaust all the indecomposable identities between the rows $A^{\rho_i},x,p$ and $A_{\sigma_i},u,q$, respectively, and at the same time all the indecomposable identities that allow explicit representation without making substitution (11.)}.

The first part of the theorem follows from the arguments used to derive (20.) and (21.); the second follows from the impossibility of an identity between two symbol rows of the form
\[
\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}
=\eps_1\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}
+\eps_2\pair{q_\rho q_{n-\tau}}{B_{\rho+\sigma-\tau}A_{n-\sigma}},
\]
where $\rho\leqq\tau\leqq\sigma$ and none of the rows has weight $1\cdot(n-1)$. (Other assumptions on $\rho,\tau,\sigma$ can be brought back to these by interchanging the names of the rows.) We can see this impossibility, for example, from expansion (8.) with the specialization $q_\rho=lM^{\rho-1}$, $q_{n-\tau}=lN^{n-\tau-1}$, if we set $l_1=1$; $M^{2,3,\ldots\rho}=1$; $A^{\rho+1,\ldots\rho+\sigma}=1$, and set all other elements of the rows $l,M,A$ equal to zero, while $N$ and $B$ are arbitrary. Now, by resolving a row $p_\tau$ into $y^{(1)}y^{(2)}\cdots y^{(\tau)}$, identities between arbitrary rows become identities composed of (20.); so the second part of the assertion is proved as soon as we can generate (20.) from identities with only two symbol rows. Indeed, from
\begin{equation}
\pair{A^{\rho_1}A^{\rho_2}}{xp_{\rho-1}}
=\eps\pair{A^{\rho_1}q_{n-\rho+1}}{A_{n-\rho_2}x}
+\pair{A^{\rho_1}}{xp_{\rho_1-1}},
\quad \text{where }p_{\rho_1-1}\sim A^{\rho_2}q_{n-\rho+1},
\tag{20a.}
\end{equation}
by the specialization $A^{\rho_1}=B^{\sigma_1}B^{\sigma_2}$, that is, by
\[
\pair{B^{\sigma_1}B^{\sigma_2}}{xp_{\rho_1-1}}
=\eps\pair{B^{\sigma_1}q_{n-\rho_1+1}}{B_{n-\sigma_2}x}
+\pair{B^{\sigma_1}}{xp_{\sigma_1-1}},
\quad \text{where } p_{\sigma_1-1}\sim B^{\sigma_2}q_{n-\rho_1+1},
\]
we get an identity (20.) in three symbol rows; and by further specializations $B^{\sigma_1}=C^{\tau_1}C^{\tau_2}$ and so on, we get the general identities (20.). The nonexistence \NFolio{4}{132}of an explicit representation of an identity between two symbol rows and two arbitrary variable rows thus lets us conclude that there is none for arbitrarily many symbol rows either, provided that the variable rows contain no row $x$ or $u$.

\section*{\S~4. The decomposition identities.}We now consider the most general case of identities between arbitrary symbol and variable rows in whose final expressions, without making substitution (11.), a row $p_\tau$ appears decomposed into its individual rows $y^{(1)}\cdots y^{(\tau)}$. We call these identities ``decomposition identities''. Following up on the remark at the end of the preceding section, we first determine them for the case of only two symbol rows, so we expand the expression $\pair{q_\rho A^\sigma}{B_{\rho+\sigma-\tau}p_\tau}$. We set
\begin{equation}
\begin{aligned}
q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}&\sim p_{n-\rho}\,y^{(i_1)}\cdots y^{(i_\alpha)},\qquad
p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}=y^{(i_{\alpha+1})}\cdots y^{(i_\tau)},\qquad
p_\tau=y^{(1)}\cdots y^{(\tau)}.
\end{aligned}
\tag{22.}
\end{equation}
For the numbers $\rho,\sigma,\tau$ there are four cases to distinguish:
\[
\begin{array}{llll}
1)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\leqq\sigma;\\[2pt]
2)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\leqq\sigma;\\[2pt]
3)&\rho+\sigma\leqq n,& \tau\leqq\rho,& \tau\geqq\sigma;\\[2pt]
4)&\rho+\sigma\leqq n,& \tau\geqq\rho,& \tau\geqq\sigma.
\end{array}
\]
We will take the first and then characterize the others briefly. By (20.), (10.), and (9.), if we split the row $y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$ into $y^{(1)}$ and $y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}$, we get
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{y^{(1)}y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}
&=\pair{q_{\rho-1}^{(1)}A^\sigma}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}\\
&\quad+(-1)^\rho\pair{q_\rho[A_{n-\sigma}y^{(1)}]^{\sigma-1}}{y^{(2)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{23.}
\end{equation}
The last term in (23.) now has exactly the form of the original expression---only $\sigma$ has been replaced by $\sigma-1$, and $\tau$ by $\tau-1$---so equation (23.) applies to it again. Thus, since $\tau\leqq\sigma$, we can apply operation (23.) $\tau$ times and, taking (10.) into account, reach the relation
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma+(\sigma+\tau)(n+1)}
  \pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}y^{(2)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{24.}
\end{equation}
Each term under the summation sign is now again of the original type; $\rho$ has been replaced by $\rho-1$, $\sigma$ by $\sigma-i_1+1$, and $\tau$ by $\tau-i_1$ \NFolio{4}{133}, so condition 1) holds all the more. Therefore, since $\tau\leqq\rho$, we can apply operation (24.) $\tau$ times and get the desired decomposition identity:
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=\eps_{i_0}\pair{q_\rho B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_\tau}\\
&\quad+\sum_{i_1=1}^{\tau}\eps_{i_1}
 \pair{q_{\rho-1}^{(i_1)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-1}^{(i_1)}}\\
&\quad+\sum_{i_2=i_1+1}^{\tau}\eps_{i_2}
 \pair{q_{\rho-2}^{(i_1i_2)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-2}^{(i_1i_2)}}\\ &\quad\vdots\\
&\quad+\eps_{i_\tau}\pair{q_{\rho-\tau}^{(i_1i_2\ldots i_\tau)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}}\\
&=\sum_{\alpha=0}^{\tau}\sum_{i_\alpha=i_{\alpha-1}+1}^{\tau}\eps_{i_\alpha}
 \pair{q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}}.
\end{aligned}
\tag{25.}
\end{equation}
For the modulus $\eps$ we get from (24.)
\begin{equation}
\begin{aligned}
\eps_{i_\alpha}&=(-1)^{\delta_{i_\alpha}},\qquad
\delta_{i_\alpha}=\sum_{\beta=1}^{\alpha}(\rho-\beta+1)(i_{\beta-1}+i_\beta+1)\\
&\quad +(\rho-\alpha)(\sigma+i_\alpha+\alpha)+(\sigma+\tau+\alpha)(n+1),
\end{aligned}
\tag{26.}
\end{equation}
where we set $i_0=0$. The summation sign in (25.) is to be understood as follows: to each combination $i_1i_2\ldots i_{\alpha-1}$, where $i_1<i_2\cdots<i_{\alpha-1}$, we append all the values $i_\alpha$ for which $i_{\alpha-1}<i_\alpha\leqq\tau$. As we readily see using (26.), the individual sums in (25.) satisfy the differential equations analogous to (19.):
\begin{equation}
 \left(\frac{\partial}{\partial y^{(i)}}\middle|y^{(i+1)}\right)=0,
 \qquad (i=1,2,\ldots\tau-1).
\tag{27.}
\end{equation}
They therefore depend only on the row $p_\tau$. Thus the decomposition identity is an indecomposable identity between the rows $A,B,q,p$; we return to its explicit representation in the next section.

In \emph{case} 2), operation (23.) can likewise be applied $\tau$ times, but operation (24.) stops after the $\rho$th application. Thus in the final expression of (25.) the first summation sign is to be replaced by $\sum_{\alpha=0}^{\rho}$. In \emph{cases} 3) and 4), operation (23.) can be carried out only $\sigma$ times; relation (24.) is then replaced by
\begin{equation}
\begin{aligned}
\pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
&=(-1)^{\rho\sigma}
 (q_{\rho-(\tau-\sigma)}^{(\sigma+1\ldots\tau)}B^{n-\rho+\tau-\sigma})(A_{n-\sigma}p_{\tau-(\tau-\sigma)}^{(\sigma+1\ldots\tau)})\\
&\quad+\sum_{i_1=1}^{\sigma}(-1)^{\rho(i_1-1)}
 \pair{q_{\rho-1}^{(i_1)}[A_{n-\sigma}y^{(1)}\cdots y^{(i_1-1)}]^{\sigma-i_1+1}}
 {y^{(i_1+1)}\cdots y^{(\tau)}B_{\rho+\sigma-\tau}}.
\end{aligned}
\tag{28.}
\end{equation}
Repeating (28.) $(\tau-\sigma)$ times, with the summation sign changing to $\sum_{i_\beta=i_{\beta-1}+1}^{\sigma+\beta-1}$---as the $(\sigma-i_1+1)$ successive \NFolio{4}{134}applications of (23.) to the terms under the summation sign in (28.) show---gives all the terms of the individual sum in (25.) corresponding to the index $\alpha=\tau-\sigma$, with the appropriate signs. But then cases 3) and 4) pass into cases 1) and 2), for the numbers corresponding to $\sigma,\tau$ become $\sigma'=\sigma-i_{\tau-\sigma}+\tau-\sigma$, $\tau'=\tau-i_{\tau-\sigma}=\sigma'$; and as the procedure continues, we have $\tau'<\sigma'$. Thus in the final expression of (25.) the first summation sign is to be replaced by $\sum_{\alpha=\tau-\sigma}^{\tau,\rho}$.

In the same way, (21.) gives the dual decomposition identity, in which a row $q_\rho$ is decomposed into the individual rows $v^{(1)},\ldots,v^{(\rho)}$. If we set
\begin{equation}
 \dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}\sim v^{(i_1)}\cdots v^{(i_\beta)}q_{n-\tau};\qquad
 \dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}=v^{(i_{\beta+1})}\cdots v^{(i_\rho)};\qquad
 q_\rho=v^{(1)}\cdots v^{(\rho)},
\tag{29.}
\end{equation}
we get
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\beta}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
   \sum_{i_\beta=i_{\beta-1}+1}^{\rho}\eps
\pair{\dot q_{\rho-\beta}^{(i_1\ldots i_\beta)}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}\dot p_{\tau-\beta}^{(i_1\ldots i_\beta)}} ,
\tag{30.}
\end{equation}
where the summation index $\beta$ runs from the greater of the lower bounds to the smaller of the upper bounds. All the terms of an individual sum in (25.) and (30.) are polars of a single form, formed by the polar processes
\[
\left(\frac{\partial}{\partial p_{\tau-\alpha}}\middle|p_{\tau-\alpha}^{(i_1\ldots i_\alpha)}\right),\qquad
\left(q_{\rho-\alpha}^{(i_1\ldots i_\alpha)}\middle|\frac{\partial}{\partial q_{\rho-\alpha}}\right).
\]
To express this, we use $\Pi$ to denote an aggregate of such polar operations multiplied by constants, and in place of (25.) and (30.) we get the relation
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \Pi\pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}.
\tag{31.}
\end{equation}

\section*{\S~5. The decomposition identities in explicit form.}If in case 4) of (25.) we specialize $\tau$ to $\sigma+\rho$, we get
\begin{equation}
 \pair{q_\rho A^\sigma}{y^{(1)}\cdots y^{(\rho+\sigma)}}
 =\sum_{i_\rho=i_{\rho-1}+1}^{\tau}
 \eps_{i_\rho}\pair{q_\rho}{y^{(i_1)}\cdots y^{(i_\rho)}}
 \pair{A^\sigma}{y^{(i_{\rho+1})}\cdots y^{(i_{\rho+\sigma})}},
\tag{32.}
\end{equation}
where $\eps_{i_\rho}=(-1)^{\delta_{i_\rho}}$, with $\delta_{i_\rho}=\rho(\rho+1)/2+i_1+\cdots+i_\rho$ in this case. This is a more general form of the product theorem for matrices than (16.) and (17.), and follows by Laplace expansion of the determinant of the product matrix:
\[
 \sum\pm\pair{v^{(1)}}{y^{(1)}}\cdots\pair{v^{(\rho)}}{y^{(\rho)}}\pair{a^{(1)}}{y^{(\rho+1)}}\cdots\pair{a^{(\sigma)}}{y^{(\rho+\sigma)}}.
\]
The more general product theorem is therefore composed of identities (20.) or (21.), which explains why the special form (16.), (17.) was singled out.

Relation \NFolio{4}{135}(32.) now gives us the means to represent the decomposition identities explicitly. To do this, we take the forms that occur in (31.) as ground forms; that is, we carry out substitution (11.). This leaves the explicit representation in the rows $A,B$ unchanged, since by (8.) the newly introduced rows $R$ can be expressed in terms of the rows $A,B$ themselves and not in terms of their component rows $a^{(1)}a^{(2)}\ldots$, $b^{(1)}b^{(2)}\ldots$. Let
\begin{equation}
 \pair{q_{\rho-\alpha}B^{n-\rho-\sigma+\tau}}{A_{n-\sigma}p_{\tau-\alpha}}
 =\bigl(R_{\rho-\alpha}p_{n-\rho+\alpha}\bigr)
  \pair{R^{\tau-\alpha}}{p_{\tau-\alpha}}.
\tag{33.}
\end{equation}
Then for the individual sum of (25.) corresponding to the index $\alpha$ we get
\begin{equation}
\begin{aligned}
&\sum \eps_{i_\alpha}\bigl(R_{\rho-\alpha}p_{n-\rho}y^{(i_1)}\cdots y^{(i_\alpha)}\bigr)
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\sum \eps_{i_\alpha}\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha}{y^{(i_1)}\cdots y^{(i_\alpha)}}
 \pair{R^{\tau-\alpha}}{y^{(i_{\alpha+1})}\cdots y^{(i_\tau)}}\\
&\quad=\eps\pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_\tau}
 =\eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}}.
\end{aligned}
\tag{34.}
\end{equation}
This does indeed give an explicit final expression, and the symmetric way in which $q_\rho$ and $p_\tau$ enter shows that (30.) leads to the same final expression, which is therefore independent of the original decomposition. There is a difference between (25.) and (30.) only while the rows $y$ and $v$ have an independent meaning, so that by our definition the decomposition identity becomes a decomposable identity. To get identities with more symbol rows, we need only, by the end of \S~3, resolve a row $q_\rho$ into $q_{\rho_1}C^{\sigma_1}$, or $p_\tau$ into $p_{\tau_1}C_{\tau-\tau_1}$. The resulting expressions
\begin{equation}
 \pair{q_{\rho_1}C^{\sigma_1}}{[R^{\tau-\alpha}q_{n-\tau}]_\alpha R_{\rho_1+\sigma_1-\alpha}},
 \qquad
 \pair{[R_{\rho-\alpha}p_{n-\rho}]^\alpha R^{\tau-\alpha}}{p_{\tau_1}C_{\tau-\tau_1}}
\tag{35.}
\end{equation}
are now of exactly the same type as those that occur with two symbol rows, so after a substitution corresponding to (33.) they again admit explicit representation. By repeating this we get explicit representation for arbitrarily many rows. Note also that the first and last sums in each of (25.) and (30.) can be represented explicitly by formula (32.) alone, without using (33.), or else consist of just a single term containing all rows explicitly. The relation that arises from (32.) by resolving $q_\rho$ into $q_{\rho_1}C^{\sigma_1}$ and so on can be seen as the product theorem in its most general form.

To sum up, we will show:

\emph{Theorem III:} \emph{The identities}
\begin{equation}
 \pair{q_\rho A^\sigma}{p_\tau B_{\rho+\sigma-\tau}}
 =\mathop{\sum_{\alpha}}\limits_{\substack{0,\tau-\sigma}}^{\substack{\tau,\rho}}
 \eps\pair{R^{\tau-\alpha}q_{n-\tau}}{R_{\rho-\alpha}p_{n-\rho}},
\tag{36.}
\end{equation}
\emph{where the rows $R$ are determined by (33.), together with those that arise from them by resolving $q_\rho,p_\tau$ into $q_{\rho_1}C^{\sigma_1}$ and so on, exhaust the indecomposable identities}.

Indeed, the resulting identities are the most general of their kind, since the individual rows are no longer subject \NFolio{4}{136}to any restriction on weight or number, as they still were in (20.) and (21.). Nor are there any further identities between these rows; for on resolving a row $p_\tau$ into $y^{(1)}\cdots y^{(\tau)}$, the most general identities are composed of (20.), hence, by the end of \S~3, of (20a.); and the composition discussed after (16.) is exactly the one carried out in \S~4. But, as the discussion of (20a.) shows, we pass to arbitrarily many rows by applying the same operation over and over to the expressions that arise from resolving $q_\rho$ into $q_{\rho_1}C^{\sigma_1}$ and so on. It follows as well that passing directly from (20.) rather than (20a.) gives nothing new. This is easy to check by calculation: specialize a row $q_\rho$ in (25.) in one case, and in the other pass from (20.) by the method of \S~4. The same sums arise both times, and the general product theorem (see above) turns them into the identities that follow from (36.). Identities (20.) and (21.) correspond to the special cases $\tau=1$, $\rho=1$; in each case only two individual sums occur, so by a remark above there is explicit representation without substitution (33.), in agreement with what we found earlier.

Finally, let us mention two special cases of the decomposition identity. If in (31.) we set $\tau=\sigma$, $\rho=n-\sigma$ and denote the row $p_\tau$ by $p'_\sigma\sim q'_{n-\sigma}$, we get
\begin{equation}
\begin{aligned}
\pair{A^\sigma}{p_\sigma}\pair{B^\sigma}{p'_\sigma}
-\pair{A^\sigma}{p'_\sigma}\pair{B^\sigma}{p_\sigma}
=\sum_{\alpha=1}^{\sigma,n-\sigma}
\Pi\pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}.
\end{aligned}
\tag{37.}
\end{equation}
This is Clebsch's formula\footnote{Clebsch, loc. cit., pp. 25--32. Clebsch shows that the individual terms on the right depend only on the rows $A,B$; applying (32.) to his expressions $\Phi_h$ would give the explicit representation.} for expanding a form with two cogredient rows $p_\sigma,p'_\sigma$ in elementary covariants. The elementary covariants belonging to a form $\pair{A^\sigma}{p_\sigma}^m\pair{B^\sigma}{p'_\sigma}^n$ are then the following:
\begin{equation}
 \left\{\sum_{\alpha=1}^{\sigma,n-\sigma}
 \pair{q_{n-\sigma-\alpha}B^\sigma}{A_{n-\sigma}p_{\sigma-\alpha}}
 \right\}^{\rho}
 \pair{A^\sigma}{p_\sigma}^{m-\rho}\pair{B^\sigma}{p'_\sigma}^{n-\rho}\Sic{35},
 \qquad (\rho=0,1,\ldots m,n).
\tag{38.}
\end{equation}
They \NFolio{4}{137}arise from the ground form, as we will say for short, by ``cogredient convolution of defect $\alpha$'' (cf. \S~2).

If, secondly, we set $\tau=\sigma-\lambda$, $\rho=n-\sigma-\lambda$; $B^\sigma=A^\sigma$, we get
\begin{equation}
\begin{aligned}
\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}
&=(-1)^\lambda\pair{q_{n-\sigma-\lambda}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda}}\\
&\quad+(-1)^{(n-\sigma)(\sigma-\lambda)}
 \sum_{\alpha=1}^{\sigma-\lambda,n-\sigma-\lambda}
 \Pi\pair{q_{n-\sigma-\lambda-\alpha}A^\sigma}{A_{n-\sigma}p_{\sigma-\lambda-\alpha}}\Sic{36}.
\end{aligned}
\tag{39.}
\end{equation}
Thus, as noted in \S~2, the conditions (12.) characterizing the symbol rows for odd defect $\lambda$ follow from the conditions of higher defect. For a linear form $\pair{A^\sigma}{p_\sigma}\equiv\pair{B^\sigma}{p_\sigma}$, (39.) shows that its irreducible invariant formations that are quadratic in the coefficients reduce to ones of even defect; this agrees with the familiar fact that a linear form has no invariant formations in the binary and ternary cases.

Note that the general identities were originally derived on the assumption that the individual rows satisfy conditions (12.). But since these individual rows enter the identities only linearly, the identities also hold for the more general rows that do not satisfy conditions (12.).

\section*{\S~6. Explicit representation of the invariant formations.\\Processes of convolution and of differentiation.}The results of the preceding sections let us complete the theorem on symbolic representability stated in \S~2 (the first fundamental theorem) by adding \emph{explicit} representability. We show:

\emph{Theorem IV:} ``\emph{All invariant formations of arbitrary ground forms can be represented explicitly by matrix products; that is, besides the variable rows $p_\rho$, the final expressions contain only the rows $S^\sigma,\ldots T^\tau$ of the original forms or the rows $P,Q,R$ derived from them by substitution (9.) or (11.)}.''

For the proof, suppose that an invariant formation depends, apart from variable rows, on the rows $S^\sigma,\ldots T^\tau$; let these rows be resolved into individual rows $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i},\ldots T^\tau=T^{\tau_1}\cdots T^{\tau_k}$ as far as is necessary to allow a representation by determinants. Let the rows be arranged in an order $S^\sigma,\ldots T^\tau$ \NFolio{4}{138}that is arbitrary in itself but fixed. We now pick out an aggregate of determinants that depends on the first row as a whole, $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$, not just on some of its component rows. But by \S\S~3--5 this dependence follows from the general identities. If we now resolve a variable row $p_\rho$ into the rows $y,v$, or one of the later rows $T$ into the individual rows $t$ or $\tau$, the most general identities are composed of (20.) and (21.). These last identities, however, always lead to an expression that contains the row $S^\sigma=S^{\sigma_1}\cdots S^{\sigma_i}$ explicitly, the left-hand side of (20.) or (21.). Indeed, (19.) shows that only the full sum on the right---not a part of it corresponding to a term of (20a.)---has the property of depending only on $S^\sigma$. As we continue, every row that has once entered explicitly stays explicit; applying the identities can at most require combining several rows into one, that is, substitution (9.). When there is finally only one row $T^\tau$ left to put into explicit form, two cases are possible. There may still be a free variable row, that is, one not joined to other rows by substitution (9.); by decomposing it into component rows $y$ or $v$ we can finish the procedure. As in (31.), we get polars of one or more forms that contain all rows explicitly. If there is no free variable row left, then from the way the expressions containing the individual rows $t$ or $\tau$, but depending on the row $T^\tau$, arose, we recognize them, taken together, as the terms of a decomposition identity. By \S~5 such an identity always admits explicit representation in all rows if we apply substitution (11.). \emph{This proves the theorem in general.} Note also that when only two symbol rows occur, substitution (11.) never comes in. For---since $\sigma,n-\sigma,\tau,n-\tau<n$---variable rows can be absent only if the two symbol rows are combined in a single determinant and thus occur explicitly; but as soon as variable rows enter, (34.) and (33.) show that substitution (11.) is superfluous.

It follows from what we have just said that to generate all invariant formations it is enough to add variable rows to the symbol rows and combine them into all possible matrix products. The most general matrix product is now of the form
\begin{equation}
 \pair{P^{\mu_1}\cdots P^{\mu_i}}{Q_{\nu_1}\cdots Q_{\nu_k}},\qquad \sum\mu=\sum\nu,
\tag{40.}
\end{equation}
where \NFolio{4}{139}the $P$ and $Q$ can be rows of the original forms, rows derived from the original rows by a succession of substitutions (9.) or (11.), or, finally, variable rows. But the expressions (40.) can be generated by successively combining two symbol rows at a time into a matrix product, with the help of variable rows. For if we combine
\[
 \pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}p_{n-\nu_1-\lambda}}
 =\bigl(R_\lambda Q_{\nu_1}p_{n-\nu_1-\lambda}\bigr)
\]
with the row $Q_{\nu_2}$, we get an expression
\[
 \pair{[R_\lambda Q_{\nu_1}]^{n-\lambda-\nu_1}}{Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}}
 =\pair{q_{n-\mu-\lambda}P^\mu}{Q_{\nu_1}Q_{\nu_2}p_{n-\nu_1-\nu_2-\lambda}},
\]
and so by continuing the procedure we get an expression (40.). If $P$ and $Q$ are not rows of the original forms, (9.) and (11.), together with what we have just shown, show that they too arose by successively combining two symbol rows at a time. It follows that:

\emph{Theorem V:} \emph{The process for generating all invariant formations, the process of convolution, consists in successively combining two symbol rows at a time into a matrix product, with the help of variable rows}.

From two symbol rows $S^\sigma,T^\tau$, where $\sigma\geqq\tau$, we can now form the following matrix products:
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}; &&(\lambda=1,2,\ldots\tau,n-\sigma)\tag{41.}\\
&\pair{q_{n-\tau-\mu}T^\tau}{S_{n-\sigma}p_{\sigma-\mu}}; &&(\mu=\sigma-\tau+\lambda)\tag{42.}\\
&\pair{q_{n-\tau-\nu}T^\tau}{S_{n-\sigma}p_{\sigma-\nu}}. &&(\nu=1,2,\ldots\sigma-\tau).
\tag{43.}
\end{align}
But (31.) gives the values of (42.) and (43.):
\begin{align}
&\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}
 +\sum_{\alpha}\Pi\pair{q_{n-\sigma-\lambda-\alpha}S^\sigma}{T_{n-\tau}p_{\tau-\lambda-\alpha}};\tag{42a.}\\
&\Pi(q_{n-\sigma}S^\sigma)(T_{n-\tau}p_\tau)
 +\sum_{\beta}\Pi\pair{q_{n-\sigma-\beta}S^\sigma}{T_{n-\tau}p_{\tau-\beta}}.
\tag{43a.}
\end{align}
Thus the forms (42.) can be expressed linearly in terms of (41.) and polars of (41.), and the forms (43.) in terms of polars of the ground form and of the forms (41.). Likewise, (31.) gives the linear dependence of the forms (41.) on (42.) and polars of (42.). Thus, by Clebsch's definition\footnote{Clebsch, loc. cit., \S~7.}, the forms (42.) are equivalent to the forms (41.), whereas (43.) leads back to the ground form. The generating process is therefore given equally well by (41.) or (42.); we will define (41.), the simpler process as far as the number $\lambda$ is concerned, as the process of convolution. The number $\lambda$, the defect of the convolution (cf. \S~2), \NFolio{4}{140}gives the number of rows missing from a product of determinants, counted in the matrix product that contains the greatest number of rows for the given convolution. Since $\lambda$ runs only up to the smaller of the two values $\tau,n-\sigma$, where $\sigma\geqq\tau$, we have:
\begin{equation}
 \lambda\leqq\frac n2,\ n\text{ even};\qquad
 \lambda\leqq\frac{n-1}{2},\ n\text{ odd}.
\tag{44.}
\end{equation}
The reduction of (42.) and (43.) to (41.) still holds when further convolution has turned the rows $p,q$ into symbol rows; for by (36.) we get
\[
 \pair{A^{n-\tau-\varkappa}T^\tau}{S_{n-\sigma}B_{\sigma-\varkappa}}
 =\sum_{\alpha=0,\varkappa-\sigma+\tau}^{\tau,n-\sigma}
 \eps\pair{R^{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}R_{n-\sigma-\alpha}},
\]
where the rows $R$ have been derived from $S$ and $T$ by (33.). So we get these forms, which contain only symbol rows, by convolution of $\pair{q_\tau A^{n-\tau-\varkappa}}{B_{\sigma-\varkappa}p_{n-\sigma}}$ or $\pair{q_{\tau-\alpha}B^{n-\sigma+\varkappa}}{A_{\tau+\varkappa}p_{n-\sigma-\alpha}}$---according as $\sigma-\tau\gtreqless 2\varkappa$---with the ground form and the forms (41.).

In the usual way we get the \emph{invariant differentiation processes} from the symbolic process of convolution: we need only replace the symbol rows $S^\sigma,T_{n-\tau}$ by the rows of differentiation symbols $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$, where, as usual, each product $\frac{\partial}{\partial p_{i_1\ldots i_\sigma}}\cdot\frac{\partial}{\partial q_{j_1\ldots j_{n-\tau}}}$ actually means $\frac{\partial^2}{\partial p_{i_1\ldots i_\sigma}\partial q_{j_1\ldots j_{n-\tau}}}$. Since the rows $\frac{\partial}{\partial p_\sigma}$, $\frac{\partial}{\partial q_{n-\tau}}$ are cogredient with the rows $S^\sigma,T_{n-\tau}$, they satisfy the same identities, in particular those relating (42.) to (42a.) and (43.) to (43a.). To sum up:

\emph{Theorem VI:} \emph{All invariant formations of arbitrary ground forms arise from them by repeated application of the symbolic process of convolution (41.) or of the invariant differentiation processes}:
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right),
 \qquad(\sigma\geqq\tau,\ \lambda=1,2,\ldots,\tau,n-\sigma\Sic{37}).
\tag{45.}
\end{equation}
Note also that each convolution (41.) decreases the total weight \NFolio{4}{141}of the form, that is, the sum of the weights of the individual variable rows (cf. \S~1), by the positive number $2(\lambda^2+\lambda(\sigma-\tau))$. This proves, independently of the general finiteness proof, the finiteness of the \emph{form sequence}, that is, of the set of all invariant formations of a given ground form that are linear in the coefficients.\footnote{Cf. Clebsch, loc. cit., \S\S~11 and 12. Finiteness of the system of elementary covariants.}

Note further that Theorem VI still holds for forms that do not satisfy conditions (12.). For each factor of (3.), $\pair{S^\rho}{p_\rho}^{m_\rho}$, can be replaced by a product of $m_\rho$ linear factors $\pair{A^\rho}{p_\rho}\pair{B^\rho}{p_\rho}\cdots\pair{M^\rho}{p_\rho}$. The invariant formations then become those of a system of linear forms that need only be set equal to one another afterward. But every individual linear form always satisfies conditions (12.), since these involve only second-order derivatives once the differentiation symbols are introduced.

\section*{\S~7. Expansion of the general forms in normal forms.}In what follows (\S~8) we will derive a main property of the process of convolution (41.), that it can be composed of fundamental convolutions. For this we need to carry over to the $n$-ary case an important theorem that Mr. Mertens\footnote{F. Mertens, \emph{Über invariante Gebilde quaternärer Formen} (see the introduction), cited as ``Mertens''.} gave in the quaternary case. The theorem says that any finite system of forms can be replaced by an equivalent system of normal forms. By a ``\emph{normal form}'' we mean---in a generalization of the binary and ternary definition\footnote{Study, loc. cit., p. 54.}---\emph{a form for which all invariant formations linear in the coefficients vanish identically, except for the ground form itself}. Thus by Theorem VI (\S~6) a normal form $\varphi$ satisfies the system of differential equations:
\begin{equation}
 \left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi\Sic{38}=0,
 \qquad(\sigma\geqq\tau;\ \lambda=1,2,\ldots\tau,n-\sigma),
\tag{46.}
\end{equation}
where the rows $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ are to be taken as arbitrary quantities. In the quaternary case, taking (39.) into account for $\sigma=\tau=2$, these differential equations agree completely with the 10 differential equations Mr. Mertens gave without introducing the arbitrary rows $p,q$ (loc. cit., formula 28)); \NFolio{4}{142}knowing these equations and using Theorem VI, we can carry over his proof to $n$ variables almost word for word. The only thing to add is the proof, by the decomposition identity (30.), that the forms we construct are normal forms; in the quaternary case this still follows without any further transformation. So a brief account of the proof will do. For simplicity we give it for a single ground form $f$ and its form sequence (cf. the end of \S~6), the only case we will need below, since the proof is the same for invariant formations of arbitrary degree in the coefficients of arbitrarily many ground forms.

The idea of the proof is to introduce the transformed coefficients and so replace a form with $n-1$ rows $p_\rho$ by forms with $n$ rows $\xi$ cogredient with $x$, the rows of transformation quantities. Invariant differentiation processes give the desired normal forms directly from these forms. A series expansion for forms with $\rho$ ($\rho\leqq n$) cogredient rows $\xi$ lets us expand the general forms in normal forms; invariant differentiation processes take us back to the forms in the original rows $p_\rho$.

Let $\xi^{(1)},\ldots\xi^{(n)}$ be the rows of transformation quantities, so that
\begin{equation}
\begin{aligned}
x_i&=\xi_i^{(1)}x'_1+\xi_i^{(2)}x'_2+\cdots+\xi_i^{(n)}x'_n,\\
p_{i_1\ldots i_\rho}&=\sum_j(\xi_{i_1}^{(j_1)}\cdots \xi_{i_\rho}^{(j_\rho)})p'_{j_1\ldots j_\rho}.
\end{aligned}
\tag{47.}
\end{equation}
Let $(f),(\varphi),\ldots$ denote the transformed coefficients of the forms $f,\varphi,\ldots$, and let
\[
 f\equiv\pair{S^1}{p_1}^{m_1}\pair{S^2}{p_2}^{m_2}\cdots\pair{S^{n-1}}{p_{n-1}}^{m_{n-1}}.
\]
Then
\begin{equation}
\begin{aligned}
(f)&=\pair{S^1}{\xi^{(1)}}^{m_{11}}\cdots\pair{S^1}{\xi^{(n)}}^{m_{1n}}
\pair{S^2}{\xi^{(1)}\xi^{(2)}}^{m_{21}}\cdots
\pair{S^{n-1}}{\xi^{(2)}\cdots\xi^{(n)}}^{m_{n-1,n}}\\
&=\pair{s^{(1)}}{\xi^{(1)}}^{k_1}\pair{s^{(2)}}{\xi^{(2)}}^{k_2}\cdots\pair{s^{(n)}}{\xi^{(n)}}^{k_n},
\end{aligned}
\tag{48.}
\end{equation}
where $m_{11}+\cdots+m_{1n}=m_1$ and so on. From each coefficient $(f)$ for which
\begin{equation}
 k_1\geqq k_2\geqq k_3\cdots\geqq k_n,
\tag{49.}
\end{equation}
the differentiation process
\begin{equation}
\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{k_1-k_2}
\left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{k_2-k_3}
\cdots
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{k_{n-1}-k_n}
\left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)^{k_n},
\tag{50.}
\end{equation}
which exactly exhausts the rows $\xi$, gives the form
\begin{equation}
 \varphi=\bigl(s^{(1)}\mid p_1\bigr)^{k_1-k_2}
 \bigl(s^{(1)}s^{(2)}\mid p_2\bigr)^{k_2-k_3}\cdots
 \bigl(s^{(1)}\cdots s^{(n-1)}\mid p_{n-1}\bigr)^{k_{n-1}-k_n}
 \bigl(s^{(1)}s^{(2)}\cdots s^{(n)}\bigr)^{k_n}.
\tag{51.}
\end{equation}
The forms $\varphi$ are the normal forms we are looking for. For they have \NFolio{4}{143}the following properties, which define the normal forms:

1. \emph{They are invariant formations of the ground form $f$ that are linear in the coefficients}. This follows because they arise from $f$ by the invariant differentiation processes $\left(\frac{\partial}{\partial p_\rho}\middle|\xi^{(i_1)}\xi^{(i_2)}\cdots\xi^{(i_\rho)}\right)$ and (50.). Thus (by the end of \S~6) they can be expressed linearly in terms of polars of the finite form sequence of $f$. We get these polars by taking the variables $p_\rho$ that enter $\varphi$ as coefficients of a form that decomposes into linear forms with the variable rows $\mathfrak{p}_\sigma$:
\begin{equation}
 H=(q_{n-1}\mid \mathfrak{p}_{n-1})^{k_1-k_2}(q_{n-2}\mid \mathfrak{p}_{n-2})^{k_2-k_3}\cdots(q_1\mid \mathfrak{p}_1)^{k_{n-1}-k_n}.
\tag{52.}
\end{equation}
The simultaneous invariants of the form sequences of $f$ and $H$ give all the polars in question, since these polars must have the same degree in the individual rows $p_\rho$ as $\varphi$ itself.

2. \emph{They satisfy the differential equations} (46.). For if we apply the differential process (45.) to $\varphi$, we get:
\[
 \varphi'=\bigl(q_{n-\sigma-\lambda}s^{(1)}\cdots s^{(\sigma)}\mid [s^{(1)}\cdots s^{(\tau)}]_{n-\tau}p_{\tau-\lambda}\bigr).\qquad (\sigma\geqq\tau).
\]
From the decomposition identity (30.) we get, on identifying the rows $q_\sigma=s^{(1)}\cdots s^{(\sigma)}$, $p_{n-\tau}=[s^{(1)}\cdots s^{(\tau)}]_{n-\tau}$ formed from the rows $s$ with the $q_\rho,p_\tau$ in that identity:
\[
 \varphi'=\sum_{\beta=\sigma-\tau+\lambda}^{n-\tau,\sigma}\sum_{i_\beta}\eps\,
 \pair{\dot{q}_{\sigma-\beta}^{(i_1\ldots i_\beta)}q_{n-\tau+\lambda}}{p_{\sigma+\lambda}\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}}.
\]
Here
\[
 \dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}\sim s^{(1)}\cdots s^{(\tau)}s^{(i_1)}\cdots s^{(i_\beta)},
\]
where $i_1,\ldots i_\beta$ are any $\beta$ distinct numbers chosen from 1 through $\sigma$. Now $\beta>\sigma-\tau$, so among the numbers $i_1,\ldots i_\beta$ there must be some from 1 through $\tau$; but then $\dot{p}_{n-\tau-\beta}^{(i_1\ldots i_\beta)}$ vanishes identically, and hence so does each individual matrix product, and with it $\varphi'$.

To show that the system of normal forms is equivalent to the form sequence of $f$, it remains only to show that all forms in the form sequence \NFolio{4}{144}can be expanded in polars of the normal forms in the sense specified under 1. Let $\Pi$ be an aggregate of polar operations
\begin{equation}
 \left(\frac{\partial}{\partial\xi^{(i)}}\middle|\xi^{(k)}\right),
 \qquad (i\ne k;\ i=1,2,\ldots,\rho;\ k=1,2,\ldots,\rho),
\tag{53.}
\end{equation}
and let $\Pi^\sigma$ be an aggregate of the particular operations (53.) for which $i=\sigma$ and $k<\sigma$. For a form $F$ in the $\rho$ rows $\xi^{(1)},\ldots,\xi^{(\rho)}$, of degree $k_\rho$ in the row $\xi^{(\rho)}$, we then have the expansion\srcfn{*)}{F. Mertens, \emph{Über eine Formel der Determinantentheorie}. Sitzungsber. d. Ak. d. Wiss., Wien, math.-naturw. Kl., vol. 91. 2. Abt. (1885). Formula 20).}:
\begin{equation}
 F=\sum_{\alpha=0}^{k_\rho}\Pi F_\alpha,
 \qquad(\rho\leqq n),
\tag{54.}
\end{equation}
where $F_\alpha$ is of degree $\alpha$ in the last row $\xi^{(\rho)}$ and arises from $F$ by the invariant differential operations
\begin{equation}
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|\xi^{(1)}\cdots\xi^{(\rho)}\right)^\alpha
\tag{55.}
\end{equation}
and $\Pi^\rho$. If in forming $F_\alpha$ we replace process (55.) by
\begin{equation}
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(\rho)}}\middle|p_\rho\right)^\alpha,
\tag{56.}
\end{equation}
we get a form $F_\alpha(p_\rho)$ with only $\rho-1$ rows $\xi^{(1)},\ldots,\xi^{(\rho-1)}$; we can apply (54.) to it again. Continuing the procedure leads to forms $G(p_\rho,p_{\rho-1},\ldots,p_1)$. To recover the expansion of $F$ by (54.) from these, we replace the individual rows $p_\sigma$ by $\xi^{(1)},\ldots,\xi^{(\sigma)}$ and apply the polar process $\Pi$ (53.) to the resulting forms. This gives (cf. (48.)) a sum of transformed coefficients $(G)$. For $\rho=n$ we retain process (55.) at the first step. If $c$ denotes numerical constants and we also write, for short,
\begin{equation}
 (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n)})=\Delta;
 \qquad
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\cdots\frac{\partial}{\partial\xi^{(n)}}\right)=\nabla,
\tag{57.}
\end{equation}
then in the case $\rho=n$ we get
\begin{equation}
 F=\sum c\Delta^\alpha(G),
\tag{58.}
\end{equation}
whereas for $\rho<n$ only $\alpha=0$ occurs, so we have $\sum c(G)$ on the right.

Apply (58.) to a transformed coefficient $(f)$ (48.). Since the polar processes $\Pi^\sigma$ commute with all operations (56.) for which $\rho\geqq\sigma$, and since polars of transformed coefficients are again transformed coefficients, we get
\[
 G=\left(\frac{\partial}{\partial\xi^{(1)}}\middle|p_1\right)^{\beta_1}
 \left(\frac{\partial}{\partial\xi^{(1)}}\frac{\partial}{\partial\xi^{(2)}}\middle|p_2\right)^{\beta_2}
 \cdots
 \left(\frac{\partial}{\partial\xi^{(1)}}\cdots\frac{\partial}{\partial\xi^{(n-1)}}\middle|p_{n-1}\right)^{\beta_{n-1}}
 \nabla^{\beta_n}\Pi(f)=\sum c\varphi,
\]
and from (58.) it follows that
\begin{equation}
 (f)=\sum c\Delta^\alpha(\varphi)\qquad\text{(Mertens, formula 23)).}
\tag{59.}
\end{equation}
To pass from (59.) to an expansion of $f$ itself, we again take the variables $p_\rho$ as coefficients of a form $H$ (52.), with degrees $m_1,\ldots m_{n-1}$ corresponding to $f$, \NFolio{4}{145}and let $m=m_1+\cdots+m_{n-1}$. Then by the definition of invariants we have
\[
 f\cdot\Delta^m=\sum(f)(H)=\sum c\Delta^\alpha(\varphi)(H),
\]
and applying the process $\nabla^m$, which uses up the rows $\xi$ exactly, gives
\begin{equation}
 f=\sum c\Phi,
\tag{60.}
\end{equation}
where the forms $\Phi$ are derived from $\varphi$ and $H$ by invariant differentiation processes in the variables and so are simultaneous invariants of the form sequences of $\varphi$ and $H$\srcfn{*)}{Instead of making the inference directly, Mertens, \S~7, introduces a series of further differential processes meant essentially to form the form sequence of $H$, which our Theorem VI does.}. But since $\varphi$ is a normal form, its form sequence is confined to $\varphi$ itself; the form sequence of $H$ contains all possible invariant combinations of variables. Thus the simultaneous invariants of $\varphi$ and $H$ are the polars of $\varphi$ in the sense given under 1.; that is, (60.) gives the expansion of $f$ in polars of the normal forms. We still have to show that the same expansion holds for an arbitrary form $\theta$ in the form sequence of $f$. Let $\Gamma$ be the normal forms derived from $(\theta)$ by (50.), so that
\begin{equation}
 (\theta)=\sum c\Delta^\beta(\Gamma).
\tag{61.}
\end{equation}
The forms $\theta$ are characterized by the relation that holds for every transformed coefficient:
\[
 (\theta)\Delta^\sigma=\sum c(f)\qquad\text{(Mertens, formula 9)).}
\]
But every form $F$ in the $n$ rows $\xi$ that contains the factor $\Delta^\sigma$ also contains the second factor $\nabla^\sigma\Pi F$ (Mertens, formula 20)), so we have
\[
 (\theta)=\sum c\nabla^\sigma(f),\qquad\text{therefore}\qquad \Gamma=\sum c\varphi,
\]
and hence from (61.) the relation corresponding to (59.):
\[
 (\theta)=\sum c\Delta^\beta(\varphi).
\]
For $\theta$ \NFolio{4}{146}this gives the expansion (60.) in polars of the normal forms $\varphi$. To sum up:

\emph{Theorem VII. Any form sequence $f$ can be replaced by an equivalent system of normal forms.}

\section*{\S~8. Reduction of the process of convolution to fundamental convolutions.}With Theorem VII in hand, we now carry out the reduction of the process of convolution to fundamental convolutions mentioned at the beginning of \S~7. Here (cf. \S~5) we call any convolution of two cogredient rows $S^\rho,T^\rho$ a ``\emph{cogredient convolution}'', and in particular the cogredient convolution of defect 1 of two rows $S^\rho,T^\rho$ a ``\emph{fundamental convolution of type $\rho$}''. Then, to complete Theorem VI, we prove the following:

\emph{Theorem VIII: The general process of convolution (41.) can be composed of the $(n-1)$ fundamental convolutions of type $\rho$, where $\rho=1,2,\ldots n-1$. In other words: To generate all invariant formations, it is enough to apply the $n-1$ fundamental convolutions in succession.}

In the binary case the process of convolution (41.) is just the one possible fundamental convolution; in the ternary case I proved Theorem VIII in \S~1 of my dissertation (cf. the introduction). There, by (44.), the general cogredient convolutions are still identical with the fundamental convolutions, and it is noteworthy that for $n$ variables Theorem VIII gives the reduction to fundamental convolutions, not just the much weaker reduction to cogredient convolutions. The proof is modeled in principle on the ternary one: we construct the most general convolutions from the fundamental convolutions, using the symbolic identities. We will generate: \begin{enumerate} \NoetherNewcommand{\labelenumi}{\arabic{enumi})} \item arbitrary convolutions of defect 1 from cogredient ones of defect 1, that is, from fundamental convolutions (the analogue of the ternary case), \item arbitrary convolutions of defect $\lambda$ from cogredient ones of defect $\lambda$ and arbitrary convolutions of defect 1, \item cogredient convolutions of defect $\lambda$ from cogredient ones of defect $\lambda-1$ and arbitrary convolutions of defect 1. \end{enumerate} In doing so \NFolio{4}{147}we assume, and this is essential, that the two forms $S$ and $T$ to be convolved are normal forms, as we may by Theorem VII. Thus by (46.) the relations
\begin{equation}
\begin{aligned}
\pair{q_{n-\sigma_1-\lambda}S^{\sigma_1}}{S_{n-\sigma_2}p_{\sigma_2-\lambda}}&=0,
&& (\sigma_1\ge\sigma_2,\ \lambda=1,2,\ldots,\sigma_2,n-\sigma_1),\\
\pair{q_{n-\tau_1-\lambda}T^{\tau_1}}{T_{n-\tau_2}p_{\tau_2-\lambda}}&=0,
&& (\tau_1\ge\tau_2,\ \lambda=1,2,\ldots,\tau_2,n-\tau_1)
\end{aligned}
\tag{62.}
\end{equation}
hold. By the end of \S~2 it is also enough to assume that the forms $S$ and $T$ are linear in all variable rows; that is, the forms we construct belong to the form sequence of
\[
 f=\pair{S^1}{p_1}\pair{S^2}{p_2}\cdots\pair{S^{n-1}}{p_{n-1}}
   \pair{T^1}{p_1}\pair{T^2}{p_2}\cdots\pair{T^{n-1}}{p_{n-1}}.
\]
\emph{1) Generating $\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}$, where $\sigma>\tau$, from fundamental convolutions of type $\tau+\alpha$; $\alpha=0,1,\ldots\sigma-\tau$.} From the fundamental convolution of type $\tau$
\[
 \pair{q_{n-\tau-1}S^\tau}{T_{n-\tau}p_{\tau-1}}
\]
we get, by the substitution
\[
 w\sim T_{n-\tau}p_{\tau-1},
\]
a form in the form sequence of $f$ with three rows whose upper weight index (cf. \S~1) is $\tau+1$:
\begin{equation}
 \pair{wS^\tau}{p_{\tau+1}}\pair{S^{\tau+1}}{p_{\tau+1}}\pair{T^{\tau+1}}{p_{\tau+1}}.
\tag{63.}
\end{equation}
A fundamental convolution of type $\tau+1$, applied to (63.), gives
\[
 \pair{q_{n-\tau-2}wS^\tau}{S_{n-\tau-1}p_\tau};
\]
from this we get by (31.), using the substitution $q_{n-\tau-2}w=q'_{n-\tau-1}$, the value
\[
 \eps\bigl(q_{n-\tau-2}wS^{\tau+1}\bigr)\pair{S^\tau}{p_\tau}
 +\sum_{\alpha=1}^{\tau,n-\tau-1}\Pi\pair{q'_{n-\tau-1-\alpha}S^{\tau+1}}{S_{n-\tau}p_{\tau-\alpha}}.
\]
The expression under the summation sign vanishes identically by (62.); thus we have reached a form
\[
 \pair{wS^{\tau+1}}{p_{\tau+2}}\pair{S^{\tau+2}}{p_{\tau+2}}\pair{T^{\tau+2}}{p_{\tau+2}}
\]
that arises from (63.) by changing $\tau$ to $\tau+1$. Repeating the process $(\sigma-\tau)$ times leads to the desired convolution:
\[
 \pair{wS^\sigma}{p_{\sigma+1}}=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\]
We indicate the process just carried out by the short formula
\begin{equation}
 T^\tau S^\tau,
\quad S^{\tau+1},\quad S^{\tau+2},\ldots,S^\sigma;
\tag{64.}
\end{equation}
we see that it uses only the normal form property of $S$, not that of $T$. A process dual to (64.) can be carried out in reverse order using only the normal form property of $T$, namely:
\begin{equation}
 S^\sigma T^\sigma,
\quad T^{\sigma-1},\quad T^{\sigma-2},\ldots,T^\tau,
\tag{65.}
\end{equation}
according to \NFolio{4}{148}the relations
\begin{align*}
\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\sigma}p_{\sigma-1}}&=\eps\bigl(T_{n-\sigma}y p_{\sigma-1}\bigr),\quad \text{where }y\sim q_{n-\sigma-1}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}yp_{\sigma-2}}&=\eps\bigl(T_{n-\sigma+1}y p_{\sigma-2}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}yp_{\tau-1}}&=\eps\pair{q_{n-\sigma-1}S^\sigma}{T_{n-\tau}p_{\tau-1}}.
\end{align*}
Note also the connection with the decrease in total weight given at the end of \S~6. For convolutions of defect 1 it is $2(1+(\sigma-\tau))$, and for fundamental convolutions it is $2\cdot1$. So if composition from fundamental convolutions is possible at all, it necessarily takes $\sigma-\tau+1$ of them, as in the construction above.

\emph{2) Generating general convolutions from cogredient and fundamental convolutions.} For a general convolution (41.) the decrease in weight is $2(\lambda^2+\lambda(\sigma-\tau))=2[\lambda^2+(\sigma-\tau)(1+(\lambda-1))]$, which allows for a decomposition into a cogredient convolution of defect $\lambda$ (decrease in weight $2\lambda^2$) and $\sigma-\tau$ convolutions of defect 1 with a difference of $\lambda-1$ between their weight indices (decrease in weight $2\{1+(\lambda-1)\}$). When $\lambda=1$ this decomposition agrees with the one given under 1); we show that it can indeed be carried out.

From the cogredient convolution of defect $\lambda$
\[
 \pair{q_{n-\tau-\lambda}S^\tau}{T_{n-\tau}p_{\tau-\lambda}}
\]
we get by the substitution $R^\lambda\sim T_{n-\tau}p_{\tau-\lambda}$ a form with two rows with upper weight indices $\tau+\lambda$ and $\tau+1$:
\begin{equation}
 \pair{R^\lambda S^\tau}{p_{\tau+\lambda}}\pair{S^{\tau+1}}{p_{\tau+1}}.
\tag{66.}
\end{equation}
The row with the lower weight index $\tau+1$ belongs to a normal form; thus (66.) admits a convolution of defect 1 composed of $\lambda$ fundamental convolutions in the order of (65.):
\[
 (R^\lambda S^\tau)S^{\tau+\lambda},\quad S^{\tau+\lambda-1},\quad S^{\tau+\lambda-2},\ldots S^{\tau+1}.
\]
Taking (31.) and (62.) into account, this gives
\[
 \pair{q_{n-\tau-\lambda-1}R^\lambda S^\tau}{S_{n-\tau-1}p_\tau}=\eps\pair{R^\lambda S^{\tau+1}}{p_{\tau+\lambda+1}},
\]
a form that arises from (66.) by changing $\tau$ to $\tau+1$, \NFolio{4}{149}just as happened with (63.) under 1). Repeating the process $(\sigma-\tau)$ times leads to the desired convolution:
\[
 \pair{R^\lambda S^\sigma}{p_{\sigma+\lambda}}=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\]
Throughout the procedure we used only the normal form property of $S$; taking $T$ as a normal form leads to the dual process, with the order completely reversed, according to the formulas
\begin{align*}
\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\sigma}p_{\sigma-\lambda}}&=\eps\bigl(T_{n-\sigma}R_\lambda p_{\sigma-\lambda}\bigr),\quad \text{where }R_\lambda\sim q_{n-\sigma-\lambda}S^\sigma,\\
\pair{q_{n-\sigma}T^{\sigma-1}}{T_{n-\sigma}R_\lambda p_{\sigma-\lambda-1}}&=\eps\bigl(T_{n-\sigma+1}R_\lambda p_{\sigma-\lambda-1}\bigr),\\
&\vdots\\
\pair{q_{n-\tau-1}T^\tau}{T_{n-\tau-1}R_\lambda p_{\tau-\lambda}}&=\eps\pair{q_{n-\sigma-\lambda}S^\sigma}{T_{n-\tau}p_{\tau-\lambda}}.
\end{align*}
\emph{3) Generating cogredient convolutions of defect $\lambda$ from cogredient ones of defect $\lambda-1$ and fundamental convolutions.} The decrease in weight for cogredient convolutions of defect $\lambda$ is $2\lambda^2=2((\lambda-1)^2+2\lambda-1)$, so it allows for a decomposition into a cogredient convolution of defect $\lambda-1$ and $2\lambda-1$ fundamental convolutions. The simplest way to find this decomposition is to set $n=2\lambda$ first. The only possible cogredient convolution of defect $\lambda$ becomes $\pair{S^{n/2}}{T_{n/2}}=\pair{S^\lambda}{T_\lambda}$; it contains one fewer row $u$ and one fewer row $x$ than the convolution of defect $\lambda-1$ of these very same rows, $\pair{uS^\lambda}{T_\lambda x}$. Conversely, we compose the convolution of defect $\lambda$ from fundamental convolutions that make a row $u$ and a row $x$ disappear (decrease in weight $2(n-1)=2(2\lambda-1)$) and at the same time generate a new symbol row $R^\lambda$, and from a cogredient convolution of defect $\lambda-1$. The simplest convolution that does this is the following one of defect 1:
\[
 \pair{sT^\lambda}{\sigma p_\lambda}=\eps\pair{S^{2\lambda-1}}{R_{\lambda-1}p_\lambda}=\eps\pair{R^\lambda}{p_\lambda},
\]
where we have set
\[
 R^{\lambda+1}=sT^\lambda,
 \quad s=S^1,
 \quad \sigma=S_1,
 \quad R^\lambda\sim\sigma R_{\lambda-1}.
\]
By (65.) and (64.) it is composed of the $2\lambda-1$ fundamental convolutions
\begin{equation}
 T^\lambda S^\lambda,S^{\lambda-1},\ldots S^1;
 \qquad R^{\lambda+1}S^{\lambda+1},S^{\lambda+2},\ldots S^{2\lambda-1}.
\tag{67.}
\end{equation}
A convolution of defect $\lambda-1$ gives, using (21.) and (62.),
\[
 \pair{uS^\lambda}{\sigma R_{\lambda-1}x}=\eps\pair{R^{\lambda+1}}{S_\lambda x}
 =\eps\pair{sT^\lambda}{S_\lambda x}\Sic{39}=\eps\pair{S^\lambda}{T_\lambda}.
\]
We can now pass directly from the special case to the general case of two rows $S^\rho,T^\rho$ and arbitrary $n$. In place of (67.) we have the following $2\lambda-1$ fundamental convolutions:
\begin{equation}
 T^\rho S^\rho,S^{\rho-1},\ldots S^{\rho-\lambda+1};
 \qquad R^{\rho+1}S^{\rho+1},S^{\rho+2},\ldots S^{\rho+\lambda-1}.
\tag{68.}
\end{equation}
The first half \NFolio{4}{150}of the convolutions gives the form
\[
 \pair{q_{n-\rho-1}T^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}},
\]
and from it, by the substitutions
\[
 S_{n-\rho+\lambda-1}p_{\rho-\lambda}\sim w,
 \qquad T^\rho w=R^{\rho+1}
\]
and the second half of the convolutions, we get
\[
 \pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{R_{n-\rho-1}p_\rho}.
\]
If we substitute
\[
 q_{n-\rho-\lambda}S^{\rho+\lambda-1}\sim y,
\]
a cogredient convolution of defect $\lambda-1$ gives
\begin{equation}
 \pair{q_{n-\rho-\lambda+1}S^\rho}{yR_{n-\rho-1}p_{\rho-\lambda+1}}.
\tag{69.}
\end{equation}
We show that this is the desired convolution of defect $\lambda$. If we substitute
\[
 R_{n-\rho-1}p_{\rho-\lambda+1}=R_{n-\lambda}
\]
and note that resolving $y$ gives
\[
 \pair{q_{n-\rho-\lambda+1}R^\lambda}{S_{n-\rho}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{S_{n-\rho}p'_{\rho-1}}=0,
\]
then by (20.) the value of (69.) is
\[
 \eps\pair{S^\rho R^\lambda}{p_{\rho+\lambda-1}y}
 =\eps\pair{q_{n-\rho-\lambda}S^{\rho+\lambda-1}}{[S^\rho R^\lambda]_{n-\rho-\lambda}p_{\rho+\lambda-1}}.
\]
But this convolution is of type (43.) and is therefore equivalent to
\[
 \pair{q_{n-\rho-\lambda}S^\rho}{R_{n-\rho-1}p_{\rho-\lambda+1}}
 =\eps\pair{wT^\rho}{R_\lambda p_{\rho-\lambda+1}},
 \qquad \text{where }R_\lambda\sim q_{n-\rho-\lambda}S^\rho.
\]
Here $R_\lambda$ already has the desired final form; the expression corresponds to the form $\pair{sT^\lambda}{S_\lambda x}$ in the special case. Now, resolving $w$ and $R_\lambda$ gives
\[
 \pair{wR^{n-\lambda}}{T_{n-\rho}p_{\rho-\lambda+1}}
 =\eps\pair{q'_{\lambda-1}R^{n-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 =\eps\pair{q''_{n-\rho-1}S^\rho}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}=0,
\]
so by (21.) we get the value
\[
 \pair{wq_{n-\rho+\lambda-1}}{T_{n-\rho}R_\lambda}
 =\eps\pair{q_{n-\rho+\lambda-1}[T_{n-\rho}R_\lambda]^{\rho-\lambda}}{S_{n-\rho+\lambda-1}p_{\rho-\lambda}}
 \;\text{equivalent to}\;
 \pair{q_{n-\rho-\lambda}S^\rho}{T_{n-\rho}p_{\rho-\lambda}}.
\]
Throughout the process we used only the normal form property of $S$, not that of $T$; thus the cogredient convolution of defect $\lambda-1$ used to generate (69.) can be replaced by $2\lambda-3$ fundamental convolutions and a cogredient convolution of defect $\lambda-2$, which in turn can be decomposed into fundamental convolutions, and so on. We can generate it in the same way using the normal form property of $T$ and applying the dual process, that is, the fundamental convolutions
\[
 S^\rho T^\rho,\quad T^{\rho+1},\ldots T^{\rho+\lambda-1};
 \qquad R^{\rho-1}T^{\rho-1},\quad T^{\rho-2},\ldots T^{\rho-\lambda+1}
\]
\NFolio{4}{151}and a convolution dual to (69.). This time we get the convolution equivalent to the previous one:
\[
\pair{q_{n-\rho-\lambda}T^\rho}{S_{n-\rho}p_{\rho-\lambda}}.
\]

Taking the decomposition found under 2) as well, we have indeed \emph{generated the most general convolutions from fundamental convolutions}. It remains to show that, apart from changes in order, this generation is \emph{unique}, that is, that to each convolution there corresponds one and only one number $\alpha_\rho$ of fundamental convolutions of type $\rho$, where $\rho=1,2,\ldots n-1$.

Let $m_\rho$ be the degrees of the initial form $f$ in the variable rows $p_\rho$, and $l_\rho$ the degrees of the form that arises from convolution. Each fundamental convolution of type $\rho$ changes the degrees $m_{\rho-1},m_\rho,m_{\rho+1}$ to $m_{\rho-1}+1,m_\rho-2,m_{\rho+1}+1$, respectively. Thus the $\alpha$ satisfy the system of equations
\begin{equation}
 m_\rho-l_\rho=-\alpha_{\rho-1}+2\alpha_\rho-\alpha_{\rho+1},
 \qquad (\rho=1,2,\ldots n-1),
\tag{70.}
\end{equation}
where we set $\alpha_0$ and $\alpha_n=0$ and the determinant of the system is $n$\srcfn{*)}{If $\Delta_n$ denotes the determinant with $n$ rows, then the recurrence formula is $\Delta_n=2\Delta_{n-1}-\Delta_{n-2}$; that is, $\Delta_n-\Delta_{n-1}=\Delta_{n-1}-\Delta_{n-2}=\cdots=\Delta_2-\Delta_1=1$, since $\Delta_2=3$, $\Delta_1=2$.}. The $\alpha$ are thus uniquely determined, and by Theorem VIII they are positive integers, which gives conditions on the differences $m_\rho-l_\rho$.

The results of this section hold \emph{by virtue of relations (62.)}; it is not the case, however, that the final expressions are equivalent to the initial expressions if relations (62.) do not hold. The definition of equivalence given in \S~6 can also be put as follows\srcfn{**)}{Cf. the argument at the end of the next section.}: ``Two forms are equivalent if and only if they differ by forms of higher convolution, that is, by forms that show a greater decrease in weight.'' This greater decrease in weight always occurs if the two rows $q_{n-\sigma-\lambda},p_{\tau-\lambda}$ that enter into convolution really are variable rows, as they were in (41.), (42.), in the convolutions that occur as equivalent in this section, and also in the equivalent forms of Theorem VII. It need not occur when these rows are derived from symbol rows by substitution, as was the case with the forms in this section that could be expressed in terms of one another by virtue of (62.). It is easy to see that some of the vanishing forms even have a higher total weight \NFolio{4}{152}.

\section*{\S~9. Form sequences. Reduction theorems.\srcfn{*)}{Cf. the corresponding considerations in the ternary domain. Diss. \S\S~1--3.}}We now define the \emph{form sequence} introduced at the end of \S~6 somewhat more sharply as ``the set of all invariant formations of a given initial form that are linear in the coefficients, that is, the set of all forms that arise from the initial form by convolution within it, \emph{arranged by higher forms}''.

To explain what higher forms are, let the initial form, by Theorem VII, be given as the product of two normal forms $S\cdot T$. By a \emph{higher form} we then mean a form with higher internal convolution or, among forms with the same internal convolution, one singled out by a special normalization. More precisely: Let the form $A$ have arisen from $\alpha_\rho$, and the form $B$ from $\beta_\rho$ fundamental convolutions of type $\rho$. $B$ is higher than $A$: \begin{enumerate} \NoetherNewcommand{\labelenumi}{\arabic{enumi})} \item if, in the system of inequalities $\beta_\rho\geqq\alpha_\rho$, $\rho=1,2,\ldots n-1$, the inequality is strict for at least one value of $\rho$\srcfn{**)}{If in some of the inequalities the sign is $>$ and in others it is $<$, the forms cannot be compared; a form that arises from another by convolution is always assigned a positive system of values of fundamental convolutions, so in our case the values $\beta_\rho-\alpha_\rho$ must be positive or zero.}; \item if equality holds for every value of $\rho$ but fewer symbol rows are combined in a single matrix product. This normalization turns out to be necessary because of the reductions in \S~8. For example, $\pair{S^{n-1}}{T_{n-1}}$ then ranks higher than $\pair{S^{n-1}}{[S^1T^\rho]_{n-\rho-1}p_\rho}$. \item If equality holds for every value of $\rho$ and the number of symbol rows combined into one matrix product is the same, $B$ ranks higher than $A$ by a normalization that is arbitrary in itself but fixed once and for all. Because only finitely many forms belong to a system of values $\alpha$, such a normalization is always possible. We can do it, for example, by giving preference to one form $S$ (a larger number of symbol rows $S$, a greater sum of the upper weight indices of the rows $S$, and so on). \end{enumerate} It is convenient to picture the form sequence arranged as an $(n-1)$-dimensional manifold of lattice points, with \NFolio{4}{153}the $n-1$ directions corresponding to the $n-1$ fundamental convolutions. Each form is then assigned one and only one system of values $\alpha$, that is, a lattice point with positive integer coordinates, while the normalization above uniquely orders the different forms that belong to a system of values $\alpha$. Any form in the form sequence serves as the initial form of a new form sequence contained in the full form sequence; more precisely, it is contained among the forms we reach by moving from the new initial form in the $n-1$ positive directions.

By Theorem VIII and the general theory of series expansions, exactly the same reduction theorems hold for form sequences as in the binary and ternary cases (cf. the dissertation, \S~3); we will briefly derive the main theorem as well. First we give the definition:

``In a given system of forms, let a certain finite number of forms be taken together as a modulus. We call a form \emph{reducible} if it can be expressed in terms of forms that have invariants as factors, or in terms of ``higher forms''; that is, in terms of higher forms of the full form sequence to which the form belongs, or of forms that contain the symbols of the modulus in higher order. We call a reducible form sequence a \emph{reducent}.'' We then have

\emph{Theorem IX: If the initial form of a form sequence is reducible because it arose by convolution with a reducent, then the entire form sequence arising from this initial form is reducible.}

For the proof, recall that by (45.) a form $h$ arising by convolution of a form $f$ with a second form $g$ can be seen as a form $f$ containing several cogredient variable rows $p_\rho,p'_\rho$. The general theory of series expansions lets us represent such forms as polars of the elementary covariants of $f$, by applying series expansion successively to any two cogredient variable rows $p_\rho,p'_\rho$ at a time. By (38.) the elementary covariants that occur are the forms generated by cogredient convolution. But the order in which we apply series expansion is still arbitrary, so in particular we can take the order that corresponds to generating general convolutions from fundamental convolutions. The resulting system of elementary covariants is then identical with the form sequence of $f$; \NFolio{4}{154}the forms that arise by cogredient convolution of higher defect fit among those that arise from fundamental convolutions. But we also get polars of the form sequence of $f$ by carrying out the series expansion in any order, which may give a second system of elementary covariants. For since the form sequence exhausts the invariant formations, each form of the second system can be expressed linearly in terms of polars of the form sequence, specifically polars of those forms that show the same or a greater decrease in weight. This last point follows because the polars can be seen (cf. \S~7) as simultaneous invariants of a form sequence $H$ (52.), with degrees corresponding to the form $h$, and of the form sequence of $f$. Each convolution within $H$ corresponds to a decrease in weight that, after substitution (11.), carries over to the symbol rows and thus to the forms of $f$\srcfn{*)}{This argument also underlies the second formulation of equivalence (end of \S~8). Further discussion of the different systems of elementary covariants in the ternary case can be found in Study, loc. cit., II. \S~7. Theorems 7) and 8). By our Theorem VII they hold for $n$ variables as well.}.

An arbitrary form in the form sequence of $h$ arises by convolution within $h$; that is, by higher convolution of $g$ with $f$ on the one hand, and by convolution within $f$ or $g$ on the other. In both cases the series expansion leads to polars of the form sequence of $f$, just as we showed above for the initial form $h$. If, in particular, $f$ is a reducent, we get an expansion in polars of the reducent; thus the form sequence of $h$ is reducible.

Applications of the theorem to the reduction of complete systems of forms follow in the same way as in the binary and ternary cases.

\PaperStart{5}{1913}{Rational function fields}\NFolio{5}{316}
\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Mfield}{\mathfrak{M}}
\providecommand{\tq}{\tau}
\providecommand{\ds}{\displaystyle}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries Rational function fields\srcfn{1)}{Lecture delivered at the meeting of natural scientists in Vienna in 1913.}\par}
\vspace{1.2em}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Jahresbericht der DMV 22 (1913), pp. 316--319
\end{center}

\vspace{2em}

The following questions first came up in conversations with E. Fischer. Some of them, incidentally, had already been raised and settled by E. Steinitz for the special case of \emph{one} indeterminate, and under more general assumptions on the coefficient domain.\srcfn{2)}{E. Steinitz: Algebraische Theorie der Körper (especially \S~24). Crelles Journal 137. 1910.}

By a ``\emph{rational function field}'' I mean a field whose elements are rational functions in $n$ indeterminates, with coefficients in a given number field, which may in particular include all complex numbers. Examples are the field of symmetric functions in $n$ quantities, or more generally the set of all rational functions in $n$ indeterminates that allow the permutations of a certain group (Lagrangian genus domains); and also the field of invariants.

There is a characteristic difference between the first two fields and the last: the first two contain $n$ \emph{algebraically independent functions}, the elementary symmetric functions, whereas the number of algebraically independent invariants is always smaller than the number of indeterminates. It is therefore important that, in general, we can put such a field of the second kind in one-to-one correspondence with a field of the first kind by replacing some of the indeterminates with numbers. So in what follows I will keep to \emph{fields of the first kind}, that is, to \emph{fields with} $n$ \emph{algebraically independent functions}; by virtue of the correspondence the results then hold in general.

The questions center on three notions of basis: \emph{rational basis, minimal basis, and integrity basis}.

\textbf{1.} By a ``\emph{rational basis}'' I mean a finite number of functions of the field such that each function of the field can be written as a \emph{rational expression} in these finitely many functions, with coefficients from the given coefficient domain. Simple arguments---which in the case of \emph{one} indeterminate can also be found in E. Steinitz, loc. cit.---show that every \protect\Example{84}rational function field has a rational basis. For example, by Lagrange's \NFolio{5}{317}theorem, the elementary symmetric functions and a function belonging to the group form a rational basis for the Lagrangian genus domains mentioned above.

\textbf{2.} Every rational basis (for fields of the first kind) must contain \emph{at least} $n$ functions; if it contains \emph{exactly} $n$ functions, which must then be algebraically independent, I call it a ``\emph{minimal basis}''. The theorems of Lüroth, Castelnuovo, and Enriques give a partial answer to the question of whether a minimal basis exists.\srcfn{1)}{J. Lüroth: Beweis eines Satzes über rationale Kurven. Math. Ann. 9. 1875. --- G. Castelnuovo: Sulla razionalità delle involuzioni piane. Math. Ann. 44. 1893. --- F. Enriques: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc. vol. 21. January 21, 1912.} They show that for a field in \emph{one} indeterminate a minimal basis always exists: the Lüroth function of the field, uniquely determined up to a fractional linear transformation (cf. Steinitz \S~24). For fields in two indeterminates a minimal basis always exists if we allow an algebraic extension of the coefficient domain, and in general only if we allow one, whereas for three or more indeterminates there is in general no minimal basis at all. No attempt has yet been made to characterize the particular fields with a minimal basis.

I have now pursued the question of a minimal basis further for the Lagrangian genus domains. Here it takes on the following significance: ``\emph{If the Lagrangian genus domain belonging to the group} $G$ \emph{has a minimal basis, then we can construct the} \textbf{entire set} \emph{of equations with prescribed group} $G$ \emph{rationally by a parametric representation; and this for every number field that contains the coefficient domain of the minimal basis}---\emph{so in particular for any number field whatsoever if that coefficient domain is the field of rational numbers.}''

The symmetric group gives the simplest example; here the elementary symmetric functions form a minimal basis with rational number coefficients. The parametric representation is thus simply the equation with indeterminate coefficients. Hilbert's irreducibility theorem shows how to pass from this equation to arbitrarily many equations without affect over any number field.

Now the theorems of Lüroth and Castelnuovo directly give the existence of a minimal basis for all groups that occur for equations of degrees 3 and 4; and it turns out in addition that this \NFolio{5}{318}minimal basis has rational number coefficients. So \emph{over any number field we can construct rationally the entire set of equations of degrees 3 and 4 with a prescribed group}. For the cyclic and dihedral groups a minimal basis exists with the field of the $n$th roots of unity as coefficient domain; the same holds for some other metacyclic groups. Whether the minimal basis is characteristic of certain groups at all must be left undecided.

\textbf{3.} To come to the last notion of basis, I consider the set of all polynomials contained in the field. By an ``\emph{integrity basis}'' I mean a finite number of these polynomials such that every polynomial of the field can be written as a \emph{polynomial expression} in these finitely many polynomials, with coefficients from the given coefficient domain. The question of whether an \protect\Example{47}integrity basis exists---which includes, for example, the finiteness of the system of invariants as a special case---was raised in a somewhat different form by Hilbert in his ``Mathematische Probleme''\srcfn{1)}{D. Hilbert: Mathematische Probleme. Lecture in Paris, 1900. Problem 14. Göttinger Nachr. 1900.}, as the problem of relatively integral functions.

For the time being I can name only one class of fields for which an integrity basis exists. If the field contains \emph{a system of} $n$ \emph{polynomials such that the homogeneous resultant of the terms of highest degree of these polynomials is nonzero, then an integrity basis exists; it is given by the coefficients of all the} $u$ \emph{in the equation irreducible over the field for the linear form}:
\[
  u_0=u_1x_1+u_2x_2+\cdots+u_nx_n.\srcfnmark{2)}
\]
\srcfntext{2)}{This irreducible equation occurs for the case of \emph{one} indeterminate in E. Steinitz's proof of Lüroth's theorem.} If, in particular, the value of the resultant is a \emph{unit} of the coefficient domain, then the \emph{integrality} of the expression is also assured. The Lagrangian genus domains give an example of this class of fields, since the resultant of the elementary symmetric functions has the value $\pm 1$. A further example (without integrality) is given by all fields that contain only \emph{one} algebraically independent polynomial; here the integrity basis is identical with the Lüroth function of the smallest subfield containing all the polynomials. Thus, as we know, all polynomial projective invariants of a quadratic form in $n$ variables are polynomials in the discriminant.

The condition given is only sufficient, by no means necessary \NFolio{5}{319}for an integrity basis to exist. It is easy to construct fields in which the resultant of any $n$ polynomials vanishes and which nonetheless have an integrity basis given by the coefficients of that irreducible equation. This raises the question whether, even in the most general case, the coefficients of that equation give the integrity basis.

\PaperStart{6}{1915}{Fields and systems of rational functions}\NFolio{6}{161}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries Fields and systems of rational functions\par}
\vspace{0.6em}
By Emmy Noether in Erlangen.\par
\vspace{1.2em}
Math. Ann. 76 (1915), pp. 161--196
\end{center}

\vspace{2em}

This paper deals with \emph{questions about bases for arbitrary systems of rational functions and polynomials}. The methods from field theory used here suggest that what matters is to settle these questions for \emph{fields} of rational functions---\protect\Example{85}rational function fields\srcfn{*)}{Cf. a preliminary communication given at the Vienna meeting of natural scientists: Rationale Funktionenkörper---Jahresber. d. D. Math.-Ver. 22 (1913)---which gives an overview of the questions and of the results concerning function fields.}---while the extension of the results to arbitrary systems follows as a consequence.

So far, the only known result on bases for general systems is the existence of a \emph{module basis}, guaranteed by Hilbert's theorem (Math. Ann. 36). In what follows, \emph{the existence of a rational basis for any system completely answers the question of rational representability} (\S~7); for \emph{fields} the rational basis follows already in \S~4. The existence of a rational basis lets us start throughout from the abstractly defined field or system and so avoid difficulties that depend only on the particular choice of rational basis, not on the system itself, such as the occurrence of particular denominators or fundamental points of the basis functions.

For fields we also consider the question of a \emph{minimal basis}, that is, a rational basis consisting of algebraically independent functions (\S~6). The methods of field theory lead further to a distinguished rational basis, the \emph{involution basis}\srcfn{**)}{The name was chosen because, geometrically, the rational function field represents the most general involution in a linear space.} (\S~5), which is essential in particular for integral domains of polynomials (\S~8). Here it gives a representation with a fixed denominator (a power of a function determined by the integral domain), like the one known, for example, in the special case of the typical representation of invariants.

We now draw from rational representability the strongest consequences we can for representability by polynomials, that is, for the question of finiteness in the narrower sense.

All finiteness theorems known so far rest on the fact that Hilbert's theorem on the module basis guarantees finiteness for every system in which a representation
\[
  F=A_1f_1+A_2f_2+\cdots+A_kf_k
\]
\NFolio{6}{162}entails a second representation
\[
  F=B_1f_1+B_2f_2+\cdots+B_kf_k,
\]
where the $B_i$ belong to the system and are of lower degree than $F$.

The theorem on the rational basis and the methods of field theory, by contrast, let us infer finiteness from assumptions of a quite different kind.

Thus, in partial answer to one of Hilbert's problems (Math. Probleme 14), we get a class of relatively integral functions (relatively integral domains of the first kind) that are \protect\Example{50}finitely generated integral domains and whose integrity basis is given by the involution basis mentioned above (\S~10). By analogy with Hilbert's proof of Kronecker's theorem on the fundamental system of integral algebraic quantities (Volle Invariantensysteme, \S~2; Math. Ann. 42), we can also show that all \emph{regular systems of polynomials}---that is, all systems that can be mapped onto ones without fundamental points---have an integrity basis (\S~12), whereas it is easy to give nonregular systems without an integrity basis. A simple example to illustrate this is the theorem: ``In any system of infinitely many polynomials in \emph{one} indeterminate there is a finite number of these polynomials such that every polynomial of the system can be expressed as a polynomial in these finitely many polynomials.'' Further examples are given in \S~13.

Finally, the last sections (\S\S~14 and 15) sharpen the basis theorems with respect to integer coefficients.

An essential tool in the investigation is the \emph{transfer principle} of \S~3, which says that for all the questions about bases raised here we need only consider systems in which the number of \protect\Example{105}indeterminates equals the number of \protect\Example{3}algebraically independent functions of the system.

This paper grew out of conversations with Mr. E. Fischer, in particular a question he asked about the minimal basis of the Lagrangian genus domains. The investigations on this question, which led to the construction of equations with a prescribed group (cf. the cited communication on ``Rationale Funktionenkörper'' [Rational function fields], part 2), are reserved for another publication.

The main advance of this paper over the original \NFolio{6}{163}communication is that the basis theorems stated there only for fields or special integral domains are extended to arbitrary systems. The extension is simple once we have the notion of the \emph{smallest field containing an arbitrary system}, a generalization of the quotient field of an integral domain (\S~7). What led me to this notion was that Mr. K. Hentzelt, once he knew of the rational basis for fields, could prove the existence of a rational basis for arbitrary systems by way of Hilbert's module basis. Mr. K. Hentzelt's observation that the arguments I had used for integral domains hold for arbitrary systems under the same assumptions also led me to the theorem on the integrity basis of regular systems; I owe Mr. Hentzelt a few other minor remarks as well.

Finally, note that in the case of \emph{one} indeterminate the rational basis and minimal basis of fields can be found in E. Steinitz's ``Algebraische Theorie der Körper'' [Algebraic theory of fields], \S~24 (Crelles Journ. 137); there the coefficient domain is taken to be a field in the most general sense. What follows does not address the question of how far the theorems given here still hold under these more general assumptions. In any case, the proofs need modification, since, for example, even the tools from the theory of functional determinants fail for fields of characteristic $p$.

\section*{\S~1. Fields $\Kfield_{n\rho}$ and systems $\Ssys_{n\rho}$.}

We will investigate \emph{systems} of rational functions in $n$ indeterminates, in particular fields of rational functions.

Thus $f(x_1\cdots x_n)$, $g(x_1\cdots x_n)$, \ldots or, for short, $f(x)$, $g(x)$, \ldots always denote \emph{rational} functions of $x_1\cdots x_n$; we assume them to be in \emph{reduced representation}---that is, with coprime numerator and denominator. We use capital letters $F(x)$, $G(x)$, \ldots for \emph{\protect\Example{33}polynomials}. The \emph{coefficient domain} $\Omega$ is taken to be any number field, so it may in particular include all complex numbers; $\Omega$ may also contain a finite number of parameters.

The quantities in $\Omega$, \NFolio{6}{164}that is, all functions of degree zero, are always counted as belonging to the system.

With these conventions we can give an abstract definition of a \emph{field of rational functions}---a rational function field.

\emph{Definition I: A system of rational functions is called a \protect\Example{62}field if it satisfies the following conditions:} \begin{enumerate} \item \emph{Along with $f(x)$ it contains $c\cdot f(x)$ for every quantity $c$ in $\Omega$.} \item \emph{Along with $f(x)$ and $g(x)$ it always contains $f(x)+g(x)$, $f(x)\cdot g(x)$, and---for $g(x)\ne0$---the quotient $f(x):g(x)$.}\srcfn{*)}{Here $f(x)$ and $g(x)$ may also be of degree zero, that is, quantities in $\Omega$.} \end{enumerate} Special fields are those that arise by adjoining a \emph{finite} number of rational functions
\[
  f_1(x),\ f_2(x),\ \cdots,\ f_k(x)
\]
to $\Omega$; we denote them by
\[
  \Omega\bigl(f_1(x)\cdots f_k(x)\bigr)
  \quad\text{or}\quad
  \Omega(f_1\cdots f_k).\srcfnmark{**)}
\]
\srcfntext{**)}{\S~4 shows that these ``special fields'' already exhaust all fields.} Among these special fields, note also the one that arises by adjoining $x_1\cdots x_n$ to $\Omega$,
\[
  \Omega(x_1\cdots x_n);
\]
it is precisely the set of \emph{all} rational functions of $x_1\cdots x_n$, with coefficients in $\Omega$.

We also introduce (following E. Steinitz) the notion of an \emph{intermediate field}: \begin{quote} ``A field $\Mfield$ lies \emph{between} $\mathfrak{L}_1$ and $\mathfrak{L}_2$ if it contains $\mathfrak{L}_1$ and is contained in $\mathfrak{L}_2$''; \end{quote} Definition I can then also be put as follows:

A field of rational functions in $n$ indeterminates is an intermediate field between $\Omega$ and $\Omega(x_1\cdots x_n)$ in which \emph{at least one} function actually contains all $n$ indeterminates.

Besides the number of indeterminates, systems of rational functions have another characteristic number, the number of algebraically independent functions, or the \emph{algebraic rank}, given by the following definition:

\emph{Definition II: A system of rational functions has algebraic rank $\rho$ if $\rho$ functions of the system can be specified that are algebraically independent, but any $(\rho+1)$ functions of the system are algebraically dependent.}\srcfn{***)}{$\rho$ functions $f_1(x)\cdots f_\rho(x)$ are called algebraically independent if \emph{every} relation
\[
F\bigl(f_1(x)\cdots f_\rho(x)\bigr)=0\quad\text{identically in }x_1\cdots x_n
\]
implies
\[
F(\lambda_1\cdots \lambda_\rho)=0\quad\text{identically in }\lambda_1\cdots \lambda_\rho.
\]
Otherwise they are called algebraically dependent.}

Systems of (finitely or infinitely many) rational functions in $n$ indeterminates and \NFolio{6}{165}of algebraic rank $\rho$ will be denoted by
\[
  \Ssys_{n\rho},
\]
with a double index. In particular, by
\[
  \Kfield_{n\rho}
\]
we mean a field in $n$ indeterminates and of algebraic rank $\rho$. The inequality
\[
  1\leq \rho\leq n
\]
holds.

We give a few more examples of fields $\Kfield_{nn}$ and $\Kfield_{n\rho}$:

1. The \emph{Lagrangian genus domains} are fields $\Kfield_{nn}$ and can be defined as \begin{quote} ``the set of all rational functions (and polynomials) of $x_1\cdots x_n$ that allow the permutations of a permutation group $G$ of $x_1\cdots x_n$.'' \end{quote} They always contain the field of symmetric functions, and hence also the $n$ algebraically independent elementary symmetric functions.

2. The \emph{fields of projective invariants} are fields $\Kfield_{n\rho}$, formed from the set of all rational invariants (and polynomial invariants) of one or more ground forms.\srcfn{*)}{It is convenient to consider only transformations with determinant $1$; then every rational expression in arbitrarily many invariants again allows the transformation, and we do indeed get a field. The homogeneous isobaric invariants, taken on their own, do not form a field, but they do form a system $\Ssys_{n\rho}$.} We have $\rho<n$, since the number of algebraically independent invariants is always smaller than the number of coefficients.

The same holds for the fields of invariants with respect to subgroups of the projective group.

\section*{\S~2. Lemma on algebraically dependent functions.}

The lemma of this section will show in \S~3 that \emph{the algebraic rank} of a system is the number that really characterizes it. The lemma shows that, if we \emph{successively} specialize some indeterminates to numbers in such a way that $\rho$ algebraically independent functions remain algebraically independent, an arbitrary function algebraically dependent on these $\rho$ functions can neither vanish identically nor become undefined.

Let the system
\[
\begin{array}{@{}r@{\quad}l@{}}
(1)& g_1(x),\ g_2(x),\ldots,g_\rho(x)
\end{array}
\]
have algebraic rank $\rho$---where $\rho<n$---and let $h(x)$ be a rational function \NFolio{6}{166}algebraically dependent on the functions (1). By known theorems the rank of the functional matrix of (1) is $\rho$. We can therefore name the indeterminates so that, for example,
\[
\begin{array}{@{}r@{\quad}l@{}}
(2)& \displaystyle
\frac{\partial(g_1\ g_2\cdots g_\rho)}{\partial(x_1\ x_2\cdots x_\rho)}
=\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0,
\end{array}
\]
where, as usual, $G(x)$ denotes the common denominator of the functions (1).

\emph{Now choose the number $a$ so that the product $G(x)\cdot\Gamma(x)$ is not divisible by $(x_i-a)$}, where $i$ is one of the numbers $\rho+1,\rho+2,\ldots,n$. Thus for $x_i=a$ the common denominator of the functions (1) cannot vanish, and the $\rho$ functions
\[
\begin{array}{@{}r@{\quad}l@{}}
(3)& [g_1(x)]_{x_i=a},\ldots,[g_\rho(x)]_{x_i=a}
\end{array}
\]
are algebraically independent as well. We will say that the algebraic rank of the system (1) is preserved by the substitution $x_i=a$.

Let the irreducible equation that $h(x)$ satisfies over the functions (1) be
\[
\begin{array}{@{}r@{\quad}l@{}}
(4)& A_0(g_1\cdots g_\rho)\cdot h(x)^\tau
 +A_1(g_1\cdots g_\rho)\cdot h(x)^{\tau-1}
 +\cdots+A_\tau(g_1\cdots g_\rho)=0,
\end{array}
\]
where $A_0(g_1\cdots g_\rho)$ and $A_\tau(g_1\cdots g_\rho)$ do not vanish identically. To turn this into an identity between polynomials, we put
\[
\begin{array}{@{}r@{\quad}l@{}}
(5)& g_i(x)=G_i(x):G(x);\qquad h(x)=H_1(x):H_2(x)
\end{array}
\]
and note that---since $h(x)$ is assumed to be in reduced representation---$H_1(x)$ and $H_2(x)$ are coprime. By (5), (4) becomes
\[
\begin{array}{@{}r@{\quad}l@{}}
(6)& \begin{aligned}[t]
&B_0(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_0}\cdot H_1(x)^\tau
+B_1(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_1}\cdot H_1(x)^{\tau-1}H_2(x)\\
&\quad+\cdots+B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau=0,
\end{aligned}
\end{array}
\]
where the $B_k$ are homogeneous forms in $G,G_i$ and at least one of the nonnegative exponents $\sigma_k$ must be zero.

Now suppose that $H_1(x)$ is divisible by $(x_i-a)$. Then by (6)
\[
  B_\tau(G\,G_1\cdots G_\rho)\cdot G(x)^{\sigma_\tau}\cdot H_2(x)^\tau
\]
would also be divisible by $(x_i-a)$. Our assumption rules this out for $G(x)$; so divisibility of $B_\tau$ would imply divisibility of
\[
  A_\tau=B_\tau:G^\lambda,
\]
and the functions (3) would satisfy the relation $A_\tau=0$, contrary to their assumed algebraic independence. Finally, since $H_2(x)$ is coprime to $H_1(x)$, it \NFolio{6}{167}cannot be divisible by $(x_i-a)$ either\srcfn{*)}{This last inference, which rests on reduced representation, would no longer be possible for a substitution $x_i=a$, $x_k=b$ that preserves the other assumptions. Both $H_1(x)$ and $H_2(x)$ could then vanish \emph{at the same time}, and the substitution would make the quotient indeterminate $=\frac00$; as, for example, in
\[
 h(x)=\frac{x_3(\alpha x_1+\beta x_2)+x_4(\gamma x_1+\delta x_2)}
 {x_3(\alpha' x_1+\beta' x_2)+x_4(\gamma' x_1+\delta' x_2)}
\]
under the substitution $x_3=0$, $x_4=0$.}; so the assumption that $H_1(x)$ is divisible by $(x_i-a)$ leads to a contradiction. We show in the same way that $H_2(x)$ cannot be divisible by $(x_i-a)$ either. Thus the function $[h(x)]_{x_i=a}=k(x)$ can neither vanish identically nor become undefined.

We can apply the same argument to the system (3) and the function $k(x)$, which is again assumed to be in reduced representation, and continuing the procedure leads finally to the following

\emph{Lemma: Let both systems}
\[
\begin{array}{c}
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\\
g_1(x),\ g_2(x),\ldots,\ g_\rho(x),\ h(x)
\end{array}
\]
\emph{have algebraic rank $\rho$---where $\rho<n$---and suppose, for example, that}
\[
 \frac{\partial(g_1\cdots g_\rho)}
 {\partial(x_1\cdots x_\rho)}
 =\frac{\Gamma(x)}{G(x)^{\rho+1}}\ne0.
\]
\emph{Choose the numbers}
\[
 a_n,\ a_{n-1},\ldots,\ a_{\rho+1}
\]
\emph{so that the substitution}
\[
 x_n=a_n,\quad x_{n-1}=a_{n-1},\ldots,\quad x_{\rho+1}=a_{\rho+1}
\]
\emph{does not make the product $G(x)\cdot\Gamma(x)$ vanish---that is, so that it preserves the algebraic rank of the system (1). In the successive substitutions}
\[
\begin{array}{c}
[h(x)]_{x_n=a_n}=h^{(n-1)}(x);\quad
[h^{(n-1)}(x)]_{x_{n-1}=a_{n-1}}=h^{(n-2)}(x);\quad\cdots;\\[0.25em]
[h^{(\rho+1)}(x)]_{x_{\rho+1}=a_{\rho+1}}=h^*(x_1,x_2,\ldots,x_\rho)
\end{array}
\]
\emph{let the functions $h(x),h^{(n-1)}(x),\ldots,h^{(\rho+1)}(x)$ each be put in reduced representation. Under these assumptions neither the numerator nor the denominator of the function $h^*(x_1\cdots x_\rho)$ can vanish identically, and the function cannot become $\frac00$ either.}\srcfn{**)}{For example, \emph{successive} substitution in the function $h(x)$ of the preceding note gives:
\[
 [h(x)]_{x_4=0}=h^{(3)}(x)=\frac{(\alpha x_1+\beta x_2)}{(\alpha' x_1+\beta' x_2)}.\qquad
 h^*(x_1 x_2)=\frac{\alpha x_1+\beta x_2}{\alpha' x_1+\beta' x_2}.
\]}

\section*{\S~3. One-to-one mapping of systems $\Ssys_{n\rho}$ onto systems $\Ssys^*_{\rho\rho}$.}

From the lemma \NFolio{6}{168}we will get a mapping of the systems $\Ssys_{n\rho}$ onto systems $\Ssys^*_{\rho\rho}$ directly by replacing some of the indeterminates with numbers; the algebraic rank $\rho$ thus turns out to be the number that really characterizes the system.

Since $\Ssys_{n\rho}$ has algebraic rank $\rho$, there are $\rho$ algebraically independent functions in $\Ssys_{n\rho}$:
\begin{equation}
  g_1(x),\ldots,g_\rho(x).
\tag{1}
\end{equation}
If $f(x)$ is any function in $\Ssys_{n\rho}$, then the system
\begin{equation}
  g_1(x),\ldots,g_\rho(x),\ f(x)
\tag{2}
\end{equation}
also has algebraic rank $\rho$; and systems (1) and (2) satisfy the conditions of the lemma.\srcfn{*)}{If necessary, renumber the indeterminates.}

So if we choose the numbers
\[
  a_n,\ a_{n-1},\ldots,a_{\rho+1}
\]
according to the lemma, in such a way that the algebraic rank $\rho$ of the system (1) is preserved under the substitution---which can be done in arbitrarily many ways---then \emph{neither the numerator nor the denominator} of the function defined by
\[
\begin{aligned}
 [f(x)]_{(x_n=a_n)}&=f^{(n-1)}(x),\qquad
 [f^{(n-1)}(x)]_{(x_{n-1}=a_{n-1})}=f^{(n-2)}(x),\\
 [f^{(\rho+1)}(x)]_{(x_{\rho+1}=a_{\rho+1})}&=f^*(x_1,\ldots,x_\rho),
\end{aligned}
\]
namely
\begin{equation}
  f^*(x_1,\ldots,x_\rho),
\tag{3}
\end{equation}
\emph{can vanish identically}.

Now let $f(x)$ range over \emph{all} the (finitely or infinitely many) \emph{functions in} $\Ssys_{n\rho}$. We consider the system consisting of \emph{all the functions} (3), which has the following properties:

1. Its \emph{algebraic rank} is $\rho$; for it contains the functions arising from (1),
\[
  g_1^*(x_1\cdots x_\rho)\cdots g_\rho^*(x_1\cdots x_\rho),
\]
which are algebraically independent by the choice of $a_n,a_{n-1},\ldots,a_{\rho+1}$. We will therefore denote the system by
\[
  \Ssys^*_{\rho\rho}.\srcfnmark{**)}
\]
\srcfntext{**)}{Accordingly, throughout we use $f^*(x)$, $g^*(x)$, \ldots for image functions, that is, for functions of $x_1\cdots x_\rho$.}

2. The correspondence between the functions $f(x)$ and $f^*(x)$ is one-to-one without exception.

For if $f_1(x)$ and $f_2(x)$ belong to $\Ssys_{n\rho}$, then the difference
\[
  d(x)=f_1(x)-f_2(x)
\]
is also algebraically dependent on system (1); moreover,
\[
  d^*(x)=f_1^*(x)-f_2^*(x).
\]
Since $d(x)$ and system (1) together satisfy the conditions of the lemma, it follows necessarily from
\[
  d(x)\ne0
\]
that
\[
  d^*(x)\ne0;
\]
that is, different functions in $\Ssys_{n\rho}$ correspond to different functions in $\Ssys^*_{\rho\rho}$.

3. Any relation between functions in $\Ssys^*_{\rho\rho}$,
\[
  F\bigl(f_1^*(x),f_2^*(x),\ldots,f_k^*(x)\bigr)=0
  \quad\text{identically in }x_1\cdots x_\rho,
\]
implies, for the uniquely corresponding functions in $\Ssys_{n\rho}$,
\[
  F\bigl(f_1(x),f_2(x),\ldots,f_k(x)\bigr)=0
  \quad\text{identically in }x_1\cdots x_n.
\]
\NFolio{6}{169}For along with $f_1(x),f_2(x),\ldots,f_k(x)$, every rational combination of these functions is also algebraically dependent on system (1).

It also follows from
\begin{equation}
\begin{aligned}
 h(x)&=F\bigl(f_1(x),\ldots,f_k(x)\bigr)\quad\text{that}\\
 h^*(x)&=F\bigl(f_1^*(x),\ldots,f_k^*(x)\bigr).
\end{aligned}
\tag{4}
\end{equation}
By the lemma we therefore have:
\[
  h(x)\ne0\quad\text{implies}\quad h^*(x)\ne0;
\]
q. e. d.

To sum up, we have the

\emph{Theorem I: To every system $\Ssys_{n\rho}$ of (finitely or infinitely many) rational functions we can assign---in arbitrarily many ways---a system $\Ssys^*_{\rho\rho}$ in one-to-one correspondence with it, so that all relations between functions in $\Ssys^*_{\rho\rho}$ also hold in $\Ssys_{n\rho}$, and conversely. In particular, by (4), a field $\Kfield_{n\rho}$ again corresponds to a field $\Kfield^*_{\rho\rho}$.}

From Theorem I we draw one more consequence that simplifies all the later proofs: \emph{Properties of systems $\Ssys_{n\rho}$ that are characterized by finitely or infinitely many relations between functions of the system hold for the systems $\Ssys_{n\rho}$ as soon as they hold for an image system $\Ssys^*_{\rho\rho}$.}

We call this consequence the ``\emph{transfer principle}'' for short.

\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Jdom}{\mathfrak{J}}The simplest example of this mapping comes from the theory of algebraic \NFolio{6}{170}invariants. Indeed, a linear transformation always lets us fix numerical values for some coefficients of the ground form in such a way that \emph{all} relations that hold for the specialized form also hold in general.

\section*{\S~4. Rational basis of the fields $\Kfield_{n\rho}$.}

In the investigations that follow, which center on notions of basis, we use the ``transfer principle'' throughout. We first prove the existence of the basis for fields, but give the definitions generally:

\emph{Definition III: A finite collection of functions from $\Ssys_{n\rho}$ is called a rational basis if each function from $\Ssys_{n\rho}$ can be written as a rational expression in these finitely many functions, with coefficients from $\Omega$.}

A rational basis must contain $\rho$ algebraically independent functions, since the algebraic rank of a system derived from a rational basis equals the algebraic rank of that basis.

We first show that we can use the \emph{transfer principle} in the proof that a rational basis exists. Definition III can be put in the following form:

The functions in $\Ssys_{n\rho}$
\[
  g_1(x),\ g_2(x),\ldots, g_k(x)
\]
form a rational basis if and only if the infinitely many relations
\begin{equation}
  f(x)=\gamma\bigl(g_1(x),\ldots,g_k(x)\bigr)
\tag{1}
\end{equation}
hold, where $f(x)$ runs through all the functions in $\Ssys_{n\rho}$ and $\gamma$ denotes a rational function---varying with $f$---of $k$ arguments.

Suppose, then, that in the image system $\Ssys^*_{\rho\rho}$ a rational basis is given by
\[
  g_1^*(x),\ g_2^*(x),\ldots,g_k^*(x),
\]
so that the relations
\[
  f^*(x)=\gamma\bigl(g_1^*(x)\cdots g_k^*(x)\bigr)
\]
hold. By Theorem I the relations (1) then hold for $\Ssys_{n\rho}$; that is, the \emph{transfer principle for the rational basis} reads:

If a rational basis exists for an image system $\Ssys^*_{\rho\rho}$, then there is a rational basis for the original system $\Ssys_{n\rho}$.\srcfn{*)}{The transfer principle for each question about bases treated here can be formulated in the same way.}

To prove the existence of a rational basis for all \emph{fields} $\Kfield_{n\rho}$, we can therefore restrict ourselves to fields $\Kfield^*_{\rho\rho}$; here a direct generalization of an argument used by E. Steinitz gives the result.\srcfn{*)}{E. Steinitz, Algebraische Theorie der Körper, \S~24, Crelles Journ. 137 (1909).}

Let
\begin{equation}
  g_1^*(x_1,\ldots,x_\rho),\ldots,
  g_\rho^*(x_1,\ldots,x_\rho)
\tag{2}
\end{equation}
be a system of $\rho$ \NFolio{6}{171}algebraically independent functions in $\Kfield^*_{\rho\rho}$. Eliminating $x_1\cdots x_\rho$ gives $\rho$ relations:
\begin{equation}
\begin{aligned}
  F_1\bigl(g_1^*(x),\ldots,g_\rho^*(x),x_1\bigr)&=0,\ldots,\\
  F_\rho\bigl(g_1^*(x),\ldots,g_\rho^*(x),x_\rho\bigr)&=0.
\end{aligned}
\tag{3}
\end{equation}
In each relation $F_i=0$ the indeterminate $x_i$ actually occurs, since otherwise the functions (2) would be algebraically dependent, contrary to the assumption. The relations (3) say that
\[
  x_1,x_2,\ldots,x_\rho
\]
are \emph{algebraic} elements over
\[
  \Omega\bigl(g_1^*(x),\ldots,g_\rho^*(x)\bigr);
\]
so the field obtained by adjoining $x_1\cdots x_\rho$,
\[
  \Omega\bigl(g_1^*,\ldots,g_\rho^*;\ x_1,
  \ldots,x_\rho\bigr)=\Omega(x_1,
  \ldots,x_\rho),
\]
is a (finite) algebraic extension of $\Omega(g_1^*\cdots g_\rho^*)$. By a well-known theorem\srcfn{**)}{Cf. for example Weber, Lehrbuch d. Algebra I, \S~144 (1st ed.) or \S~55 (shorter edition).}, $\Kfield^*_{\rho\rho}$, as an intermediate field between $\Omega(g_1^*\cdots g_\rho^*)$ and $\Omega(x_1\cdots x_\rho)$, is itself algebraic over $\Omega(g_1^*\cdots g_\rho^*)$, while $\Omega(x_1\cdots x_\rho)$ is algebraic over $\Kfield^*_{\rho\rho}$. So $\Kfield^*_{\rho\rho}$ is obtained from $\Omega(g_1^*\cdots g_\rho^*)$ by adjoining a \emph{finite} number of elements of $\Kfield^*_{\rho\rho}$, or even \emph{one} suitably chosen function; that is,
\[
  \Kfield^*_{\rho\rho}
  =\Omega(g_1^*\cdots g_\rho^*g_{\rho+1}^*\cdots g_k^*)
  =\Omega(g_1^*\cdots g_\rho^*g_0^*).
\]

Thus by the transfer principle we have

\emph{Theorem II: Every field $\Kfield_{n\rho}$ has a rational basis of algebraic rank $\rho$; in particular, the rational basis can be chosen to contain at most $\rho+1$ functions.}

Let any system of $\rho$ algebraically independent functions in $\Kfield_{n\rho}$ be given by $h_1(x)\cdots h_\rho(x)$. This system can be extended by the method above to a rational basis:
\[
  h_1(x),\ldots,h_\rho(x);
  h_{\rho+1}(x),\ldots,h_\sigma(x).
\]
By the defining property there are relations
\[
\begin{aligned}
  h_i(x)&=\chi_i\bigl(g_1(x),\ldots,g_k(x)\bigr)
    &&(i=1,2,\ldots,\sigma),\\
  g_j(x)&=\psi_j\bigl(h_1(x),\ldots,h_\sigma(x)\bigr)
    &&(j=1,2,\ldots,k),
\end{aligned}
\]
where $\chi_i$, $\psi_j$ denote rational functions of their arguments; that is:

From any rational basis we get every other one by a birational transformation; and

If
\[
  h_1(x)\cdots h_\rho(x)
\]
is any system of $\rho$ algebraically independent functions in $\Kfield_{n\rho}$, then $\Kfield_{n\rho}$ is a (finite) algebraic extension of
\[
  \Omega\bigl(h_1(x)\cdots h_\rho(x)\bigr).
\]

\section*{\S~5. Involution form and involution basis of the fields $\Kfield_{n\rho}$.}

Whereas every rational basis constructed in \S~4 had the disadvantage of depending on the arbitrarily \NFolio{6}{172}chosen starting functions, we now show that there is a \emph{rational basis uniquely determined by the field}.

By \S~4, $\Omega(x_1\cdots x_\rho)$ is an algebraic extension of $\Kfield^*_{\rho\rho}$---say of degree $i$---and, since
\[
  \Kfield^*_{\rho\rho}(x_1,
  \ldots,x_\rho)=\Omega(x_1,
  \ldots,x_\rho),
\]
is obtained by adjoining $x_1\cdots x_\rho$, which are algebraic over $\Kfield^*_{\rho\rho}$. We therefore consider the polynomial $\Phi^*(z,u)$, irreducible over $\Kfield^*_{\rho\rho}$, with the zero
\[
  z=u_1x_1+u_2x_2+\cdots+u_\rho x_\rho=u(x);
\]
it is of the $i^{\text{th}}$ degree in $z$. Moreover, as the product of the quantities conjugate to $[z-u(x)]$, $\Phi^*(z,u)$ is a \emph{homogeneous form of the $i^{\text{th}}$ degree} in $z,u_1\cdots u_\rho$; so its coefficient of $z^i$ is a function in $\Kfield^*_{\rho\rho}$ free of $u$. If we make this leading coefficient $1$ by division, the irreducible function $\Phi^*(z,u)$ is uniquely determined. We call the \emph{homogeneous form}
\begin{equation}
\begin{aligned}
  \Phi^*(z,u)
  &=z^i+
    \sum{}' g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1,
    \ldots,x_\rho)
    z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},\\
  &\hspace{8em}(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{aligned}
\tag{1}
\end{equation}
defined in this way the \emph{involution form}\srcfn{*)}{The reason for the name will be clear at the end of the section; $\sum'$ means that the sum extends over all terms except $z^i$.} of $\Kfield^*_{\rho\rho}$; from (1) we get
\begin{equation}
\begin{aligned}
  \Phi(z,u)
  &=z^i+
    \sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
    z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},\\
  &\hspace{8em}(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\end{aligned}
\tag{2}
\end{equation}
as an \emph{involution form} of $\Kfield_{n\rho}$.

The coefficients of the involution form $\Phi^*(z,u)$ will turn out to form a rational basis of $\Kfield^*_{\rho\rho}$; that is, we have the relation
\begin{equation}
  \Omega\bigl(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1,
  \ldots,x_\rho)\bigr)=\Kfield^*_{\rho\rho}
  \quad(\alpha+\alpha_1+\cdots+\alpha_\rho=i).
\tag{3}
\end{equation}
To prove it, note that $\Phi^*(z,u)$ \NFolio{6}{173}has coefficients in $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ and, since it is irreducible over $\Kfield^*_{\rho\rho}$, is all the more so over this subfield. Thus $\Phi^*(z,u)$ is the irreducible equation of $u(x)$ over $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$. It follows that $\Omega(x_1\cdots x_\rho)$ is algebraic over $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ and of degree $i$. Since $\Kfield^*_{\rho\rho}$ lies between $\Omega(g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x))$ and $\Omega(x_1\cdots x_\rho)$, equality of degrees gives, as we know, equality of the fields, hence relation (3). Similarly, by the transfer principle the coefficients of $\Phi(z,u)$ form a rational basis of $\Kfield_{n\rho}$; that is, we have the following:

\emph{Theorem III: The coefficients of the involution form constitute a rational basis determined by the field, the involution basis; for fields $\Kfield_{\rho\rho}$ this basis is uniquely determined.}\srcfn{*)}{For fields $\Kfield_{n\rho}$ the involution form can depend on the mapping; we can achieve uniqueness by a mapping with indeterminate coefficients.}

We also give an \emph{irrational interpretation} of this fact that brings out the connection with the \emph{geometric theory of involution}.

Let the decomposition of $\Phi^*(z,u)$ into linear factors be given in an extension field by
\begin{equation}
\begin{aligned}
 \Phi^*(z,u)&=(z-u_1x_1-\cdots-u_\rho x_\rho)
 (z-u_1x_1^{(1)}-\cdots-u_\rho x_\rho^{(1)})\cdots\\
 &\qquad\cdot
 (z-u_1x_1^{(i-1)}-\cdots-u_\rho x_\rho^{(i-1)}).
\end{aligned}
\tag{4}
\end{equation}
Comparing with (1) shows that the functions
\[
  g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x_1,
  \ldots,x_\rho)\quad(\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
are identical with the elementary symmetric functions of the rows of quantities
\begin{equation}
\begin{array}{cccc}
  x_1 & x_2 & \cdots & x_\rho\\
  x_1^{(1)} & x_2^{(1)} & \cdots & x_\rho^{(1)}\\
  \vdots & & & \\
  x_1^{(i-1)} & x_2^{(i-1)} & \cdots & x_\rho^{(i-1)}.
\end{array}
\tag{5}
\end{equation}
Thus every function in $\Kfield^*_{\rho\rho}$, as a rational expression in these elementary functions, is symmetric in the rows of quantities (5), and conversely every symmetric function of the rows of quantities (5) belongs to $\Kfield^*_{\rho\rho}$.

Thus, as
\[
  f^*(x)=\frac{F^*(x)}{H^*(x)}
\]
runs through \NFolio{6}{174}\emph{all functions} in $\Kfield^*_{\rho\rho}$, we have the system of infinitely many relations
\begin{equation}
  \frac{F^*(x)}{H^*(x)}=
  \frac{F^*(x^{(1)})}{H^*(x^{(1)})}=\cdots=
  \frac{F^*(x^{(i-1)})}{H^*(x^{(i-1)})},
\tag{6}
\end{equation}
or, in short,
\[
  F^*(x^{(k)})H^*(x^{(l)})-
  F^*(x^{(l)})H^*(x^{(k)})=0
  \quad(k,l=0,1,\cdots,i-1),
\]
where neither $F^*(x^{(k)})$ nor $H^*(x^{(k)})$---being conjugate to $F^*(x)$, $H^*(x)$ and formally symmetric---vanishes identically.

Conversely, every row of quantities $\xi$ satisfying the infinitely many relations
\begin{equation}
  F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0,
  \qquad H^*(\xi)\ne0
\tag{7}
\end{equation}
is one of the rows of quantities (5).

For if $G^*(x)$ denotes the common denominator of the coefficients of $\Phi^*(z,u)$, then by hypothesis (7) the expression
\[
  G^*(\xi)\cdot\Phi^*(z,u;\xi),
\]
which is also a polynomial in $\xi$, does not vanish identically---that is, the coefficients of $\Phi^*(z,u;\xi)$ do not become undefined---and it has the zero
\[
  z=u_1\xi_1+u_2\xi_2+\cdots+u_\rho\xi_\rho.
\]
By (7), $\Phi^*(z,u;x)$ therefore also has the zero $z=u(\xi)$; that is, $\xi$ is one of the rows of quantities (5). By (6), the same holds if $\xi$ satisfies a system of equations with respect to a conjugate row of quantities:
\[
  F^*(x^{(k)})H^*(\xi)-H^*(x^{(k)})F^*(\xi)=0;
  \qquad H^*(\xi)\Sic{42}\ne0.
\]
That is, the rows of quantities (5) are defined as the solutions $\xi$ of the system of equations
\[
  F^*(x)H^*(\xi)-H^*(x)F^*(\xi)=0;
  \qquad H^*(\xi)\Sic{43}\ne0,
\]
as $\frac{F^*(x)}{H^*(x)}$ ranges over all functions in $\Kfield^*_{\rho\rho}$; here the row $x$ can also be replaced by any conjugate row.

Geometrically, if we interpret each row $x$ as a point, this means that the solutions of (7) give, in a $\rho$-dimensional linear space, $\infty^\rho$ groups of $i$ points each, with each group uniquely determined by \emph{any one} of its points. Such a system of point groups is called an ``\emph{involution in a linear space}''.\srcfn{*)}{The excluded solutions of (7), for which $F^*(\xi)=0$, $H^*(\xi)=0$---and likewise the excluded solutions of the system of equations corresponding to the involution basis---are called \emph{fundamental points} of the involution. We must also count the ones that arise from homogenization and ``lie at infinity''.}

Similarly, a field $\Kfield_{n\rho}$ \NFolio{6}{175}characterizes an involution in a linear space made up of curves, surfaces, and so on.

As we have just seen, the degree $i$ of $\Omega(x_1\cdots x_\rho)$ over $\Kfield^*_{\rho\rho}$ equals the number of solution systems of (7) subject to the additional condition $H^*(\xi)\ne0$---we can call them the solution systems of $\Kfield^*_{\rho\rho}$---so the argument used to prove the existence of the involution basis can also be put in irrational form:

``If $\Lsys^*$ is a divisor of $\Kfield^*_{\rho\rho}$ and every solution system of the field $\Lsys^*$ is also a solution system of $\Kfield^*_{\rho\rho}$, then $\Lsys^*$ and $\Kfield^*_{\rho\rho}$ are identical.''

By the transfer principle the same holds for divisors $\Lsys$ of $\Kfield_{n\rho}$.

\section*{\S~6. Minimal basis of the fields $\Kfield_{n\rho}$.}

This section surveys known theorems, but in a wider form made possible by the transfer principle and the existence of a rational basis.

\emph{Definition IV: A rational basis of $\Kfield_{n\rho}$ is called a minimal basis if it contains only the minimum number $\rho$ of functions, which must then be algebraically independent.}

Theorems of Lüroth, Castelnuovo, and Enriques\srcfn{*)}{J. Lüroth: Beweis eines Satzes über rationale Kurven. Math. Ann. 9 (1875). --- G. Castelnuovo: Sulla razionalità delle involuzioni piane. Math. Ann. 44 (1893). --- F. Enriques: Sopra una involuzione non razionale dello spazio. Rend. Acc. Linc., vol. 21, January 21, 1912.} give the following facts:

I. Every field $\Kfield_{n1}$ has a minimal basis: the Lüroth function of the field, uniquely determined up to a fractional linear transformation.

II. For fields $\Kfield_{n2}$ a minimal basis always exists if we allow an algebraic extension of the coefficient domain $\Omega$, and in general only if we allow one.

III. For fields $\Kfield_{n\rho}$ ($\rho\ge3$) there is in general no minimal basis. No attempt has yet been made to characterize the particular fields $\Kfield_{n\rho}$ with a minimal basis.

We briefly sketch the proof of Lüroth's theorem given by E. Steinitz\srcfn{**)}{Loc. cit., \S~24.} for fields $\Kfield^*_{11}$:

Let $\Phi^*(z,u)$ be the involution form of $\Kfield^*_{11}$ and let $\psi^*(x)$ be any coefficient of $\Phi^*(z,u)$ in which the indeterminate $x$ actually occurs. It turns out that the degree of $\Omega(x)$ over $\Omega(\psi^*(x))$ equals the degree of $\Omega(x)$ over $\Kfield^*_{11}$, and hence \NFolio{6}{176}the fields are equal. If, further, $\Omega(\chi^*(x))$ equals $\Omega(\psi^*(x))$, then it follows from the mutual rational dependence of $\chi^*(x)$ and $\psi^*(x)$ that they are related by a fractional linear transformation.

By the transfer principle, Lüroth's theorem can therefore also be put as follows:

\emph{The minimal basis of the fields $\Kfield_{n1}$ consists of any one function of the involution basis; and any two functions of the involution basis of $\Kfield_{n1}$ are related by a fractional linear transformation.}

G. Castelnuovo proves II by using the geometric theory of involution for fields $\Kfield^*_{22}$ derived from a rational basis of three functions. Since the transfer principle still holds after a finite algebraic extension of the coefficient domain $\Omega$, the existence of a rational basis completes the proof for all fields $\Kfield_{n2}$.

As for III, Enriques constructs a nonrational involution in three-dimensional space; that is, a field $\Kfield_{33}$ that has no minimal basis.

\section*{\S~7. Arbitrary system $\Ssys_{n\rho}$, linear family $\Lsys_{n\rho}$, and integral domain $\Jdom_{n\rho}$ of rational functions. Existence of the rational basis.}

From the existence of a rational basis for the fields $\Kfield_{n\rho}$ we will now deduce the existence of a rational basis for arbitrary systems of rational functions and polynomials. We arrange these systems in the order in which they arise from one another by the elementary operations of addition, multiplication, and division.

I. As usual, let $\Ssys_{n\rho}$ denote an \emph{arbitrary system} of rational functions (or polynomials) in $n$ indeterminates, of algebraic rank $\rho$. The quantities in $\Omega$ are counted as belonging to the system.

II. A system $\Lsys_{n\rho}$ is called a \emph{linear family} if it satisfies the conditions:

1. Whenever $\Lsys_{n\rho}$ contains $f(x)$, it also contains $c\cdot f(x)$, where $c$ is an arbitrary quantity in $\Omega$;

2. Whenever $\Lsys_{n\rho}$ contains $f(x)$ and $g(x)$, it also contains $f(x)+g(x)$.

III. A linear family $\Jdom_{n\rho}$ is called an \emph{integral domain} if it satisfies the further condition:

3. Whenever $\Jdom_{n\rho}$ contains $f(x)$ and $g(x)$, it also contains $f(x)\cdot g(x)$.

IV. An integral domain $\Kfield_{n\rho}$ is called a \emph{field} if it satisfies the further condition:

4. Whenever $\Kfield_{n\rho}$ contains $f(x)$ and $g(x)$---with $g(x)\ne0$---it also contains the quotient $f(x):g(x)$.

Conditions 1 through 4 are those given for a field in \S~1.\srcfn{*)}{$f(x)$ and $g(x)$ may also be of degree zero, that is, quantities in $\Omega$.}

We will now derive these \NFolio{6}{177}domains from one another in succession.

a) An arbitrary system $\Ssys_{n\rho}$ is extended to a linear family $\Lsys_{n\rho}$ by imposing the following requirement:

Along with $\Ssys_{n\rho}$, $\Lsys_{n\rho}$ contains \emph{all and only those functions $h(x)$} that can be expressed linearly, with coefficients in $\Omega$, in terms of a \emph{finite} number of functions in $\Ssys_{n\rho}$:
\[
  h(x)=c_1f_1(x)+c_2f_2(x)+\cdots+c_kf_k(x),
\]
where $f_1(x)\cdots f_k(x)$ range over all the functions in $\Ssys_{n\rho}$ and $c_1\cdots c_k$ over all the quantities in $\Omega$.

For adding rational combinations of functions in a system leaves its algebraic rank unchanged. $\Lsys_{n\rho}$ satisfies conditions 1 and 2, so it is a linear family. Moreover, by 1 and 2 \emph{every} linear family containing $\Ssys_{n\rho}$ also contains $\Lsys_{n\rho}$, so $\Lsys_{n\rho}$ is \emph{the smallest linear family containing $\Ssys_{n\rho}$}.

b) Likewise, from a linear family $\Lsys_{n\rho}$ we get \emph{the smallest integral domain $\Jdom_{n\rho}$ containing it} by imposing the following requirement:

$\Jdom_{n\rho}$ contains, in addition to $\Lsys_{n\rho}$, all and only those functions $h(x)$ that can be written as a \emph{polynomial expression}---with coefficients in $\Omega$---in finitely many functions from $\Lsys_{n\rho}$, $f_1(x)\cdots f_k(x)$, where $f_1(x)\cdots f_k(x)$ range over all the functions in $\Lsys_{n\rho}$.

c) Finally, from an integral domain $\Jdom_{n\rho}$ we get \emph{the smallest field $\Kfield_{n\rho}$ containing it} by requiring that $\Kfield_{n\rho}$ contain, in addition to $\Jdom_{n\rho}$, all and only those functions $h(x)$ that can be written as quotients of two functions from $\Jdom_{n\rho}$.

Combining the three extensions in one step, we get:

\emph{Any system $\Ssys_{n\rho}$ can be extended to a smallest field $\Kfield_{n\rho}$ containing it by imposing the following requirement:}

\emph{$\Kfield_{n\rho}$ contains, in addition to $\Ssys_{n\rho}$, all and only those functions $h(x)$ that can be written as a rational combination---with coefficients in $\Omega$---of finitely many functions from $\Ssys_{n\rho}$, $f_1(x)\cdots f_k(x)$, where $f_1(x)\cdots f_k(x)$ range over all the functions in $\Ssys_{n\rho}$.}

This last fact gives at once the existence of a rational basis \NFolio{6}{178}for arbitrary domains:

Let $\Kfield_{n\rho}$ be the smallest field containing $\Ssys_{n\rho}$ and let a rational basis of $\Kfield_{n\rho}$ be given by
\begin{equation}
  h_1(x),\ h_2(x),\ldots,h_\sigma(x).
\tag{1}
\end{equation}
By the definition of $\Kfield_{n\rho}$ there are relations
\begin{equation}
\begin{aligned}
 h_1(x)&=\gamma_1\bigl(g_1(x),\ldots,g_\lambda(x)\bigr);\ldots;\\
 h_\sigma(x)&=\gamma_\sigma\bigl(g_\mu(x),\ldots,g_\nu(x)\bigr),
\end{aligned}
\tag{2}
\end{equation}
where $\gamma_1\cdots\gamma_\sigma$ denote rational functions of their arguments, and
\begin{equation}
  g_1(x),\ldots,g_\lambda(x),\ldots,
  g_\mu(x),\ldots,g_\nu(x)
\tag{3}
\end{equation}
all belong to $\Ssys_{n\rho}$. Because of the relations (2), not only (1) but also (3) is a rational basis of $\Kfield_{n\rho}$; since the functions (3) belong to $\Ssys_{n\rho}$, (3) is also a rational basis of $\Ssys_{n\rho}$; so we have

\emph{Theorem IV: An arbitrary system $\Ssys_{n\rho}$ of rational functions (or polynomials) has a rational basis of algebraic rank $\rho$ consisting of finitely many functions from the system.}

Now let $\Lsys_{n\rho}$ in particular be a linear family, and let
\begin{equation}
  g_1(x),\ldots,g_\rho(x),\ g_{\rho+1}(x),\ldots,g_\nu(x)
\tag{4}
\end{equation}
be a rational basis of $\Lsys_{n\rho}$. Suppose, say, that
\[
  g_1(x)\cdots g_\rho(x)
\]
are algebraically independent. If we then set
\[
  g(x)=c_1g_{\rho+1}(x)+c_2g_{\rho+2}(x)+\cdots+c_{\nu-\rho}g_\nu(x),
\]
we can choose the $c_i$ as numbers in $\Omega$ so that
\begin{equation}
  g_1(x),\ldots,g_\rho(x),\ g(x)
\tag{5}
\end{equation}
is a rational basis of the smallest containing field $\Kfield_{n\rho}$. But since $\Lsys_{n\rho}$ is a linear family, $g(x)$ belongs to $\Lsys_{n\rho}$, and (5) is a rational basis of $\Lsys_{n\rho}$; that is,

\emph{Theorem V: The rational basis of any linear family $\Lsys_{n\rho}$ of rational functions (or polynomials), and thus in particular the rational basis of any integral domain $\Jdom_{n\rho}$ and of any field $\Kfield_{n\rho}$, can be chosen to contain at most $\rho+1$ functions (and at least $\rho$).}

So the bound found in \S~4 for the number of functions in the rational basis of a field rests on the fact that a field is a linear family; the bound of $\rho$ functions when a minimal basis exists, on the other hand, uses all the hypotheses for a field.

Note also that, by \S~3 (4), all the characteristic properties of the systems and of the smallest systems containing them are preserved under the mapping.

\providecommand{\Kfield}{\mathfrak{K}}
\providecommand{\Ssys}{\mathfrak{S}}
\providecommand{\Jdom}{\mathfrak{J}}
\providecommand{\Gdom}{\mathfrak{G}}
\providecommand{\Lsys}{\mathfrak{L}}
\providecommand{\Omegaint}{[\Omega]}
\providecommand{\eps}{\varepsilon}

\section*{\S~8. Involution basis of the integral domains $\Jdom_{n\rho}$ consisting of polynomials.}

\leavevmode \NFolio{6}{179}The following sections deal with systems $\Ssys_{n\rho}$ whose elements are \emph{entire rational functions (polynomials)}; to begin with, integral domains $\Jdom_{n\rho}$ of polynomials. For these domains $\Jdom_{n\rho}$ we must first fix the notions of divisibility.

Let $F(x),G(x)$ be two polynomials in $\Jdom_{n\rho}$ and let $L(x)$ be a common divisor of these polynomials, so that
\[
  F(x)=L(x)\cdot F_1(x);\qquad G(x)=L(x)\cdot G_1(x).
\]
We call $L(x)$ a \emph{common divisor in $\Jdom_{n\rho}$} if and only if all three polynomials $L(x),F_1(x),G_1(x)$ belong to $\Jdom_{n\rho}$.

Two polynomials in $\Jdom_{n\rho}$ are called \emph{coprime in $\Jdom_{n\rho}$} if they have no \emph{common divisor} in $\Jdom_{n\rho}$.

Let $\Kfield_{n\rho}$ be the smallest field containing $\Jdom_{n\rho}$. Then by definition every function in $\Kfield_{n\rho}$ can be written as
\[
  f(x)=F_1(x):F_2(x),
\]
where $F_1(x),F_2(x)$ belong to $\Jdom_{n\rho}$ and are coprime in $\Jdom_{n\rho}$. Likewise we can put several functions in $\Kfield_{n\rho}$ over a common denominator in $\Jdom_{n\rho}$:
\[
  f_1(x)=\frac{F_1(x)}{F(x)},\ldots,
  f_k(x)=\frac{F_k(x)}{F(x)}.
\]
We call $F(x)$ \emph{a least common denominator in $\Jdom_{n\rho}$} if and only if the polynomials in $\Jdom_{n\rho}$, $F(x),F_1(x),\ldots,F_k(x)$, are \emph{coprime} in $\Jdom_{n\rho}$.

There may be more than one such representation, since the laws of unique factorization into irreducible functions do \emph{not} hold in general in $\Jdom_{n\rho}$.

We now examine what the involution basis of $\Kfield_{n\rho}$ means for $\Jdom_{n\rho}$ by carrying over the notions of involution form and involution basis to integral domains. Let
\[
  \Phi(z,u)=z^i+\sum{}' g_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
be an involution form of $\Kfield_{n\rho}$, and let $G(x)$ be a least common denominator in $\Jdom_{n\rho}$ of the coefficients of $\Phi(z,u)$. Multiplying by $G(x)$ turns $\Phi(z,u)$ into a form $\Psi(z,u)$ whose coefficients are polynomials in $\Jdom_{n\rho}$ and are coprime in $\Jdom_{n\rho}$:
\[
  G(x)\cdot\Phi(z,u)=\Psi(z,u)
  =G(x)z^i+
  \sum{}' G_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho\Sic{46}=i).
\]

\emph{Any form $\Psi(z,u)$ obtained from an involution form $\Phi(z,u)$ of $\Kfield_{n\rho}$ by multiplying by a polynomial in $\Jdom_{n\rho}$ in such a way that the coefficients of $\Psi(z,u)$ are polynomials in $\Jdom_{n\rho}$ and are coprime in $\Jdom_{n\rho}$ will be called an involution form of $\Jdom_{n\rho}$, and the coefficients of $\Psi(z,u)$ will be called an associated involution basis.}

First, \NFolio{6}{180}from what the involution basis of $\Kfield_{n\rho}$ means, it is clear that every involution basis of $\Jdom_{n\rho}$ is also a rational basis. To investigate further, we consider an image domain $\Jdom^*_{\rho\rho}$ for whose smallest containing field $\Kfield^*_{\rho\rho}$ the irreducible equation with the zero
\[
  z=u_1x_1+\cdots+u_\rho x_\rho
\]
is given by $\Phi^*(z,u)=0$.

By \S~5, the coefficients of
\[
  \Phi^*(z,u)=z^i+\sum{}' g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
are the elementary symmetric functions of the \emph{rows of quantities}
\[
  x,\ x^{(1)}\cdots x^{(i-1)}
\]
conjugate over $\Kfield^*_{\rho\rho}$. If $F^*(x)$ is any polynomial in $\Kfield^*_{\rho\rho}$, it follows from
\[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+
  \cdots+F^*(x^{(i-1)})\Bigr)
\]
that $F^*(x)$ is a \emph{polynomial} symmetric function of these rows of quantities; it can therefore be expressed as a \emph{polynomial} in the elementary symmetric functions, that is, in the functions
\[
  g^*_{\alpha\alpha_1\ldots\alpha_\rho}(x).
\]
Now if
\[
  G^*(x)\cdot\Phi^*(z,u)=\Psi^*(z,u)
  =G^*(x)z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho},
  \qquad
  (\alpha+\alpha_1+\cdots+\alpha_\rho=i)
\]
is an involution form of $\Jdom^*_{\rho\rho}$, then every polynomial in $\Kfield^*_{\rho\rho}$, and in particular every polynomial in $\Jdom^*_{\rho\rho}$, is a \emph{polynomial} expression in the quotients
\[
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\]

Taking the transfer principle into account, we thus get

\emph{Theorem VI: Every integral domain $\Jdom_{n\rho}$ of polynomials has at least one distinguished rational basis, the involution basis, with the property that when any polynomial of $\Jdom_{n\rho}$ is expressed rationally in terms of the functions of the involution basis, only a power of one fixed function (the leading coefficient of the associated involution form) appears in the denominator.}

\section*{\protect\NFolio{6}{181}\S~9. Relatively integral domains $\Gdom_{n\rho}$ consisting of polynomials.}

We now consider particular integral domains of polynomials that form an intermediate stage between an integral domain and a field.

An \emph{integral domain} $\Gdom_{n\rho}$ of polynomials is called a ``relatively integral domain'' under the condition:

\emph{4a) Along with $F(x)$ and $G(x)$---where $G(x)\ne0$---$\Gdom_{n\rho}$ contains the quotient $F(x):G(x)$ whenever, and only when, this quotient is entire in the indeterminates, that is, a polynomial.}

First we must show that the relatively integral domains are precisely the \emph{sets of all polynomials in fields} of rational functions $\Kfield_{n\sigma}$ ($\sigma\ge \rho$).

Let $\Kfield_{n\rho}$ be the smallest field containing $\Gdom_{n\rho}$. Every function $f(x)$ in $\Kfield_{n\rho}$ can be written as a quotient of two polynomials in $\Gdom_{n\rho}$:
\[
  f(x)=F_1(x):F_2(x),
\]
where polynomials of degree zero are allowed as well. As soon as $f(x)$ is a polynomial, it belongs to $\Gdom_{n\rho}$ by condition 4a), and since $\Gdom_{n\rho}$ can contain no other polynomials, \emph{every relatively integral domain $\Gdom_{n\rho}$ is identical with the set of all polynomials in the smallest field containing it.}

Conversely, let $\Kfield_{n\sigma}$ be an arbitrary field of rational functions (that is, not the smallest field containing a given system), and let $\mathfrak J$ be the \emph{set of all polynomials contained in $\Kfield_{n\sigma}\Sic{47}$}. $\mathfrak J$ satisfies conditions 1, 2, 3 for an integral domain and condition 4a), so it is a relatively integral domain; that is, \emph{the set of all polynomials contained in a field $\Kfield_{n\sigma}$ of rational functions forms a relatively integral domain $\Gdom_{n\rho}$ ($\rho\le\sigma$).}\srcfn{*)}{It is also possible that $\rho=0$; that is, the set of all polynomials in $\Kfield_{n\sigma}$ may consist just of the coefficient domain $\Omega$.}

We show next that relatively integral domains are the same as what Hilbert introduced as ``integral domains of relatively integral functions.''\srcfn{**)}{D. Hilbert: Mathematische Probleme. Lecture, Paris 1900. Problem 14 (Göttinger Nachrichten 1900).}

Let
\begin{equation}
  G_1(x),\ldots,G_k(x)
\tag{1}
\end{equation}
be a rational basis of $\Gdom_{n\rho}$; by conditions 1, 2, 3, and 4a), \emph{every} rational combination of the polynomials (1) that is entire in the indeterminates, and so is a polynomial, belongs to $\Gdom_{n\rho}$. Conversely, since by the definition of a rational basis every polynomial in $\Gdom_{n\rho}$ can also be \NFolio{6}{182}expressed rationally in terms of the polynomials (1), $\Gdom_{n\rho}$ \emph{is identical with the set of all those rational combinations of the polynomials (1) that are entire in the indeterminates, that is, are polynomials.} This gives Hilbert's definition, which starts from a \emph{particular rational basis}, whereas our definition uses only abstract properties of the domain.

For relatively integral domains, the definition of a common divisor given in \S~8 for general integral domains simplifies:

Let $F(x),G(x)$ be two polynomials in $\Gdom_{n\rho}$ and let $L(x)$ be a common divisor of these polynomials. We call $L(x)$ a \emph{common divisor in $\Gdom_{n\rho}$} if and only if $L(x)$ belongs to $\Gdom_{n\rho}$.

For it then follows from condition 4a) that the quotients $F(x):L(x)$, $G(x):L(x)$ belong to the domain.

Another essential property of relatively integral domains is that we can define what it means to be ``algebraically integral over $\Gdom_{n\rho}$'' using an arbitrary equation, just as we are accustomed to doing for algebraic number fields or for the field $\Omega(x_1\cdots x_n)$.

\emph{Definition V: A quantity $\xi$ is called algebraically integral over $\Gdom_{n\rho}$---or relatively algebraically integral---if it satisfies some equation whose leading coefficient is the identity and whose other coefficients are polynomials in $\Gdom_{n\rho}$.}

Indeed, suppose the relatively algebraically integral quantity $\xi$ satisfies, say, the equation
\[
  L(z)=z^\lambda+G_1(x)z^{\lambda-1}+\cdots+G_\lambda(x)=0.
\]
$L(z)$ is divisible by the polynomial
\[
  M(z)=z^\mu+H_1(x)z^{\mu-1}+\cdots+H_\mu(x),
\]
which is irreducible over the smallest containing field $\Kfield_{n\rho}$. By the familiar extension of Gauss's theorem\srcfn{*)}{Cf. for example J. König: Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, B. G. Teubner, 1903), chap. IX, \S~2, or Weber (smaller edition), \S~20.}, it follows from this divisibility that the rational functions $H_1(x)\cdots H_\mu(x)$ are \emph{polynomials} in $\Kfield_{n\rho}$ \emph{and so belong to $\Gdom_{n\rho}$}. This gives the definition of the relatively algebraically integral quantity $\xi$ in terms of the irreducible equation. In particular, every polynomial $F(x)$ in $\Gdom_{n\rho}$ is also algebraically integral over $\Gdom_{n\rho}$, since it satisfies the equation $z-F(x)=0$.

We also note that, for an integral domain $\Jdom_{n\rho}$ of polynomials, \emph{the smallest relatively integral domain $\Gdom_{n\rho}$ containing it} is defined, just as the smallest field containing it is, by the following requirement:

$\Gdom_{n\rho}$ contains, in addition to $\Jdom_{n\rho}$, all and only those polynomials $H(x)$ that can be written as quotients of two polynomials from $\Jdom_{n\rho}$.

It follows further from this definition that from any involution form \NFolio{6}{183}and involution basis of $\Jdom_{n\rho}$ we get a corresponding form and basis for $\Gdom_{n\rho}$ by factoring out, at most, one common divisor in $\Gdom_{n\rho}$ of all the polynomials in the basis.

For $\Jdom_{n\rho}$ and $\Gdom_{n\rho}$ have the same smallest containing field $\Kfield_{n\rho}$; and every involution form of $\Jdom_{n\rho}$ comes from an involution form of $\Kfield_{n\rho}$ by multiplication by a polynomial in $\Jdom_{n\rho}$; its coefficients therefore lie in $\Gdom_{n\rho}$, but they may have a common divisor in $\Gdom_{n\rho}$.\srcfn{*)}{For example, for the integral domain $\Jdom_{22}$ consisting of all polynomial expressions in $x_1^2$ and $x_1x_2$, we get the involution form:
\[
\Psi(z,u)=x_1^2\cdot z^2-x_1^4u_1^2-2x_1^3x_2u_1u_2-x_1^2x_2^2u_2^2.
\]
Since $x_1^2$ belongs to $\Jdom_{22}$, hence all the more to the smallest relatively integral domain $\Gdom_{22}$ containing it, and is therefore a common divisor in $\Gdom_{22}$, we get the following involution form of $\Gdom_{22}$:
\[
\Psi(z,u)=z^2-x_1^2u_1^2-2x_1x_2u_1u_2-x_2^2u_2^2.
\]}

Finally, note that the \emph{image domain} of a relatively integral domain $\Gdom_{n\rho}$, which by \S~7 is again an integral domain $\Jdom^*_{\rho\rho}$ of polynomials, \emph{need not be relatively integral}. For if $F(x)$ and $G(x)$ are two polynomials in $\Gdom_{n\rho}$ whose quotient is not a polynomial and so does not belong to $\Gdom_{n\rho}$, the quotient $F^*(x):G^*(x)$ does not belong to $\Jdom^*_{\rho\rho}$ either. But this quotient, which arises by specializing some of the indeterminates, may very well be a polynomial, in which case condition 4a) fails for $\Jdom^*_{\rho\rho}$.\srcfn{**)}{For example, let $\Gdom_{32}$ consist of all polynomials that are rational combinations of $F=x_1^2x_2$, $G=x_1^2(1+x_3)$. The admissible specialization $x_3=0$ gives $F^*:G^*=x_2$, whereas $F:G$ is not a polynomial. So $\Jdom^*_{22}$ is not relatively integral.}

\section*{\S~10. Relatively integral domains of the first kind and their integrity basis.}

The concept of the ``relatively algebraically integral'' introduced in \S~9 (Definition V) lets us specify a class of relatively integral domains that are finitely generated integral domains, and so answer a question raised by D. Hilbert (Math. Probleme, Probl. 14) in the affirmative, at least for this class. We give the

\emph{Definition VI: A finite collection of polynomials from $\Ssys_{n\rho}$ is called an integrity basis if every polynomial in $\Ssys_{n\rho}$ can be written as a polynomial expression in these finitely many polynomials, with coefficients in $\Omega$. An integral domain of polynomials that has an integrity basis is called a finitely generated integral domain.}

We call the relatively integral domains in the class under consideration, for which the involution basis will turn out to be an integrity basis, relatively integral domains of the first kind, as defined below.

\emph{Definition VII: A relatively integral domain $\Gdom_{n\rho}$ is said to be of the first kind if it has a relatively integral domain $\Gdom^*_{\rho\rho}$ as an image domain such that every polynomial in $x_1\cdots x_\rho$ (with coefficients in $\Omega$) is algebraically integral over $\Gdom^*_{\rho\rho}$.}

For by \NFolio{6}{184}this definition the indeterminates $x_1\cdots x_\rho$ and hence the linear form $u(x)=u_1x_1+\cdots+u_\rho x_\rho$ are algebraically integral over $\Gdom^*_{\rho\rho}$. So the irreducible polynomial with the zero $z=u(x)$---the involution form of the smallest containing field $\Kfield^*_{\rho\rho}$---has the identity as its leading coefficient and polynomials in $\Gdom^*_{\rho\rho}$ as its other coefficients. It is therefore also an involution form of $\Gdom^*_{\rho\rho}$, and there can be no other involution form in $\Gdom^*_{\rho\rho}$. By the transfer principle, $\Gdom_{n\rho}$ therefore also has an involution form with the identity as its leading coefficient; and since by Theorem VI only this leading coefficient enters the denominator when any polynomial in $\Gdom_{n\rho}$ is expressed rationally in terms of the corresponding involution basis, the involution basis becomes an integrity basis; that is,

\emph{Theorem VII. Every relatively integral domain of the first kind is a finitely generated integral domain; its integrity basis is the involution basis obtained from the image domain that characterizes it. In particular, for relatively integral domains of the first kind $\Gdom_{\rho\rho}$, the integrity basis is given by the uniquely defined involution basis of $\Gdom_{\rho\rho}$.}

We give one more criterion for relatively integral domains of the first kind. Let $\Gdom_{n\rho}$ be of the first kind, and let an integrity basis of $\Gdom_{n\rho}$ be given by
\begin{equation}
  F_1(x),F_2(x),\ldots,F_k(x).
\tag{1}
\end{equation}
Then by a lemma of Hilbert's\srcfn{*)}{D. Hilbert: Über die vollen Invariantensysteme, Math. Ann. 42 (1893), \S~1. (The lemma, stated there only for \emph{homogeneous} polynomials, holds for \emph{inhomogeneous} ones as well.)} there are $\rho$ algebraically independent polynomials in $\Gdom_{n\rho}$:
\begin{equation}
  G_1(x),G_2(x),\ldots,G_\rho(x),
\tag{2}
\end{equation}
such that the polynomials (1), and hence every polynomial in $\Gdom_{n\rho}$, are algebraically integral over the polynomials (2). The same holds for every polynomial in the image domain $\Gdom^*_{\rho\rho}$ over the corresponding polynomials:
\begin{equation}
  G_1^*(x),G_2^*(x),\ldots,G_\rho^*(x).
\tag{3}
\end{equation}

By Definition VII, then, every polynomial in $x_1\rcdots x_\rho$ is also algebraically integral over the polynomials (3).

Conversely, suppose an image domain $\Jdom^*_{\rho\rho}$ of an arbitrary relatively integral \NFolio{6}{185}domain $\Gdom_{n\rho}$ contains $\rho$ polynomials (3) over which every polynomial in $x_1\rcdots x_\rho$ is algebraically integral. We show that $\Jdom^*_{\rho\rho}$ must then be a relatively integral domain $\Gdom^*_{\rho\rho}$, and further that $\Gdom^*_{\rho\rho}$ and hence $\Gdom_{n\rho}$ are of the first kind.

Indeed, let $F^*(x)$ be a polynomial in the smallest field $\Kfield^*_{\rho\rho}$ containing $\Jdom^*_{\rho\rho}$, so that by hypothesis it is algebraically integral over the polynomials (3). Since the corresponding function in $\Kfield_{n\rho}$ is then algebraically integral over $\rho$ polynomials in $\Gdom_{n\rho}$, it is a polynomial $F(x)$ and thus belongs to $\Gdom_{n\rho}$; therefore $F^*(x)$ belongs to $\Jdom^*_{\rho\rho}$. The image domain $\Jdom^*_{\rho\rho}$ thus contains \emph{all} the polynomials in $\Kfield^*_{\rho\rho}$ and is a relatively integral domain $\Gdom^*_{\rho\rho}$. But by Definitions V and VII it follows immediately from the hypothesis that $\Gdom^*_{\rho\rho}$, and hence $\Gdom_{n\rho}$, is of the first kind; that is,

\emph{The relatively integral domains of the first kind $\Gdom_{n\rho}$ are characterized by the fact that in some image domain $\Jdom^*_{\rho\rho}$ there are $\rho$ polynomials over which every polynomial in $x_1\rcdots x_\rho$ is algebraically integral. This hypothesis implies that the image domain is relatively integral.}\srcfn{*)}{For example, in the domain $\Gdom_{32}$ mentioned in the final note to \S~9, the admissible specialization $x_1=1$ gives the two polynomials $F^*=x_2$, $G^*=1+x_3$, over which every polynomial in $x_2,x_3$ is algebraically integral. Thus $\Gdom_{32}$ is of the first kind, with $F(x)$ and $G(x)$ as its integrity basis.}

\section*{\S~11. Lemma on algebraic integral dependence.}

We now give a criterion for every polynomial in $x_1\rcdots x_\rho$ to be integral over $\rho$ polynomials in $x_1\rcdots x_\rho$:
\begin{equation}
  G_1^*(x),\ldots,G_\rho^*(x).
\tag{1}
\end{equation}

If the polynomials (1) are \emph{homogeneous} forms, then at every particular system of values that makes (1) vanish, all forms algebraically integral over them vanish as well; in particular, so do $x_1\rcdots x_\rho$.

Thus the forms (1) can vanish at no system of values other than
\[
  x_1=0,
  \ldots,
  x_\rho=0;
\]
their \emph{resultant} must be \emph{nonzero}.

Conversely, \NFolio{6}{186}this condition is also sufficient and can be extended to inhomogeneous polynomials by the following

\emph{Lemma: For every polynomial in $x_1\rcdots x_\rho$ to be integral over $\rho$ polynomials in $x_1\rcdots x_\rho$,
\[
  \tag{1} G_1^*(x),\ldots,G_\rho^*(x),
\]
it is sufficient that the resultant, taken with respect to $x_1\rcdots x_\rho$, of the terms of highest degree}
\[
  H_1^*(x),\ldots,H_\rho^*(x)
\]
\emph{of the polynomials (1) not vanish:}
\begin{equation}
  R_0=\left[
  \begin{array}{ccc}
    H_1^*&\cdots&H_\rho^*\\
    x_1&\cdots&x_\rho
  \end{array}
  \right]\ne0.
\tag{2}
\end{equation}
\emph{For homogeneous forms (1), condition (2) is necessary.}\srcfn{*)}{For the theory of resultants cf. F. Mertens, Zur Theorie der Elimination (I. u. II. Teil), Sitzungsber. d. k. Ak. d. Wiss. Wien, Math.-naturw. Kl. Abt. IIa, vol. 108 (1899). (Reproduced in part in J. König, Theorie d. algebr. Größen, chap. VI.)}

For the proof we form the polynomials
\begin{equation}
\begin{gathered}
  \bar G_1^*(x)=G_1^*(x)-\lambda_1,
  \ldots,
  \bar G_\rho^*(x)=G_\rho^*(x)-\lambda_\rho,\\
  \bar\Phi^*(x)=\Phi^*(x)-\mu,
\end{gathered}
\tag{3}
\end{equation}
where $\lambda_1\rcdots\lambda_\rho,\mu$ are indeterminates and $\Phi^*(x)$ is an arbitrary polynomial in $x_1\rcdots x_\rho$. Let the resultant of the polynomials (3) with respect to $x_1\rcdots x_\rho,1$\srcfn{**)}{That is, the homogeneous resultant with respect to $x_1\rcdots x_\rho x_0$, when we homogenize the polynomials (3) by means of a further indeterminate $x_0$ so as to preserve their degree in the $x$ variables.} be given by
\begin{equation}
  R(\lambda,\mu)=\left[
  \begin{array}{cccc}
   \bar G_1^*&\cdots&\bar G_\rho^*&\bar\Phi^*\\
   x_1&\cdots&x_\rho&1
  \end{array}
  \right];
\tag{4}
\end{equation}
it is a polynomial in $\lambda_1\rcdots\lambda_\rho,\mu$. Now by F. Mertens we can give the leading coefficient in the expansion of (4) in powers of $\mu$ explicitly\srcfn{***)}{Loc. cit., \S~3 (proof of Theorem I) and explicitly in \S~6 (finding all the terms of the resultant $R$ that contain a given power product $a_{\lambda\lambda}^{p_\lambda}a_{\mu\mu}^{p_\mu}\cdots a_{\sigma\sigma}^{p_\sigma}$ as a factor). In our case we take $p_\lambda=0$, $p_\mu=0,\ldots,p_\sigma=\tau$, $a_{\sigma\sigma}=(-\mu)$. Reproduced in König, chap. VI, \S~9.}; we get
\begin{equation}
  (-1)^\tau R(\lambda,\mu)
  =R_0^\sigma\mu^\tau+A_1(\lambda)\mu^{\tau-1}+\cdots+A_\tau(\lambda),
\tag{5}
\end{equation}
where $A_1(\lambda)\rcdots A_\tau(\lambda)$ are polynomials in $\lambda_1\rcdots\lambda_\rho$ and the coefficients of the polynomials (3), with integer coefficients. This expansion shows first of all that under assumption (2), $R_0\ne0$, $R(\lambda,\mu)$ cannot vanish identically either. Further, the identity in $x_1\rcdots x_\rho,\lambda_1\rcdots\lambda_\rho\mu$,
\[
  R(\lambda,
\mu)\equiv 0\pmod{\bar G_1^*(x),\ldots,
\bar G_\rho^*(x),\bar\Phi^*(x)},
\]
becomes, under the substitution
\[
  \lambda_i=G_i^*(x),\qquad \mu=\Phi^*(x),
\]

\begin{equation}
\begin{aligned}
  R(G_i^*(x),\Phi^*(x))
  &=R_0^\sigma\cdot\Phi^{*\tau}(x)
    +A_1(G_i^*(x))\Phi^{*\tau-1}(x)+\cdots \\
  &\qquad +A_\tau(G_i^*(x))\Sic{48}=0.
\end{aligned}
\tag{6}
\end{equation}
This proves the lemma, since by assumption $R_0$ is a number in $\Omega$.

\section*{\S~12. The integrity basis of regular systems $\Ssys_{n\rho}$ consisting of polynomials.}

The lemma \NFolio{6}{187}of \S~11, together with the end of \S~10, gives this at once:

\emph{If an image domain $\Jdom^*_{\rho\rho}$ of $\Gdom_{n\rho}$ contains $\rho$ polynomials such that the homogeneous resultant of their highest-degree terms does not vanish identically---$R_0\ne0$---then $\Gdom_{n\rho}$ is of the first kind and hence is a finitely generated integral domain, with the involution basis as its integrity basis.}

By the lemma, the condition $R_0\ne0$ now allows a second proof of the existence of an integrity basis, given in essence by D. Hilbert\srcfn{*)}{Über die vollen Invariantensysteme, \S~2. Hilbert, \emph{assuming the existence} of the integrity basis of the field of invariants \emph{established elsewhere}, is concerned only with \emph{interpreting} this basis in terms of Kronecker's fundamental system of the algebraically integral quantities of a field.}. It does \emph{not} identify the involution basis as such, but it applies equally to all systems $\Ssys_{n\rho}$ with the stated property.

Indeed, let the $\rho$ polynomials in $\Ssys^*_{\rho\rho}$ for which $R_0\ne0$ and which are therefore algebraically independent be given by
\begin{equation}
  G_1^*(x),\ldots,G_\rho^*(x).
\tag{1}
\end{equation}
By the lemma, every polynomial in $x_1\rcdots x_\rho$, and so in particular every polynomial in the smallest field $\Kfield^*_{\rho\rho}$ containing $\Ssys^*_{\rho\rho}$, is \emph{algebraically integral} over the polynomials (1). If the corresponding polynomials in $\Ssys_{n\rho}$ are
\begin{equation}
  G_1(x),\ldots,G_\rho(x),
\tag{2}
\end{equation}
then by the transfer principle every polynomial in the smallest field $\Kfield_{n\rho}$ containing $\Ssys_{n\rho}$, hence in particular every polynomial in $\Ssys_{n\rho}$, is \emph{algebraically integral} over the polynomials (2). Conversely, every function in $\Kfield_{n\rho}$ that is algebraically integral over the polynomials (2) is a polynomial. Thus if we regard (as in \S~4) $\Kfield_{n\rho}$ as an algebraic field over $\Omega(G_1\rcdots G_\rho)$, the set of all polynomials in $\Kfield_{n\rho}$---the relatively integral domain $\Gdom_{n\rho}$---is identical with the algebraically integral \NFolio{6}{188}quantities of this field. Let $G(x)$ be a polynomial in $\Kfield_{n\rho}$ that completes (2) to a rational basis, and let $D(x)$ be the discriminant of the irreducible equation of degree $k$ that $G(x)$ satisfies over $\Omega(G_1\rcdots G_\rho)$. Then every polynomial in $\Kfield_{n\rho}$, in particular every polynomial $F(x)$ in $\Ssys_{n\rho}$, as an algebraically integral quantity, admits the representation:
\begin{equation}
  F(x)=\frac{\Gamma_1(G_i)G(x)^{k-1}+\Gamma_2(G_i)G(x)^{k-2}+\cdots+\Gamma_k(G_i)}{D(x)}.
\tag{3}
\end{equation}

Now let $F(x)$ range over all the polynomials in $\Ssys_{n\rho}$; applying Hilbert's Theorem I on the module basis (Math. Ann. 36) to the system formed from the corresponding functions $v_1\Gamma_1(G_i)+v_2\Gamma_2(G_i)+\cdots+v_k\Gamma_k(G_i)$ shows that there are finitely many polynomials in $\Ssys_{n\rho}$,
\begin{equation}
  F_1(x),F_2(x),\ldots,F_\lambda(x),
\tag{4}
\end{equation}
such that every polynomial in $\Ssys_{n\rho}$ can be written in the form
\begin{equation}
  F(x)=A_1(G_i)F_1(x)+A_2(G_i)F_2(x)+\cdots+A_\lambda(G_i)F_\lambda(x),
\tag{5}
\end{equation}
where $A_1\rcdots A_\lambda$ are polynomials in the $G_i(x)$. Thus the polynomials (2) and (4) form an integrity basis of $\Ssys_{n\rho}$; that is,

\emph{Theorem VIII: If some image system $\Ssys^*_{\rho\rho}$ of the system $\Ssys_{n\rho}$ of polynomials contains $\rho$ polynomials such that the resultant of their highest-degree terms does not vanish identically---$R_0\ne0$---then $\Ssys_{n\rho}$ has an integrity basis.}

This theorem can be generalized a little further. It is enough for the $\rho$ polynomials (1) for which $R_0\ne0$ to belong to the smallest integral domain $\Jdom^*_{\rho\rho}$ containing $\Ssys^*_{\rho\rho}$. In fact, the reasoning that leads to Theorem VIII shows that (5) still holds. Now by definition each polynomial $L(x)$ in the smallest containing integral domain $\Jdom_{n\rho}$ can be expressed as a polynomial in finitely many polynomials from $\Ssys_{n\rho}$---which vary with $L(x)$---and so there are $\sigma$ polynomials in $\Ssys_{n\rho}$,
\begin{equation}
  K_1(x),K_2(x),\ldots,K_\sigma(x),
\tag{6}
\end{equation}
such that the polynomials $G_i(x)$ are polynomial expressions in (6). Thus (6) and (4) give an integrity basis. We introduce:

\emph{Definition VIII: A system $\Ssys_{n\rho}$ of polynomials is called regular if in some image domain $\Jdom^*_{\rho\rho}$ of the smallest integral domain containing it there are $\rho$ polynomials such that the resultant of their highest-degree terms does not vanish identically---$R_0\ne0$---}

We therefore have:

\emph{Theorem IX: Every regular system $\Ssys_{n\rho}$ of polynomials has an integrity basis.}\srcfn{*)}{Hilbert gave an example showing that there are nonregular systems without an integrity basis (Gött. Nachr. 1891, p. 233). The following is a little simpler still:
\[
  \Ssys_{22}=x_1,
  x_1x_2,
  x_1x_2^2,
  \ldots,
  x_1x_2^\nu,
  \ldots\quad\text{in inf.}
\]
The existence of an integrity basis would be equivalent here to the existence of a positive integer $\nu$ for which the identities
\[
  x_1x_2^{\nu+\sigma}=\sum c\cdot x_1^{i_0}(x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\Sic{50}\cdots(x_1x_2^\nu)^{i_\nu}
  \quad(\sigma=1,2,\ldots)
\]
hold. But comparing degrees in $x_1,x_2$ gives, already for $\sigma=1$, the two equations for the exponents:
\[
  1=i_0+i_1+i_2+\cdots+i_\nu,
  \qquad
  \nu+1=i_1+2i_2+\cdots+\nu\cdot i_\nu.
\]
These clearly have no solution in nonnegative integers. Thus $\Ssys_{22}$ has no integrity basis.}

We give also, as in \S~5 for the involution, a geometric \NFolio{6}{189}interpretation of regular systems. For this we consider, as there in (7), the system of equations
\begin{equation}
  L^*(x)-L^*(\xi)=0,
\tag{7}
\end{equation}
with $L^*(x)$ ranging over all polynomials in $\Jdom^*_{\rho\rho}$. Let (7), homogenized using $x_0,\xi_0$, become the system of equations between homogeneous forms
\begin{equation}
  \xi_0^m\cdot M^*(x)-x_0^m\cdot M^*(\xi)=0,
\tag{8}
\end{equation}
where, if $H^*(x)$ denotes the highest-degree terms of $L^*(x)$, we have the relation
\begin{equation}
  H^*(x)\equiv M^*(x)\pmod{x_0}.
\tag{9}
\end{equation}

By \emph{fundamental points} of $\Jdom^*_{\rho\rho}$ we mean (cf. \S~5, note) the solutions of (8) that are independent of $x$---and thus different from the rows conjugate to $x$. So the fundamental points are the systems of values different from $\xi_1=0,\ldots,\xi_\rho=0$ for which both equations hold:
\[
  \xi_0^m=0,
  \qquad M^*(\xi)=0,
\]
or, by (9):
\[
  \xi_0=0,
  \qquad H^*(\xi)=0.
\]

Now if there are $\rho$ forms $H^*(\xi)$ for which $R_0\ne0$, so that they have no common solution, $\Jdom^*_{\rho\rho}$ cannot have a fundamental point. If in particular $\Ssys^*_{\rho\rho}$ consists of \emph{homogeneous} forms, then when $R_0\ne0$ the system $\Ssys^*_{\rho\rho}$ cannot have a fundamental point either, since it would also be a fundamental point of $\Jdom^*_{\rho\rho}$. But the converse holds too. For this we consider the system $\Jdom(H^*)$ formed from \NFolio{6}{190}all the forms $H^*(x)$, which is again an integral domain.

It follows, then, from Hilbert's Theorem I on the module basis and Hilbert's lemma (cf. \S~10, reference) that there are $\rho$ forms in $\Jdom(H^*)$ whose vanishing forces all forms in $\Jdom(H^*)$ to vanish. Now if $\Jdom^*_{\rho\rho}$ has no fundamental point, these $\rho$ forms cannot vanish simultaneously; thus for their resultant we have $R_0\ne0$.

Thus:

\emph{Regular systems $\Ssys_{n\rho}$ of polynomials are characterized by the fact that some image domain $\Jdom^*_{\rho\rho}$ of the smallest integral domain containing them has no fundamental point. For regular systems $\Ssys^*_{\rho\rho}$ of homogeneous forms, the system itself is already free of fundamental points.}\srcfn{*)}{The nonregular system $\Ssys_{22}$ given in the preceding note has the fundamental point:
\[
  \xi_1:\xi_2:\xi_0=0:1:0.
\]}

\section*{\S~13. Examples of relatively integral domains of the first kind and of regular systems.}

1. As a first example of a relatively integral domain of the first kind $\Gdom_{nn}$, we consider the \emph{set of all polynomials in $x_1\rcdots x_n$ that admit a given permutation group $G$}---that is, the set of all polynomials in a Lagrangian genus domain. Since by the identity
\begin{equation}
  x_k^n-\sigma_1(x)x_k^{n-1}+\sigma_2(x)x_k^{n-2}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n)
\tag{1}
\end{equation}
the $x_1\rcdots x_n$ are algebraically integral over the elementary symmetric functions belonging to $\Gdom_{nn}$, and hence by Definition V are algebraically integral over $\Gdom_{nn}$, $\Gdom_{nn}$ is of the \emph{first kind}. Moreover, as a domain of the first kind, $\Gdom_{nn}$ forms a regular system (by the end of \S~10), since its elements are homogeneous forms and $n=\rho$. Indeed, by (1) the resultant $R_0$ of the elementary symmetric functions cannot vanish identically; the rules of resultant theory give $R_0$ as $\pm1$. The \emph{involution form} of $\Gdom_{nn}$ is uniquely determined---since $\Gdom_{nn}\Sic{51}$ is of the first kind and $n=\rho$---as the \emph{involution form of the associated Lagrangian genus domain}. Since the quantities conjugate to $x_1\rcdots x_n$ over this domain arise from the permutations of the group $G$, this involution form is given by
\begin{equation}
\begin{aligned}
  \Psi(z,u)&=\prod_G
  (z-u_1x_{i_1}-u_2x_{i_2}-\cdots-u_nx_{i_n})\\
  &=z^i+\sum{}'G_{\alpha\alpha_1\ldots\alpha_n}(x)
  z^\alpha u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\tag{2}
\end{equation}
the product extending over \NFolio{6}{191}all the permutations of $G$. Expression (2) is the ``Galois form of the group $G$'', and thus we have:

\emph{All polynomials in $x_1\rcdots x_n$ that admit a permutation group $G$ are polynomial expressions in the coefficients $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ of the Galois form of the group.}

2. As an example of \emph{regular systems}, consider \emph{systems $\Ssys_{n1}$ of polynomials}, that is, systems that contain only one algebraically independent polynomial.

Indeed, let $\Ssys^*_{11}$ be an image system of $\Ssys_{n1}$ and let
\[
  F^*(x)=a_0x^k+a_1x^{k-1}+\cdots+a_k\qquad(a_0\ne0)
\]
be a polynomial in $\Ssys^*_{11}$. Then
\begin{equation}
  R_0=a_0\ne0.\srcfnmark{*)}
\tag{3}
\end{equation}
\srcfntext{*)}{Mertens, loc. cit., \S~5.} So $\Ssys_{n1}$ is regular by Definition VIII, and we have:

\emph{Every system $\Ssys_{n1}$ of polynomials, in particular every system of infinitely many polynomials in one indeterminate, has an integrity basis.}\srcfn{**)}{The simplest possible nonregular systems \emph{without} an integrity basis are therefore systems $\Ssys_{22}$. Hilbert's example and the example given in the note to \S~12 show that such systems actually exist.}

3. We now specialize the systems $\Ssys_{n1}$ to \emph{relatively integral domains} $\Gdom_{n1}$, which, being regular systems, are \emph{relatively integral domains of the first kind} by \S~12. Their integrity basis is therefore given by an involution basis that is also an involution basis of the smallest containing field $\Kfield_{n1}$. Now by \S~6 any function of the involution basis of $\Kfield_{n1}$ is also a minimal basis---we called it the Lüroth function of the field---and every function of the involution basis is related to this Lüroth function by a linear fractional transformation. In our case the Lüroth function is a polynomial, since it belongs to $\Gdom_{n1}$; thus every other polynomial of the involution basis is related to this Lüroth function $L(x)$ by a \emph{linear fractional} transformation and, by (3), is \emph{algebraically integral} over it. It is therefore a \emph{linear polynomial} in the Lüroth function, which thus serves as an integrity basis. On also setting $(u_1=1)$, the involution form of $\Gdom^*_{11}$ becomes:
\[
  \Psi^*(z)=L^*(z)-L^*(x),
\]
which again shows that $L(x)$ is an integrity basis. Thus:

\emph{The relatively integral domains $\Gdom_{n1}$ are of the first kind; their integrity basis consists of a single polynomial, the Lüroth function of the smallest containing field.}

4. As a particular example of a relatively integral domain $\Gdom_{n1}$, we mention the polynomial projective invariants of a quadratic form in $s$ variables. In agreement with what precedes, \NFolio{6}{192}they can, as is well known, be expressed as polynomials in the determinant $|a_{ik}|$ of the form; and this determinant is also the Lüroth function of the corresponding field of invariants.

\section*{\S~14. Systems of polynomials with integer coefficients.}

We now sharpen these basis theorems by taking account of \emph{integer coefficients}.

For what follows, then, take the coefficient domain $\Omega$ to be a (finite) algebraic number field; and let $[\Omega]$ denote the set of all \emph{algebraic integers} in $\Omega$, which we will call \emph{integers} for short. By an \emph{integer polynomial} we mean a polynomial with coefficients in $[\Omega]$; from now on $F(x),G(x),\ldots$ will denote only integer polynomials.

As in \S~7, we consider the various systems of integer polynomials:

An arbitrary system of integer polynomials will be called an \emph{integer system} $\Ssys_{n\rho}$.

An \emph{integer linear family} $\Lsys_{n\rho}$ is an integer system that, whenever it contains $F_1(x)$ and $F_2(x)$, also contains $c_1F_1(x)+c_2F_2(x)$, where $c_1,c_2$ are arbitrary integers in $[\Omega]$.

An \emph{integer integral domain} $\Jdom_{n\rho}$ is an integer linear family that, whenever it contains $F(x)$ and $G(x)$, also contains $F(x)\cdot G(x)$.

An \emph{integer relatively integral domain} $\Gdom_{n\rho}$ is an integral domain that, along with $F(x)$ and $G(x)$---where $G(x)\ne0$---contains the quotient $F(x):G(x)$ whenever, and only when, this quotient is an integer polynomial.

Just as in \S~7, the \emph{smallest integer integral domain $\Jdom_{n\rho}$ containing} an integer system $\Ssys_{n\rho}$ consists of all polynomials $H(x)$ that are polynomial expressions, with integer coefficients, in \emph{finitely many} polynomials from $\Ssys_{n\rho}$;

the \emph{smallest integer relatively integral domain $\Gdom_{n\rho}$ containing it} consists of all integer polynomials $H(x)$ that are rational combinations of finitely many polynomials from $\Ssys_{n\rho}$.

We turn now to carrying over the basis theorems. For rational bases, note that the concepts of field, smallest containing field, and rational basis, which rest solely on what is ``rational'', do not change. Moreover, the image system $\Ssys^*_{\rho\rho}$ of an integer \NFolio{6}{193}system $\Ssys_{n\rho}$ can again be chosen to be an integer system in any number of ways. Since the reasoning that gives the bound on the number of polynomials still applies to an integer linear family, we have:

\emph{Theorem V$'$. Every integer system $\Ssys_{n\rho}$ has a rational basis; for an integer linear family $\Lsys_{n\rho}$ the rational basis can be chosen to contain at most $\rho+1$ polynomials.}

We now look for the analogue of the involution basis of integral domains of polynomials (\S~8). For this we must extend the theorem on \emph{symmetric functions of rows of quantities} to \emph{integer coefficients}, by means of the following

\emph{Lemma. The symmetric polynomials with integer coefficients in $n$ rows of quantities $(yz\cdots t)$:}
\begin{equation}
\begin{array}{cccc}
  y_1&z_1&\cdots&t_1\\
  y_2&z_2&\cdots&t_2\\
  \vdots&\vdots&&\vdots\\
  y_n&z_n&\cdots&t_n
\end{array}
\tag{1}
\end{equation}
\emph{are polynomials with integer coefficients in finitely many of these functions, namely the elementary symmetric functions}
\begin{equation}
\begin{gathered}
  \sigma_1(y),\sigma_2(y),\ldots,\sigma_n(y);\quad
  \sigma_1(z),\sigma_2(z),\ldots,\sigma_n(z);\quad\ldots;\\
  \sigma_1(t),\ldots,\sigma_n(t)
\end{gathered}
\tag{2}
\end{equation}
\emph{and the functions}
\begin{equation}
  \chi_1(y,z,\ldots,t),\ldots,\chi_k(y,z,\ldots,t),
\tag{3}
\end{equation}
\emph{which are algebraically integral, with integer coefficients, over the functions (2).}

Indeed, the $n$ quantities $y_1\cdots y_n$ are algebraically integral, with integer coefficients, over $\sigma_1(y)\cdots \sigma_n(y)$; similarly for $z_1\cdots z_n$ over $\sigma_1(z)\cdots \sigma_n(z)$, and so on. Thus the field of symmetric functions of the rows of quantities (1) is an algebraic field over the field determined by the functions (2), in such a way that the quantities of this field that are algebraically integral with integer coefficients are exactly the symmetric polynomials with integer coefficients in the rows of quantities (1). So if we take (3) to be a Kronecker fundamental system, the lemma is proved.

Now let $\Jdom_{n\rho}$ be an integer integral domain, $\Jdom^*_{\rho\rho}$ an integer image domain, and
\[
  \Psi^*(z,u)=G^*(x)\cdot z^i+
  \sum{}'G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x)\cdot
  z^\alpha u_1^{\alpha_1}\cdots u_\rho^{\alpha_\rho}
\]
an involution form of $\Jdom^*_{\rho\rho}$; here $G^*(x)$ may also be of degree zero, that is, a number in $[\Omega]$. The elementary symmetric functions corresponding to the functions (2) are then given by \NFolio{6}{194}certain of the quotients:
\begin{equation}
  G^*_{\alpha\alpha_1\ldots\alpha_\rho}(x):G^*(x).
\tag{4}
\end{equation}
Since by the lemma the functions (3) are algebraically integral, with integer coefficients, over (2), the functions in $\Kfield^*_{\rho\rho}$ corresponding to (3) are given---by the extension of Gauss's theorem to polynomials with algebraic integers as coefficients---by
\begin{equation}
  K_\lambda^*(x):(G^*(x))^\sigma,
\tag{5}
\end{equation}
where the $K_\lambda^*(x)$ are \emph{integer polynomials} in $\Kfield^*_{\rho\rho}$. The $K_\lambda^*(x)$ therefore belong to the domain when we are dealing with relatively integral domains; in general they are quotients of polynomials in $\Jdom^*_{\rho\rho}$.

Now if $F^*(x)$ is any polynomial in $\Jdom^*_{\rho\rho}$ with integer coefficients, we have
\[
  F^*(x)=\frac1i\Bigl(F^*(x)+F^*(x^{(1)})+\cdots+F^*(x^{(i-1)})\Bigr),
\]
so $i\cdot F^*(x)$ is a symmetric polynomial with integer coefficients in the rows of quantities $x,x^{(1)},\ldots,x^{(i-1)}$.

The lemma and the transfer principle thus give:

\emph{Theorem VI$'$: For integer integral domains $\Jdom_{n\rho}$, every involution form determines a distinguished rational basis such that every polynomial $F(x)$ in $\Jdom_{n\rho}$ admits a representation:}
\[
  F(x)=\frac{\Gamma(H(x),H_1(x),\ldots,H_\sigma(x))}{i\cdot H(x)^k},
\]
\emph{where $\Gamma$ is a polynomial with integer coefficients. For integer relatively integral domains $\Gdom_{n\rho}$ with an integer relatively integral domain $\Gdom^*_{\rho\rho}$ as image domain, the denominator $H(x)$ is given by the leading coefficient of the associated involution form.}

\section*{\S~15. Relatively integral domains of the first kind and regular systems with integer coefficients.}

For integer systems the \emph{integer integrity basis} takes the place of the integrity basis; that is, \emph{a finite collection of integer polynomials from the system such that every integer polynomial in the system can be expressed as a polynomial, with integer coefficients, in those finitely many polynomials}.

The theorems on the integer integrity basis run essentially parallel to the earlier ones, and only the proofs need slight changes.

To begin with, Definition V (\S~9) carries over directly.

\leavevmode \emph{\NFolio{6}{195}Definition V$'$: A quantity $\xi$ is said to be algebraically integral, with integer coefficients, over the integer relatively integral domain $\Gdom_{n\rho}$ if it satisfies some equation whose leading coefficient is a unit in $[\Omega]$ and whose other coefficients are polynomials in $\Gdom_{n\rho}$.}

For the extension of Gauss's theorem to polynomials with algebraic integers as coefficients shows, as in \S~9, that we can pass from this definition to one in terms of the irreducible equation.

From Definition V$'$ we can now carry over Definition VII.

\emph{Definition VII$'$: An integer relatively integral domain $\Gdom_{n\rho}$ is said to be of the first kind if it has a relatively integral domain $\Gdom^*_{\rho\rho}$ as an image domain such that every integer polynomial in $x_1\rcdots x_\rho$ is algebraically integral, with integer coefficients, over $\Gdom^*_{\rho\rho}$.}

To prove finiteness for these domains of the first kind, first note that, as in \S~10, the definition implies that the leading coefficient of the involution form is a unit in $[\Omega]$.

By Theorem VI$'$ (\S~14), then, every polynomial $F(x)$ in $\Gdom_{n\rho}$ can be written as:
\[
  F(x)=\frac{\Gamma(H_1(x),\ldots,H_\sigma(x))}{i}.
\]
Now apply Hilbert's Theorem II on the integer module basis (Math. Ann. 36)---stated for \emph{rational} integer coefficients---in its extension to polynomials with algebraic integers as coefficients\srcfn{*)}{Let $w_1\rcdots w_k$ denote a fundamental system of the algebraic integers in $\Omega$, and set
\[
  \Gamma(H_1,
\ldots,H_\sigma)=\Gamma_1(H)w_1+\cdots+\Gamma_k(H)w_k.
\]
Then $\Gamma_1(H)\rcdots \Gamma_k(H)$ have \emph{rational} integer coefficients. Applying Theorem II to the system formed from the forms $v_1\Gamma_1(H)+\cdots+v_k\Gamma_k(H)$ shows at once that the extension holds.} to the system formed from the integer polynomials $\Gamma(H_1\rcdots H_\sigma)$. This shows that an integer integrity basis exists; that is,

\emph{Theorem VII$'$: Every integer relatively integral domain of the first kind has an integer integrity basis.}

We carry over the definition of regular systems next:

\emph{Definition VIII$'$: An integer system $\Ssys_{n\rho}$ is called integer-regular if in some image domain $\Jdom^*_{\rho\rho}$ of the smallest integer integral domain containing it there are $\rho$ polynomials such that the resultant of their highest-degree terms is a unit in $[\Omega]$---$R_0=\eps$.}

To carry over the proof that an integrity basis exists, we note that the lemma in \S~11 can be put in the following \NFolio{6}{196}sharper form---which follows from equations (5) and (6) of \S~11 and from the fact that $A_1(\lambda)\rcdots A_\tau(\lambda)$ are polynomials with \emph{integer coefficients} in $\lambda_1\rcdots\lambda_\rho$:

\emph{A sufficient condition for every integer polynomial in $x_1\rcdots x_\rho$ to be algebraically integral, with integer coefficients, over $\rho$ integer polynomials is that the resultant of the highest-degree terms of these polynomials be a unit in $[\Omega]$---$R_0=\eps$.}

Just as in \S~12, this lemma gives the representation (3), \S~12, for every polynomial $F(x)$ of an integer-regular system, where now $\Gamma_1(G_i)\rcdots\Gamma_k(G_i)$ are \emph{integer} polynomials in the $G_i$. Then, by applying Hilbert's Theorem II (Math. Ann. 36) in its extension to polynomials with algebraic integers as coefficients and using the definition of the smallest containing integer integral domain, we see that an integer integrity basis exists; that is,

\emph{Theorem IX$'$: Every integer-regular system has an integer integrity basis.}

As an \emph{example} of an \emph{integer relatively integral domain of the first kind}, take---as in Example 1 of \S~13---the set $\Gdom_{nn}$ of all integer polynomials in a Lagrangian genus domain. That $\Gdom_{nn}$ is of the first kind in the integer sense follows from the identity:
\[
  x_k^n-\sigma_1(x)x_k^{n-1}+\cdots\pm\sigma_n(x)=0
  \qquad(k=1,2,
\cdots,n);
\]
since the resultant of the elementary symmetric functions is $\pm1$, $\Gdom_{nn}$ is also a regular integer system.

By the lemma in \S~14, the set of all symmetric polynomials with integer coefficients in $n$ rows of quantities gives \emph{another example}.

Erlangen, May 1914.

\providecommand{\Hgrp}{\mathfrak{H}}
\providecommand{\GaloisRes}{\Phi}
\providecommand{\pol}[2]{\left(#1\frac{\partial}{\partial #2}\right)}
\providecommand{\Deltaop}{\Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)}
\providecommand{\Omegaop}{\Omega}

\par\setcounter{footnote}{0}
\PaperStart{7}{1916}{The finiteness theorem for the invariants of finite groups}\NFolio{7}{89}
\section*{The \protect\Example{19}finiteness theorem for the invariants of finite groups.}
\setcounter{footnote}{0}
\begin{center}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Math. Ann. 77 (1916), pp. 89--92
\end{center}

What follows is a quite elementary proof---based only on the theory of symmetric functions---of the finiteness of the invariants of \emph{finite} groups. It also \emph{actually specifies the complete system}, whereas the usual proof, based on Hilbert's theorem on the \protect\Example{67}module basis (Ann. 36), only proves existence.\srcfn{*)}{Cf. for example Weber, Lehrbuch der Algebra (2nd ed.), vol. 2, \S~57.}

Let the finite group $\Hgrp$ consist of the $h$ linear transformations (with nonzero determinant) $A_1\cdots A_h$, where $A_k$ denotes the linear transformation
\[
  x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,\cdots,
  x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu,
\]
or, for short, $(x^{(k)})=A_k(x)$. Thus the group $\Hgrp$ takes the row $(x)$ with entries $x_1\cdots x_n$ to the rows $(x^{(k)})$ with entries $x_1^{(k)}\cdots x_n^{(k)}$. Since the identity must be among $A_1\cdots A_h$, the row $(x)$ must also be among the rows $(x^{(k)})$. --- By a \protect\Example{35}polynomial (absolute) invariant of the group we mean a polynomial in $x_1\cdots x_n$ that remains identically unchanged on applying $A_1\cdots A_h$; thus for such an invariant $f(x)$ we have:
\begin{equation}
  f(x)=f(x^{(1)})=\cdots=f(x^{(h)})\Sic{52}=
  \frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
\tag{1}
\end{equation}

\medskip\noindent1. Formula (1) says that $f(x)$ is a \emph{symmetric} polynomial in the rows of quantities $(x^{(1)})\cdots(x^{(h)})$---and since each summand $f(x^{(k)})$ contains just the \emph{one} row $(x^{(k)})$, this is the simplest case, usually called the \emph{uniform} case. By the familiar theorem on symmetric functions of \emph{rows} of quantities\srcfn{*)}{Cf. the note to 2.}, $f(x)$ can therefore be \NFolio{7}{90}expressed as a polynomial in the elementary symmetric functions of these rows, that is, in the coefficients $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ of the ``Galois resolvent'':
\[
\begin{aligned}
  \Phi(z,u)
  &=\prod_{k=1}^{h}\bigl(z+u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr) \\
  &=z^h+
    \sum G_{\alpha\alpha_1\cdots\alpha_n}(x)
    z^{\alpha}u_1^{\alpha_1}\cdots u_n^{\alpha_n},
\end{aligned}
\qquad
\left(\begin{array}{c}
(\alpha+\alpha_1+
\cdots+
\alpha_n=h)\\
\alpha\ne h
\end{array}\right),
\]
where the $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ are invariants of degree $\alpha_1+\cdots+\alpha_n$ in the $x$. This proves:

\emph{The coefficients $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ of the Galois resolvent form a complete system of invariants for the group, such that every invariant can be expressed as a polynomial in these finitely many invariants.}

\medskip\noindent2. Starting from (1), we can also give the following still more elementary argument,\srcfn{**)}{This amounts to a proof of the theorem on symmetric functions of rows of quantities in the \emph{uniform} case mentioned above.} which at the same time leads to a second complete system. Let
\[
  f(x)=a+b x_1^{\mu_1}\cdots x_n^{\mu_n}
       +\cdots+c x_1^{\nu_1}\cdots x_n^{\nu_n},
\]
where $a,b,\cdots,c$ are constants; then by (1) we have:
\[
\begin{aligned}
 h\cdot f(x)
 &=h\cdot a+b\cdot\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}}
     +\cdots
     +c\cdot\sum_{k=1}^{h}x_1^{(k)^{\nu_1}}\cdots x_n^{(k)^{\nu_n}} \\
 &=h\cdot a+b\cdot J_{\mu_1\cdots\mu_n}+\cdots+c\cdot J_{\nu_1\cdots\nu_n}.
\end{aligned}
\]
Every invariant is thus a linear polynomial in the special invariants
\[
  J_{\mu_1\cdots\mu_n}
  =\sum_{k=1}^{h}x_1^{(k)^{\mu_1}}\cdots x_n^{(k)^{\mu_n}},
\]
so it is enough to prove the assertion for these special invariants. But $J_{\mu_1\cdots\mu_n}$, apart from a numerical factor, is the coefficient of $u_1^{\mu_1}\cdots u_n^{\mu_n}$ in the expression
\[
  S_\mu=\sum_{k=1}^{h}
  \bigl(u_1x_1^{(k)}+\cdots+u_nx_n^{(k)}\bigr)^{\mu},
\]
with $\mu=\mu_1+\cdots+\mu_n$; this expression is the $\mu^{\mathrm{th}}$ power sum of the $h$ linear forms
\[
  \xi_1=u_1x_1^{(1)}+\cdots+u_nx_n^{(1)},\cdots,
  \xi_h=u_1x_1^{(h)}+\cdots+u_nx_n^{(h)}.
\]
Now, as is well known, the infinitely many power sums $S_\mu$ \NFolio{7}{91}are polynomial expressions in
\[
  S_1,S_2,\cdots,S_h,
\]
whose coefficients are given by the invariants
\[
  J_{\mu_1\cdots\mu_n}\qquad(\mu_1+\cdots+\mu_n\leqq h);
\]
this gives a second complete system:

\emph{A complete system of invariants for the group is given by all the invariants $J_{\mu_1\cdots\mu_n}$ for which $\mu_1+\cdots+\mu_n\leqq h$, where $h$ denotes the \protect\Example{73}order of the group.}

The connection with part 1 comes from observing that the power sums $S_1\cdots S_h$ can be replaced by the elementary \protect\Example{98}symmetric functions of $\xi_1\cdots\xi_h$, which leads to the complete system of the $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ given there. Both results show that \emph{all invariants can be expressed as polynomials in those whose degree in the $x$ does not exceed the order $h$ of the group}.

\medskip\noindent3. What we have just proved has consequences for rational expression. As we see at once by multiplying the numerator and denominator by the conjugates of the denominator under the group, every \emph{rational} absolute invariant can be written as a quotient of two polynomial absolute invariants, not necessarily coprime. It follows that \emph{every rational absolute invariant can be expressed rationally in terms of the coefficients $G_{\alpha\alpha_1\cdots\alpha_n}(x)$ of the \protect\Example{29}Galois resolvent $\Phi(z,u)$}. This theorem is also easy to prove in several ways without going through the finiteness theorem; it is already stated in Weber II, \S~58.\srcfn{*)}{The proof given there does not hold up, however; it shows only that the function $\Psi(t)$ in formula (7) has invariants as its coefficients, not that these invariants can be expressed rationally in terms of the coefficients of $\Phi(t)$. This gap can be avoided by using a familiar differentiation procedure, instead of Lagrange's interpolation formula, to express the $x_i^{(k)}$ in terms of the $\xi_k$. It is the relation found by differentiating the identity $\Phi(-\xi_k,u)=0$ with respect to all the $u$:
\[
 \left[\frac{\partial\Phi}{\partial u_i}
      -x_i^{(k)}\cdot\frac{\partial\Phi}{\partial z}\right]_{z=-\xi_k}=0.
\]
Thus in place of formulas (7) and (8) in Weber, for every rational function $\omega(x)$ we have the following formula:
\[
 \omega(x_1^{(k)}\cdots x_n^{(k)})=
 \left.
 \omega\!\left(
   \frac{\frac{\partial\Phi}{\partial u_1}}{\frac{\partial\Phi}{\partial z}}\cdots
   \frac{\frac{\partial\Phi}{\partial u_n}}{\frac{\partial\Phi}{\partial z}}
 \right)\right|_{z=-\xi_k},
\]
which now contains only coefficients of $\Phi(z,u)$ and which, summed over all $k$, gives the desired expression for invariants $\omega(x)$.}

\medskip\noindent4. Finally, \NFolio{7}{92}let me mention that the results derived here are implicit in my paper ``Fields and systems of rational functions''\srcfn{*)}{Math. Ann. 76, p. 161 (1915).}: the complete system given in part 1 is contained in Theorems VI and VII, and a proof of rational expressibility independent of this finiteness theorem in Theorem III.\srcfn{**)}{For \emph{relative} invariants, Theorems VIII and IX contain a proof of finiteness that likewise rests on a different basis from the usual one, but is also only an existence proof; the reason is that the relative invariants do not form a field.} But both the proof and the result are considerably simpler in this special case than in the general theory. I came to apply the general investigations to the invariants of finite groups through conversations with Mr. E. Fischer, to whom I also owe the substance of the proof given in part 2---in the general case the complete system that occurs there cannot be defined rationally---and the note to part 3.

Erlangen, May 1915.

\PaperStart{8}{1916}{On the polynomial representation of the invariants of a system of arbitrarily many ground forms}\NFolio{8}{93}
\section*{On the \protect\Example{32}polynomial representation of the invariants of a system of arbitrarily many ground forms.}
\begin{center}
By \textsc{Emmy Noether} in Erlangen.\par
\medskip
Math. Ann. 77 (1916), pp. 93--102
\end{center}

At the end of his contribution to the Schwarz Festschrift, ``Über die Invarianten eines Systems von beliebig vielen Grundformen'' [On the invariants of a system of arbitrarily many ground forms], D. Hilbert makes the conjecture that \emph{these invariants can be expressed as polynomials in the finitely many invariants of the system $(J,PJ)$}, where $J$ denotes the complete system of invariants of the linearly independent ground forms, and the invariants $PJ$ arise from $J$ by polar processes.

In I below I show that this conjecture does indeed hold, as a simple consequence of the \emph{reduction theorem}, \emph{that every form in arbitrarily many rows of $n$ variables each can be expressed as a sum of polars of forms that contain only $n$ fixed rows and are themselves derived from the original form by polar processes}. This reduction theorem is a special case, first formulated by F. Mertens, of the generalization of the Clebsch–Gordan series expansion to forms in arbitrarily many rows of $n$ variables each, given by A. Capelli, F. Mertens, and J. Deruyts; the generalization is proved by formally transforming the differentiation processes.\srcfn{*)}{F. Mertens: ``Über eine Formel der Determinantentheorie.'' (Formula 5) Sitzb. d. Ak. d. Wiss. Wien, vol. 91, part II (1885), and in more detail (with applications) in: ``Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten''. Monatsh. f. Math. u. Phys. vol. 4 (1893). For some of Capelli's proofs (since 1882) cf. for example: Math. Ann. 37 or the (lithographed) ``Lezioni sulla teoria delle forme algebriche'' (1902). J. Deruyts: \emph{Essai d'une théorie générale des formes algébriques}, Mém. d. l. Soc. Roy. des Sciences de Liège (2) 17 (1892).}

In II I also give a more conceptual proof of the reduction theorem by treating the question as a problem of equivalence of linear families of forms. I take this point of view, as well as a substantial part of the reasoning I use, from a paper ``Über algebraische Modulsysteme'' [On algebraic module systems]\srcfn{*)}{E. Fischer: Über algebraische Modulsysteme und lineare homogene partielle Differentialgleichungen mit konstanten Koeffizienten, \S\S~1--4, J. f. M. 140 (1911).} and related unpublished theorems by E. Fischer, who kindly allowed me to use them.

Finally, in III I show how the corresponding reasoning also leads to the most general series expansions.

\subsection*{I.}Let $\theta$ \NFolio{8}{94}be a form homogeneous in each of the $N>n$ rows
\[
  A_1,A_2,\ldots,A_N,
\]
where each row $A_k$ consists of the $n$ elements
\[
  A_k^{(1)},A_k^{(2)},\ldots,A_k^{(n)}.
\]
The coefficients of $\theta$ may be indeterminates or quantities in a given domain of rationality. Let $P$ further denote a polynomial---with \emph{rational} numbers as coefficients---in the polar processes
\[
  P_{hk}=\left(A_h\frac{\partial}{\partial A_k}\right)
  =A_h^{(1)}\frac{\partial}{\partial A_k^{(1)}}+
   A_h^{(2)}\frac{\partial}{\partial A_k^{(2)}}+
   \cdots+
   A_h^{(n)}\frac{\partial}{\partial A_k^{(n)}},
\]
where the product $P_{hk}P_{ij}\theta$ means that we apply $P_{hk}$ to $P_{ij}\theta$.

The \emph{reduction theorem} just mentioned is then given by the identity
\begin{equation}
  \theta=\sum PZ,
\tag{1}
\end{equation}
where the forms $Z$ contain only the rows
\[
  A_1,A_2,\ldots,A_n
\]
and are derived from $\theta$ by polar processes $P$.

We now consider the system of ground forms $(F)$, consisting of the $N$ forms of the same order and in the same number of variables
\[
  F_1,F_2,\ldots,F_N,
\]
with coefficients given by the corresponding $N$ rows
\[
  A_1,A_2,\ldots,A_N.
\]
Let $(J)$ denote the complete system---consisting of finitely many invariants---of $F_1,\ldots,F_n$, so that every invariant of $F_1,\ldots,F_n$ can be expressed as a polynomial in the invariants $(J)$. \emph{The Hilbert conjecture to be proved, then, is that the finitely many invariants $(J,PJ)$ give a complete system for the simultaneous invariants $S$ of $F_1,\ldots,F_N$, where $PJ$ denotes all the invariants that can be derived from $J$ by polar processes $P$.}

In \NFolio{8}{95}fact, every simultaneous invariant $S$ of $(F)$ with rational number coefficients is a form homogeneous in each of the $N$ rows $A_1,\ldots,A_N$---with rational number coefficients---to which we can therefore apply identity (1). As is well known, applying the polar processes $P$ to $S$ again gives invariants, so the forms $Z$ are invariants too, and in fact simultaneous invariants of $F_1, \ldots,F_n$, since they contain only the rows $A_1, \ldots,A_n$; by hypothesis they are therefore polynomials in the invariants $(J)$. Thus identity (1) becomes:
\[
  S=\sum PY,
\]
where the $Y$ denote power products of the invariants $(J)$. Now actually carrying out the processes $P$ on $Y$ means, by the definition of $P$, carrying out the simple polar operations $P_{hk}$ in succession a finite number of times. By the product rule for differentiation, these give sums of products of invariants from $(J)$ and $(PJ)$. The same holds when we apply $P_{hk}$ to a product from $(J)$ and $(PJ)$, so $PY$ too gives only polynomial expressions in $(J,PJ)$. \emph{This proves that all invariants $S$ can be expressed as polynomials in $(J,PJ)$.}

\subsection*{II.}Before proving the reduction theorem, we say a little about linear families of forms. By a \emph{linear family of forms in $K$} we mean a system of forms of the same degree, complete in the sense that along with $\theta_1$ and $\theta_2$ it always contains $c_1\theta_1+c_2\theta_2$, where $c_1,c_2$ are quantities in a given domain of rationality $K$ and $K$ contains the coefficient domain of the $\theta$. Among these forms a finite number---say $\rho$---are always linearly independent over $K$, while any $\rho+1$ forms satisfy a linear relation with coefficients in $K$; the family has \emph{rank $\rho$} over $K$.\srcfn{*)}{We get more general linear families of forms---whose rank need not be finite---if we drop the restriction to the same degree, or drop the restriction that $K$ contain the coefficient domain of the $\theta$.} The following \emph{fact} is easy to see: if $\mathfrak L$ and $\mathfrak T$ are two linear families in $K$ of the same rank $\rho$, and $\mathfrak T$ is a subfamily of $\mathfrak L$, then $\mathfrak L$ and $\mathfrak T$ are identical (equivalent).

With that in place, we turn to the reduction theorem. Now the identity (in I)
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
becomes an analogous one \NFolio{8}{96}for $P\theta$ when we apply the same polar process $P$ to both sides; the reduction theorem therefore also gives an expression for \emph{all} polars of $\theta$ as sums of the special polars $PZ$. Since, on the other hand, these special polars certainly belong to the family of all polars, \emph{the reduction theorem thus asserts the equivalence of these two linear families of forms}; in particular it also asserts the equivalence of those subfamilies whose forms are of the same degree in each \emph{individual} row as $\theta$. To prove this equivalence we insert an intermediate family determined by the forms $Z$. For simplicity, we give the \emph{proof first for three binary rows $(N=3,n=2)$}, then briefly indicate the parallel proof in general.

Let $\theta(x,y,z)$, then, have degrees $\alpha,\beta,p$ in the respective rows
\[
  x_1x_2;\quad y_1y_2;\quad z_1z_2;
\]
for now let the coefficients of $\theta$ be indeterminates $a$ (or rational numbers). We then consider the three linear families of forms:

1. The family $\mathfrak L$, consisting of all forms $f(x,y,z)$ that come from $\theta$ by polar processes $P$ and have the same degree as $\theta$ in each of the rows $x,y,z$; $\mathfrak L$ includes $\theta$ itself, in particular. If we view $f(x,y,z)$ as forms in $x,y,z$ and the indeterminates $a$, the coefficient domain is the field $R$ of rational numbers; we must also take $R$ for $K$, since $c_1P_1+c_2P_2$ is again a process $P$ only when $c_1,c_2$ are rational numbers; let $\mathfrak L$ have rank $\rho$ over $R$.

2. The family $\mathfrak S$, consisting of all forms $g(\lambda;x,y)$ defined by
\[
  g(\lambda;x,y)=f(x,y,\lambda_1x+\lambda_2y),
\]
or, in terms of polar processes, by
\[
\begin{aligned}
  g(\lambda;xy)
  &=\frac1{p!}\left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]^p f(x,y,z)\srcfnmark{*)} \\
  &=g_0(xy)\lambda_1^p+g_1(x,y)\lambda_1^{p-1}\lambda_2+\cdots+g_p(xy)\lambda_2^p,
\end{aligned}
\]
where
\[
  i!(p-i)!\,g_i(xy)=
  \left(y\frac{\partial}{\partial z}\right)^i
  \left(x\frac{\partial}{\partial z}\right)^{p-i}f(xyz).
\]
\srcfntext{*)}{As in I, the notation means
\[
 \left(t\frac{\partial}{\partial z}\right)=t_1\frac{\partial}{\partial z_1}+t_2\frac{\partial}{\partial z_2},
\]
and thus in particular
\[
 \left[(\lambda_1x+\lambda_2y)\frac{\partial}{\partial z}\right]
 = (\lambda_1x_1+\lambda_2y_1)\frac{\partial}{\partial z_1}
 + (\lambda_1x_2+\lambda_2y_2)\frac{\partial}{\partial z_2},
\]

\[
 \left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]
 =z_1\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)
 +z_2\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right).
\]} The $g_i(xy)$ thus give forms $Z$ of identity (1). The $g$ are \NFolio{8}{97}forms with rational coefficients in $x,y,\lambda$ and the indeterminates $a$; let $\mathfrak S$ have rank $\sigma$ over $R$.

3. The family $\mathfrak T$, obtained from $\mathfrak S$ by the polar process inverse to the one that gives $\mathfrak S$ from $\mathfrak L$; the forms $h$ of $\mathfrak T$ are defined by
\[
\begin{aligned}
 h(x,y,z)
 &=\frac1{p!}\left[z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)\right]^p g(\lambda;xy)\\
 &=h_0(xyz)+h_1(xyz)+\cdots+h_p(xyz),
\end{aligned}
\]
and by 2. we have
\[
  h_i(xyz)=
  \left(z\frac{\partial}{\partial x}\right)^{p-i}
  \left(z\frac{\partial}{\partial y}\right)^i g_i(xy).
\]
The individual $h_i$ and hence also $h$ are thus forms $PZ$ and sums of such forms; let $\mathfrak T$ have rank $\tau$ over $R$.

The construction of the forms $h(x,y,z)$ of $\mathfrak T$ shows that they arise from $\theta$ by polar processes $P$ and have the same degree as $\theta$ in each of the rows $x,y,z$; \emph{so the family $\mathfrak T$ is a subfamily of $\mathfrak L$}, and by the fact stated above it remains only to prove equality of ranks to establish equivalence. This proof no longer uses the special structure of the $f(xyz)$---the fact that they are polars of one and the same form $\theta$.

\emph{a) To compare the ranks of $\mathfrak L$ and $\mathfrak S$, we use lemma a): If $f(x,y,\lambda_1x+\lambda_2y)=0$, then necessarily $f(x,y,z)=0$.} This follows at once from the identity between three binary rows:
\[
  (xy)z+(yz)x+(zx)y=0,
  \qquad \text{where }(xy)=(x_1y_2-x_2y_1)\cdots,
\]
which gives
\[
  f[x,y,(zy)x+(xz)y]=(xy)^p f(x,y,z).
\]
So if $f(x,y,\lambda_1x+\lambda_2y)=0$ (identically in $\lambda$), the substitution $\lambda_1=(zy)$, $\lambda_2=(xz)$ shows that, since $(xy)\ne0$, we must have $f(x,y,z)=0$.

By this lemma \emph{the forms in $\mathfrak S$ and $\mathfrak L$ are in one-to-one correspondence}. For from
\[
  f_1(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),\qquad
  f_2(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy)
\]
it follows necessarily that
\[
  f_1(xyz)=f_2(xyz).
\]
Moreover, \emph{every relation in $\mathfrak S$ also holds between the uniquely corresponding forms in $\mathfrak L$ (and conversely)}. For by the lemma,
\[
  c_1g^{(1)}(\lambda;xy)+c_2g^{(2)}(\lambda;xy)+\cdots+c_\varkappa g^{(\varkappa)}(\lambda;xy)=0
\]
necessarily implies
\[
  c_1f^{(1)}(x,y,z)+c_2f^{(2)}(x,y,z)+\cdots+c_\varkappa f^{(\varkappa)}(x,y,z)=0.
\]
\emph{This proves that $\mathfrak L$ and $\mathfrak S$ have the same rank; $\rho=\sigma$.}

\emph{b) To compare the ranks of $\mathfrak S$ and $\mathfrak T$, we use lemma b) in the same way: If $h(x,y,z)=0$, then necessarily $g(\lambda;xy)=0$.} For the proof \NFolio{8}{98}we note that by 3. $h(x,y,z)=0$ is equivalent to the vanishing of each of the power products
\[
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_1}\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y_2}\right)^{p_2}g(\lambda;x,y),
 \qquad (p_1+p_2=p).
\]
Further differentiation shows that the power products
\[
\begin{aligned}
&\left(\frac{\partial}{\partial x_1}\right)^{\alpha_1}
 \left(\frac{\partial}{\partial x_2}\right)^{\alpha_2}
 \left(\frac{\partial}{\partial y_1}\right)^{\beta_1}
 \left(\frac{\partial}{\partial y_2}\right)^{\beta_2} \\
&\quad\cdot
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_1}
 +\cdots\right)^{p_1}
 \left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x_2}
 +\cdots\right)^{p_2}
 g(\lambda,xy)
\end{aligned}
\]
vanish as well. Thus every linear combination of these power products vanishes, and hence so does every form
\[
  f\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},
  \frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial x}
  +\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial y}\right)g(\lambda,xy).
\]
If we choose $f$ specifically so that
\[
  f(x,y,\lambda_1x+\lambda_2y)=g(\lambda;xy),
\]
then we also get
\[
  g\left(\frac{\partial}{\partial\lambda};
    \frac{\partial}{\partial x},
    \frac{\partial}{\partial y}\right)g(\lambda,x,y)=0;
\]
or---if we write
\[
  g(\lambda;xy)=\sum G_i\lambda_1^{\varkappa_1}\lambda_2^{\varkappa_2}
  x_1^{\varkappa_3}x_2^{\varkappa_4}y_1^{\varkappa_5}y_2^{\varkappa_6},
\]
where the $G_i$ are thus linear forms with rational coefficients in the indeterminates $a$---\[
  \sum \varkappa_1!\varkappa_2!\cdots\varkappa_6!\,G_i^2=0,
\]
and consequently $g(\lambda;xy)=0$.

Lemma b) gives, just as in a), \emph{equality of rank for $\mathfrak S$ and $\mathfrak T$; $\sigma=\tau$.}

So a) and b) give $\rho=\tau$; and since $\mathfrak T$ is a subfamily of $\mathfrak L$, this proves that the two linear families are equivalent. Thus every form in $\mathfrak L$, in particular $\theta$ itself, can be expressed as a linear combination with rational number coefficients of $\rho$ linearly independent forms $h(x,y,z)$:
\[
  \theta=\sum c_i h^{(i)}(x,y,z)=\sum PZ.
\]
But this identity, derived with indeterminates $a$ as the coefficients of $\theta$, still holds when the indeterminates $a$ are replaced by quantities in an arbitrary domain of rationality, and \emph{the reduction theorem for three binary rows is thus proved in general.}

The general proof, for $N$ rows of $n$ variables each, \NFolio{8}{99}runs exactly parallel. Let $\theta(A)$ have degree $\alpha_i$ in row $A_i$. We then consider the three linear families of forms again:

1. the family $\mathfrak L$, consisting of all forms $f(A)$ that come from $\theta(A)$ by polar processes $P$ and have the same degree as $\theta(A)$ in each individual row $A_i$;

2. the family $\mathfrak S$, consisting of all forms $g(\lambda;A_1\cdots A_n)$ that arise from $f(A)$ by the substitutions
\[
\begin{aligned}
 A_{n+1}&=\lambda_{n+1}^{(1)}A_1+\lambda_{n+1}^{(2)}A_2+
        \cdots+\lambda_{n+1}^{(n)}A_n\\
 &\vdotswithin{=}\\
 A_N&=\lambda_N^{(1)}A_1+\lambda_N^{(2)}A_2+
        \cdots+\lambda_N^{(n)}A_n;
\end{aligned}
\]
the coefficients of the individual power products of the $\lambda$ in $g(\lambda;A_1\cdots A_n)$ give forms $Z$ of identity (1);

3. the family $\mathfrak T$, consisting of all forms $h(A)$ defined by
\[
\begin{aligned}
 h(A)=&\left[A_{n+1}\left(
 \frac{\partial}{\partial\lambda_{n+1}^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_{n+1}^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_{n+1}} \\
&\cdots
\left[A_N\left(
 \frac{\partial}{\partial\lambda_N^{(1)}}\frac{\partial}{\partial A_1}
 +\cdots+
 \frac{\partial}{\partial\lambda_N^{(n)}}\frac{\partial}{\partial A_n}\right)\right]^{\alpha_N}
 g(\lambda;A_1\cdots A_n).
\end{aligned}
\]
$h(A)$ is a sum of forms $PZ$.

Now lemma a) still holds because of the identity relating any $n+1$ rows; so does lemma b), whose proof did not involve the number of variables at all. Thus $\mathfrak L$ and $\mathfrak T$ have the same rank, and---since $\mathfrak T$ is a subfamily of $\mathfrak L$---they are identical. So the identity
\begin{equation}
  \theta=\sum PZ\tag{1}
\end{equation}
holds for indeterminate coefficients, and hence for quantities in an arbitrary domain of rationality as coefficients; \emph{this proves the reduction theorem in general.}

\subsection*{III.}We also show briefly how similar reasoning gives the \emph{general series expansion} (for $N\le n$). Let $Z$ be a form in the $n$ rows $A_1\cdots A_n$ of $n$ quantities each, homogeneous in each row; and let $\Delta$ be the determinant of these rows. We first prove the identity corresponding to (1):
\begin{equation}
  Z\equiv\sum PH \mod{\Delta},
\tag{2}
\end{equation}
where the forms $H$ contain only the rows $A_1\cdots A_{n-1}$ and are derived from $Z$ by processes $P$.

The proof turns on replacing the relations derived in II by congruences mod $\Delta$. For simplicity, let \emph{three ternary rows} $x,y,z$ \NFolio{8}{100}be given; let the coefficients be indeterminates.

Let the three linear families $\mathfrak L,\mathfrak S,\mathfrak T$ be defined as in the case of the binary rows in II; let their ranks be $\rho,\sigma,\tau$, and let $\rho^*$ and $\tau^*$ be the ranks of $\mathfrak L$ and $\mathfrak T$ mod $\Delta$ (that is, there are $\rho^*$, but not $\rho^*+1$, forms in $\mathfrak L$ that are linearly independent mod $\Delta$). Then, as in II, we have

\emph{Lemma a): If $f(x,y,\lambda_1x+\lambda_2y)=0$, then necessarily $f(xyz)\equiv0\pmod{\Delta}$ (and conversely).} For the relation between four ternary rows,
\[
  \Delta_1x-\Delta_2y+\Delta_3z=\Delta t,
  \qquad \text{where }\Delta_1=(yzt)\cdots,
\]
always gives a linear relation mod $\Delta$ between three ternary rows:
\[
  \Delta_1x-\Delta_2y+\Delta_3z\equiv0\mod{\Delta}.
\]
So, as in II, we have
\[
  f(x,y,-\Delta_1x+\Delta_2y)\equiv\Delta_3^p f(x,y,z)\pmod{\Delta}.
\]
Thus from $f(x,y,\lambda_1x+\lambda_2y)=0$ (identically in $\lambda$) it follows necessarily, since $\Delta$ is irreducible and $\Delta_3$ is not divisible by $\Delta$, that $f(x,y,z)\equiv0\pmod{\Delta}$. The converse is clear since $\Delta(x,y,\lambda_1x+\lambda_2y)=0$. From this we conclude as in II: $\rho^*=\sigma$.

Lemma b) and its proof still hold, so $\sigma=\tau$.

To prove $\tau=\tau^*$ we use the

\emph{Lemma c): If $h(x,y,z)\equiv0\pmod{\Delta}$, then necessarily $h(x,y,z)=0$.} For $h(x,y,z)$, being a polar, vanishes under the familiar $\Omega$ process, as expressed by the differential equation
\[
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z)
  =\left(\frac{\partial}{\partial x}\frac{\partial}{\partial y}\frac{\partial}{\partial z}\right)h(x,y,z)=0.\srcfnmark{*)}
\]
\srcfntext{*)}{By 3. we have
\[
 c\cdot\Omega(h)=\left(
\frac{\partial}{\partial \xi}\frac{\partial}{\partial \eta}
\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right)
\left(x\frac{\partial}{\partial \xi}\right)^{\alpha-1}
\left(y\frac{\partial}{\partial \eta}\right)^{\beta-1}
\left[
z\left(\frac{\partial}{\partial\lambda_1}\frac{\partial}{\partial \xi}
+\frac{\partial}{\partial\lambda_2}\frac{\partial}{\partial \eta}\right)
\right]^{p-1}\cdot g(\lambda;\xi,\eta),
\]
and so $\Omega(h)$ vanishes because the determinant factor vanishes.} Now if $h(x,y,z)=\Delta(x,y,z)\cdot k(x,y,z)$, then by differentiating further we find that
\[
  k\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)
  \Delta\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z)\Sic{55}
  =
  h\!\left(\frac{\partial}{\partial x},\frac{\partial}{\partial y},\frac{\partial}{\partial z}\right)h(x,y,z)
\]
also vanishes, and hence so does $h(x,y,z)$. Thus $\rho^*=\sigma=\tau=\tau^*$, and since $\mathfrak T$ is a subfamily of $\mathfrak L$, \emph{identity (2) is proved}; the analogous reasoning proves it for $n$ variables.

Applying identity (2) \NFolio{8}{101}to the multiplier of $\Delta$ gives an expansion:
\[
  Z=\varphi_0+\Delta\varphi_1+\Delta^2\varphi_2+\cdots+\Delta^\mu\varphi_\mu,
\]
where the $\varphi_i$ each vanish under the $\Omega$ process. Applying the process $i$ times therefore gives---since in general $\Omega(\Delta\cdot\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$---\[
  c\cdot \Omega^i(Z)\equiv\varphi_i\pmod{\Delta};
\]
on the other hand, by (2) we have
\[
  c\cdot\Omega^i(Z)\equiv\sum PH_i\pmod{\Delta},
\]
where the $H_i$ are derived from the form $\Omega^i(Z)$ just as $H$ is from $Z$. So by lemma c) (extended to $n$ variables) we get $\varphi_i=\sum PH_i$, and consequently
\begin{equation}
  Z=\sum PH+\Delta\cdot\sum PH_1+\Delta^2\cdot\sum PH_2+
  \cdots\Delta^\mu\cdot\sum PH_\mu
\tag{3}
\end{equation}
\emph{as the most general series expansion of a form in $n$ rows of $n$ variables each in polars of forms in only $n-1$ rows.}

As we know, the series expansion for forms in $N$ rows of $n$ variables $(N<n)$ follows from this by a simple substitution. We set (for $N=3$, $n>3$):
\[
  u=\xi_1x+\xi_2y+\xi_3z,
  \quad v=\eta_1x+\eta_2y+\eta_3z,
  \quad w=\zeta_1x+\zeta_2y+\zeta_3z,
\]
and expand $H(u,v,w)=Z(\xi,\eta,\zeta)$ by (3). Then, since $\xi,\eta,\zeta$ occur only in the combinations $u,v,w$, we have
\[
  \left(\eta\frac{\partial}{\partial \xi}\right)=
  \left(v\frac{\partial}{\partial u}\right)\cdots,
  \qquad
  \Omega=\sum\left(\frac{\partial}{\partial u}
  \frac{\partial}{\partial v}
  \frac{\partial}{\partial w}\right)_{ikl}(xyz)_{ikl}
  =\nabla_{uvw}(xyz).
\]
Under the specialization $\xi_1=\eta_2=\zeta_3=1$; $\xi_2=\xi_3=\cdots=\zeta_2=0$, $H(u,v,w)$ becomes $H(x,y,z)$, while $\nabla_{uvw}(xyz)$ becomes $\nabla_{xyz}(xyz)=\nabla_{xyz}$ up to a numerical factor, since applying $(y\partial/\partial x)$ and so on to the determinants $(xyz)_{ikl}$ makes them vanish. Since the same holds for $N$ rows, (3) thus gives the expansion
\begin{equation}
  H=\sum P\Phi+\sum P\Phi_1+\cdots+\sum P\Phi_\mu,
\tag{4}
\end{equation}
where the $\Phi_i$ are derived from $\nabla^i_{A_1\ldots A_N}H$ by processes $P$ and contain only the rows $A_1\cdots A_{N-1}$, apart from the determinant combinations that occur in $\nabla^i$---which, as we said, do not enter into the polarization.

If, then, we \NFolio{8}{102}replace these determinants in $\nabla^i$ by indeterminates $p$, we can expand the resulting forms again as in (4); and so we finally get an expansion
\begin{equation}
  H=\left[\sum P\psi(p)\right]_{p=\text{determinants of }A_1\cdots A_N},
\tag{5}
\end{equation}
where the $\psi$ arise from the original form by the processes $P$ and $\nabla_{A_1\ldots A_N}(p)$, $\nabla_{A_1\ldots A_{N-1}}(p)$, and so on. These expansions and their combinations---for example, applying (3) to the forms $Z$ that occur in (1), and then applying (4) and (5)---\emph{exhaust all the known expansions for forms in arbitrarily many rows of $n$ cogredient variables each}.

Erlangen, January 5, 1915.

\PaperStart{9}{1916}{The most general domains of integral transcendental numbers}\NFolio{9}{103}

\begin{center}\setcounter{footnote}{0}
{\Large\bfseries The most general domains of integral transcendental numbers\par}
\vspace{0.75em}
By Emmy Noether in Erlangen.\par
\vspace{1.2em}
Math. Ann. 77 (1916), pp. 103--128
\end{center}

Using the well-ordering theorem, E. Zermelo constructed a domain of ``integral transcendental numbers'', that is, a domain of numbers $\mathfrak G$ with the following \emph{abstract} properties: \begin{enumerate} \item[I.] The sum, difference, and product of two numbers in $\mathfrak G$ are again numbers in $\mathfrak G$. \item[II.] Every real or complex number is a quotient of two numbers in $\mathfrak G$. \item[III.] Every rational (or algebraic) integer is an element of $\mathfrak G$. \item[IV.] No nonintegral rational (or algebraic) number belongs to $\mathfrak G$.\srcfn{*)}{E. Zermelo, Über ganze transzendente Zahlen, Math. Ann. 75, p. [434] (1914).} \end{enumerate}

The construction rests on the fact that the well-ordering theorem guarantees an \emph{algebraic basis} of all numbers; that is, a \emph{system} $\mathsf{H}$ \emph{of numbers} $\eta$, \emph{between which there are no algebraic relations, but in terms of which all other numbers can be expressed algebraically}. Since the basis numbers $\eta$ are algebraically independent, they can be treated as \emph{indeterminates}, and the domain we are looking for thus becomes an \emph{integral domain of rational and algebraic functions of indeterminates} $\eta$\srcfn{**)}{This is why the reasoning in this paper runs in part parallel to that in the author's earlier paper: Körper und Systeme rationaler Funktionen, Math. Ann. 76, p. 161 (1915).}, whose coefficients belong to the field $\mathsf{K}$ of all algebraic numbers. The particular domain $\mathfrak G_\eta$ that Zermelo constructed is then characterized by the following \emph{basis properties}:

$\mathfrak G_\eta$ contains: \begin{enumerate} \item[1)] all basis numbers $\eta$, \item[2)] all polynomials in the $\eta$ with integer\srcfn{***)}{Throughout, ``integer'' means that the coefficients belong to the integral domain $[\mathsf{K}]$ of \emph{all \protect\Example{34}algebraic integers}. To define $\mathfrak G_\eta$, it would be enough in 1) through 5) to consider only rational integer coefficients; but for more general domains the basis properties would then be less simple.} coefficients, \item[3)] all integral algebraic functions of the $\eta$ with integer coefficients. \end{enumerate} $\mathfrak G_\eta$ excludes: \begin{enumerate} \item[4)] all fractional rational functions of the $\eta$ with integer coefficients, \item[5)] all fractional algebraic functions of the $\eta$ with integer coefficients.\srcfn{*)}{Zermelo, loc. cit., \S~3.} \end{enumerate}

Now it is easy to see (cf. \NFolio{9}{104}the examples in \S\S~2 and 3) that there are domains $\mathfrak G$ \emph{essentially different} from Zermelo's domain $\mathfrak G_\eta$---that is, domains $\mathfrak G$ for which \emph{no well-ordering} gives all the basis properties 1) through 5), and which therefore cannot be produced by Zermelo's construction with any well-ordering; in other words, there are domains $\mathfrak G$ that \emph{cannot} be mapped one-to-one and isomorphically onto $\mathfrak G_\eta$. This raises the question of the \emph{most general domains of integral transcendental numbers}, which is answered completely below.

First we must determine which basis properties follow from the abstract defining properties and which depend on the particular construction. It turns out (\S~1) that for any given domain $\mathfrak G$ there is a well-ordering for which basis properties 1) and 2) hold; \emph{so every domain $\mathfrak G$ can be constructed from an algebraic basis of all numbers}. None of the other basis properties need hold (\S\S~2 and 3). In particular, this means that a further abstract property of Zermelo's domain does not hold for all domains $\mathfrak G$: \emph{algebraic integral closedness}. It can be formulated as follows: \begin{enumerate} \item[V.] Every number that is algebraically integral, with integer coefficients, over finitely many numbers of $\mathfrak G$ belongs to $\mathfrak G$. \end{enumerate}

The particular domains for which V holds in addition to I--IV will be called domains $\mathfrak H$ of \emph{algebraically integral transcendental} numbers. For the most general domains $\mathfrak H$ we have the following simple results (\S~4): \begin{enumerate} \item[a)] \emph{The intersection of all domains $\mathfrak H$ that can be constructed from the same basis $\mathsf{H}$ consists of all the integral algebraic functions of the basis---that is, it is Zermelo's domain $\mathfrak G_\eta$, which is itself a domain $\mathfrak H$.} (This also gives an abstract characterization of Zermelo's domain.) \item[b)] \emph{Every domain $\mathfrak H$ is obtained by algebraically integral adjunction\srcfn{**)}{The expression is explained in \S~4.} of an arbitrary system $\mathfrak S(\eta)$ to $\mathfrak G_\eta$, where $\mathfrak S(\eta)$ need satisfy only one condition: the adjunction must introduce no fractional algebraic number into the domain.} \end{enumerate}

The results for the most general domains $\mathfrak G$ \NFolio{9}{105}are less simple when we start from an algebraic basis. Here the intersection of all the domains $\mathfrak G$ is not itself a domain $\mathfrak G$; and as a result the construction of the most general domains is harder to survey (\S~5).

To get results analogous to those for the domains $\mathfrak H$, we replace the algebraic basis by a \emph{rational basis} $\Theta$---that is, by a \emph{system} $\Theta$ \emph{of numbers} $\vartheta$, \emph{in terms of which all numbers can be expressed rationally, while in at least one well-ordering no basis number can be expressed rationally in terms of finitely many preceding ones}. We must also impose on this rational basis $\Theta$ the side condition that the integral domain $[\Theta]$ of all polynomials in the $\vartheta$ with integer coefficients contain no fractional algebraic number. (The construction of such a basis with the side condition is given in \S~7.) Then for the most general domains $\mathfrak G$---which might also be called domains of \emph{rationally integral transcendental} numbers---we again get the simple results (\S~6): \begin{enumerate} \item[a)] \emph{The intersection of all domains $\mathfrak G$ that can be constructed from the same rational basis $\Theta$ consists of all polynomials in the basis---that is, it is the domain $[\Theta]$, which is itself a domain $\mathfrak G$.} \item[b)] \emph{Every domain $\mathfrak G$ is obtained by rationally integral adjunction of an arbitrary system $\mathfrak S(\vartheta)$ to $[\Theta]$, where $\mathfrak S(\vartheta)$ need satisfy only one condition: the adjunction must introduce no fractional algebraic number into the domain.} \end{enumerate}

For the analogy with the domains $\mathfrak H$ to be complete, the defining properties III and IV for the domains $\mathfrak G$ would have to leave out the \emph{algebraic} numbers. With this change to III and IV, the construction of the integral elements by means of a rational basis carries over to \emph{any} field (\S~10), whereas Zermelo's construction requires the field to be algebraically closed.

\emph{As $\mathsf{H}$ ranges over all algebraic bases, or $\Theta$ over all rational bases satisfying the side condition, results} a) \emph{and} b) \emph{give all the domains $\mathfrak H$ and $\mathfrak G$.} Grouping all isomorphic domains into a single class, we can select from this collection a subset that represents all the---by \S~9 at least countably infinitely many---classes (\S~8).

\section*{\S~1. Proof of the basis properties 1) and 2) for all domains
$\mathfrak G$.}

Let \NFolio{9}{106}$\mathfrak G$ be any given domain of integral transcendental numbers, so that it has the abstract properties I--IV. Following E. Zermelo's method---which he applied to the field of all complex numbers---we select from $\mathfrak G$ an \emph{algebraic basis} $\mathsf{H}$ \emph{of all the numbers in $\mathfrak G$}. Since by II \emph{every} real or complex number can be written as a quotient of two numbers from $\mathfrak G$, $\mathsf{H}$ is at the same time an algebraic basis of \emph{all} numbers. Thus for every given domain $\mathfrak G$ we can choose the algebraic basis of all numbers so that it belongs to $\mathfrak G$, so that \emph{basis property} 1) \emph{holds.} By III, $\mathfrak G$ also contains the integral domain $[\mathsf{K}]$ of all algebraic integers, and thus by I it also contains all polynomials in the basis quantities $\eta$ with coefficients in $[\mathsf{K}]$, that is, all polynomials in the $\eta$ with integer coefficients, which form the integral domain $[\mathsf{H}]$. Thus \emph{basis property} 2) \emph{always holds;} that is, \emph{every domain $\mathfrak G$ can be constructed from an algebraic basis $\mathsf{H}$ of all numbers in such a way that $\mathfrak G$ contains the integral domain $[\mathsf{H}]$ as a divisor.}

\emph{Remark:} Of course, starting from a basis $\mathsf{H}$, we can still construct a domain $\mathfrak G$ that has basis properties 1) and 2) not for $\mathsf{H}$ itself but for some other basis $\mathsf{H}'$. For instance, let $\mathfrak G'$ come from Zermelo's domain $\mathfrak G_\eta$ by replacing some basis quantity $\eta$ throughout the construction with a polynomial $f(\eta)$. $\mathfrak G'$ contains neither $\eta$ nor $[\mathsf{H}]$; but if we replace the basis quantity $\eta$ in $\mathsf{H}$ by $\zeta=f(\eta)$---so that $\mathsf{H}$ becomes another algebraic basis $\mathsf{H}'$---basis properties 1) and 2) hold for $\mathfrak G'$ with respect to $\mathsf{H}'$.

\section*{\S~2. Exclusion of the basis properties 4) and 5).}

We now show that the domains $\mathfrak G$ need not satisfy any of the remaining basis properties. \emph{First} we rule out 4) and 5) by replacing the integral domain $[\mathsf{H}]$ in Zermelo's construction with a domain of integral rational ``functionals''.

Following Weber\srcfn{*)}{H. Weber, Lehrbuch der Algebra. Kleine Ausgabe \S\S~96 and 97.}, we mean by a \emph{rational functional} any rational function with rational number coefficients in the following uniquely determined representation:
\[
 A(\eta_1\cdots \eta_t)
   = a\cdot\frac{E_1(\eta_1\cdots \eta_t)}{E_2(\eta_1\cdots \eta_t)},
\]
where $E_1$, $E_2$ are coprime primitive polynomials with rational integer coefficients and $a$ is a positive rational number (the absolute value of $A$). If, in particular, $a$ is a \emph{rational integer}, then $A$ is called an \emph{integral rational functional}. \NFolio{9}{107}The rational integers and the polynomials with rational integer coefficients are included among the integral rational functionals as special cases, while fractional rational numbers and polynomials with fractional rational coefficients count as fractional rational functionals.

\emph{Let the domain $\mathfrak G$ now consist of the set $\mathfrak J$ of all integral rational functionals in any finite number of basis quantities $\eta$, together with all functions algebraically integral over $\mathfrak J$}---that is, functions satisfying \emph{some} equation whose leading coefficient is the identity and whose other coefficients are integral rational functionals.

The proof of properties I--IV for $\mathfrak G$ runs exactly parallel to Zermelo's, and we sketch it briefly. To begin with, II and III are clear, since $\mathfrak G$ contains Zermelo's domain $\mathfrak G_\eta$ as a divisor. Furthermore, by Gauss's theorem on polynomials with rational integer coefficients, the sum, difference, and product of integral rational functionals are again \emph{integral} rational functionals; thus $\mathfrak J$ is an integral domain. By familiar reasoning\srcfn{*)}{Cf. for example Weber, \S~97, 8.}, $\mathfrak G$ is then also an integral domain, so I holds. The extended Gauss theorem\srcfn{**)}{Weber, \S~20, 5.} also gives the two lemmas: ``If $z$ is algebraically integral over $\mathfrak J$ by virtue of \emph{some} equation, then it is also so by virtue of the \emph{irreducible} equation that $z$ satisfies over the field of all rational functionals''\srcfn{***)}{Cf. Weber, \S~97, 4.} and ``the irreducible equation over the field of all rational numbers that an algebraic number satisfies is also irreducible over the field of all rational functionals.'' Thus $\mathfrak G$ cannot contain a fractional algebraic number; this proves IV and hence all the abstract properties I--IV.

\emph{On the other hand, no well-ordering lets us select a basis from $\mathfrak G$ for which $\mathfrak G$ excludes all fractional rational and fractional algebraic functions of the basis quantities.} For let $z(\eta)$ be any function of the domain that might be chosen as a basis quantity, so that it is defined by an equation:
\[
 z^k+A_1(\eta)z^{k-1}+\cdots+A_k(\eta)=0,
\]
where the $A_i(\eta)=a_i\cdot\frac{E_1(\eta)}{E_2(\eta)}$ are integral rational functionals. Then the function $\frac{a_k}{z}$ belongs to $\mathfrak G$, and so do $\frac{a_k}{\sqrt z}$, $\frac{a_k}{\sqrt[3]z}$, and so on.\srcfn{*)}{In exactly the same way \emph{any} algebraic function of the $\eta$ can be turned into a quantity of the functional domain $\mathfrak G$ by multiplying by a rational integer. This domain therefore has the property that \emph{every complex number can be written as a quotient of a quantity in $\mathfrak G$ by a rational integer}---just as for the algebraic numbers.} Thus \emph{basis properties} 4) \emph{and} 5) \emph{are ruled out for the collection of all domains $\mathfrak G$.}

\emph{Remark:} \NFolio{9}{108}An example in \S~3 will show that, for every well-ordering, $\mathfrak G$ can also contain \emph{fractional rational functionals} without containing a fractional rational or algebraic number.

\section*{\S~3. Exclusion of the basis property 3).}

To rule out basis property 3), we use a generalized \emph{module domain}, in which the arguments of the polynomials of the domain are no longer the indeterminates but all integral algebraic functions of the indeterminates\srcfn{**)}{By ``integral algebraic functions'' we always mean those with \emph{integer} coefficients; that is, functions that satisfy some equation whose leading coefficient is the identity and whose other coefficients are polynomials in the $\eta$ with algebraic integers as coefficients---polynomials in $[\mathsf{H}]$. In particular, all polynomials in $[\mathsf{H}]$ are integral algebraic functions.}, while the indeterminates themselves take the role of the module basis.

\emph{Let $\mathfrak G$ consist of all quantities}
\begin{equation}
 z=\alpha+g_1(\eta)\cdot\eta_1+g_2(\eta)\cdot\eta_2+\cdots+g_t(\eta)\cdot\eta_t,
\tag{1}
\end{equation}
\emph{where $\alpha$ ranges over all algebraic integers, $\eta_1\cdots \eta_t$ over all basis quantities, and, for each fixed combination $\eta_1\cdots \eta_t$, each of $g_1(\eta)\cdots g_t(\eta)$ ranges over all integral algebraic functions of the $\eta$.}\srcfn{***)}{The quantities $z-\alpha$ have the module property.}

It is easy to verify properties I--IV for this module domain. First, I holds, since the sum, difference, and product of two quantities $z$ are again of form (1). Moreover, $\mathfrak G$ contains all the basis quantities $\eta$, and in addition all the quantities $\eta\cdot g(\eta)$, where $g(\eta)$ ranges over all integral algebraic functions of the $\eta$. So all the \emph{integral} algebraic functions of the $\eta$, and hence all algebraic functions of the $\eta$ at all, can be written as quotients of two quantities in $\mathfrak G$, which proves II. Moreover, representation (1) includes, in particular---when $g_1=0\cdots g_t=0$---all the algebraic integers; but $z$ cannot equal a fractional algebraic number. For if $z$ represents an algebraic number $\beta$, then
\[
 \beta=\alpha+g_1(\eta)\eta_1+\cdots+g_t(\eta)\eta_t,
\]
\NFolio{9}{109}as an identity in the $\eta$, necessarily implies $\beta=\alpha$. The specialization
\[
 \eta_1=0\cdots \eta_t=0
\]
shows this: the multipliers $g_1(\eta)\cdots g_t(\eta)$, being \emph{integral} algebraic functions, remain finite, since they become \emph{integral} algebraic functions or numbers.\srcfn{*)}{This fuller proof of IV is given because of the extended example at the end of the section. Here it would be enough to note that by construction $z$ is an \emph{integral} algebraic function.} This verifies conditions I--IV for $\mathfrak G$.

\emph{On the other hand, no well-ordering lets us select a basis from $\mathfrak G$ such that all integral algebraic functions of the basis quantities belong to $\mathfrak G$.} For let $z(\eta)$ be any function of the domain that might be chosen as a basis quantity---so it must actually contain the indeterminates $\eta$; we show that the functions \(\zeta=\sqrt[\nu]{z-\alpha} \) can no longer belong to $\mathfrak G$ from a certain finite $\nu$ onward, with the bound depending on $z$.

Suppose, then, that $\zeta$ belongs to $\mathfrak G$. By (1) it will be of the form
\[
 \zeta=\gamma+h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau},
\]
where $h_1(\eta)\cdots h_\tau(\eta)$ are again \emph{integral} algebraic functions of the $\eta$, and $\eta_{i_1}\cdots\eta_{i_\tau}$ are arbitrary basis quantities, which in particular may coincide with $\eta_1\cdots\eta_t$. We must first show that the algebraic integer $\gamma$ is zero. For, since $h_1(\eta)\cdots h_\tau(\eta)$ are \emph{integral} algebraic functions, $\zeta$ equals $\gamma$ for $\eta_{i_1}=0\cdots \eta_{i_\tau}=0$ at arbitrary values of the remaining $\eta$; in particular, $\zeta$ equals $\gamma$ when
\[
 \eta_{i_1}=0\cdots \eta_{i_\tau}=0; \qquad
 \eta_1=0\cdots \eta_t=0.
\]
But for this specialization the function $(z-\alpha)$ vanishes by (1), and so does $\zeta$; consequently $\gamma=0$ and we have
\[
 \zeta=h_1(\eta)\eta_{i_1}+h_2(\eta)\eta_{i_2}
      +\cdots+h_\tau(\eta)\eta_{i_\tau}.
\]
Raising to the $\nu^{\text{th}}$ power now gives
\[
 \zeta^\nu=z-\alpha=F_\nu(\eta),
\]
where $F_\nu(\eta)$ is a homogeneous---not identically vanishing---form of the $\nu^{\text{th}}$ degree in $\eta_{i_1}\cdots\eta_{i_\tau}$, whose coefficients are integral algebraic functions of the $\eta$. Now $z-\alpha$, which by (1) is an \emph{integral} algebraic function of the $\eta$, satisfies an equation irreducible over $[\mathsf{H}]$,
\[
 (z-\alpha)^\varkappa+B(\eta)(z-\alpha)^{\varkappa-1}+\cdots+C(\eta)=0,
\]
where the last coefficient $C(\eta)$---the product of $(z-\alpha)$ with its conjugates---is a polynomial whose \emph{degree} we denote by $\lambda$. On the other hand, from \NFolio{9}{110}$z-\alpha=F_\nu(\eta)$, by multiplying $F_\nu(\eta)$ by its corresponding conjugates, we get
\[
 C(\eta)=G_{\nu\varkappa}(\eta),
\]
where $G_{\nu\varkappa}(\eta)$ is a homogeneous form of the $\nu\varkappa^{\text{th}}$ degree in $\eta_{i_1}\cdots\eta_{i_\tau}$, whose coefficients are polynomials in the $\eta$. Thus $G_{\nu\varkappa}$ is \emph{of degree at least} $\nu\varkappa$ in $\eta$, or $\lambda\geqq\nu\varkappa$; that is, \emph{the functions $\sqrt[\nu]{z-\alpha}$ for which $\nu>\frac{\lambda}{\varkappa}$ do not belong to $\mathfrak G$. Basis property} 3) \emph{is thus ruled out for all the domains $\mathfrak G$.}

\emph{Remark:} A slight generalization of the domain just constructed gives a domain $\mathfrak G$ that also contains \emph{fractional} functionals for every well-ordering. Let $\mathfrak G$ consist of all quantities
\[
 z=\alpha+\gamma_1(\eta)\eta_1+\gamma_2(\eta)\eta_2
      +\cdots+\gamma_t(\eta)\eta_t,
\]
but now let $\gamma(\eta)$ range over all algebraically integral functions of the $\eta$, \emph{not necessarily with integer coefficients}. The proof of properties I--IV is the same as above. But since $\mathfrak G$ contains, along with every function $z$, the function $a\cdot(z-\alpha)$, with $a$ standing for an arbitrary fractional rational or algebraic number\Sic{58}, fractional functionals occur for every well-ordering as well.

\section*{\S~4. The most general domains of algebraically integral
transcendental numbers.}

For convenience in stating what follows, we introduce the expression ``\emph{A quantity $z$ is algebraically integral over $\mathfrak T$}'', meaning that $z$ satisfies \emph{some} equation whose leading coefficient is the identity and whose other coefficients are polynomials, with integer coefficients, in the quantities of $\mathfrak T$, where $\mathfrak T$ denotes any given domain.\srcfn{*)}{For an integral domain $\mathfrak T$, the leading coefficient is the identity and the other coefficients are quantities in $\mathfrak T$.}

A domain $\mathfrak T$ is called \emph{integrally closed} if it satisfies the condition (cf. the introduction): \begin{enumerate} \item[V.] Every quantity algebraically integral over $\mathfrak T$ belongs to $\mathfrak T$. \end{enumerate}

We show first that Zermelo's domain $\mathfrak G_\eta$ has \emph{abstract property} V. Suppose a quantity $z$ is algebraically integral over $\mathfrak G_\eta$ by virtue of an equation $f(z)=0$; then multiplying $f(z)$ by its conjugates over $[\mathsf{H}]$ shows that $z$ is also algebraically integral over $[\mathsf{H}]$ and therefore belongs to $\mathfrak G_\eta$. In the same way we see that the functional domain considered in \S~2 is integrally closed.

The module domain considered in \S~3, which after all lacks basis property 3), shows that not every domain $\mathfrak G$ has property V. \NFolio{9}{111}More precisely, we saw in \S~3 that the module domain is not integrally closed with respect to \emph{any transcendental} element of the domain, whereas of course, by III and IV, it is so with respect to \emph{every algebraic} element of the domain.

This leads us first to single out, from all the domains $\mathfrak G$, those that also have abstract property V and that we will call ``\emph{domains $\mathfrak H$ of algebraically integral transcendental numbers}''.

Let $\mathfrak H$ be such a domain and $\mathsf{H}$ an algebraic basis of all the numbers in $\mathfrak H$; by II, $\mathsf{H}$ is also an algebraic basis of \emph{all} numbers. By III, I, and V, $\mathfrak H$ contains not only $\mathsf{H}$ but also all integral algebraic functions of the $\eta$---Zermelo's domain $\mathfrak G_\eta$---and so, as in \S~1: \emph{Every domain $\mathfrak H$ of algebraically integral transcendental numbers can be constructed from an algebraic basis of all numbers in such a way that $\mathfrak H$ contains Zermelo's domain $\mathfrak G_\eta$ as a divisor.}

Now let $\mathsf{H}$ be any algebraic basis of all numbers, and let $\mathfrak M(\mathfrak H)$ denote the collection of all domains $\mathfrak H$ that contain $\mathsf{H}$. Every domain $\mathfrak H$ in $\mathfrak M(\mathfrak H)$, as we have just proved, contains Zermelo's domain $\mathfrak G_\eta$ as a divisor; and since $\mathfrak G_\eta$ is itself a domain $\mathfrak H$, $\mathfrak G_\eta$ is the \emph{greatest common divisor or intersection of all domains $\mathfrak H$ in $\mathfrak M(\mathfrak H)$}. This defines $\mathfrak G_\eta$ abstractly; it follows at once that $\mathfrak M(\mathfrak H)$ is also closed under taking intersections, that is, that the intersection of all domains $\mathfrak H$ in any subsystem of $\mathfrak M(\mathfrak H)$ again belongs to $\mathfrak M(\mathfrak H)$. For as an intersection it satisfies I and V; II and III follow because $\mathfrak G_\eta$ is a divisor; IV follows since the intersection is a divisor of $\mathfrak H$.

As the example of the functional domain in \S~2 shows, the domains $\mathfrak H$ generally contain other functions besides those in $\mathfrak G_\eta$. Let $\psi(\eta)$ be such a (rational or algebraic) function of the $\eta$; then by I, $\mathfrak H$ also contains all polynomial expressions in $\psi$ and finitely many functions at a time from $\mathfrak G_\eta$. Let $[\mathfrak G_\eta,\psi]$ denote the resulting integral domain---consisting of all polynomials in $\psi$ with coefficients in $\mathfrak G_\eta$---and call the process that gives it ``\emph{rationally integral adjunction of $\psi$ to $\mathfrak G_\eta$.}'' By V, $\mathfrak H$ also contains all functions algebraically integral over $[\mathfrak G_\eta,\psi]$; let $\{\mathfrak G_\eta,\psi\}$ denote the resulting domain and call the process that gives it ``\emph{algebraically integral adjunction of $\psi$ to $\mathfrak G_\eta$.}'' $\{\mathfrak G_\eta,\psi\}$ consists of all integral algebraic functions of $\psi$ with coefficients in $\mathfrak G_\eta$, and so, by familiar reasoning\srcfn{*)}{Cf. for example Weber, \S~97, 6 and 7.}, is an integral domain.

We show that $\{\mathfrak G_\eta,\psi\}$ is also integrally closed, that is, satisfies condition V. Indeed, suppose $z$ is algebraically integral over $\{\mathfrak G_\eta,\psi\}$ by virtue of an equation:
\[
 f(z;a\cdots c)=z^\varkappa+a z^{\varkappa-1}+\cdots+c=0,
\]
where $a\cdots c$, as quantities in $\{\mathfrak G_\eta,\psi\}$, satisfy equations with coefficients in $[\mathfrak G_\eta,\psi]$:
\[
\begin{gathered}
 a^\lambda+A_1a^{\lambda-1}+\cdots+A_\lambda=0,\\
 \vdots\\
 c^\mu+C_1c^{\mu-1}+\cdots+C_\mu=0,
\end{gathered}
\]
\NFolio{9}{112}whose roots are $a,a'\cdots a^{(\lambda-1)}\cdots c,c'\cdots c^{(\mu-1)}$. If we now form the product over all combinations of the roots:
\[
 g(z)=f(z;a\cdots c)f(z;a'\cdots c')\cdots
      f(z;a^{(\lambda-1)}\cdots c^{(\mu-1)}),
\]
then $g(z)$ has the identity as its leading coefficient and quantities from $[\mathfrak G_\eta,\psi]$ as its other coefficients, and $z$ therefore belongs to $\{\mathfrak G_\eta,\psi\}$.\srcfn{*)}{Defining algebraic integrality by \emph{some} equation thus does away with the need for the concept of irreducibility over a ground field when proving I and V. Cf. also \S~2, where only the proof of IV needs the lemma that lets us pass from the definition of algebraic integrality by an arbitrary equation to the irreducible equation. Since this lemma does not hold in general in the present case, IV must be imposed as a separate condition on the function $\psi$.}

Thus the domain $\{\mathfrak G_\eta,\psi\}$ has properties I and V; and since $\mathfrak G_\eta$ is a divisor of the domain, it has II and III as well. Whether IV holds depends on the choice of $\psi$; for example, IV fails for $\psi=\frac{1}{n\cdot\eta}$, since $\frac1n$ then belongs to the domain, whereas it holds for $\psi=\frac1\eta$ by \S~2, and also for $\psi=\frac{\eta}{n}$. For in this last case, if a function from $\{\mathfrak G_\eta,\psi\}$ represents an algebraic number, its value is unchanged when $\eta=0$; under this specialization, however, it becomes a function in $\mathfrak G_\eta$ and hence an algebraic integer.

\emph{$\{\mathfrak G_\eta,\psi\}$ thus becomes a domain $\mathfrak H$ once we require of $\psi$ that its algebraically integral adjunction bring no fractional algebraic number into the domain.}

We define in just the same way the \emph{rationally integral} or \emph{algebraically integral adjunction of an arbitrary system} $\mathfrak S$ of rational or algebraic functions of the $\eta$ \emph{to} $\mathfrak G_\eta$. Rationally integral adjunction gives the integral domain $[\mathfrak G_\eta,\mathfrak S]$, consisting of all polynomials with integer coefficients, each in finitely many quantities from $\mathfrak G_\eta$ and $\mathfrak S$. Algebraically integral adjunction gives the domain $\{\mathfrak G_\eta,\mathfrak S\}$, consisting of all quantities integrally \NFolio{9}{113}dependent on $[\mathfrak G_\eta,\mathfrak S]$. The same argument as above shows, word for word, that the integral domain $\{\mathfrak G_\eta,\mathfrak S\}$ is integrally closed and that II and III also hold. Thus, as above:

\emph{$\{\mathfrak G_\eta,\mathfrak S\}$ becomes a domain $\mathfrak H$ once we impose on $\mathfrak S$ the condition that its algebraically integral adjunction bring no fractional algebraic number into the domain}---(that $\mathfrak S$ be an admissible system).\srcfn{*)}{The same argument works in general: if $\mathfrak T$ is any domain and $\{\mathfrak T\}$ denotes the set of all quantities integral over $\mathfrak T$, then $\{\mathfrak T\}$ is integrally closed.}

The point now is that the converse also holds, so that the domains $\{\mathfrak G_\eta,\mathfrak S\}$ really do exhaust all domains $\mathfrak H$ in $\mathfrak M(\mathfrak H)$ as $\mathfrak S$ ranges over all admissible systems. For let $\mathfrak H$ be any domain in $\mathfrak M(\mathfrak H)$, and let $\mathfrak L=\mathfrak H-\mathfrak G_\eta$ denote the system of all functions in $\mathfrak H$ that do not belong to $\mathfrak G_\eta$. By V, $\mathfrak H$ contains the domain $\{\mathfrak G_\eta,\mathfrak L\}$ as a divisor; but $\{\mathfrak G_\eta,\mathfrak L\}$ is also divisible by $\mathfrak H$, for it contains $\mathfrak G_\eta$ and $\mathfrak L$, and since these have no element in common, it also contains $\mathfrak H$. Hence $\mathfrak H=\{\mathfrak G_\eta,\mathfrak L\}$; and since IV holds for $\mathfrak H$, $\mathfrak L$ is of course an admissible system.\srcfn{**)}{It may suffice to adjoin just a subsystem of $\mathfrak L$; for example, the functional domain of \S~2 is formed by the algebraically integral adjunction to $\mathfrak G_\eta$ of all integral rational functionals---except the polynomials.}

As $\mathsf{H}$ ranges over all possible algebraic bases, $\mathfrak M(\mathfrak H)$---as we proved at the start---ranges over the whole collection of domains $\mathfrak H$; the results of this section thus answer completely the question of the most general domains $\mathfrak H$ of algebraically integral transcendental numbers: \begin{enumerate} \item[a)] \emph{The intersection of all domains $\mathfrak H$ in $\mathfrak M(\mathfrak H)$ is Zermelo's domain $\mathfrak G_\eta$, which is itself a domain $\mathfrak H$; $\mathfrak M(\mathfrak H)$ is closed under intersections.} \item[b)] \emph{Every domain $\mathfrak H$ in $\mathfrak M(\mathfrak H)$ arises by algebraically integral adjunction of an admissible system $\mathfrak S$ to $\mathfrak G_\eta$. As $\mathsf{H}$ ranges over all possible algebraic bases, $\mathfrak M(\mathfrak H)$ ranges over the whole collection of domains $\mathfrak H$.}\srcfn{***)}{The admissible systems $\mathfrak S$ can be found as follows. Take any well-ordering $\Omega$ of all the fractional algebraic functions of the $\eta$, and include in $\mathfrak S$ every function except those that generate a fractional algebraic number when adjoined in the algebraically integral sense to $\mathfrak G_\eta$ and the preceding functions already included. The procedure can be stopped at any point. If $\Omega$ ranges over all well-orderings and, for each fixed $\Omega$, we stop at every possible point in turn, we exhaust all admissible systems $\mathfrak S$.} \end{enumerate}

\section*{\S~5. The most general domains of integral transcendental numbers, built on an algebraic basis.}

Let $\mathsf{H}$ \NFolio{9}{114}be any algebraic basis of all numbers, and let $\mathfrak M(\mathfrak G)$ denote the collection of all domains $\mathfrak G$ that contain $\mathsf{H}$ and hence $[\mathsf{H}]$. As $\mathsf{H}$ ranges over all possible bases, $\mathfrak M(\mathfrak G)$ ranges over the whole collection of domains $\mathfrak G$; so, as in \S~4, we can restrict ourselves to the domains $\mathfrak G$ in $\mathfrak M(\mathfrak G)$.

The domains $\mathfrak G$ in $\mathfrak M(\mathfrak G)$ all have $[\mathsf{H}]$ as a divisor; but since $[\mathsf{H}]$ is not itself a domain $\mathfrak G$, we cannot conclude, as in \S~4, that $[\mathsf{H}]$ is the greatest common divisor. A countable set of domains $\mathfrak G$ in $\mathfrak M(\mathfrak G)$ shows that it nevertheless is: these domains arise by a slight generalization of the module domain in \S~3 and in fact have no element in common outside $[\mathsf{H}]$.

\emph{Let the domains $\mathfrak G_\nu$} $(\nu=1,2\cdots$ in inf.$)$ \emph{consist, for each fixed $\nu$, of all quantities}
\begin{equation}
z=f(\eta)+g_1(\eta)\eta_1^\nu+g_2(\eta)\eta_2^\nu+\cdots+g_t(\eta)\eta_t^\nu,
\tag{1}
\end{equation}
\emph{where $f(\eta)$ ranges over all polynomials in the $\eta$ with integer coefficients; $\eta_1\cdots\eta_t$ over all basis quantities; and, for each fixed combination $\eta_1^\nu\cdots\eta_t^\nu$, each of $g_1(\eta)\cdots g_t(\eta)$ over all integral algebraic functions of the $\eta$.}

Just as in \S~3, we see that the domains $\mathfrak G_\nu$ have the abstract properties I--IV; $\mathfrak G_\nu$ contains only integral algebraic functions and for $\nu=1$ is the same as the domain of \S~3. We now show that the domains $\mathfrak G_\nu$ have no elements in common other than the polynomials $f(\eta)$ in $[\mathsf{H}]$. For let $z$ be an arbitrary integral algebraic---nonrational---function of the $\eta$, and suppose it satisfies the following equation, irreducible over $[\mathsf{H}]$:
\begin{equation}
z^\varkappa+a_1(\eta)z^{\varkappa-1}+a_2(\eta)z^{\varkappa-2}+\cdots+a_\varkappa(\eta)=0.
\tag{2}
\end{equation}
Here $\varkappa>1$; and let $\lambda$ be the greatest of the degrees of the polynomials $a_1(\eta)\cdots a_\varkappa(\eta)$. If $z$ belongs to $\mathfrak G_\nu$, the quantity $\zeta=z-f(\eta)$ satisfies the following equation, likewise irreducible over $[\mathsf{H}]$:
\begin{equation}
\zeta^\varkappa+b_1(\eta)\zeta^{\varkappa-1}+b_2(\eta)\zeta^{\varkappa-2}+\cdots+b_\varkappa(\eta)=0.
\tag{3}
\end{equation}
By (1), the lowest-degree terms of $b_1(\eta),b_2(\eta)\cdots b_\varkappa(\eta)$---as symmetric functions of the $\zeta$---have degrees at least $\nu,2\nu,\cdots,\varkappa\nu$, respectively. Comparing (2) and (3) gives:
\[
 b_1(\eta)=a_1(\eta)+\varkappa\cdot f(\eta).
\]
So if the quantity $\xi=z+\frac{a_1(\eta)}{\varkappa}$ satisfies the equation
\begin{equation}
\xi^\varkappa+c_2(\eta)\xi^{\varkappa-2}+\cdots+c_\varkappa(\eta)=0,
\tag{4}
\end{equation}
we have:
\begin{equation}
 \xi-\zeta=\dfrac{b_1(\eta)}{\varkappa};
 \qquad
 c_i(\eta)\equiv b_i(\eta)\;\mathrm{mod.}\;\dfrac{b_1(\eta)}{\varkappa}.
\tag{5}
\end{equation}
Thus $b_1(\eta)$ \NFolio{9}{115}begins with terms of degree at least $\nu$. Now, as a comparison of (2) and (4) shows, the $c_i(\eta)$ are of degree $\varkappa$ in the coefficients $a_i(\eta)$ of (2), hence of degree \emph{at most} $\varkappa\cdot\lambda$ in $\eta$; on the other hand, all the $b_i(\eta)$ begin with terms of degree at least $\nu$. So if we choose $\nu>\varkappa\cdot\lambda$, (5) gives:
\[
 c_i(\eta)=0;\qquad
 \xi^\varkappa=0\quad\text{or}\quad
 \left(z+\frac{a_1(\eta)}{\varkappa}\right)^\varkappa=0.
\]
That is, $z$ is rational in the $\eta$, contrary to the assumption. Hence:

If $z$ is an integral algebraic function of the $\eta$ that is not rational, then $z$ cannot belong to any domain $\mathfrak G_\nu$ for which $\nu>\varkappa\lambda$, or, in other words:

\emph{The intersection of all domains $\mathfrak G$ in $\mathfrak M(\mathfrak G)$ is the integral domain $[\mathsf{H}]$, which is not itself a domain $\mathfrak G$; $\mathfrak M(\mathfrak G)$ is therefore not closed under intersections.}

Consequently, the construction of the most general domains $\mathfrak G$ from an algebraic basis is also harder to survey than that of the domains $\mathfrak H$. The domain $[\mathsf{H}]$ has properties I, III, and IV; so if we adjoin an arbitrary system $\mathfrak S$ in the rationally integral sense, the resulting integral domain $[\mathsf{H},\mathfrak S]$ still has properties I and III, while IV imposes a separate condition on $\mathfrak S$. To get a domain $\mathfrak G$, we must also impose II as a condition on $\mathfrak S$; in other words, for every field $\mathfrak K$ over $(\mathsf{H})$\srcfn{*)}{$(\mathsf{H})$ denotes the field of all rational functions of the $\eta$ with algebraic numbers as coefficients.} that is finite over $(\mathsf{H})$, there must be a field $\mathfrak L$ over $\mathfrak K$ that is finite over $\mathfrak K$, such that $[\mathsf{H},\mathfrak S]$ contains a primitive element of $\mathfrak L$.\srcfn{**)}{Cf. \S~7.} Conversely, every domain $\mathfrak G$ in $\mathfrak M(\mathfrak G)$ can also be written in the form $[\mathsf{H},\mathfrak S]$; so we get all domains $\mathfrak G$ in $\mathfrak M(\mathfrak G)$ as $\mathfrak S$ ranges over all systems subject to these restrictions. In the next section the structure of the systems $\mathfrak S$ will emerge more simply through the ``rational basis''; at the same time this gives a complete analogy with the theorems of \S~4.

\section*{\S~6. The most general domains of integral transcendental numbers, built on a rational basis.}

We define the rational basis by analogy with the algebraic basis: ``A system $\Theta$ of \NFolio{9}{116}numbers $\vartheta$ is called a rational basis of all numbers if $\Theta$ lets us express every number rationally---with coefficients from $\mathsf{K}$\srcfn{*)}{By rational functions we always mean functions with algebraic numbers as coefficients; these \emph{algebraic} number coefficients are included in the definition because of III and IV. It would be more consistent to require \emph{rational} number coefficients both in III and IV and in the definition of the rational basis. The arguments of \S\S~6 and 7 carry over word for word if we simply replace the field $\mathsf{K}$ of all algebraic numbers by the field of all rational numbers.}---but in at least one well-ordering no basis number can be expressed rationally---with coefficients from $\mathsf{K}$---in terms of finitely many preceding basis numbers.''\srcfn{**)}{Unlike the linear and algebraic bases, here the order of the elements matters. In the order $\eta,\sqrt{\eta}$, for example, both elements must be included; in the reverse order, only $\sqrt{\eta}$.}

Put a well-ordering $\Omega$ on a domain $\mathfrak G$ of integral transcendental numbers. It can then happen that a quantity $z$ in $\mathfrak G$ can be expressed rationally in terms of finitely many preceding quantities in $\mathfrak G$; that is, it satisfies an equation $z=\varphi(\zeta)$, where $\varphi(\zeta)$ is a rational function, with coefficients in $\mathsf{K}$, of $\zeta_1\cdots\zeta_t$; in particular, every algebraic number $\alpha$ in the domain satisfies the equation $z=\alpha$. The remaining quantities $\vartheta$ in $\mathfrak G$ form a system $\Theta$, which we will show to be a rational basis of all quantities in $\mathfrak G$. Indeed, by hypothesis each quantity $\vartheta$ is rationally independent of the preceding quantities in $\Theta$. Induction\srcfn{***)}{Cf. Zermelo, loc. cit., \S~1.} also shows that every relation $z=\varphi(\zeta)$ implies a relation $z=\psi(\vartheta)$; otherwise there would have to be a \emph{first} element $z_0=\varphi_0(\zeta_1\cdots\zeta_t)$ that could not be expressed rationally in terms of the $\vartheta$, while the preceding $\zeta_1\cdots\zeta_t$ would be rational functions of the $\vartheta$; this gives a contradiction. By II, $\Theta$ is at the same time a rational basis of all numbers; by III and I, $\mathfrak G$ contains not only $\Theta$ but also, as a divisor, the integral domain $[\Theta]$ of all polynomials in the $\vartheta$ with integer coefficients, whereas by IV, $[\Theta]$ contains no fractional algebraic number. The rational basis of all numbers $\Theta$ thus satisfies the side condition that the integral domain $[\Theta]$ derived from $\Theta$ contain no fractional algebraic number\srcfn{*)}{That this really is a condition can be seen, for example, from the fact that the two quantities $\eta,\frac1{2\sqrt{\eta}}$ are not admissible as basis elements, whereas the quantities $\eta,\frac1{\sqrt{\eta}}$ are.}; $\Theta$ is a \emph{rational basis with a side condition} \NFolio{9}{117}for all numbers. Thus, by analogy with \S~2: \emph{Every domain $\mathfrak G$ can be constructed using a rational basis with a side condition, in such a way that $\mathfrak G$ contains the integral domain $[\Theta]$ as a divisor.}

Let $\Theta$ be any rational basis with a side condition for all numbers---the existence of such a basis is thus ensured by the existence of the domains $\mathfrak G$. Let $\mathfrak N(\mathfrak G)$ denote the collection of all domains $\mathfrak G$ that contain $\Theta$ and hence $[\Theta]$. As $\Theta$ ranges over all possible bases with a side condition, $\mathfrak N(\mathfrak G)$ ranges over the whole collection of domains $\mathfrak G$, by what we have just shown; so we can again restrict ourselves to the domains $\mathfrak G$ in $\mathfrak N(\mathfrak G)$.

Now $[\Theta]$ is itself a domain $\mathfrak G$; for every number can be expressed rationally in terms of $\Theta$, hence as the quotient of two polynomials in $[\Theta]$; and by construction $[\Theta]$ also satisfies the other conditions I, III, IV. \emph{$[\Theta]$ is thus the greatest common divisor, or intersection, of all domains $\mathfrak G$ in $\mathfrak N(\mathfrak G)$; $\mathfrak N(\mathfrak G)$ is also closed under intersections; that is, the intersection of all the domains $\mathfrak G$ in any subsystem of $\mathfrak N(\mathfrak G)$ also belongs to $\mathfrak N(\mathfrak G)$.} For the intersection satisfies I; II and III follow because $[\Theta]$ is a divisor; IV follows because the intersection domain is contained as a divisor in a domain $\mathfrak G$.

The rationally integral adjunction to $[\Theta]$ of an arbitrary system $\mathfrak S$ of rational functions of the $\vartheta$---by the defining property of a rational basis, every algebraic function of the $\vartheta$ can be expressed rationally in terms of certain other $\vartheta$---gives an integral domain $[\Theta,\mathfrak S]$ that has properties I, II, III and so becomes a domain $\mathfrak G$ as soon as $\mathfrak S$ is an ``admissible system'', that is, satisfies the condition that no fractional algebraic number enter the domain through rationally integral adjunction. Conversely, every domain $\mathfrak G$ in $\mathfrak N(\mathfrak G)$ can be written as $[\Theta,\mathfrak S]$ if we simply take $\mathfrak S$ to be the system of remaining elements $\mathfrak G-[\Theta]$. Thus, for the most general domains $\mathfrak G$, in complete analogy with \S~4, we have the following results: \begin{enumerate} \item[a)] \emph{The intersection of all domains $\mathfrak G$ in $\mathfrak N(\mathfrak G)$ is the integral domain $[\Theta]$, which is itself a domain $\mathfrak G$; $\mathfrak N(\mathfrak G)$ is closed under intersections.} \item[b)] \emph{Every domain $\mathfrak G$ in $\mathfrak N(\mathfrak G)$ arises by rationally integral adjunction of an admissible system $\mathfrak S$ to $[\Theta]$. As $\Theta$ ranges over all possible rational bases with a side condition, $\mathfrak N(\mathfrak G)$ ranges over the whole collection of domains $\mathfrak G$.}\srcfn{*)}{What was said in \S~4 about the most general admissible systems $\mathfrak S$ still holds if we simply replace ``algebraic'' by ``rational''.} \end{enumerate}

\emph{Remark:} If we select from $\Theta$ an algebraic basis $\mathsf{H}$ of all quantities in $\Theta$, then $\mathsf{H}$ is at the same time an algebraic \NFolio{9}{118}basis of all numbers; conversely, any algebraic basis can be extended to a rational one by putting $\mathsf{H}$ first in the well-ordering. We can then read the construction in \S~5 of the domains $\mathfrak G$ from an algebraic basis as follows: Split the system $\mathfrak S$ to be adjoined to $[\mathsf{H}]$ into two subsystems $\mathfrak S_1$ and $\mathfrak S_2$; adjoining $\mathfrak S_1$ amounts to extending $\mathsf{H}$ to a rational basis with a side condition, to which we then adjoin an admissible system $\mathfrak S_2$ in the rationally integral sense.

\section*{\S~7. Construction of the most general rational basis with the side condition.}

The results of the preceding section need to be supplemented: we proved the \emph{existence} of a rational basis with a side condition for all numbers, but did not give a way to construct it---for a given well-ordering. The side condition makes this construction more complicated when we are given the field of all complex numbers in place of a domain $\mathfrak G$.\srcfn{**)}{It would be enough in \S~6, b) to let $\Theta$ range only over those special rational bases that consist of an algebraic basis and algebraically \emph{integral} functions of the basis quantities, so that the side condition is satisfied of itself. To see this, we need only extend an algebraic basis from $\mathfrak G$ to a rational basis as in \S~6 and multiply every fractional algebraic function of the $\eta$ in the resulting basis by a suitably chosen polynomial in the $\eta$, which preserves the basis property. This construction carries over unchanged to the field of all complex numbers. But the question arising from \S~6 of the \emph{most general} rational basis with a side condition is also of interest in its own right.}

Put a well-ordering $\Omega$ on the field of all complex numbers. Quantities can then behave in three different ways: \begin{enumerate} \item[1.] Quantities $y$ whose rationally integral adjunction to the preceding basis quantities\srcfn{***)}{As induction shows, a recursive definition of this kind is possible.}---defined recursively in 3---brings a fractional algebraic number into the resulting integral domain; if there is no preceding basis quantity, this domain consists of all polynomials in $y$ with integer coefficients. In particular, all fractional algebraic \NFolio{9}{119}numbers are quantities $y$, since the resulting integral domain contains the quantities $y=\beta$. \item[2.] Quantities $z$ that do not have property 1 but can be expressed rationally in terms of finitely many preceding numbers other than the $y$, and so satisfy a relation $z=\varphi(\zeta_1\cdots\zeta_t)$, where $\varphi$ is a rational function with coefficients in $\mathsf{K}$ and none of the $\zeta$ is a $y$. This includes, in particular, all algebraic integers $\alpha$, since they do not have property 1 and satisfy the relation $z=\alpha$. \item[3.] Quantities $\vartheta$ to which neither 1 nor 2 applies, which we will call basis quantities. In particular, the first transcendental number $\vartheta_0$ in the well-ordering is such a basis quantity; for no polynomial in $\vartheta_0$ with integer coefficients can represent a fractional algebraic number, nor can $\vartheta_0$ be rationally dependent on the preceding algebraic numbers. \end{enumerate}

\emph{We will now show that the system $\Theta$ of all basis quantities $\vartheta$ is a rational basis with a side condition for all numbers.}

Since none of the $\vartheta$ is a quantity $y$, the integral domain $[\Theta]$ cannot contain a fractional algebraic number; so the side condition is satisfied. And since none of the $\vartheta$ is a quantity $z$, each $\vartheta$ is also rationally independent of the preceding basis quantities. Further, just as in \S~6, induction shows that every relation $z=\varphi(\zeta)$---where none of the $\zeta$ is a quantity $y$---implies a relation $z=\psi(\vartheta)$, so that all quantities $z$ can be expressed rationally in terms of the $\vartheta$.

It remains to show, and this takes more work, that the $y$ too can be expressed rationally in terms of the $\vartheta$. We first show that the $y$ depend \emph{algebraically} on the $\vartheta$. By hypothesis, for each $y$ there is at least one fractional algebraic number $\beta$ that can be represented as follows:
\begin{equation}
\beta=f_0(\vartheta)+f_1(\vartheta)y+\cdots+f_\varkappa(\vartheta)y^\varkappa.
\tag{1}
\end{equation}
Here $f_0(\vartheta)\cdots f_\varkappa(\vartheta)$ are polynomials in $[\Theta]$ and hence cannot represent a fractional algebraic number. Now if $y$ were algebraically independent of the $\vartheta$, (1) would hold identically in $y$, and we would have $\beta=f_0(\vartheta)$, contrary to the properties of $[\Theta]$.

To deduce \emph{rational} dependence from algebraic dependence, we select from $\Theta$ an algebraic basis $\mathsf{H}$ of all quantities in $\Theta$. Each $y$, as an algebraic function of the $\vartheta$, is then also algebraically dependent on the $\eta$; thus $y=y(\eta)$ determines an algebraic extension field $(\mathsf{H},y(\eta))$ over $(\mathsf{H})$. Since all the $\eta$ are also quantities $\vartheta$, proving rational dependence comes down to showing \NFolio{9}{120}that each such field has primitive elements that are rational functions of the $\vartheta$; more precisely, we will show that $y(\eta)$ loses property 1 when multiplied by a polynomial in the $\eta$ and so becomes such an element.

As we know, there are only \emph{finitely many} intermediate fields between $(\mathsf{H})$ and $(\mathsf{H},y)$. Let $\mathfrak L_0=(\mathsf{H})$, $\mathfrak L_1\cdots\mathfrak L_\sigma$ be those that have a primitive element expressible rationally in terms of the $\vartheta$, so that \emph{every} element of the field is a rational function of the $\vartheta$; at least $\mathfrak L_0=(\mathsf{H})$ always satisfies this condition. Let the primitive function for $\mathfrak L_i$ be given by $\frac{g_i(\vartheta)}{h_i(\vartheta)}$, where $g_i,h_i$ are polynomials in $[\Theta]$. Then, with $\alpha_i$ a suitably chosen integer, the polynomial in $[\Theta]$
\[
 \zeta_i=g_i(\vartheta)+\alpha_i h_i(\vartheta)
\]
is a primitive function of $\mathfrak L_i$ or of an algebraic extension field of $\mathfrak L_i$\srcfn{*)}{Cf. the end of \S~5.}; hence every function $\psi(\eta)$ in $\mathfrak L_i$ can be represented as
\begin{equation}
\psi(\eta)=
\frac{a_1(\eta)\zeta_i^{\varkappa-1}+a_2(\eta)\zeta_i^{\varkappa-2}+\cdots+a_\varkappa(\eta)}
     {a(\eta)}
=\frac{A(\eta,\zeta_i)}{a(\eta)},
\tag{2}
\end{equation}
where $a(\eta)$, $a_1(\eta)\cdots a_\varkappa(\eta)$ are polynomials in the $\eta$ with integer coefficients, so that $A(\eta,\zeta_i)$ and $a(\eta)$ are quantities in $[\Theta]$.

Using (2), write the irreducible equation that $y$ satisfies over $\mathfrak L_i$ in the form
\[
 f^{(i)}(\eta)y^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y^{\lambda_i-1}
+\cdots+f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0,
\]
with all its coefficients in $[\Theta]$. Then the function $y_i=f^{(i)}(\eta)\cdot y$ satisfies the following equation, likewise irreducible over $\mathfrak L_i$:
\[
 y_i^{\lambda_i}+f_1^{(i)}(\eta,\zeta_i)y_i^{\lambda_i-1}
+\cdots+\bigl(f^{(i)}(\eta)\bigr)^{\lambda_i-1}
 f_{\lambda_i}^{(i)}(\eta,\zeta_i)\Sic{60}=0.
\]
This equation also shows that the function is integral over $[\mathsf{H},\zeta_i]$; the same holds for the product of $y_i$ with any polynomial in the $\eta$. In particular, the function
\begin{equation}
Y=f^{(0)}(\eta)f^{(1)}(\eta)\cdots f^{(\sigma)}(\eta)\cdot y
\tag{3}
\end{equation}
is thus integral over all the domains $[\mathsf{H},\zeta_i]$, by the equation irreducible over the corresponding $\mathfrak L_i$ in each case:
\begin{equation}
Y^{\lambda_i}+F_1^{(i)}(\eta,\zeta_i)Y^{\lambda_i-1}
+\cdots+F_{\lambda_i}^{(i)}(\eta,\zeta_i)=0
\qquad (i=0,1,\ldots,\sigma).
\tag{4}
\end{equation}
We now show that $Y$ is the primitive element we are looking for, expressible rationally in terms of the $\vartheta$. Suppose $Y$ and $[\Theta]$ give a representation of an algebraic number $\gamma$, say
\begin{equation}
\gamma=k_0(\vartheta)+k_1(\vartheta)Y+\cdots+k_\nu(\vartheta)Y^\nu,
\tag{5}
\end{equation}
where $k_0(\vartheta)\cdots k_\nu(\vartheta)$ \NFolio{9}{121}are thus polynomials in $[\Theta]$. We now determine the irreducible equation that $Y$ satisfies over the field $\mathfrak K=(\mathsf{H};k_0(\vartheta)\cdots k_\nu(\vartheta))$ arising from the coefficient domain of (5); as we know, it is given by the irreducible equation of $Y$ over the intersection field---lying between $(\mathsf{H})$ and $(\mathsf{H},Y)$---of $\mathfrak K$ and $(\mathsf{H},Y)$. Now by (3), $(\mathsf{H},Y)$ is the same as $(\mathsf{H},y)$; and since all elements of $\mathfrak K$, and hence all elements of the intersection field as well, can be expressed rationally in terms of finitely many $\vartheta$, the intersection field must be one of the fields $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$, say $\mathfrak L_\tau$. Thus, by (4), the irreducible equation we are looking for is of degree $\lambda_\tau$ and has the form
\begin{equation}
Y^{\lambda_\tau}+F_1^{(\tau)}(\eta,\zeta_\tau)Y^{\lambda_\tau-1}
+\cdots+F_{\lambda_\tau}^{(\tau)}(\eta,\zeta_\tau)=0,
\tag{6}
\end{equation}
with polynomials in $[\Theta]$ as coefficients. Using (6), we can rewrite (5) as
\begin{equation}
\gamma=K_0(\vartheta)+K_1(\vartheta)Y+\cdots+
K_{\lambda_\tau-1}(\vartheta)Y^{\lambda_\tau-1},
\tag{7}
\end{equation}
where $K_0(\vartheta),K_1(\vartheta),\cdots$ belong to $\mathfrak K$ and are also polynomials in $[\Theta]$. But since $\gamma$ is an algebraic number, relation (7) in $Y$ falls short of degree $\lambda_\tau$ and so holds \emph{identically} in $Y$. Thus
\[
 \gamma=K_0(\vartheta);
\]
that is, $\gamma$ belongs to $[\Theta]$ and is therefore an algebraic \emph{integer}.

As $\gamma$ ranges over all algebraic numbers that can be represented by $Y$ and $[\Theta]$, the intersection field of $(\mathsf{H},Y)$ and the corresponding field $\mathfrak K$ still ranges only over the fields $\mathfrak L_0,\mathfrak L_1,\cdots,\mathfrak L_\sigma$, and all the arguments above still hold; that is, \emph{no fractional algebraic number can be represented by the rationally integral adjunction of $Y$ to $[\Theta]$}. So $Y$ no longer has property 1); by 2) or 3) it is a quantity $z$ or $\vartheta$, and hence can be expressed rationally in terms of finitely many $\vartheta$; by (3) the same holds for $y$: \emph{$\Theta$ has been shown to be a rational basis of all numbers.} Conversely, any rational basis with a side condition can be constructed by 1), 2), 3) by putting $\Theta$ first in the well-ordering; so we have proved: \emph{The construction given by} 1), 2), 3) \emph{yields the most general rational basis with a side condition for all numbers.}

\section*{\S~8. Division of the domains $\mathfrak G$ and $\mathfrak H$ into classes.\srcfn{*)}{Cf. E. Steinitz, Algebraische Theorie der Körper, Crelle's Journal 137 (1910), especially \S\S~23 and 24. (Section 23 already proves the existence of an algebraic basis.)}.}

Alongside the question of the most general domains $\mathfrak G$ \NFolio{9}{122}and $\mathfrak H$ is the further question of the \emph{essentially different} domains, which---in a sense to be made precise below---cannot be generated by the same principle of construction. This leads us to divide these domains into classes.

\emph{Two domains will be said to belong to the same class, or to be isomorphic, if their elements can be put into one-to-one correspondence in such a way that the sum and the product of any two elements of one domain always correspond to the sum and the product of the corresponding elements of the other.} It follows from this definition that under any isomorphic correspondence, zero and the identity element correspond to themselves, and that all algebraic relations among finitely many elements are preserved for the corresponding elements, and conversely. In particular, not only the identity element but also all rational numbers correspond to themselves, while the collection of all algebraic numbers---and likewise that of all algebraic integers---maps to itself, though an individual algebraic number may very well correspond to a conjugate.

First note that every domain in the collection $\mathfrak M(\mathfrak G)$ of all domains $\mathfrak G$ that contain a fixed algebraic basis $\mathsf{H}$ is isomorphic to a domain in the collection $\mathfrak M^*(\mathfrak G)$ belonging to a different algebraic basis $\mathsf{H}^*$. For the field of all complex numbers arises from any algebraic basis by an \emph{algebraic} extension and therefore has the same cardinality as the basis\srcfn{**)}{Steinitz, \S\S~23 and 24.}; so $\mathsf{H}$ and $\mathsf{H}^*$ have the same cardinality, and assigning the basis quantities $\eta_i$ and $\eta_i^*$ to one another gives the desired isomorphic mapping.\srcfn{***)}{Of course, this argument does not apply to the sets $\mathfrak N(\mathfrak G)$ and $\mathfrak N^*(\mathfrak G)$ belonging to two \emph{rational} bases $\Theta$ and $\Theta^*$; nor can we conclude that $\mathfrak N(\mathfrak G)$ and $\mathfrak N^*(\mathfrak G)$ are isomorphic just because $\Theta$ and $\Theta^*$ can each be expressed rationally in terms of the other, although this does give an isomorphic correspondence between the fields $(\Theta)$ and $(\Theta^*)$.} On the other hand, $\mathfrak M(\mathfrak G)$ contains \emph{nonisomorphic} or \emph{essentially different} domains $\mathfrak G$, as the examples in \S\S~2, 3, and 5 show; for since an isomorphic mapping preserves all algebraic relations, an algebraic basis must again correspond to an algebraic basis, but in \S\S~2 and 3 \NFolio{9}{123}we showed that the functional domain and the module domain have no algebraic basis for which all the basis properties of Zermelo's domain would hold. Since the functional domain of \S~2 is integrally closed, the subset $\mathfrak M(\mathfrak H)$ also contains essentially different domains $\mathfrak H$.

We will now show---as in constructing a basis---how to select from $\mathfrak M(\mathfrak G)$ a subset $\mathfrak L(\mathfrak G)$ such that all domains $\mathfrak G$ in $\mathfrak L(\mathfrak G)$ are essentially different, but every domain in $\mathfrak M(\mathfrak G)$---and hence every domain $\mathfrak G$ at all---is isomorphic to a domain in $\mathfrak L(\mathfrak G)$. Put a well-ordering $\Omega$ on $\mathfrak M(\mathfrak G)$; then a domain $\mathfrak G$ in $\mathfrak M(\mathfrak G)$ may or may not be isomorphic to a preceding one. The domains $\mathfrak G$ that are not isomorphic to any preceding domain form a set $\mathfrak L(\mathfrak G)$ that, by construction, contains only essentially different domains $\mathfrak G$. Induction also shows that every domain in $\mathfrak M(\mathfrak G)$ is isomorphic to a domain in $\mathfrak L(\mathfrak G)$. For let $\mathfrak G_1$ be the first domain for which this fails; $\mathfrak G_1$ either belongs to $\mathfrak L(\mathfrak G)$ or is isomorphic to a preceding domain $\mathfrak G_0$, which by hypothesis is isomorphic to a domain in $\mathfrak L(\mathfrak G)$, so the same holds for $\mathfrak G_1$. Since every domain $\mathfrak G$ belongs to a set $\mathfrak M^*(\mathfrak G)$ and is therefore isomorphic to a domain in $\mathfrak M(\mathfrak G)$, \emph{$\mathfrak L(\mathfrak G)$ thus represents the collection of all classes of domains $\mathfrak G$.}

If in a domain $\mathfrak G$ in $\mathfrak L(\mathfrak G)$ we replace the basis quantities $\eta$ by the quantities $\eta^*$ of any other basis, we get a domain isomorphic to $\mathfrak G$---as shown above. Conversely, let $\mathfrak G^*$ be any domain, and hence isomorphic to a domain $\mathfrak G$ in $\mathfrak L(\mathfrak G)$. If the basis quantities $\eta$ then correspond to the quantities $\eta^*$ in $\mathfrak G^*$, these again form an algebraic basis, and $\mathfrak G^*$ contains the same algebraic functions of $\eta^*$ as $\mathfrak G$ contains of $\eta$---or their conjugates. \emph{Every domain isomorphic to $\mathfrak G$} thus arises by letting the algebraic basis $\mathsf{H}$ in $\mathfrak G$ and its conjugates over $(\mathsf{H})$\srcfn{*)}{By II, the elements of these domains conjugate to $\mathfrak G$ can certainly be expressed \emph{rationally} in terms of the elements of $\mathfrak G$, but not necessarily \emph{as polynomials}, so the conjugates may differ from $\mathfrak G$.}---if these differ from $\mathfrak G$---range over all possible algebraic bases. In this way, each fixed domain $\mathfrak G_i$ in $\mathfrak L(\mathfrak G)$ gives rise to the class $\mathfrak K_i$, which contains all and only the domains $\mathfrak G$ isomorphic to $\mathfrak G_i$, but may contain each domain several times or even infinitely often. By the procedure above, we can select from $\mathfrak K_i$ a subset $\mathfrak K_i^*$ containing each domain isomorphic to $\mathfrak G_i$ once and only once. As $\mathfrak K_i^*$ ranges over all classes, we get the whole collection of domains $\mathfrak G$, each domain \NFolio{9}{124}once and only once. Of course, to characterize the class $\mathfrak K_i$, we can replace $\mathfrak G_i$ by any other domain in the class, from which all the domains in $\mathfrak K_i$ can be derived as above. To sum up:

\emph{From $\mathfrak M(\mathfrak G)$ we can select a subset $\mathfrak L(\mathfrak G)$ such that the domains $\mathfrak G$ in $\mathfrak L(\mathfrak G)$ correspond one-to-one to the collection of all classes (without repetition). The class $\mathfrak K_i$ corresponding to $\mathfrak G_i$ then arises by letting $\mathsf{H}$ range over all possible algebraic bases in $\mathfrak G_i$ and its conjugates over $(\mathsf{H})$. If $\mathfrak K_i^*$ denotes all the distinct domains in $\mathfrak K_i$, then as $\mathfrak K_i^*$ ranges over all classes we get the whole collection of domains $\mathfrak G$, each domain once and only once.}\srcfn{*)}{For this, $\mathfrak M(\mathfrak G)$ is to be constructed as in \S\S~6 and 7: extend an algebraic basis $\mathsf{H}$, as in \S~7, to each rational basis $\Theta$ with a side condition that arises from it, and for each $\Theta$ form, as in \S~6$^{\mathrm b}$, the collection $\mathfrak N(\mathfrak G)$ of all domains $\mathfrak G$ that contain $\Theta$.}

Analogous statements hold for the domains $\mathfrak H$ of algebraically integral transcendental numbers.

\section*{\S~9. An example with countably infinitely many classes of domains $\mathfrak G$.}

From the notes to \S~4$^{\mathrm b}$ and \S~6$^{\mathrm b}$ we can read off the cardinality of the constructions given there: it is the cardinality of all well-orderings, and hence $2^c$, where $c$ is the cardinality of the continuum. But this does not tell us the cardinality of the collection of all domains $\mathfrak G$ with each domain counted once and only once, much less the cardinality of all the classes. We will also show that the number of classes is certainly not finite by giving an example of countably infinitely many domains $\mathfrak G$---analogous to those of \S~5---that will all turn out to be essentially different and thus give countably infinitely many classes.\srcfn{**)}{The domains $\mathfrak G$ of \S~5 likewise give countably infinitely many classes; the proof, however, is somewhat more complicated.}

As in \S~5, (1), let the \emph{domain $\mathfrak G_\sigma$ consist of all quantities}
\begin{equation}
 z\equiv a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)
 \;\mathrm{mod.}\;\mathfrak M_\sigma(\eta),
\tag{1}
\end{equation}
\emph{where $a_i(\eta)$ denote homogeneous forms of the $i^{\mathrm{th}}$ degree in the $\eta$; and the module $\mathfrak M_\sigma$ has as its basis all power products of the $\sigma^{\mathrm{th}}$ degree in the $\eta$\srcfn{***)}{Of course, only \emph{finitely many} power products of the $\eta$ occur in the module for any single $z$.} and as its multipliers all integral algebraic functions of the $\eta$.} We show that an isomorphic correspondence between two domains $\mathfrak G_\sigma$ and $\mathfrak G_\tau$ $(\sigma\ne\tau)$ must also give an isomorphic correspondence between the modules $\mathfrak M_\sigma$ and $\mathfrak M_\tau$, from which the impossibility follows easily. Write $\zeta$ for the indeterminates in $\mathfrak G_\tau$ \NFolio{9}{125}; under the isomorphic correspondence let them correspond to the quantities $f(\eta)$ in $\mathfrak G_\sigma$. Since the isomorphic correspondence is preserved when we take quotients, the domain $\mathfrak G_\zeta$ of all integral algebraic functions of the $\zeta$ corresponds to an \emph{integrally closed domain} $\mathfrak T$ consisting of all functions integral over the $f(\eta)$ and hence integral algebraic in the $\eta$ as well.

Suppose (1) corresponds to a quantity in $\mathfrak M_\tau$. Then by the module property of $\mathfrak M_\tau$ the product of (1) with any quantity $\psi(\eta)$ in $\mathfrak T$ must also belong to $\mathfrak G_\sigma$; in formulas:
\begin{equation}
(a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\cdot\psi(\eta)
\equiv b_0+b_1(\eta)+\cdots+b_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\tag{2}
\end{equation}
Since setting all the $\eta$ equal to zero gives $a_0\cdot\psi(0)=b_0$, we can rewrite (2) as
\begin{equation}
(a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))(\psi(\eta)-\psi(0))
\equiv c_1(\eta)+\cdots+c_{\sigma-1}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma.
\tag{3}
\end{equation}
Now since, along with $\psi(\eta)$, the functions
\[
 \chi_\nu(\eta)=\sqrt[\nu]{\psi(\eta)-\psi(0)}
\]
also belong to $\mathfrak T$ for every $\nu$, and since $\chi_\nu(0)=0$, the formulas analogous to (3) hold:
\begin{equation}
(a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta))\chi_\nu(\eta)
\equiv c_1^{(\nu)}(\eta)+\cdots+c_{\sigma-1}^{(\nu)}(\eta)
\;\mathrm{mod.}\;\mathfrak M_\sigma
\quad(\nu=1,2,\cdots).
\tag{4}
\end{equation}
Let $A(\eta)$, of degree $\lambda$, denote the product of $\chi_1=\psi(\eta)-\psi(0)$ with its $\varkappa-1$ conjugates; since $\chi_1(0)=0$, $A(\eta)$ must begin with terms of at least degree one. From (4) we get
\begin{equation}
a_0\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_1;\qquad
a_0^\nu\cdot\chi_1(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_\nu;\qquad
a_0^{\nu\varkappa}\cdot A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa},
\tag{5}
\end{equation}
and so, for $a_0\ne0$, as in \S~3, $\lambda>\nu\varkappa$. But since $\nu<\frac{\lambda}{\varkappa}$ contradicts the integral closedness of $\mathfrak T$, we must have $a_0=0$. From (4) we now get
\begin{equation}
a_1(\eta)\cdot\chi_\nu(\eta)\equiv c_1^{(\nu)}(\eta)\;\mathrm{mod.}\;\mathfrak M_2;\qquad
[a_1(\eta)]^{\nu\varkappa}\cdot A(\eta)
\equiv[c_1^{(\nu)}(\eta)]^{\nu\varkappa}\;\mathrm{mod.}\;\mathfrak M_{\nu\varkappa+1},
\tag{6}
\end{equation}
and hence, since $A(\eta)$ begins with terms of at least degree one, $c_1^{(\nu)}(\eta)=0$. So, in complete analogy with (5), we have for every $\nu$:
\[
 a_1(\eta)\cdot\chi_\nu(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_2;\qquad
 [a_1(\eta)]^{\nu\varkappa}A(\eta)\equiv0\;\mathrm{mod.}\;\mathfrak M_{2\nu\varkappa},
\]
and hence $a_1(\eta)=0$. Continuing in this way, by alternating (5) and (6), we get
\[
 a_0=0,\qquad a_1(\eta)=0,\quad \ldots,\quad a_{\sigma-1}(\eta)=0;
\]
that is, since the same argument applies to $\mathfrak G_\tau$: \emph{In every isomorphic correspondence between $\mathfrak G_\sigma$ and $\mathfrak G_\tau$ $(\sigma\ne\tau)$, the modules $\mathfrak M_\sigma$ and $\mathfrak M_\tau$ correspond isomorphically.}

Suppose, say, that $\sigma>\tau$: the quantities $f(\eta)$ in $\mathfrak G_\sigma$ corresponded to the indeterminates $\zeta$; and since all quantities in $\mathfrak G_\tau$ can be expressed as polynomials in the $\zeta$ mod. $\mathfrak M_\tau$, it follows from the \NFolio{9}{126}correspondence of $\mathfrak M_\tau$ and $\mathfrak M_\sigma$ that all quantities in $\mathfrak G_\sigma$ can be expressed as polynomials in the $f(\eta)$ mod. $\mathfrak M_\sigma$. Since $\sigma>\tau\geqq1$, the indeterminates $\eta$ certainly do not belong to $\mathfrak M_\sigma$, and thus can be expressed as polynomials in the $f(\eta)$ mod. $\mathfrak M_\sigma$; so there must be some $f(\eta)$ with nonvanishing linear terms. Let the correspondence then be:
\[
 \zeta:f(\eta)\equiv a_0+a_1(\eta)\;\mathrm{mod}\;\mathfrak M_2\quad[a_1(\eta)\ne0];
\]
we have
\[
 \zeta^\tau:[f(\eta)]^\tau\equiv a_0^\tau\;\mathrm{mod.}\;\mathfrak M_1\quad\text{for }a_0\ne0,
\]

\[
 \hphantom{\zeta^\tau:[f(\eta)]^\tau}\equiv [a_1(\eta)]^\tau
 \;\mathrm{mod.}\;\mathfrak M_{\tau+1}\quad\text{for }a_0=0.
\]
$\zeta^\tau$ belongs to $\mathfrak M_\tau$; $[f(\eta)]^\tau$ begins with nonvanishing terms of the $0^{\text{th}}$ or $\tau^{\text{th}}$ degree and, since $\tau<\sigma$, cannot belong to $\mathfrak M_\sigma$, contradicting the correspondence we found between $\mathfrak M_\tau$ and $\mathfrak M_\sigma$. Since interchanging $\eta$ and $\zeta$ also takes care of the case $\tau>\sigma$, this proves that \emph{the domains $\mathfrak G_\sigma$ and $\mathfrak G_\tau$ are nonisomorphic, or essentially different. The domains $\mathfrak G_i$} $(i=1,2,\cdots$ in inf.$)$ \emph{thus give an example of countably infinitely many classes of domains $\mathfrak G$.}

\emph{Remark.} So although any two domains $\mathfrak G_i$ are nonisomorphic, it can very well happen that, \emph{of two domains}, each is isomorphic to a subdomain of the other.\srcfn{*)}{This behavior can occur for fields too; cf. Steinitz, loc. cit., at the end.} Let, for example, $\tau=1$ and let $\sigma$ be arbitrary:
\[
\mathfrak G_1:a_0+\mathfrak M_1(\zeta);\qquad
\mathfrak G_\sigma\Sic{61}:a_0+a_1(\eta)+\cdots+a_{\sigma-1}(\eta)+\mathfrak M_\sigma(\eta).
\]
Under the assignment $\zeta=\eta$, $\mathfrak G_\sigma$ becomes a proper divisor of $\mathfrak G_1$; conversely, under the one-to-one assignment $\zeta=\eta^\sigma$, $\eta=\sqrt[\sigma]{\zeta}$ between $\mathfrak G_1$ and $\mathfrak G_\sigma$, $\mathfrak G_1$ becomes a proper divisor of $\mathfrak G_\sigma$; so every $\mathfrak G_\sigma$ is also isomorphic to a proper divisor of itself. Thus, unlike the intersection, there is no intersection class---that is, a class each of whose domains would be isomorphic to a \emph{proper} divisor of every domain in every other class---at least not one that is uniquely determined.

\section*{\S~10. The integral quantities of an arbitrary field.}

For the domains $\mathfrak G$, the arguments of the preceding sections---provided we do not include \emph{algebraic} numbers in the defining properties III and IV for the domains $\mathfrak G$---have used only the fact that the collection of all complex numbers forms a field\srcfn{**)}{Only in \S~7 did we use the further hypothesis that the ``prime field'' of rational numbers contains infinitely many elements; for a prime field with only finitely many elements, however, that section---as we will see---simply drops out.}; for the domains $\mathfrak H$, they used the further fact that this \NFolio{9}{127}field is algebraically closed. The results thus admit a direct \emph{generalization to the most general field}, which Weber and E. Steinitz\srcfn{*)}{Loc. cit., introduction.} define abstractly as ``a system of elements with two operations, addition and multiplication, which obey the associative and commutative laws, are connected by the distributive law, and admit unrestricted and unique inverse operations.''\srcfn{**)}{Only division by zero is to be excluded.}

Every such field contains an identity element, and hence the ``prime field'' derived from it by addition and multiplication and their inverse operations. This field is either of the type of the rational numbers (characteristic 0) or of the type of the system of residue classes modulo a prime number $p$ (characteristic $p$).\srcfn{***)}{Steinitz, \S~4.} The \emph{integral quantities of the prime field} are then well defined as the quantities generated from the identity element by addition and subtraction; for prime fields of characteristic $p$, the integral quantities already exhaust the prime field: there are no fractional quantities in the prime field. Every algebraically closed field contains an ``absolutely algebraic field'', formed from the prime field by adjoining all elements algebraic over the prime field; for fields of characteristic 0 it is thus of the type of the field of all algebraic numbers. The \emph{algebraically integral quantities of the absolutely algebraic field} are then well defined as all quantities integral over the integral quantities of the prime field (or---what comes to the same thing---over the identity element); so for fields of characteristic $p$ there are no fractional algebraic quantities in the absolutely algebraic field either. With these preliminaries, the definition of ``integral'' and ``algebraically integral'' quantities carries over to arbitrary fields and to algebraically closed fields, respectively: the \emph{integral quantities of a field $\mathfrak K$} are defined as an \emph{integral domain $\mathfrak G$ of quantities from $\mathfrak K$, whose quotient field\srcfn{$\dagger$)}{That is, the field consisting of all quotients of pairs of quantities in $\mathfrak G$.} exhausts $\mathfrak K$ and which contains the identity element but no fractional quantity of the prime field.}

The \emph{algebraically integral quantities of an algebraically closed field $\mathfrak L$} are defined as an \emph{integrally closed integral domain $\mathfrak H$ of quantities from $\mathfrak L$, whose quotient field exhausts $\mathfrak L$ and which contains the identity element but no fractional algebraic quantity of the absolutely algebraic field.}

For \NFolio{9}{128}fields of characteristic zero, the results of the preceding sections hold word for word if we simply replace the ``algebraic numbers'' by the quantities of the prime field or of the absolutely algebraic field, as appropriate. For fields of characteristic $p$, the results become considerably simpler still: the prime field contains no fractional quantities, so the side condition on the rational basis and on the systems to be adjoined simply drops out.\srcfn{*)}{Cf. the first note to this section.} So the result is this: \emph{The abstract definition admits as the integral quantities of a field of characteristic $p$: every integral domain derived from an arbitrary rational basis, the field itself, and every integral domain between one of these domains and the field.} Correspondingly, the following count as \emph{algebraically integral quantities of an algebraically closed field of prime characteristic: every integrally closed integral domain lying between the one derived from an algebraic basis and the field itself---including the two limiting domains.} Thus for the most general fields of prime characteristic, as for their prime fields, the distinction between integral and fractional is blurred.

\medskip
\noindent Erlangen, March 30, 1915.

\PaperStart{10}{1916}{The functional equations of the isomorphic mapping}\NFolio{10}{536}

\relax
\begin{center}
{\Large\bfseries The functional equations of the isomorphic mapping.\par}
\vspace{0.75em}
By\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Math. Ann. 77 (1916), pp. 536--545
\end{center}

\vspace{3em}

According to Dedekind\srcfn{*)}{Cf., for example, Dirichlet-Dedekind, Vorlesungen über Zahlentheorie (4th ed.). Supplement XI, \S~161. The term ``\protect\Example{55}isomorphic mapping'' or ``isomorphism'', modeled on group theory, occurs only in the later literature; Dedekind speaks of the ``permutations of a field''.}, an \emph{isomorphic mapping of the field} \(\Afield\) \emph{onto a system} \(\Bfield\) \emph{---which then turns out to be a field as well---is a single-valued correspondence such that each element of} \(\Afield\) \emph{corresponds to one and only one element of} \(\Bfield\)\emph{; and the sum, difference, product, and quotient of any two elements of} \(\Afield\) \emph{always correspond to the sum, difference, product, and quotient of the uniquely corresponding elements of} \(\Bfield\)\emph{.}

Let such a mapping be given by a function \(f(z)\) that---by what we have just said---is single-valued. As \(z\) ranges over all elements \(x,y,\cdots\) of the field \(\Afield\), \(f(z)\) is thus characterized by the functional equations:
\[
\begin{array}{ll}
(1)\quad f(x+y)=f(x)+f(y); & (2)\quad f(x-y)=f(x)-f(y);\\[0.45em]
(3)\quad f(x\cdot y)=f(x)\cdot f(y); & (4)\quad f\!\left(\dfrac{x}{y}\right)=\dfrac{f(x)}{f(y)}.
\end{array}
\]
\emph{In what follows we give the most general single-valued solutions} \(f(z)\) \emph{of these functional equations when} \(x,y,\cdots\) \emph{range over all real and complex numbers; that is, the most general function} \(f(z)\) \emph{that gives an isomorphic mapping of the field of all complex numbers.}\srcfn{**)}{Mr. Landau once raised this question with me. As I have since noticed, \emph{some} of the solutions already appear in H. Lebesgue: Sur les transformations ponctuelles, transformant les plans en plans. Atti Acad. Torino, 1906/07; and likewise implicitly in A. Ostrowski: Über einige Fragen der allgemeinen Körpertheorie. Crelles Journal 143 (1913), \S~2.} The solution for arbitrary fields follows in just the same way.

G. Hamel\srcfn{*)}{G. Hamel: Eine Basis aller Zahlen und die unstetigen Lösungen der Funktionalgleichung: \(f(x+y)=f(x)+f(y)\), Math. Ann. 60, p. 459 (1905).} constructed the most general solutions of functional equation (1) using a \emph{linear} \NFolio{10}{537}basis of all numbers. The construction given here for the solutions of (1) through (4)---that is, for the mapping function under which rational and algebraic operations are invariant---uses the \emph{rational} and \emph{algebraic} bases of all numbers. After discussing the isomorphic mapping more closely in 1, we give necessary conditions for \(f(z)\) in 2; in 3 they are seen to be sufficient and lead to the actual construction.\srcfn{**)}{Cf. the parallel arguments in my paper: Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen. Math. Ann. 77, p. 103 (1915), especially \S~8 and \S~10.}---As is well known, except for \(f(z)=z\) or \(\overline z\) the solutions of (1) through (4) are discontinuous; in 4 we go further and show that they are ``extremely discontinuous''---a fact that G. Hamel proved for the real solutions of (1), but that need not hold there in the complex case.\srcfn{***)}{Hamel's term ``totally discontinuous'' is used in a different sense elsewhere in the literature.}

\medskip
\noindent1. We first draw some consequences from functional equations (1) through (4), working from the outset with general fields \(\Afield\). From (1), single-valuedness gives \(f(0)=0\). So if \(f(y)\) is nonzero, the original \(y\) cannot be zero either, and functional equations (1) through (4) show that \emph{the image system} \(\Bfield\) \emph{of all values} \(f(z)\) \emph{is again a field.} Conversely, if we prescribe the initial condition \(f(0)=0\), then (2) gives the single-valuedness of the function \(f(z)\): \emph{the requirement of single-valuedness and the initial condition} \(f(0)=0\) \emph{are thus equivalent.} From (4) it follows that \(f(z)\) cannot vanish identically; and from (3) it follows further that \(f(z)\) vanishes only when \(z=0\). For if \(f(y)=0\) and \(y\ne0\), then, since \(\frac{z}{y}\) also belongs to \(\Afield\), we would have
\[
f(z)=f\!\left(\frac{z}{y}\cdot y\right)=f\!\left(\frac{z}{y}\right)\cdot f(y)=0,
\]
so the function \(f(z)\) would vanish identically, contradicting (4). Thus \(f(x)=f(y)\) implies \(x=y\); that is, each value of \(f(z)\) also corresponds to one and only one value of \(z\): \emph{\(f(z)\) is a one-to-one function of} \(z\). As the functional equations show, the mapping given by the inverse function is isomorphic too. Since every rational operation is made up of finitely many additions, multiplications, and their inverse operations, we can also say: \emph{The isomorphic mapping establishes a one-to-one correspondence between the elements of} \(\Afield\) \emph{and those of} \(\Bfield\)\emph{, in such a way that all rational relations holding among any finite number of elements of} \(\Afield\)\emph{:}
\[
F(x,y,\cdots,t)=0
\]
\emph{are preserved in} \(\Bfield\) \emph{and conversely.}

Note also that for a field, \(f(z)\) is already characterized \NFolio{10}{538}by functional equations (1) and (3), the requirement that \(f(z)\) not vanish identically, and the initial condition \(f(0)=0\). Indeed, (2) follows from (1) if we replace \(x\) by \((x-y)\), which belongs to \(\Afield\); then (2) and \(f(0)=0\) give the single-valuedness of \(f(z)\). As shown above, (3) further shows, if we replace \(x\) by \(\frac{x}{y}\), which belongs to \(\Afield\), that \(f(y)\) cannot vanish for \(y\ne0\); so (4) holds and at the same time the mapping is one-to-one. If we start from an integral domain \(\Jdom\) instead of a field, then \(\frac{x}{y}\) need not belong to \(\Jdom\), and we cannot conclude from (3) that the mapping is one-to-one. But here the following, most familiar formulation suffices: An isomorphic mapping is a \emph{one-to-one} correspondence between the elements of \(\Jdom\) and \(\Jdom'\), such that sum and product always correspond to sum and product.\srcfn{*)}{For no. 1, cf. Dedekind, loc. cit., \S~161.}

\medskip
\noindent2. From now on, for simplicity, we take the field \(\Cfield\) of all real and complex numbers in place of \(\Afield\). We first consider the systems of values that \(f(z)\) takes. From (3) or (4) it follows that \(f(1)=1\), and the functional equations then give, for every \emph{rational} number \(\alpha\), \(f(\alpha)=\alpha\); \emph{every rational number thus corresponds to itself under the mapping.} Since an \emph{algebraic} number \(\beta\) satisfies an irreducible equation \(F(\beta,\alpha)=0\) with rational number coefficients, what we just noted and no. 1 give, for \(f(\beta)\), \(F(f(\beta),\alpha)=0\); \emph{every algebraic number therefore maps to itself or one of its conjugates}, and since the correspondence is one-to-one, the collection of all algebraic numbers corresponds again to the field of all algebraic numbers. To see what happens to the \emph{transcendental} numbers and at the same time to distinguish the conjugate values, we start with a \emph{rational basis of all numbers}\srcfn{**)}{Cf. my paper cited above on ``integral transcendental numbers'', \S~6.}, that is, a system \(\Theta\) of numbers \(\vartheta\) in terms of which all numbers can be expressed rationally---with rational number coefficients\srcfn{***)}{By ``rational function'' we will always mean a function whose coefficients are \emph{rational} numbers as well.}---while in at least one well-ordering no basis number can be expressed rationally in terms of finitely many preceding ones. The existence of such a basis follows from the well-ordering theorem in exactly the same way as the existence of linear and algebraic bases. Let \(\Cfield\) \NFolio{10}{539}be given a well-ordering \(\Omega\); then each number either can be expressed rationally in terms of finitely many preceding ones---or is rationally independent of the preceding ones. The latter numbers form the basis \(\Theta\), and induction shows that every number really can be expressed rationally in terms of finitely many \(\vartheta\).

For each basis number \(\vartheta\) we define the ``section field \(\Kfield(\vartheta)\)'', consisting of all rational combinations of the basis numbers that precede \(\vartheta\) in the well-ordering. We take the field \(\Rfield\) of all rational numbers as the section field of the first basis number. There are two possibilities for \(\vartheta\) over \(\Kfield(\vartheta)\): it can be algebraically dependent on \(\Kfield(\vartheta)\) or algebraically independent of it. Since by no. 1 all relations that hold in \(\Cfield\) also hold in the image field and conversely, the values \(f(\vartheta)\) corresponding to the \(\vartheta\), taken together, form a basis of the image domain, itself well-ordered by the well-ordering of \(\Theta\). In particular, the section field \(\Kfield(\vartheta)\) therefore corresponds to the section field \(\Kfield(f(\vartheta))\); and according as \(\vartheta\) is algebraically dependent on or independent of \(\Kfield(\vartheta)\), the same holds for \(f(\vartheta)\) over \(\Kfield(f(\vartheta))\); in the case of dependence, the irreducible equations for \(\vartheta\) and \(f(\vartheta)\) correspond as well. Taken together, the values \(\vartheta\) that are each algebraically independent of \(\Kfield(\vartheta)\) form---as induction again shows---an \emph{algebraic basis of all numbers}\srcfn{*)}{Cf. E. Zermelo: Über ganze transzendente Zahlen, \S~1, Math. Ann. 75 (1914).}, that is, a system \(\mathsf{H}\) of numbers \(\eta\) in terms of which all numbers can be expressed algebraically, but among which there are no algebraic relations. To this algebraic basis \(\mathsf{H}\) there again corresponds an algebraic basis \(\mathsf{Z}\) in the image domain; since the correspondence is one-to-one, it has the same cardinality as \(\mathsf{H}\)---namely, the cardinality of the continuum, since, as we know, an algebraic extension does not increase cardinality.\srcfn{**)}{Cf. E. Steinitz: Algebraische Theorie der Körper. Crelles Journal 137 (1910), \S~24.} But once we know the values \(f(\vartheta)\), we get \(f(z)\) directly for all systems of values, since \(z=\psi(\vartheta)\) always implies \(f(z)=\psi(f(\vartheta))\).

\medskip
\noindent3. We now show that the necessary conditions we found actually allow us to construct \(f(z)\) as well. We construct the basis \(\mathsf{Z}\) that corresponds one-to-one to the algebraic basis \(\mathsf{H}\), and assign it to \(\mathsf{H}\), as follows: take a second well-ordering \(\Omega'\) that gives an algebraic basis \(\mathsf{Z}'\) of all numbers. Let \(\mathsf{Z}\)---with elements \(\zeta\)---be a subset of \(\mathsf{Z}'\) of the same cardinality as \(\mathsf{Z}'\), and hence as \(\mathsf{H}\). To each element \(\eta_i\) of \(\mathsf{H}\) assign a \(\zeta_i\) (with the same \NFolio{10}{540}index) in one-to-one correspondence by the following rule: \(\zeta_i\) is the \emph{first} element of \(\mathsf{Z}\) in the well-ordering \(\Omega'\) that has not been assigned to any element of \(\mathsf{H}\) preceding \(\eta_i\).

\par\Needspace{4\baselineskip}Now let \(f(z)\) \emph{be defined:} \begin{enumerate} \item[a)] \emph{for all rational numbers} \(\alpha\) \emph{by} \(f(0)=0\), \(f(\alpha)=\alpha\); \item[b)] \emph{for all quantities of the algebraic basis} \(\mathsf{H}\) \emph{by} \(f(\eta_i)=\zeta_i\); \item[c)] \emph{for all remaining quantities} \(\vartheta\) \emph{of the rational basis} \(\Theta\)---\emph{which depend algebraically on the section field} \(\Kfield(\vartheta)\) \emph{and hence satisfy an equation irreducible over} \(\Kfield(\vartheta)\)\emph{:} \(F(\vartheta;\vartheta_{i_1}\cdots\vartheta_{i_\tau})=0\)---\emph{as a zero of the equation} \(F(f(\vartheta);f(\vartheta_{i_1})\cdots f(\vartheta_{i_\tau}))=0\); \item[d)] \emph{for all remaining values} \(z\)\emph{, which by the definition of} \(\Theta\) \emph{can be represented as} \(z=\psi(\vartheta_{k_1}\cdots\vartheta_{k_\sigma})\)\emph{, by} \(f(z)=\psi(f(\vartheta_{k_1})\cdots f(\vartheta_{k_\sigma}))\).\srcfn{*)}{(a) is included in (d) as a special case.} \end{enumerate} To show that \(f(z)\) as defined does indeed satisfy functional equations (1) through (4), by no. 1 we need only prove it for (1) and (3), since \(\Cfield\) is a field and, by (a) and (b), \(f(z)\) cannot vanish identically and also satisfies the initial condition \(f(0)=0\). Using the rational basis \(\Theta\), express \(x,y,x+y\) by
\[
x=\psi_1(\vartheta_1\cdots\vartheta_t),\quad
 y=\psi_2(\vartheta_1\cdots\vartheta_t),\quad
 (x+y)=\psi_3(\vartheta_1\cdots\vartheta_t).
\]
Thus, by (d), proving that \(f(z)\) satisfies functional equation (1),
\[
f(x)+f(y)-f(x+y)=0,
\]
amounts to proving that
\[
\psi_1(\vartheta)+\psi_2(\vartheta)-\psi_3(\vartheta)
 =\frac{H_1(\vartheta)}{H_2(\vartheta)}=0
\]
always implies
\[
\psi_1(f(\vartheta))+\psi_2(f(\vartheta))-\psi_3(f(\vartheta))
 =\frac{H_1(f(\vartheta))}{H_2(f(\vartheta))}=0,
\]
where \(H_1,H_2\) are \emph{polynomials} in their arguments. But functional equation (3) leads to exactly the same form of condition; and satisfying all the functional equations is thus equivalent to satisfying the following condition, which---by nos. 1 and 2---is also necessary: for \emph{every} polynomial \(H(\vartheta)\), it always follows \emph{from} \(H(\vartheta)=0\) that \(H(f(\vartheta))=0\) \emph{as well}; \emph{from} \(H(\vartheta)\ne0\) that \(H(f(\vartheta))\ne0\) \emph{as well}, the latter because a denominator occurs.

Induction shows that this is indeed so. Suppose that in \(H(\vartheta_1\cdots\vartheta_t)\) the basis quantity \(\vartheta_t\) is the last among \(\vartheta_1\cdots\vartheta_t\) in the well-ordering;\srcfn{**)}{Expressions \(H(\vartheta)\) of degree \emph{zero} in the \(\vartheta\) map to themselves, so we need not examine them further.} then we can read \(H(\vartheta_1\cdots\vartheta_t)=0\) as a relation that \(\vartheta_t\) satisfies \NFolio{10}{541}over the section field \(\Kfield(\vartheta_t)\), and likewise \(H(f(\vartheta_1)\cdots f(\vartheta_t))=0\) as a relation of \(f(\vartheta_t)\) over the section field \(\Kfield(f(\vartheta_t))\). Now if not all relations \(H(\vartheta)=0\) held for \(f(\vartheta)\), or if the converse failed, there would have to be a first basis quantity---say \(\vartheta_0\)---for which at least one relation holding over \(\Kfield(\vartheta_0)\) failed to hold in the image field, or conversely, while the preceding section fields \(\Kfield(\vartheta_0)\) and \(\Kfield(f(\vartheta_0))\) were isomorphic. In particular, by (a) the section field of the first basis quantity of \(\Theta\), the field \(\Rfield\) of all rational numbers, is isomorphic to its image field. Now let \(H(\vartheta_0)\) have the form
\[
H(\vartheta_0)=a_0(\vartheta)\cdot\vartheta_0^{\varkappa}
+a_1(\vartheta)\cdot\vartheta_0^{\varkappa-1}+\cdots+a_{\varkappa}(\vartheta),
\]
where \(a_i(\vartheta)\) are quantities in \(\Kfield(\vartheta_0)\). There are then two possibilities:

1) \(\vartheta_0\) is algebraically independent over \(\Kfield(\vartheta_0)\): Then \(H(\vartheta_0)=0\) holds identically in \(\vartheta_0\)\srcfn{*)}{Since the \(x,y,\cdots\) can be expressed in terms of the \(\vartheta\), a relation can very well take this form.}, so \(a_i(\vartheta)=0\) for every coefficient and, since \(\Kfield(\vartheta_0)\) and \(\Kfield(f(\vartheta_0))\) are isomorphic, \(a_i(f(\vartheta))=0\) as well; thus \(H(\vartheta_0)=0\) always implies \(H(f(\vartheta_0))=0\). Conversely, suppose \(H(f(\vartheta_0))=0\); since \(\vartheta_0\)---being algebraically independent over \(\Kfield(\vartheta_0)\)---belongs to the algebraic basis \(\mathsf{H}\), by (b) \(f(\vartheta_0)\) belongs to the algebraic basis \(\mathsf{Z}\) and is algebraically independent over \(\Kfield(f(\vartheta_0))\). Thus all the \(a_i(f(\vartheta))\) vanish, and by the isomorphism so do all the \(a_i(\vartheta)\); \(H(f(\vartheta_0))=0\) implies \(H(\vartheta_0)=0\), or, equivalently, \(H(\vartheta_0)\ne0\) implies \(H(f(\vartheta_0))\ne0\).

2) \(\vartheta_0\) is algebraically dependent over \(\Kfield(\vartheta_0)\): Then \(H(\vartheta_0)\) is divisible by the equation \(F(\vartheta_0)\), which is irreducible over \(\Kfield(\vartheta_0)\); that is, the following holds identically in \(t\):
\[
H(t;a_i(\vartheta))=F(t,\vartheta_i)\cdot G(t,\vartheta_i).
\]
But since all the coefficients involved belong to \(\Kfield(\vartheta_0)\), the corresponding relation holds in the isomorphic field \(\Kfield(f(\vartheta_0))\):
\[
H(t;a_i(f(\vartheta)))=F(t;f(\vartheta))\cdot G(t;f(\vartheta)).
\]
Now by (c), \(f(\vartheta_0)\) was chosen to be a zero of \(F(t;f(\vartheta))\); so \(H(\vartheta_0)=0\) implies \(H(f(\vartheta_0))=0\).

Conversely, if \(H(f(\vartheta_0))=0\), then, just as before, from the divisibility of \(H(t;a_i(f(\vartheta)))\) by the function \(F(t;f(\vartheta))\), irreducible over \(\Kfield(f(\vartheta_0))\), we infer that in the isomorphic field \(\Kfield(\vartheta_0)\), \(H(t;a_i(\vartheta))\) is divisible by \(F(t;\vartheta)\); and since \(F(t;f(\vartheta))\) came from the irreducible equation for \(\vartheta_0\) by an isomorphic correspondence, and this correspondence is one-to-one, \(F(t;\vartheta)\) must be the irreducible function with \(\vartheta_0\) as a zero. Thus \(H(f(\vartheta_0))=0\) implies \(H(\vartheta_0)=0\), or \(H(\vartheta_0)\ne0\) implies \(H(f(\vartheta_0))\ne0\).

From \NFolio{10}{542}isomorphic section fields \(\Kfield(\vartheta_0)\) and \(\Kfield(f(\vartheta_0))\), adjoining \(\vartheta_0\) and \(f(\vartheta_0)\), respectively, thus gives isomorphic fields as well; the assumption that this fails for some \(\vartheta_0\) leads to a contradiction. We have thus proved that \emph{the function} \(f(z)\) \emph{defined by} (a) \emph{through} (d) \emph{does indeed give a solution of functional equations} (1) \emph{through} (4)\emph{, and by} 2 \emph{it is the most general one.}

In constructing \(f(z)\), we used only the fact that the collection \(\Cfield\) of all numbers forms a \emph{field}; all the arguments therefore apply to every abstractly defined field \(\Afield\). Here the field \(\Rfield\) of rational numbers corresponds to the ``prime field'' of \(\Afield\), that is, the field derived from the identity element by addition and multiplication and their inverse operations. So if in (a) through (d) we replace the rational numbers by the elements of the prime field, \emph{the resulting function} \(f(z)\) \emph{gives the most general isomorphic mapping of an arbitrary abstractly defined field.}

\medskip
\noindent4. We will now also show that the functions \(f(z)\) defined for the field \(\Cfield\) of all real and complex numbers---which, as we know, are discontinuous except for \(f(z)=z\) or \(\overline z\)---are \emph{extremely discontinuous}; that is, in the neighborhood of any real or complex number \(z_0\) there are values \(z\) for which \(f(z)\) comes arbitrarily close to any prescribed value \(Z_0\). As G. Hamel showed, loc. cit., this extreme discontinuity holds for the \emph{real} solutions \(\varphi(x)\) of functional equation (1) defined for all \emph{real} numbers; but---as the examples below show---it need not hold for solutions defined in the complex case. Hamel argues as follows: If \(\varphi(x)\) differs from \(C\cdot x\), there are at least two values of the linear basis\srcfn{*)}{The linear basis of all (real) numbers is given by a system of (real) numbers in terms of which all (real) numbers can be expressed linearly, with rational coefficients, while no linear relation with rational coefficients holds among any finite number of basis numbers.}, say \(x_1\) and \(x_2\), such that \(\varphi(x_1):x_1\ne\varphi(x_2):x_2\); then the two equations
\[
\alpha x_1+\beta x_2=a;\qquad \alpha\varphi(x_1)+\beta\varphi(x_2)=b
\]
have a solution in real numbers \(\alpha,\beta\), and hence we can approximate \(a\) and \(b\) arbitrarily closely by choosing \emph{rational} numbers \(\alpha,\beta\); but because the numbers \(\alpha,\beta\) are \emph{rational}, \(\alpha\varphi(x_1)+\beta\varphi(x_2)\) really does represent \(\varphi(\alpha x_1+\beta x_2)\). This argument fails for complex systems of values; indeed, we can give solutions of (1) defined in the \NFolio{10}{543}complex case that are discontinuous but not extremely discontinuous, for example
\[
\varphi(z)=\varphi(x+iy)=\varphi(x)+i(y+\varphi(x)),
\]
where \(\varphi(x)\) denotes a real solution that is extremely discontinuous on the reals; or, more simply still, \(\varphi(z)=\varphi(x)\). In both cases the real part of \(\varphi(z)\) is extremely discontinuous, while the imaginary part is determined in part by the real part.

This behavior, and that of the function \(f(z)\) as well, becomes completely clear once we introduce the notion of rank. We set \(z=x+iy\), \(\varphi(z)=X+iY\), and say that \(\varphi(z)\) has rank four, three, two, or one according as there are zero, one, two, or three linearly independent relations of the form
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
where the \(c\) are of course real numbers.

1) Suppose \(\varphi(z)\) \emph{has rank four}. Then there are at least four values of the linear basis, say \(z_1,z_2,z_3,z_4\), for which the determinant
\[
\begin{vmatrix}
x_1&x_2&x_3&x_4\\
y_1&y_2&y_3&y_4\\
X_1&X_2&X_3&X_4\\
Y_1&Y_2&Y_3&Y_4
\end{vmatrix}
\]
does not vanish. The equations
\[
\begin{aligned}
\alpha x_1+\beta x_2+\gamma x_3+\delta x_4&=a,\\
\alpha y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta y_4&=b,\\
\alpha X_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta X_4&=A,\\
\alpha Y_1+{}\cdot{}\ \cdot{}\ \cdot{}+\delta Y_4&=B
\end{aligned}
\]
therefore have a solution in real numbers \(\alpha,\cdots,\delta\), and we can approximate \(a,b,A,B\) arbitrarily closely by choosing \emph{rational} numbers \(\alpha,\beta,\gamma,\delta\). We also have:
\[
\alpha(X_1+iY_1)+\beta(X_2+iY_2)+\gamma(X_3+iY_3)+\delta(X_4+iY_4)
 =\varphi(\alpha z_1+\beta z_2+\gamma z_3+\delta z_4).
\]
Thus ``in general'' the solutions \(\varphi(z)\) are extremely discontinuous in the complex case too; the \emph{discontinuity values} of \(\varphi(z)\) in the neighborhood of \(z_0=a+ib\) \emph{form a two-dimensional linear manifold.}

2) Suppose \(\varphi(z)\) \emph{has rank three}. Then there are at least three systems of values of the linear basis, say \(z_1,z_2,z_3\), for which the determinant above has rank three. The values \(a,b,A,B\) that satisfy the relation
\[
c_1a+c_2b+c_3A+c_4B=0,
\]
and only those, can be approximated arbitrarily closely; the \emph{discontinuity values form a one-dimensional linear manifold determined by} \(z_0=a+ib\). \NFolio{10}{544}As the examples given show, this case can really occur.

3) Suppose \(\varphi(z)\) \emph{has rank two}. Since we can always choose two complex numbers \(z_1,z_2\) such that \(\begin{vmatrix}x_1&x_2\\ y_1&y_2\end{vmatrix}\ne0\), the relations have the form
\[
X=\lambda_1x+\lambda_2y;\qquad Y=\mu_1x+\mu_2y.
\]
But the resulting expression
\[
\varphi(z)=(\lambda_1x+\lambda_2y)+i\cdot(\mu_1x+\mu_2y)
\]
gives the most general \emph{continuous} solution of functional equation (1) over the complex numbers.

4) Suppose \(\varphi(z)\) \emph{has rank one}. This case cannot occur over the complex numbers; over the \emph{real} numbers it gives the \emph{continuous} solution \(\varphi(x)=C\cdot x\).

We now show that, when defined for all real and complex numbers, the \emph{solutions} \(f(z)\) \emph{of functional equations} (1) \emph{through} (4) can have \emph{only rank two or four}. Rank two gives only the two \emph{continuous} functions \(f(z)=z\) or \(\overline z\), as the special values \(f(1)=1\) and \(f(i)=\pm i\) show together with 3). Since rank one was already ruled out above, only rank three remains to be ruled out. So suppose that there is at least one relation
\[
c_1x+c_2y+c_3X+c_4Y=0,
\]
so that \(f(z)\) has rank three, or possibly lower; we show that this assumption always forces the latter case. Again, as the special values \(f(1)=1\) and \(f(i)=\pm i\) show, the relation becomes
\[
c_3(X-x)+c_4(Y\mp y)=0,
\]
where \(c_3\) and \(c_4\) do not both vanish. Suppose first, say, that \(c_4=0\). Now the relation \((X-x)=0\) means that a purely imaginary \(z\) corresponds to a purely imaginary \(f(z)\). Thus, for every real \(\mathfrak{y}\), we have \(f(i\mathfrak{y})=i\cdot\Yreal\), where \(\Yreal\) is again real. But from this we get
\[
f(i\mathfrak{y})=\pm i f(\mathfrak{y}),\quad\text{that also}\quad f(\mathfrak{y})=\pm\Yreal.
\]
Thus every real \(z\) corresponds to a real \(f(z)\) as well; and by the relation \((X-x)=0\Sic{62}\) all real values map to themselves. So we have only \(f(z)=z\) or \(\overline z\), and hence rank two after all. The argument is quite analogous if \(c_3=0\), \(c_4\ne0\).

Now suppose that \(c_3\) and \(c_4\) are both nonzero, so that the relation can be written in the form
\[
(Y\mp y)=c\cdot(X-x),
\]
with \(c\) \emph{real}, \NFolio{10}{545}nonzero, and finite. This means that for \(y=\pm cx\) we also have \(Y=c\cdot X\). Thus the functional equations give, for every real \(\mathfrak{x}\),
\[
f(\mathfrak{x}\cdot(1\pm ic))=\Xreal(1+ic)=f(\mathfrak{x})\cdot(1+i f(c)),
\]
where \(\Xreal\) is again real. By no. 1, however, the factor multiplying \(f(\mathfrak{x})\) cannot vanish identically, and division gives
\[
f(\mathfrak{x})=\Xreal(\sigma+i\tau),
\]
where \(\sigma\) and \(\tau\) are real and independent of \(\mathfrak{x}\) and \(\Xreal\). In particular, for \(\mathfrak{x}=1\) there is therefore also a real \(\mathfrak{X}_0\), and the condition \(1=\mathfrak{X}_0(\sigma+i\tau)\) shows that necessarily \(\tau=0\), so \(f(\mathfrak{x})=\sigma\cdot\Xreal\). Thus every real \(z\) corresponds to a real \(f(z)\) as well; or, if \(y=0\), then necessarily \(Y=0\). The linear relation for \emph{real} \(z\) now becomes \(X-x=0\);\srcfn{*)}{Here we use the fact that \(c\ne0\), so that neither \(c_3\) nor \(c_4\) vanishes, whereas before we used only \(c_4\ne0\); this is why the case in which one of the two vanishes had to be dealt with first.} every real value corresponds to itself. We have only \(f(z)=z\) or \(\overline z\), so the rank is indeed two. This rules out rank three in every case. But since---as the investigations in the first sections show---discontinuous solutions do in fact exist and so necessarily have rank four, we have by 1) the theorem: \emph{``All solutions \(f(z)\) of functional equations \textup{(1)} through \textup{(4)}---except for the continuous solutions \(f(z)=z\) or \(\overline z\)---are extremely discontinuous in both the real and the complex case.}\srcfn{**)}{Lebesgue shows, loc. cit., that the real and imaginary parts of \(f(z)\) are both ``nonmeasurable'' functions of \(x\) and \(y\); as the example at the beginning of no. 4, \(\varphi(z)=\varphi(x)+i(y+\varphi(x))\), shows, this does not yet imply extreme discontinuity in the complex case.}

\medskip
\noindent Erlangen, October 30, 1915.

\PaperStart{11}{1918}{Equations with a prescribed group}\NFolio{11}{221}
\relax
\begin{center}
{\Large\bfseries Equations with a prescribed group.\par}
\vspace{0.75em}
By\par
\vspace{0.75em}
Emmy Noether in Göttingen.\par
\vspace{1.5em}
Math. Ann. 78 (1918), pp. 221--229
\end{center}

\vspace{4em}

The problem of constructing equations with a prescribed group can be approached in two ways, which we can call, for short, the ``irrational'' or root-characterizing approach and the ``rational'' or coefficient-characterizing approach.

The ``irrational'' approach, which uses function theory and arithmetic, includes Kronecker's theorem that all abelian fields over the rational numbers are cyclotomic fields, and the corresponding theorems for relatively abelian fields over quadratic number fields. On the one hand, these theorems show that all abelian groups can be realized over these particular domains of rationality; on the other, they give the \emph{entire set} of equations and at the same time give a deeper insight into the structure of the number fields they define. But each theorem is confined to a particular domain of rationality; and each new domain of rationality calls for an entirely new treatment.

The ``rational'' approach, which works algebraically, rests on \protect\Example{43}Hilbert's irreducibility theorem, which lets us restrict ourselves to a parametric representation of the coefficients. This includes, for example, the existence of arbitrarily many equations with alternating group over any domain of rationality. Here, of course, we do not get the insight described above into the structure of the fields defined by the equations; but the advantage of this ``rational'' approach is that it proves that the groups can be realized over \emph{all domains of rationality at once}. Yet the parametric representations known so far do not in general give the entire set of equations.\srcfn{*)}{For \emph{solvable} equations, the parametric representation of the coefficients can be replaced by one of the roots. F. Mertens has recently given the most general representations of the roots for certain groups of degree 8: ``Gleichungen 8\textsuperscript{ten} Grades mit Quaternionengruppen'', Sitzb. d. Ak. d. Wiss., Wien, Abt. IIa, vol. 125, p. 735. As I learn from this note, G. Bucht had already given the most general expressions for the roots of equations of degrees 3 and 4 and of equations of degree 8 with the groups mentioned, using normal forms that can always be attained: ``Über einige algebraische Körper achten Grades'', Arkiv for Math., Astron. och Physik, vol. 6, no. 30. [Added in proof.]}

The following is a contribution to the ``rational'' approach; it gives \emph{sufficient conditions} for the \emph{existence of parametric representations that give the \emph{entire set} of equations with a prescribed group over an arbitrary domain of rationality}. \NFolio{11}{222}These conditions are that the \protect\Example{52}invariant field associated with the group---the Lagrangian genus domain---can be expressed rationally in terms of \emph{independent} functions in the domain, that it has a ``minimal basis''; or, in other words, that it is isomorphic to the field of all rational functions in $n$ indeterminates. As will be shown in \S~2, this holds, for example, for all groups that occur for equations of degrees 3 and 4. The actual construction and more detailed discussion of these equations of degrees 3 and 4 are in F. Seidelmann's dissertation\srcfn{*)}{Die Gesamtheit der kubischen und biquadratischen Gleichungen mit Affekt bei beliebigem Rationalitätsbereich. Erlangen 1916.}, an extract from which immediately follows this paper.

E. Fischer put the question of a minimal basis for Lagrangian genus domains to me independently of the connection just described---as I already mentioned in ``Fields and systems of rational functions'' (Math. Ann. 76)---and it prompted the present investigations.\srcfn{**)}{Cf. part 2 of the preliminary communication on ``Rationale Funktionenkörper'', Jahresb. d. d. Math. Vereinig., vol. 22, 1913.}

\par\Needspace{5.8\baselineskip}\begin{center}
\S~1.\\[0.75em]
\textbf{Sufficient conditions for the parametric representation.}
\end{center}\nopagebreak[4]

1. The possibility of reducing the construction of equations with a prescribed group to parametric representation follows from Hilbert's irreducibility theorem, which says this: Suppose the equation
\[
\begin{array}{@{}l@{\quad}l@{}}
(1)& \displaystyle f(x)=x^n+F_1(\lambda_1\cdots\lambda_r)x^{n-1}+\cdots+F_n(\lambda_1\cdots\lambda_r)=0
\end{array}
\]---where $F_i(\lambda_1\cdots\lambda_r)$ are rational functions of the independent parameters $\lambda_1\cdots\lambda_r$ with coefficients in a number field\srcfn{***)}{A more general domain of rationality could also take the place of the number field.} $\Omega$---has the group $\Gamma$ over the field $\Omega(\lambda_1\cdots\lambda_r)$ of all rational functions of $\lambda_1\cdots\lambda_r$ with coefficients in $\Omega$; then we can replace the parameters $\lambda$ by \NFolio{11}{223}arbitrarily many rational numbers in such a way that the resulting numerical equation
\[
\begin{array}{@{}l@{\quad}l@{}}
(2)& \displaystyle g(x)=x^n+a_1x^{n-1}+\cdots+a_n=0
\end{array}
\]
has exactly the group $\Gamma$ over $\Omega$. We will denote such a $g(x)$ more precisely by $g_\Gamma$.

The question now is whether \emph{such a parametric representation} (1) \emph{can be given that the resulting numerical equation} (2) \emph{runs through the \emph{entire set} of all $g_\Gamma$ as $\lambda_1\cdots\lambda_r$ run through all quantities in $\Omega$}---except those quantities in $\Omega$ that cause a reduction of the group.\srcfn{*)}{The occurrence of a double root of $g(x)=0$ is also to be counted here.} In other words, the nonlinear system of equations
\[
\begin{array}{@{}l@{\quad}l@{}}
(3)& \displaystyle F_1(\lambda_1\cdots\lambda_r)=a_1;\ \cdots\ F_n(\lambda_1\cdots\lambda_r)=a_n
\end{array}
\]
is to have a solution for every system of values $a_1\cdots a_n$ that corresponds to a $g_\Gamma$, and the solution must consist of quantities $\lambda_1\cdots\lambda_r$ in $\Omega$. Since the system of equations (3) is nonlinear, we must qualify from the outset the requirement that we get the \emph{entire set} of $g_\Gamma$ from \emph{one} parametric representation. For in such nonlinear systems there can always be singular systems of values $a_1\cdots a_n$ that satisfy an algebraic relation $H(a_1\cdots a_n)=0$ and for which \emph{no} solution exists\srcfn{**)}{This is to be worked out in general shortly in a paper on the ``Alternative bei nichtlinearen Gleichungssystemen.''}; the parametric representation (1) then fails, and a supplementary representation is needed. But in this case, as we shall see, the singular values of $a_1\cdots a_n$ can be characterized simply.

2. To find such a parametric representation, we make the further requirement that the $\lambda_i$ \emph{be, identically in the roots taken as indeterminates, natural irrationalities associated with the group}. By this we mean the following: if in (1) we replace the parameters $\lambda_1\cdots\lambda_r$ by suitably chosen \emph{rational} functions $\varphi_1(x)\cdots\varphi_r(x)$ of the indeterminates $x_1\cdots x_n$---with coefficients in $\Omega$---then (1) is to become
\[
\begin{array}{@{}l@{\quad}l@{}}
(4)& \displaystyle h(x)=x^n-\sigma_1(x)x^{n-1}+\sigma_2(x)x^{n-2}\cdots\pm\sigma_n(x)
\end{array}
\]---where $\sigma_1(x)\ldots\sigma_n(x)$ denote the elementary symmetric functions of $x_1\ldots x_n$; and $h(x)$ is to have the group $\Gamma$ over the domain of rationality $\Omega(\varphi_1(x),\ldots,\varphi_r(x))$ arising in this way from $\Omega(\lambda_1\ldots\lambda_r)$. The functions $\varphi_1(x)\ldots\varphi_r(x)$ are also to be algebraically independent, since the parameters are independent.

To make this requirement precise, we must clarify the connection between $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ and the group $\Gamma$. To do this we first determine the most general domain of rationality $K$ over which $h(x)$ becomes $h_\Gamma$. Let $\mathfrak L_\Gamma$ denote the field of all rational functions of $x_1\ldots x_n$ with rational coefficients that admit $\Gamma$---also called the ``Lagrangian genus domain'' \NFolio{11}{224}associated with $\Gamma$, or the invariant field of $\Gamma$---and $\Omega(\mathfrak L_\Gamma)$ the corresponding field formed by adjoining $\mathfrak L_\Gamma$ to $\Omega$. Thus $\mathfrak L_\Gamma$ is a divisor of the field $\mathfrak R(x_1\ldots x_n)$ of all rational functions of $x_1\ldots x_n$ with rational coefficients. By the definition of the group, then, the most general domain $K$ is given by \emph{any field that contains $\mathfrak L_\Gamma$ as a divisor and whose intersection with $\mathfrak R(x_1\ldots x_n)$ is exactly $\mathfrak L_\Gamma$}. Similarly, for every such domain $K$ that contains $\Omega$, the intersection with $\Omega(x_1\ldots x_n)$ is $\Omega(\mathfrak L_\Gamma)$. Now by our requirement $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ is such a domain $K$. In particular, then, the intersection of $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ with $\Omega(x_1\ldots x_n)$ is $\Omega(\mathfrak L_\Gamma)$; but since $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ is a divisor of $\Omega(x_1\ldots x_n)$, $\Omega(\varphi_1(x)\ldots\varphi_r(x))$ is exactly $\Omega(\mathfrak L_\Gamma)$. So the requirement is that the \emph{Lagrangian genus domain $\Omega(\mathfrak L_\Gamma)$ be formed by adjoining the algebraically independent functions $\varphi_1(x)\ldots\varphi_r(x)$ to $\Omega$}; we must then have $r=n$, since $\mathfrak L_\Gamma$ contains the $n$ algebraically independent elementary functions, while no more than $n$ functions can be algebraically independent. We will say that $\varphi_1(x)\ldots\varphi_n(x)$ form a \emph{minimal basis} of $\Omega(\mathfrak L_\Gamma)$, or that $\mathfrak L_\Gamma$ has a minimal basis with coefficients in $\Omega$.

3. What matters now is that this whole argument can be reversed, and so does give sufficient conditions\srcfn{*)}{The requirement in 2 goes beyond the one in 1, so the conditions need not be necessary.} for the parametric representation we are looking for. So suppose $\varphi_1(x)\ldots\varphi_n(x)$ is a minimal basis of $\Omega(\mathfrak L_\Gamma)$, and let $\Omega$ be the smallest field containing the coefficients of $\varphi_1(x)\ldots\varphi_n(x)$; $\Omega$ is then necessarily an algebraic number field, and may in particular be the field $\mathfrak R$ of all rational numbers. Since $\sigma_1(x),\ldots,\sigma_n(x)$ belong to $\Omega(\mathfrak L_\Gamma)$, we have identities in $x_1\ldots x_n$---where $F_i$ are rational functions of their arguments:
\[
\begin{array}{@{}l@{\quad}l@{}}
(5)& \displaystyle \sigma_1(x)=F_1(\varphi_1(x)\ldots\varphi_n(x));\quad \ldots;\quad \sigma_n(x)=F_n(\varphi_1(x)\ldots\varphi_n(x));
\end{array}
\]
conversely, $\varphi_1(x)\ldots\varphi_n(x)$, and hence also $\varphi(x)=\mu_1\varphi_1(x)+\cdots+\mu_n\varphi_n(x)$, depend algebraically on $\sigma_1(x)\ldots\sigma_n(x)$, as expressed by the equation, irreducible over $\Omega(\sigma_1(x)\ldots\sigma_n(x))$:
\[
\begin{array}{@{}l@{\quad}l@{}}
(6)& \displaystyle G(\varphi(x);\sigma_1(x)\ldots\sigma_n(x))=0.
\end{array}
\]
This is again an identity in the $x$.

By (5), the identity (6) becomes
\[
\begin{array}{@{}l@{\quad}l@{}}
(7)& \displaystyle G(\varphi(x);F_1(\varphi_1\ldots\varphi_n);\ldots F_n(\varphi_1\ldots\varphi_n)) =H(\varphi_1(x)\ldots\varphi_n(x))=0;
\end{array}
\]
and since $\varphi_1(x)\ldots\varphi_n(x)$ are algebraically independent, (7) holds identically not only in $x$ but also in the $\varphi_i$; that is, it holds identically in independent \emph{parameters} $\lambda$:
\[
\begin{array}{@{}l@{\quad}l@{}}
(8)& \displaystyle H(\lambda_1\ldots\lambda_n)=G(\mu_1\lambda_1+\cdots+\mu_n\lambda_n;F_1(\lambda_1\ldots\lambda_n);\ldots F_n(\lambda_1\ldots\lambda_n))=0.
\end{array}
\]
\NFolio{11}{225}From the identity (8) we can conclude that the equation
\[
\begin{array}{@{}l@{\quad}l@{}}
(9)& \displaystyle f(x)=x^n-F_1(\lambda_1\ldots\lambda_n)x^{n-1}+F_2(\lambda_1\ldots\lambda_n)x^{n-2}\ldots\pm F_n(\lambda_1\ldots\lambda_n)=0
\end{array}
\]
has \emph{the group} $\Gamma$ \emph{over} $\Omega(\lambda_1\ldots\lambda_n)$. For this identity shows that the rationally known $\lambda=\mu_1\lambda_1+\cdots+\mu_n\lambda_n$ is a function of the roots associated with $\Gamma$; but no function associated with a subgroup of $\Gamma$ can also be rationally known, as the substitution $\lambda_i=\varphi_i(x)$ shows; and the same substitution shows that $\lambda$ is distinct from all its conjugates. Moreover, if $\Omega^*$ is any number field containing $\Omega$, then $f(x)$ has \emph{the group} $\Gamma$ \emph{over} $\Omega^*(\lambda_1\ldots\lambda_n)$; for by 2, when we make the substitution $\lambda_i=\varphi_i(x)$, adjoining $\Omega^*$ does not reduce the group either.

It remains to show that $f(x)$ does indeed run through the \emph{entire set} of all $g_\Gamma$ in the qualified sense of 1. For this, note that by (5) the $F_i(\lambda)$ are algebraically independent functions of their arguments $\lambda$. The system of equations
\[
\begin{array}{@{}l@{\quad}l@{}}
(10)& \displaystyle F_1(\lambda_1\ldots\lambda_n)=-a_1;\quad F_2(\lambda_1\ldots\lambda_n)=a_2;\quad \ldots;\quad F_n(\lambda_1\ldots\lambda_n)=\pm a_n
\end{array}
\]
therefore has solutions for any system of values $a_1\ldots a_n$---except for the singular ones still to be specified. But for every system of values $a_1\ldots a_n$ that corresponds to a $g_\Gamma$ over $\Omega^*$, the corresponding $\lambda_i$, being natural irrationalities associated with the group\srcfn{*)}{Cf. also below!}, are \emph{quantities in} $\Omega^*$. Thus as $\lambda_1\ldots\lambda_n$ run through all systems of values, $g(x)$ runs through the entire set of equations (in the qualified sense); included in it is the \emph{entire set} of $g_\Gamma$, for which the corresponding \emph{values lie in} $\Omega^*$. Since conversely, by Hilbert's irreducibility theorem, values $\lambda$ in $\Omega^*$ ``in general'' also give equations $g_\Gamma$, we do indeed get, in the qualified sense of 1, \emph{from the parametric representation} (9) \emph{the entire set of all $g_\Gamma$ over $\Omega^*$}.

All that remains is to determine the singular systems of values for which the parametric representation fails. Write the functions of the minimal basis as quotients of numerators and denominators:
\[
\varphi_i(x)=\frac{\psi_i(x)}{\chi_i(x)}.
\]
On substituting these in the identities (5), let the identities become, without cancellation:
\[
\begin{array}{@{}l@{\quad}l@{}}
(11)& \displaystyle \sigma_k(x)=\frac{G_k(x)}{H_k(x)}\quad\text{or}\quad H_k(x)\cdot\sigma_k(x)=G_k(x),
\end{array}
\]
so that the product of all the $H_k(x)$ is divisible by the product \NFolio{11}{226}of all the denominators $\chi_i(x)$. For every system of roots $\alpha_1\ldots\alpha_n$ for which the product
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)\neq0,
\]
so that no denominator $\chi_i(\alpha)$ vanishes either, we can divide by $H_k(\alpha)$ in (11) and get
\[
\begin{array}{@{}l@{\quad}l@{}}
(12)& \displaystyle \sigma_k(\alpha)=\frac{G_k(\alpha)}{H_k(\alpha)}=F_k(\varphi_1(\alpha);\cdots\varphi_n(\alpha)),
\end{array}
\]
where the $\varphi_i(\alpha)$ take \emph{finite} values because their denominators do not vanish---and for equations $g_\Gamma$ they are quantities in $\Omega^*$. (12) gives the system of values that solves (10) once we choose the $\alpha_1\ldots\alpha_n$ so that $a_k=(-1)^k\sigma_k(\alpha)$.\srcfn{*)}{Solving the equation thus comes down to solving the system of independent functions:
\[
\varphi_1(\alpha_1\cdots\alpha_n)=\lambda_1;\quad \cdots;\quad \varphi_n(\alpha_1\cdots\alpha_n)=\lambda_n.
\]}

The only coefficient systems $a_k=(-1)^k\sigma_k(\alpha)$ that can be \emph{singular}, then, are those for which
\[
H_1(\alpha)\cdot H_2(\alpha)\cdots H_n(\alpha)=0,
\]
so that (11) reduces to $0=0$ instead of giving a representation. It must then be examined separately whether any of the singular $a_1\ldots a_n$ defined in this way correspond to equations $g_\Gamma$, and for which number fields.\srcfn{**)}{For example, as F. Seidelmann showed, loc. cit., it is only for the \emph{alternating} group of equations of degrees 3 and 4 that there are such equations---corresponding to singular systems of values---and then only over number fields $\Omega^*$ that contain the field of the cube roots of unity. In each case a simple supplementary representation can be given.} We can sum up in the following

\emph{Theorem:} \emph{If the Lagrangian genus domain associated with the group $\Gamma$ has a minimal basis}\srcfn{***)}{As soon as there is \emph{one} minimal basis there are arbitrarily many, which can be derived from the original one by birational transformations.} \emph{with coefficients in $\Omega$, then for every number field $\Omega^*$ containing $\Omega$, the \emph{entire set} of equations with the prescribed group $\Gamma$ over $\Omega^*$ can be constructed rationally by the parametric representation \textup{(9)}\Sic{67}---with the possible exception of those that are singular for the parametric representation, which can be given separately. The parameters are to run through all values in $\Omega^*$ that do not cause a reduction of the group. The construction is possible over any number field if the coefficient domain $\Omega$ of the minimal basis is the field $\mathfrak R$ of all rational numbers.}

Since by Hilbert's irreducibility theorem the dimension of the parameter manifold is not lowered by discarding those values in $\Omega^*$ \NFolio{11}{227}that cause a reduction of the group, we also have: \emph{From the existence of a minimal basis it follows that the manifold of equations with the group $\Gamma$ over $\Omega^*$ has the same dimension as that of equations without affect; the affect does not lower the dimension.}

\par\Needspace{5.8\baselineskip}\begin{center}
\S~2.\\[0.75em]
\textbf{Application to special equations.}
\end{center}\nopagebreak[4]

We now show that a minimal basis exists for all groups that occur for equations of degrees 3 and 4. First we show, quite generally, that for equations of the $n^{\text{th}}$ degree the problem can be reduced to one in $n-2$ indeterminates. The first reduction corresponds to the linear Tschirnhaus transformation that removes the next-to-highest term. We take $\varphi_1(x)=\sigma_1(x)$ as the first basis function and note that $\mathfrak L_\Gamma$ can be derived rationally from all the \emph{homogeneous} forms in $x_1\ldots x_n$ that admit $\Gamma$. Let $p(x_1\ldots x_n)$ be such a form. Then
\[
q(x)=p\left(x_1-\frac{\sigma_1(x)}{n};\cdots;x_n-\frac{\sigma_1(x)}{n}\right)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)
\]
also belongs to $\mathfrak L_\Gamma$, since it admits $\Gamma$, and moreover we have:
\[
p(x)\equiv p\left(x_i-\frac{\sigma_1(x)}{n}\right)\operatorname{mod}\sigma_1(x),
\]
or:
\[
p(x)=q(x)+\sigma_1(x)\cdot p_1(x),
\]
with $p_1(x)$ belonging to $\mathfrak L_\Gamma$ and, moreover, of lower degree than $p(x)$. Continuing in this way shows that all the homogeneous forms in $\mathfrak L_\Gamma$---and hence all rational functions in $\mathfrak L_\Gamma$---can be expressed rationally in terms of $\varphi_1(x)=\sigma_1(x)$ and the homogeneous forms
\[
q(x)=p\left(x_i-\frac{\sigma_1(x)}{n}\right)=p(y_i).
\]
But between these combinations $y_i$ there is the linear relation $\sum y_i=0$; \emph{the $q(x)$ thus depend on only $(n-1)$ arguments.}

The second reduction rests on the fact that the $q(x)$ are \emph{homogeneous} forms in their arguments. As the second basis function we take
\[
\varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)},\quad \text{where }\quad
\tau_3(x)=\sigma_3\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_3(y_i),\quad
\tau_2(x)=\sigma_2\left(x_i-\frac{\sigma_1(x)}{n}\right)=\sigma_2(y_i);
\]
so $\varphi_2(x)$ is a homogeneous rational function of degree one in $(n-1)$ arguments, \NFolio{11}{228}namely the $y_i$ with $\sum y_i=0$. Now using $\varphi_2(x)$ we can express all the $q(x)$ rationally in terms of the functions
\[
r(x)=\frac{q(x)}{\varphi_2(x)^\lambda}=\frac{q(x)\cdot\tau_2(x)^\lambda}{\tau_3(x)^\lambda}=\frac{p(y_i)\cdot\sigma_2(y_i)^\lambda}{\sigma_3(y_i)^\lambda},
\]
which also belong to $\mathfrak L_\Gamma$, where $\lambda$ denotes the degree of $q(x)$. Thus $r(x)$ is homogeneous of degree zero and so depends on only $(n-2)$ \emph{arguments}, the ratios $y_1:y_2:\cdots:y_n$ with $\sum y_i=0$. So $\mathfrak L_\Gamma$ can be expressed rationally in terms of $ \varphi_1(x)=\sigma_1(x);\ \varphi_2(x)=\frac{\tau_3(x)}{\tau_2(x)} $ and the \emph{field of all functions $r(x)$ in $\mathfrak L_\Gamma$ that depend on these $(n-2)$ arguments},\srcfn{*)}{For the equation of the $n^{\text{th}}$ degree with no second term,
\[
f(x)=x^n+a_2x^{n-2}+a_3x^{n-3}+\cdots+a_n=0,
\]
this second reduction corresponds to the substitution $y=\frac{x\cdot a_2}{a_3}$, which is always possible for $a_2\neq0$, $a_3\neq0$ and takes $f(x)$, up to a factor, into
\[
g(y)=y^n+\frac{a_2^3}{a_3^2}y^{n-2}+\frac{a_2^3}{a_3^2}y^{n-3}+\frac{a_4\cdot a_2^4}{a_3^4}y^{n-4}+\cdots+a_n\cdot\frac{a_2^n}{a_3^n}=0,
\]
an equation, then, with only $n-2$ parameters:
\[
g(y)=y^n+c\cdot y^{n-2}+c\cdot y^{n-3}+c_4y^{n-4}+\cdots+c_n=0.
\]} which gives the desired reduction.

For equations of degrees 3 and 4 this gives, in particular, a reduction to function fields in one and two arguments, respectively. But these always have a minimal basis, by the theorems of Lüroth and Castelnuovo.\srcfn{**)}{J. Lüroth: Beweis eines Satzes über rationale Kurven, Math. Ann. 9 (1875); G. Castelnuovo: Sulla razionalità delle involuzioni piane, Math. Ann. 44 (1893). For fields in more than two indeterminates a minimal basis need not exist, as F. Enriques showed by a counterexample, Rend. Acc. Linc., vol. 21, January 21, 1912.} In the case of \emph{one} indeterminate, the minimal basis can be derived by \emph{rational} operations, so in particular for $\mathfrak L_\Gamma$ it has only \emph{rational numbers as coefficients}. For two indeterminates, Castelnuovo's theorem might still leave us with a basis with coefficients in an algebraic number field $\Omega$; working it out (cf. F. Seidelmann, loc. cit.) shows that here too we get a basis with rational coefficients for every $\mathfrak L_\Gamma$. This can be seen almost without calculation: for the four-group we can choose such a basis with rational coefficients, namely
\[
\varphi_1(x)=\sigma_1(x);\quad \varphi_2(x)=\frac{v w}{u};\quad \varphi_3(x)=\frac{w\cdot u}{v};\quad \varphi_4(x)=\frac{u\cdot v}{w},
\]
where
\[
u=x_1+x_2-x_3-x_4;\quad v=x_1-x_2+x_3-x_4;\quad w=x_1-x_2-x_3+x_4;
\]
the alternating group becomes the cyclic group on the three basis functions $\varphi_2,\varphi_3,\varphi_4$, and each group of order eight becomes the symmetric group on two of these \NFolio{11}{229}functions. This gives a reduction to the groups of equations of degrees 3 and 2. But a basis with rational coefficients for the cyclic group was already known from Abel, though it was not stated as such.\srcfn{*)}{Cf. Weber Algebra (small edition), \S~93, formula (12).} This proves: \emph{The entire set of equations of degrees 3 and 4 with a prescribed group---with the possible exception of those that are singular for the parametric representation---can be constructed rationally by parametric representation over any domain of rationality; they form a manifold of the same dimension as that of equations without affect.}

Working it out (cf. F. Seidelmann, loc. cit.) shows that a supplementary representation is needed only for the alternating group in each degree over domains of rationality that contain the field of the cube roots of unity, while in all other cases the parametric representation gives the entire set without exception.

Let me add that a minimal basis is also known for all \emph{abelian groups}.\srcfn{**)}{E. Fischer: Die Isomorphie der Invariantenkörper der endlichen Abelschen Gruppen linearer Transformationen. Gött. Nachr. 1915, and Zur Theorie der endlichen Abelschen Gruppen. Math. Ann. 77 (1915).} Here, though, the coefficients of the basis are in the cyclotomic field derived from the group characters. So in this case we cannot get any new results for constructing equations with a prescribed group.

Göttingen, July 1916.

\PaperStart{12}{1918}{Invariants of arbitrary differential expressions}\Example{10}\NFolio{12}{37}
\providecommand{\bdelta}{\bar{\delta}}
\relax
\begin{center}
{\Large\bfseries Invariants of arbitrary differential expressions.\par}
\vspace{0.8em}
By\par
\vspace{0.8em}
Emmy Noether in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, pp. 37--44
\end{center}

\vspace{3em}
\begin{center}
Presented at the meeting of January 25, 1918, by F. Klein.
\end{center}

By a differential expression I mean a function \(f(x,dx)=f(x_1\ldots x_n;\,dx_1\ldots dx_n)\) of the \(n\) variables \(x_1\ldots x_n\) and their differentials \(dx_1\ldots dx_n\), assumed analytic in both sets of \(n\) arguments, but not necessarily real. I now take as my basis the group of all analytic transformations of the variables, with the corresponding group of all linear transformations of the differentials:
\srcnumdisplay{(1)}{%
x_i=x_i(y_1\ldots y_n);\qquad
dx_i=\sum\frac{\partial x_i}{\partial y_k}\,dy_k;\qquad
\delta x_i=\sum\frac{\partial x_i}{\partial y_k}\,\delta y_k,
}
\noindent under which \(f(x,dx)\) is to go over into \(g(y,dy)\). By an \emph{invariant} of \(f(x,dx)\) I mean an invariant under this group and under the group it induces on the higher differentials \(d^2x,d\delta x\ldots\) and on the derivatives of \(f(x,dx)\); that is, an (analytic) function \(J\) such that for \emph{arbitrary} \(f\), the following holds by (1), identically in the variables and in all the differentials that occur:
\[
\begin{aligned}
&J\!\left(f,\frac{\partial f}{\partial dx}\cdots
\frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}
\cdots dx,\delta x,d^2x,\ldots\right)\\
&\qquad =
J\!\left(g,\frac{\partial g}{\partial dy}\cdots
\frac{\partial^{\varrho+\sigma}g}{\partial y^\varrho\partial dy^\sigma}
\cdots dy,\delta y,d^2y\ldots\right)\srcfnmark{1)}.
\end{aligned}
\]
\srcfntext{1)}{Throughout, \(\displaystyle \frac{\partial^{\varrho+\sigma}f}{\partial x^\varrho\partial dx^\sigma}\) will be used as shorthand for
\[
\frac{\partial^{\varrho+\sigma}f}
{\partial x_{i_1}\ldots\partial x_{i_\varrho}\Sic{70}
 \partial dx_{k_1}\ldots\partial dx_{k_\sigma}},
\]
where the indices denote any of the numbers from \(1\) to \(n\).} An invariant of a simultaneous system of differential expressions is defined in exactly the same way. In particular, if such an invariant contains only first differentials \(dx,\delta x\) and only derivatives with respect to these differentials, not with respect to the variables, the fact that the variables appear in \NFolio{12}{38}the functions and in the linear transformation of the differentials does not come into play. These special invariants are invariants under the group of all linear transformations of the differentials \(dx,\delta x\) with indeterminate coefficients, and will be called \emph{projective} invariants of the simultaneous system.

Now for homogeneous quadratic differential forms, Christoffel (Crelle 70) and Ricci (Math. Annalen 54) set up a system of invariant formations such that all invariants are projective invariants of this simultaneous system. This reduces the questions of the entire set of invariants and of equivalence to questions of linear invariant theory, a result I would like to call the ``reduction theorem''. The complete system consists of countably infinitely many forms; but for invariants of each finite order \(\varrho\) (i.e., those that contain no derivatives with respect to the variables of order higher than \(\varrho\)) it consists of only finitely many forms.

I show here that the \emph{``reduction theorem'' holds} \emph{for arbitrary differential expressions}; again we have a complete system of countably infinitely many invariant formations, but only finitely many for each finite order. Whereas Christoffel and Ricci rely on eliminations that are hard to follow to generate the invariants and prove the reduction theorem, I generate the invariants directly by invariant differentiation and variation processes (the latter can be seen simply as differentiation with respect to other parameters). Following Lagrange (Mécanique analytique, part 2, sec. IV), Riemann (Werke XXII) and Lipschitz (Crelle 70, 72) developed the algorithm for these invariant differentiation processes for quadratic differential forms, but did not get as far as the reduction theorem. For the proof of the reduction theorem I use the ``normal coordinates'' Riemann introduced for quadratic forms (Werke XIII). They transform the extremals of the associated variational problem emanating from a point into straight lines, but they exist only for homogeneous differential expressions---\(f(x,\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(x,dx)\)\srcfn{1)}{It is easy to see that \(\varPhi(\varkappa)=\varkappa^c\), where \(c\) is any real or complex quantity.}. \NFolio{12}{39}The inhomogeneous case can, however, be reduced to this one.

\begin{center}
\textbf{I. Generation of invariants.}
\end{center}

The polars give a series of projective invariants of \(f(x,dx)\) that in general does not break off. Since the transformation of the differentials is linear, \(f(x,dx)=g(y,dy)\) also implies \(f(x,dx+\lambda\delta x)=g(y,dy+\lambda\delta y)\); expanding in \(\lambda\) gives the relations characteristic of invariance:
\srcnumdisplay{(2)}{%
\begin{gathered}
f(dx)=g(dy),\\
f_\delta=\sum\frac{\partial f(dx)}{\partial dx}\,\delta x
       =\sum\frac{\partial g(dy)}{\partial dy}\,\delta y,\\
\vdots\\
f_{\delta^\sigma}=
\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,\delta x^\sigma
=
\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,\delta y^\sigma,\\
\vdots
\end{gathered}
}

Applying a variation process \(\bdelta\) to each polar gives rise to a series of general invariants that does not break off:
\srcnumdisplay{(3)}{%
\begin{gathered}
\bdelta^\varrho f(x,dx)=\bdelta^\varrho g(y,dy),\\
\vdots\\
\bdelta^\varrho f_{\delta^\sigma}
=\bdelta^\varrho\sum\frac{\partial^\sigma f(dx)}{\partial dx^\sigma}\,
\delta x^\sigma
=\bdelta^\varrho\sum\frac{\partial^\sigma g(dy)}{\partial dy^\sigma}\,
\delta y^\sigma,\\
\vdots\\[0.2em]
(\varrho=0,1,2\ldots\ldots).
\end{gathered}
}
From relations (2) and (3) we can read off, using (1), the transformation laws for the derivatives of \(f(x,dx)\), though we will not need to do so here. By taking linear combinations of the invariants (3), we can now get the ``normal form of the \(\varrho\)th variation'', which occurs for \(\varrho=1\) in Lagrange and for \(\varrho=2\) in Riemann, and which is characterized by the elimination of the mixed differentials of order \((\varrho+1)\): \(d^\varrho\delta\), \(d^{\varrho-1}\delta^2\ldots\). For this normal form we get:
\srcnumdisplay{(4)}{%
\begin{gathered}
\varOmega_1=\delta f(dx)-d f_\delta(dx),\\
\varOmega_2=\delta^2 f-\delta d f_\delta+\frac12 d^2 f_{\delta^2},\\
\vdots\\
\varOmega_\varrho=\delta^\varrho f-\delta^{\varrho-1}d f_\delta
+\frac12\delta^{\varrho-2}d^2 f_{\delta^2}
+\cdots+\frac{(-1)^\varrho}{\varrho!}\,d^\varrho f_{\delta^\varrho},\\
\vdots
\end{gathered}
}

By extending an approach of Riemann's, we can go from the invariants (4) to invariants that contain only first differentials; I will call these invariants ``basic functions''. Indeed, if in \(\varOmega_1\) \NFolio{12}{40}we replace the differentials by derivatives, \(\varOmega_1=0\) (identically in \(\delta x\)) gives exactly the Lagrange equations of the variational problem associated with $ f\!\left(\frac{dx}{dt}\right) $. I now impose the invariant condition that the direction \((d+\lambda\delta)\) satisfy these Lagrange equations:
\srcnumdisplay{(5)}{%
\begin{gathered}
\varOmega_1(d+\lambda\delta)=
\bdelta f(dx+\lambda\delta x)
-(d+\lambda\delta)f_{\bdelta}(dx+\lambda\delta x)=0,\\
(\text{identically in }\bdelta x),
\end{gathered}
}
\noindent from which, by the substitution \(\bdelta=d+\lambda\delta\), we get for \emph{homogeneous} \(f(dx)\) the further relation:
\srcnumdisplay{(6)}{%
(d+\lambda\delta)f(dx+\lambda\delta x)=0,
}
\noindent except in the case of homogeneity of degree one. In that case (6) is to be added as a new condition, since then the system of equations (5) gives only \((n-1)\) independent conditions. Equating to zero the coefficients of the zeroth, first, and second powers of \(\lambda\) in (5), or in (5) and (6), thus gives three invariant systems of equations \(\varphi=0\), \(\psi=0\), \(\chi=0\) (identically in \(\bdelta x\)), which let us express \(d^2x,d\delta x,\delta^2x\) in terms of first differentials. The further invariant systems of equations
\srcnumdisplay{(7)}{%
\begin{gathered}
d^\sigma\varphi=0,\qquad d^\sigma\psi=0,\qquad
d^\sigma\chi=0,\qquad d^{\sigma-1}\delta\chi=0,\\
d^{\sigma-2}\delta^2\chi=0\ldots\delta^\sigma\chi=0
\qquad(\sigma=0,1,2\ldots)
\end{gathered}
}
\noindent are then just enough to express all higher differentials in terms of first differentials\srcfn{1)}{Only the linear form \(\sum A_i\,dx_i\) needs special treatment, since here the system of equations (5) contains no second differentials.}. The functions (4), together with the invariant system of equations (7), thus lead to basic functions \([\varOmega_\varrho]\) that contain only first differentials, with \([\varOmega_1]\) vanishing identically.

Similarly, from the differential \(\delta h(dx,\delta x)\) of a basic function \(h\), (7) lets us derive another basic function, which I will call the ``covariant derivative'' \([h^{(1)}]\) of \(h\); in general let \([h^{(\sigma)}]\) denote the covariant derivative of \([h^{(\sigma-1)}]\). These two processes thus lead to a doubly infinite array of basic functions:
\srcnumdisplay{(8)}{%
\begin{array}{cccccc}
[\varOmega_2], & [\varOmega_2^{(1)}], & [\varOmega_2^{(2)}] & \ldots
& [\varOmega_2^{(\nu)}] & \ldots\\
\vdots &&&&&\\
{}[\varOmega_\varrho], & [\varOmega_\varrho^{(1)}], & \ldots & \ldots
& [\varOmega_\varrho^{(\nu)}] & \ldots\\
\vdots & \vdots &&& \vdots&
\end{array}
}

It \NFolio{12}{41}turns out, moreover, that the left sides of the equations that express the higher differentials in terms of the first are cogredient with the first differentials (i.e., they undergo the same linear transformations). So if we introduce these left sides \(p,q,r\ldots\) in place of the higher differentials as arguments of the invariant, then apart from the derivatives it depends only on quantities cogredient with one another. The construction of the functions (8) described above comes down simply to introducing these new quantities; each invariant becomes a sum of invariants, and we pick out the one that contains just \(dx,\delta x\), and not \(p,q,r\ldots\).

I will show that, under the homogeneity assumption---$f(\varkappa\cdot dx)=\varPhi(\varkappa)\cdot f(dx)$---the \emph{basic functions} (8) \emph{exhaust the complete system we are looking for}.

\begin{center}
\textbf{II. Normal coordinates, equivalence, and the reduction theorem.}
\end{center}

I arrive at normal coordinates by integrating the variational problem associated with \(f\!\left(\frac{dx}{dt}\right)\):
\srcnumdisplay{(9)}{%
\begin{gathered}
\varOmega_1=\delta f\!\left(\frac{dx}{dt}\right)
-\frac{d}{dt}f_\delta\!\left(\frac{dx}{dt}\right)=0
\quad(\text{identically in }\delta x),\\
\frac{d}{dt}f\!\left(\frac{dx}{dt}\right)=0
\quad(\text{as a consequence or additional condition}).
\end{gathered}
}
Because \(f(dx)\) is assumed homogeneous, this system of equations is unchanged by the parameter substitution \(t=\varkappa\cdot\tau\); so if by (9) we express \(\frac{d^\varrho x_i}{dt^\varrho}\) as a function \(\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right)\) of the first derivatives, then \(\varphi_\varrho^{(i)}\) is homogeneous of degree \(\varrho\):
\srcnumdisplay{(10)}{%
\varphi_\varrho^{(i)}\!\left(\varkappa\cdot\frac{dx}{dt}\right)
=\varkappa^\varrho\Sic{71}\varphi_\varrho^{(i)}\!\left(\frac{dx}{dt}\right).
}
Now if in integrating (9) we prescribe at \(t=t_0\) the initial values $ x=(x)_0,\ \frac{dx}{dt}=\left(\frac{dx}{dt}\right)_0 $, and set
\srcnumdisplay{(11)}{%
u_i=(t-t_0)\left(\frac{dx_i}{dt}\right)_0,
}
\noindent ---where the parameter \((t-t_0)\), by virtue of \(f\!\left(\frac{dx}{dt}\right)=\mathrm{const.}\), is proportional to the ``length \NFolio{12}{42}of the extremal''---then, by (10), expansion in powers of \((t-t_0)\) gives:
\srcnumdisplay{(12)}{%
x_i-(x_i)_0=u_i+\frac12\varphi_2^{(i)}(u)+\cdots+
\frac{1}{\varrho!}\varphi_\varrho^{(i)}(u)+\cdots.
}
This expansion can be seen as a transformation of variables \(x_i=x_i(u)\), where the quantities \(u\) are just the Riemannian normal coordinates. Thus by (11) and (12) these coordinates transform the extremals through \((x_0)\) into straight lines. Moreover, any transformation of variables \(x=x(y)\) corresponds by (11) to a \emph{linear} transformation \(u=u(v)\) of the associated normal coordinates. The coefficients depend only on the arbitrary system of values \((x)_0\), so the differentials \(du,\delta u\) undergo the same transformation as the \(u\) themselves.

Let (12) take \(f(x,dx)\) to \(F(u,du)\); expanding in powers of the \(u\), we have:
\srcnumdisplay{(13)}{%
F(u,du)=F_0(u,du)+F_1(u,du)+\cdots+\Sic{72}F_\varrho(u,du)+\cdots,
}
\noindent where \(F_\varrho(u,du)\) is a homogeneous form of degree \(\varrho\) in \(u\). Since the transformation \(u=u(v)\) is linear, by \(F(u,du)=G(v,dv)\) the individual homogeneous parts also go over into the corresponding parts:
\srcnumdisplay{(14)}{%
F_\varrho(u,du)=G_\varrho(v,dv).
}
So if we choose any fixed, constant system of values for \((x)_0\), then (13) and (14) show that equivalence of \(f(dx)\) and \(g(dy)\) amounts to equivalence of the associated systems of functions \(F_\varrho(u,du)\) under \emph{linear} transformation. Moreover, the \(F_\varrho(u,du)\), or the corresponding \(F_\varrho(\delta u,du)\), are invariants of \(f(dx)\) taken at \(x=(x)_0\), and indeed form a complete system of basic functions for this point \(x=(x)_0\). For we have:
\[
F_\varrho(\delta u,du)=\frac1{\varrho!}\sum
\frac{\partial^\varrho F_\varrho}{\partial \delta u^\varrho}\Sic{73}\,\delta u^\varrho;
\qquad
\frac{\partial^\varrho F_\varrho}{\partial \delta u^\varrho}
=\left(\frac{\partial^\varrho F(du)}{\partial u^\varrho}\right)_0;
\]
and by (12) this last derivative can be expressed in terms of derivatives of \(f(dx)\) taken at \(x=(x)_0\), just as the corresponding derivative of \(G(dv)\) can be expressed in terms of derivatives of \(g(dy)\). By
\[
\left(\frac{\partial^{\varrho+\sigma}F(du)}
{\partial u^\varrho\partial du^\sigma}\right)_0
=
\frac{\partial^{\varrho+\sigma}F_\varrho(\delta u,du)}
{\partial\delta u^\varrho\partial du^\sigma},
\]
\NFolio{12}{43}every invariant of \(f(dx)=F(du)\) taken at \(x=(x)_0\) is also a projective invariant of the \(F_\varrho(\delta u,du)\)\Sic{74}, once we replace the higher differentials by the quantities cogredient with \(dx,\delta x\), namely \(p,q,r\ldots\). But we can treat \((x)_0\) as a parameter; to every invariant at \(x=(x)_0\) there corresponds an invariant of \(f(dx)\), if we just replace \((x)_0\) by \(x\) again. If, then, the \(F_\varrho(\delta u,du)\) become invariants \(\varPsi_\varrho(\delta x,dx)\) taken at \(x=(x)_0\)---at \(x=(x)_0\), \(du,\delta u\) go over into \(dx,\delta x\)---then the \(\varPsi_\varrho\) themselves form the basic functions of a complete system. It remains to express this system of basic functions in terms of explicit invariants of \(f(dx)\), namely the functions (8). We can see that this is possible from the way these functions are generated by differentiation. For the terms of highest order, these processes reduce to simple polar processes, and a transformation analogous to the Clebsch–Gordan series expansion, together with induction to deal with the terms left aside, proves the assertion. For invariants of a simultaneous system, the covariant derivatives of the other differential expressions must be added to the basic functions (8), as we see by introducing the normal coordinates associated with \(f(dx)\) into those expressions.

Thus \(f(dx)\) and \(g(dy)\) are equivalent---a question we had reduced to (14)---exactly when the \(\varPsi_\varrho\), or the functions (8), are equivalent under linear transformation of the differentials. No special integrability conditions are needed, as we see from the possibility of reducing the question to (14). This proves the \emph{reduction theorem in all its parts}. In particular, we also see that the identical vanishing of the series of functions \([\varOmega_2],[\varOmega_3]\ldots[\varOmega_\varrho]\ldots\) is necessary and sufficient for \(f(dx)\) to be transformable into an expression with constant coefficients.

Finally, if we start from a subgroup instead of the group of all analytic transformations, the group of the associated linear transformations of the \(u\) becomes a subgroup of the projective group as well. The invariants of \(f(dx)\) are again invariants of the functions (8) under linear transformation, but now under this subgroup. Thus by homogenizing we can reduce the case of \emph{nonhomogeneous functions} \(f(dx)\) to the affine group; the complete \NFolio{12}{44}system can be derived here from the functions (8) formed for one more variable.

The special case of quadratic forms, and more generally of forms of degree \(p\), follows from the reduction theorem: here the system of functions breaks off with \([\varOmega_2]\), or in general with \([\varOmega_p]\), and its covariant derivatives, since all the later basic functions are projective invariants of these. This explains the special position of Riemann's curvature form \([\varOmega_2]\) for quadratic forms. The question of equivalence of quadratic forms, or of forms of degree \(p\), thus comes down to the equivalence of \([\varOmega_2]\), or of \([\varOmega_2]\ldots[\varOmega_p]\), and their covariant derivatives under linear transformation; and the identical vanishing of \([\varOmega_2]\Sic{77}\), or of \([\varOmega_2]\ldots[\varOmega_p]\), is necessary and sufficient for transformation into forms with constant coefficients. For quadratic forms this is one of the best-known results.

A fuller account is to appear shortly in Math. Annalen.
\PaperStart{13}{1918}{Invariant variational problems}\NFolio{13}{235}

\relax
\begin{center}
{\Large\bfseries Invariant variational problems.\par}
\vspace{0.6em}
(For F. Klein on the fiftieth anniversary of his doctorate.)\par
\vspace{0.6em}
By\par
\vspace{0.8em}
\textbf{Emmy Noether} in Göttingen.\par
\vspace{1.5em}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1918, pp. 235--257
\end{center}

\vspace{3em}
\begin{center}
Presented by F. Klein at the meeting of July 26, 1918\srcfn{1)}{The final version of the manuscript was submitted only at the end of September.}.
\end{center}

This paper is about \protect\Example{107}variational problems that admit a continuous group (in Lie's sense); the consequences for the associated differential equations find their most general expression in the theorems stated in \S~1 and proved in the following sections. Much more precise statements can be made about these differential equations arising from variational problems than about arbitrary differential equations admitting a group, which are the subject of Lie's investigations. So what follows rests on combining the methods of the formal \protect\Example{108}calculus of variations with those of Lie's theory of groups. For special groups and variational problems this combination of methods is not new; I mention Hamel and Herglotz for special finite groups, and Lorentz and his students (for example, Fokker), Weyl, and Klein for special infinite groups\srcfn{2)}{Hamel: Math. Ann. vol. 59 and Zeitschrift f. Math. u. Phys. vol. 50. Herglotz: Ann. d. Phys. (4) vol. 36, especially \S~9, p. 511. Fokker, Verslag d. Amsterdamer Akad., January 27, 1917. For the rest of the literature cf. Klein's second note: Göttinger Nachrichten July 19, 1918.\par A paper by Kneser (Math. Zeitschrift vol. 2) that has just appeared sets up invariants by a similar method.}. In particular, Klein's second note and the present work have influenced each other, \NFolio{13}{236}and on this I refer to the closing remarks of Klein's note.

\section*{\S~1. Preliminaries and formulation of the theorems.}

All functions that occur below are assumed to be analytic, or at least continuous and continuously differentiable a finite number of times, and single-valued in the domain under consideration.

A ``transformation group'', as we know, is a system of transformations such that for every transformation there is an inverse in the system, and the composition of any two transformations of the system is again in it. The group is called a \emph{finite continuous} group \(\G_\varrho\) if its transformations are covered by a most general transformation that depends analytically on \(\varrho\) \emph{essential} parameters \(\eps\) (i.e., the \(\varrho\) parameters must not be expressible as \(\varrho\) functions of fewer parameters). An \emph{infinite continuous} group \(\G_{\infty\varrho}\) is similarly one whose most general transformations depend on \(\varrho\) essential arbitrary functions \(p(x)\) and their derivatives, analytically or at least continuously and with finitely many continuous derivatives. Between the two stands the group that depends on infinitely many parameters but not on arbitrary functions. Finally, a \emph{mixed group} is one that depends both on arbitrary functions and on parameters\srcfn{1)}{In ``Grundlagen für die Theorie der unendlichen kontinuierlichen Transformationsgruppen'' [Foundations of the theory of infinite continuous transformation groups] (Ber. d. K. Sächs. Ges. der Wissensch. 1891) [cited as ``Grundlagen''], Lie defines an infinite \protect\Example{58}continuous group as a transformation group whose transformations are given by the most general solutions of a system of partial differential equations, provided these solutions do not depend on just a finite number of parameters. This gives one of the types indicated above that differ from the finite group; conversely, the limiting case of infinitely many parameters need not satisfy a system of differential equations.}.

Let \(x_1,\ldots,x_n\) be independent variables, and \(u_1(x),\ldots,u_\mu(x)\) dependent functions of them. If we subject the \(x\) and \(u\) to the transformations of a group, then, since the transformations are assumed invertible, there must again be exactly \(n\) independent quantities among the transformed quantities---\(y_1,\ldots,y_n\); let the remaining quantities, which depend on these, be denoted by \(v_1(y),\ldots,v_\mu(y)\). The transformations can also involve derivatives of the \(u\) \NFolio{13}{237}with respect to the \(x\), that is, \(\frac{\p u}{\p x},\ \frac{\p^2u}{\p x^2},\ \cdots\)\srcfn{1)}{I leave out the indices---wherever possible, including in sums---so, for example, I write \(\frac{\p^2u}{\p x^2}\) for \(\frac{\p^2u_\alpha}{\p x_\beta\p x_\gamma}\), and so on.}. A function is called an \emph{invariant} of the group if the following relation holds:
\[
P\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)
 =
P\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right).
\]
In particular, then, an integral \(I\) is an invariant of the group if the following relation holds:
\begin{equation}
\begin{aligned}
I&=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\frac{\p^2u}{\p x^2},\cdots\right)d x\\
 &=\int\!\cdots\!\int f\!\left(y,v,\frac{\p v}{\p y},\frac{\p^2v}{\p y^2},\cdots\right)d y,\srcfnmark{2)}
\end{aligned}
\tag{1}
\end{equation}
\srcfntext{2)}{I write \(d x,d y\) for short in place of \(d x_1\ldots d x_n,d y_1\ldots d y_n\).} with integration over an \emph{arbitrary} real \(x\)-domain and the corresponding \(y\)-domain\srcfn{3)}{All arguments \(x,u,\eps,p(x)\) that occur in the transformations are assumed real, while the coefficients may be complex. But since the final results are \emph{identities} in the \(x,u\), the parameters, and the arbitrary functions, they hold for complex values too, as long as all functions that occur are assumed analytic. A large part of the results can, incidentally, be established without integrals, so for that part the restriction to the reals is unnecessary even in the proof. The arguments at the end of \S~2 and the beginning of \S~5, on the other hand, do not seem to go through without integrals.}.

On the other hand, for an arbitrary integral \(I\), not necessarily invariant, I form the first variation \(\delta I\) and transform it according to the rules of the calculus of variations by integrating by parts. As we know, once we take \(\delta u\) and all its derivatives that occur to vanish at the boundary but to be otherwise arbitrary, we get:
\begin{equation}
\delta I=\int\!\cdots\!\int \delta f\,d x
=\int\!\cdots\!\int\left(\sum\psi_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)\delta u_i\right)d x,
\tag{2}
\end{equation}
where \(\psi\) denotes the \emph{Lagrange expressions}, that is, the left sides of the Lagrange equations of the associated variational problem \(\delta I=0\). To this integral relation there corresponds an \emph{identity} without integrals in \(\delta u\) and its derivatives, which we get by writing down the boundary terms too. As integration by parts shows, these boundary terms are integrals of \emph{divergences}, that is, of expressions
\[
\Div A=\frac{\p A_1}{\p x_1}+\cdots+\frac{\p A_n}{\p x_n},
\]
\NFolio{13}{238}where \(A\) is linear in \(\delta u\) and its derivatives. Thus we have:
\begin{equation}
\sum\psi_i\,\delta u_i=\delta f+\Div A.
\tag{3}
\end{equation}
In particular, if \(f\) contains only \emph{first} derivatives of the \(u\), then for a single integral the identity (3) is the same as what Heun calls the ``central Lagrange equation'':
\begin{equation}
\sum \psi_i\,\delta u_i
=\delta f-\frac{d}{d x}\left(\sum\frac{\p f}{\p u_i'}\,\delta u_i\right),
\qquad \left(u_i'=\frac{d u_i}{d x}\right),
\tag{4}
\end{equation}
while for the \(n\)-fold integral (3) becomes:
\begin{equation}
\sum\psi_i\,\delta u_i
=
\delta f
-\frac{\p}{\p x_1}\left(\sum\frac{\p f}{\p \left(\frac{\p u_i}{\p x_1}\right)}\,\delta u_i\right)
-\cdots
-\frac{\p}{\p x_n}\left(\sum\frac{\p f}{\p \left(\frac{\p u_i}{\p x_n}\right)}\,\delta u_i\right).
\tag{5}
\end{equation}
For the single integral and \(\varkappa\) derivatives of the \(u\), (3) is given by:
\begin{equation}
\begin{aligned}
\sum\psi_i\,\delta u_i
={}&\delta f
-\frac{d}{d x}\Bigg\{\sum\left(
\binom{1}{1}\frac{\p f}{\p u_i^{(1)}}\delta u_i
+\binom{2}{1}\frac{\p f}{\p u_i^{(2)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{1}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-1)}
\right)\Bigg\}\\
&+\frac{d^2}{d x^2}\Bigg\{\sum\left(
\binom{2}{2}\frac{\p f}{\p u_i^{(2)}}\delta u_i
+\binom{3}{2}\frac{\p f}{\p u_i^{(3)}}\delta u_i^{(1)}
+\cdots+
\binom{\varkappa}{2}\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i^{(\varkappa-2)}
\right)\Bigg\}\\
&+\cdots
+(-1)^\varkappa\frac{d^\varkappa}{d x^\varkappa}
\left\{\sum\binom{\varkappa}{\varkappa}
\frac{\p f}{\p u_i^{(\varkappa)}}\delta u_i\right\};
\end{aligned}
\tag{6}
\end{equation}
and a corresponding identity holds for the \(n\)-fold integral. In particular, \(A\) contains \(\delta u\) up to the \((\varkappa-1)\)th derivative. That (4), (5), (6) do indeed define the \protect\Example{64}Lagrange expressions \(\psi_i\) follows because the combinations on the right eliminate all higher derivatives of \(\delta u\), while relation (2), to which integration by parts leads \emph{uniquely}, is also satisfied.

We are now concerned with the following two theorems:

I. \emph{If the integral \(I\) is invariant under a \(\G_\varrho\), then \(\varrho\) linearly independent combinations of the Lagrange expressions are divergences---conversely, this implies the invariance of \(I\) under a \(\G_\varrho\). The theorem still holds in the limiting case of infinitely many parameters.}

II. \emph{If the integral \(I\) is invariant under a \(\G_{\infty\varrho}\) in which the arbitrary functions occur up to the \(\sigma\)th derivative, then there are \(\varrho\) identities relating the Lagrange expressions and their derivatives up to order \(\sigma\); the converse holds here too}\srcfn{1)}{For certain trivial exceptions cf. \S~2, second note.}.

For \NFolio{13}{239}mixed groups the statements of both theorems hold; so there are both dependencies and divergence relations independent of them.

If we pass from these identities to the associated variational \emph{problem}, that is, if we set \(\psi=0\)\srcfn{2)}{Somewhat more generally, we can also set \(\psi_i=T_i\); cf. \S~3, first note.}, then in the one-dimensional case---where the divergence becomes a total differential---Theorem I asserts the existence of \(\varrho\) first integrals, though there can be nonlinear dependences among them\srcfn{3)}{Cf. the end of \S~3.}; in the multidimensional case we get the divergence equations that lately have often been called ``conservation laws''. Theorem II says that \(\varrho\) of the Lagrange equations follow from the others.

The simplest example for Theorem II---without the converse---is Weierstrass's parametric representation. Here, as we know, with homogeneity of degree one the integral is invariant when we replace the independent variable \(x\) by an arbitrary function of \(x\) and leave the \(u\) unchanged \((y=p(x);\ v_i(y)=u_i(x))\). So \emph{one} arbitrary function occurs, but without derivatives; and to this corresponds the familiar linear relation among the Lagrange expressions themselves: $ \sum \psi_i\,\frac{d u_i}{d x}=0. $ Another example is the physicists' ``general theory of relativity''; here we have the group of \emph{all} transformations of the \(x\): \(y_i=p_i(x)\), while the \(u\) (denoted by \(g_{\mu\nu}\) and \(q\)) undergo the transformations this induces on the coefficients of a quadratic and a linear differential form, transformations that contain the first derivatives of the arbitrary functions \(p(x)\). To these correspond the well-known \(n\) dependencies between the Lagrange expressions and their first derivatives\srcfn{4)}{Cf., for example, Klein's account.}.

If, in particular, we specialize \NFolio{13}{240}the group by allowing no derivatives of the \(u(x)\) in the transformations and also requiring the transformed independent quantities to depend only on the \(x\), not on the \(u\), then (as is shown in \S~5) the invariance of \(I\) implies the relative invariance of \(\sum\psi_i\delta u_i\)\srcfn{1)}{That is, \(\sum \psi_i\delta u_i\) acquires a factor under transformation.} and likewise that of the divergences in Theorem I, once the parameters are subjected to suitable transformations. It follows also that the first integrals mentioned above admit the group. For Theorem II we likewise get the relative invariance of the left sides of the dependencies combined by means of the arbitrary functions; and as a consequence we get a function that admits the group and whose divergence vanishes identically---the one that in the physicists' theory of relativity connects the dependencies and the energy theorem\srcfn{2)}{Cf. Klein's second note.}. Finally, Theorem II also gives in group-theoretic form the proof of a related assertion of Hilbert's about the failure of proper energy theorems in ``general relativity''. With these further remarks, Theorem I contains all the theorems about first integrals known in mechanics and so on, whereas Theorem II can be called the widest possible group-theoretic generalization of the ``general theory of relativity''.

\section*{\S~2. Divergence relations and dependencies.}

Let \(\G\) be a continuous group---finite or infinite. We can always arrange that the zero values of the parameters \(\eps\) or of the arbitrary functions \(p(x)\) correspond to the identity transformation\srcfn{3)}{Cf., for example, Lie, ``Grundlagen'', p. 331. When we are dealing with arbitrary functions, the particular values \(a^\sigma\) of the parameters are to be replaced by fixed functions \(p^\sigma,\ \frac{\p p^\sigma}{\p x},\ \cdots\); and correspondingly the values \(a^\sigma+\eps\) by \(p^\sigma+p(x),\ \frac{\p p^\sigma}{\p x}+\frac{\p p}{\p x}\), and so on.}. So the most general transformation has the form:
\[
y_i=A_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=x_i+\varDelta x_i+\cdots,\qquad
v_i(y)=B_i\!\left(x,u,\frac{\p u}{\p x},\cdots\right)=u_i+\varDelta u_i+\cdots,
\]
where \(\varDelta x_i,\varDelta u_i\) denote the terms of lowest degree in \(\eps\), or in \(p(x)\) and its derivatives; we will assume they are \emph{linear} \NFolio{13}{241}in these. As will be seen later, this is no restriction on generality.

Suppose now that the integral \(I\) is an invariant under \(\G\), so that relation (1) holds. Then in particular \(I\) is invariant also under the infinitesimal transformation in \(\G\):
\[
y_i=x_i+\varDelta x_i;\qquad v_i(y)=u_i+\varDelta u_i,
\]
for which relation (1) becomes:
\begin{equation}
\begin{aligned}
0=\varDelta I
&=\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y\\
&\qquad-\int\!\cdots\!\int f\!\left(x,u(x),\frac{\p u}{\p x},\cdots\right)d x,
\end{aligned}
\tag{7}
\end{equation}
where the first integral is to be taken over the \(x+\varDelta x\)-domain corresponding to the \(x\)-domain. But this integration can also be turned into one over the \(x\)-domain, by the transformation valid for infinitesimal \(\varDelta x\):
\begin{equation}
\begin{aligned}
\int\!\cdots\!\int f\!\left(y,v(y),\frac{\p v}{\p y},\cdots\right)d y
&=\int\!\cdots\!\int f\!\left(x,v(x),\frac{\p v}{\p x},\cdots\right)d x\\
&\quad+\int\!\cdots\!\int \Div(f\cdot \varDelta x)\cdot d x.
\end{aligned}
\tag{8}
\end{equation}
So if in place of the infinitesimal transformation \(\varDelta u\) we introduce the variation
\begin{equation}
\bd u_i=v_i(x)-u_i(x)=\varDelta u_i-\sum\frac{\p u_i}{\p x_\lambda}\varDelta x_\lambda,
\tag{9}
\end{equation}
then (7) and (8) become:
\begin{equation}
0=\int\!\cdots\!\int\{\bd f+\Div(f\cdot\varDelta x)\}d x.
\tag{10}
\end{equation}
\par The right side is the familiar formula for simultaneous variation of the dependent and independent variables. Since (10) holds when we integrate over any \emph{arbitrary} domain, the integrand must vanish identically; Lie's differential equations for the invariance of \(I\) thus become the relation:
\begin{equation}
\bd f+\Div(f\cdot\varDelta x)=0.
\tag{11}
\end{equation}
Expressing \(\bd f\) here in terms of the Lagrange expressions according to (3), we get:
\begin{equation}
\sum\psi_i\bd u_i=\Div B\qquad (B=A-f\cdot\varDelta x);
\tag{12}
\end{equation}
and this relation, for every \emph{invariant} integral \(I\), is \NFolio{13}{242}an identity in all the arguments that occur. It is the form of Lie's differential equations for \(I\) that we were looking for\srcfn{1)}{(12) becomes \(0=0\) in the trivial case---which can occur only if \(\varDelta x,\varDelta u\) also depend on derivatives of the \(u\)---when \(\Div(f\cdot\varDelta x)=0,\ \bd u=0\); these infinitesimal transformations must therefore always be split off from the groups, and only the number of the remaining parameters or arbitrary functions is to be counted in the statements of the theorems. Whether the remaining infinitesimal transformations still always form a group must be left undecided.}.

Suppose first that \(\G\) is a \emph{finite continuous group} \(\G_\varrho\). Since by assumption \(\varDelta u\) and \(\varDelta x\) are linear in the parameters \(\eps_1,\ldots,\eps_\varrho\), by (9) the same holds for \(\bd u\) and its derivatives; so \(A\) and \(B\) are linear in the \(\eps\). If I therefore put
\[
B=B^{(1)}\eps_1+\cdots+B^{(\varrho)}\eps_\varrho;\qquad
\bd u=\bd u^{(1)}\eps_1+\cdots+\bd u^{(\varrho)}\eps_\varrho,
\]
where \(\bd u^{(1)},\ldots\) are functions of \(x,u,\frac{\p u}{\p x},\cdots\), the desired \protect\Example{13}divergence relations follow from (12):
\begin{equation}
\sum\psi_i\bd u_i^{(1)}=\Div B^{(1)};\ldots\qquad
\sum\psi_i\bd u_i^{(\varrho)}=\Div B^{(\varrho)}.
\tag{13}
\end{equation}
\emph{Thus} \(\varrho\) \emph{linearly independent combinations of the Lagrange expressions are divergences}; linear independence follows because, by (9), \(\bd u=0,\ \varDelta x=0\) would imply \(\varDelta u=0,\ \varDelta x=0\), hence a dependence among the infinitesimal transformations. But by hypothesis no such dependence holds for any parameter value; otherwise the \(\G_\varrho\) recovered by integrating the infinitesimal transformations would depend on fewer than \(\varrho\) essential parameters. The other possibility, \(\bd u=0,\ \Div(f\varDelta x)=0\), was excluded. These arguments still hold in the limiting case of infinitely many parameters.

Now let \(\G\) be an \emph{infinite continuous group} \(\G_{\infty\varrho}\); again \(\bd u\) and its derivatives, and so also \(B\), are linear in the arbitrary functions \(p(x)\) and their derivatives\srcfn{2)}{The converse shows that we lose no generality by assuming the \(p\) independent of the \(u,\frac{\p u}{\p x},\cdots\).}. On substituting the values of \(\bd u\), still independently of (12), let us write:
\[
\sum\psi_i\bd u_i
=\sum_{\lambda,i}\psi_i\left\{
a_i^{(\lambda)}(x,u,\ldots)p^{(\lambda)}(x)
+b_i^{(\lambda)}(x,u,\ldots)\frac{\p p^{(\lambda)}}{\p x}
+\cdots+c_i^{(\lambda)}(x,u,\ldots)
\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}\right\}.
\]
Now \NFolio{13}{243}by the identity
\[
\varphi(x,u,\ldots)\frac{\p^\tau p(x)}{\p x^\tau}
=(-1)^\tau\cdot\frac{\p^\tau\varphi}{\p x^\tau}\cdot p(x)
\quad \bmod \text{ divergences},
\]
we can proceed as in integration by parts and replace the derivatives of \(p\) by \(p\) itself and by divergences that are linear in \(p\) and its derivatives. We thus get:
\begin{equation}
\begin{aligned}
\sum\psi_i\bd u_i\Sic{80}
={}&\sum_\lambda\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}\Sic{81}+\Div\varGamma,
\end{aligned}
\tag{14}
\end{equation}
and in conjunction with (12):
\begin{equation}
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}p^{(\lambda)}
=\Div(B-\varGamma).
\tag{15}
\end{equation}
I now form the \(n\)-fold integral of (15) over any domain, and choose the \(p(x)\) to vanish at the boundary together with all the derivatives that occur in \((B-\varGamma)\). Since the integral of a divergence reduces to a boundary integral, the integral of the left side of (15) vanishes too for arbitrary \(p(x)\) that need only vanish at the boundary along with sufficiently many derivatives. We infer in the usual way that the integrand vanishes for every \(p(x)\), giving the \(\varrho\) relations:
\begin{equation}
\sum\left\{
(a_i^{(\lambda)}\psi_i)-\frac{\p}{\p x}\bigl(b_i^{(\lambda)}\psi_i\bigr)
+\cdots+(-1)^\sigma
\frac{\p^\sigma}{\p x^\sigma}\bigl(c_i^{(\lambda)}\psi_i\bigr)
\right\}=0\qquad(\lambda=1,2\ldots\varrho).
\tag{16}
\end{equation}
\emph{These are the dependencies we were looking for between the Lagrange expressions and their derivatives when \(I\) is invariant under} \(\G_{\infty\varrho}\). Linear independence is seen as above, since the converse leads back to (12) and since we can again infer the finite transformations from the infinitesimal ones, as is worked out in more detail in \S~4. Thus for a \(\G_{\infty\varrho}\) there are always \(\varrho\) arbitrary functions\Sic{82} already in the infinitesimal transformations. From (15) and (16) it follows also that \(\Div(B-\varGamma)=0\).

If, for a ``mixed group'', we accordingly take \(\varDelta x\) and \(\varDelta u\) to be linear in the \(\eps\) and the \(p(x)\), then by setting the \(p(x)\) to zero in one case and the \(\eps\) in the other we see that both the divergence relations (13) and the dependencies (16) hold.

\section*{\S~3. The converse in the case of the finite group.}

To prove the converse, \NFolio{13}{244}we must first go through essentially the same arguments in reverse order. If (13) holds, then by multiplying by the \(\eps\) and adding we get (12), and by identity (3) we get from it the relation: $ \bd f+\Div(A-B)=0. $ If therefore we put \(\varDelta x=\frac{1}{f}\cdot(A-B)\), we have arrived at (11); integration finally gives (7): \(\varDelta I=0\), so \(I\) is invariant under the \protect\Example{46}infinitesimal transformation determined by \(\varDelta x,\varDelta u\). Here \(\varDelta u\) is determined by \(\varDelta x\) and \(\bd u\) by (9), and \(\varDelta x\) and \(\varDelta u\) are \emph{linear} in the parameters. Now \(\varDelta I=0\) implies in the familiar way the invariance of \(I\) under the finite transformations that arise by integrating the simultaneous system:
\begin{equation}
\frac{d x_i}{d t}\Sic{83}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i;\qquad
\left(\begin{array}{l}
x_i=y_i\Sic{84}\\
u_i=v_i
\end{array}
\quad\text{for }t=0\right).
\tag{17}
\end{equation}
These finite transformations contain \(\varrho\) parameters \(a_1\ldots a_\varrho\Sic{85}\), namely the combinations \(t\eps_1,\ldots,t\eps_\varrho\). The hypothesis that there are to be \(\varrho\) and only \(\varrho\) linearly independent divergence relations (13) also implies that the finite transformations always form a group as long as they do not contain the derivatives \(\frac{\p u}{\p x}\). Otherwise at least one infinitesimal transformation produced by Lie's bracket process would not be a linear combination of the other \(\varrho\); and since \(I\) admits this transformation too, there would be more than \(\varrho\) linearly independent divergence relations. Or this infinitesimal transformation would have the special form \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\), but then, contrary to hypothesis, \(\varDelta x\) or \(\varDelta u\) would depend on derivatives. Whether this case can occur when derivatives do appear in \(\varDelta x\) or \(\varDelta u\) must be left undecided. In that case we must add to the \(\varDelta x\) determined above all the functions \(\varDelta x\) for which \(\Div(f\cdot\varDelta x)=0\) in order to recover the group property; but as agreed, the extra parameters that come in this way are not to be counted. \emph{This proves the converse}.

The converse also shows that \(\varDelta x\) and \(\varDelta u\) can indeed be assumed \emph{linear} in the parameters. For if \(\varDelta u\) and \(\varDelta x\) were forms of higher degree in \(\eps\), then the linear independence of the power products of the \(\eps\) would give just the same sort of \NFolio{13}{245}relations (13), only more of them. By the converse, these imply invariance of \(I\) under a group whose infinitesimal transformations contain the parameters \emph{linearly}. If this group is to contain exactly \(\varrho\) parameters, there must be linear dependences among the divergence relations originally derived from the terms of higher degree in \(\eps\).

Note also that when \(\varDelta x\) and \(\varDelta u\) contain derivatives of the \(u\) as well, the finite transformations may depend on infinitely many derivatives of the \(u\). For in this case, when we integrate (17), determining $ \frac{d^2x_i}{d t^2},\ \frac{d^2u_i}{d t^2} $ leads to $ \varDelta\!\left(\frac{\p u}{\p x_\varkappa}\right) =\frac{\p\,\varDelta u}{\p x_\varkappa} -\sum\limits_\lambda\frac{\p u}{\p x_\lambda} \frac{\p\,\varDelta x_\lambda}{\p x_\varkappa}, $ so that in general the number of derivatives of \(u\) grows at each step. Here is one example:
\[
f=\frac12 u'^2,\qquad
\psi=-u'',\qquad
\psi\cdot x=\frac{d}{d x}(u-u'x);\qquad
\bd u=x\cdot\eps,
\]

\[
\varDelta x=\frac{-2u}{u'^2}\eps;\qquad
\varDelta u=\left(x-\frac{2u}{u'}\right)\cdot\eps.
\]
Finally, since the Lagrange expressions of a divergence vanish identically, the converse shows this too: If \(I\) admits a \(\G_\varrho\), then every integral that differs from \(I\) only by a boundary integral, i.e., an integral of a divergence, also admits a \(\G_\varrho\) with the same \(\bd u\), whose infinitesimal transformations will in general contain derivatives of the \(u\). Thus, for instance, corresponding to the example above, $ f^*=\frac12\left\{u'^2-\frac{d}{d x}\left(\frac{u^2}{x}\right)\right\} $ admits the infinitesimal transformation \(\varDelta u=x\eps,\ \varDelta x=0\), whereas the infinitesimal transformations corresponding to \(f\) contain derivatives of the \(u\).

If we pass to the variational \emph{problem}, i.e., set \(\psi_i=0\)\srcfn{1)}{\(\psi_i=0\), or somewhat more generally \(\psi_i=T_i\), where the \(T_i\) are new functions added to the problem, are called ``field equations'' in physics. In the case \(\psi_i=T_i\), the identities (13) become the equations \(\Div B^{(\lambda)}=\sum T_i\bd u_i^{(\lambda)}\Sic{89}\), which physicists also call conservation laws.}, then (13) becomes the equations: $ \Div B^{(1)}=0,\ldots,\ \Div B^{(\varrho)}=0, $ which are often called ``conservation laws''. In the one-dimensional case this gives: $ B^{(1)}=\mathrm{const};\ldots,\ B^{(\varrho)}=\mathrm{const}; $ and here by (6) the \(B\) contain derivatives of the \(u\) of order at most \((2\varkappa-1)\), provided \(\varDelta u\) and \(\varDelta x\) contain no derivatives of higher order than the \(\varkappa\)th derivatives that occur in \(f\). Since in general \(\psi\) contains \NFolio{13}{246}derivatives of order \(2\varkappa\)\srcfn{1)}{Provided \(f\) is nonlinear in the \(\varkappa\)th derivatives.}, we have the \emph{existence of} \(\varrho\) \emph{first integrals}. The same \(f\) as above shows that there can be nonlinear dependences among them. To the linearly independent \(\varDelta u=\eps_1,\ \varDelta x=\eps_2\) correspond the linearly independent relations: $ u''=\frac{d}{d x}u';\ u''\cdot u'=\frac12\frac{d}{d x}(u')^2; $ while there is a nonlinear dependence between the first integrals \(u'=\mathrm{const.};\ u'^2=\mathrm{const.}\). This is the elementary case in which \(\varDelta u,\varDelta x\) contain no derivatives of the \(u\)\srcfn{2)}{Otherwise we also have \(u'^\lambda=\mathrm{const.}\) for every \(\lambda\), corresponding to:
\[
u''\cdot (u')^{\lambda-1}=\frac1\lambda\frac{d}{d x}(u')^\lambda.
\]}.

\section*{\S~4. The converse in the case of the infinite group.}

First I show that the assumption that \(\varDelta x\) and \(\varDelta u\) are linear is no restriction. Here this follows even without the converse, from the fact that \(\G_{\infty\varrho}\) depends formally on \(\varrho\) \emph{and only} \(\varrho\)\Sic{90} arbitrary functions. Indeed, in the nonlinear case the number of arbitrary functions would increase on composing the transformations, since the terms of lowest order are added. For suppose, for example, that
\[
\begin{aligned}
y&=A\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\\
&=x+\sum a(x,u,\ldots)p^\nu
+b(x,u,\ldots)p^{\nu-1}\frac{\p p}{\p x}
+c\,p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2+\cdots
+d\left(\frac{\p p}{\p x}\right)^\nu+\cdots,
\end{aligned}
\]
where \(p^\nu=(p^{(1)})^{\nu_1}\ldots(p^{(\varrho)})^{\nu_\varrho}\), and similarly \(v=B\!\left(x,u,\frac{\p u}{\p x},\cdots;p\right)\). Composing with \(z=A\!\left(y,v,\frac{\p v}{\p y},\cdots;q\right)\), we get for the terms of lowest order:
\[
z=x+\sum a(p^\nu+q^\nu)+
b\left\{p^{\nu-1}\frac{\p p}{\p x}+q^{\nu-1}\frac{\p q}{\p x}\right\}
+c\left\{p^{\nu-2}\left(\frac{\p p}{\p x}\right)^2
+q^{\nu-2}\left(\frac{\p q}{\p x}\right)^2\right\}+\cdots.
\]
If any coefficient other than \(a\) and \(b\) is nonzero, so that a term $ p^{\nu-\sigma}\left(\frac{\p p}{\p x}\right)^\sigma +q^{\nu-\sigma}\left(\frac{\p q}{\p x}\right)^\sigma $ actually occurs for \(\sigma>1\), it cannot be written as a derivative of a \emph{single} function or as a power product of such a derivative; \NFolio{13}{247}the number of arbitrary functions has therefore increased, contrary to the hypothesis. If all the coefficients apart from \(a\) and \(b\) vanish, then, depending on the values of the exponents \(\nu_1\ldots\nu_\varrho\), the second term is the derivative of the first (as it always is, for example, for a \(\G_{\infty1}\)), so that we do indeed have linearity; or else the number of arbitrary functions increases here too. --- So, because of the \emph{linearity} of the \(p(x)\), the infinitesimal transformations satisfy a system of linear partial differential equations; and since they have the group property, they form an ``infinite group of infinitesimal transformations'' by Lie's definition (Grundlagen, \S~10).

The \emph{converse} now follows much as it did for the finite group. If the dependencies (16) hold, multiplying by \(p^{(\lambda)}(x)\) and adding gives, by the identity (14): $ \sum\psi_i\bd u_i=\Div\varGamma; $ and from this, as in \S~3, we determine \(\varDelta x\) and \(\varDelta u\) and get the invariance of \(I\) under these infinitesimal transformations, which do indeed depend linearly on \(\varrho\) arbitrary functions and their derivatives up to order \(\sigma\). That these infinitesimal transformations are sure to form a group if they do not contain derivatives \(\frac{\p u}{\p x},\cdots\) follows as in \S~3: otherwise \emph{more} arbitrary functions would occur on composition, whereas by assumption there are to be only \(\varrho\) dependencies (16). So they form an ``infinite group of infinitesimal transformations''. But such a group (Grundlagen, Theorem VII, p. 391) consists of the most general infinitesimal transformations of a certain ``infinite group \(\G\) of finite transformations'' in Lie's sense, which it defines. Every finite transformation is in this case generated from infinitesimal ones (Grundlagen, \S~7)\srcfn{1)}{It follows in particular that the group \(\G\) generated by the infinitesimal transformations \(\varDelta x,\varDelta u\) of a \(\G_{\infty\varrho}\) is again \(\G_{\infty\varrho}\). For \(\G_{\infty\varrho}\) contains no infinitesimal transformations other than \(\varDelta x,\varDelta u\) that depend on arbitrary functions, and it cannot contain any depending on parameters and independent of these either, since it would otherwise be a mixed group. But from what precedes, the finite transformations are determined by the infinitesimal ones.}, and so arises by integrating the simultaneous system:
\[
\frac{d x_i}{d t}=\varDelta x_i;\qquad
\frac{d u_i}{d t}=\varDelta u_i\quad
\left(\begin{array}{l}
x_i=y_i\\
u_i=v_i
\end{array}
\quad\text{for }t=0\right)\Sic{92},
\]
though it may be necessary to let the arbitrary \(p(x)\) depend \NFolio{13}{248}on \(t\) as well. So \(\G\) \emph{does in fact depend on} \(\varrho\) \emph{arbitrary functions}; if, in particular, it is enough to take \(p(x)\) independent of \(t\), then this dependence is analytic in the arbitrary functions \(q(x)=t\cdot p(x)\)\srcfn{1)}{The question whether the latter case always occurs was raised by Lie in another form (Grundlagen, \S~7 and end of \S~13).}. If derivatives \(\frac{\p u}{\p x},\cdots\) occur, it may be necessary to add infinitesimal transformations \(\bd u=0,\ \Div(f\cdot\varDelta x)=0\) before drawing the same conclusions.

Following an example of Lie's (Grundlagen, \S~7), let me give a fairly general case in which we can get as far as explicit formulas that show at the same time that the derivatives of the arbitrary functions occur up to order \(\sigma\); here, then, the converse is complete. These are groups of infinitesimal transformations to which there corresponds the group of \emph{all} transformations of the \(x\), together with transformations of the \(u\) ``induced'' by them. That is, the transformations of the \(u\) are such that \(\varDelta u\) and consequently \(u\) depend on no arbitrary functions other than those that occur in \(\varDelta x\); we further assume that the derivatives \(\frac{\p u}{\p x},\cdots\) do not occur in \(\varDelta u\). Thus we have:
\[
\varDelta x_i=p^{(i)}(x);\qquad
\varDelta u_i=
\sum_{\lambda=1}^{n}\left\{
a^{(\lambda)}(x,u)p^{(\lambda)}
+b^{(\lambda)}\frac{\p p^{(\lambda)}}{\p x}
+\cdots+
c^{(\lambda)}\frac{\p^\sigma p^{(\lambda)}}{\p x^\sigma}
\right\}.
\]
Since the infinitesimal transformation \(\varDelta x=p(x)\) generates every transformation \(x=y+g(y)\) with arbitrary \(g(y)\), we can in particular choose \(p(x)\) to depend on \(t\) in such a way as to generate the one-parameter group:
\srcnumdisplay[3.8em]{(18)}{%
x_i=y_i+t\cdot g_i(y),
}
\noindent which at \(t=0\) becomes the identity and at \(t=1\) becomes the \(x=y+g(y)\) we are looking for. Differentiation of (18) gives:
\begin{equation}
\frac{d x_i}{d t}=g_i(y)=p^{(i)}(x,t),
\tag{19}
\end{equation}
where \(p(x,t)\) is determined from \(g(y)\) by inverting (18); and conversely (18) follows from (19) by the condition \(x_i=y_i\) at \(t=0\), which determines the integral uniquely. By (18) we can replace the \(x\) in \(\varDelta u\) by the ``constants of integration'' \(y\) and by \(t\); the derivatives of the \(g(y)\) then occur up to exactly order \(\sigma\), since in $ \frac{\p p}{\p x}=\sum\frac{\p g}{\p y_\varkappa}\frac{\p y_\varkappa}{\p x} $ we express \(\frac{\p y}{\p x}\) in terms of \(\frac{\p x}{\p y}\), \NFolio{13}{249}and in general replace \(\frac{\p^\sigma p}{\p x^\sigma}\) by its value in terms of $ \frac{\p g}{\p y},\cdots,\frac{\p x}{\p y},\cdots\frac{\p^\sigma x}{\p y^\sigma} $. The system of equations for determining the \(u\) is thus:
\[
\frac{d u_i}{d t}
=
F_i\!\left(g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},u,t\right),
\qquad (u_i=v_i\ \text{for }t=0),
\]
in which only \(t\) and \(u\) are variables, while the \(g(y),\ldots\) belong to the coefficient domain, so integration gives:
\[
u_i=v_i+
B_i\!\left(v,g(y),\frac{\p g}{\p y},\cdots\frac{\p^\sigma g}{\p y^\sigma},t\right)_{t=1},
\]
that is, transformations that \emph{depend on exactly} \(\sigma\) \emph{derivatives of the arbitrary functions}. By (18), the identity is included for \(g(y)=0\); and the group property follows because the procedure gives \emph{every} transformation \(x=y+g(y)\), which uniquely determines the induced transformation of the \(u\), thus exhausting the group \(\G\).

The converse also shows in passing that it is no restriction to assume that the arbitrary functions depend only on the \(x\), not on the \(u,\frac{\p u}{\p x},\cdots\). In the latter case, besides the \(p^{(\lambda)}\), the terms \(\frac{\p p^{(\lambda)}}{\p u},\ \frac{\p p^{(\lambda)}}{\p\frac{\p u}{\p x}},\cdots\) would occur in the identity (14), and so in (15) too. If we then successively take the \(p^{(\lambda)}\) to be of degrees zero, one, \(\ldots\) in \(u,\frac{\p u}{\p x},\cdots\), with arbitrary functions of \(x\) as coefficients, we again get dependencies (16), only in greater number. By the converse above, however, combining them with arbitrary functions depending only on \(x\) takes us back to the earlier case. In the same way we see that mixed groups correspond to the simultaneous occurrence of dependencies and divergence relations independent of them\srcfn{1)}{As in \S~3, it follows here too from the converse that besides \(I\), any integral \(I^*\) differing from it by an integral of a divergence also admits an infinite group with the same \(\bd u\), though \(\varDelta x\) and \(\varDelta u\) will in general contain derivatives of the \(u\). Einstein introduced such an integral \(I^*\) in the general theory of relativity to put the energy theorems in a simpler form. I give the infinitesimal transformations that this \(I^*\) admits, following the notation of Klein's second note exactly. The integral \(I=\int\!\ldots\!\int K\,d\omega=\int\!\ldots\!\int \mathfrak{K}\,d S\) admits the group of \emph{all} transformations of the \(w\) and the group induced on the \(g_{\mu\nu}\); to this correspond the dependencies ((30) in Klein):
\[
\sum \mathfrak{K}_{\mu\nu}g_\tau^{\mu\nu}
+2\sum\frac{\p g^{\mu\sigma}\mathfrak{K}_{\mu\tau}}{\p w^\sigma}\Sic{94}=0.
\]
Now \(I^*=\int\!\ldots\!\int \mathfrak{K}^*\,d S\), where \(\mathfrak{K}^*=\mathfrak{K}+\Div\), so that \(\mathfrak{K}_{\mu\nu}^*=\mathfrak{K}_{\mu\nu}\), where \(\mathfrak{K}_{\mu\nu}^*,\mathfrak{K}_{\mu\nu}\) denote the respective Lagrange expressions. So the listed dependencies are also dependencies for \(\mathfrak{K}_{\mu\nu}^*\); and after multiplying by \(p^\tau\) and adding, we get, by reversing the rearrangements made with the product rule:
\[
\sum \mathfrak{K}_{\mu\nu}p^{\mu\nu}
+2\Div\!\left(\sum g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau\right)=0,
\]

\[
\delta\mathfrak{K}^*+\Div\!\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)=0.
\]
Comparison with Lie's differential equation \(\delta\mathfrak{K}^*+\Div(\mathfrak{K}^*\varDelta w)=0\) gives:
\[
\varDelta w^\sigma=\frac1{\mathfrak{K}^*}\cdot\left(\sum 2g^{\mu\sigma}\mathfrak{K}_{\mu\tau}p^\tau
-\frac{\p\mathfrak{K}^*}{\p g^{\mu\nu}_{\sigma}}p^{\mu\nu}\right)\Sic{95},
\qquad
\varDelta g^{\mu\nu}=p^{\mu\nu}+\sum g^{\mu\nu}_{\sigma}\varDelta w^\sigma,
\]
as the infinitesimal transformations admitted by \(I^*\). These infinitesimal transformations thus depend on the first and second derivatives of the \(g^{\mu\nu}\) and contain the arbitrary \(p\) up to the first derivative.}.

\section*{\S~5. Invariance of the individual components of the relations.}

If we specialize the group \(\G\) to the simplest, commonly \NFolio{13}{250}considered case by allowing no derivatives of the \(u\) in the transformations and by letting the transformed independent variables depend only on the \(x\), not on the \(u\), we can infer the invariance of individual parts of the formulas. First, the usual argument gives the invariance of $ \int\!\ldots\!\int\left(\sum\psi_i\delta u_i\right)d x; $ hence the relative invariance of \(\sum\psi_i\delta u_i\)\srcfn{1)}{That is, \(\sum \psi_i\delta u_i\) acquires a factor under transformations, which in algebraic invariant theory has always been called relative invariance.}, with \(\delta\) denoting any variation. On the one hand, we have:
\[
\delta I
=\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)\Sic{97}d y.
\]
On the other hand, if \(\delta u,\delta\frac{\p u}{\p x},\cdots\) vanish at the boundary, then the corresponding \(\delta v,\delta\frac{\p v}{\p y},\cdots\) also vanish at the boundary because of the linear, homogeneous transformation of the \(\delta u,\delta\frac{\p u}{\p x},\cdots\); we have:
\[
\int\!\cdots\!\int \delta f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x,
\]

\[
\int\!\cdots\!\int \delta f\!\left(y,v,\frac{\p v}{\p y},\cdots\right)d y
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y.
\]
Consequently, for \(\delta u,\delta\frac{\p u}{\p x},\cdots\) vanishing at the boundary:
\[
\int\!\cdots\!\int\left(\sum\psi_i(u,\ldots)\delta u_i\right)d x
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)d y
\]

\[
=
\int\!\cdots\!\int\left(\sum\psi_i(v,\ldots)\delta v_i\right)
\left|\frac{\p y_i}{\p x_\varkappa}\right|d x.
\]
If in the third integral we express \(y,v,\delta v\) in terms of \(x,u,\delta u\) and \NFolio{13}{251}set it equal to the first, we have a relation:
\[
\int\!\cdots\!\int\left(\sum\chi_i(u,\ldots)\delta u_i\right)d x=0,
\]
for \(\delta u\) vanishing at the boundary but otherwise arbitrary. As we know, this implies that the integrand vanishes for arbitrary \(\delta u\); \emph{so, identically in} \(\delta u\), \emph{we have the relation}:
\[
\sum\psi_i(u,\ldots)\delta u_i
=
\left|\frac{\p y_i}{\p x_\varkappa}\right|
\left(\sum\psi_i(v,\ldots)\delta v_i\right),
\]
\emph{which asserts the relative invariance of} \(\sum\psi_i\delta u_i\) \emph{and hence the invariance of} $ \int\!\cdots\!\int\left(\sum\psi_i\delta u_i\right)d x $\srcfn{1)}{These arguments fail if \(y\) also depends on the \(u\), because then \(\delta f\left(y,v,\frac{\p v}{\p y},\cdots\right)\) also contains terms \(\sum\frac{\p f}{\p y}\delta y\), so the rearrangement in terms of divergences does not lead to the Lagrange expressions. They likewise fail if we allow derivatives of the \(u\); for then the \(\delta v\) become linear combinations of \(\delta u,\delta\frac{\p u}{\p x},\cdots\), leading to an identity \(\int\!\ldots\!\int(\sum\chi_i(u,\ldots)\delta u)\,dx=0\) only after a further rearrangement in terms of divergences, so that again the Lagrange expressions do not occur on the right.\par By the converse, asking whether the invariance of \(\int\!\ldots\!\int(\sum\psi_i\delta u_i)d x\) already implies the existence of divergence relations is the same as asking whether it implies the invariance of \(I\) under a group that need not give the same \(\varDelta u,\varDelta x\), but does give the same \(\bd u\). In the special case of a single integral with only first derivatives in \(f\), for a finite group we can infer the existence of first integrals from the invariance of the Lagrange expressions (cf., e.g., Engel, Gött. Nachr. 1916, p. 270).}.

To apply this to the divergence relations and dependencies we have derived, we must first show that the \(\bd u\) derived from the \(\varDelta u,\varDelta x\) actually satisfies the transformation laws for the variation \(\delta u\), provided only that the parameters or arbitrary functions in \(\bd v\) are chosen to be those for the conjugate group of infinitesimal transformations in \(y,v\). Let \(\frakT_q\) denote the transformation that takes \(x,u\) to \(y,v\), and \(\frakT_p\) an infinitesimal transformation in \(x,u\). Its conjugate in \(y,v\) is then given by \(\frakT=\frakT_q\frakT_p\frakT_q^{-1}\), where the parameters or arbitrary functions \(r\) \NFolio{13}{252}are thus determined from \(p\) and \(q\). In formulas this reads:
\[
\frakT_p:\ \xi=x+\varDelta x(x,p),\qquad u^*=u+\varDelta u(x,u,p),
\]

\[
\frakT_q:\ y=A(x,q),\qquad v=B(x,u,q),
\]

\[
\frakT_q\frakT_p:\ \eta=A(x+\varDelta x(x,p),q),\quad
v^*=B(x+\varDelta x(p),\,u+\varDelta u(p),q).
\]
From this we get \(\frakT_r=\frakT_q\frakT_p\frakT_q^{-1}\), that is,
\[
\eta=y+\varDelta y(r);\qquad v^*=v+\varDelta v(r),
\]
by using the inverse of \(\frakT_q\) to regard the \(x\) as functions of the \(y\) and retaining only the infinitesimal terms. We thus have the identity:
\begin{equation}
\begin{gathered}
\eta=y+\varDelta y(r)=y+\sum\frac{\p A(x,q)}{\p x}\varDelta x(p);\\[0.55em]
v^*=v+\varDelta v(r)=v+\sum\frac{\p B(x,u,q)}{\p x}\varDelta x(p)
+\sum\frac{\p B(x,u,q)}{\p u}\varDelta u(p).
\end{gathered}
\tag{20}
\end{equation}
If in this identity we replace \(\xi=x+\varDelta x\) by \(\xi-\varDelta \xi\), so that \(\xi\) goes back to \(x\) and \(\varDelta x\) vanishes, then by the first formula (20) \(\eta\) also goes back to \(y=\eta-\varDelta\eta\). If in this substitution \(\varDelta u(p)\) becomes \(\bd u(p)\), then \(\varDelta v(r)\) also becomes \(\bd v(r)\), and the second formula (20) gives:
\[
v+\bd v(y,v,\ldots r)=v+\sum\frac{\p B(x,u,q)}{\p u}\,\bd u(p),
\]

\[
\bd v(y,v,\ldots r)=\sum\frac{\p B}{\p u_\varkappa}\,\bd u_\varkappa(x,u,p),
\]
\emph{so that the formulas for transforming variations are indeed satisfied, provided only that} \(\bd v\) \emph{is taken to depend on the parameters or arbitrary functions} \(r\)\srcfn{1)}{Here again we see that \(y\) must be assumed independent of \(u\), and so on, for the arguments to hold. Take, for example, the \(\delta g^{\mu\nu}\) and \(\delta q_\varrho\) given by Klein; they satisfy the transformation laws for variations once the \(p\) are subjected to a vector transformation.}.

So in particular \(\sum\psi_i\bd u_i\) is relatively invariant; hence by (12), since the divergence relations also hold in \(y,v\), so is \(\Div B\). And by (14) and (13) we also get the relative invariance of \(\Div\varGamma\) and of the left sides of the dependencies combined with the \(p^{(\lambda)}\); in all the transformed formulas the arbitrary \(p(x)\) (or the parameters) are to be replaced by the \(r\). We get also the relative invariance of \(\Div(B-\varGamma)\), that is, of the divergence of a \NFolio{13}{253}system of functions \(B-\varGamma\) that does not vanish identically but whose divergence vanishes identically.

In the one-dimensional case and for a finite group, the relative invariance of \(\Div B\) lets us draw a further conclusion about the invariance of the first integrals. By (20), the parameter transformation corresponding to the infinitesimal transformation is linear and homogeneous; and since all the transformations are invertible, the \(\eps\) are also linear and homogeneous in the transformed parameters \(\eps^*\). The transformation certainly stays invertible when we set \(\psi=0\), since no derivatives of the \(u\) occur in (20). By equating the coefficients of the \(\eps^*\) in
\[
\Div B(x,u,\ldots\eps)=\frac{d y}{d x}\cdot\Div B(y,v,\ldots\eps^*),
\]
we see that the \(\frac{d}{d y}B^{(\lambda)}\Sic{98}(y,v,\ldots)\) are also linear, homogeneous functions of the \(\frac{d}{d x}B^{(\lambda)}(x,u,\ldots)\), so that from $ \frac{d}{d x}B^{(\lambda)}(x,u,\ldots)=0 \ \text{or}\ B^{(\lambda)}(x,u)=\mathrm{const.} $ it also follows that $ \frac{d}{d y}B^{(\lambda)}(y,v,\ldots)=0 \ \text{or}\ B^{(\lambda)}(y,v)=\mathrm{const.} $ \emph{So the} \(\varrho\) \emph{first integrals corresponding to a} \(\G_\varrho\) \emph{admit the group in each case}, which simplifies further integration as well. The simplest example is when \(f\) is independent of \(x\) or of one of the \(u\), corresponding in the first case to the infinitesimal transformation \(\varDelta x=\eps,\varDelta u=0\) and in the second to \(\varDelta x=0,\varDelta u=\eps\). This gives \(\bd u=-\eps\frac{d u}{d x}\) in the first case and \(\eps\) in the second; and since \(B\) is derived from \(f\) and \(\bd u\) by differentiation and rational combinations, it too is independent of \(x\) or of \(u\), as the case may be, and admits the corresponding groups\srcfn{1)}{In the cases where the existence of first integrals already follows from the invariance of \(\int(\sum\psi_i\delta u_i)d x\), the integrals do not admit the full group \(\G_\varrho\). For example, \(\int(u''\delta u)d x\) admits the infinitesimal transformation \(\varDelta x=\eps_2;\ \varDelta u=\eps_1+x\eps_3\), whereas the first integral \(u-u'x=\mathrm{const}\), corresponding to \(\varDelta x=0,\varDelta u=x\eps_3\), does not admit the other two infinitesimal transformations, since it explicitly contains both \(u\) and \(x\). This first integral corresponds precisely to infinitesimal transformations for \(f\) that contain derivatives. We see, then, that the invariance of \(\int\!\ldots\!\int(\sum\psi_i\delta u_i\Sic{100})d x\) in any case does less than the invariance of \(I\)---a point to note in connection with the question raised in an earlier note.}.

\section*{\S~6. An assertion of Hilbert's.}

Finally, what precedes also gives a proof of an assertion of Hilbert's about the connection between the failure of proper energy theorems and ``general relativity'' (Klein's first note, Göttinger Nachr. 1917, reply, first paragraph)---in a more general group-theoretic form.

Let the integral \(I\) \NFolio{13}{254}admit a \(\G_{\infty\varrho}\), and let \(\G_\sigma\) be any finite group obtained by specializing the arbitrary functions, hence a subgroup of \(\G_{\infty\varrho}\). To the infinite group \(\G_{\infty\varrho}\) there then correspond the dependencies (16), and to the finite \(\G_\sigma\) the divergence relations (13). Conversely, the existence of any divergence relations implies the invariance of \(I\) under a finite group, which is identical with \(\G_\sigma\) if and only if the \(\bd u\) are linear combinations of those arising from \(\G_\sigma\). Thus invariance under \(\G_\sigma\) cannot lead to any divergence relations different from (13). But the existence of (16) implies invariance of \(I\) under the infinitesimal transformations \(\varDelta u,\varDelta x\) of \(\G_{\infty\varrho}\) for \emph{arbitrary} \(p(x)\); it therefore already implies, in particular, invariance under the infinitesimal transformations of \(\G_\sigma\) obtained by specialization, and consequently under \(\G_\sigma\). Thus the divergence relations $ \sum\psi_i\bd u_i^{(\lambda)}=\Div B^{(\lambda)} $ must be consequences of the dependencies (16), which can also be written: $ \sum\psi_i a_i^{(\lambda)}=\Div\chi^{(\lambda)}, $ where the \(\chi^{(\lambda)}\) are linear combinations of the Lagrange expressions and their derivatives. Since the \(\psi\) enter linearly in both (13) and (16), the divergence relations must in particular be \emph{linear} combinations of the dependencies (16); we thus get $ \Div B^{(\lambda)}=\Div\left(\sum \alpha\cdot\chi^{(\varkappa)}\right); $ so the \(B^{(\lambda)}\) themselves are made up linearly from the \(\chi\), i.e., the Lagrange expressions and their derivatives, and from functions whose divergence vanishes identically, such as the \(B-\varGamma\) at the end of \S~2, for which \(\Div(B-\varGamma)=0\), and whose divergence is also invariant. I will call divergence relations in which the \(B^{(\lambda)}\Sic{101}\) can be formed from the Lagrange expressions and their derivatives in the way indicated ``improper'', and all the others ``proper''.

Conversely, if the divergence relations are linear combinations of the dependencies (16), and hence ``improper'', then invariance under \(\G_\sigma\) follows from invariance under \(\G_{\infty\varrho}\); \(\G_\sigma\Sic{102}\) is a subgroup of \(\G_{\infty\varrho}\). \emph{The divergence relations corresponding to a finite group} \(\G_\sigma\) \emph{are therefore improper if and only if} \(\G_\sigma\) \emph{is a subgroup of an infinite group under which} \(I\) \emph{is invariant}.

Specializing the groups gives Hilbert's original assertion. By the ``translation group'' let us mean the finite group:
\[
y_i=x_i+\eps_i;\qquad v_i(y)=u_i(x),
\]
so that:
\[
\varDelta x_i=\eps_i,\qquad \varDelta u_i=0,\qquad
\bd u_i=-\sum_\lambda\frac{\p u_i}{\p x_\lambda}\eps_\lambda.
\]
Invariance under the translation group says, as we know, that in $ I=\int\!\cdots\!\int f\!\left(x,u,\frac{\p u}{\p x},\cdots\right)d x $ the \(x\) \NFolio{13}{255}do not occur explicitly in \(f\). Let us call the associated \(n\) divergence relations
\[
\sum\psi_i\frac{\p u_i}{\p x_\lambda}=\Div B^{(\lambda)}
\qquad(\lambda=1,2,\ldots n)
\]
``energy relations'', since the ``\protect\Example{21}conservation laws'' \(\Div B^{(\lambda)}=0\) associated with the variational problem correspond to the ``energy theorems'', and the \(B^{(\lambda)}\) to the ``energy components''. Thus we have: \emph{If} \(I\) \emph{admits the translation group, then the energy relations are improper if and only if} \(I\) \emph{is invariant under an infinite group that contains the translation group as a subgroup}\srcfn{1)}{The energy theorems of classical mechanics, and likewise those of the old ``theory of relativity'' (where \(\sum d x^2\) is unchanged), are ``proper'', since no infinite groups occur here.}.

An example of such infinite groups is the group of \emph{all} transformations of the \(x\) together with induced transformations of the \(u(x)\) in which only \emph{derivatives} of the arbitrary functions \(p(x)\) occur. The translation group comes from the specialization \(p^{(i)}(x)=\eps_i\); but it must be left undecided whether these groups---together with those that arise by changing \(I\) by a boundary integral---already give the most general groups of this kind. Induced transformations of the kind indicated arise, for example, by subjecting the \(u\) to the coefficient transformations of a ``total differential form'', i.e., a form $ \sum a\,d^\lambda x_i+\sum b\,d^{\lambda-1}x_i\,d x_\varkappa+\cdots, $ that contains higher differentials in addition to the \(d x\); more special induced transformations, in which the \(p(x)\) occur only through their first derivatives, are given by the coefficient transformations of ordinary differential forms \(\sum c\,d x_{i_1}\ldots d x_{i_\lambda}\), and it is only these that have usually been considered.

Another group of the kind described---which cannot be a coefficient transformation because of the logarithmic term---is, for example, the following:
\[
y=x+p(x),\qquad
v_i=u_i+\lg(1+p'(x))=u_i+\lg\frac{d y}{d x};
\]

\[
\varDelta x=p(x);\qquad
\varDelta u_i=p'(x)\srcfnmark{1)};\qquad
\bd u_i=p'(x)-u_i'p(x).
\]
\srcfntext{1)}{From these infinitesimal transformations we can work back to the finite ones by the method described at the end of \S~4.} Here the dependencies (16) become:
\[
\sum_i\left(\psi_i u_i'+\frac{d\psi_i}{d x}\right)=0;
\]
the improper energy relations become:
\[
\sum\left(\psi_i u_i'+
\frac{d(\psi_i+\mathrm{const.})}{d x}\right)=0.
\]
\NFolio{13}{256}An invariant integral of the simplest kind for this group is:
\[
I=\int \frac{e^{-2u_1}}{u_1'-u_2'}\,d x.
\]
The most general \(I\) is found by integrating Lie's differential equation (11):
\[
\bd f+\frac{d}{d x}(f\cdot \varDelta x)=0.
\]
When we substitute the values for \(\varDelta x\) and \(\bd u\), assuming that \(f\) involves no derivatives of the \(u\) beyond the first, this becomes
\[
\frac{\p f}{\p x}p(x)
+\left\{\sum\frac{\p f}{\p u_i}
-\frac{\p f}{\p u_i'}u_i'+f\right\}p'(x)
+\left\{\sum\frac{\p f}{\p u_i'}\right\}\Sic{103}p''(x)=0
\]
(identically in \(p(x),p'(x),p''(x)\)). Even for two functions \(u(x)\), this system of equations has solutions that actually involve the derivatives, namely:
\[
f=(u_1'\Sic{105}-u_2')\,
\varPhi\!\left(u_1-u_2,\frac{e^{-u_1}}{u_1'-u_2'}\right),
\]
where \(\varPhi\) denotes an arbitrary function of the stated arguments.

Hilbert states his assertion by saying that the failure of proper energy theorems is a characteristic feature of the ``general theory of relativity''. So if the assertion is to hold literally, ``general relativity'' must be understood more broadly than usual, to include the preceding groups that depend on \(n\) arbitrary \NFolio{13}{257}functions\srcfn{1)}{This again confirms the correctness of a remark of Klein's: the term ``relativity'' used in physics should be replaced by ``invariance relative to a group''. (Über die geometrischen Grundlagen der Lorentzgruppe. Jhrber. d. d. Math. Vereinig. vol. 19, p. 287, 1910; reprinted in the phys. Zeitschrift.)}.

\PaperStart{14}{1919}{The arithmetic theory of algebraic functions of one variable in its relation to the other theories and to the theory of number fields}\NFolio{14}{182}
\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries The arithmetic theory of algebraic functions of one variable in its relation to the other theories and to the theory of number fields\par}
\vspace{1em}
Report by \textsc{Emmy Noether} in Göttingen.\par
\vspace{0.5em}
\emph{Jahresbericht der Deutschen Mathematiker-Vereinigung} 28 (1919), pp. 182--203
\end{center}

The following report grew out of the wish to have something that connects the separate theories of algebraic functions; at the same time, it can be seen as a supplement to the report by Brill and Noether\srcfn{1)}{Die Entwicklung der Theorie der algebraischen Funktionen in älterer und neuerer Zeit. Jahresb. d. D. Math. Verein. vol. \textbf{3} (1894) [cited as Brill-Noether].}, which essentially leaves out the discussion of the arithmetic theory.\srcfn{2)}{Except for a discussion of Kronecker's study of the discriminant. (J. f. M. vol. 91.)}

For accounts of the separate theories, there are, besides Brill-Noether, the following encyclopedia articles and the literature cited in them:

For Riemann's theory: Wirtinger (II B 2), nos. 1--19;

for Weierstrass's theory: Wirtinger (II B 2), nos. 23, 32, 33, 34;

for the algebraic-geometric theory of Brill and Noether: Wirtinger (II B 2), nos. 21--31; Berzolari (III C 4), nos. 23--38;

for the arithmetic theory of Dedekind and Weber and of Hensel and Landsberg: Hensel (II C 5), [cited as Hensel]\srcfn{3)}{The parts dealing with Dedekind and Weber are by A. Ostrowski.};

more generally, for the arithmetic theory of algebraic quantities: Landsberg (I C 5), and for the arithmetic theory of algebraic functions of several variables: Jung (II C 6).

For the theory of number fields, see Hilbert's ``Zahlbericht''\srcfn{4)}{Die Theorie der algebraischen Zahlkörper. Jahresb. d. D. Math. Verein. vol. \textbf{4} (1894/95).} and the Vorlesungen über Zahlentheorie by Dirichlet and Dedekind [cited as Dedekind-Zahlentheorie].\srcfn{5)}{Braunschweig, Vieweg, 4th ed. 1894.}

\subsection*{Contents}
\begin{enumerate}
\item \Historic{14-1}{Foundations of the various theories.}
\item \Historic{14-2}{Parallelism between algebraic numbers and algebraic functions (conjugate elements, basis theorems, module concept).}
\item \leavevmode\NFolio{14}{183}\Historic{14-3}{Parallelism and differences in the ideal theory of algebraic numbers and functions.}
\item \Historic{14-4}{Connection of the arithmetic foundation of series expansion with ideal theory.}
\item \Historic{14-5}{Comparison of the arithmetic theory of algebraic functions with the geometric theory. Different concept of invariance.}
\item \Historic{14-6}{Continuation of the comparison. Singular points.}
\item \Historic{14-7}{Comparison between the residuation theorem and theorems of ideal theory.}
\item \Historic{14-8}{Transcendental questions for algebraic functions and algebraic numbers.}
\end{enumerate}

\subsection*{\protect\HistoryTarget{14-1}1. Foundations of the various theories.}
Riemann's theory is the only \emph{purely transcendental} one; it rests on \emph{existence theorems} (Dirichlet's principle, the methods of Schwarz and Neumann). Here the \emph{integrals} of the \protect\Example{4}algebraic functions come first and the algebraic functions themselves second. On the \protect\Example{92}Riemann surface the functions are characterized by their zeros and poles, which correspond to the polygons (or divisors) of the arithmetic theory; Weierstrass, on the other hand, speaks also of the functions themselves, with their zeros and poles. Apart from the existence theorems, the main problem is to set up all the functions with given poles, which is done with the integrals of the first and second kind; and then there is the question of how many arbitrary constants still enter once the poles are prescribed. The Riemann--Roch theorem answers this last question. What corresponds to it in the arithmetic theory is the question of the dimension of a polygon class (or divisor class), and in the algebraic-geometric theory the question of the dimension of a complete linear system, which the Riemann--Roch theorem answers here too. The functions are actually constructed by means of the basis theorems in the arithmetic theory, and by the residuation theorem in the algebraic-geometric theory. In particular, what corresponds to the zeros of the integrands of the first kind is the differential class in the arithmetic theory, and in the algebraic-geometric theory the theory of special groups (that is, of the linear system of point groups cut out by the adjoint curves of order \((n-3)\), the \(\varphi\)-curves).

Just as Riemann's theory came before the other theories historically, even though the existence theorems were not rigorously proved until later, so in later years its transcendental tools settled algebraic questions that to this day have not yielded to a purely algebraic or arithmetic treatment; here one should mention above all Hurwitz's theory of singular correspondences.\srcfn{1)}{A. Hurwitz, Über algebraische Korrespondenzen und das erweiterte Korrespondenzprinzip. Ann. vol. 28. (Cf. Brill-Noether, section 10.)}

Analogies to \NFolio{14}{184}the transcendental questions in the theory of algebraic number fields are discussed in the last section.

For the other theories the \emph{algebraic functions} come first, and the integrals second. \emph{Weierstrass's theory} rests on the transcendental foundations of power series expansion and the residue theorem; but it then proceeds algebraically, giving explicitly all the functions that come into consideration.

The \emph{arithmetic theory} in Hensel and Landsberg's version also uses \emph{the transcendental foundations of series expansion}. On this basis, however, it assigns divisors to the individual points and then proceeds by purely arithmetic means, so it can be seen as a fusion of Weierstrass's theory with Dedekind and Weber's. Unlike the latter, it also gives methods for actually constructing all the basis functions in question. In its details it makes a number of simplifications over Dedekind and Weber, chiefly by introducing ``fractional'' divisors. More recently Hensel\srcfn{1)}{Mathematische Zeitschrift vol. 4; this foundation is also the basis of his report.} has put the theory of series expansion on an arithmetic footing (apart from a majorant method for proving convergence), so the theory has become almost purely arithmetic.

The \emph{algebraic-geometric theory} of Brill and Noether presupposes only the notion of ``successive points'' of a branch, which is reduced to series expansion at an \emph{ordinary} point\srcfn{2)}{For successive ``singular'' points, cf. Brill-Noether, section 6, especially nos. 10 and 11. Ordinary successive points are, for example, the points where the tangent intersects the curve, or points of higher contact (branch points).} and corresponds to Weierstrass's notion of an element; it then proceeds by rational algebraic methods, essentially those of ternary elimination theory; it too goes as far as explicit representations.

The original, \emph{purely arithmetic theory} of Dedekind and Weber\srcfn{3)}{J. f. M. 92 (cited as D.-W.).} is akin to Riemann's in that its theorems are again, by their nature, proofs of existence; it keeps its method completely pure.\srcfn{4)}{For this reason it is also better suited to comparison with the other theories than, say, the theory of Hensel and Landsberg, which will come up only occasionally in the comparisons that follow. --- The theory of Abelian integrals and their inversion, to the extent that it presupposes continuity, is not, however, treated by D.-W. or in the further development of the algebraic theory (M. Noether, Ann. 37).} The arithmetic foundation of the theory, in which the variables play only the role of indeterminates, runs parallel to the theory of \emph{algebraic numbers}, as will be explained in more detail in section 2.\srcfn{1)}{For a comparison of the theory of Hensel and Landsberg with number theory, in particular with the theory of \(p\)-adic numbers, see Hensel.} \NFolio{14}{185}This foundation gives a way to introduce the notion of a point arithmetically and so to set up the notion of the absolute Riemann surface without any consideration of continuity (cf. Hensel, no. 10a, for the notion of a point). The theory thus takes on a formal character; for example, the notion of a differential, too, is introduced in a purely formal way. Starting from the notion of a point, one can show the close kinship with the methods and concepts of the algebraic-geometric theory, which is itself free of transcendental tools apart from the notion of an element; this is what the following sections will do.

\subsection*{\protect\HistoryTarget{14-2}2. Parallelism between algebraic numbers and algebraic functions. (Conjugate elements, basis theorems, module concept).}An algebraic number field is defined as a field of degree \(n\) over the field \(R\) of rational numbers; a field of algebraic functions of one variable, as a field of degree \(n\) over the field \(K(z)\) of all rational functions in an indeterminate \(z\) with arbitrary complex coefficients. So the two fields share all the theorems that abstract completely from the particular nature of the ground field: those on bases, norms, traces, and discriminants.\srcfn{2)}{D.-W., \S\S~1 and 2; Hensel, no. 4 (with note 5).} Dedekind and Weber introduce all these notions without using conjugate elements. But the \emph{notion of a conjugate field can be defined in a completely formal way}, as Steinitz showed, following Kronecker.\srcfn{3)}{Steinitz, Algebraische Theorie der Körper. (J. f. M. 137, \S\S~6 and 8.)} For if \(K\) is any field and \(\varphi(x)\) is a polynomial in \(x\) irreducible over \(K\), the system of residue classes modulo \(\varphi(x)\) forms a field. If we assign an element \(j\) to the residue class of \(x\), then under an isomorphic correspondence the residue class represented by the polynomial \(f(x)\) corresponds to the element \(f(j)\). Since all polynomials divisible by \(\varphi(x)\) represent the zero class, \(\varphi(j)\) is assigned to the zero class; the element \(j\) can thus be treated symbolically as a zero of \(\varphi(x)=0\) and generates the algebraic field \(K(j)\). Repeating the procedure leads to the \(n\) conjugate fields \(K(j), K(j'),\ldots,K(j^{(n-1)})\). So in particular we can speak of \emph{conjugate elements} for algebraic functions too, \emph{without leaving the purely arithmetic theory}.

What the two ground fields \(R\) and \(K(z)\) have in common is that in each the system of all \emph{integral} \NFolio{14}{186}quantities is defined: the rational integers in one, the polynomials in one indeterminate in the other. The characteristic property of these integral quantities is that any two \(a\) and \(b\) have a \emph{greatest common divisor} \(d\) that can be written in the form \(ma+nb\), where \(d,m,n\) are also integral quantities in \(R\) or \(K(z)\); specifically, \(d\) is the number of smallest absolute value or the polynomial of lowest degree that can be written in this form. The theorems about integral quantities of the algebraic field, or extension field, rest on this property alone, which entails \emph{unique factorization into prime factors for the integral} quantities, rational integers in one case and polynomials in one indeterminate in the other. The argument that establishes the existence of the greatest common divisor also gives the existence of a \emph{fundamental system}, or a \emph{basis of the integral quantities}, of the algebraic field. For if we consider only bases of the field made up of \emph{integral} quantities, their discriminants are rational integers or polynomials in one indeterminate. Any basis corresponding to the number of smallest absolute value or the function of lowest degree forms a fundamental system.

Introducing the \emph{concept of a module} gives a clearer view of questions about bases, even for more general fields; the concept is to be formulated so that it covers the different definitions found in the literature according to the nature of the elements. By a \emph{module---over a ground integral domain \(\mathfrak J\)---} we mean a \emph{system of elements} such that the \emph{difference of any two elements belongs to the system again, and so does the product of an element with any quantity from \(\mathfrak J\)}. (If \(\mathfrak J\) consists of the rational integers, the second requirement follows from the first.)\srcfn{1)}{The concept of a module goes back to Dedekind, who first introduced the number module (\(\mathfrak J=\) rational integers) in the 2nd ed. of the Zahlentheorie; the module of linear forms with integer coefficients is also implicit there. Then in Dedekind and Weber we find ``function modules'', whose elements are algebraic functions, while \(\mathfrak J\) consists of all polynomials in one indeterminate. --- The module of homogeneous forms in \(n\) indeterminates, or more generally of polynomials, first appears in Hilbert (Annalen 36); \(\mathfrak J\) consists of all polynomials, and since the elements are also polynomials, this module falls under our definition of an ideal. Kronecker's ``modular systems'' of polynomials start from the basis, not from the abstract definition.}

A module that has a basis of finitely many elements in terms of which every element can be expressed linearly with coefficients from \(\mathfrak J\) is called \emph{finitely generated} (with finitely many generators); in particular, then, any module with one generator has the form \(c\cdot\alpha\), where \(\alpha\) denotes the basis element and \(c\) ranges over all quantities in \(\mathfrak J\). \emph{A module whose elements themselves belong to \(\mathfrak J\) is called an ideal in \(\mathfrak J\);} hence the notion of a finitely generated ideal, in particular one with a single generator (a principal ideal).

Now \NFolio{14}{187}all basis theorems for integral quantities and ideals rest on the following theorem:

\emph{If \(M\) is a module over \(\mathfrak J\) whose elements are linear forms in \(n\) indeterminates with coefficients in \(\mathfrak J\), and if every ideal in \(\mathfrak J\) is finitely generated, then \(M\Sic{108}\) is also finitely generated. If, in particular, every ideal in \(\mathfrak J\) is principal, then \(M\) has a basis of linearly independent forms.}\srcfn{1)}{The theorem appears separately in the literature for the different coefficient domains \(\mathfrak J\). For rational integers cf., for example, Hilbert, Zahlbericht \S\S~3 and 4; for polynomials in several indeterminates: Hilbert, Über die vollen Invariantensysteme: end of \S~2 (Math. Ann. 42).}

For if the elements of \(M\) are given by \(l(x)=a_1x_1+\cdots+a_nx_n\), the coefficients \(a_n\) range over an ideal in \(\mathfrak J\), which by hypothesis is of the form \(b_1a_n^{(1)}+\cdots+b_\varrho a_n^{(\varrho)}\). Thus the linear form $ m(x)=l(x)-b_1l^{(1)}(x)\cdots-b_\varrho l^{(\varrho)}(x) $ belonging to \(M\) depends on only \((n-1)\) indeterminates, so the assertion follows by repeating the argument finitely many times. If \(\varrho=1\) each time, the basis consists of \(n\) forms in \(n,\ n-1\ldots1\) indeterminates, respectively, which gives the linear independence of the nonvanishing forms.

This gives the theorem on the fundamental system in the various cases as follows:

If the algebraic field is formed by adjoining the integral algebraic element \(\delta\) to the ground field, and if \(\mathfrak J\) denotes the totality of integral quantities in the ground field, then every integral quantity of the extension field can be written in the following form (cf., for example, Zahlbericht \S~3):
\[
\omega=\frac{a_1\delta^{\,n-1}+a_2\delta^{\,n-2}\cdots+a_n}{\Delta(\delta)},
\]
where the \(a_i\) are quantities in \(\mathfrak J\) and \(\Delta(\delta)\) denotes the discriminant of \(\delta\). The substitution $ x_i=\frac{\delta^{\,n-i}}{\Delta(\delta)} $ thus turns the module of all integral quantities into a module of linear forms; this gives the existence of a fundamental system in every case in which every ideal in \(\mathfrak J\) is finitely generated. The same argument shows more generally that every ideal in the domain of integral quantities of the extension field is finitely generated. Now for the rational integers or polynomials in one indeterminate, in particular, every ideal is principal; hence the fundamental systems in algebraic number fields or fields of algebraic functions of one indeterminate consist of \emph{exactly \(n\) quantities}, \NFolio{14}{188}if \(n\) is the degree. And since by what we have just seen every ideal in these fields is finitely generated, we also get a fundamental system for relative fields, which in general will consist of more quantities than the relative degree.\srcfn{1)}{From Steinitz's work on modules of linear forms where \(\mathfrak J\) consists of the integers of a (finite) algebraic number field, \(\nu+1\) basis elements suffice if \(\nu\) denotes the relative degree (Math. Ann. 71, \S~4).} Moreover, when \(\mathfrak J\) denotes the domain of all polynomials in several indeterminates, every ideal in \(\mathfrak J\) is again finitely generated,\srcfn{2)}{By Hilbert's theorem on the module basis (Math. Ann. 36). The modules of polynomials called ideals here for consistency are usually called ``modules of forms'' or simply ``modules''. Hilbert's theorem that such a module \(N\) is finitely generated can also be reduced to the theorem on linear forms. For let \(f\) be a polynomial of degree \(n\) in the \(\varrho+1\) indeterminates \(\xi_1\ldots\xi_\varrho,\eta\) that belongs to \(N\) and contains the term \(\eta^n\) (as can always be achieved by a linear transformation). Then all polynomials in \(N\) are congruent modulo \(f\) to those that can be written in the form \(a_1(\xi)\eta^{n-1}+\ldots a_n(\xi)\); so by the substitution \(\eta^{n-i}=x_i\) they form a module of linear forms for which we may assume that every ideal in the domain of \(\varrho\) indeterminates is finitely generated, since this holds for \emph{one} indeterminate.} so there is a fundamental system for algebraic function fields in several indeterminates as well, and it will again consist of more quantities than the degree.

\subsection*{\protect\HistoryTarget{14-3}3. Parallelism and differences in the ideal theory of algebraic numbers and functions.}The fundamental theorem of ideal theory, that every ideal can be written uniquely as a product of powers of prime ideals, can be proved for algebraic numbers and functions together, just from the fact that for rational integers or polynomials in one indeterminate every ideal is principal.\srcfn{3)}{Cf. a remark in the introduction to Hurwitz: Über die Theorie der Ideale (Gött. Nachr. 1894). In Weber's Lehrbuch der Algebra the proof, following Kronecker, is carried out in parallel for the two fields by introducing functionals. [The ``extended theorem of Gauss'' provides the link between Kronecker's theory and ideal theory; Hurwitz, loc. cit.]} The main point of the proof is to show that if an ideal \(\frc\) is divisible by an ideal \(\fra\) (i.e., every element of \(\frc\) is contained in \(\fra\)), the product representation \(\frc=\fra\cdot\frb\) follows.\srcfn{4)}{Dedekind (Zahlentheorie) singles this out in particular; Supplement XI, Theorem VII, \S~177; cf. the note on p. 554. The theorem uses the fact that the fields are \emph{algebraic}; it no longer holds for ideals (modules) of polynomials, where the least common multiple takes the place of the product.} Hurwitz bases this step on the ``extended theorem of Gauss'', which says that an integral quantity \(\omega\) that divides every \NFolio{14}{189}coefficient of the product of two polynomials \(\varphi\) and \(\psi\) also divides the product of all the coefficients of \(\varphi\) and \(\psi\); Dedekind bases it on a theorem on modules equivalent to this theorem.\srcfn{1)}{Zahlentheorie, suppl. XI; Theorem VI, \S~173. Dedekind points out the equivalence of the two theorems (Über die Begründung der Idealtheorie, Göttinger Nachr. 1895).}

We can go on to define for both fields in the same way the notion of the complementary module (Hensel, no. 12), and from it the ramification ideal (fundamental ideal, different) \(\mathfrak z\) (whose norm is the field discriminant \(D\)); and the fundamental theorem holds: \emph{the ramification ideal is the greatest common divisor of all principal ideals \(F'(\delta)\)}; here \(\delta\) runs through all the integral quantities of the field, and \(F(\delta)=0\) denotes the corresponding irreducible equation in each case. It follows that the \emph{field discriminant contains all and only those rational primes or linear factors in \(z\) that are divisible by the square of a prime ideal}. For \(F'(\delta)\) itself we get the representation \(F'(\delta)=\frf\cdot\mathfrak z\), and by taking norms, \(\Delta(\delta)=R^2\cdot D\); here \(\frf\) is the conductor of the ring derived from \(\delta\) (order, integral domain), i.e., \(\frf\) consists of all the (integral) quantities that, when multiplied by any integral quantity, are divisible by the module \([1,\delta,\ldots\delta^{n-1}]\). \(R^2=\operatorname{Norm}\frf\) is the square of the determinant of the substitution that takes the basis \(1,\delta\ldots\delta^{n-1}\) to a basis of the integral quantities.\srcfn{2)}{Dedekind, Über die Diskriminante endlicher Körper (Abhandl. der Gött. Ges. d. Wissensch. vol. 29, 1882). The definitions given there for algebraic numbers carry over directly to algebraic functions; the proofs too carry over almost unchanged. D.-W. arrange the proof differently; see below. For the theorems cited, cf. also Zahlbericht, \S\S~31 and 32. (\(F'(\delta)\) is called the ``different'' of the integer \(\delta\) there.)}

\emph{Differences} in the further development come from particular properties of the ground fields. For example, for algebraic numbers the fact that the \emph{elements of the ground field are also exponents} means that the ramification ideal can be divisible by a power higher than the \((e-1)\)th power of a prime ideal \(\frp\) that occurs in \(p\) to the \(e\)th power (namely, when \(e\) is divisible by \(p\)); this in turn leads to the further notions of the inertia field and the ramification field\srcfn{3)}{Cf. Zahlbericht, \S\S~39--45.}, which have no analogue in the theory of algebraic functions. Above all, however, because of the \emph{existence of infinitely many constants} in the ground field, the number of ideal classes is no longer finite for algebraic functions, and with that all questions about determining the class number disappear. Still, in a certain sense, one can see the domain of all (transcendental) prime forms\srcfn{1)}{Klein, Zur Theorie der Abelschen Funktionen (Ann. 36, 1890).} \NFolio{14}{190}as a transcendental analogue of the class field; for here each point is generated by a single form, a principal ideal.

On the other hand, the \emph{existence of infinitely many constants} in the ground field \(K(z)\) leads to theorems and questions for algebraic functions that have no analogue for algebraic numbers. To begin with, it lets us arrange proofs a little more simply; for example, in D.-W.'s proof of the unique decomposition of ideals into prime ideals, the ``extended theorem of Gauss'', or a theorem equivalent to it, can be bypassed by using the fact that every linear form \((z-c)\) has infinitely many residue classes, namely all the constants (whereas the number of residue classes modulo a prime number is finite).\srcfn{2)}{D.-W. \S~9. Cf. the notes on pp. 212 and 213.}

What leads to genuinely new results is the further fact that every polynomial whose coefficients are polynomials in \(z\) splits into linear factors modulo \((z-c)\) (which does not happen for a polynomial with integer coefficients modulo \(p\)); this still holds if we take all the algebraic numbers instead of all the constants.\srcfn{3)}{D.-W. remark in the introduction that the whole theory remains valid in this case.} For it follows that \emph{every prime ideal is an ideal of degree one}\srcfn{4)}{D.-W., \S~9, no. 7.}; and further, that we get the \emph{field discriminant \(D\) as the greatest common divisor of all discriminants \(\Delta(\delta)\)}, as \(\delta\) ranges over all the integral quantities\srcfn{5)}{D.--W., p. 224.}; both facts stand in contrast to the case of algebraic numbers. This then gives, in turn, that the ramification ideal is the greatest common divisor of all the principal ideals \(F'(\delta)\).

Further differences arise because for algebraic numbers the ground field \(R\) of \emph{rational numbers} is \emph{distinguished in an absolute sense}: it is the \emph{prime field} contained in the field (i.e., the field derived from the identity element); the \emph{ground field \(K(z)\)}, by contrast, is \emph{relative}. Any nonconstant function \(\xi\) can be chosen as the independent \emph{variable}; the field then becomes an algebraic field over \(K(\xi)\). The theorem that every prime ideal \(\frp\) is an ideal of degree one, so that every function is congruent to a constant modulo \(\frp\), together with the freedom to take an arbitrary function as the independent variable, leads to the most important notion that goes beyond algebraic numbers, the \emph{notion of a point} in purely arithmetic form. (Cf. Hensel, no. 10a.) \emph{Each point is represented by a field of constants isomorphic to the function field.}\srcfn{1)}{As is well known, two fields are called ``isomorphic'' if they can be put into one-to-one correspondence in such a way that sums, differences, products, and quotients correspond as well.} All the points so defined make up the ``absolute Riemann surface''. This definition of a point depends only on the field, not on any particular variable. To prove existence, however, one singles out some function as the independent variable \(z\); a point \(P\) is generated by a prime ideal \(\frp\) \NFolio{14}{191}by assigning to each function its constant residue modulo \(\frp\); so in particular the functions divisible by \(\frp\) vanish at \(P\), and conversely. As \(\frp\) ranges over all prime ideals in \(z\), we get all points at which \(z\) is finite; the remaining points arise by introducing the independent variable \(\zeta=\frac{1}{z}\) and correspond to the prime ideals that occur in the principal ideal \(\zeta\). Naturally, the notions that follow from the notion of a point can have no analogue for algebraic numbers either: for example, the notions of a polygon, a polygon class, the dimension of a polygon class, and so on.

Note also that the freedom to choose the independent variable gives a further interpretation of the decomposition \(F'(\vartheta)=\frf\cdot\mathfrak z\). For if we take \(\vartheta\) as the independent variable, we get correspondingly \(\left(\frac{\p F}{\p z}\right)=\frf\cdot\fra\), since the ring derived from \(\vartheta\) was defined symmetrically in \(z\) and \(\vartheta\); \(\frf\) is then the greatest common divisor of the two principal ideals \(\frac{\p F}{\p z}\) and \(\frac{\p F}{\p\vartheta}\); \emph{the conductor \(\frf\) is also the ``double-point ideal'' with respect to \(\vartheta,z\).}\srcfn{2)}{D.--W. p. 263.}

\subsection*{\protect\HistoryTarget{14-4}4. Connection of the arithmetic foundation of series expansion with ideal theory.}With Hensel and Landsberg, the transcendental tool of series expansion and the notion of a point taken from function theory replace ideal theory. Hensel's recent arithmetic foundation of series expansion for algebraic numbers and functions\srcfn{3)}{Eine neue Theorie der algebraischen Zahlen (Math. Zeitschr. vol. 2, 1918) and Neue Begründung der arithmetischen Theorie der algebraischen Funktionen einer Variablen (Math. Zeitschr. vol. 4, 1919). For a fuller account cf. Hensel, nos. 44 ff.} can thus be seen as an equivalent of ideal theory. In fact, this arithmetic foundation comes down to passing, for each prime ideal, to a (transcendental) extension field where that prime ideal becomes principal, so the usual decomposition theorems hold; it suffices to take all the prime ideals occurring in a prime number \(p\) or a linear function \(z-a\) \NFolio{14}{192}and carry out the argument for them.

The first step is to introduce a transcendental extension field consisting of all series expansions in integer powers of \(z-a\) or \(p\) (\(p\)-adic numbers), with at most finitely many negative powers in each. In this field the irreducible equation defining the algebraic number or function field splits into a product of \(\varrho\) irreducible factors, corresponding to the decomposition of \(p\) or \(z-a\) into the product of the \(\varrho\) ``primary'' ideals \(\mathfrak q_1,\ldots\mathfrak q_\varrho\). The further representation of each primary ideal as a power of a prime ideal, \(\mathfrak q_i=\frp_i^{\,l_i}\), corresponds in Hensel to the introduction of a further field, algebraic over the transcendental extension field. For algebraic functions this further field can be defined by a pure equation; for algebraic numbers, more generally, by an algebraically solvable equation. The simplification for algebraic functions comes from the absence of inertia and ramification fields here (cf. section 3).

The ``terminating series'' in powers of a prime element \(\pi\)\srcfn{1)}{Neue Begründung \ldots, formula (11).} that appears in these investigations (and does not yet require a transcendental proof of convergence),
\[
v=c_0+c_1\pi+\ldots+c_{\sigma-1}\pi^{\sigma-1}-v_\sigma\pi^\sigma,
\]
where \(c_0\ldots c_{\sigma-1}\) are constants and \(v_\sigma\) is an integral element of the field, has its exact counterpart in D.-W.\srcfn{2)}{D.-W., p. 231 and \S~15.} There it is derived from ideal theory and provides the basis for defining the order of vanishing (or of becoming infinite) of a function at a point.

\subsection*{\protect\HistoryTarget{14-5}5. Comparison of the arithmetic theory of algebraic functions with the geometric theory. Different concept of invariance.}A notion is ``invariant'' if it is \emph{characterized by the field alone}. In the arithmetic theory this invariance is generally already built into the definition, which is stated for \emph{all} elements of the field, not in terms of some basis or distinguished variable; the notion of a point given above is an example. The other theories, by contrast, start with a particular variable or basis and show afterward that the notion is independent of this particular choice; here the invariance becomes \emph{invariance under birational transformation.}

Suppose, then, that the field can be formed on the one hand by adjoining the algebraic element \(s\) to \(K(z)\), and on the other by adjoining \(\sigma\) to \(K(\zeta)\), with \(f(z,s)=0\) and \(F(\zeta,\sigma)=0\) denoting the irreducible \NFolio{14}{193}equations for \(s\) and \(\sigma\), respectively; or, more generally, suppose it is formed by adjoining finitely many elements to \(K(\eta)\), with the corresponding irreducible equations \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\Sic{114}\ldots\). Then by definition all elements can be expressed rationally in terms of \(z\) and \(s\) as well as in terms of \(\zeta\) and \(\sigma\), and also in terms of \(\eta,\tau_1,\tau_2\ldots\). In particular, then, \(z\) and \(s\) can be expressed rationally in terms of \(\zeta\) and \(\sigma\) and conversely; likewise \(z\) and \(s\) can be expressed rationally in terms of \(\eta,\tau_1,\tau_2\ldots\) and conversely. Thus by a ``birational transformation'' the plane curve \(f(z,s)=0\) goes over into the plane curve \(F(\zeta,\sigma)=0\), or into the curve defined by \(g_1(\eta,\tau_1)=0; g_2(\eta,\tau_1,\tau_2)=0\ldots\) in the space of the variables \(\eta,\tau_1,\tau_2\ldots\). Invariance, then, means that a definition stated for a particular curve is preserved for all curves that arise from it by birational transformation (in a space of arbitrarily many dimensions); for all curves of the ``class'' in Riemann's sense. A ``point'' is defined here as a system of values \(z=a,s=b\) that belong together, so that \(f(a,b)=0\); under a birational transformation, this point in general goes over into \emph{one} system of values \(\alpha,\beta\) that belong together on \(F(\zeta,\sigma)=0\), but in special cases, if \(a,b\) was a ``singular'' point, it can correspond to several ``points'' on \(F(\zeta,\sigma)=0\). And one can always give curves on which a ``singular'' point of \(f(z,s)=0\) corresponds to a finite number of simple points, separate or neighboring (resolution of singularities).\srcfn{1)}{\hypertarget{en-noeth-p14-repeat-note}{}Cf., for example, Brill-Noether, section 6. More on ``singular'' points in the next section.} Likewise a point group goes over into a point group; and the number of its points is invariant once a singular point is counted as many times as there are simple points corresponding to it under a suitable transformation. Since any curve can be transformed birationally into one with ``ordinary multiple'' points\hyperlink{en-noeth-p14-repeat-note}{\textsuperscript{1)}}, the geometric theory develops its concepts only for such special curves and afterward shows invariance under any birational transformation, even one that leads to the most general singular points.

In particular, except in the hyperelliptic case, one can introduce as a distinguished curve of the ``class'' the so-called ``normal curve of the \(\varphi\)'', which lies in a space of \((p-1)\) dimensions and has no singular points; here the \(\varphi\) are the ``adjoint curves of order \((n-3)\)'' for the homogenized \(f(z,s)=0\). For a birational transformation of \(f(z,s)=0\) into \(F(\zeta,\sigma)=0\) there is a corresponding linear \NFolio{14}{194}transformation of the \(\varphi\), so here we have invariance in the projective sense. In the geometric theory, representing all functions of the field as rational functions of the \(\varphi\) is called an ``invariant representation''.\srcfn{1)}{Cf., for example, Brill-Noether, section 8. For algebraic functions of several variables, the question whether the invariance can be reduced to invariance under linear transformation is not treated.}

Thus the \emph{linear system} of the \(\varphi\), or of the ``special groups'' they cut out, goes over into itself under every birational transformation and so is characterized by the field alone. It corresponds to the differential class in the arithmetic theory, where the invariance again shows directly in the definition: the defining properties are stated for \emph{every} function of the field taken as the independent variable.

\subsection*{\protect\HistoryTarget{14-6}6. Continuation of the comparison. Singular points.}The difference in how a point is understood explains why the ``singular points'' of curves, which cause particular difficulties in the algebraic-geometric theory, do not appear at all in the foundations of the arithmetic theory; and hence why the ``adjoint functions'' are not needed to build up the arithmetic theory, as they are in the geometric theory, but belong to particular, more advanced parts of the theory. On the other hand, the branch points do not appear in the foundations of the geometric theory; in fact, they drop out when the integrals are expressed in Aronhold's normal form (Hensel, no. 27, formula 80).

The definition of a singular point given in section 5 can be put this way: \(f(z,s)=0\) (or a curve in a higher-dimensional space) has at \(z=a,s=b\) (or \(z=a; s_i=b_i\)) \emph{a singular point if this system of values is taken at more than one point of the absolute Riemann surface} (point in the arithmetic sense) \emph{or if it is taken to higher order at one or more points.} In the latter case it is a point of the ramification polygon of both \(z\) and \(s\); this corresponds to the ``successive points'' of the geometric theory; the point is then a (higher) cusp of \(f(z,s)=0\) (or of the curve in the higher-dimensional space).

Since any function \(\eta\) of the field can by hypothesis be expressed rationally in terms of \(z\) and \(s\), by isomorphism each point of the absolute Riemann surface where \(z=a,s=b\) arises by assigning to every function \(\eta\), expressed in terms of \(z\) and \(s\), its value for \(z=a,s=b\). So for the point to be \emph{singular}, there must be at least \emph{one} \NFolio{14}{195}function \(\eta\) that for \(z=a,s=b\) takes several values or takes a system of values more than once. And since it can be expressed rationally in terms of \(z\) and \(s\), this can happen only if, in that expression, for \(z=a,s=b\) the \emph{numerator and denominator vanish at the same time.} It follows that the \emph{definition above is identical with the usual one, that \(f\), \(\frac{\p f}{\p z}\) and \(\frac{\p f}{\p s}\) vanish for \(z=a,s=b\). For} in this case \(\eta=\frac{\p f}{\p z}\Big/\frac{\p f}{\p s}\) is a function of the kind described, which is multivalued for \(z=a,s=b\), while in the opposite case every function, even if it takes the form \(0/0\), takes only one value.

With the arithmetic notion of a point, a singular point cannot occur, since two points count as different as soon as different systems of values are assigned to even \emph{one} function. But the notion of a singular point does not occur in the ideal theory on which the arithmetic notion of a point is based either, because the \emph{totality} of integral quantities of the field is always considered at once. For all finite singular points of \(F(z,\delta)=0\), where \(\delta\) is algebraic and integral over \(z\), are generated (according to the second definition and the end of section 3) by the ``double-point ideal'' \(\frf\). Now by the fundamental theorem the ramification ideal \(\mathfrak z\) is the greatest common divisor of all principal ideals \(F'(\delta)\); so for every prime ideal \(\frp\) one can give a \(\delta\) for which the corresponding \(\frf\) is not divisible by \(\frp\), and hence---since \(\frf\) is the greatest common divisor of \(F'(\delta)\) and \(F'(z)\)---at least one of the two principal ideals \(F'(\delta)\) and \(F'(z)\) is not divisible by \(\frp\). So there is \emph{no system of values for which all the \(F'(\delta)\) and \(F'(z)\) vanish at once}, and consequently the system of values \(z=a,\delta_i=b_i\) is taken at only \emph{one} point of the absolute Riemann surface; the \emph{totality of the integral algebraic functions of the field} (which can be interpreted as a curve in a space of infinitely many dimensions) \emph{has no finite singular point}; but only finite values enter into ideal theory.

But the basis functions \(\omega_1\ldots\omega_n\) of all integral quantities have no finite singular points either. By what we have just seen, a system of constants assigned isomorphically to all \emph{integral} functions already determines each point in the arithmetic sense \emph{uniquely}. So if a ``space curve'' defined by any \emph{integral} functions \(s_i\) has a finite singular point for \(s_i=\alpha_i\), there must be at least \emph{one integral} function \(\eta\) that takes several systems of values for \(s_i=\alpha_i\). Now if \(\omega_1\ldots\omega_n\) is a basis of all integral quantities, then because \(\delta=a_1\omega_1\ldots+a_n\omega_n\) with \emph{polynomial} coefficients \(a_i\), to each system of values of the \(\omega\) there corresponds only \emph{one} \NFolio{14}{196}system of values of the \(\delta\); hence the space curve defined by \(\omega_1\ldots\omega_n\) can have no finite singular point; and \emph{each point of the absolute Riemann surface} at which \(z\) is finite \emph{is already uniquely defined by a system of constants assigned isomorphically to the \(\omega\). The basis functions are just the functions \(\eta\) that become multivalued for \(s_i=\alpha_i\).} Introducing the basis of the integral quantities, for example in place of a basis \(1,\delta\ldots\delta^{n-1}\), thus avoids the difficulty with singular points.

In the geometric theory the task of generating all points of the absolute Riemann surface uniquely---or, more generally, of forming all functions that become infinite at given points---is carried out by means of adjoint forms and their quotients. A form \(\psi\) is called adjoint if \(\psi=0\) has at least an \((i-1)\)-fold point at every \(i\)-fold point of the ground curve \(f(z,s)=0\); a higher singular point must first be resolved into ordinary multiple points. That the \emph{most general function \(\eta=\frac{\psi}{\chi}\) must, to begin with, have both numerator and denominator vanish at a singular point of \(f(z,s)=0\)} was shown above; that they must be adjoint follows by considering the differentials that are finite everywhere. Conversely, that the conditions for being adjoint are also sufficient to form the most general function is what the ``residuation theorem'' shows; we will return to it in more detail. The adjoint functions thus take the place of the basis functions of the arithmetic theory.

Arithmetically, an \emph{adjoint form} corresponds to the numerator of a function of the field divisible by the \emph{``double-point ideal'' \(\frf\)}, provided that all the singular points are taken to be finite---as can always be arranged by a transformation. This gives formally the \emph{representation of the basis quantities \(\omega_1\ldots\omega_n\) as quotients of adjoint forms}, and hence the \emph{connection between the different forms of representation}, as follows:

If \(R(z)\) denotes the determinant of the substitution from a basis \(1,\delta\ldots\delta^{n-1}\) to a basis \(\omega_1\ldots\omega_n\), then conversely each \(\omega\) can be expressed as a polynomial in \(z\) and \(\delta\) divided by \(R(z)\); \(\omega_i=\frac{G_i(z,\delta)}{R(z)}\). Thus \(R(z)\omega_i\) belongs to the ring derived from \(\delta\), so by the definition of the conductor \(R(z)\) is divisible by \(\frf\) [from \((R(z))^2=\operatorname{Norm}\frf\) this divisibility follows only for \((R(z))^2\)]. Now since \(\omega_i\) is an integral function and stays finite for all finite \(z\), the numerator function \(G_i(z,\delta)\) must also be divisible by \(\frf\); \emph{the numerators and denominators of all the \(\omega_i\) are therefore adjoint.} \NFolio{14}{197}From this representation of the \(\omega\) it follows that all functions of the field can be represented as quotients of adjoints.

From what has gone before, the \emph{geometric theory} can be characterized as the \emph{theory of the ring derived from a quantity \(\delta\)} (order), as opposed to the arithmetic theory, which considers \emph{all} integral quantities at once. This makes it clear why the conductor of the ring---the singular points---plays a decisive role. One can give further analogies between the arithmetic theory of rings (orders) and the geometric theory. For instance, in taking intersections with adjoint curves the geometric theory never counts the intersections that fall at singular points, but considers only the point groups apart from them. Correspondingly, Dedekind\srcfn{1)}{Über die Anzahl der Idealklassen in den verschiedenen Ordnungen eines endlichen Körpers. (Festschrift Braunschweig 1877); \S\S~3--5. (The theorems stated in these sections for algebraic numbers hold word for word for algebraic functions of one variable.)} considers only ring ideals that are coprime to the conductor ideal \(\frf\), and sets out all the laws of divisibility for this domain of ideals, including unique decomposition into prime ideals.

The ``fundamental theorem of algebraic functions''\srcfn{2)}{M. Noether, Über einen Satz aus der Theorie der algebraischen Funktionen. Math. Ann. vol. 6 (1873).} underlying the geometric theory, or at least a direct consequence of it, also has an analogue in a certain sense in the arithmetic theory of rings. This theorem gives the conditions for a representation of the form
\[
\psi(z,s)=A(z,s)f(z,s)+B(z,s)\varphi(z,s),
\]
where all the quantities that occur are polynomials in \(s,z\) (more generally, homogeneous polynomials in \(x_1x_2x_3\)). From these conditions it follows\srcfn{3)}{Brill-Noether, no. 55.} that, using \(f(z,s)=0\), the quotient \(\frac{\psi}{\varphi}\) is always equal to a polynomial \(B(z,s)\) whenever it is adjoint to \(f\). This corresponds to the theorem in section 3 on which all these comparisons rest: the conductor \(\frf\) of a ring derived from \(\delta\) is the double-point ideal of \(f(z,\delta)=0\). For by the definition of the conductor, every integral algebraic quantity divisible by \(\frf\) belongs to the ring and so can be expressed as a polynomial in \(z\) and \(\delta\); and the theorem just mentioned says that such a quantity is an adjoint function.\srcfn{4)}{Here, following Dedekind, we always assume that \(\delta\) is an \emph{integral} algebraic quantity (which can always be arranged by transformation). Hensel and Landsberg treat the case \(f(z,s)=0\) that corresponds more closely to geometry, where \(s\) can also depend algebraically, but fractionally, on \(z\); cf. Hensel, nos. 26 and 29.}

\subsection*{\protect\HistoryTarget{14-7}7. Comparison between the residuation theorem and theorems of ideal theory.}The consequence of the ``fundamental theorem of algebraic functions'' just mentioned leads directly, in the geometric theory, to the ``residuation theorem'', \NFolio{14}{198}and thus to the foundation on which the whole geometric theory is built. In a certain respect, though, the residuation theorem is again more elementary than the other foundations: in arithmetic it can be stated as a direct consequence of the unique decomposition of ideals into prime ideals, or rather of the facts behind that decomposition theorem; so it does not rest on the higher theory of rings. Here is how one is led to this arithmetic form:

Take the ground curve \(f(z,\delta)=0\) so that---as can always be arranged by a fractional linear transformation of the variables---the singular points and the finitely many point groups at issue are all finite; and so that \(\delta\) is also algebraically and integrally dependent on \(z\), as can always be arranged by then making a linear transformation that is polynomial in the variables. A prime ideal \(\frp\) that generates a point \(P\) of the absolute Riemann surface at which \(z=a,\delta=b\) then corresponds to the point \(z=a,\delta=b\) on \(f(z,\delta)=0\); more generally, an ideal \(\fra=\frp_1^{\,\varrho_1}\ldots\frp_\sigma^{\,\varrho_\sigma}\) generates the point group consisting of the points \(z=a_i,\delta=b_i\) with their corresponding multiplicities; and all finite points of \(f(z,\delta)=0\) are generated this way. Since all functions \(g_1,g_2\ldots\) divisible by \(\frp\) vanish at a point \(P\), and since conversely the whole collection of functions \(g\) generates the ideal \(\frp\), the corresponding point on \(f\) is the intersection of \(g_1(z,\delta)=0,\ g_2(z,\delta)=0\ldots\) with \(f=0\); the same holds for the point group corresponding to an ideal \(\fra\). In fact, by the theorem that every ideal is the greatest common divisor of two principal ideals, two such curves always suffice to cut out a point group. In particular, the point group corresponding to a principal ideal is cut out by \emph{one} curve \(g(z,\delta)=0\) and conversely; the principal ideal corresponds to the complete intersection.

In the geometric theory two point groups \(A\) and \(B\) are called \emph{corresidual} if each makes up a complete intersection with the same point group \(R\). If these point groups are generated by the ideals \(\fra,\frb,\frr\), respectively, the relation between these ideals is \(\fra\cdot\frr=(\alpha),\ \frb\cdot\frr=(\beta)\), which shows that the ideals \(\fra\) and \(\frb\) are \emph{equivalent}. Conversely, the equivalence of two ideals, \(\fra=\eta\frb\), always implies this relation, by the theorem that every ideal can be turned into a principal ideal by \NFolio{14}{199}multiplying it by another ideal\srcfn{1)}{Cf. Dedekind, Zahlentheorie \S~181; for if \(\frr\) is chosen so that \(\fra\frr\) is equal to a principal ideal \((\alpha)\), we get \(\frb\frr=\eta^{-1}\Sic{119}\cdot(\alpha)\); and since \(\frb\frr\) contains only integral quantities, the same holds for \(\eta^{-1}\Sic{120}\cdot(\alpha)\), which is therefore also a principal ideal \((\beta)\).}; \emph{equivalent ideals and corresidual point groups are therefore identical notions.}

The \emph{residuation theorem} now says: \emph{If \(A\) and \(B\) are corresidual, they can be cut out by adjoint curves with the same residual group (outside the singular points).} Since the zeros and poles of a function are always corresidual, this also proves that the most general functions of the field can be represented as quotients of adjoint forms. In the language of ideal theory the residuation theorem simply comes down to this: if \(\fra\) and \(\frb\) are equivalent, then so are \(\fra\frf\) and \(\frb\frf\); here \(\frf\) denotes the double-point ideal. For then by the argument above there is always an ideal \(\frm\) such that \(\fra\frf\frm=(\alpha),\ \frb\frf\frm=(\beta)\) are principal ideals; \(\alpha=0\) and \(\beta=0\) are the adjoint curves that cut out the point groups \(A\) and \(B\), or the parts \(A'\) and \(B'\) of those groups away from the singular points.\srcfn{2)}{If \(\fra=\frf'\fra_1,\ \frb=\frf'\frb_1,\ \frf=\frf'\frf_1\), where \(\fra_1,\frb_1,\frf_1\) are coprime, then already \(\fra_1\frf\mathfrak n,\ \frb_1\frf\mathfrak n\) are principal ideals, with \(\mathfrak n\) coprime to \(\frf\). For any ideal can be turned into a principal ideal by multiplying it by an ideal coprime to a given ideal (D.-W. p. 214; or Zahlentheorie, \S~178, Theorem XI).} In arithmetic, then, the proof of the residuation theorem lies in being able to assign points to the prime ideals and in showing that equivalent ideals can be turned into principal ideals by multiplying them by one and the same ideal.

Corresidual point groups need not consist of the same number of points, just as equivalent ideals need not have the same degree. For example, all principal ideals are equivalent, and all point groups generated by a complete intersection are corresidual. This difference from equivalent polygons (divisors)\srcfn{3)}{A polygon \(A\) consists of finitely many points of the absolute Riemann surface; two polygons \(A\) and \(B\) are called equivalent if they are the zeros and poles of a function \(\eta\); \(\eta\) can then be represented by a quotient of polygons \(\eta=\frac{A}{B}\). (D.-W. \S\S~17 and 18.)} comes from the fact that the points at which \(z\) becomes infinite are not generated by prime ideals in \(z\). Thus in the representation of a function as a quotient of ideals, \(\eta=\frac{\fra}{\frb}\), which expresses the equivalence of \(\fra\) and \(\frb\), the zeros or poles of \(\eta\) at which \(z\) becomes infinite do not appear. So, for example, the principal ideal \((\alpha)\) \NFolio{14}{200}is the product of the prime ideals corresponding to the \emph{zeros} of the integral function \(\alpha\); the poles of \(\alpha\) do not appear, since \(\alpha\) becomes infinite only at points where \(z\) becomes infinite. To that extent, ideal theory is the exact analogue of the \emph{theory of forms} in the geometric theory, which likewise has only zeros and no poles.

In geometry one passes from forms to functions by taking quotients of forms of the same order; in arithmetic, what corresponds to this is the passage from ideal classes to invariantly defined polygon (divisor) classes. For since there is no longer a distinguished variable here, representing a function by a quotient of polygons gives \emph{all} its zeros and poles. The relation of an ideal class (class of corresidual point groups) to a polygon class is as follows: Let \(\mA\) and \(\mB\) be the polygons generated by the ideals \(\fra\) and \(\frb\), and let \(\mN\) be the polygon of the points at which \(z\) becomes infinite (the denominator polygon of \(z\) and of the polynomials in \(z\)). Then the equivalence of \(\fra\) and \(\frb\) implies that of \(\mA\) and \(\mB\) if and only if \(\fra\) and \(\frb\) have the same degree; in general it implies only the equivalence of \(\mA\mN^\varrho\) and \(\mB\mN^\sigma\) \((\varrho\ne\sigma)\). So dividing ideals (or corresidual point groups) into classes brings infinitely many polygon classes together into one class, and can also be seen as dividing the polygons into classes modulo a power of \(\mN\).\srcfn{1)}{Hensel-Landsberg, lecture 25, p. 438. --- If we represent the two variables \(z\) and \(s\) by quotients of polygons, this can be seen as binary homogenization of each of these variables; if, in particular, we choose \(z\) and \(s\) to have the same denominator polygon, we get the ternary homogenization usual in geometry.}

The residuation theorem for corresidual point groups with different numbers of points comes up only in purely geometric questions. In its application to algebraic functions, only the case of corresidual points equal in number actually comes up, the case that corresponds to polygon classes. The ``complete linear system'' generated by a point group, i.e., all point groups corresidual to it and with the same number of points, corresponds exactly to the polygon class generated by the corresponding polygon; the notions of the ``sum of two complete linear systems'' and the ``product of two polygon classes'' also coincide. That such a complete linear system contains only finitely many linearly independent point groups follows directly from the residuation theorem, which reduces the dimension of the system (the number of linearly independent point groups) to the dimension of all adjoint \NFolio{14}{201}curves of an arbitrary but fixed order that pass through the residual group. To go on to determine this dimension, and so reach the Riemann--Roch theorem, the geometric theory first deduces the ``reduction theorem'' (theorem on fixed points)\srcfn{1)}{Brill-Noether, no. 58.} from the residuation theorem; and from it the Riemann--Roch theorem.

Just as in the geometric theory, the arithmetic theory shows that each class of polygons has finite dimension, and determines its dimension by means of a special basis of the integral quantities, a normal basis defined using the complementary module; it thus reaches the Riemann--Roch theorem as a consequence of the relation between the complementary module and the ramification polygon. The reduction theorem also appears in D.-W.'s account\srcfn{2)}{D.-W., \S~30, no. 2.}, though not as a foundation as in the geometric theory. Since the basis corresponds to the adjoint functions, as mentioned in section 6, there is a certain correspondence here too between the tools the theories use. In sum, the concepts formed in the two theories essentially coincide, though, leaving their formulation aside, they differ in their arrangement. The two theories arose independently, the geometric one a decade earlier. Note also that the Riemann--Roch theorem originally appears, in Riemann and Roch and also in Weierstrass, as a rank theorem; it concerns the rank of the matrix \((\varphi_i(x_\varkappa))\), where the \(\varphi\) run through the \(p\) adjoint curves of order \(n-3\), and the \(x\) through the points of the residual group.

\subsection*{\protect\HistoryTarget{14-8}8. Transcendental questions for algebraic functions and algebraic numbers.}Hilbert in particular pointed out analogies between transcendental questions for algebraic functions and for algebraic numbers\srcfn{3)}{Mathematische Probleme, problem 12. (Göttinger Nachrichten 1900).}; they are essentially questions of existence. Thus Riemann's question about the existence of an algebraic function for a given Riemann surface (hence also for given branch points) corresponds to the question about the existence of algebraic number fields with a prescribed group and discriminant.\srcfn{4)}{The analogy suggests treating algebraic functions starting from the group; R. König did this as a special case of more general questions. Cf. especially Riemannsche Funktionen- und Differentialsysteme in der Ebene (J. f. M. vol. 148) and Math. Ann. 78, 79. In König's treatment a special finitely generated module over \(K(z)\) takes the place of the algebraic field; only the ``class property'' holds.} But while for algebraic functions existence can be proved in general, for algebraic number fields the proof has succeeded only for particular ground fields (the rational \NFolio{14}{202}numbers, quadratic number fields) and only for Abelian groups.\srcfn{1)}{Only the simple case of the groups that occur in equations of the third and fourth degrees, and of some very special groups in equations of degree 8, can be dealt with over arbitrary ground fields: G. Bucht, Über einige algebraische Körper 8. Grades (Arkiv f. Math., Astron. och Physik, vol. 6, no. 30). Cf. also E. Noether, Gleichungen mit vorgeschriebener Gruppe and Seidelmann's dissertation cited there. (Math. Ann. 78).} Here we have Kronecker's theorem that every Abelian number field over the rational numbers can be built up from fields of roots of unity, and the corresponding theorems of Fuëter\srcfn{2)}{Math. Ann. 75.} and Hecke\srcfn{3)}{Math. Ann. 76.} for relatively Abelian number fields. Thus transcendental means---the exponential function and modular functions---actually give the number fields sought, in contrast to the pure existence proof for algebraic functions.

The existence of the everywhere finite integrals comes before the existence proof for algebraic functions. An analogue of this is the existence, in an algebraic number field, of ``singular primary numbers'', defined with respect to a prime number \(l\), whose \(l\)th roots are relatively unramified and give the first building blocks for the class field.\srcfn{4)}{Furtwängler, Reziprozitätsgesetze für Potenzreste mit Primzahlexponenten in algebraischen Zahlkörpern. Math. Ann. 67 and 72.} The proof of existence makes essential use of the theorem that the number field always has prime ideals with prescribed residue characters; this theorem can therefore be seen as an analogue of the boundary value problem on which the existence of everywhere finite integrals rests.

The everywhere finite integrals give a transcendental criterion for deciding whether two polygons belong to the same class (whether two point groups with the same number of points are corresidual), namely through Abel's theorem, which says that the integrals of the first kind, taken over ``corresidual paths'', vanish; or through the corresponding differential theorem and its converse.\srcfn{5)}{Cf., for example, the form given by M. Noether (Ann. 37). Since the residuation theorem grew historically out of Abel's theorem, the geometric theory speaks of the ``sum'' of point groups and linear systems, after the sums of integrals, in contrast to the ``product'' of the classes in the arithmetic theory.}

The analogue of Abel's theorem for algebraic number fields is the ``reciprocity law for \(l\)th power residues'', which gives, for the field itself or at least for a suitable extension field, a \NFolio{14}{203}criterion for two ideals to belong to the same class. Its content can also be put this way: in this extension field the singular primary numbers have the same residue character with respect to all ideals of the same class. This last fact holds in the field itself too, but there it does not coincide with the reciprocity law.\srcfn{1)}{Furtwängler, loc. cit., Annalen 67 (cf. the introduction).}

Finally, Hensel's theory of \(p\)-adic numbers provides the analogue of power series expansion for algebraic functions; for this, see Hensel's report.

\providecommand{\frH}{\mathfrak H}
\providecommand{\frK}{\mathfrak K}
\providecommand{\frM}{\mathfrak M}
\providecommand{\frN}{\mathfrak N}
\providecommand{\frG}{\mathfrak G}
\providecommand{\frS}{\mathfrak S}
\providecommand{\tmod}[1]{\;(\operatorname{mod} #1)}

\setcounter{footnote}{0}
\PaperStart{15}{1919}{The finiteness of the system of integral invariants of binary forms}\NFolio{15}{138}
\Example{5}
\begin{center}
{\Large\bfseries The finiteness of the system of integral invariants of binary forms.\par}
\vspace{1em}
\emph{Nachrichten von der Gesellschaft der Wissenschaften zu Göttingen} 1919, pp. 138--156
\end{center}

\vspace{6em}
\begin{center}
By\par
\vspace{0.5em}
Emmy Noether in Göttingen.\par
\vspace{1em}
Presented by F. Klein at the meeting of March 27, 1919.
\end{center}

\makeatletter\tagsleft@true\makeatother

In what follows I prove this extension of the familiar finiteness theorem: \emph{All polynomial invariants with integer coefficients of a system of binary ground forms are polynomials with integer coefficients in finitely many of them.} Here, as usual, by ``invariant'' I always mean a polynomial invariant of a ground form or a system of ground forms, and specifically an invariant under the coefficient transformation induced by the group of \emph{all} linear transformations.

The proof rests on strengthening the Mertens–Hilbert finiteness proof to retain integer coefficients\srcfn{1)}{F. Mertens, Wiener Sitzungsberichte Jan. 1889; D. Hilbert, \emph{Math. Ann.} vol. 33 (1889) [dated March 1888]. The two proofs, developed independently of one another following Mertens, Crelle vol. 100, agree in substance.}. That proof can be described as follows: We split the ground forms into their linear factors---or, more precisely, assign to each ground form a product of linear forms---so that each invariant \(I\) becomes an invariant of these linear forms, and thus a function of the homogenized roots. This function must satisfy three conditions: 1) invariance, 2) weight conditions, 3) symmetry conditions. Conditions 2) and 3) are necessary for \(I\) to be a polynomial in the coefficients of the ground forms. Condition 1) \NFolio{15}{139}is met by expressing \(I\) as a polynomial in the determinants of the linear forms; condition 2), by taking certain power products of the determinants as the new arguments in place of the individual determinants. Condition 3) now says simply that \(I\) becomes a symmetric polynomial in \emph{rows of quantities}, and conversely that every such symmetric function of rows of quantities becomes an invariant of the ground forms. \emph{Thus the elementary symmetric functions of these rows of quantities give the complete system.}

If we now consider only \emph{integral} invariants, condition 1) can be met just as above once the sharper theorem has been proved for invariants of linear forms: \emph{All integral invariants of binary linear forms are polynomials with integer coefficients in the determinants of these linear forms}. I show in \S~3 that this is indeed so, in the following form: The full set of relations among these determinants modulo any prime number agrees with the full set of identical relations; that is, the module corresponding to these relations remains a prime module modulo every prime number. The proof proceeds by normalizing the residue classes with respect to the module of the quadratic forms that correspond to the quadratic relations among the determinants. The quadratic forms then turn out to be an \emph{integral} basis of the module, modulo every prime number, whereas until now they were known to be a module basis only if integrality was disregarded.

Condition 2) calls for no change, since introducing the power products does not affect the numerical coefficients. Condition 3) now says that \(n_1!\ldots n_\mu! I\) (where \(n_1,\ldots,n_\mu\) are the degrees of the individual ground forms) becomes an integral symmetric function of rows of quantities, and conversely that every integral symmetric function of these rows becomes an integral invariant. Now these integral symmetric functions of rows do have an integral basis, as is easy to show, though the elementary functions alone no longer suffice. From this, Hilbert's theorem on the integral module basis gives an integral basis for the \(I\) themselves as well.

\S~1 collects the special finiteness theorems corresponding to conditions 1), 2), and 3), from which the finiteness proof then follows in \S~2. The special finiteness theorems corresponding to condition 3) also give the \emph{finiteness of the integral invariants of finite groups of substitutions with integer or algebraic integer coefficients}, as is briefly explained in \S~4.

\section*{\S~1. Special finiteness theorems.}

I \NFolio{15}{140}first give the following special finiteness theorems, which will serve to meet the conditions of invariance, weight, and symmetry mentioned in the introduction:

\textbf{I.} \emph{Every integral invariant of a system of binary linear forms is a polynomial with integer coefficients in the determinants of these linear forms} (the proof will be given in \S~3).

\textbf{II.} \emph{Every system \(\frS\) of power products of \(n\) variables with nonnegative exponents that contains, along with any two of its power products \(f\) and \(g\), their quotient whenever that quotient is a polynomial in the variables, has a finite multiplicative basis \(f_1,\ldots,f_k\) of functions from \(\frS\), so that every \(f\) in \(\frS\) has a representation \(f=f_1^{\lambda_1}\cdots f_k^{\lambda_k}\), with nonnegative exponents \(\lambda_1,\ldots,\lambda_k\).}

Indeed, by Hilbert's theorem on the module basis there are finitely many functions from \(\frS\), \(f_1,\ldots,f_k\), each actually involving the \(x\)'s, such that every nonconstant \(f\) in \(\frS\) belongs to the module they generate: \(f\equiv0\modu{(f_1,\ldots,f_k)}\). It follows that for every \(f=x_1^{i_1}\cdots x_n^{i_n}\) there is at least \emph{one} \(f_\nu=x_1^{\nu_1}\cdots x_n^{\nu_n}\) such that \(\nu_1\leqq i_1;\ldots\nu_n\leqq i_n\). In the representation
\[
        f=x_1^{i_1-\nu_1}\cdots x_n^{i_n-\nu_n} f_\nu = A f_\nu\srcfnmark{1)}
\]
\srcfntext{1)}{This representation can also be proved directly, and conversely Hilbert's theorem then follows from it: cf. P. Gordan: Neuer Beweis des Hilbertschen Satzes über homogene Funktionen, Gött. Nachr. 1899. For another direct proof of this representation, from which Theorem II is then also derived, see A. Ostrowski: Über die Existenz einer endlichen Basis bei gewissen Funktionensystemen (\emph{Math. Ann.} 78, 1916) \S~2,1 and \S~3,2. The special case of Theorem II used in \S~2, where the exponents range over all nonnegative solutions of a system of Diophantine equations, is already in Gordan-Kerschensteiner: \emph{Vorlesungen über Invariantentheorie}, vol. I, p. 199.} \(A\) belongs to \(\frS\) by hypothesis, but has lower degree in the variables \NFolio{15}{141}than \(f\), so repeating the argument finitely many times proves the assertion (to make the representation hold for \(f=1\) as well, one need only set all the exponents \(\lambda\) equal to zero).

\textbf{III.} \emph{All symmetric polynomials with integer coefficients in \(n\) rows of quantities are polynomials with integer coefficients in finitely many of them.}

For if \(\tau_1(x),\ldots,\tau_n(x)\) denote the elementary symmetric functions of the indeterminates \(x_1,\ldots,x_n\), then for every exponent \(k\) there is an identity
\[
        x_i^k = G_0^{(k)}(\tau)+x_iG_1^{(k)}(\tau)+\cdots+x_i^{n-1}G_{n-1}^{(k)}(\tau),
        \qquad (i=1,2,\ldots,n),
\]
where \(G_0^{(k)},\ldots,G_{n-1}^{(k)}\) are polynomials with integer coefficients in the \(\tau(x)\). Now let \(x_i,y_i,\ldots,z_i\) be the elements of the \(i\)th row; these identities and the corresponding ones for \(y,\ldots,z\) express all the special (uniform) symmetric functions
\[
        \sum_{i=1}^n x_i^{\alpha}y_i^{\beta}\cdots z_i^{\gamma}
\]
as polynomials with integer coefficients in the finitely many functions
\[
        \sum_{i=1}^n x_i^{a}y_i^{b}\cdots z_i^{c}
        \qquad
        (0\le a<n,\;0\le b<n,\;\ldots,\;0\le c<n)
\]
and in the elementary symmetric functions \(\tau(x),\tau(y),\ldots,\tau(z)\).\srcfn{1)}{Hilbert, loc. cit., includes the power sums in the basis in place of the \(\tau(x),\ldots,\tau(z)\), so that his basis, too, consists only of uniform functions, but the representation no longer need have integer coefficients.} If we are dealing with the most general symmetric functions of the \(n\) rows, a case that does not arise below, we see in the same way that the functions
\[
        \sum x_{i_1}^{a_1}y_{i_1}^{b_1}\cdots z_{i_1}^{c_1}
              x_{i_2}^{a_2}y_{i_2}^{b_2}\cdots z_{i_2}^{c_2}
              \cdots
              x_{i_n}^{a_n}y_{i_n}^{b_n}\cdots z_{i_n}^{c_n},
\]
where \(0\le a_\lambda<n;\;0\le b_\lambda<n;\;\ldots;\;0\le c_\lambda<n\) and \(i_1,i_2,\ldots,i_n\) run through all permutations, together with the \(\tau(x),\tau(y),\ldots,\tau(z)\), form an integral basis.

\textbf{IV.} \emph{Let \(F_1(x),\ldots,F_k(x)\) be polynomials with integer coefficients in \(x_1,\ldots,x_n\), and let \(a\) be a fixed integer. Then all functions \(\frac{G(F)}{a}\), where \(G\) is a polynomial with integer coefficients, that have integer coefficients as polynomials in the \(x\)'s are polynomials with integer coefficients in finitely many of them.}

For by Hilbert's theorem on the integral module basis \NFolio{15}{142}we have, for every such \(\frac{G(F)}{a}\), a representation:
\[
 \frac{G(F)}{a}
 =
 A_1(F_1\ldots F_k)\frac{G_1(F)}{a}
 +\cdots+
 A_\varrho(F_1\ldots F_k)\frac{G_\varrho(F)}{a},
\]
where \(A_1,\ldots,A_\varrho\) are polynomials in the \(F\) with integer coefficients, and \(\frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}\) belong to the system. The functions
\[
        F_1=\frac{aF_1}{a},\ldots,F_k=\frac{aF_k}{a};
        \quad
        \frac{G_1(F)}{a},\ldots,\frac{G_\varrho(F)}{a}
\]
therefore form the desired basis.

\setcounter{equation}{0}
\section*{\S~2. Finiteness of the integral binary invariants.}

Let \(x,y\) be binary variables subjected to a transformation with \emph{indeterminate} coefficients
\begin{equation}
        x=s_{11}x'+s_{12}y';\qquad y=s_{21}x'+s_{22}y';
\end{equation}
let \(f\) be a binary ground form whose coefficients are \emph{indeterminates}. Then by (1) we have
\begin{equation}
        f=a_0x^n+a_1x^{n-1}y+\cdots+a_ny^n
        =a'_0x'^n\Sic{126}+a'_1x'^{\,n-1}y'+\cdots+a'_ny'^n.
\end{equation}
As usual, by an \emph{integral invariant} of \(f\) we mean a polynomial \(I(a)\) with \emph{integer coefficients} such that
\begin{equation}
        I(a')=|s_{ik}|^\varrho I(a),\qquad \text{(identically in \(a,s_{ik}\))}\srcfnmark{1)};
\end{equation}
\srcfntext{1)}{If, as is often done in invariant theory, we write \(f\) with binomial coefficients, \(f=b_0x^n+\binom n1b_1x^{n-1}y+\cdots+b_ny^n\), then the domain of all \emph{integral} invariants \(I(b)\) is larger than that of the \(I(a)\), and the arguments used to prove finiteness fail; \(I(b)\) is no longer a polynomial with integer coefficients in the roots.} integral invariants of a system of ground forms are defined in the same way. We may also include homogeneity in the coefficients of each ground form in the definition, since the remaining invariants can be formed by taking linear combinations with integer coefficients of invariants homogeneous in each ground form separately.

Alongside (2) I now consider a \emph{special} binary form \(g\), namely the product of \(n\) linear forms whose coefficients are again \emph{indeterminates}:
\begin{align}
        g&=(\alpha_1x+\beta_1y)(\alpha_2x+\beta_2y)\cdots(\alpha_nx+\beta_ny)\notag\\
         &=\sigma_0(\alpha,\beta)x^n+\sigma_1(\alpha,\beta)x^{n-1}y+\cdots+\sigma_n\Sic{127}(\alpha,\beta)y^n\notag\\
         &=(\alpha_1'x'+\beta_1'y')(\alpha_2'x'+\beta_2'y')\cdots(\alpha_n'x'+\beta_n'y')\notag\\
         &=\sigma_0'x'^n+\sigma_1'x'^{\,n-1}y'+\cdots+\sigma_n'\Sic{128}y'^n.
\end{align}
Thus \(\sigma_0(\alpha,\beta),\sigma_1(\alpha,\beta),\ldots,\sigma_n(\alpha,\beta)\) denote the homogenized elementary symmetric \NFolio{15}{143}functions, and the transformed coefficients \(\sigma'_i\) are equal to \(\sigma_i(\alpha',\beta')\).

Because these elementary functions are algebraically independent, to each relation
\begin{equation}
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identically in \(\alpha,\beta\)}]
\end{equation}
there corresponds another:
\begin{equation}
        G(\sigma_0,\sigma_1,\ldots,\sigma_n)=0
        \quad [\text{identically in \(\sigma_0,\ldots,\sigma_n\)}],
\end{equation}
and hence, for indeterminates \(a_0,\ldots,a_n\),
\begin{equation}
        G(a_0,a_1,\ldots,a_n)=0
        \quad [\text{identically in \(a_0,\ldots,a_n\)}].
\end{equation}

Now under the substitution \(a_i=\sigma_i(\alpha,\beta)\), each integral invariant \(I(a)\) of \(f\) corresponds to an integral invariant \(I(\sigma)=H(\alpha,\beta)\) of \(g\), where \(H\) is a polynomial in \(\alpha,\beta\) with integer coefficients. For this invariant, relation (3) becomes
\begin{equation}
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identically in \(\sigma,s_{ik}\)}],
\end{equation}
and since \(\sigma'=\sigma(\alpha',\beta')\), it follows from (8) that
\begin{equation}
        H(\alpha',\beta')=|s_{ik}|^\varrho H(\alpha,\beta)
        \quad [\text{identically in \(\alpha,\beta;s_{ik}\)}].
\end{equation}
\(I(\sigma)=H(\alpha,\beta)\) \emph{thus becomes an integral invariant of the \(n\) linear forms} \((\alpha_i x+\beta_i y)\). Conversely, let \(H(\alpha,\beta)\) be an integral invariant of these \(n\) linear forms, so that (9) holds, and suppose also that \(H(\alpha,\beta)\) equals a polynomial \(I(\sigma)\) in the \(\sigma\) with integer coefficients. Since then
\[
        H(\alpha',\beta'\Sic{129})=I(\sigma(\alpha',\beta'))=I(\sigma'),
\]
we can also write (9) as
\begin{equation*}
        I(\sigma')=|s_{ik}|^\varrho I(\sigma)
        \quad [\text{identically in \(\alpha,\beta;s_{ik}\)}],\tag{9a}
\end{equation*}
and from this, by (5) and (6), (8) follows as well; and by (7), so does (3). \emph{Thus to every integral invariant \(I(a)\) there corresponds an integral invariant \(H(\alpha,\beta)=I(\sigma)\) of the \(n\) linear forms, and conversely.} If, further, \(I_1(a),\ldots,I_k(a)\) is an integral basis of all the \(I(a)\Sic{130}\), then \(H_1(\alpha,\beta),\ldots,H_k(\alpha,\beta)\) is an integral basis of all the \(H(\alpha,\beta)\) that are also polynomials \(I(\sigma)\) \NFolio{15}{144}in the \(\sigma\) with integer coefficients; and here too the converse follows by (5), (6), (7). \emph{So to prove that there is an integral basis for all the \(I(a)\), it is enough to prove it for all integral invariants \(H(\alpha,\beta)\) that are also polynomials \(I(\sigma)\) with integer coefficients; and the basis \( H_1(\alpha,\beta)=I_1(\sigma),\ldots H_k(\alpha,\beta)=I_k(\sigma) \) gives the basis \(I_1(a),\ldots I_k(a)\) for the \(I(a)\).}

Now let \(H(\alpha,\beta)=I(\sigma)\) range over all the integral invariants of (4). Since by (3) every invariant is homogeneous in the \(\sigma\)'s, and by (4) each \(\sigma\) is homogeneous and linear in the coefficients of each linear form, \(H(\alpha,\beta)\) is homogeneous in each row \(\alpha_i\beta_i\) and of the same degree in every row; moreover, it is of course a symmetric function of the \(n\) rows. Conversely, by the fundamental theorem of symmetric functions every integral symmetric function \(H(\alpha,\beta)\) of the \(n\) rows that is separately homogeneous and of the same degree in each row is a polynomial with \emph{integer coefficients} in the \(\sigma\)'s; so by the above it is an invariant \(I(\sigma)\) as soon as \(H(\alpha,\beta)\) is invariant. The integral invariants of (4) are thus precisely the functions \(H(\alpha,\beta)\) with integer coefficients that have the following properties:
\[
\begin{array}{ll}
1) & \text{integral invariant of the \(n\) linear forms \(\alpha_i x+\beta_i y\);}\\
2) & \text{separately homogeneous and of the same degree in each of the \(n\) rows \(\alpha_i,\beta_i\);}\\
3) & \text{symmetric in the \(n\) rows \(\alpha_i,\beta_i\).}
\end{array}
\]
By the special finiteness theorem I, condition 1) makes \(H(\alpha,\beta)\) a polynomial with integer coefficients in the determinants
\[
        (ik)=\alpha_i\beta_k-\beta_i\alpha_k,
\]
so that
\[
        H(\alpha,\beta)=G((ik)).
\]
In this expression we can also express the symmetry formally by applying all permutations of the \(n\) rows to \(G((ik))\):
\begin{equation}
        n!\,H(\alpha,\beta)
        =
        G^{(1)}((ik))+G^{(2)}((ik))+\cdots+G^{(n!)}((ik))
        =G^*((ik)).
\end{equation}
Thus \(G^*\) contains, along with each power product \(P\) of the \((ik)\), the sum \(Q=P^{(1)}+\cdots+P^{(n!)}\) over all permutations of \(P\); specifically, \(G^*\) is a linear combination with integer coefficients of finitely many \(Q\)'s, \(G^*=\sum cQ\). Since the \(Q\)'s satisfy conditions 1), 2), and 3) and so are themselves invariants, it is enough to consider the \(Q\)'s in place of \(G^*((ik))\).

Now let \(P\) range over the system \(\frS\) of all power products of the \((ik)\) that occur in the \(Q\)'s, that is, those that satisfy condition 2). If the quotient of two \(P\)'s is a \emph{polynomial} in the \((ik)\), it too satisfies condition 2) and so belongs to \(\frS\). By \NFolio{15}{145}Theorem II there are thus finitely many such \(P\)'s, say \(P_1,\ldots,P_\varrho\), such that every \(P\) can be expressed in the form
\[
        P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}
\]
with nonnegative exponents \(\lambda\). Applying all the permutations gives
\[
        Q=
        P_1^{(1)\lambda_1}\cdots P_\varrho^{(1)\lambda_\varrho}
        +\cdots+
        P_1^{(n!)\lambda_1}\cdots P_\varrho^{(n!)\lambda_\varrho}.
\]
Thus \(Q\) is an integral symmetric function of the \(n!\) rows of quantities with \(\varrho\) elements each:
\[
        P_1^{(1)}\ldots P_\varrho^{(1)};
        \quad
        P_1^{(2)}\ldots P_\varrho^{(2)};
        \quad \ldots;\quad
        P_1^{(n!)}\ldots P_\varrho^{(n!)},
\]
and hence, by Theorem III, a polynomial with integer coefficients in finitely many symmetric functions of these rows. These basis functions are themselves quantities \(Q\) or elementary symmetric functions of the \(n!\) elements \(P_i^{(1)},P_i^{(2)},\ldots,P_i^{(n!)}\); they therefore satisfy conditions 1), 2), and 3) and are integral invariants
\begin{equation}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma).
\end{equation}
By (10), since \(G^*=\sum cQ\), every \(H(\alpha,\beta)=I(\sigma)\) is thus of the form
\[
        H(\alpha,\beta)=I(\sigma)=\frac1{n!}\Phi(I_1,\ldots,I_l),
\]
where \(\Phi\) is a polynomial with integer coefficients; conversely, \(\frac1{n!}\Phi\) is an integral invariant as soon as it is integral in \(\alpha,\beta\). Thus by Theorem IV we can add finitely many more invariants \(I_{l+1}(\sigma),\ldots,I_k(\sigma)\) to the invariants (11), so that
\[
\begin{gathered}
        H_1(\alpha,\beta)=I_1(\sigma);\ldots;H_l(\alpha,\beta)=I_l(\sigma);
        \\
        H_{l+1}(\alpha,\beta)=I_{l+1}(\sigma);\ldots;H_k(\alpha,\beta)=I_k(\sigma)
\end{gathered}
\]
\emph{form an integral basis of all the invariants \(H(\alpha,\beta)=I(\sigma)\), which proves the theorem for a single ground form.}

For a system of ground forms, as noted above, we may assume that the invariants are homogeneous in the coefficients of each ground form. We again replace the general ground forms by forms that are each a product of linear forms. Their invariants are then: 1) invariants \NFolio{15}{146}of these linear forms; 2) separately homogeneous in the rows formed from the coefficients of the linear forms, and of the same degree in the rows of each individual ground form; 3) symmetric in the rows of each individual ground form. Conversely, once again, every integral invariant of all the linear forms that satisfies these conditions corresponds to an integral invariant of the system of ground forms. The proof runs exactly parallel to the one just given: to each power product \(P=P_1^{\lambda_1}\cdots P_\varrho^{\lambda_\varrho}\) of the individual determinants that satisfies the weight conditions (Theorems I and II), we apply all \(N=n_1!n_2!\cdots n_\mu!\) permutations, where \(n_1,\ldots,n_\mu\) are the degrees of the ground forms. In this way \(N\cdot I\) becomes an integral symmetric function of \(N\) rows of \(\varrho\) elements each, which gives the integral basis for all \(N\cdot I\) and hence, by Theorem IV, the integral basis for all \(I\).

\setcounter{equation}{0}
\section*{\S~3. The basis of the integral invariants of binary linear forms.}

It remains to prove the special finiteness theorem I. By a familiar theorem first proved by Clebsch, all polynomial invariants of the \(n\) linear forms \(\alpha_i x+\beta_i y\) are polynomials in the determinants \((ik)\). In particular, all \emph{integral} invariants of these linear forms are polynomials in these determinants, but not necessarily with integer coefficients.

\emph{I show below that the identical relations among the \((ik)\) always make it possible to give this expression with integer coefficients as well.}

In formulas and in the language of module theory, this is expressed as follows: Let \(\xi_{ik}\), where \(i<k\), be indeterminates. Then the set of all polynomials \(F(\xi_{ik})\) with integer coefficients for which \(F((ik))\) vanishes identically in \(\alpha,\beta\) forms a module \(\frM\); for the sum of two \(F\)'s, as well as the product of an \(F\) by an arbitrary polynomial in the \(\xi_{ik}\) with integer coefficients, also belongs to this set. In formulas, from
\[
        F((ik))=0\quad [\text{identically in \(\alpha,\beta\)}]
\]
it follows that
\[
        F(\xi_{ik})\equiv0 \bmod \frM\quad [\text{identically in \(\xi_{ik}\)}],
\]
and conversely.

I now show \NFolio{15}{147}that the exact analogue holds: From
\[
        F((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]

\begin{equation}
        \text{it follows that}\qquad
        F(\xi_{ik})\equiv0\pmod{(\frM,p)}
        \quad [\text{identically in \(\xi_{ik}\)}],
\end{equation}
and conversely, for \emph{every} prime number \(p\). Thus \emph{\(\frM\) is also identical with the module \(\frM_p\) corresponding to the totality of relations among the \((ik)\) modulo \(p\),} which consists of all polynomials \(F(\xi_{ik})\) with integer coefficients for which \(F((ik))\) vanishes identically in \(\alpha,\beta\) modulo \(p\).

Here is how (1) \emph{asserts that a representation with integer coefficients is possible}: (1) can also be written in this form: From \(F((ik))=p\cdot H(\alpha,\beta)\) [identically in \(\alpha,\beta\)] it follows that
\[
        F(\xi_{ik})-p\cdot G(\xi_{ik})\equiv0\pmod{\frM}
        \quad [\text{identically in \(\xi_{ik}\)}],
\]
so by the definition of \(\frM\) we have:
\[
        F((ik))=p\cdot G((ik))\quad [\text{identically in \(\alpha,\beta\)}]\srcfnmark{1)}.
\]
\srcfntext{1)}{This last step also proves the converse of (1).} This gives \(p\cdot H(\alpha,\beta)=p\cdot G((ik))\), or:
\[
        H(\alpha,\beta)=G((ik)).
\]
Thus if there is a representation
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1}\cdots p_\varrho^{\lambda_\varrho}}
        F((ik)),
\]
where \(p_1,\ldots p_\varrho\) are prime numbers, we also have:
\[
        H(\alpha,\beta)
        =
        \frac1{p_1^{\lambda_1-1}\cdots p_\varrho^{\lambda_\varrho}}
        G((ik)).
\]
Repeating this finitely many times gives a representation with integer coefficients.

To prove (1), let
\[
        f_{ik,rs}=\xi_{ik}\xi_{rs}-\xi_{ir}\xi_{ks}+\xi_{is}\xi_{kr},
        \qquad i<k<r<s
\]
denote the forms in the indeterminates \(\xi_{ik}\) corresponding to the quadratic relations among the \((ik)\):
\[
        (ik)(rs)-(ir)(ks)+(is)(kr)=0;
\]
and let \(\frN=(f_{ik,rs})\) denote the module of polynomials with integer coefficients generated by them. We have the implications:
\[
        F(\xi_{ik})\equiv0\pmod{\frN}
        \quad\text{thus implies:}\quad
        F((ik))=0\quad [\text{identically in \(\alpha,\beta\)}]
\]
and
\begin{equation}
\begin{array}{rcl}
        \text{from }F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\\
        \text{it follows that }F((ik))&\equiv&0\pmod p\quad[\text{identically in \(\alpha,\beta\)}].
\end{array}
\end{equation}
I now show, by normalizing the residue classes modulo \(\frN\), that the converse of (2) also holds, which will prove \(\frN=\frM=\frM_p\) and \NFolio{15}{148}hence (1). Here \(\frN=\frM\) is the special case of \(\frN=\frM_p\) for \(p=0\); \emph{the case \(p=0\) is included throughout the arguments that follow.} In other words: \emph{The \(f_{ik,rs}\) form an integral module basis of \(\frM_p\), in particular also of \(\frM_0=\frM\).}

\medskip\noindent\emph{a) The case of two or three rows \(\alpha_i\beta_i\).} Since there are not yet four distinct indices, \(\frN\) is the zero module. We must therefore show that
\begin{equation}
\begin{gathered}
        F((ik))\equiv0\pmod p\quad\text{[identically in \(\alpha,\beta\)]}\quad\text{implies:}\\[2pt]
        F(\xi_{ik})\equiv0\pmod p\quad\text{[identically in \(\xi_{ik}\)]},
\end{gathered}
\end{equation}
which will prove (1) with \(\frM=\frM_p=0\).

Since the condition \(F((ik))\Sic{131}=p\cdot H(\alpha,\beta)\) must hold separately for the components that are \emph{homogeneous} in the individual rows, throughout it is enough to assume \emph{that \(F((ik))\) is homogeneous in each individual row, and thus that \(F(\xi_{ik})\) is homogeneous in each index}. Now for two rows there is only \emph{one} determinant \((12)\) and the corresponding indeterminate \(\xi_{12}\). By the assumed homogeneity, then, \(F=c\cdot\xi_{12}^{\varkappa}\). But from
\[
        c\cdot\,(12)^\varkappa\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]
it always follows, since \((12)\not\equiv0\pmod p\) [identically in \(\alpha,\beta\)], that \(c\equiv0\pmod p\); thus
\[
        F(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}],
\]
which proves (3) and hence (1).

For three rows we have the determinants \((12),(13),(23)\), with corresponding indeterminates \(\xi_{12},\xi_{13},\xi_{23}\), so that
\[
        F=\sum c\,\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}.
\]
Now let \(F\) have degrees \(\sigma_1,\sigma_2,\sigma_3\) in the indices \(1,2,3\). Then we have the system of equations
\[
        \sigma_1=\tau_{12}+\tau_{13},\qquad
        \sigma_2=\tau_{12}+\tau_{23},\qquad
        \sigma_3=\tau_{13}+\tau_{23}
\]
with the unique inverse
\[
        \tau_{12}=\frac12(\sigma_1+\sigma_2-\sigma_3),\quad
        \tau_{13}=\frac12(\sigma_1-\sigma_2+\sigma_3),\quad
        \tau_{23}=\frac12(-\sigma_1+\sigma_2+\sigma_3),
\]
so that every separately homogeneous \(F\) contains at most \emph{one} term: \( F=c\cdot\xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\Sic{132}, \) from which, as above, (3) and consequently (1) follow.

\medskip\noindent\emph{b) The case of 4 rows \(\alpha_i,\beta_i\).} We have the six indeterminates \(\xi_{12},\xi_{13},\xi_{14},\xi_{23},\xi_{24},\xi_{34}\) and the corresponding determinants, and \(\frN=(f_{12,34})\). Because
\begin{equation}
        \xi_{14}\xi_{23}\equiv \xi_{13}\xi_{24}-\xi_{12}\xi_{34}\pmod{\frN},
\end{equation}
every power product of the \(\xi_{ik}\) is congruent modulo \(\frN\) to a linear combination with integer coefficients of power products in which the product \(\xi_{14}\xi_{23}\) does not occur. Thus for every polynomial \(F(\xi_{ik})\) we have
\begin{equation}
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN},
\end{equation}
where \(F_0\) does not contain the product \(\xi_{14}\xi_{23}\); \emph{we will call \(F_0\) the normalized polynomial of the residue class of \(F\).} \NFolio{15}{149}Since (4) is separately homogeneous, a separately homogeneous \(F\) again gives a separately homogeneous \(F_0\).

I now set
\begin{equation}
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{34}\cdot F_1(\xi_{ik}),
\end{equation}
where \(G\) contains no power product divisible by \(\xi_{34}\), and further set
\begin{equation}
        [G]_{(\xi_{i4}=\xi_{i3})}=K(\xi_{12},\xi_{13},\xi_{23}).
\end{equation}
From
\[
        F((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]
it now follows by (5), taking (2) into account, that
\begin{equation}
        F_0((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}],
\end{equation}
and from this, on specializing to \(\alpha_4=\alpha_3,\;\beta_4=\beta_3\), (6) and (7) give:
\[
        K((ik))\Sic{133}\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}].
\]
So by what was proved under a), we have:
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
From this it follows, as remains to be shown below, that
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
Thus by (6) we have:
\[
        F_0(\xi_{ik})\equiv \xi_{34}\cdot F_1(\xi_{ik})\pmod p
        \quad [\text{identically in \(\xi_{ik}\)}],
\]
and since \((34)\not\equiv0\pmod p\) [identically in \(\alpha,\beta\)], (8) also gives:
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}],
\]
where \(F_1(\xi_{ik})\) is again normalized and has lower degree in \(\xi_{34}\). Repeating the procedure finitely many times thus leads to:
\[
        F_0(\xi_{ik})\equiv\xi_{34}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\]
where \(F_\lambda\) has degree zero in \(\xi_{34}\) and so, by what we just proved, vanishes modulo \(p\). This gives:
\begin{equation}
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identically in \(\xi_{ik}\)}],\quad\text{or}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identically in \(\xi_{ik}\)}],
\end{array}
\end{equation}
\emph{which proves the converse of (2) and hence (1);} \NFolio{15}{150}at the same time it gives the sharper assertion for \(F_0(\xi_{ik})\)\srcfn{1)}{This sharper assertion means that each residue class contains only a single normalized polynomial.}.

One point remains to be shown: \(K(\xi_{ik})\equiv0\pmod p\) implies \(G(\xi_{ik})\equiv0\pmod p\); that is, \(G(\xi_{ik})\not\equiv0\pmod p\) also implies \(K(\xi_{ik})\not\equiv0\pmod p\). \emph{The normalization is needed only for this part of the induction step.} Since the substitution \(\xi_{i4}=\xi_{i3}\) does not make any of the individual power products of \(G\) vanish, \(K\) could vanish only if distinct power products in \(G\) corresponded to the same power products in \(K\); and this in turn could happen only if these power products differed merely by interchanging indices 3 and 4. Take, for example, such a power product, normalized by hypothesis, given by
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{14}^{\tau_{14}}\xi_{24}^{\tau_{24}}.
\]
Because we have assumed homogeneity separately in each index, replacing 3 by 4 in one \(\xi_{ik}\) must be matched by replacing 4 by 3 in another. So a term that could come into question would contain, in place of \(\xi_{13}\xi_{24}\), the product \(\xi_{14}\xi_{23}\), which the normalization rules out. In just the same way, the only term that could cancel with
\[
        \xi_{12}^{\tau_{12}}\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\xi_{24}^{\tau_{24}}
\]
would again be one containing the factor \(\xi_{14}\xi_{23}\), which the normalization rules out. Thus \emph{\(K(\xi_{ik})\equiv0\pmod p\) also implies \(G(\xi_{ik})\equiv0\pmod p\).}

\medskip\noindent\emph{c) The case of \(n\) rows \(\alpha_i,\beta_i\)} can now be settled by mathematical induction, generalizing exactly the case of four rows just treated\srcfn{2)}{The proof still applies for \(n=3\).}. I again show first that for every polynomial \(F\) there is a congruence
\begin{equation}
        F(\xi_{ik})\equiv F_0(\xi_{ik})\pmod{\frN}
        \quad [\text{identically in \(\xi_{ik}\)}],
\end{equation}
where \(\frN=(f_{ik,rs})\) and \(F_0(\xi_{ik})\) is \emph{normalized}. The normalization is to be as follows: \emph{If \(i,k,r,s\) are four distinct indices and \(i<k<r<s\), then \(F_0\) is not to contain the product \(\xi_{is}\xi_{kr}\); that is, the indices of one \(\xi\) must not both lie between those of the other.} This normalization imposes no restriction as yet in the case of two or three rows, where every polynomial is therefore \NFolio{15}{151}normalized; for four rows too, a normalized polynomial exists for every residue class, as we have shown. \emph{We can therefore assume that for \((n-1)\) rows there is a normalized polynomial for every residue class.}

Write an arbitrary power product of \(F\) in the form
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}\,P,
\]
where \(P\) no longer contains the index \(n\). By hypothesis, \(P\) is therefore congruent modulo \(\frN\) to a normalized polynomial \(P_0\) with integer coefficients:
\[
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P
        \equiv
        \xi_{i_1n}\cdots\xi_{i_\sigma n}P_0
        \pmod{\frN}.
\]
If \(P_0\) contains no \(\xi_{rs}\) for which, for at least one index \(i\), \(r,s\) lie between \(i_\lambda\) and \(n\) (\(i_\lambda<r<s<n\)), then the normalization is already achieved, since the conditions are met for the product of any two \(\xi\)'s from \(P_0\). Otherwise let \(i_\lambda\) be an index such that \(i_\lambda<r<s<n\), and let \(P_0^*\) be a power product in \(P_0\) containing \(\xi_{rs}\). Then, since
\[
        \xi_{i_\lambda n}\xi_{rs}\equiv
        \xi_{i_\lambda s}\xi_{rn}-\xi_{i_\lambda r}\xi_{sn}
        \pmod{\frN},
\]
we have
\begin{align*}
 &\xi_{i_1n}\cdots\xi_{i_\lambda n}\cdots\xi_{i_\sigma n}P_0^*\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R
 \pmod{\frN}\\
 &\equiv
 \xi_{i_1n}\cdots\xi_{rn}\cdots\xi_{i_\sigma n}Q_0
 +
 \xi_{i_1n}\cdots\xi_{sn}\cdots\xi_{i_\sigma n}R_0
 \pmod{\frN},
\end{align*}
where \(Q_0\) and \(R_0\) again denote the normalized polynomials of the residue classes of \(Q\) and \(R\); by hypothesis \(Q_0\) and \(R_0\) exist, since \(Q\) and \(R\) do not contain the index \(n\), and they are certainly polynomials with integer coefficients, since \(Q\) and \(R\) are just power products. But since \(i_\lambda<r<s<n\), we also have
\[
 ((n-i_1)+\cdots(n-r)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma))
\]
and
\[
 ((n-i_1)+\cdots(n-s)+\cdots(n-i_\sigma))
 <
 ((n-i_1)+\cdots(n-i_\lambda)+\cdots(n-i_\sigma)).
\]
So in passing from \(P_0^*\) to \(Q_0,R_0\) this sum of differences has decreased; and since the sum is necessarily \(\ge \sigma\), the procedure must break off after finitely many steps for every power product \(P_0^*\). Thus
\[
        F(\xi_{ik})
        =
        \sum \xi_{i_1n}\cdots\xi_{i_\sigma n}\cdot P^{(\nu)}
        \equiv
        \sum \xi_{j_1n}\cdots\xi_{j_\sigma n}\cdot S_0^{(\nu)}
        =
        F_0(\xi_{ik})\pmod{\frN},
\]
where the polynomial \(F_0(\xi_{ik})\) \emph{with integer coefficients} is necessarily normalized, since otherwise the sum of differences could be reduced still further. This proves (10). Moreover, by hypothesis, for \((n-1)\) indices every \emph{separately homogeneous} \(F\) has a corresponding \emph{separately homogeneous} normalized \(F_0\); \NFolio{15}{152}the procedure just given shows that the same holds for \(n\) indices, so from here on we need consider only separately homogeneous polynomials.

Again, as under b), I set
\begin{equation}
        F_0(\xi_{ik})=G(\xi_{ik})+\xi_{n-1,n}F_1(\xi_{ik}),\srcfnmark{1)}
\end{equation}
\srcfntext{1)}{The identity corresponding to (10) and (11),
\[
          F((ik))=F_0((ik))=G((ik))+(n-1,n)F_1((ik)),
        \]
is an analogue of the Clebsch–Gordan series expansion as soon as we replace the two rows \((n-1)\) and \((n)\) by variable rows \(x,y\), and thus replace \((n-1,n)\) by \((xy)\). But while Clebsch–Gordan expands in polars, the normalization of \(F_0\) corresponds to \glqq initial terms'' of polars, and this lets us enforce the integrality that does not hold for Clebsch–Gordan. The familiar proof that the \(f_{ik,rs}\) form a basis of \(\frM\) if we disregard integrality proceeds precisely by the Clebsch–Gordan series expansion (Gordan-Kerschensteiner: Vorlesungen über Invariantentheorie p. 132).} where \(G\) contains no power product divisible by \(\xi_{n-1,n}\), and further set
\begin{equation}
        [G]_{(\xi_{in}=\xi_{i,n-1})}=K(\xi_{ik}).
\end{equation}
The definition of normalization shows that \(K\), as well as \(G\), is normalized.

Then \(G\) and \(K\) again stand in \emph{one-to-one correspondence}; for the only distinct power products in \(G\) that can give the same one in \(K\) are those that differ only by an interchange of the indices \(n\) and \((n-1)\). Now suppose, for example, that \(G\) has degree \(\varrho\) in the index \((n-1)\) and degree \(\sigma\) in the index \(n\), and let
\[
        \varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_\varrho\leqq\varkappa_{\varrho+1}\cdots\leqq\varkappa_{\varrho+\sigma}
\]
be the indices paired with \((n-1)\) and \(n\) in a power product in \(G\). There must be \(\varrho+\sigma\) of them, since by (11) the indeterminate \(\xi_{n-1,n}\) does not occur in \(G\). By normalization the power product is then of the form
\[
        \xi_{\varkappa_1,n-1}\cdots\xi_{\varkappa_\varrho,n-1}
        \xi_{\varkappa_{\varrho+1},n}\cdots\xi_{\varkappa_{\varrho+\sigma},n}\cdot P(\xi_{ik}),
\]
where \(P(\xi_{ik})\) no longer contains the indices \(n\) and \((n-1)\). Every interchange of \(n\) and \((n-1)\) gives, for \(i\ne j\), the factor \(\xi_{in}\xi_{j,n-1}\) with \(i<j\); thus the pair \(j,n-1\) lies between \(i\) and \(n\), and the term would not be normalized. So \(G\) contains, \emph{for fixed \(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\Sic{134}\) and fixed \(P\), only one} power product, which shows that distinct power products in \(G\) correspond to distinct ones in \(K\).
\begin{equation}
        \text{Thus }K(\xi_{ik})\equiv0\pmod p\text{ implies }
        G(\xi_{ik})\equiv0\pmod p.
\end{equation}

From
\[
        F((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}]
\]
it now follows by (10), taking (2) into account, that
\begin{equation}
        F_0((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}],
\end{equation}
and from this, on specializing to \(\alpha_n=\alpha_{n-1},\;\beta_n=\beta_{n-1}\), (11) and (12) give:
\begin{equation}
        K((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}].
\end{equation}
Since \(K(\xi_{ik})\) \NFolio{15}{153}is normalized and contains only \((n-1)\) indices, what was proved under a) and under b), (9), lets us assume, in view of (15), that
\[
        K(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}],
\]
and from this (13) gives:
\[
        G(\xi_{ik})\equiv0\pmod p\quad [\text{identically in \(\xi_{ik}\)}].
\]
By (11) we thus have:
\[
        F_0(\xi_{ik})\equiv \xi_{n-1,n}F_1(\xi_{ik})\pmod p
        \quad [\text{identically in \(\xi_{ik}\)}],
\]
and since \((n,n-1)\not\equiv0\pmod p\) [identically in \(\alpha,\beta\)], (14) also gives:
\[
        F_1((ik))\equiv0\pmod p\quad [\text{identically in \(\alpha,\beta\)}],
\]
where \(F_1(\xi_{ik})\) is again normalized and of \emph{lower degree} in \(\xi_{n-1,n}\) than \(F_0\). Repeating the procedure finitely many times thus leads to:
\[
        F_0(\xi_{ik})\equiv\xi_{n-1,n}^{\lambda}F_\lambda(\xi_{ik})\pmod p,
\]
where \(F_\lambda\) has degree zero in \(\xi_{n-1,n}\) and so, by what we just proved, vanishes modulo \(p\). This gives:
\begin{equation}
\begin{array}{rcl}
        F_0(\xi_{ik})&\equiv&0\pmod p\quad [\text{identically in \(\xi_{ik}\)}],\quad\text{or}\\
        F(\xi_{ik})&\equiv&0\pmod{(\frN,p)}\quad [\text{identically in \(\xi_{ik}\)}].
\end{array}
\end{equation}
\emph{This proves the converse of (2) and hence (1)}; at the same time it proves the sharper assertion for \(F_0(\xi_{ik})\) used in the induction step, now for \(n\) indices and thus in general.

\setcounter{equation}{0}
\section*{\S~4. Finiteness of the integral invariants of finite groups.}

The elementary finiteness proof given in \NFolio{15}{154}my note ``The finiteness theorem for the invariants of finite groups''\srcfn{1)}{\emph{Math. Ann.} 77, p. 89 (1915).} can be strengthened to retain integer coefficients by the special finiteness theorems III and IV of \S~1; the usual proof based on Hilbert's theorem on the module basis, on the other hand, does not give integrality. For even using the integral module basis gives only an expression in which an arbitrarily high power of the integer \(h\)---the order of the group---appears in the denominator.

I use throughout the notation of the note just cited. Let the finite group \(\frH\) consist of the \(h\) linear transformations (with nonzero determinant)\srcfn{2)}{It would suffice to assume that \(\frH\) is isomorphic in the one-to-one sense to an abstract finite group; that is, if one of the determinants of the transformations \(A\) vanishes, \(\frH\) is to be similar to a group \(\begin{pmatrix}\mathfrak{G}&0\\0&0\end{pmatrix}\), where the determinants of the substitutions in \(\mathfrak{G}\) do not vanish. In this case, however, the invariants of \(\frH\) agree with those of \(\mathfrak{G}\), so the condition that the determinants not vanish is in fact no restriction on generality.} \(A_1,\ldots,A_h\), where \(A_k\) denotes the linear transformation
\[
        x_1^{(k)}=\sum_{\nu=1}^{n}a_{1\nu}^{(k)}x_\nu,
        \quad\ldots,\quad
        x_n^{(k)}=\sum_{\nu=1}^{n}a_{n\nu}^{(k)}x_\nu,
\]
or, for short, \((x^{(k)})=A_k(x)\). The group \(\frH\) thus takes the row \((x)\), with elements \(x_1,\ldots,x_n\), into the rows \((x^{(k)})\), with elements \(x_1^{(k)},\ldots,x_n^{(k)}\). We assume that the coefficients \(a_{i\nu}^{(k)}\) are \emph{algebraic integers}; this is no restriction on generality, in the sense that by a theorem of J. Schur\srcfn{3)}{Über Gruppen linearer Substitutionen mit Koeffizienten aus einem algebraischen Zahlkörper. Theorem VII. \emph{Math. Ann.} 71, p. 355 (1912).} every finite group of linear transformations is similar to one for which the \(a_{i\nu}^{(k)}\) are algebraic integers.

By an \emph{integral (absolute) invariant} of the group we mean a polynomial in \(x_1,\ldots,x_n\) whose coefficients are \emph{integers of the algebraic number field generated by the \(a_{i\nu}^{(k)}\)}, \(\frK\), and which remains identically unchanged when \(A_1,\ldots,A_h\) are applied; thus for such an invariant \(f(x)\) we have
\begin{equation}
        f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
        =\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)}).
\end{equation}
Conversely, every integral symmetric function of the \(h\) rows of quantities \((x^{(k)})\) is also an integral invariant of the group.

Now let \(\omega_1,\omega_2,\ldots,\omega_\varrho\) denote \NFolio{15}{155}a basis of all the integers of \(\frK\), so that every invariant can be written as
\[
        f(x)=\omega_1 f_1(x)+\cdots+\omega_\varrho f_\varrho(x),
\]
where \(f_1(x),\ldots,f_\varrho(x)\) have rational integer coefficients. By (1) we thus have
\[
        h\cdot f(x)
        =
        \omega_1\sum_{k=1}^{h}f_1(x^{(k)})
        +\cdots+
        \omega_\varrho\sum_{k=1}^{h}f_\varrho(x^{(k)}).
\]
The individual sums here are symmetric functions of the \(h\) rows of quantities \((x^{(k)})\), with rational integer coefficients; by Theorem III they can therefore be expressed as polynomials with rational integer coefficients in finitely many symmetric functions of these rows with rational integer coefficients. As noted above, these basis functions \(I_1(x),\ldots,I_\sigma(x)\) are then integral invariants of the group, with coefficients that are in general \emph{algebraic integers}, since \(\frH\) will not contain, along with \(A\), all its algebraically conjugate transformations.

Thus we have a representation
\begin{equation}
        h\cdot f(x)=\omega_1G_1(I)+\cdots+\omega_\varrho G_\varrho(I),
\end{equation}
where \(G_1,\ldots,G_\varrho\) have rational integer coefficients.

Now let \(w_1,\ldots,w_\varrho\) be indeterminates, and let
\[
        L=w_1G_1(I)+\cdots+w_\varrho G_\varrho(I)
\]
range over all linear forms in the \(w\)'s to which, under the substitution \(w_i=\omega_i/h\), there correspond invariants \(f(x)\) in the representation (2). Then Hilbert's theorem on the integral module basis gives
\begin{equation}
        L=A_1(I)L_1+\cdots+A_\tau(I)L_\tau,
\end{equation}
where the \(A_i\) have rational integer coefficients and, since all the \(L\)'s are linear in the \(w\)'s, the \(A_i\) no longer contain the \(w\)'s. If, under the substitution \(w_i=\frac{\omega_i}{h}\), the \(L_1,\ldots,L_\tau\) correspond to the invariants \(\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\), then (3) becomes under this substitution
\begin{equation}
        f(x)=A_1(I)\cdot\mathfrak I_1(x)+\cdots+A_\tau(I)\mathfrak I_\tau(x).
\end{equation}
The representation (4) shows that \(I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)\) \emph{form a basis of all integral invariants of the group \(\frH\), such that every invariant can be expressed as a polynomial with rational integer coefficients in these finitely many.}

If the group \(\frH\) \NFolio{15}{156}has in particular the property that, along with every transformation \(A\), it contains all \(A',A'',\ldots\) with algebraically conjugate coefficients, then the symmetric functions with rational integer coefficients in the \(h\) rows \((x^{(k)})\) become functions of \(x\) with \emph{rational integer} coefficients; this holds in particular for the basis functions of the symmetric functions. If we therefore restrict ourselves to invariants \(f(x)\) with \emph{rational integer} coefficients, the basis functions
\[
        I_1(x),\ldots,I_\sigma(x);\mathfrak I_1(x),\ldots,\mathfrak I_\tau(x)
\]
also have rational integer coefficients. Thus under this special assumption, which in general the groups \(\frH\) do not satisfy, finiteness with integer coefficients holds also for the subdomain of invariants with rational integer coefficients.

\makeatletter\tagsleft@false\makeatother

\par\setcounter{footnote}{0}
\PaperStart{16}{1920}{On the series expansion in the theory of forms}\NFolio{16}{25}
\relax
\begin{center}
{\large On the series expansion in the theory of forms.}\\[0.5em]
\textbf{(Addendum and correction to No. III of the paper ``On the polynomial\\
representation of the invariants of a system of arbitrarily many ground forms'',\\
Math. Ann. 77, p. 93.)}\\[0.65em]
By\\[0.25em]
Emmy Noether in Göttingen.\\[0.65em]
Math. Ann. 81 (1920), pp. 25--30
\end{center}

As we know, ``series expansion in the theory of forms'' means, on the one hand, extending the Clebsch–Gordan series expansion---that is, the expansion of a form containing two binary rows in powers of the determinant of these rows, with coefficients that are polars of forms in only \emph{one} variable row or, what amounts to the same thing, that vanish under the $\Omega$ process---to forms in arbitrarily many rows of $n$ variables each; and on the other hand, extending the normal forms that occur for ``complex coordinates'' $t_{ik}$ to an expansion in normal forms for forms that contain the quantities of different stages $t_i, t_{ik}, t_{ikl}\ldots$ at the same time. But this second kind of expansion can be derived from the first by invariant differentiation processes, as Mertens and Deruyts in particular have worked out.\srcfn{1)}{F. Mertens, Über invariante Gebilde quaternärer Formen (Sitzber. d. Ak. d. Wiss. Wien 98, Abt. IIa (1889)) for the quaternary case. The general normal forms are in J. Deruyts: Sur la réduction des fonctions invariantes dans le système des variables géométriques, Bulletins de l'Ac. R. de Belgique 24 (1892). Without knowing of this work, I followed Mertens closely in giving the general expansion in normal forms in \S~7 of the paper: Zur Invariantentheorie der Formen von $n$ Variabeln, J. f. M. 139 (1910).}

All the various expansions of the first kind follow---as briefly sketched, for example, in Math. Ann. 77, loc. cit., III---from expanding a form in $n$ rows of $n$ variables each in powers of the determinant of these rows, with coefficients that are \emph{polars of forms in only $(n-1)$ rows, themselves derived from the original form by polarization and the $\Omega$ process}.\srcfn{2)}{Cf. the references loc. cit. Published since then and likewise based on the formal method: Schouten, Over reeksontwikkelingen van algebraische vormen met verschillende rijen van variabelen van verschillenden graad, Verslag Ak. Amsterdam 27 (1919), p. 1481.} The original Clebsch–Gordan \NFolio{16}{26}expansion $(n=2)$ had gone a step further: the particular polar processes that occur there are given \emph{explicitly}, including even the numerical coefficients.

What I would now like to add to that note---where the series expansion is treated more conceptually, as a problem about linear families of forms---is a representation \emph{explicit} except for the numerical coefficients, which follows by specializing E. Fischer's investigations on general module systems\srcfn{3)}{E. Fischer, Über die Differentiationsprozesse der Algebra, J. f. M. 148 (1917).}.

The interpretation of the normal form in the $t_{ik}$ shows how the problem fits into this setting. For if we replace the ``complex coordinates'' $t_{ik}$ by the ``line coordinates'' $ p_{ik}=(x_i y_k-x_k y_i), $ the identical relations among the $p_{ik}$ make the expression for a form $F(p_{ik})$ no longer unique. We can make it unique by requiring that the coefficients of $F$ satisfy the \emph{same} linear relations as the power products of the $p_{ik}$ occurring in $F$.\srcfn{4)}{Cf. Clebsch, Über eine Fundamentalaufgabe der Invariantentheorie, \S~4, Abh. d. K. G. d. Wissensch. zu Göttingen 17 (1872).} For this normal form $\Phi$ we thus have
\begin{equation}
\begin{aligned}
        F(p_{ik})&=\Phi(p_{ik}) &&[\text{identically in }x,y],\quad\text{or}\notag\\
        F(t_{ik})&\equiv\Phi(t_{ik}) &&\modu{M},
\end{aligned}
\tag*{[1]}
\end{equation}
where $M$ denotes the module of all identical relations among the $p_{ik}$; that is, it consists of all forms $G(t_{ik})$ for which $G(p_{ik})$ vanishes identically in $x,y$. The form $\Phi(t_{ik})$ is the ``normal form'' in complex coordinates, while the basis functions of $M$ are quadratic forms in the $t_{ik}$. Iterating the procedure on the factors of these basis functions gives the complete series expansion. The same considerations apply when the $t_i,t_{ik},t_{ikl},\ldots$ occur together.

The \protect\Example{20}expansion in polars can be understood along similar lines. For example, if in a form $F(x,y,z)$ we replace the three ternary rows $x=(x_1,x_2,x_3),y,z$ by rows $\xi,\eta,\zeta$ that can be formed as linear combinations of just two (say $\xi=x,\eta=y;\zeta=\lambda_1x+\lambda_2y$), the expression for $F(\xi,\eta,\zeta)$ again ceases to be unique. Again we can require that the coefficients satisfy the same linear relations as the power products of $\xi,\eta,\zeta$ occurring in $F$. Since the module $M$ of all identical relations now has the determinant $\Delta=(xyz)$ \NFolio{16}{27}of the three rows as its basis function (loc. cit., III, Lemma a)), in place of [1] we have
\begin{equation}
\begin{aligned}
        F(\xi,\eta,\zeta)&=\Phi(\xi,\eta,\zeta)&&[\text{identically in }x,y],\quad\text{or}\notag\\
        F(x,y,z)&\equiv\Phi(x,y,z)&&\modu{\Delta}.
\end{aligned}
\tag*{[2]}
\end{equation}
It turns out that $\Phi$ comes from polarization (cf. formula (2), loc. cit.); again the complete series expansion follows by iteration.

In both cases, then, forming the normal forms $\Phi$ falls under the following problem: We replace the indeterminates $z_i$ in $F(z)$ by polynomials $f_i(\xi)$ in parameters $\xi$, so that the expression for $F(f_i(\xi))$ is no longer unique. We are to ensure uniqueness by requiring that the coefficients satisfy the same linear relations as the power products of the $f_i(\xi)$ occurring in $F$. Thus we have
\begin{equation}
\begin{aligned}
        F(f_i(\xi))&=\Phi(f_i(\xi))&&[\text{identically in }\xi],\quad\text{or}\notag\\
        F(z)&\equiv\Phi(z)&&\modu{M},
\end{aligned}
\tag*{[3]}
\end{equation}
where $M$ denotes the module of all identical relations among the $f_i(\xi)$.

For this normal form $\Phi(z)$, E. Fischer gives, in \S~11, I of the work cited, an expansion that is \emph{explicit} except for numerical coefficients, using linear operations. But at the same time, in the Introduction, III, and in \S~6 II, he gives an expression explicit in the same sense for the difference $F-\Phi$, which belongs to $M$---assuming a module basis is known. And by combining these expansions in \S~11 II, he thus replaces formula [3] with an explicit expression. According to \S~12 of the same work, the still open question of the numerical coefficients is exactly that of finding the eigenvalues and eigenfunctions of the linear operations (formula 82).

In 1. I now specialize Fischer's formulas to the case of expansion in polars and derive the series expansion from them by iteration. The operation for finding $\Phi$ becomes a set of \emph{specific} polar processes, which is considerably more precise than the previously known version given above. In the operation for finding $F-\Phi$, multiplication by the determinant $\Delta$ is intermingled with the $\Omega$ process. To reach the usual, nonexplicit form, we need only one more remark: $\Omega\Delta$ can be expressed in terms of polar processes.

I should add a correction here. I mistakenly assumed, loc. cit. (p. 101, line 6 from the top), that the identity---$\Omega(\Delta\psi)=c_1\psi+c_2\Delta\cdot\Omega(\psi)$---which holds only in the binary case, \NFolio{16}{28}held in general, and used it to pass from the fundamental formula (2), which gives the expression for the normal form $\Phi$ in [2], to the series expansion (3). So the arguments there yield only formula (2) and, as a special case of it, the reduction theorem (1); they do not suffice to establish the series expansion, since an explicit expression for the difference $F-\Phi$ is missing.

In 2. I likewise find by specialization the normal form $\Phi(t_{ik})$ of [1], or more generally the normal form $\Phi(t_i,t_{ik},t_{ikl},\ldots)$; this leads to familiar explicit formulas. But since setting up the complete series expansion requires knowing a module basis of $M$, the route through invariant theory (cf. the references given) is preferable: it does not require this knowledge but, on the contrary, supplies a module basis by means of the series expansion.

1. According to Fischer, \S~11 (formula (19) and the lines that follow), the normal form $\Phi(z)$ of [3]---called $N(\zeta)$ there---is given by
\begin{equation}
        \Phi(z)=(a_1S+a_2S^2+\cdots+a_rS^r)F(z),
\tag*{[4]}
\end{equation}
where the constants $a_1\ldots a_r$ belong to the coefficient domain of the $f(\xi)$ and depend only on the \emph{degree} of $F(z)$; the operator $S$ is defined by
\begin{equation}
\begin{gathered}
        S=AB;\qquad BF(z)=F(f(\xi));\\
        AF(f(\xi))=\left\{\sum z_i f_i\!\left(\frac{\p}{\p\xi}\right)\right\}^{p}F(f(\xi))\srcfnmark{5)}.
\end{gathered}
\tag*{[5]}
\end{equation}
\srcfntext{5)}{Cf. formula (75). In the case of [3], the summation over $\alpha$ runs through \emph{all} power products of degree $p$, so (75) specializes to [5].} If we view $F$ in [2] as a form of degree $p$ in $z$ alone, then $f_i(\xi)$ specializes to $\lambda_1x_i+\lambda_2y_i$; so we have
\[
\begin{gathered}
        BF=F(x,y,\lambda_1x+\lambda_2y),\\
        SF=\left\{\sum z_i\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x_i}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y_i}\right)\right\}^{p}
        F(x,y,\lambda_1x+\lambda_2y),
\end{gathered}
\]
or, written in terms of polar processes (cf. loc. cit., II, 2. and 3.; also for the abbreviated notation):
\begin{equation}
        SF(x,y,z)=\frac1{p!}\left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^p
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^p\Sic{137} F(x,y,z).
\tag*{[6]}
\end{equation}
\emph{The desired explicit expression for} $\Phi(x,y,z)$ \emph{is given} \emph{by} [4] \emph{and} [6]; $\Phi(x,y,z)$ also fits the general form mentioned at the beginning ($\sum PH$ in (2), loc. cit.)---polars of expressions that depend on only 2 rows and are derived from $F$ by polar processes. The as yet undetermined coefficients $a_i$ are \emph{rational} numbers, since here the $f_i(\xi)$ have rational integer coefficients. Writing [2] in the form
\begin{equation}
        F=\Phi+\Delta F_1
\tag*{[2a]}
\end{equation}
and specializing the formula Fischer gives in the Introduction, III, and in \S~6 II (p. 41), we get
\begin{equation}
        F_1=(\alpha_1\Omega+\alpha_2\Omega\Delta\Omega+\cdots+\alpha_\lambda\Omega\Delta\Omega\cdots\Delta\Omega)F\srcfnmark{6)}
        \qquad \left[\Omega=\left(\frac{\p}{\p x}\frac{\p}{\p y}\frac{\p}{\p z}\right)\right],
\tag*{[7]}
\end{equation}
\srcfntext{6)}{Kerim uses this specialized formula in his forthcoming Erlangen dissertation, in the application to ``inertia forms''.} where the $\alpha_i$ are again \NFolio{16}{29}rational numbers that depend only on the degree of $F$.

Iteration gives:
\[
        F_1=\Phi_1+\Delta F_2;\quad F_2=\Phi_2+\Delta F_3;\quad\ldots;\quad
        F_i=\Phi_i+\Delta F_{i+1};\quad\ldots,
\]
where the $\Phi_i$ are the normal forms corresponding to the $F_i$. Since the $F_i$ have degree $(p-i)$ in $z$, [4] and [6] give:
\begin{equation}
\begin{gathered}
        \Phi_i=(a_{i1}S_i+a_{i2}S_i^2+\cdots)F_i,\\
        S_iF_i=\frac1{(p-i)!}
        \left[z\left(\frac{\p}{\p\lambda_1}\frac{\p}{\p x}+
        \frac{\p}{\p\lambda_2}\frac{\p}{\p y}\right)\right]^{p-i}
        \left[(\lambda_1x+\lambda_2y)\frac{\p}{\p z}\right]^{p-i}\Sic{138}F_i.
\end{gathered}
\tag*{[8]}
\end{equation}
Corresponding to [7] we have:
\[
        F_i=(\alpha_{i1}\Omega+\alpha_{i2}\Omega\Delta\Omega+\cdots)F_{i-1},
        \quad\text{and by iteration}
\]

\begin{equation}
        F_i=(\beta_1\Omega^i+\beta_2\Omega^i\Delta\Omega+\cdots
        +\beta_\rho\Sic{139}\Omega^{k_1}\Delta\Omega^{k_2}\cdots\Delta\Omega^{k_\lambda}+\cdots)F,
        \quad(k_1+k_2+\cdots+k_\lambda-\lambda+1=i).
\tag*{[9]}
\end{equation}
\emph{With} [8] \emph{and} [9] \emph{we have, in the series expansion}
\[
        F=\Phi+\Delta\Phi_1+\Delta^2\Phi_2+\cdots+\Delta^i\Phi_i+\cdots+\Delta^p\Phi_p\Sic{140},
\]
\emph{the explicit representation in the stated sense.}

If we apply the identity---$\Omega\Delta F=PF$---to [7], with $P$ denoting polar processes,\srcfn{7)}{Cf. for example F. Mertens, Über ganze Funktionen von $m$ Systemen von je $n$ Unbestimmten, Monatsh. f. Math. u. Phys. 4, formula (5).} then, since these processes commute with the $\Omega$ process, we get the familiar formula:
\[
        F_1=P\Omega F;\quad\ldots;\quad F_i=P\Omega^iF.
\]
Combining this with [8] or with the arguments loc. cit. gives the familiar version of the series expansion, for example as in (3), loc. cit. For $n$ rows of $n$ variables, $x^{(1)},x^{(2)},\ldots,x^{(n-1)},z$, we take correspondingly $ f_i(\xi)=\lambda_1x_i^{(1)}+\lambda_2x_i^{(2)}+\cdots+\lambda_{n-1}x_i^{(n-1)}; $ and define $\Delta$ and $\Omega$ likewise for $n$ rows.

2. For the normal form of the $F(t_i,t_{ik},t_{ikl},\ldots)$, the $f_i(\xi),f_{ik}(\xi),\ldots$ are given by the determinants with one, two, and up to $(n-1)$ rows:
\[
        \xi_i^{(1)},\quad (\xi^{(1)}\xi^{(2)})_{ik},\quad\ldots,\quad
        (\xi^{(1)}\xi^{(2)}\cdots\xi^{(n-1)})_{i_1i_2\cdots i_{n-1}}.
\]
Thus, specializing [5], we get:
\[
\begin{gathered}
        S=AB;\qquad
        BF=F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),\\
        ABF=\left(\sum t_i\frac{\p}{\p\xi_i^{(1)}}\right)^{\lambda_1}
        \left(\sum t_{ik}\left(\frac{\p}{\p\xi^{(1)}}\frac{\p}{\p\xi^{(2)}}\right)_{ik}\right)^{\lambda_2}
        \cdots F\bigl(\xi_i^{(1)},(\xi^{(1)}\xi^{(2)})_{ik},\ldots\bigr),
\end{gathered}
\]
where $\lambda_1,\lambda_2\ldots$ denote the degrees in $t_i,t_{ik},\ldots$.

From \NFolio{16}{30}considerations of invariant theory (indeed, all invariants of $F$ that are linear in the coefficients can be expressed as linear combinations of $F$ and forms in $M$, and so in particular can $SF$, which does not belong to $M$)\srcfn{8)}{This follows, for example, from \S~6 and \S~7, 2. of my paper ``Zur Invariantentheorie der Formen von $n$ Variabeln'' cited above.} we get here the congruence $\Phi\equiv a_1SF\modu{M}$; by the normal form property this gives, in place of [4], the simple relation
\begin{equation}
        \Phi=a_1SF=a_1S\Phi.
\tag*{[10]}
\end{equation}
The second equality holds because applying $S$ makes every form in $M$ vanish. Formula [10] shows that the normal form $\Phi$ is itself also an eigenfunction; and by the argument about invariants above, there are no other eigenfunctions that are also invariants of $F$ (on [10], cf. Deruyts, formulas (10) and (10')).

\begin{center}
\textbf{Corrections.}
\end{center}

1. In the paper ``Die allgemeinsten Bereiche aus ganzen transzendenten Zahlen'' [The most general domains of integral transcendental numbers] (Math. Ann. 77), on p. 121, line 8 from the top, line 9 from the top, and line 11 from the bottom, the field $(H,Y)$ should be replaced by the ``field $(H,Y,Y',\ldots,Y^{(\lambda_0-1)})$, where $Y',\ldots,Y^{(\lambda_0-1)}$ denote the conjugates of $Y$ over $H$.'' Similarly, on p. 120, line 5 from the top, and p. 121, line 9 from the top, $(H,y)$ should be replaced by $(H,y,y',\ldots,y^{(\lambda_0-1)})$.

2. In the paper ``Gleichungen mit vorgeschriebener Gruppe'' (Math. Ann. 78), in the statement of Hilbert's irreducibility theorem---p. 222, line 3 from the bottom---for ``number field $\Omega$'' read, more precisely, ``\emph{finite algebraic} number field $\Omega$'', as Mr. Ostrowski points out to me. Indeed, over the field of \emph{all} algebraic numbers, for example, the group of any equation with algebraic coefficients is the identity group. --- Accordingly, in the introduction ``arbitrary domain of rationality'' is to be understood to mean a finite algebraic number field to which finitely many parameters can be adjoined, or one of the resulting intermediate fields.

\begin{center}
(Accepted September 1919.)
\end{center}

\setcounter{footnote}{29}

\PaperStart{18}{1921}{On a work on elimination theory by K. Hentzelt, who fell in the war}\Example{18}\NFolio{18}{101}
\setcounter{footnote}{0}

\begin{center}
\textbf{11th Session, Friday, September 23, 1921, at 11 a.m.}\\
(Chair: Loewy.)
\end{center}

\begin{center}
\textbf{1. E. Noether: On a work on elimination theory by K. Hentzelt, who fell in the war.}
\end{center}

Kurt Hentzelt has been missing at Diksmuide since October 1914 and must be counted among the dead. I intend shortly to publish the most essential parts of his Erlangen dissertation---which he left with no gaps in its argument but almost unintelligible in its presentation---in a freely reworked version in the Mathematische Annalen.

This is about the \emph{general problem of elimination theory}: finding the common zeros of all the polynomials in an ideal $\mathfrak M$ of polynomials. If we first subject the variables to a linear transformation with indeterminate coefficients, the main result can be stated as follows:

\emph{To the ideal $\mathfrak M$ we can assign a unique resultant form: $ R_{\mathfrak M}=R^{(1)}(x_1\ldots x_n)\ldots\allowbreak R^{(i)}(x_i\ldots x_n)\ldots\allowbreak R^{(n)}(x_n)\equiv 0(\mathfrak M)$, such that $R_{\mathfrak M}$ vanishes at every zero of $\mathfrak M$ and only at these. If $\mathfrak N$ is a divisor of $\mathfrak M$ and $R_{\mathfrak N}$ and $R_{\mathfrak M}$ agree, then $\mathfrak N$ and $\mathfrak M$ themselves agree as well.}

The second part of the theorem shows that the resultant form gives the zeros with \emph{characteristic multiplicity}. It rests on the fact that $\mathfrak M$ can be viewed as a module of linear forms in the power products of $x_1,\ldots x_{i-1}$; the individual factors $R^{(i)}(x_i\ldots x_n)$ of $R_{\mathfrak M}$ are then the norms of the corresponding ``fundamental module'' modulo this module when $x_{i+1},\ldots x_n$ are adjoined to the coefficient domain. If we bring in abstract ideal theory, we get the following interpretation: If $\mathfrak M=[\mathfrak Q,\mathfrak Q_1,\ldots\mathfrak Q_r]=[\mathfrak Q,\mathfrak L]$ is a decomposition of $\mathfrak M$ into primary ideals $\mathfrak Q_\lambda$, with $\mathfrak L$ the complement of $\mathfrak Q$, then to the ideal $\mathfrak Q$ there corresponds a primary factor $Q^{(i)}(x_i\ldots x_n)$ of $R^{(i)}(x_i\ldots x_n)$, which in the sense given above is the norm of $\mathfrak L$ modulo $\mathfrak Q$.

\PaperStart{19}{1921}{Ideal theory in rings}\NFolio{19}{24}

\setcounter{footnote}{0}
\begin{center}
{\Large\bfseries Ideal theory in rings.\par}
\vspace{0.7em}
By\par
\vspace{0.25em}
Emmy Noether in Göttingen.\par\smallskip\emph{Math. Ann. 83 (1921), pp.~24--66}\par
\vspace{0.9em}
\rule{4em}{0.4pt}\par
\vspace{0.9em}
{\large\bfseries Contents.}
\end{center}
\noindent \Historic{19-0}{Introduction.}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-1}{\S~1. \textbf{Ring, ideal, finiteness condition.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-2}{\S~2. \textbf{Representation of an ideal as the least common multiple of finitely many irreducible ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-3}{\S~3. \textbf{Equality of the number of components in two different decompositions into irreducible ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-4}{\S~4. \textbf{\protect\Example{78}Primary ideals. Uniqueness of the associated \protect\Example{77}prime ideals in two different decompositions into irreducible ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-5}{\S~5. \textbf{Representation of an ideal as the least common multiple of greatest primary ideals. Uniqueness of the associated prime ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-6}{\S~6. \textbf{Unique representation of an ideal as the least common multiple of relatively prime irreducible ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-7}{\S~7. \textbf{Uniqueness of the isolated ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-8}{\S~8. \textbf{Unique representation of an ideal as a product of coprime-irreducible ideals.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-9}{\S~9. \textbf{Extension of the investigation to modules. Equality of the number of components in decompositions into irreducible modules.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-10}{\S~10. \textbf{Special case of the polynomial domain.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-11}{\S~11. \textbf{Examples from number theory and the theory of differential expressions.}}\par
\noindent\hangindent=3.0em\hangafter=1 \Historic{19-12}{\S~12. \textbf{Example from the theory of elementary divisors.}}\par

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\HistoryTarget{19-0}Introduction.}\end{center}\nopagebreak[4]This paper \emph{carries the decomposition theorems for rational integers, or for ideals in algebraic number fields, over to ideals in arbitrary integral domains, or more generally in arbitrary rings}. To explain \NFolio{19}{25}this extension, I first state the decomposition theorems for rational integers in a form somewhat different from the usual one.

If in
\[
 a=p_1^{\varrho_1}p_2^{\varrho_2}\cdots p_\sigma^{\varrho_\sigma}=q_1q_2\cdots q_\sigma
\]
we take the prime powers $q_i$ as the components of the decomposition, these components have the following characteristic properties:

1. They are \emph{pairwise coprime}; but no $q$ can be expressed as a product of pairwise coprime numbers, so it is irreducible in this sense. Their pairwise coprimality also implies that the product $q_1\cdots q_\sigma$ equals the least common multiple $[q_1\cdots q_\sigma]$.

2. Any two of the components, $q_i$ and $q_k$, are \emph{relatively prime}; that is, if $b\cdot q_i$ is divisible by $q_k$, then $b$ is divisible by $q_k$. They are irreducible in this sense too.

3. Each $q$ is \emph{primary}; that is, if a product $b\cdot c$ is divisible by $q$ but $b$ is not, then some power\footnote{If the first power always suffices, we are of course dealing with prime numbers.} of $c$ is divisible by $q$. The representation is also one by \emph{greatest primary components}, since the product of two different $q$'s is no longer primary. The $q$'s are also irreducible with respect to decomposition into greatest primary components.

4. Each $q$ is \emph{irreducible} in the sense that it cannot be expressed as the least common multiple of two proper divisors.

The connection between these primary numbers $q$ and the prime numbers $p$ is this: for every $q$ there is one and (apart from sign) only one $p$ that \protect\Example{99}divides $q$ and has a power divisible by $q$: the associated prime number. If $p^\varrho$ is the least such power---$\varrho$ is the exponent of $q$---then here, in particular, $p^\varrho$ is equal to $q$. The \emph{uniqueness theorem} can now be stated as follows:

\emph{In two different decompositions of a rational integer into its irreducible, greatest \protect\Example{79}primary components $q$, the number of components, the associated prime numbers (up to sign), and the exponents agree. Since $p^\varrho=q$, it follows that the $q$'s themselves agree as well (up to sign).}

As we know, the ambiguity of sign disappears if, in place of the numbers, we consider the ideals derived from them (all \NFolio{19}{26}numbers divisible by $a$); the statement then applies in exactly the same way to the unique decomposition of ideals in (finite) algebraic number fields into powers of prime ideals.

We now start (\S~1) from a general ring that need only satisfy the \emph{finiteness condition} that every ideal in it has a finite ideal basis. For without a finiteness condition of this kind there need not be any irreducible or prime ideals; an example is the domain of \emph{all} algebraic integers, in which there is no decomposition into prime ideals.

It turns out that---in keeping with the four characteristic properties of the components $q$---there are in general \emph{four distinct decompositions, which arise from one another by further splitting}. The decomposition into coprime-irreducible ideals is a product representation; the other three are reduced (\S~2) representations as least common multiples. The connection between a primary ideal---irreducible ideals, too, are primary---and its associated prime ideal is also preserved: every primary ideal $\ideal Q$ determines a unique associated prime ideal $\ideal P$ that is a divisor of $\ideal Q$ and has a power divisible by $\ideal Q$. If $\ideal P^\varrho$ is the least such power---$\varrho$ is the exponent of $\ideal Q$---then $\ideal P^\varrho$ need not agree with $\ideal Q$ here. The \emph{uniqueness theorem} reads as follows:

\emph{Decompositions 1 and 2 are unique; in two different decompositions 3 or 4, the number of components and the associated prime ideals agree}\footnote{Presumably the exponents agree as well, and, more generally still, the corresponding components are isomorphic.}\emph{; the isolated ideals (\S~7) among the components are uniquely determined.}

To prove the decomposition theorems, we use the finiteness condition to deduce the ``theorem of the finite chain'', first stated by Dedekind for finitely generated number modules, and from it derive representation 4 of every ideal as a least common multiple of finitely many irreducible ideals. By recasting what it means for a component to be reducible, we then get the fundamental \emph{uniqueness theorem for decomposition 4 into irreducible ideals}. By grouping finitely many components at a time, we pass to the other decompositions, whose uniqueness theorems follow from uniqueness theorem 4.

Finally (\S~9), we show that representation by finitely many irreducible \NFolio{19}{27}components is possible even under weaker hypotheses; the ring need not be commutative, and in place of an ideal it is enough to consider a \protect\Example{66}module over the ring. In this more general case the \emph{number of components is still the same} in two different decompositions, while the notions of prime and primary are tied to commutativity and to the notion of an ideal; coprimality, on the other hand, still makes sense for ideals in noncommutative rings.

The simplest ring in which the four distinct decompositions actually occur is the domain of all polynomials in $n$ variables with arbitrary complex coefficients. Here the behavior of the algebraic loci gives an irrational interpretation of the individual decompositions, and the uniqueness theorem for the associated prime ideals corresponds to the fundamental theorem of elimination theory, that algebraic loci decompose uniquely into irreducible ones. Further examples are given by all finitely generated integral domains formed from polynomials (\S~10). But even the simple domain of all even numbers, or more generally of all numbers divisible by a fixed number, already gives an example in which the decompositions are partly distinct (\S~11). Elementary divisor theory gives an example of ideal theory in noncommutative domains (\S~12), where there is unique decomposition into irreducible ideals or classes. These irreducible classes characterize the irreducible constituents of the elementary divisors completely, and may perhaps be seen as their equivalent in domains where ordinary elementary divisor theory fails.

As for the literature, Lasker gave the decomposition into \emph{greatest primary ideals} for the polynomial domain with arbitrary complex coefficients or with integer coefficients; Macaulay carried it further on particular points.\footnote{E. Lasker, Zur Theorie der Moduln und Ideale. Math. Ann. 60 (1905), p. 20, Theorems VII and XIII. --- F. S. Macaulay, On the Resolution of a given Modular System into Primary Systems including some Properties of Hilbert Numbers. Math. Ann. 74 (1913), p. 66.} Both rely on elimination theory, and so use the fact that a polynomial can be expressed uniquely as a product of irreducible polynomials. As ideal theory in algebraic number fields suggests and this paper shows, the decomposition theorems for ideals are in fact independent of that assumption. Lasker and Macaulay also define the primary ideal using notions from elimination theory.

The decomposition into \emph{irreducible} ideals and the decomposition into \emph{relatively prime irreducible} ideals \NFolio{19}{28}seem to have gone unnoticed in the literature even for the polynomial domain; only Macaulay has a remark on the uniqueness of the isolated primary ideals.

Schmeidler\footnote{W. Schmeidler, Über Moduln und Gruppen hyperkomplexer Größen. Math. Zeitschr. 3 (1919), p. 29.} gives the decomposition into \emph{coprime-irreducible} ideals for the polynomial domain, using elimination theory to prove finiteness. But there the uniqueness theorem is stated only for classes of ideals, not for the ideals themselves. This latter uniqueness theorem appears in a joint paper,\footnote{E. Noether---W. Schmeidler, Moduln in nichtkommutativen Bereichen, insbesondere aus Differential- und Differenzenausdrücken. Math. Zeitschr. 8 (1920), p. 1.} which deals with ideals in noncommutative polynomial domains. That paper uses only the existence of a finite ideal basis, so the theorems and methods still hold for general rings; the present paper lets us sharpen them as to the equality of the numbers of components (\S~11). The present investigations greatly generalize and further develop the concepts underlying those two papers. The essential point of the two papers is the passage from representation as a least common multiple to an additive decomposition of the system of residue classes. For simplicity of presentation we stay with the least common multiple here; recasting the reducibility of a component as a property of its complement (\S~3) then corresponds to the additive decomposition. But by arguments essentially like those of the joint paper, we can also view all the theorems stated as additive decomposition theorems for the system of residue classes and certain subsystems. This system of residue classes forms a ring as general as the one we started from; indeed, any ring can be viewed as the system of residue classes of the ideal that corresponds to all the identical relations among the ring elements, or even to a subsystem of those relations, if we take the remaining relations to hold in the domain as well.

This remark also shows where Fraenkel's papers\footnote{A. Fraenkel, Über die Teiler der Null und die Zerlegung von Ringen. J. f. M. 145 (1914), p. 139. Über gewisse Teilbereiche und Erweiterungen von Ringen. Habilitation thesis, Leipzig, Teubner, 1916. Über einfache Erweiterungen zerlegbarer Ringe. J. f. M. 151 (1920), p. 121.} fit. Fraenkel considers additive decompositions of rings subject to restrictive conditions (existence of regular elements, division by them, a decomposability condition) that make the four decompositions coincide for the corresponding ideal. Because they coincide, \NFolio{19}{29}his finiteness condition, that the ideal should have only finitely many proper divisors---a condition he partly dispenses with, incidentally---is no stronger a restriction than ours either. Fraenkel's starting point reflects the different, essentially algebraic aims of his papers; by algebraic extension he reaches more general rings with fewer restrictive conditions.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-1}\S~1.\\[0.25em]
\textbf{Ring, ideal, finiteness condition.}
\end{center}\nopagebreak[4]

\textbf{1.} The domain $\Sigma$ we take as our basis is a (commutative) \emph{ring} in the abstract sense\footnote{The definition is taken from Fraenkel's habilitation thesis, with his restrictive conditions 6, I and II omitted; the commutative law of addition had to be included in their place. These are thus the laws defining a field, with the invertibility of multiplication left out.}; that is, $\Sigma$ is to consist of a system of elements $a,b,c,\ldots,f,g,h,\ldots$ in which a relation called \emph{equality} is defined, satisfying the usual conditions, and in which two operations (ways of combining elements), \emph{addition} and \emph{multiplication}, each assign a unique third element to any two ring elements $a$ and $b$: their sum $a+b$ and their product $a\cdot b$. The ring and its otherwise entirely arbitrary operations must satisfy the following laws: \begin{enumerate} \item \emph{The associative law of addition: $(a+b)+c=a+(b+c)$.} \item \emph{The commutative law of addition: $a+b=b+a$.} \item \emph{The associative law of multiplication: $(a\cdot b)\cdot c=a\cdot(b\cdot c)$.} \item \emph{The commutative law of multiplication: $a\cdot b=b\cdot a$.} \item \emph{The distributive law: $a\cdot(b+c)=a\cdot b+a\cdot c$.} \item \emph{The law of unrestricted and unique subtraction.} There is exactly one element $x$ in $\Sigma$ satisfying the equation $a+x=b$. (We write $x=b-a$.) \end{enumerate} These properties imply that zero exists; but a ring need not have an identity element, and the product of two elements can vanish without either factor vanishing. Rings in which at least one factor always vanishes when a product vanishes, and which also have an identity element, are called \emph{proper integral domains}. For the finite sum $a+a\ldots+a$ we introduce the usual abbreviation $na$, where the integers $n$ are to be taken merely as abbreviating signs, not as ring elements, and are defined recursively by $a=1\cdot a$, $na+a=(n+1)a$.

\textbf{2.} By an \emph{ideal} $\ideal M$\footnote{Ideals are denoted by German capital letters. $\ideal M$ is meant to recall the example of the ideal of polynomials usually called a ``module'' or ``module of forms''. Incidentally, \S\S~1--3 use only the module property and not the ideal property; cf. \S~9.} in $\Sigma$ \NFolio{19}{30}we mean a system of elements of $\Sigma$ that satisfies the two conditions: \begin{enumerate} \item \emph{Along with $f$, $\ideal M$ contains $a\cdot f$, where $a$ is an arbitrary element of $\Sigma$.} \item \emph{Along with $f$ and $g$, $\ideal M$ contains the difference $f-g$}; so along with $f$ it also contains $nf$ for every integer $n$. \end{enumerate} If $f$ is an element of $\ideal M$, we write this as usual as $f\equiv0(\ideal M)$ and say that \emph{$f$ is divisible by $\ideal M$}. If every element of $\ideal N$ is also an element of $\ideal M$, and thus divisible by $\ideal M$, we say that \emph{$\ideal N$ is divisible by $\ideal M$}; in symbols: $\ideal N\equiv0(\ideal M)$. $\ideal M$ is called a \emph{proper divisor} of $\ideal N$ if it contains elements not in $\ideal N$, so that it is not in turn divisible by $\ideal N$. From $\ideal N\equiv0(\ideal M)$ and $\ideal M\equiv0(\ideal N)$ it follows that $\ideal N=\ideal M$.

The remaining familiar notions also carry over word for word. By the \emph{greatest common divisor} of two ideals $\ideal A$ and $\ideal B$---$\ideal D=(\ideal A,\ideal B)$---we mean all elements expressible in the form $a+b$, where $a$ ranges over all elements of $\ideal A$ and $b$ over all elements of $\ideal B$; $\ideal D$ is again an ideal. In the same way, we define the \protect\Example{40}greatest common divisor of infinitely many ideals---$\ideal D=(\ideal A_1,\ideal A_2,\ldots,\ideal A_\nu,\ldots)$---as the set of all elements $d$ expressible as sums of elements from finitely many ideals at a time: $d=a_{i_1}+a_{i_2}+\cdots+a_{i_n}$; here too $\ideal D$ is an ideal.

If, in particular, the \protect\Example{45}ideal $\ideal M$ contains finitely many elements $f_1,f_2,\ldots,f_\varrho$ such that
\[
 \ideal M=(f_1\ldots f_\varrho);\qquad \text{that is,}\qquad
 f=a_1f_1+\cdots+a_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho
\]
for every $f\equiv0(\ideal M)$, where the $a_i$ are quantities in the \emph{ring} and the $n_i$ are integers, then $\ideal M$ is called a \emph{finitely generated ideal}, and $f_1,\ldots,f_\varrho$ an \emph{ideal basis}.

From now on we work only with \emph{rings $\Sigma$ that satisfy the {\textls[25]{finiteness condition}}: Every ideal in $\Sigma$ is finitely generated and so has an ideal basis.}

\textbf{3.} The finiteness condition directly gives the theorem on which all the arguments that follow rest:

\textbf{Theorem I} (\emph{Theorem of the finite chain})\footnote{First stated for number modules by Dedekind: Zahlentheorie, Suppl. XI, \S~172, \protect\Example{93}Theorem VIII (4th ed.); our proof and the term ``chain'' are taken from there. For ideals of polynomials, see Lasker, loc. cit., p. 56 (lemma). In both cases, however, the theorem is used only in isolated instances. Our applications rely throughout on the \emph{axiom of choice}.}: \emph{If $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ is a countably infinite system of ideals in $\Sigma$, each divisible by the next, then from some finite index $n$ on all the ideals are identical, $\ideal M_n=\ideal M_{n+1}=\cdots$. \textup{In other words:} If $\ideal M,\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots$ form a linearly ordered chain of ideals in which each ideal is a proper divisor of the one immediately preceding it, the chain breaks off after finitely many steps.}

Indeed, let $\ideal D=(\ideal M_1,\ideal M_2,\ldots,\ideal M_\nu,\ldots)$ \NFolio{19}{31}be the greatest common divisor of the system, and let $f_1\ldots f_k$ be a basis of $\ideal D$, which always exists by the finiteness condition. The divisibility assumption then implies that every element of $\ideal D$ is also an element of one of the ideals of the chain; for from
\[
 f=g+h,\qquad g\equiv0(\ideal M_r),\qquad h\equiv0(\ideal M_s),\qquad (r\le s)
\]
it follows that $g\equiv0(\ideal M_s)$ and so $f\equiv0(\ideal M_s)$. The same holds if $f$ is the sum of more terms. There is therefore also a finite index $n$ such that
\[
 f_1\equiv0(\ideal M_n);\quad\ldots;\quad f_k\equiv0(\ideal M_n);\quad
 \ideal D=(f_1\ldots f_k)\equiv0(\ideal M_n).
\]
Since conversely $\ideal M_n\equiv0(\ideal D)$, we have $\ideal M_n=\ideal D$; and since moreover
\[
 \ideal M_{n+i}\equiv0(\ideal D);\qquad
 \ideal D=\ideal M_n\equiv0(\ideal M_{n+i}),
\]
we also have $\ideal M_{n+i}=\ideal D=\ideal M_n$ for every $i$, proving the theorem.

Note that, conversely, the existence of an ideal basis follows from this theorem, so the \emph{finiteness condition could also have been stated in this basis-free form}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-2}\S~2.\\[0.25em]
\textbf{Representation of an ideal as the least common multiple of finitely many irreducible ideals.}
\end{center}\nopagebreak[4]

As usual, the \emph{least common multiple} $[\ideal B_1,\ideal B_2,\ldots,\ideal B_k]$ of the ideals $\ideal B_1,\ideal B_2,\ldots,\ideal B_k$ is defined as the set of all elements divisible by $\ideal B_1$, by $\ideal B_2$, $\ldots$ and by $\ideal B_k$; in symbols:
\[
 \text{from } f\equiv0(\ideal B_i),\quad (i=1,2,\ldots,k),
 \quad\text{follows}\quad
 f\equiv0([\ideal B_1,\ideal B_2,\ldots,\ideal B_k]),
\]
and conversely. The \protect\Example{56}least common multiple is again an ideal; we also call the ideals $\ideal B_i$ the \emph{components of the decomposition}.

\textbf{Definition I.} \emph{A representation $\ideal M=[\ideal B_1\cdots\ideal B_k]$ is called reduced if no $\ideal B_i$ is absorbed by the least common multiple $\ideal A_i$ of the remaining ideals, and if no $\ideal B_i$ can be replaced by a proper divisor\footnote{An example of a representation that is not reduced is $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$ for every exponent $\lambda\ge2$; the representation for $\lambda=1$, $[(x),(x^2,y)]$, is a corresponding reduced one. (K. Hentzelt, who fell in the war, gave me this representation as the simplest example of a nonunique decomposition into primary ideals.)}. If only the ideal $\ideal B_i$ is required to satisfy these conditions, then \NFolio{19}{32}the representation is called reduced with respect to $\ideal B_i$. The least common multiple $\ideal A_i=[\ideal B_1,\ldots,\ideal B_{i-1},\ideal B_{i+1},\ldots,\ideal B_k]$ is called the complement of $\ideal B_i$. Representations for which only the first condition is required are called shortest representations.}

In representing an ideal as a least common multiple, it is enough to restrict ourselves to reduced representations, by

\textbf{Lemma I.} \emph{Every representation of an ideal as the least common multiple of finitely many ideals can be replaced in at least one way by a reduced representation; in particular, such a representation can be reached by successive decomposition.}

Indeed, let $\ideal M=[\ideal B_1^*\cdots\ideal B_l^*]$ be an arbitrary representation of $\ideal M$. We leave out, one by one, those $\ideal B_i^*$ that are absorbed by the least common multiple of the ideals still in place. Since the remaining ideals still give $\ideal M$, the first condition is met in the resulting representation
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal A_i,\ideal B_i],
\]
so it is a shortest representation; and this condition remains satisfied if we replace any $\ideal B_i$ by a proper divisor. As for the second condition, the theorem of the finite chain (Theorem I) ensures that it can always be met. Indeed, suppose
\[
 \ideal M=[\ideal A_i,\ideal B_i]=[\ideal A_i,\ideal B_i^{(1)}]
 =\cdots=[\ideal A_i,\ideal B_i^{(\nu)}],\ldots,
\]
where each $\ideal B_i^{(\nu)}$ is a proper divisor of the one immediately preceding it. By the theorem the chain $\ideal B_i,\ideal B_i^{(1)},\ldots,\ideal B_i^{(\nu)},\ldots$ must break off after finitely many steps. So in the representation $\ideal M=[\ideal A_i,\ideal B_i^{(n)}]$ the ideal $\ideal B_i^{(n)}$ cannot be replaced by any proper divisor\Sic{142}; and this holds a fortiori if we replace $\ideal A_i$ by a proper divisor. Thus if we apply the procedure to each $\ideal B_i$ in turn, each time forming the complement with the $\ideal B$'s already reduced, we get a reduced representation.\footnote{The previous example shows that the given representation does not determine such a reduced representation uniquely. For $(x^2,xy)=[(x),(x^2,xy,y^\lambda)]$, where $\lambda\ge2$, besides the reduced representation $[(x),(x^2,y)]$ we also have the reduced representation $[(x),(x^2,\mu x+y)]$ for arbitrary $\mu$.}

To get such a representation by successive decomposition, we must show that from the individual reduced representations
\[
 \ideal M=[\ideal B_1,\ideal C_1],\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2],\quad\ldots,\quad
 \ideal C_{l-1}=[\ideal B_l,\ideal C_l]
\]
it follows that the resulting representation $\ideal M=[\ideal B_1\cdots\ideal B_l\ideal C_l]$ is also reduced. For this it is enough to show that if the representations
\[
 \ideal M=[\ideal B_1\cdots\ideal B_\varrho,\ideal C],\qquad \ideal C=[\ideal C_1,\ideal C_2]
\]
are reduced, then so is $\ideal M=[\ideal B_1\cdots\ideal B_\varrho\ideal C_1\ideal C_2]$. Indeed, by hypothesis no $\ideal B$ here is absorbed by \NFolio{19}{33}its complement; if this were the case for some $\ideal C_i$, then, contrary to the hypothesis in the first representation, $\ideal C$ could be replaced by a proper divisor, since in the second, reduced representation $\ideal C_1$ and $\ideal C_2$ are proper divisors of $\ideal C$. So the representation is a shortest one. Moreover, by hypothesis no $\ideal B$ can be replaced by a proper divisor; if some $\ideal C_i$ could, this would amount, contrary to hypothesis, to replacing $\ideal C$ by a proper divisor, since the representation for $\ideal C$ is reduced. Thus the \emph{lemma is proved}.

\textbf{Definition II.} \emph{An ideal $\ideal M$ is called reducible if it can be expressed as the least common multiple of two proper divisors; otherwise $\ideal M$ is called irreducible.}

We now use Theorem I on the finite chain and the reduced representation to prove

\textbf{Theorem II.} \emph{Every ideal can be expressed as the least common multiple of finitely many irreducible ideals.}\footnote{The previous example shows that such a representation is not unique in general: $(x^2,xy)=[(x),(x^2,\mu x+y)]$. The two components are irreducible for arbitrary $\mu$. Indeed, all divisors of $(x)$ have the form $(x,g(y))$, where $g(y)$ is a polynomial in $y$; so the least common multiple of two of them has this form too and is therefore a proper divisor of $(x)$; $(x^2,\mu x+y)$ has only the \emph{one} divisor $(x,y)$, so it too is necessarily irreducible.}

Indeed, an arbitrary ideal $\ideal M$ is either irreducible, in which case $\ideal M=[\ideal M]$ is a representation of the kind Theorem II requires, or else $\ideal M=[\ideal B_1,\ideal C_1]$, where $\ideal B_1,\ideal C_1$ are proper divisors of $\ideal M$ and where, by Lemma I, the representation can be assumed to be reduced. The same alternatives hold for $\ideal C_1$: either it is irreducible or there is a reduced representation $\ideal C_1=[\ideal B_2,\ideal C_2]$.

Continuing in this way gives the sequence of reduced representations
\srcnumdisplay[3.1em]{(1)}{\begin{aligned}
 \ideal M&=[\ideal B_1,\ideal C_1];\qquad
 \ideal C_1=[\ideal B_2,\ideal C_2];\quad\ldots,\\
 \ideal C_{\nu-1}&=[\ideal B_\nu,\ideal C_\nu];\quad\ldots.
\end{aligned}}
In the chain $\ideal C_1,\ideal C_2,\ldots,\ideal C_\nu,\ldots$, each $\ideal C_i$ is thus a proper divisor of the one immediately preceding it, and so the chain breaks off after finitely many steps. There is an index $n$ for which $\ideal C_n$ is irreducible. By Lemma I the representation $\ideal M=[\ideal B_1\cdots\ideal B_n\ideal C_n]$ is also reduced; $\ideal C_n$ therefore cannot be absorbed by its complement $\ideal A_n$, and in the representation $\ideal M=[\ideal A_n,\ideal C_n]$, $\ideal C_n$ cannot be replaced by any proper divisor. If necessary, replace \NFolio{19}{34}$\ideal A_n$ by a proper divisor\footnote{In fact the representation is reduced with respect to $\ideal A_n$ too, as the converse to Lemma I, proved in \S~3 (Lemma IV), will show.} so that the representation is reduced. This shows that every \emph{reducible ideal admits a reduced representation as the least common multiple of an irreducible ideal and a complementary ideal}. In the sequence (1) we may therefore assume without loss of generality that all the $\ideal B_i$ are irreducible. Repeating the argument above gives the existence of an irreducible $\ideal C_n$, so \emph{Theorem} II \emph{is proved}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-3}\S~3.\\[0.25em]
\textbf{Equality of the number of components in two different decompositions into irreducible ideals.}
\end{center}\nopagebreak[4]

To prove equality of the numbers of components, we must first express the reducibility or irreducibility of an ideal in terms of properties of its complement, using

\textbf{Theorem III}\footnote{Theorem III corresponds to the passage from modules to residue groups in the papers of Schmeidler and Noether–Schmeidler (cf. the introduction). Here $\ideal A$ corresponds to the residue group, and $\ideal N_1$ and $\ideal N_2$ to the subgroups into which the residue group is decomposed.}. \emph{Let the shortest representation $\ideal M=[\ideal A,\ideal C]$ be reduced with respect to $\ideal C$. Then the necessary and sufficient condition for $\ideal C$ to be reducible is that there exist two ideals $\ideal N_1$ and $\ideal N_2$ that are proper divisors of $\ideal M$, such that}
\srcnumdisplay[3.1em]{(2)}{\ideal N_1\equiv0(\ideal A);\qquad
 \ideal N_2\equiv0(\ideal A);\qquad
 [\ideal N_1,\ideal N_2]=\ideal M.}
It also follows that: \emph{If conditions (2) are satisfied and $\ideal C$ is irreducible, then at least one $\ideal N_i$ is not a proper divisor of $\ideal M$; $\ideal N_i=\ideal M$.}

Let $\ideal C=[\ideal C_1,\ideal C_2]$, where $\ideal C_1,\ideal C_2$ are proper divisors of $\ideal C$. Then
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1,\ideal C_2]
       =[[\ideal A,\ideal C_1],[\ideal A,\ideal C_2]].
\]
Here the ideals $[\ideal A,\ideal C_i]$ are proper divisors of $\ideal M$, since otherwise $[\ideal A,\ideal C]$ would not be reduced with respect to $\ideal C$. Since divisibility by $\ideal A$ also holds, \emph{condition} (2) \emph{has been shown to be necessary}. (The representation (2) is not reduced, since one of the ideals $[\ideal A,\ideal C_i]$ can be replaced by $\ideal C_i$.)

Conversely, suppose (2) holds. We form the ideals:
\[
 \ideal C_1=(\ideal C,\ideal N_1),\qquad
 \ideal C_2=(\ideal C,\ideal N_2),\qquad
 \ideal C^*=[\ideal C_1,\ideal C_2].
\]
Then $\ideal C$ is divisible by both $\ideal C_1$ and $\ideal C_2$, so also by their least common multiple $\ideal C^*$. To show that $\ideal C^*$ is divisible by $\ideal C$, suppose
\[
 f\equiv0(\ideal C^*);\quad f\equiv0(\ideal C_1);\quad f\equiv0(\ideal C_2),
 \quad\text{or equivalently}\quad f=c+n_1;\quad f=\bar c+n_2,
\]
where $c,\bar c,n_1,n_2$ are quantities from $\ideal C,\ideal N_1,\ideal N_2$, so in particular $n_i$ is divisible by $\ideal A$. Thus the difference
\[
 g=c-\bar c=n_2-n_1
\]
\NFolio{19}{35}is divisible by both $\ideal C$ and $\ideal A$, hence by $\ideal M$. Since $n_1=n_2+m$, it follows further that $n_1$ (and likewise $n_2$) is divisible by both $\ideal N_1$ and $\ideal N_2$, hence by $\ideal M$. So we have:
\[
 f=c+m;\qquad f\equiv0(\ideal C);\qquad \ideal C^*=\ideal C.
\]
Here $\ideal C_1$ and $\ideal C_2$ are proper divisors of $\ideal C$; for if $\ideal C_i=(\ideal C,\ideal N_i)=\ideal C$, then $\ideal N_i$ would be divisible by $\ideal C$, and since it is divisible by $\ideal A$, it would equal $\ideal M$, contrary to the hypothesis. So $\ideal C=[\ideal C_1,\ideal C_2]$ has been shown to be reducible; \emph{Theorem} III \emph{is proved}.

Note that almost the same argument shows the following as well:

\textbf{Lemma II.} \emph{If in a shortest representation $\ideal M=[\ideal A,\ideal C]$ the ideal $\ideal C$ can be replaced by a proper divisor, then $\ideal C$ is reducible.}

So let
\[
 \ideal M=[\ideal A,\ideal C]=[\ideal A,\ideal C_1],
\]
and set
\[
 \ideal C^*=[\ideal C_1,(\ideal A,\ideal C)].
\]
Then again $\ideal C$ is divisible by $\ideal C^*$. From $f\equiv0(\ideal C^*)$ it follows further that
\[
 f=c_1=a+c.
\]
The difference $a=c_1-c$ is thus divisible by both $\ideal A$ and $\ideal C_1$, hence by $\ideal M$; so $c_1=c+m$; $f\equiv0(\ideal C)$; $\ideal C^*=\ideal C$.\par Since both $\ideal C_1$ and $(\ideal A,\ideal C)$ are proper divisors of $\ideal C$ by hypothesis, this shows that $\ideal C=\ideal C^*$ is reducible.

An \emph{irreducible} $\ideal C$ therefore cannot be replaced by a proper divisor.

Now suppose we are given \emph{two different shortest representations of $\ideal M$ as the least common multiple of} (\emph{finitely}) \emph{many irreducible ideals}:
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_l].
\]
By the remark on Lemma II these representations are also \emph{reduced}. We first prove

\textbf{Lemma III.} \emph{For every complement $\ideal A_i=[\ideal B_1\cdots\ideal B_{i-1}\ideal B_{i+1}\cdots\ideal B_k]$ there is an ideal $\ideal D_j$ such that $\ideal M=[\ideal A_i,\ideal D_j]$.}

For if we set $\ideal M=[\ideal D_1,\ideal C_1]$, $\ideal C_1=[\ideal D_2,\ideal C_{12}]$, and so on, we get:
\[
 \ideal M=[\ideal A_i,\ideal M]=[\ideal A_i,\ideal D_1,\ideal C_1]
 =[[\ideal A_i\ideal D_1],[\ideal A_i\ideal C_1]].
\]
\NFolio{19}{36}Here the conditions (2) of Theorem III hold for $\ideal N_1=[\ideal A_i,\ideal D_1]$, $\ideal N_2=[\ideal A_i,\ideal C_1]$, since $\ideal M=[\ideal A_i,\ideal B_i]$ is reduced with respect to $\ideal B_i$ and the representation is a shortest one. Now since $\ideal B_i$ was assumed \emph{irreducible}, one $\ideal N_i$ must equal $\ideal M$.

If $\ideal N_1=\ideal M$, the lemma is proved. If $\ideal N_2=\ideal M$, we similarly have $\ideal M=[[\ideal A_i\ideal D_2],[\ideal A_i\ideal C_{12}]]$, where by the same argument one component must again equal $\ideal M$. Continuing in this way, we either get $\ideal M=[\ideal A_i,\ideal D_j]$, where $j<l$, or we get $\ideal M=[\ideal A_i,\ideal C_{1\ldots l-1}]$. Since $\ideal C_{1\ldots l-1}=\ideal D_l$, this \emph{proves the lemma}.

This now gives

\textbf{Theorem IV.} \emph{In two different shortest representations of an ideal as the least common multiple of irreducible ideals, the number of components is the same.}

Indeed, for $i=1$ the lemma gives
\[
 \ideal M=[\ideal A_1,\ideal B_1]=[\ideal A_1,\ideal D_{j_1}]
 = [\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k].
\]
Now consider the two decompositions
\[
 \ideal M=[\ideal D_{j_1},\ideal B_2,\ldots,\ideal B_k]
          =[\ideal D_1,\ideal D_2,\ldots,\ideal D_l]
\]
and repeat the argument with the complement $\bar{\ideal A}_2=[\ideal D_{j_1},\ideal B_3,\ldots,\ideal B_k]$ of $\ideal B_2$. Then
\[
 \ideal M=[\bar{\ideal A}_2,\ideal B_2]=[\bar{\ideal A}_2,\ideal D_{j_2}]
          =[\ideal D_{j_1},\ideal D_{j_2}\ideal B_3,\ldots,\ideal B_k],
\]
and continuing the procedure gives
\[
 \ideal M=[\ideal D_{j_1},\ideal D_{j_2},\ldots,\ideal D_{j_k}].
\]
Since by hypothesis the representation $\ideal M=[\ideal D_1\cdots\ideal D_l]$ is shortest, so that no $\ideal D$ can be left out, the \emph{distinct} ideals among the $\ideal D_{j_i}$ must exhaust all the $\ideal D$'s. Thus $k\ge l$. If we interchange the $\ideal B$'s and the $\ideal D$'s throughout the lemma and the ensuing arguments, we similarly get $l\ge k$, and hence $k=l$, which proves \emph{equality of the numbers of components}. --- It also follows that the ideals $\ideal D_{j_i}$ are all distinct from one another, since otherwise a shortest representation by the $\ideal D_{j_i}$ would have fewer than $k$ components. We can therefore choose the notation so that $\ideal D_{j_i}=\ideal D_i$. For the same reason, all the intermediate representations $\ideal M=[\ideal D_{j_1}\cdots\ideal D_{j_i},\ideal B_{i+1}\cdots\ideal B_k]$ are shortest and thus reduced, by the remark on Lemma II.

Equality of the numbers of components leads to a converse to Lemma I:

\textbf{Lemma IV.} \emph{If we collect the components of a reduced representation into groups and take the least common multiple in each group, the resulting representation is reduced. \textup{In other words:} From a reduced representation}
\[
 \ideal M=[\ideal C_{11}\cdots\ideal C_{1\mu_1};\;\ldots;\;
 \ideal C_{\sigma1}\cdots\ideal C_{\sigma\mu_\sigma}]
\]
\emph{it follows that $\ideal M=[\ideal N_1\cdots\ideal N_\sigma]=[\ideal N_i,\ideal L_i]$ is also reduced when we set $\ideal N_i=[\ideal C_{i1}\cdots\ideal C_{i\mu_i}]$.}

First, $\ideal N_i$ cannot be absorbed by its complement $\ideal L_i$, \NFolio{19}{37}since none of its divisors $\ideal C_{ij}$ is absorbed by that complement; so the representation is shortest. To show that $\ideal N_i$ cannot be replaced by a proper divisor, we decompose the $\ideal C$'s into their irreducible ideals $\ideal B$\footnote{This is always to be understood as a shortest, hence reduced, representation by the $\ideal B$'s.}, giving the following representations (reduced by Lemma I):
\[
 \ideal M=[\ideal B_{11}\cdots\ideal B_{1\lambda_1};\;\ldots;\;
 \ideal B_{\sigma1}\cdots\ideal B_{\sigma\lambda_\sigma}];
 \qquad
 \ideal N_i=[\ideal B_{i1}\cdots\ideal B_{i\lambda_i}].
\]
Now let $\ideal M=[\ideal N_i^*,\ideal L_i]$ be reduced with respect to $\ideal N_i^*$, and let $\ideal N_i^*$ be a \emph{proper} divisor of $\ideal N_i$. By Lemma II we have
\[
 \ideal N_i=[\ideal N_i^*,(\ideal N_i,\ideal L_i)],
\]
and this representation is necessarily reduced with respect to $\ideal N_i^*$, since otherwise we could also replace $\ideal N_i^*$ by a proper divisor in $\ideal M$. If necessary, replace $(\ideal N_i,\ideal L_i)$ too by a proper divisor, to give a reduced representation of $\ideal N_i$. When we decompose the two components of $\ideal N_i$ into irreducible ideals, the number $\lambda_i$ of irreducible ideals of $\ideal N_i$ is the sum of the numbers for the components; the number of irreducible ideals corresponding to the proper divisor $\ideal N_i^*$ must therefore be smaller than $\lambda_i$. But then decomposing $\ideal M=[\ideal N_i^*,\ideal L_i\Sic{144}]$ into irreducible ideals also gives fewer than $\sum_i\lambda_i$ ideals, \emph{contradicting equality of the numbers of components}. For $\sigma=2$ it follows in particular that the representation $\ideal M=[\ideal N_i,\ideal L_i]$ is reduced with respect to the complement $\ideal L_i$ as well.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-4}\S~4.\\[0.25em]
\textbf{Primary ideals. Uniqueness of the associated prime ideals in two different decompositions into irreducible ideals.}
\end{center}\nopagebreak[4]

We now turn to the connection between primary and irreducible ideals.

\textbf{Definition III.} \emph{An ideal $\ideal Q$ is called primary if $a\cdot b\equiv0(\ideal Q)$ and $a\not\equiv0(\ideal Q)$ necessarily imply $b^\varkappa\equiv0(\ideal Q)$, where the exponent $\varkappa$ is a finite number.}

The definition can also be stated this way: If a product $a\cdot b$ is divisible by $\ideal Q$, then either one factor is divisible by it or a power of each factor is. \emph{If, in particular, $\varkappa$ is always equal to 1, the ideal is called a prime ideal.}

From the definition of a primary (or \NFolio{19}{38}prime) ideal, the existence of a basis gives the following, which deals only with products of ideals\footnote{As usual, by the product $\ideal A\cdot\ideal B$ of two ideals we mean the ideal consisting of all the quantities $a\cdot b$ and their finite sums.}:

\textbf{Definition IIIa.} \emph{An ideal $\ideal Q$ is called primary if $\ideal A\cdot\ideal B\equiv0(\ideal Q)$ and $\ideal A\not\equiv0(\ideal Q)$ necessarily imply $\ideal B^\lambda\equiv0(\ideal Q)$. If $\lambda$ is always equal to 1, the ideal is called a prime ideal. Thus for a prime ideal $\ideal P$, $\ideal A\cdot\ideal B\equiv0(\ideal P)$ and $\ideal A\not\equiv0(\ideal P)$ always imply $\ideal B\equiv0(\ideal P)$.}

For $\ideal A=(a)$, $\ideal B=(b)$, IIIa contains Definition III as a special case, so every ideal primary by IIIa is also primary by III. Conversely, let $\ideal Q$ be primary by III and suppose the hypothesis of IIIa is met: $\ideal A\cdot\ideal B\equiv0(\ideal Q)$. Then either $\ideal A\equiv0(\ideal Q)$ follows or there is at least one quantity $a\equiv0(\ideal A)$ such that $a\cdot\ideal B\equiv0(\ideal Q)$, $a\not\equiv0(\ideal Q)$. Now if $b_1\ldots b_r$ is an ideal basis of $\ideal B$, then by Definition III, since $a\cdot b_i\equiv0(\ideal Q)$, we have
\[
 b_1^{\varkappa_1}\equiv0(\ideal Q);\quad\ldots;\quad
 b_r^{\varkappa_r}\equiv0(\ideal Q).
\]
Since $ b=f_1b_1+\cdots+f_r b_r+n_1b_1+\cdots+n_r b_r $, it follows that for $\lambda=\varkappa_1+\cdots+\varkappa_r$ the product of any $\lambda$ quantities $b$ is divisible by $\ideal Q$. This proves that ideals primary by III satisfy Definition IIIa. For prime ideals $\ideal P$ in particular, from $a\cdot\ideal B\equiv0(\ideal P)$, and thus $a\cdot b\equiv0(\ideal P)$ for every $b\equiv0(\ideal B)$, together with $a\not\equiv0(\ideal P)$, it follows that $b\equiv0(\ideal P)$ and hence that $\ideal B\equiv0(\ideal P)$. This proves that the two definitions are equivalent.

The connection between primary and prime ideals comes from the observation that the set $\ideal P$ of all elements $p$ with some power divisible by $\ideal Q$ forms a \emph{prime ideal}. To start, $\ideal P$ is clearly an ideal, since alongside $p_1$ and $p_2$ the elements $a p_1$ and $(p_1-p_2)$ have the stated property too. The argument with a basis used for Definition IIIa also gives a number $\lambda$ such that $\ideal P^\lambda\equiv0(\ideal Q)$.

Now suppose
\[
 a\cdot b\equiv0(\ideal P);\qquad a\not\equiv0(\ideal P).
\]
Then by the definition of $\ideal P$ we have:
\[
 a^\lambda\cdot b^\lambda\equiv0(\ideal Q);\qquad a^\lambda\not\equiv0(\ideal Q),
\]
so by the definition of $\ideal Q$:
\[
 b^{\lambda\varkappa}\equiv0(\ideal Q)\qquad\text{and consequently}\qquad b\equiv0(\ideal P).
\]
Thus $\ideal P$ \emph{is proved to be a prime ideal}. We can also define $\ideal P$ as the greatest common divisor of all ideals $\ideal B$ with the property that a power of $\ideal B$ is divisible by $\ideal Q$. For by definition every such $\ideal B$ is divisible by $\ideal P$, so the greatest common divisor $\ideal D$ of these $\ideal B$ is too. Conversely, $\ideal P$ is itself one of the ideals $\ideal B$, so it is divisible by $\ideal D$; this proves $\ideal P=\ideal D$. Thus $\ideal P$ is \NFolio{19}{39}a prime ideal that divides $\ideal Q$ and has a power divisible by $\ideal Q$; this property determines it uniquely. For from
\[
 \ideal Q\equiv0(\ideal P);\qquad \ideal P^\lambda\equiv0(\ideal Q),
 \qquad
 \ideal Q\equiv0(\bar{\ideal P});\qquad \bar{\ideal P}^{\mu}\equiv0(\ideal Q)
\]
it follows that
\[
 \ideal P^\lambda\equiv0(\bar{\ideal P}),\qquad
 \bar{\ideal P}^{\mu}\equiv0(\ideal P),
\]
and hence by the property of prime ideals:
\[
 \ideal P\equiv0(\bar{\ideal P}),\qquad
 \bar{\ideal P}\equiv0(\ideal P),\qquad
 \ideal P=\bar{\ideal P}.
\]
To sum up, we have

\textbf{Theorem V.} \emph{For each primary ideal $\ideal Q$ there is one and only one prime ideal $\ideal P$ that is a divisor of $\ideal Q$ and has a power divisible by $\ideal Q$; $\ideal P$ will be called the ``associated prime ideal''}\footnote{The example $\ideal M=(x^2,xy)$ shows that the converse does not hold. The prime ideal $(x)$ satisfies all the conditions, but $\ideal M$ is not primary.}. \emph{$\ideal P$ is defined as the greatest common divisor of all ideals $\ideal B$ for which some power of $\ideal B$ is divisible by $\ideal Q$. If $\varrho$ is the least number such that $\ideal P^\varrho\equiv0(\ideal Q)$, then $\varrho$ will be called the exponent of $\ideal Q$}\footnote{The following example shows that in general we do not have $\ideal P^\varrho=\ideal Q$ as in the domain of rational or algebraic integers: $\ideal Q=(x^2,y)$; $\ideal P=(x,y)$; $\ideal P^2=(x^2,xy,y^2)\equiv0(\ideal Q)$; but $\ideal Q\not\equiv0(\ideal P^2)$, so $\ideal Q$ is different from $\ideal P^2$.}.

To connect primary and irreducible ideals, we now prove:

\textbf{Theorem VI.} \emph{Every nonprimary ideal is reducible; in other words, every irreducible ideal is primary}\footnote{That the converse does not hold is shown, for example, by $\ideal Q=(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, where $\lambda\ge2$. Here $\ideal Q$ is primary but reducible. (To see that $\ideal Q$ is primary, note that it contains all power products of degree $\lambda$ in $x,y$; for every polynomial with no constant term, then, some power is divisible by $\ideal Q$. But if in $a\cdot b\equiv0(\ideal Q)$ the polynomial $b$ has a constant term---so that $b^\varkappa\not\equiv0(\ideal Q)$ for any $\varkappa$---then $a$ must be divisible by $\ideal Q$, since by the homogeneity of the basis polynomials of $\ideal Q$ every homogeneous component of $a\cdot b$ is divisible by $\ideal Q$.)}.

Let $\ideal K$ be a \emph{nonprimary} ideal. Then by Definition III there is at least one pair of quantities $a,b$ such that
\srcnumdisplay[3.1em]{(3)}{a\cdot b\equiv0(\ideal K);\qquad
 a\not\equiv0(\ideal K);\qquad
 b^\varkappa\not\equiv0(\ideal K)\quad\text{for every }\varkappa.}
We now form the two ideals
\[
 \ideal L_0=(\ideal K,a);\qquad \ideal N_0=(\ideal K,b),
\]
which by (3) are proper divisors of $\ideal K$ and for which (3) also gives:
\srcnumdisplay[3.1em]{(4)}{\ideal L_0\cdot\ideal N_0\equiv0(\ideal K).}
For elements $f$ of the least common multiple $\ideal K_0=[\ideal L_0,\ideal N_0]$, there are two possibilities:

\emph{Either} from
\[
 f\equiv0(\ideal L_0);\qquad f\equiv0(\ideal N_0),
 \qquad\text{i.e.}\qquad f\equiv a_1\cdot b\;(\ideal K)
\]
\NFolio{19}{40}we always get a representation:
\[
 f\equiv l_0\cdot b\;(\ideal K);\qquad l_0\equiv0(\ideal L_0),
\]
so by (4), $f\equiv0(\ideal K)$, and thus $\ideal K_0\equiv0(\ideal K)$. Since $\ideal K\equiv0(\ideal K_0)$, we also have $\ideal K=\ideal K_0$, which proves that $\ideal K$ is \emph{reducible}.

\emph{Or} there is at least one $f\equiv0(\ideal K_0)$ for which no such $l_0$ exists. Using the $a_1$ corresponding to this $f$, we then form:
\[
 \ideal L_1=(\ideal L_0,a_1)=(\ideal K,a,a_1);\qquad
 \ideal N_1=(\ideal K,b^2).
\]
Then since $a_1\cdot b\equiv0(\ideal L_0)$, (4) also gives:
\srcnumdisplay[3.1em]{(4')}{\ideal L_1\cdot\ideal N_1\equiv0(\ideal K),}
\noindent and $\ideal L_1$ is a \emph{proper} divisor of $\ideal L_0$.

For the elements $f$ of $\ideal K_1=[\ideal L_1,\ideal N_1]$ we have the same alternative:

\emph{Either} from
\[
 f\equiv0(\ideal L_1);\qquad f\equiv0(\ideal N_1);
\]

\[
 \text{i.e.}\qquad f\equiv a_2\cdot b^2\;(\ideal K)
 \quad\text{there always follows}\quad
 f\equiv l_1\cdot b^2;\qquad l_1\equiv0(\ideal L_1),
\]
and so by (4'), $\ideal K=\ideal K_1$.

\emph{Or} for at least one $f$ there is no such $l_1$, leading us to form $\ideal L_2=(\ideal L_1,a_2)$, $\ideal N_2=(\ideal K,b^{2^2})$, with $\ideal L_2\cdot\ideal N_2\equiv0(\ideal K)$, where $\ideal L_2$ is a \emph{proper} divisor of $\ideal L_1$. --- Continuing in this way, we define in general:
\[
 \ideal L_0=(\ideal K,a);\quad
 \ideal L_1=(\ideal L_0,a_1);\quad\ldots;\quad
 \ideal L_\nu=(\ideal L_{\nu-1},a_\nu);\quad\ldots,
\]

\[
 \ideal N_0=(\ideal K,b);\quad
 \ideal N_1=(\ideal K,b^2);\quad\ldots;\quad
 \ideal N_\nu=(\ideal K,b^{2^\nu});\quad\ldots,
\]
where the $a_i$ are defined by the existence of an $f$ such that
\[
 f\equiv0(\ideal L_{i-1});\qquad f\equiv0(\ideal N_{i-1}),
\]

\[
 \text{i.e.}\qquad f\equiv a_i\cdot b^{2^{i-1}}\;(\ideal K);
 \qquad\text{but}\qquad a_i\not\equiv0(\ideal L_{i-1}).
\]
It follows that in general $\ideal L_i\cdot\ideal N_i\equiv0(\ideal K)$, that by (3) $\ideal N_i$ is a \emph{proper} divisor of $\ideal K$, and that $\ideal L_i$ is a \emph{proper} divisor of $\ideal L_{i-1}$. By Theorem I, the theorem of the finite chain, the \emph{chain of the $\ideal L$ must therefore break off after finitely many steps, say at $\ideal L_n$}. Thus whenever $f\equiv0(\ideal L_n)$ and $f\equiv0(\ideal N_n)$, we have $f\equiv l_n\cdot b^{2^n}\;(\ideal K)$ \NFolio{19}{41}with $l_n\equiv0(\ideal L_n)$. So by the argument above, $\ideal K=[\ideal L_n,\ideal N_n]$, \emph{which proves that $\ideal K$ is reducible}.

What we have just proved gives the \emph{uniqueness of the associated prime ideals} as follows:

Let
\[
 \ideal M=[\ideal B_1\cdots\ideal B_k]=[\ideal D_1\cdots\ideal D_k]
\]
be two shortest, hence reduced, representations of $\ideal M$ as the least common multiple of irreducible ideals, whose numbers agree by Theorem IV. By that theorem the intermediate representations that occur there (where, as noted there, we may set the index $j_i=i$),
\[
 \ideal M=[\ideal D_1\cdots\ideal D_{i-1}\ideal B_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\ideal D_1\cdots\ideal D_{i-1}\ideal D_i\ideal B_{i+1}\cdots\ideal B_k]
       =[\bar{\ideal A}_i,\ideal B_i]=[\bar{\ideal A}_i,\ideal D_i],
\]
are then shortest representations as well. Thus we have:
\[
 \bar{\ideal A}_i\cdot\ideal B_i\equiv0(\ideal D_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal D_i),
 \qquad
 \bar{\ideal A}_i\cdot\ideal D_i\equiv0(\ideal B_i),\qquad \bar{\ideal A}_i\not\equiv0(\ideal B_i).
\]
Since by Theorem VI the irreducible ideals $\ideal B_i$ and $\ideal D_i$ are primary, there are two numbers $\lambda_i$ and $\mu_i$ such that
\srcnumdisplay[3.1em]{(5)}{\ideal B_i^{\lambda_i}\equiv0(\ideal D_i);\qquad
 \ideal D_i^{\mu_i}\equiv0(\ideal B_i).}
Let $\ideal P_i$ and $\bar{\ideal P}_i$ denote the associated prime ideals of $\ideal B_i$ and $\ideal D_i$, respectively, so that $\ideal P_i^{\varrho_i}\equiv0(\ideal B_i)$ and $\bar{\ideal P}_i^{\sigma_i}\equiv0(\ideal D_i)$. Then by (5) we have:
\[
 \ideal P_i^{\lambda_i\varrho_i}\equiv0(\bar{\ideal P}_i),
 \qquad
 \bar{\ideal P}_i^{\mu_i\sigma_i}\equiv0(\ideal P_i),
\]
and hence by the property of prime ideals:
\[
 \ideal P_i\equiv0(\bar{\ideal P}_i),
 \qquad
 \bar{\ideal P}_i\equiv0(\ideal P_i),
 \qquad
 \ideal P_i=\bar{\ideal P}_i.
\]
This proves:

\textbf{Theorem VII.} \emph{In two different shortest representations of an ideal as a least common multiple of irreducible ideals, the associated prime ideals agree; the same prime ideal may occur more than once\footnote{The example in ${}^{19})$, for instance, shows this: $(x^2,xy,y^\lambda)=[(x^2,y),(x,y^\lambda)]$, where $\lambda\ge2$. Both associated prime ideals here are $(x,y)$.} and then occurs equally often in each decomposition. The ideals themselves can therefore be paired in at least one way so that in each pair a power of $\ideal B_i$ is divisible by the corresponding $\ideal D_i$ \NFolio{19}{42}and conversely. The numbers of ideals agree by Theorem IV}\footnote{For the uniqueness of the ``isolated'' ideals among the irreducible ideals, cf. \S~7.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-5}\S~5.\\[0.25em]
\textbf{Representation of an ideal as the least common multiple of greatest primary ideals. Uniqueness of the associated prime ideals.}
\end{center}\nopagebreak[4]

\textbf{Definition IV.} \emph{A shortest representation $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ is said to represent the ideal as a least common multiple of greatest primary ideals if all the $\ideal Q$'s are primary but the least common multiple of any two $\ideal Q$'s is no longer primary.}

That at least one such representation always exists follows from the representation of $\ideal M$ as a least common multiple of irreducible ideals. These ideals are primary; either we already have a representation by greatest primary ideals or the least common multiple of some two of the ideals is again primary. Since this reduces the number of ideals by one, repeating the procedure leads after finitely many steps to the desired representation.

By Lemma IV this representation is reduced. Conversely, every reduced representation by greatest primary ideals arises in this way, as we see by decomposing the $\ideal Q$'s into irreducible ideals.

To deduce a corresponding uniqueness theorem here from Theorem VII, we must examine the connection with the associated prime ideals:

\textbf{Theorem VIII.} \emph{If all the primary ideals $\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda$ have the same associated prime ideal $\ideal P$, then their least common multiple $\ideal Q=[\ideal N_1,\ideal N_2,\ldots,\ideal N_\lambda]$ is also primary and has $\ideal P$ as its associated prime ideal. Conversely, if $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ is a reduced representation of the primary ideal $\ideal Q$, then all the $\ideal N_i$ are primary and have the same associated prime ideal $\ideal P$ as $\ideal Q$.}

To prove the first part of the assertion, note first that if $\ideal P^{\varrho_i}\equiv0(\ideal N_i)$ for every $i$, then also $\ideal P^\tau\equiv0(\ideal Q)$, where $\tau$ denotes the largest of the indices $\varrho_i$. Since $\ideal P$ is also a divisor of $\ideal Q$, it must be the associated prime ideal if $\ideal Q$ is primary. Thus from
\[
 \ideal A\cdot\ideal B\equiv0(\ideal Q);
 \qquad
 \ideal B^k\not\equiv0(\ideal Q)\quad\text{(for every }k)
\]
it follows that
\[
 \ideal B\not\equiv0(\ideal P),
 \quad\text{hence}\quad
 \ideal B^k\not\equiv0(\ideal N_i)\Sic{146}\quad\text{(for every }k),
\]
so $\ideal A\equiv0(\ideal N_i)$, and hence $\ideal A\equiv0(\ideal Q)$. This shows that $\ideal Q$ is primary and that $\ideal P$ is its associated prime ideal.

Conversely, suppose first that
\[
 \ideal Q=[\ideal N_1\cdots\ideal N_\lambda]=[\ideal N_i,\ideal L_i]
\]
is a shortest representation of $\ideal Q$ by \emph{primary} ideals $\ideal N_i$, and let $\ideal P_i$ be the associated prime ideal in each case. From
\[
 \ideal L_i\cdot\ideal N_i\equiv0(\ideal Q),\qquad
 \ideal L_i\not\equiv0(\ideal Q)
\]
(since the representation is shortest) we then get:
\[
 \ideal N_i^{\sigma_i}\equiv0(\ideal Q),\qquad
 \text{or}\qquad
 \ideal P_i^{\varrho_i\sigma_i}\equiv0(\ideal Q).
\]
Since $\ideal P_i$ \NFolio{19}{43}is also a divisor of $\ideal Q$, $\ideal P_i$ therefore agrees, for every $i$, with the associated prime ideal $\ideal P$ of $\ideal Q$.

It remains to show that in \emph{every reduced} representation $\ideal Q=[\ideal N_1\cdots\ideal N_\lambda]$ the $\ideal N_i$ are primary\footnote{That the representation must be reduced here is shown by the example of the nonreduced representation: $\ideal Q=(x^2,xy,y^\lambda)\Sic{147}=[(x^2,xy,y^2,yz),(x,y^\lambda)]$, where $\lambda\ge2$. Here $(x^2,xy,y^2,yz)=[(x^2,y),(x,y^2,z)]$ is not primary, by what we proved above: the latter representation is shortest and its components are primary ideals, but their associated prime ideals $(x,y)$ and $(x,y,z)$ are different. ($\ideal Q$ is primary by ${}^{19})$.)}. To do so, decompose the $\ideal N_i$ into their irreducible ideals $\ideal B$; in the resulting \emph{shortest} representation $\ideal Q=[\ideal B_1\cdots\ideal B_\mu]$, each ideal is then primary and, by what we have just proved, has $\ideal P$ as its associated prime ideal. But by the first part of the theorem proved above, the same then holds for each $\ideal N_i$, so \emph{Theorem} VIII \emph{is proved in full}.

\textbf{Addendum.} It follows that a \emph{prime ideal is necessarily irreducible}. Indeed, from the reduced representation $\ideal P=[\ideal N,\ideal L]$ Theorem VIII gives $\ideal N\equiv0(\ideal P)$; so because $\ideal P\equiv0(\ideal N)$ we have $\ideal P=\ideal N$, and likewise $\ideal P=\ideal L$. The irreducibility of $\ideal P$ also follows directly: for from $\ideal P=[\ideal N,\ideal L]$ it follows that $\ideal N\cdot\ideal L\equiv0(\ideal P)$; $\ideal N\not\equiv0(\ideal P)\Sic{148}$; $\ideal L\not\equiv0(\ideal P)$, contrary to the defining property of a prime ideal.

Now let
\[
 \ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]=[\bar{\ideal Q}_1\cdots\bar{\ideal Q}_\beta]
\]
be two reduced representations of $\ideal M$ as a least common multiple of greatest primary ideals. Decomposing the $\ideal Q$'s into their irreducible ideals $\ideal B$, and the $\bar{\ideal Q}$'s in the same way into the irreducible ideals $\ideal D$, gives two reduced representations of $\ideal M$ as a least common multiple of irreducible ideals, in which by Theorem VII both the numbers of components and the associated prime ideals agree. By Theorem VIII all the irreducible ideals $\ideal B$ that occur for a fixed $\ideal Q_i$ have \emph{the same associated prime ideal} $\ideal P_i$; but the $\ideal P_k$ belonging to $\ideal Q_k$ must differ from it, since otherwise, by Theorem VIII, the representation would not be one by greatest primary ideals. The number $\alpha$ of $\ideal Q$'s is therefore equal to the number of distinct associated prime ideals $\ideal P$ of the $\ideal B$'s; these distinct $\ideal P$'s \NFolio{19}{44}are the associated prime ideals of the $\ideal Q$'s. The same holds for the $\bar{\ideal Q}$'s and their decomposition into the $\ideal D$'s. From Theorem VII, then, the \emph{numbers of the $\ideal Q$'s and $\bar{\ideal Q}$'s agree}, and so do \emph{their associated prime ideals}. This shows at the same time that the grouping of irreducible ideals into greatest primary ideals described at the beginning of the section consists in grouping all those with the same associated prime ideal, and only those. Theorem VIII further shows the irreducibility property of greatest primary ideals: they admit no reduced representation as a least common multiple of greatest primary ideals.

In summary, we have proved:

\textbf{Theorem IX.} \emph{In two reduced representations of an ideal as the least common multiple of greatest primary ideals, the number of components and the associated prime ideals, which are all distinct from one another, agree. \textup{In other words:} There is a one-to-one correspondence between the $\ideal Q$ and the $\bar{\ideal Q}$ such that a power of $\ideal Q$ is divisible by $\bar{\ideal Q}$, and conversely}\footnote{An example of different representations is the one given in ${}^{12})$ to Theorem II: $(x^2,xy)=[(x),(x^2,\mu x+y)]$ for arbitrary $\mu$. Since the associated prime ideals $\ideal P_1=(x)$ and $\ideal P_2=(x,y)$ are distinct from one another, these are greatest primary ideals. --- For the uniqueness of the ``isolated'' greatest primary ideals, cf. \S~7.}. --- \emph{The $\ideal Q$ and $\bar{\ideal Q}$ have the irreducibility property with respect to decomposition into greatest primary ideals.}

\textbf{Addendum.} Note that Theorem IX still holds essentially if we assume only a \emph{shortest} representation instead of a reduced one. If, for example, $ \ideal M=[\ideal Q_1\cdots\ideal Q_i^*\cdots\ideal Q_\alpha] $ is then reduced with respect to $\ideal Q_i^*$, if $\ideal Q_i^*$ is a proper divisor of $\ideal Q_i$, and if $\ideal L_i$ is the complement of $\ideal Q_i$, then by Lemma II\Sic{151} we have $ \ideal Q_i=[\ideal Q_i^*,(\ideal L_i,\ideal Q_i)]; $ and this representation is reduced with respect to $\ideal Q_i^*$. Thus Theorem VIII, with $(\ideal L_i,\ideal Q_i)$ replaced by a proper divisor if necessary, shows that $\ideal Q_i^*$ is primary and has the same associated prime ideal $\ideal P_i$ as $\ideal Q_i$. Continuing in this way shows that each such representation can be matched with a reduced one by greatest primary ideals, so that the number of components and the associated prime ideals agree. \emph{Thus even for shortest representations, the number of components and the associated prime ideals agree in two different representations.}

The associated prime ideals, which are thus \emph{uniquely} defined and are distinct from one another, will be called simply ``\emph{the associated prime ideals of $\ideal M$}''.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-6}\S~6.\\[0.25em]
\textbf{Unique representation of an ideal as the least common multiple of relatively prime irreducible ideals.}
\end{center}\nopagebreak[4]

\textbf{Definition V.} \emph{An ideal $\ideal R$ is called relatively prime to $\ideal S$ if $\ideal T\cdot\ideal R\equiv0(\ideal S)$ necessarily implies $\ideal T\equiv0(\ideal S)$. If $\ideal R$ is relatively prime to $\ideal S$ and $\ideal S$ is relatively prime to $\ideal R$, then $\ideal R$ and $\ideal S$ are called mutually relatively prime}\footnote{The condition of being relatively prime is not symmetric. For example, $\ideal R=(x^2,y)$ is relatively prime to $\ideal S=(x)$; but $\ideal S$ is not relatively prime to $\ideal R$, since $\ideal S^2\equiv0(\ideal R)$ but $\ideal T=\ideal S\not\equiv0(\ideal R)$.}. \emph{An ideal is called relatively prime irreducible if it cannot be represented as the least common multiple of mutually relatively prime proper divisors.}

If, in particular, instead of $\ideal T$ \NFolio{19}{45}we take the greatest common divisor $\ideal T_0$ of all the $\ideal T$ for which $\ideal T\cdot\ideal R\equiv0(\ideal S)$, then $\ideal T_0\cdot\ideal R\equiv0(\ideal S)$ and $\ideal S\equiv0(\ideal T_0)$ as well. Thus $\ideal T_0=\ideal S$ if $\ideal R$ is relatively prime to $\ideal S$; $\ideal T_0$ is a proper divisor of $\ideal S$ if $\ideal R$ is not relatively prime to $\ideal S$\footnote{$\ideal T_0$, so defined, agrees with Lasker's ``residual module''; and when the definition is extended from ideals to modules of numbers, with Dedekind's ``quotient'' of two modules. Lasker, loc. cit., p. 49; Dedekind (Zahlentheorie), p. 504.}.

The proof of uniqueness rests on

\textbf{Theorem X.} 1. \emph{If $\ideal R$ is relatively prime to the ideals $\ideal S_1\ldots\ideal S_\lambda$, then $\ideal R$ is also relatively prime to their least common multiple $\ideal S$.}

2. \emph{If the ideals $\ideal S_1, \ldots\ideal S_\lambda$ are relatively prime to $\ideal R$, then their least common multiple $\ideal S$ is relatively prime to $\ideal R$ as well.}

3. \emph{If $\ideal R$ is relatively prime to $\ideal S$, and $\ideal S=[\ideal S_1\cdots\ideal S_\lambda]$ is a reduced representation of $\ideal S$, then $\ideal R$ is also relatively prime to every $\ideal S_i$.}

4. \emph{If $\ideal S$ is relatively prime to $\ideal R$, then every divisor $\ideal S_i$ of $\ideal S$ is also relatively prime to $\ideal R$.}

1. Since $\ideal T\cdot\ideal R\equiv0(\ideal S)$ necessarily implies $\ideal T\cdot\ideal R\equiv0(\ideal S_i)$, the hypothesis gives $\ideal T\equiv0(\ideal S_i)$ and hence $\ideal T\equiv0(\ideal S)$.

2. Set
\[
 \ideal C_1=[\ideal S_2\cdots\ideal S_\lambda],\quad
 \ideal C_{12}=[\ideal S_3\cdots\ideal S_\lambda];\ \ldots
 \ideal C_{12\ldots\lambda-1}=\ideal S_\lambda.
\]
From $\ideal T\cdot\ideal S\equiv0(\ideal R)$ it then follows that $\ideal T\cdot\ideal C_1\cdot\ideal S_1\equiv0(\ideal R)$; hence by hypothesis, $\ideal T\cdot\ideal C_1\equiv0(\ideal R)$. From this in turn we get $\ideal T\cdot\ideal C_{12}\cdot\ideal S_2\equiv0(\ideal R)$; hence by hypothesis $\ideal T\cdot\ideal C_{12}\equiv0(\ideal R)$, and finally $\ideal T\cdot\ideal C_{12\ldots\lambda-1}=\ideal T\cdot\ideal S_\lambda\equiv0(\ideal R)$; thus $\ideal T\equiv0(\ideal R)$.

3. Let $\ideal C_i$ denote the complement of $\ideal S_i$. Then from $\ideal T_0\cdot\ideal R\equiv0(\ideal S_i)$, since $\ideal C_i\cdot\ideal R\equiv0(\ideal C_i)$, we get $[\ideal T_0,\ideal C_i]\cdot\ideal R\equiv0(\ideal S)$ as well.\par Now if $\ideal T_0$ were a proper divisor of $\ideal S_i$, then because $\ideal S=[\ideal S_i,\ideal C_i]$ is reduced, $[\ideal T_0, \ideal C_i]$ would also be a proper divisor of $\ideal S$, contrary to the hypothesis.

4. From $\ideal T_0\cdot\ideal S_i\equiv0(\ideal R)$ with $\ideal T_0$ \NFolio{19}{46}a proper divisor of $\ideal R$, it also follows that $\ideal T_0\cdot\ideal S\equiv0(\ideal R)$; so $\ideal T_0$ would be a proper divisor of $\ideal R$, contrary to the hypothesis.

Definition V shows in particular that every ideal is relatively prime to the \emph{unit ideal} $\ideal O$, which consists of \emph{all} elements of $\Sigma$;\footnote{$\ideal O$ plays the role of an identity only for divisibility and least common multiples, not for products. For example, $\ideal O=(x)$ in the domain of all polynomials in $x$ with integer coefficients and no constant term; $\ideal O=(2)$ in the domain of all even numbers.} but the theorems that follow hold only for ideals other than $\ideal O$.

Theorem X, just proved, first gives

\textbf{Lemma V.} \emph{Every representation of an ideal as the least common multiple of mutually relatively prime ideals other than $\ideal O$ is reduced.}

Let
\[
 \ideal M=[\ideal R_1\ideal R_2\cdots\ideal R_\sigma]=[\ideal R_i,
\ideal L_i]
\]
be such a representation. Then by Theorem X, 2, $\ideal L_i$ is also relatively prime to $\ideal R_i$; so $\ideal R_i$ cannot divide $\ideal L_i$, and the representation is a shortest one. For if $\ideal L_i\equiv0(\ideal R_i)$ with $\ideal L_i$ relatively prime to $\ideal R_i$, then since $\ideal O\cdot\ideal L_i\equiv0(\ideal R_i)$, it would also follow that $\ideal O\equiv0(\ideal R_i)$; thus $\ideal R_i=\ideal O$, which the hypothesis rules out.

Now if $\ideal R_i$ can be replaced by the proper divisor $\ideal R_i^*$, then by Lemma II $\ideal R_i$ is reducible, and we have:
\[
 \ideal R_i=[\ideal R_i^*,(\ideal R_i,
\ideal L_i)].
\]
If we replace $(\ideal R_i,\ideal L_i)$ by a proper divisor $(\ideal R_i,\ideal L_i)^*$ where necessary, and likewise $\ideal R_i^*$ by a proper divisor, so as to get a reduced representation of $\ideal R_i$, then Theorem X, 3, shows that $\ideal L_i$ is also relatively prime to $(\ideal R_i,\ideal L_i)^*$; and this last ideal is different from $\ideal O$ because the representation is shortest. But $(\ideal R_i,\ideal L_i)^*$ divides $(\ideal R_i,\ideal L_i)$, and $(\ideal R_i,\ideal L_i)$ divides $\ideal L_i$, so we have a contradiction.

Theorem X also gives the following theorem, which makes the connection with the associated prime ideals:

\textbf{Theorem XI.} \emph{If $\ideal R$ is relatively prime to $\ideal S$ and $\ideal S$ is different from $\ideal O$, then no associated prime ideal of $\ideal R$\footnote{For the definition of the associated prime ideals of $\ideal R$, see the end of \S~5.} is divisible by an associated prime ideal of $\ideal S$. Conversely, if no such divisibility occurs, then $\ideal R$ is relatively prime to $\ideal S$, and of course $\ideal S$ is different from $\ideal O$.}

Let
\[
 \ideal R=[\ideal Q_1\cdots\ideal Q_\alpha],
 \qquad
 \ideal S=[\ideal Q_1^*\cdots\ideal Q_\beta^*]
\]
be reduced representations of $\ideal R$ and $\ideal S$ by greatest primary ideals; let $\ideal P_1 \ldots\ideal P_\alpha$, $\ideal P_1^* \ldots\ideal P_\beta^*$ be their associated prime ideals. We prove the assertion in this form: If an ideal $\ideal P$ is divisible by an ideal $\ideal P^*$, then $\ideal R$ cannot be relatively prime to $\ideal S$, and conversely.

So suppose $\ideal P_\mu\equiv0(\ideal P_\nu^*)$ and consequently also $\ideal Q_\mu\equiv0(\ideal P_\nu^*)$. By the definition of $\ideal P_\nu^*$ this gives $\ideal Q_\mu^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$, and hence also $\ideal R^{\sigma_\nu}\equiv0(\ideal Q_\nu^*)$. Now let $\ideal R^\tau$ be the lowest power of $\ideal R$ that is divisible by $\ideal Q_\nu^*$. If $\tau=1$, then $\ideal R$ is divisible by $\ideal Q_\nu^*$; but since by hypothesis $\ideal S$ is different from $\ideal O$, $\ideal R$ is not relatively prime to $\ideal Q_\nu^*$. For $\tau\ge2$, we have $\ideal R^{\tau-1}\cdot\ideal R\equiv0(\ideal Q_\nu^*)$, $\ideal R^{\tau-1}\not\equiv0(\ideal Q_\nu^*)$, so $\ideal R$ is not relatively prime to $\ideal Q_\nu^*$;\footnote{$\ideal R^0$ is not defined, since $\Sigma$ need not contain an identity element; that is why the case $\tau=1$ had to be taken first. Even when $\Sigma$ contains an identity element, $\tau=0$ is ruled out by the hypothesis on $\ideal S$.} thus in both cases, by Theorem X, 3, $\ideal R$ is not relatively prime to $\ideal S$ either.

Conversely, if $\ideal R$ \NFolio{19}{47}is not relatively prime to $\ideal S$, then by Theorem X, 1, $\ideal R$ is not relatively prime to at least one $\ideal Q_\nu^*$. So we have:
\[
 \ideal T_0\cdot\ideal R\equiv0(\ideal Q_\nu^*),
 \qquad
 \ideal T_0\not\equiv0(\ideal Q_\nu^*),
\]
and since $\ideal Q_\nu^*$ is primary, this gives:
\[
 \ideal R^\tau\equiv0(\ideal Q_\nu^*),\qquad
 \text{hence also}\quad
 \ideal Q_1^\tau\cdots\ideal Q_\alpha^\tau\equiv0(\ideal Q_\nu^*).
\]
But for the associated prime ideals it follows that
\[
 \ideal P_1^{\tau\varrho_1}\cdots\ideal P_\alpha^{\tau\varrho_\alpha}\equiv0(\ideal P_\nu^*),
\]
so by the property of prime ideals $\ideal P_\nu^*$ divides at least one $\ideal P$, \emph{which proves Theorem XI}.

Theorems X and XI now give the \emph{existence}\footnote{Existence of the decomposition can also be proved directly, in exact analogy with the proof in \S~2 that a decomposition into finitely many irreducible ideals exists.} \emph{and uniqueness of the decomposition into relatively prime irreducible ideals}, as follows:

Let $\ideal M=[\ideal Q_1\cdots\ideal Q_\alpha]$ be a reduced (or at least shortest) representation of $\ideal M$ by greatest primary ideals, and let $\ideal P_1, \ldots,\ideal P_\alpha$ be the associated prime ideals. We put the $\ideal P$ into groups so that \emph{no ideal in one group is divisible by an ideal in another, while no group can itself be split into two subgroups with this same property}.

To construct such a grouping, note that by definition each group $G$ must contain, along with each ideal $\ideal P$, all its divisors and multiples among $\ideal P_1, \ldots,\ideal P_\alpha$ (the multiples are the ideals divisible by $\ideal P$). Let $\ideal P^{(i_1)}$, say, be all the multiples of $\ideal P$, $\ideal P_{j_1}^{(i_1)}$ all the divisors of $\ideal P^{(i_1)}$, $\ideal P_{j_1}^{(i_1 i_2)}$ all the multiples of $\ideal P_{j_1}^{(i_1)}$, and so on; in general, let $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ be all the multiples of $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, and $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ all the divisors of $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$. Since there are only finitely many ideals $\ideal P$ altogether, the procedure must break off after finitely many steps; that is, it can produce no ideal different from all those that came before. The collection of ideals $\ideal P$ thus obtained does in fact form a group $G$ with the desired properties.

For by definition $G$ contains, along with each $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, all its multiples $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$, and along with each $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$, all its divisors $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$. But these include all the divisors of the $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_{\lambda-1})}$, while the multiples of the $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$ are themselves among the $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$. Thus the ideals outside $G$ can \NFolio{19}{48}be neither divisors nor multiples of the ideals in $G$.

But $G$ also satisfies the irreducibility condition. For suppose there is a division into two subgroups $G^{(1)}$ and $G^{(2)}$, and say $G^{(1)}$ contains $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (or $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$). Then it also contains all the preceding ideals, since these are alternately multiples and divisors (or divisors and multiples), so it contains $\ideal P$ too, and with it the whole group $G$. Treating the ideals not in $G$ in the same way, we get a grouping $G_1 \ldots G_\sigma$ of all the $\ideal P$ with the desired properties. Such a \emph{grouping is unique}: for let $G'_1 \ldots G'_\tau$ be a second grouping, and let $\ideal P_{j_1\ldots j_\lambda}^{(i_1\ldots i_\lambda)}$ (or $\ideal P_{j_1\ldots j_{\lambda-1}}^{(i_1\ldots i_\lambda)}$) be an element of $G'_i$. By what we have just shown, $G'_i$ then contains the whole group $G$, and so by the irreducibility property it is identical with $G$.

Now let $\ideal P_{i\mu}$ (with $\mu$ running from $1$ to $\lambda_i$) denote the ideals $\ideal P$ gathered into a group $G_i$. Since the $\ideal P$ are all distinct, the corresponding primary ideals $\ideal Q_{i\mu}$ in a shortest representation are uniquely determined. Set
\[
 \ideal R_i=[\ideal Q_{i1}\cdots\ideal Q_{i\lambda_i}],\qquad
 \text{then}\quad
 \ideal M=[\ideal R_1\cdots\ideal R_\sigma].
\]
We will show that this gives a \emph{decomposition of $\ideal M$ into relatively prime irreducible ideals}. First note that Theorem XI still applies even if $\ideal R_i=[\ideal Q_{i1}\Sic{152}\cdots\ideal Q_{i\lambda_i}]$ is only a shortest representation, since by the Addendum to Theorem IX this already defines the associated prime ideals uniquely. Now since no associated prime ideal $\ideal P_{i\mu}$ of $\ideal R_i$ is divisible by an associated prime ideal $\ideal P_{j\nu}$ of $\ideal R_j$, and conversely, Theorem XI shows that $\ideal R_i$ and $\ideal R_j$ are mutually relatively prime. And by Theorem XI each $\ideal R_i$ is relatively prime irreducible because the group $G_i$ has the irreducibility property, since if it were reducible, only ideals other than $\ideal O$ would come into question. By Lemma V, moreover, the representation is reduced, even if we started with only a shortest representation by the $\ideal Q$. Conversely, by Theorem XI every decomposition into relatively prime irreducible ideals leads to the stated grouping of the $\ideal P_{i\mu}$.

Now let
\[
 \ideal M=[\bar{\ideal R}_1\cdots\bar{\ideal R}_\tau]
\]
be a \emph{second representation of $\ideal M$ by relatively prime irreducible ideals}, which by Lemma V is reduced. As we see by decomposing the $\bar{\ideal R}$ into greatest primary ideals, the associated prime ideals then agree, so the groupings of these primes, whose uniqueness we proved above, agree as well. Thus $\tau=\sigma$; and we can choose the labels so that $\ideal R_i, \bar{\ideal R}_i$ belong to \NFolio{19}{49}the same group. Let
\[
 \ideal M=[\ideal R_i,
\ideal L_i]=[\bar{\ideal R}_i,
\bar{\ideal L}_i]
\]
then be the representations by an ideal and its complement. Since $\bar{\ideal R}_i$ is assigned to the same group as $\ideal R_i$, by Theorem XI $\ideal L_i$ is also \emph{relatively prime} to $\bar{\ideal R}_i$, and $\bar{\ideal L}_i$ to $\ideal R_i$. So from
\[
 \ideal R_i\cdot\ideal L_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\cdot\bar{\ideal L}_i\equiv0(\ideal R_i)
\]
we get
\[
 \ideal R_i\equiv0(\bar{\ideal R}_i),
 \qquad
 \bar{\ideal R}_i\equiv0(\ideal R_i),
 \qquad
 \ideal R_i=\bar{\ideal R}_i.
\]
This proves:

\textbf{Theorem XII.} \emph{Every ideal can be represented uniquely as the least common multiple of finitely many mutually relatively prime and relatively prime irreducible ideals.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-7}\S~7.\\[0.25em]
\textbf{Uniqueness of the isolated ideals.}
\end{center}\nopagebreak[4]

\textbf{Definition VI.} \emph{If the shortest representation $\ideal M=[\ideal R,\ideal L]$ is reduced with respect to $\ideal L$, then $\ideal R$ is called an isolated ideal if no associated prime ideal of $\ideal R$ divides an associated prime ideal of $\ideal L$, in other words, if $\ideal L$ is relatively prime to $\ideal R$.}

Thus the representation $\ideal M=[\ideal R,\ideal L]$ meets the conditions on the representation $\ideal M=[\ideal R_i,\ideal L_i]$ in Lemma V, and Lemma V proves:

\textbf{Lemma VI.} \emph{If $\ideal R$ is an isolated ideal in the shortest representation $\ideal M=[\ideal R,\ideal L]$, which is reduced with respect to $\ideal L$, then the representation is also reduced with respect to $\ideal R$.}

Since we are therefore dealing with a reduced representation when an ideal is isolated, the associated prime ideals that occur when $\ideal R$ and $\ideal L$ are decomposed into \emph{irreducible} ideals together make up the uniquely determined associated prime ideals that occur in the corresponding decomposition of $\ideal M$. Thus no prime ideal belonging to the decomposition of $\ideal R$ into irreducible ideals divides any of the remaining prime ideals belonging to the corresponding decomposition of $\ideal M$. Conversely, if this condition is satisfied and $\ideal R$ occurs in at least one representation $\ideal M=[\ideal R,\ideal L]$ reduced with respect to $\ideal R$, and hence also in a reduced representation $\ideal M=[\ideal R,\ideal L^*]$, then $\ideal R$ is isolated by Definition VI. This gives the following definition, which is independent of the particular complement $\ideal L$:

\textbf{Definition VIa.} \emph{$\ideal R$ is called an isolated ideal if the prime ideals of $\ideal R$ belonging to the decomposition into irreducible ideals do not divide any of the remaining prime ideals belonging to the corresponding decomposition of $\ideal M$, and if $\ideal R$ occurs in at least one representation $\ideal M=[\ideal R,\ideal L]$ reduced with respect to $\ideal R$.}\footnote{If we were to use ordinary associated prime ideals (end of \S~5), we would have to add the special condition that those of $\ideal L$ are all distinct from those of $\ideal R$. Thus under Definition VIa the representation need no longer be assumed reduced with respect to the complement.}

Now let
\[
 \ideal M=[\ideal R,
\ideal L]=[\bar{\ideal R},
\bar{\ideal L}]
\]
be two representations of $\ideal M$ by isolated ideals $\ideal R$ and $\bar{\ideal R}$ and complements $\ideal L$ \NFolio{19}{50}and $\bar{\ideal L}$, such that the associated prime ideals of $\ideal R$ and $\bar{\ideal R}$ agree. If we replace $\ideal L$ and $\bar{\ideal L}$ by divisors $\ideal L^*$ and $\bar{\ideal L}^{*}$ that make the representations reduced, then the associated prime ideals of $\ideal L^*$ and $\bar{\ideal L}^{*}$ agree as well; so by Theorem XI $\ideal L^*$ is relatively prime to $\bar{\ideal R}$, and $\bar{\ideal L}^{*}$ to $\ideal R$. Thus from
\[
 \ideal R\cdot\ideal L^*\equiv0(\bar{\ideal R}),
 \qquad
 \bar{\ideal R}\bar{\ideal L}^{*}\equiv0(\ideal R)
\]
we get
\[
 \ideal R\equiv0(\bar{\ideal R}),
 \qquad
 \bar{\ideal R}\equiv0(\ideal R),
 \qquad
 \ideal R=\bar{\ideal R}.
\]
Isolated ideals are therefore \emph{uniquely} determined by the associated prime ideals. In particular, this sharpens Theorems VII and IX on decomposition into irreducible or greatest primary ideals; by the Addendum to Theorem IX, only a shortest representation need be assumed. To sum up:

\textbf{Theorem XIII.} \emph{In every shortest representation of an ideal as the least common multiple of irreducible or greatest primary ideals, the isolated irreducible or greatest primary ideals are uniquely determined; the nonuniqueness concerns only the non-isolated irreducible or greatest primary ideals.}\footnote{Macaulay already stated this theorem, without proof, for polynomial ideals in the case of decomposition into greatest primary ideals; his definition of isolated and non-isolated (imbedded) primary ideals can be seen as an irrational version of the one given below.} \emph{In general, the isolated ideals are uniquely determined by the associated prime ideals.}

If in such a shortest representation by irreducible or greatest primary ideals the ideals $\ideal B_i$ or $\ideal Q_j$ are non-isolated, then by definition the complements $\ideal A_i$ and $\ideal L_j$ are divisible by $\ideal P_i$ and $\ideal P_j$, respectively. So we have
\[
 \ideal A_i^{\varrho_i}\equiv0(\ideal B_i)
 \qquad \text{respectively} \qquad
 \ideal L_j^{\sigma_j}\equiv0(\ideal Q_j).
\]
Conversely, these relations imply that $\ideal P_i$ or $\ideal P_j$ divides at least one associated prime ideal of the complement, and thus, by the Addendum to Theorem IX, also an associated prime ideal of the divisor $\ideal L_j^*$ of $\ideal L_j$ that gives a representation reduced with respect to $\ideal L_j^*$; the $\ideal B_i$ or $\ideal Q_j$ are therefore non-isolated. \NFolio{19}{51}In particular, irreducible ideals $\ideal B_i$ whose associated prime ideal occurs more than once in the decomposition of $\ideal M$ are always non-isolated. \emph{Thus non-isolated primary ideals can also be characterized by the fact that a power of each complement is divisible by them; isolated primary ideals by the fact that this cannot happen.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-8}\S~8.\\[0.25em]
\textbf{Unique representation of an ideal as a product of coprime-irreducible ideals.}
\end{center}\nopagebreak[4]

If the ring $\Sigma$ we start from has an identity element, that is, an element $\varepsilon$ such that $\varepsilon\cdot a=a$ for every element of $\Sigma$\footnote{As we know, $\Sigma$ cannot have more than one identity element, since multiplication is commutative: for any two identity elements, $\varepsilon_1$ and $\varepsilon_2$, we have $\varepsilon_1\varepsilon_2=\varepsilon_2=\varepsilon_1$.}, then coprime ideals can be defined as follows:

\textbf{Definition VIII.} \emph{Two ideals $\ideal R$ and $\ideal S$ are called coprime if their greatest common divisor is the \protect\Example{16}unit ideal $\ideal O=(\varepsilon)$ consisting of all the elements of $\Sigma$. An ideal is called coprime-irreducible if it cannot be represented as the least common multiple of pairwise coprime ideals.}

Note that two coprime ideals are always mutually relatively prime. Indeed, by definition there are two elements $r\equiv0(\ideal R)$, $s\equiv0(\ideal S)$ such that $\varepsilon=r+s$. But from $\ideal T\cdot\ideal R\equiv0(\ideal S)$ it follows that $\ideal T\cdot r\equiv0(\ideal S)$, so $\ideal T\cdot\varepsilon=\ideal T\equiv0(\ideal S)$; and likewise $\bar{\ideal T}\cdot\ideal S\equiv0(\ideal R)$ gives $\bar{\ideal T}\equiv0(\ideal R)$\footnote{The converse, however, does not hold; for example, the ideals $\ideal R=(x)$ and $\ideal S=(y)$ are mutually relatively prime but not coprime.}. So by Lemma V every representation by pairwise coprime ideals is also \emph{reduced}.

The proof of uniqueness rests on the counterpart of Theorem X:

\textbf{Theorem XIV.} \emph{If $\ideal R$ is coprime to each of the ideals $\ideal S_1 \ldots\ideal S_\lambda$, then $\ideal R$ is also coprime to $\ideal S=[\ideal S_1\ldots\ideal S_\lambda]$. Conversely, if $\ideal R$ and $\ideal S$ are coprime, then $\ideal R$ is coprime to every $\ideal S_j$ as well. If $\ideal R=[\ideal R_1\ldots\ideal R_\mu]$ and every $\ideal R_i$ is coprime to every $\ideal S_j$, then $\ideal R$ and $\ideal S$ are coprime; here too the converse holds.}

For if $\ideal R$ is coprime to every $\ideal S_j$, there are elements $s_j$ such that
\[
 s_j\equiv0(\ideal S_j),
 \qquad
 s_j\equiv\varepsilon(\ideal R).
\]
Consequently:
\[
 s_1s_2\cdots s_\lambda\equiv0(\ideal S),
 \qquad
 s_1s_2\cdots s_\lambda\equiv\varepsilon(\ideal R),
 \qquad
 (\ideal R,
\ideal S)=(\varepsilon).
\]
But since $(\ideal R,\ideal S)$ \NFolio{19}{52}is divisible by every $(\ideal R,\ideal S_j)$, the converse holds as well. Applying the argument several times gives the second part of the assertion. For if $\ideal R_i$ for a fixed $i$ is coprime to $\ideal S_1, \ldots,\ideal S_\lambda$, then $\ideal R_i$ is coprime to $\ideal S$. If this holds for every $i$, then since coprimality is mutual, $\ideal S$ is coprime to $\ideal R$. Conversely, if $\ideal R$ and $\ideal S$ are coprime, then so are $\ideal S$ and $\ideal R_i$, and consequently so are $\ideal R_i$ and $\ideal S_j$.

As in the proof for relatively prime ideals, proving the existence and uniqueness\footnote{Once again, existence of the decomposition can be proved directly along the lines of \S~2; the proof of uniqueness can also be given directly (cf. what was said in the introduction about Schmeidler and Noether-Schmeidler). The proof given here also gives insight into the structure of the coprime-irreducible ideals.} of the decomposition into coprime-irreducible ideals comes down to a \emph{unique} grouping. But since the relatively prime irreducible ideals $\ideal R_1, \ldots,\ideal R_\sigma$ of $\ideal M$ are \emph{uniquely} defined by Theorem XII, we need not go back to the associated prime ideals here.

We group the uniquely defined relatively prime irreducible ideals $\ideal R_1, \ldots,\ideal R_\sigma$ of $\ideal M$ so that \emph{each ideal in one group is coprime to every ideal in a different group, but no group can be split into two subgroups in such a way that every ideal of one subgroup is coprime to every ideal of the other}. We get such a grouping as follows: by definition each group $G$ must contain, along with each ideal $\ideal R$, all the ideals not coprime to $\ideal R$. Say these are the $\ideal R_{i_1}$; let the $\ideal R_{i_1i_2}$ be the ideals not coprime to these; in general let $\ideal R_{i_1\ldots i_\lambda}$ be an ideal not coprime to $\ideal R_{i_1\ldots i_{\lambda-1}}$. Since there are only finitely many ideals altogether, the procedure must break off after finitely many steps, that is, it can produce no ideals different from all those that came before; the collection thus obtained forms a group $G$ with the desired properties. For by construction all ideals not in $G$ are coprime to every ideal in $G$. Now suppose there is a division into two subgroups $G^{(1)}$ and $G^{(2)}$, and say $\ideal R_{i_1\ldots i_\lambda}$ is an element of $G^{(1)}$. Since coprimality is mutual, $G^{(1)}$ must then also contain $\ideal R_{i_1\ldots i_{\lambda-1}}, \ldots,\ideal R_{i_1}$, and so $\ideal R$ as well, and consequently the whole group $G$. This proves irreducibility. Proceeding in the same way with the ideals\Sic{153} not contained in $G$, we thus get a grouping $G_1, \ldots G_\tau$ of all the $\ideal R$.

This \NFolio{19}{53}grouping is \emph{unique}: for let $G'_1, \ldots G'_{\tau'}$ be a second grouping, and let $\ideal R_{i_1\ldots i_\lambda}$ be an element of $G'_i$. Then $G'_i$ also contains $\ideal R$ and consequently $G_1$; and by the irreducibility condition it cannot contain any elements other than those of $G_1$. So $G'_i$ is equal to $G_1$.

Now let $\ideal T_i$ be the least common multiple of the ideals $\ideal R$ gathered into a group $G_i$. We will show that
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
\]
is \emph{a representation of $\ideal M$ by coprime-irreducible ideals}. First, decomposing the $\ideal T$ into the $\ideal R$ shows that $[\ideal T_1\cdots\ideal T_\tau]$ really does represent $\ideal M$. By Theorem XIV, moreover, the $\ideal T$ are pairwise coprime, and each $\ideal T$ is coprime-irreducible. This proves that such a representation \emph{exists}.

For uniqueness, let $\ideal M=[\bar{\ideal T}_1\cdots\bar{\ideal T}_{\bar\tau}]$ be a second such representation. If we decompose the $\bar{\ideal T}$ into their relatively prime irreducible ideals $\ideal R$, the $\ideal R$ that occur for different $\bar{\ideal T}$ are coprime to one another by Theorem XIV, and hence mutually relatively prime; so they agree with the uniquely defined relatively prime irreducible ideals $\ideal R$ of $\ideal M$. Furthermore, by Theorem XIV the $\bar{\ideal T}_i$ give a grouping $G'_i$ of the $\ideal R$ with the stated properties. But this grouping is \emph{unique}, and each $\bar{\ideal T}_i$ is \emph{uniquely} determined by the group $G'_i=G_i$, so $\bar{\ideal T}_i=\ideal T_i$, which \emph{proves uniqueness}.

For pairwise coprime ideals, moreover, the \emph{least common multiple equals the product}. For by Theorem XIV, if $\ideal M=[\ideal T_1\cdots\ideal T_\tau]$, then the complement $\ideal L_i$ is also coprime to $\ideal T_i$; so there are elements
\[
 t_i\equiv0(\ideal T_i),
 \qquad
 l_i\equiv0(\ideal L_i),
 \qquad
 \varepsilon=t_i+l_i.
\]
Thus if $f\equiv0(\ideal T_i)$ and $f\equiv0(\ideal L_i)$, we have:
\[
 f=f\varepsilon=ft_i+fl_i,
 \qquad
 f\equiv0(\ideal L_i\ideal T_i).
\]
Since, conversely, $\ideal L_i\cdot\ideal T_i$ is divisible by $[\ideal L_i,\ideal T_i]$, we get $[\ideal L_i,\ideal T_i]=\ideal L_i\cdot\ideal T_i$; and continuing the procedure with $\ideal L_i$ finally gives:
\[
 \ideal M=[\ideal T_1\cdots\ideal T_\tau]
       =\ideal T_1\cdot\ideal T_2\cdots\ideal T_\tau.
\]
This proves:

\textbf{Theorem XV.} \emph{Every ideal can be represented uniquely as a product of finitely many pairwise coprime and coprime-irreducible ideals.}

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-9}\S~9.\\[0.25em]
\textbf{Extension of the investigation to modules. Equality of the number of components in decompositions into irreducible modules.}
\end{center}\nopagebreak[4]

We now show \NFolio{19}{54}that the content of the first three sections, which is about \emph{irreducible} ideals, not primary and prime ideals, still holds under weaker hypotheses. For these sections do not use the commutative law of multiplication and have to do only with the fact that ideals are modules; so they still hold for modules over noncommutative domains, which we will now define. To define modules we start from a \emph{double domain $(\Sigma,T)$} with the following properties:

\emph{$\Sigma$ is an abstractly defined noncommutative ring}, that is, $\Sigma$ is a system of elements $a,b,c,\ldots$ for which two operations are defined, ring addition $(\#)$ and ring multiplication $(\times)$, satisfying the laws laid down in \S~1 except for law 4, the commutative law of ring multiplication.

$T$ is a system of elements $\alpha,\beta,\gamma,\ldots$ for which, in conjunction with $\Sigma$, two operations are also defined: \emph{addition}, which assigns to each pair of elements $\alpha,\beta$ a unique third element $\alpha+\beta$; and \emph{multiplication of an element $\alpha$ of $T$ by an element $c$ of $\Sigma$}, which uniquely determines an element $c\cdot\alpha$ of $T$.\footnote{So we are dealing here with a ``right-sided'' multiplication, a ``right-sided'' domain $T$, and consequently ``right-sided'' modules and ideals. If instead we based the definition for $T$ on a left-sided multiplication $\alpha\cdot c$, we would get a corresponding theory of left-sided modules and ideals; $M$ contains, along with $\alpha$, the element $\alpha\cdot c$. The associative law would then have the form $(\gamma\cdot b)\cdot a=\gamma\cdot(b\times a)$.}

These operations satisfy the following laws: \begin{enumerate} \item The associative law of addition: $(\alpha+\beta)+\gamma=\alpha+(\beta+\gamma)$. \item The commutative law of addition: $\alpha+\beta=\beta+\alpha$. \item The law of unrestricted and unique subtraction: in $T$ there is one and only one element $\xi$ satisfying the equation $\alpha+\xi=\beta$ (we write $\xi=\beta-\alpha$). \item The associative law of multiplication: $a\cdot(b\cdot\gamma)=(a\times b)\cdot\gamma$. \item The distributive law:
\[
 (a\# b)\cdot\gamma=a\cdot\gamma+b\cdot\gamma;\qquad c\cdot(\alpha+\beta)=c\cdot\alpha+c\cdot\beta.
\]
\end{enumerate} As we know, these conditions imply that there is a zero element and that the distributive law also holds when multiplication is combined with subtraction:
\[
 (a\mathbin{\dot{-}}b)\cdot\gamma=a\cdot\gamma-b\cdot\gamma;\qquad c\cdot(\alpha\mathbin{\underset{\cdot}{-}}\beta)=c\cdot\alpha-c\cdot\beta,
\]
where $(\dot{-})$ denotes subtraction in $\Sigma$. If $\Sigma$ has an identity element $\varepsilon$, then $\varepsilon\cdot\alpha=\alpha$ is to hold for every element $\alpha$ of $T$.

By a module $M$ in $(\Sigma,T)$ \NFolio{19}{55}we mean a system of elements of $T$ that satisfies the following two conditions: \begin{enumerate} \item \emph{$M$ contains, along with $\alpha$, the element $c\cdot\alpha$, where $c$ is an arbitrary element of $\Sigma$.} \item \emph{$M$ contains, along with $\alpha$ and $\beta$, the difference $\alpha-\beta$}; so along with $\alpha$ it also contains $n\alpha$ for every integer $n$.\footnote{Once again, the integers are to be taken as abbreviations, not as elements of the ring.} \end{enumerate} By this definition \emph{$T$ itself forms a module in $(\Sigma,T)$}. If, in particular, the domain $T$ and its operations coincide with the domain $\Sigma$ and its operations, the module $M$ becomes a (right-sided) ideal $\ideal M$ in $\Sigma$. If we assume in addition that $\Sigma$ is commutative, we get the ordinary notion of an ideal, which thus appears as a special case of the notion of a module.\footnote{The simplest example of a module is the module of linear forms with integer coefficients; here $\Sigma$ consists of all rational integers, and $T$ of all linear forms with integer coefficients. A slightly more general module comes from taking algebraic integers instead of rational integers in $\Sigma$ and $T$, or, for example, taking all even integers. If in place of each linear form we take the whole collection of its coefficients as a single element, then the operations in $\Sigma$ and $T$ really are different. Ideals in noncommutative polynomial rings are the subject of the joint paper by Noether and Schmeidler. For ideals in other particular noncommutative domains, see Hurwitz's Vorlesungen über die Zahlentheorie der Quaternionen (Berlin, Springer 1919) and the papers by Du Pasquier cited there.}

All the definitions of \S~1 still hold for modules. Thus $\alpha\eqzero{M}$ or $N\eqzero{M}$ means that $\alpha$ or every element of $N$ is an element of $M$; in other words, that $\alpha$ or $N$ is divisible by $M$. $M$ is a proper divisor of $N$ if $M$ contains elements not in $N$; from $N\eqzero{M}$ and $M\eqzero{N}$ it follows that $M=N$. The definitions of greatest common divisor and least common multiple also carry over word for word. If, in particular, the module $M$ contains finitely many elements $\alpha_1\ldots\alpha_\varrho$ such that $M=(\alpha_1\ldots\alpha_\varrho)$, that is,
\[
 \alpha=c_1\alpha_1+\cdots+c_\varrho\alpha_\varrho+n_1\alpha_1+\cdots+n_\varrho\alpha_\varrho
\]
for every $\alpha\eqzero{M}$, where the $c_i$ are quantities in $\Sigma$ and the $n_i$ are integers, then $M$ is called a \emph{finitely generated module} and $\alpha_1\ldots\alpha_\varrho$ a \emph{module basis}.

In what follows, as in \S~1, we take as our basis only \emph{domains $(\Sigma,T)$ that satisfy the finiteness condition: Every module in $(\Sigma,T)$ is finitely generated and thus has a module basis.}

Then Theorem I, the theorem of the finite chain, also holds for modules in this domain $(\Sigma,T)$, as the proof there shows, so all the hypotheses of \S\S~2 and 3 are satisfied. Definition I and Lemma I on shortest and reduced representations carry over directly; so does Theorem II, that every module can be represented as the least common multiple of finitely \NFolio{19}{56}many irreducible modules, with Lemma II showing that every such shortest representation is also reduced. Theorem III, which expresses the reducibility of a module in terms of properties of its complement, still holds too; and from it we get Lemma III and finally Theorem IV, which asserts \emph{the equality of the numbers of components in two different shortest representations of a module as the least common multiple of irreducible modules}. Theorem IV also gives Lemma IV, the converse of Lemma I on reduced representation.

\emph{Addendum.} The same argument shows that all these theorems and definitions still hold if, for two-sided domains $T$, that is, domains that are both right- and left-sided, we mean throughout by a module a \emph{two-sided module}, that is, one that contains, along with $\alpha$, both $c\cdot\alpha$ and $\alpha\cdot c$, and along with $\alpha$ and $\beta$, the difference $\alpha-\beta$.

Whereas all these theorems rest only on the notions of \emph{divisibility} and \emph{least common multiple}, the further uniqueness theorems depend essentially on the \emph{notion of product} and so do not carry over directly. Thus the definitions of primary and prime ideals cannot be carried over to modules, since the product of two quantities from $T$ is not defined. A formal extension to noncommutative rings is possible, but it loses its meaning, since here the existence of the associated prime ideal cannot be proved\footnote{For here it does not follow from $p_1^{\lambda_1}\eqzero{\ideal Q}$ and $p_2^{\lambda_2}\eqzero{\ideal Q}$ that $(p_1-p_2)^{\lambda_1+\lambda_2}\eqzero{\ideal Q}$, nor from $(a\cdot b)^\lambda\eqzero{\ideal Q}$ that $a^\lambda\cdot b^\lambda\eqzero{\ideal Q}$. So we cannot show that $\ideal P$ is an ideal, nor does it have the property of prime ideals. --- For two-sided ideals, $\ideal P$ can be shown to be an ideal, but not a prime ideal.} and the proof that an \protect\Example{54}irreducible ideal is primary also fails. Yet these two facts are the basis of the uniqueness theorems that follow. --- On the other hand, if the noncommutative ring has an identity element, coprime and coprime-irreducible ideals can be defined, and the arguments used to prove Theorem II show that every ideal can be represented as the least common multiple of \emph{finitely many} pairwise coprime and coprime-irreducible ideals\footnote{For certain ``completely reducible'' ideals we can give uniqueness theorems here too; cf. the joint paper by Noether and Schmeidler.}.

Finally, here is a sufficient criterion for the finiteness condition to hold in $(\Sigma,T)$: \emph{If $\Sigma$ has an identity element and satisfies the finiteness condition, and if $T$ itself is a finitely generated module in $(\Sigma,T)$, then every module in $(\Sigma,T)$ is finitely generated.}

For \NFolio{19}{57}the existence of an identity element in $\Sigma$ means that if we have
\[
 \ideal M=(f_1,
\ldots f_\varrho);
 \qquad
 f=\bar b_1f_1+\cdots+\bar b_\varrho f_\varrho+n_1f_1+\cdots+n_\varrho f_\varrho,
\]
where the $\bar b_i$ are elements of $\Sigma$ and the $n_i$ are integers, we also have a representation:
\[
 f=b_1f_1+\cdots+b_\varrho f_\varrho,
\]
where the $b_i$ are elements of $\Sigma$. For since $f_i=\varepsilon f_i$, we have $n_if_i=n_i\varepsilon f_i$, and since $n_i\varepsilon=(\varepsilon+\cdots+\varepsilon)$ belongs to $\Sigma$, $b_i=\bar b_i+n_i\varepsilon$ is an element of $\Sigma$. Now the hypothesis on $T$ says that every element $\alpha$ of $T$ admits a representation:
\[
 \alpha=\bar a_1\tau_1+\cdots+\bar a_k\tau_k+n_1\tau_1+\cdots+n_k\tau_k,
\]
and hence:
\[
 \alpha=a_1\tau_1+\cdots+a_k\tau_k,
\]
where, because $\varepsilon\tau_i=\tau_i$, the second representation follows from the first just as above.

Now as the $\alpha$ range over the elements of a module $M$ in $(\Sigma,T)$, the coefficients $a_k$ of $\tau_k$ range over an ideal $\ideal M_k$ in $\Sigma$; so by what we have just seen, for every $a_k\eqzero{\ideal M_k}$ we have
\[
 a_k=b_1a_k^{(1)}+\cdots+b_\varrho a_k^{(\varrho)}.
\]
If $\alpha^{(i)}$ denotes an element of $M$ for which the coefficient of $\tau_k$ is $a_k^{(i)}$, then $\alpha-b_1\alpha^{(1)}\ldots-b_\varrho\alpha^{(\varrho)}$ is an element of $M$ that depends only on $\tau_1, \ldots,\tau_{k-1}$. We can repeat the procedure on the collection of all these elements that no longer involve $\tau_k$, which form a module $M'$, so after finitely many repetitions \emph{the assertion is proved}.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-10}\S~10.\\[0.25em]
\textbf{Special case of the polynomial domain.}
\end{center}\nopagebreak[4]

1. Let the ring $\Sigma$ we start from consist of all polynomials in $x_1 \ldots x_n$ with arbitrary complex coefficients; by Hilbert's theorem on the module basis (Ann. 36), it satisfies the finiteness condition. Here we are concerned with \emph{how our theorems relate to the known theorems of elimination and module theory}.

The connection is given by the following special case of a well-known theorem of Hilbert\footnote{Über die vollen Invariantensysteme. Math. Ann. 42 (1893), \S~3, p. 313.}:

If $f$ vanishes at every (finite) system of values of $x_1 \ldots x_n$ that is a zero of all the polynomials of a prime ideal $\ideal P$ (a zero of $\ideal P$), then $f$ is divisible by $\ideal P$. In other words, a prime ideal $\ideal P$ consists of \emph{all} the polynomials that vanish at its zeros\footnote{As Lasker [Math. Ann. 60 (1905), p. 607] showed, this special case can also be proved directly for homogeneous forms, and then conversely Hilbert's theorem follows again from it (in both the homogeneous and the inhomogeneous case). We can state it as follows: If an ideal $\ideal R$ vanishes at every zero of $\ideal M$, then a power of $\ideal R$ is divisible by $\ideal M$. But this theorem, like the special case, holds only if the set of values allowed for the $x$ is \emph{algebraically closed}, so it cannot follow from our theorems alone but must use the existence of roots; for instance, in showing that an ideal whose only zero is $x_1=0, \ldots,x_n=0$ contains all power products of the $x$ from a certain degree on. Using our theorems, we can make the rest of the proof a little simpler than Lasker's. For Lasker has to use Hilbert's theorem even to prove that an ideal decomposes into greatest primary ideals.}.

Thus if a product $f\cdot g$ vanishes at all the zeros of $\ideal P$, at least one factor vanishes there; the zeros form an \emph{irreducible algebraic set}. Conversely, if we start from this definition of an irreducible \NFolio{19}{58}set, we find that all the polynomials vanishing on an irreducible set together form a prime ideal; prime ideals and irreducible sets thus correspond one-to-one. Also, since $\ideal Q\eqzero{\ideal P}$ and $\ideal P^\varrho\eqzero{\ideal Q}$, the zeros of a primary ideal agree with those of its associated prime ideal\footnote{Macaulay (cf. the introduction) takes this property of a primary ideal, that it has an irreducible set, as his definition, whereas Lasker includes only the notion of the dimension of a set in the definition and otherwise defines it abstractly. Primary ideals that vanish only at $x_1=0, \ldots,x_n=0$ occupy a special place in Lasker's treatment.}. Representing an ideal as the least common multiple of greatest primary ideals thus decomposes all the zeros of the ideal into irreducible sets; and as Lasker showed, the converse also holds. \emph{So the proof that the associated prime ideals are unique corresponds here to the fundamental theorem of elimination theory on the unique decomposition of an algebraic set into irreducible sets}; for special polynomial domains in which polynomials have no unique product representation by irreducible polynomials of the domain, and hence there is no elimination theory, it can be taken as an equivalent of this theorem of elimination theory.

The irreducible sets corresponding to the isolated primary ideals are exactly those that occur in the ``minimal resolvent''\footnote{Cf., for example, J. König, Einleitung in die allgemeine Theorie der algebraischen Größen (Leipzig, Teubner, 1903), p. 235.}; for the zeros of every non-isolated greatest primary ideal are also zeros of at least one isolated ideal, namely one whose associated prime ideal is divisible by that of the non-isolated ideal. The uniqueness of the isolated primary ideals thus gives, in the exponents, new invariant multiplicity numbers. The uniqueness theorems for decomposing primary ideals into irreducible ideals, too, can be seen as supplementing elimination theory on the side of multiplicity.

With \NFolio{19}{59}these remarks in mind, we can interpret the various decompositions by how they relate to the algebraic sets. The pairwise coprime ideals correspond to sets that have no common zero; for mutually relatively prime ideals, no irreducible set of one ideal consists entirely of common zeros; the greatest primary ideals vanish only on irreducible sets that are all distinct from one another; in the decomposition into irreducible ideals the same irreducible sets may occur more than once.

Note also that the domain of all homogeneous forms can take the place of the general polynomial domain, for it is easy to see that even with the operations that apply there---addition is defined only for forms of the same degree---the general theorems still hold\footnote{The following example shows, however, that when the decomposition is not unique, inhomogeneous decompositions can exist here alongside homogeneous ones: $ (x^3,xy,y^3)=[(x^3,y);(y^3,x)]=[(xy,x^3,y^3,x+y^2);(xy,x^3,y^3,y+x^2)]$.}.

In light of what we have just said, one of the simplest examples of the four different decompositions---the formulas for it follow below---is a line and two intersecting lines skew to it, one of which contains a point of higher multiplicity other than the point of intersection. The decomposition into coprime-irreducible ideals corresponds to separating the line from the set skew to it; in the decomposition into relatively prime irreducible ideals this set splits into the two lines; the decomposition into greatest primary ideals corresponds to detaching the point of higher multiplicity, while the decomposition into irreducible ideals breaks up that point.

If we take this point as the origin and the line through it as the $y$-axis, with the line that meets that line parallel to the $x$-axis and the line skew to it parallel to the $z$-axis, such a configuration is represented, for example, by the following \emph{irreducible ideals}\footnote{Of these, the first three are irreducible as prime ideals; $\ideal B_4$ because it has only the divisors $(x^2,y,z)$ and $(x,y,z)$; $\ideal B_5$ because \emph{every} divisor contains the polynomial $xy$.}:
\par\medskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_1=(x-1,y);\qquad
 \ideal B_2=(y-1,z);\qquad
 \ideal B_3=(x,z);\qquad
 \ideal B_4=(x^3,y,z);
\)}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal B_5=(x^2,y^2,z).
\)}\par\medskip
The \emph{associated prime ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal P_1=\ideal B_1;\qquad
 \ideal P_2=\ideal B_2;\qquad
 \ideal P_3=\ideal B_3;\qquad
 \ideal P_4=\ideal P_5=(x,y,z).
\)}\par\medskip
The \emph{greatest primary ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal Q_1=\ideal B_1;\qquad
 \ideal Q_2=\ideal B_2;\qquad
 \ideal Q_3=\ideal B_3;\qquad
 \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^3,y^2,x^2y,z).
\)}\par\medskip
The \emph{relatively prime irreducible ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal R_1=\ideal Q_1;\qquad
 \ideal R_2=\ideal Q_2;\qquad
 \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^3,x^2y,xy^2,z).
\)}\par\medskip
The \emph{coprime-irreducible ideals} are:
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal S_1=\ideal R_1;\qquad
 \ideal S_2=[\ideal R_2,\ideal R_3]=((y-1)x^3,(y-1)x^2y,(y-1)xy^2,z).
\)}\par\medskip
This gives the \emph{total ideal}:
\par\smallskip
\noindent\(\displaystyle \ideal M=[\ideal S_1,\ideal S_2]=\ideal S_1\cdot\ideal S_2\)\par
\noindent\(\displaystyle
 =((x-1)(y-1)x^3,(y-1)x^2y,(y-1)xy^2,(x-1)z,y(y-1)x^3,yz),
\)\par\smallskip
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}c@{}}
where & \(\displaystyle 1=-(y-1)x^3+(y-1)(x^3-1)+y,\)
\end{tabular*}\par
\noindent\makebox[\linewidth][c]{\(\displaystyle
 (y-1)(x^3-1)+y\eqzero{\ideal S_1};\qquad -(y-1)x^3\eqzero{\ideal S_2}.
\)}\par
Here the ideals $\ideal B_1$, $\ideal B_2$, and $\ideal B_3$ \NFolio{19}{60}are isolated, so they are uniquely determined in the decompositions into irreducible and into greatest primary ideals too. The ideals $\ideal B_4$ and $\ideal B_5$, and likewise $\ideal Q_4$, are non-isolated; they are not uniquely determined and can be replaced, for example, by
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \ideal D_4=(x^3,y+\lambda x^2,z);\qquad
 \ideal D_5=(x^2+\mu xy,y^2,z).
\)}\par
Similarly, $\ideal Q_4$ can be replaced by
\par\smallskip
\noindent\makebox[\linewidth][c]{\(\displaystyle
 \overline{\ideal Q}_4=(x^3,x^2y,y^2+\lambda xy,z).
\)}\par

2. Just like the general polynomial domain (and the one with integer coefficients), every \emph{finitely generated integral domain of polynomials} satisfies the finiteness condition, as Hilbert's theorem on the module basis shows\footnote{Conversely, if a polynomial domain satisfies the finiteness condition and every polynomial admits at least one representation in which the multipliers are of lower degree in $x$, then the domain is a finitely generated integral domain.}; the coefficients may be taken in any field. We give one more example, in the \emph{domain of all even polynomials}, the simplest domain in which, because $x^2\cdot y^2=(xy)^2$, polynomials do not have a unique product representation by irreducible polynomials of the domain. We have the same configuration as in the preceding example, now given by the \emph{irreducible ideals}: \par\medskip \noindent\makebox[\linewidth][c]{\(\displaystyle \ideal B_1=(x^2-1,xy,y^2,yz);\qquad \ideal B_2=(y^2-1,xz,yz,z^2); \)}\par \noindent\makebox[\linewidth][c]{\(\displaystyle \ideal B_3=(x^2,xy,xz,yz,z^2);\qquad \ideal B_4=(x^4,xy,y^2,xz,yz,z^2); \)}\par \noindent\makebox[\linewidth][c]{\(\displaystyle \ideal B_5=(x^2,y^2,xz,yz,z^2). \)}\par\medskip The \emph{associated prime ideals} are: \par\smallskip \noindent\makebox[\linewidth][c]{\(\displaystyle \ideal P_1=\ideal B_1;\qquad \ideal P_2=\ideal B_2;\qquad \ideal P_3=\ideal B_3;\qquad \ideal P_4=\ideal P_5=(x^2,xy,y^2,xz,yz,z^2). \)}\par\medskip That $\ideal P_1$ is a prime ideal follows because every polynomial of the domain can be written in the form: \par\smallskip \noindent\makebox[\linewidth][c]{\(\displaystyle f\equiv\varphi(z^2)+xz\,\psi(z^2)\; (\ideal P_1). \)}\par\smallskip So let \par\smallskip \noindent\makebox[\linewidth][c]{\(\displaystyle f_1\equiv\varphi_1(z^2)+xz\,\psi_1(z^2);\qquad f_2\equiv\varphi_2(z^2)+xz\,\psi_2(z^2), \)}\par\smallskip \NFolio{19}{61}then $f_1\cdot f_2\eqzero{\ideal P_1}$ implies the equations: \par\smallskip \noindent\makebox[\linewidth][c]{\(\displaystyle \varphi_1\varphi_2+z^2\psi_1\psi_2=0;\qquad \varphi_2\psi_1+\varphi_1\psi_2=0 \)}\par and these imply $f_1\eqzero{\ideal P_1}$ or $f_2\eqzero{\ideal P_1}$. In exactly the same way we see that $\ideal P_2$ is prime; $\ideal P_3$ is prime since every polynomial of the domain is congruent modulo $\ideal P_3$ to a polynomial in $y^2$; $\ideal P_4$ consists of all the polynomials of the domain. As prime ideals, $\ideal B_1$, $\ideal B_2$, and $\ideal B_3$ are therefore also irreducible; but $\ideal B_4$ and $\ideal B_5$ each have just the one proper divisor $\ideal P_4$, so they are necessarily irreducible.

From the irreducible ideals we get the \emph{greatest primary ideals}: \par\medskip \noindent\makebox[\linewidth][c]{\(\displaystyle \ideal Q_1=\ideal B_1;\qquad \ideal Q_2=\ideal B_2;\qquad \ideal Q_3=\ideal B_3;\qquad \ideal Q_4=[\ideal B_4,\ideal B_5]=(x^4,x^3y,y^2,xz,yz,z^2); \)}\par\medskip the \emph{relatively prime irreducible ideals}: \par\smallskip \noindent\makebox[\linewidth][c]{\(\displaystyle \ideal R_1=\ideal Q_1;\qquad \ideal R_2=\ideal Q_2;\qquad \ideal R_3=[\ideal Q_3,\ideal Q_4]=(x^4,x^3y,x^2y^2,xy^3,xz,yz,z^2), \)}\par\medskip the \emph{coprime-irreducible ideals}: \par\smallskip \noindent\makebox[\linewidth][c]{\(\displaystyle \ideal S_1=\ideal R_1;\qquad \ideal S_2=[\ideal R_2,\ideal R_3] \)}\par \noindent\makebox[\linewidth][c]{\(\displaystyle =((y^2-1)x^4,(y^2-1)x^3y,(y^2-1)x^2y^2,(y^2-1)xy^3,xz,yz,z^2). \)}\par\medskip As in the first example, we have: \par\smallskip \noindent\makebox[\linewidth][c]{\(\displaystyle [\ideal B_4,\ideal B_5]=[\ideal D_4,\ideal D_5]\Sic{154}; \)}\par \noindent where \(\displaystyle \ideal D_4=(x^4,xy+\lambda x^2,\ldots);\qquad \ideal D_5=(x^2+\mu xy,\ldots)\qquad \lambda\cdot\mu\ne1; \)\par \noindent \(\displaystyle [\ideal Q_3,\ideal Q_4]=[\ideal Q_3,\overline{\ideal Q}_4];\)\quad where \(\displaystyle \overline{\ideal Q}_4=(x^4,x^3y,y^2+\lambda xy,\ldots).\)\par The remaining irreducible or greatest primary ideals $\ideal B_1$, $\ideal B_2$, $\ideal B_3$ are uniquely determined, since they are isolated ideals.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-11}\S~11.\\[0.25em]
\textbf{Examples from number theory and the theory of differential expressions.}
\end{center}\nopagebreak[4]

1. Let the domain $\Sigma$ we start from consist of all \emph{even rational integers}. We can thus put $\Sigma$ into one-to-one correspondence with the domain of all rational integers by matching each number $2a$ of $\Sigma$ with the number $a$. It follows at once that every ideal in $\Sigma$ is a principal ideal $(2a)$; in the representation $2c=n\cdot2a$ in terms of the basis, for every element $2c$ of the ideal, odd $n$ are only abbreviations for the finite sums.

The \emph{prime ideals} of the domain are given by $\ideal P_0=\ideal O=(2)$ and $\ideal P=(2p)$, where $p$ denotes an odd prime number; thus every prime ideal is divisible by $\ideal P_0$, but not by any other prime ideal. The \emph{primary ideals} are given by
\[
 \ideal Q_{\varrho_0}=(2\cdot2^{\varrho_0})
 \qquad\text{and}\qquad
 \ideal Q_\varrho=(2p^\varrho);
\]
they are also \emph{irreducible ideals}, and from what we said about the prime ideals, any two belonging to different odd primes are mutually relatively prime, but no $\ideal Q$ is relatively prime to any $\ideal Q_{\varrho_0}$\footnote{Indeed, $2b\cdot2p_1^{\varrho_1}\eqzero{2p_2^{\varrho_2}}$ always implies $2b\eqzero{2p_2^{\varrho_2}}$ for odd $p_1\ne p_2$; but from $2b\cdot2p^\varrho\eqzero{2\cdot2^{\varrho_0}}$ we get only $2b\equiv2\cdot2^{\varrho_0-1}\,(2\cdot2^{\varrho_0})$.}, so the $\ideal Q_{\varrho_0}$ are the only non-isolated primary ideals. To the unique decomposition of $a$ into prime powers there corresponds a \emph{unique} representation \NFolio{19}{62}of the ideal $(2a)$ by greatest primary ideals that are also irreducible:
\[
 (2a)=[(2\cdot2^{\varrho_0}),(2p_1^{\varrho_1})\Sic{155},\ldots,(2p_\alpha^{\varrho_\alpha})\Sic{156}].
\]
Thus here, unlike in the examples from the polynomial domain, the \emph{non-isolated} greatest primary ideals are \emph{uniquely} determined as well. For $\varrho_0=0$ this is also a representation by mutually relatively prime ideals, while for $\varrho_0>0$ the ideal is relatively prime irreducible.

So in the domain of all integers the four different decompositions coincide, while here the decompositions into greatest primary ideals and into irreducible ideals coincide on the one hand, and for $\varrho_0>0$ those into coprime-irreducible (every ideal is coprime-irreducible, since the domain has no identity element) and relatively prime irreducible ideals coincide on the other; for $\varrho_0=0$ the coprime-irreducible and relatively prime irreducible decompositions differ. At the same time, here we already have an example of a prime ideal divisible by another without being identical with it; more generally, an example showing that \emph{divisibility does not imply a product representation}. The latter fact---a consequence of the lack of an identity element in the domain---is also why numbers in the domain cannot be represented uniquely as products of irreducible numbers in the domain, although every ideal is principal; the least common multiple thus proves necessary here. Note also that things remain \emph{exactly the same} if, instead of all even numbers, we take all \emph{numbers divisible by a fixed prime or prime power}.

But \emph{irreducible and primary ideals differ} as well if $\Sigma$ consists of \emph{all numbers divisible by a composite number} $g=\mathfrak p_1^{\sigma_1}\ldots\mathfrak p_\nu^{\sigma_\nu}$. Once again every ideal is a principal ideal $(g\cdot a)$, and the \emph{prime ideals} are again given by $\ideal P_0=\ideal O=(g)$ and $\ideal P=(g\cdot p)$, where $p$ denotes a prime different from the primes $\mathfrak p$ that divide $g$. The \emph{irreducible ideals}, on the other hand, are given by $\ideal B_{\lambda_i}=(g\cdot\mathfrak p_i^{\lambda_i})$ and $\ideal B_\varrho=(g\cdot p^\varrho)$; the \emph{primary ideals} by $\ideal Q_\varrho=\ideal B_\varrho$ and by $ \ideal Q_{\lambda_1\ldots\lambda_\nu}=(g\cdot\mathfrak p_1^{\lambda_1}\ldots\mathfrak p_\nu^{\lambda_\nu}) $, which are different from the irreducible ideals, with all the $\ideal B_{\lambda_i}$ and $\ideal Q_{\lambda_1\ldots\lambda_\nu}$ having the same associated prime ideal $\ideal P_0=(g)$. Here too the decomposition into irreducible ideals is unique, and hence so is the decomposition into greatest primary ideals, so once again the non-isolated ideals are uniquely determined as well.

2. The ideal theory of noncommutative polynomial domains treated in the paper by Noether and Schmeidler gives an example of a \emph{noncommutative ring}. It concerns in particular ``completely reducible'' \NFolio{19}{63}ideals, that is, ideals whose components in the decomposition are pairwise coprime and have no proper divisors; the components are therefore a fortiori irreducible. So by \S~9, in addition to the isomorphism proved there, we also get \emph{equality in the number of components} in two different decompositions. Thus for the decomposition of systems of partial or ordinary linear differential expressions, which arises as a special case of the paper, we have a result that seems to have gone unnoticed even in the familiar case of an ordinary linear differential expression.

At the same time, the system $T$ of all residue classes of a fixed ideal $\ideal M$, together with the noncommutative polynomial domain $\Sigma$, gives a double domain $(\Sigma,T)$ in which $T$ has the properties of a module over $\Sigma$. For the difference of two residue classes is again a residue class, and so is the product of a residue class with an arbitrary polynomial, while the product of two residue classes does not exist (loc. cit. \S~3). The systems of residue classes called ``subgroups'' there thus give examples of modules in double domains $(\Sigma,T)$ in which the underlying ring $\Sigma$ is noncommutative.

\par\Needspace{5.8\baselineskip}\begin{center}
\HistoryTarget{19-12}\S~12.\\[0.25em]
\textbf{Example from the theory of elementary divisors.}
\end{center}\nopagebreak[4]

Here we look at the theory of elementary divisors from the point of view that follows from the general development; the theory itself is assumed to be \emph{known}.

Let $\Sigma$ be the domain of all integer matrices with $n^2$ entries, with addition and multiplication defined in the usual way for matrices. Thus $\Sigma$ is a \emph{noncommutative ring}; its ideals are in general one-sided, with the two-sided ideals included only as a special case\footnote{The ideal theory of these domains is the subject of Du Pasquier's papers: Zahlentheorie der Tettarionen, dissertation, Zurich, Vierteljahrsschr. d. Naturf. Ges. Zürich, 51 (1906). Zur Theorie der Tettarionenideale, ibid., 52 (1907). The second paper proves that every ideal is principal.}.

First we show that \emph{every ideal} is \emph{principal}. To do this, for right-sided ideals we assign to each matrix $A=(a_{ik})$ \NFolio{19}{64}a module
\[
 \mathsf{A}=(a_{11}\xi_1+\cdots+a_{1n}\xi_n,
 \ldots,
 a_{n1}\xi_1+\cdots+a_{nn}\xi_n)
\]
of linear forms with integer coefficients. Conversely, this module corresponds to every matrix that gives a basis of $\mathsf{A}$, and thus, besides $A$, to $UA$ as well, where $U$ is unimodular. More generally, the product $PA$ corresponds to a module $\mathsf{B}$ that is a multiple of $\mathsf{A}$. A single linear form of $\mathsf{A}$ is given by a $P$ with only one nonzero row.

Now let $A_1,A_2,\ldots,A_\nu,\ldots$ be all the elements of an ideal $\ideal M$; let $\mathsf{A}_1,\mathsf{A}_2,\ldots,\mathsf{A}_\nu,\ldots$ be the modules assigned to them, $\mathsf{A}$ their greatest common divisor, and $UA$ the most general matrix assigned to this module $\mathsf{A}$. By the definition of the greatest common divisor, each individual linear form in $\mathsf{A}$ then corresponds to a matrix $P_1A_{i_1}+\cdots+P_\sigma A_{i_\sigma}$, where, by what we have just said, the $P$ have only one nonzero row. It follows that the matrix $A$ corresponding to a basis of $\mathsf{A}$ also has such a representation, now with general $P$, and consequently is an element of $\ideal M$. Further, since each module $\mathsf{A}_i$ is divisible by $\mathsf{A}$, each matrix $A_i$ is divisible by $A$; \emph{$A$, and in general $UA$, forms a basis of $\ideal M$.} For left-sided ideals, we instead take the columns of each matrix as a basis of a module; every ideal is then principal, and besides $A$ it also has $AV$ as a basis, where $V$ is an arbitrary unimodular matrix.

To make the connection with the theory of elementary divisors, we now start from \emph{two-sided ideals}, so that in particular an ideal that contains $A$ also contains $PAQ$. By what we have just shown, the most general basis of such an ideal is given by $UAV$, where $U$ and $V$ are unimodular. The basis elements thus exhaust a \emph{class of equivalent matrices}\footnote{The basis elements of one-sided ideals correspond to right or left classes.}, and there is a one-to-one correspondence between ideal and class, and hence also between an ideal and the elementary divisor system $(a_1\mid a_2\mid\cdots\mid a_n)$ of the class, where, as we know, the $a_i$ are nonnegative integers each of which divides the next. Thus the matrix of the class that occurs in the normal form determined by the elementary divisors can be taken as a particular basis of the ideal; divisibility of the ideals, or classes, implies divisibility of the elementary divisors, and conversely.

But Du Pasquier has shown (loc. cit. \S~11) that for every two-sided ideal the rank is $n$ and all elementary divisors agree. So to consider the case of general elementary divisors, we must start not from ideals but directly from two-sided classes (also to be denoted by capital German letters). A class $\mathfrak A=UAV$ \NFolio{19}{65}is then divisible by another, $\mathfrak B$, if $A=PBQ$.

In general we have: \emph{The least common multiple (greatest common divisor) of two classes is found by taking the least common multiple (greatest common divisor) of the corresponding elementary divisor systems}\footnote{In the paper Zur Theorie der Moduln, Math. Ann. 52 (1899), p. 1, E. Steinitz defines the least common multiple (greatest common divisor) of classes by the least common multiples and greatest common divisors of the elementary systems. The least common multiple of classes appears independently as ``congruence composition'' in H. Brandt, Komposition der binären quadratischen Formen relativ einer Grundform, J. f. M. 150 (1919), p. 1.}. For let $(a_1\mid a_2\mid\cdots\mid a_n)$, $(b_1\mid b_2\mid\cdots\mid b_n)$, and $(c_1\mid c_2\mid\cdots\mid c_n)$, where $c_i=[a_i,b_i]$, be the elementary divisor systems of $\mathfrak A$, $\mathfrak B$, and $\mathfrak C^*$, respectively, and let $\mathfrak C=[\mathfrak A,\mathfrak B]$. Then $\mathfrak C^*$ is divisible by $\mathfrak A$ and $\mathfrak B$, and hence by $\mathfrak C$; conversely, the elementary divisors of $\mathfrak C$ are divisible by those of $\mathfrak C^*$, so $\mathfrak C$ is divisible by $\mathfrak C^*$, and therefore $\mathfrak C=\mathfrak C^*$. The proof for the greatest common divisor goes the same way.

The unique representation of the \protect\Example{17}elementary divisors $a_i$ as least common multiples of prime powers thus corresponds to a representation of $\mathfrak A$ as the least common multiple of classes $\mathfrak Q$ whose elementary divisors are given by powers of \emph{one} prime, in symbols:
\[
 \mathfrak Q\sim(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_\varrho}\mid0\mid\cdots\mid0),
 \qquad r_1\leqq r_2\leqq\cdots\leqq r_\varrho.
\]
If in particular the rank $\varrho$ is $n$, this is a decomposition into coprime and coprime-irreducible classes that is unique despite the noncommutative domain.

The classes $\mathfrak Q$ can be decomposed further into classes corresponding to the elementary divisor system:
\[
\begin{gathered}
 \mathfrak B_1\sim(p^{r_1}\mid\cdots\mid p^{r_1}),\quad
 \mathfrak B_2\sim(1\mid p^{r_2}\mid\cdots\mid p^{r_2});\quad \ldots,\\
 \mathfrak B_\varrho\sim(1\mid\cdots\mid1\mid p^{r_\varrho}\mid\cdots\mid p^{r_\varrho});\quad
 \mathfrak B_{\varrho+1}\sim(1\mid\cdots\mid1\mid0\mid\cdots\mid0),
\end{gathered}
\]
where in $\mathfrak B_\nu$ the number $1$ occurs $(\nu-1)$ times. If, say, $r_1=r_2=\cdots=r_\mu=0$, then $\mathfrak B_1\ldots \mathfrak B_\mu$ are equal to the identity class and must therefore be left out of the decomposition; the same holds for $\mathfrak B_{\varrho+1}$ when $\varrho=n$. If, moreover, $r_\nu=r_{\nu+1}=\cdots=r_{\nu+\lambda}$, say, then $\mathfrak B_{\nu+1},\ldots \mathfrak B_{\nu+\lambda}$ are proper divisors of $\mathfrak B_\nu$ and must likewise be left out. If $\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}$ denote those remaining, which now give a shortest representation, then $\mathfrak Q=[\mathfrak B_{i_1}\ldots \mathfrak B_{i_k}]$ is \emph{the unique decomposition of $\mathfrak Q$ into irreducible classes.} For suppose $\mathfrak B_\nu\sim(1\mid\cdots\mid1\mid p^{r_\nu}\mid\cdots\mid p^{r_\nu})$ can be represented as the least common multiple of $\mathfrak C\sim(1\mid\cdots\mid1\mid p^{s_1}\mid\cdots\mid p^{s_\lambda})$ and $\mathfrak D\sim(1\mid\cdots\mid1\mid p^{t_1}\mid\cdots\mid p^{t_\mu})$: then in the elementary divisor systems of $\mathfrak C$ and $\mathfrak D$ the first $(\nu-1)$ entries must be $1$; in the $\nu$th \NFolio{19}{66}place the exponent $s_1$ or $t_1$, say $s_1$, must equal $r_\nu$. But since $r_\nu=s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu\Sic{159}$, we have $\mathfrak C=\mathfrak B_\nu$, so $\mathfrak B_\nu$ is \emph{irreducible}\footnote{By contrast, the $\mathfrak B$ can still be reduced into one-sided classes; here there is no longer a one-to-one correspondence between elementary divisors and classes, and so there is no unique decomposition into irreducible one-sided classes. This is shown, for instance, by the following example of a decomposition into right-sided classes that H. Brandt gave me (the classes are represented by a basis matrix or by the corresponding module):
\[
\begin{gathered}
 \mathfrak B=[\mathfrak C_1,\mathfrak C_2]=[\mathfrak D_1,\mathfrak D_2];\quad
 \mathfrak B\sim\begin{pmatrix}p&0\\0&p\end{pmatrix};\quad
 \mathfrak C_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};\quad
 \mathfrak C_2\sim\begin{pmatrix}p&0\\0&1\end{pmatrix};\\
 \mathfrak D_1\sim\begin{pmatrix}1&0\\0&p\end{pmatrix};
 \quad
 \mathfrak D_2\sim\begin{pmatrix}p&0\\(p-1)&1\end{pmatrix}.
\end{gathered}
\]
In fact, the modules $(\xi,p\eta)$, $(p\xi,\eta)$, and $(p\xi,(p-1)\xi+\eta)$ each have the module $(\xi,\eta)$ as their only proper divisor, so they are irreducible and are also distinct from one another.}. The same holds for $\mathfrak B_{\varrho+1}$, where $p$ is to be replaced by $0$. But as taking the least common multiple shows, each of these irreducible classes gives a definite exponent and the place where it first occurs in the elementary divisor system of $\mathfrak Q$ or $\mathfrak A$, while $\mathfrak B_{\varrho+1}$ gives the rank. Since these numbers are uniquely determined by the elementary divisor system of $\mathfrak Q$ or $\mathfrak A$, and since elementary divisors and classes correspond one-to-one, the decomposition of $\mathfrak Q$, and likewise that of any class, into irreducible classes is \emph{unique}.

To sum up: \emph{Every two-sided class $\mathfrak A$ of integer matrices with a bounded number of entries can be represented uniquely as the least common multiple of finitely many irreducible two-sided classes. Each irreducible class represents a fixed prime divisor of the elementary divisor system of $\mathfrak A$, an associated exponent, and the place where this exponent first occurs. The irreducible class corresponding to the divisor $0$ gives the rank of $\mathfrak A$.}

\begin{flushleft}
Erlangen, October 1920.
\end{flushleft}
\begin{center}
(Received October 16, 1920.)
\end{center}

\PaperStart{20}{1922}{An algebraic criterion for absolute irreducibility}\NFolio{20}{26}

\setcounter{footnote}{0}
\section*{An algebraic criterion for absolute irreducibility.}
\begin{center}
By\\[0.25em]
Emmy Noether in Göttingen.\\[0.6em]
Math. Ann. 85 (1922), pp.~26--33
\end{center}

A polynomial---with coefficients in an arbitrary, abstractly defined field---is called \emph{\protect\Example{1}absolutely irreducible} if it remains irreducible in the algebraically closed field to which the coefficient domain can be extended\srcfnmark{1)}.\srcfntext{1)}{E. Steinitz showed in his ``Algebraische Theorie der Körper'' (J. f. M. \textbf{137} (1910), p.~167) that every field can be extended, in an essentially unique way, to an algebraically closed field, that is, one in which every polynomial in \emph{one} variable splits into linear factors; this gave the rational equivalent of the fundamental theorem of algebra.}\addtocounter{footnote}{1} I show below that absolute irreducibility, unlike irreducibility over a given field, can be expressed \emph{algebraically}; more precisely, we have the theorem:

\emph{To every polynomial in $n\geqq2$ variables with indeterminate coefficients we can assign a polynomial in these coefficients and further indeterminates, with integer coefficients, called the reducibility form; the necessary and sufficient condition for a particular polynomial of the same degree to be absolutely irreducible is then that the reducibility form does not vanish.} In other words: \emph{For every particular system of values of the coefficients for which the reducibility form vanishes identically in the indeterminates and which does not lower the degree, the particular polynomial is reducible, and conversely.}

If instead of polynomials we consider homogeneous forms in one more variable, the condition on the degree is replaced by the simpler one that the system of coefficients does not vanish identically.

A direct corollary of the theorem is the one first stated by A. Ostrowski\srcfn{2)}{Zur arithmetischen Theorie der algebraischen Größen. Gött. Nachr. 1919, p.~279 (lemma p.~296). --- For fields of ordinary numbers, I know that Ostrowski has also arrived at the main theorem above; he will publish his work on this shortly. In my arrangement of the proof, the main theorem holds for arbitrary, abstractly defined fields because the reducibility form constructed for indeterminates has \emph{numerical coefficients that do not depend on the particular field we start from}.}:

\leavevmode \emph{\NFolio{20}{27}Every absolutely irreducible polynomial with algebraic numbers as coefficients remains irreducible modulo every prime ideal of a finite algebraic field $\frK$ containing the coefficient domain, with the exception of at most finitely many prime ideals of $\frK$. In particular, $\frK$ may also be the field of rational numbers.}

I intend to discuss further applications to the theory of relatively integral functions\srcfn{3)}{D. Hilbert, Mathematische Probleme. Gött. Nachr. 1900, p.~253, Problem 14.} elsewhere.

1. First I show that \emph{every polynomial in $n\geqq2$ variables with indeterminate coefficients is absolutely irreducible}. Set
\srcnumdisplay{(1)}{%
\begin{aligned}
F(x)&=\sum A_{i_1\ldots i_n}x_1^{i_1}\ldots x_n^{i_n} &&(i_1+\ldots+i_n\leqq l),\\
G(x)&=\sum B_{j_1\ldots j_n}x_1^{j_1}\ldots x_n^{j_n} &&(j_1+\ldots+j_n\leqq m),\\
H(x)&=F(x)G(x)=\sum C_{k_1\ldots k_n}(A,B)x_1^{k_1}\ldots x_n^{k_n} &&(k_1+\ldots+k_n\leqq l+m),
\end{aligned}
}
\noindent where the $A$ and $B$ denote indeterminates, and the $C(A,B)$ are bilinear expressions with integer coefficients in the $A$ and $B$. The quotients $D=C(A,B)/C_{0\ldots0}(A,B)$ are therefore rational functions of the quotients $A/A_{0\ldots0}$ and $B/B_{0\ldots0}$; but there are more of these functions than there are arguments, for the respective numbers are $\binom{l+m+n}{n}-1,\ \binom{l+n}{n}-1,\ \binom{m+n}{n}-1,$ and we have
\[
\binom{l+m+n}{n}+1>
\binom{l+n}{n}+\binom{m+n}{n}
\quad\text{for } n\geqq2,\ l>0,\ m>0.
\]
So there is at least \emph{one} algebraic relation among the $D(A,B)$ and hence also among the $C(A,B)$:
\srcnumdisplay{(2)}{%
\varPhi(Z)\ne0\quad[\text{identically in }Z_{k_1\ldots k_n}],\
\varPhi(C(A,B))=0\quad[\text{identically in }A,B],
}
\noindent where $\varPhi$ is a polynomial with integer coefficients.

A polynomial with \emph{indeterminates $Z$} as coefficients,
\srcnumdisplay{(3)}{%
E(x)=\sum Z_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq l+m),
}
\noindent is therefore, for $n\geqq2$, necessarily \emph{absolutely irreducible}\srcfnmark{4)}.\srcfntext{4)}{For in the terminology of part 2, the indeterminates $Z$ are not zeros of $\mathfrak P$.}\addtocounter{footnote}{1}

2. The collection of all these polynomials $\varPhi(Z)$ that vanish identically in $A,B$ under the substitution $Z=C(A,B)$ forms an \emph{ideal of polynomials}\srcfnmark{5)},\srcfntext{5)}{These collections are usually called modules; but the property that characterizes them---along with $\varPhi_1$ and $\varPhi_2$ they contain $\varPhi_1-\varPhi_2$, and along with $\varPhi$ they contain $\varPsi\cdot\varPhi$, where $\varPsi$ denotes an arbitrary polynomial with integer coefficients in $Z$---is in fact the ideal property.}\addtocounter{footnote}{1} more precisely a \emph{prime ideal $\mathfrak P$}; for if a product $\varPhi_1\varPhi_2$ vanishes under the substitution, at least one factor vanishes. Since (2) holds identically in $A,B$, it still holds \NFolio{20}{28}for every particular system of values $\mathsf{A},\mathsf{B}$, where $\mathsf{A},\mathsf{B}$ and hence also $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ denote quantities in any field. \emph{Thus the coefficients $\mathsf{\Gamma}$ of any polynomial reducible in an extension field satisfy the conditions $\varPhi(\mathsf{\Gamma})=0$}: they are zeros of $\mathfrak P$, or equivalently of the finitely many basis polynomials of $\mathfrak P$; we now have to \emph{prove the converse}.

Note here that all the relations among $A,B,C$ are preserved if we introduce a new variable $y$ to turn the polynomials (1) into \emph{homogeneous forms} $F(x,y)$, $G(x,y)$, $H(x,y)$ of degrees $l,m,l+m$. Thus systems of coefficients $\mathsf{\Gamma}$ for which, say, $F(x,y)$\srcfn{6)}{I use \emph{overbars} throughout to denote the polynomials and forms that arise when the indeterminates in $F,G,\ldots,f,g,\ldots$ are replaced by particular systems of values: $\bar F,\bar G,\ldots,\bar f,\bar g,\ldots$.} becomes a power of $y$ are also zeros of $\mathfrak P$; when we pass to inhomogeneous polynomials, they correspond to a drop in the degree of $\bar H(x)$, not to a splitting. We will see that apart from this drop in degree the converse always holds, and in particular that \emph{for homogeneous forms the converse holds without exception}, as soon as not all the $\mathsf{\Gamma}$ vanish; in other words, \emph{every zero of $\mathfrak P$ is given by the parametric representation $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ with quantities $\mathsf{A},\mathsf{B}$ in an extension field}\srcfnmark{7)}.\srcfntext{7)}{That the parametric representation gives the zeros of $\mathfrak P$ ``in general'' follows from the fact that the prime ideal $\mathfrak P$ defines an irreducible algebraic set. But, as is well known, it does not follow from this---something I originally overlooked, and that A. Ostrowski pointed out to me some time ago---that the parametric representation works for every particular system of values. --- The proof given here rests on more elementary notions.}\addtocounter{footnote}{1}

I prove this by constructing finitely many functions $\varPhi(Z)$ directly; specifically, using Kronecker's substitution \begingroup\postdisplaypenalty=10000\relax
\[
x_\lambda=\xi^{d^{\,n-\lambda}}\text{\hyperlink{en-noeth-p20-fn8}{\textsuperscript{8)}}},
\]
\srcfntext{8)}{\hypertarget{en-noeth-p20-fn8}{}Festschrift, p.~11.}\endgroup{} I assign to the polynomials (1) polynomials in \emph{one} variable; I show that gaps occur in their exponents, and by taking the norm of the corresponding coefficients I get the functions $\varPhi(Z)$ and the desired criterion.

\addtocounter{footnote}{1}

3. Set
\srcnumdisplay{(4)}{%
\begin{aligned}
d&=l+m+1; &\qquad i&=i_1d^{n-1}+i_2d^{n-2}+\ldots+i_n;\\
j&=j_1d^{n-1}+\ldots+j_n; &\qquad k&=k_1d^{n-1}+\ldots+k_n.
\end{aligned}
}
Then under \NFolio{20}{29}Kronecker's substitution the polynomials $F,G,H$ in (1) correspond, in that order, to the polynomials
\srcnumdisplay{(5)}{%
\begin{aligned}
f(\xi)&=\sum A_{i_1\ldots i_n}\xi^i &&(i_1+\ldots+i_n\leqq l),\\
g(\xi)&=\sum B_{j_1\ldots j_n}\xi^j &&(j_1+\ldots+j_n\leqq m),\\
h(\xi)&=\sum C_{k_1\ldots k_n}(A,B)\xi^k &&(k_1+\ldots+k_n\leqq l+m).
\end{aligned}
}
As we know, this correspondence is \emph{one-to-one}, since for all the \emph{(induced)} exponents occurring in (5), $k=0$ implies $k_1=0,\ldots,k_n=0$; and therefore $i+j=i'+j'$ also implies $i_1+j_1=i'_1+j'_1;\ldots;i_n+j_n=i'_n+j'_n$. So different products $\xi^i\xi^j$ can give the same exponent $\xi^k$ only if the corresponding $x_1^{i_1}\ldots x_n^{i_n}x_1^{j_1}\ldots x_n^{j_n}$ also give the same exponent. Thus we get
\srcnumdisplay{(6)}{%
h(\xi)=f(\xi)g(\xi),
}
\noindent and conversely, if a relation (6) holds with no exponents other than the induced ones occurring in $f(\xi)$ and $g(\xi)$, it follows that
\srcnumdisplay{(7)}{%
H(x)=F(x)G(x).
}
Now \emph{there really are gaps among the induced exponents in $f(\xi)$ and $g(\xi)$}. For the highest exponent of $f(\xi)$ is $l\cdot d^{n-1}$, the next highest is $(l-1)d^{n-1}+d^{n-2}$, and their difference is $d^{n-2}\cdot(d-1)>1$ since $d=l+m+1\geqq3$ and $n\geqq2$; and the same holds for $g(\xi)$.

The relations (6) and (7) for the indeterminates $A,B$ still hold for every particular system of values $\mathsf{A},\mathsf{B}$. To keep the degrees from changing, I homogenize (6) and (7) using the variables $\eta$ and $y$. \emph{A homogeneous form $\bar{H}(x,y)$ therefore splits in an algebraic extension field if and only if, in that field, the corresponding binary form $\bar{h}(\xi,\eta)$ can be split into two factors in such a way that no exponents other than the induced ones occur in the factors.}

4. To take the norm mentioned at the end of 2, let
\[
a_1,b_1;\ldots; a_p,b_p;\quad a_{p+1},b_{p+1};\ldots; a_{p+q},b_{p+q}
\]
denote new indeterminates. Set
\srcnumdisplay{(8)}{%
\begin{aligned}
\varphi(\xi,\eta)&=(a_1\xi+b_1\eta)\ldots(a_p\xi+b_p\eta)
    =r_p\xi^p+r_{p-1}\xi^{p-1}\eta+\ldots+r_0\eta^p,\\
\psi(\xi,\eta)&=(a_{p+1}\xi+b_{p+1}\eta)\ldots(a_{p+q}\xi+b_{p+q}\eta)
    =s_q\xi^q+s_{q-1}\xi^{q-1}\eta+\ldots+s_0\eta^q,\\
\chi(\xi,\eta)&=\varphi(\xi,\eta)\psi(\xi,\eta)
    =t_{p+q}\xi^{p+q}+t_{p+q-1}\xi^{p+q-1}\eta+\ldots+t_0\eta^{p+q},
\end{aligned}
}
\noindent where $r,s,t$ thus denote the respective homogenized elementary symmetric functions; that is, those symmetric functions of the rows $a,b$, linear in each individual row, in terms of which all symmetric functions with integer coefficients that are homogeneous and of the same degree in each individual row \NFolio{20}{30}can be expressed as polynomials with integer coefficients---and in only one way.

I now use further indeterminates $u_{\mu\nu}$ to form the linear form
\srcnumdisplay{(9)}{%
\zeta(u,a,b)=\sum u_{\mu\nu}r_\mu s_\nu,
}
\noindent summing over prescribed indices $\mu$ and $\nu$. The product of $\zeta(u)$ and all the conjugates that arise by permuting the rows $a,b$ and are distinct from $\zeta(u)$ and from one another---the norm $N(\zeta(u))$ of $\zeta(u)$ over the field of the $t(a,b)$, when $\zeta(u)$ is taken as a function in the field of the $r_\mu(a,b)$ and $s_\nu(a,b)$---is then a symmetric function with integer coefficients in all the rows $a,b$, homogeneous and of the same degree in each row. So by what we have just seen it is a uniquely determined polynomial with integer coefficients in the $t(a,b)$ and $u_{\mu\nu}$:
\srcnumdisplay{(10)}{%
N(\zeta(u,a,b))=T(t(a,b),u)\qquad[\text{identically in }a,b,u].
}
The same argument also shows that
\[
N(z-\zeta(u))=z^\delta+T_{\delta-1}(t,u)z^{\delta-1}+\ldots+T(t,u)
\qquad[\text{identically in }a,b,u,z],
\]
where all the $T$ denote polynomials with integer coefficients in $t$ and $u$. Both sides of this identity vanish for $z=\zeta(u)$; and because the elementary symmetric functions $r(a,b)$ and $s(a,b)$ are algebraically independent, this holds identically in $r,s$ if we set $t(a,b)$ equal, according to (8), to a bilinear expression $w(r,s)$ in the $r$ and $s$ with integer coefficients, and take $\zeta(u)$ as a function of $r$ and $s$. Thus we have
\srcnumdisplay{(11)}{%
\begin{gathered}\zeta(u)^\delta+T_{\delta-1}(w(r,s),u)\zeta(u)^{\delta-1}+\ldots+T(w(r,s),u)=0\\
[\text{identically in }r,s,u].\ \text{\srcfnmark{9)}}\end{gathered}
}
\srcfntext{9)}{(11), with the sum in (9) extended over all indices, gives Kronecker's extension of Gauss's theorem, with essentially the same arrangement of the proof as Kronecker's (Zur Theorie der Formen höherer Stufen, Berliner Ber. 1883, Werke, 2, p.~417).} \addtocounter{footnote}{1}

The identities (10) and (11) still hold for all particular systems of values $\alpha,\beta$ of $a,b$, or $\varrho,\sigma$ of $r,s$, respectively. If in particular $\varrho,\sigma$ are chosen so that all products $\varrho_\mu\sigma_\nu$ vanish---with $\mu,\nu$ denoting the indices occurring in (9)---and the substitution thus makes $\zeta(u)$ vanish, then, setting $w(\varrho,\sigma)=\tau$, we get from (11):
\srcnumdisplay{(12)}{%
T(\tau,u)=0\qquad[\text{identically in }u].
}

Conversely, let $\tau_0,\ldots,\tau_{p+q}$, not all zero, be a \emph{system of values for which} (12) \emph{holds.} Since there is a decomposition in an algebraic extension field\Sic{162},
\srcnumdisplay{(12)}{%
\bar\chi(\xi,\eta)=\tau_{p+q}\xi^{p+q}+\ldots+\tau_0\eta^{p+q}
=(\alpha_1\xi+\beta_1\eta)\ldots(\alpha_{p+q}\xi+\beta_{p+q}\eta),
}
\noindent in which in no factor do $\alpha$ \NFolio{20}{31}and $\beta$ vanish simultaneously\srcfnmark{10)},\srcfntext{10)}{This (rational) ``fundamental theorem of algebra'' is the existence theorem that makes the converse stated at the end of 2 hold without exception.}\addtocounter{footnote}{1} although some $\alpha$ or $\beta$ may vanish, we have $\tau=t(\alpha,\beta)$. Substituting these values into (10) shows by (12) that $\zeta(u,\alpha,\beta)$ or one of its conjugate factors vanishes identically in $u$. So if, after a suitable numbering of $\alpha,\beta$, we now set $r(\alpha,\beta)=\varrho$, $s(\alpha,\beta)=\sigma$, this means that $\bar\chi(\xi,\eta)$ \emph{admits at least one decomposition}
\srcnumdisplay{(13)}{%
\bar\chi(\xi,\eta)=\bar\varphi(\xi,\eta)\bar\psi(\xi,\eta)
=\sum \varrho_\varkappa\xi^\varkappa\eta^{p-\varkappa}\cdot\sum \sigma_\lambda\xi^\lambda\eta^{q-\lambda},
}
\noindent \emph{such that all the products $\varrho_\mu\sigma_\nu$ occurring in $\zeta(u)$ vanish, but not all of either the} $\varrho$ or the $\sigma$.

5. Let the degrees $p,q$ in (8) now be $ld^{n-1}$ and $md^{n-1}$, that is, the degrees of $f(\xi)$ and $g(\xi)$ in (5). Split the indices $\mu,\nu$ into $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$; let $\mu^{(1)}$ run through all exponents missing from $f(\xi)$, and $\nu^{(1)}$ through all exponents of $\xi$ in $\psi(\xi,\eta)$; and correspondingly let $\nu^{(2)}$ run through all exponents missing from $g(\xi)$ and $\mu^{(2)}$ through all exponents of $\xi$ in $\varphi(\xi,\eta)$. Further, let
\[
e(\xi)=\sum Z_{k_1\ldots k_n}\xi^k\qquad(k_1+\ldots+k_n\leqq l+m)
\]
denote the polynomial in one variable corresponding to the polynomial (3), and
\[
S(Z,u)
\]
the polynomial with integer coefficients in $Z$ and $u$ that comes from $T(t,u)$---the uniquely determined right-hand side of (10), with the sum in (9) taken over the indicated indices $\mu^{(1)},\nu^{(1)},\mu^{(2)},\nu^{(2)}$---on replacing the $t$ by the coefficients $Z$ and the corresponding zero coefficients of $e(\xi)$.

Now if we replace the $r,s$ by the coefficients $A,B$ and the corresponding zero coefficients of $f(\xi)$ and $g(\xi)$, the substitution makes $\zeta(u)$ \emph{vanish} with the indicated summation. Also, $t=w(r,s)$ becomes the coefficients $C(A,B)$ and the corresponding zero coefficients of $h(\xi)$; so $T(t,u)$ becomes $S(C(A,B),u)$. Thus by the identity (11) we get
\srcnumdisplay{(14)}{%
S(C(A,B),u)=0\qquad[\text{identically in }A,B,u].
}
Since (14) still holds \NFolio{20}{32}for every particular system of values, the coefficients $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$ of those particular $\bar H(x)$, or more generally $\bar H(x,y)$, that \emph{split into two factors in an extension field} satisfy the condition
\srcnumdisplay{(15)}{%
S(\mathsf{\Gamma},u)=0\qquad[\text{identically in }u].
}

Conversely, if condition (15) holds for the coefficients $\mathsf{\Gamma}$, not all zero, of a polynomial $\bar H(x)$ or a form $\bar H(x,y)$, then by what we have shown this is equivalent to $T(\tau,u)=0$, with $\tau$ standing for all the coefficients of $\bar h(\xi,\eta)$. So by (13) there is a decomposition in an extension field of the $\mathsf{\Gamma}$:
\[
\bar h(\xi,\eta)=\bar f(\xi,\eta)\cdot\bar g(\xi,\eta),
\]
where, because of the indicated summation, no exponents other than the induced ones occur in $\bar f$ and $\bar g$; consequently the relation
\[
\bar H(x,y)=\bar F(x,y)\cdot\bar G(x,y)
\]
holds. It follows, provided no factor becomes of degree zero at $y=1$, and thus in particular if the $\mathsf{\Gamma}$ do not lower the degree of $\bar H(x)$, that the following relation also holds:
\[
\bar H(x)=\bar F(x)\cdot\bar G(x).
\]

\emph{Condition} (15) \emph{is thus necessary and sufficient for $\bar H(x,y)$, and, if the degree does not drop, for $\bar H(x)$ as well, to split into two factors in an extension field.}

It also follows that $S(Z,u)$ cannot vanish identically in $Z$ and $u$, since in 1 we showed that for $n\geqq2$ polynomials with indeterminates as coefficients, and hence the corresponding homogeneous forms in one more variable, are absolutely irreducible. So, writing $U$ for power products of the $u$, we have:
\[
S(Z,u)=\sum \varPhi_\lambda(Z)U_\lambda,
\]
where by (14) the $\varPhi_\lambda(Z)$ are polynomials in $\mathfrak P$. This \emph{shows that $\mathfrak P$ has no zeros other than those given by the parametric representation $\mathsf{\Gamma}=C(\mathsf{A},\mathsf{B})$, where $\mathsf{A}$ and $\mathsf{B}$ belong to an algebraic extension field of the $\mathsf{\Gamma}$.} This proves the converse stated at the end of 2.

6. We can now state \emph{the condition for absolute irreducibility} directly. We need only split the degree of $E(x)$ in (3) in every possible way into two positive summands $l+m$ and form $S(Z,u)$ for each split. The product of these forms
\srcnumdisplay{(16)}{%
R(Z,u)=\prod S(Z,u),
}
\noindent is then \NFolio{20}{33}the \emph{reducibility form of $E(x)$}; for by what we have shown, $\bar E(x)$ or $\bar E(x,y)$ splits exactly when a factor of (16) vanishes. This \emph{proves the main theorem stated in the introduction} and at the same time shows how the reducibility form can actually be constructed in finitely many steps.

7. The \emph{existence of the reducibility form} (16) gives \emph{Ostrowski's theorem}, mentioned in the introduction, at once. Let
\[
\bar E(x)=\sum \mathsf{\Gamma}_{k_1\ldots k_n}x_1^{k_1}\ldots x_n^{k_n}
\qquad(k_1+\ldots+k_n\leqq v)
\]
be an absolutely irreducible polynomial with algebraic integers $\mathsf{\Gamma}$ as coefficients; let $\frK$ denote a finite algebraic number field that contains all the $\mathsf{\Gamma}$, and $\mathfrak p$ a prime ideal of $\frK$.

Then the reducibility form $R(Z,u)$ of $E(x)$ constructed for the exact degree of $\bar E(x)$ remains \emph{nonzero} under the substitution $Z=\mathsf{\Gamma}$; we have
\[
R(\mathsf{\Gamma},u)=\sum \mathsf{P}_\lambda U_\lambda\ne0\qquad[\text{identically in }u].
\]
Thus the ideal $\mathfrak r=(\mathsf{P}_1,\mathsf{P}_2,\ldots)$ is divisible by only \emph{finitely many} prime ideals of $\frK$. So if $\mathfrak p$ is different from those finitely many, $R(\mathsf{\Gamma},u)$ does not vanish identically modulo $\mathfrak p$; and since the residue classes modulo $\mathfrak p$ again form a field, it follows that $\bar E(x)$ is \emph{irreducible modulo $\mathfrak p$}, or more precisely absolutely irreducible. The same holds for $\bar E(x,y)$, so the degree does not drop modulo $\mathfrak p$ either.

If the coefficients of $\bar E(x)$ are fractional algebraic numbers, $\mathfrak p$ must also be taken different from the finitely many prime ideals that divide the common denominator $\varDelta$; modulo every other prime ideal we can replace $\bar E(x)$ by $\varDelta\cdot\bar E(x)$, so that the preceding hypotheses are satisfied. This proves the theorem.

\begin{flushleft}
Erlangen, August 1921.
\end{flushleft}
\begin{center}
(Received August 28, 1921.)
\end{center}

\PaperStart{21}{1922}{Formal calculus of variations and differential invariants}\NFolio{21}{68}
\Example{25}
\begin{center}
Encyklopädie d. math. Wiss. III, 3 (1922), pp.~68--71 (in: R. Weitzenböck, Differentialinvarianten)
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{148}
\subsection*{28. Formal calculus of variations and differential invariants.\footnote{This section is by E. Noether.}}

The most uniform way to generate all differential invariants and derive the main theorems is to use the formal methods of the calculus of variations. This principle goes back to Riemann\textsuperscript{78)} and was worked out chiefly by Lipschitz\textsuperscript{73)} in the theory of forms.

Start with the variational problem for a homogeneous form $f(dx)$---with
\[
\left|\frac{\partial^2 f}{\partial dx_i\,\partial dx_k}\right|\ne0
\]---namely:
\srcnumdisplay{(140)}{\delta\int_{t_0}^{t_1} f(x')\,dt=0,
\qquad \left(x_i'=\frac{dx_i}{dt}\right).}
Integration by parts leads to the invariant system of equations
\[
2\psi_i=\frac{d}{dt}\frac{\partial f}{\partial x_i'}-\frac{\partial f}{\partial x_i}=0,
\]
where the Lagrange expressions $\psi_i$ are contragredient to the $dx$. Formally, this is easiest to see if we define the $\psi_i$ by the formal identity that corresponds to integration by parts and contains no integral (Lagrange's central equation\footnote{The name, for a particular $f$, is due to Heun; cf. his article IV, 1 II, p. 447.}):
\[
\delta f-df_\delta=-2\sum\psi_i(d,d)\,\delta x_i,
\qquad
\left(f_\delta=\sum\frac{\partial f}{\partial dx_i}\,\delta x_i\right).
\]
Both $f$ and $df_\delta$ are invariants, and consequently so is the right-hand side. For a quadratic form in particular we get
\[
\delta\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_i\delta x_k
=-2\sum\psi_\mu(d,d)\,\delta x_\mu.
\]
If we now replace $d$ by the cogredient $(d+\lambda\delta)$ and compare powers of $\lambda$, we get the corresponding system of identities
\srcnumdisplay{(141)}{\left\{
\begin{aligned}
D\sum g_{ik}dx_i dx_k-2d\sum g_{ik}dx_iDx_k
   &=-2\sum\psi_\mu(d,d)\,Dx_\mu,\\
D\sum g_{ik}dx_i\delta x_k-\delta\sum g_{ik}dx_iDx_k
   &\phantom{={}}{}-d\sum g_{ik}\delta x_iDx_k\\
   &=-2\sum\psi_\mu(d,\delta)\,Dx_\mu,\\
D\sum g_{ik}\delta x_i\delta x_k-2\delta\sum g_{ik}\delta x_iDx_k
   &=-2\sum\psi_\mu(\delta,\delta)\,Dx_\mu,
\end{aligned}
\right.}
\noindent from which it follows that $\psi_\mu(d,\delta)$, and hence in particular $\psi_\mu(d,d)$ and $\psi_\mu(\delta,\delta)$, are contragredient vectors. From (141) we compute $\psi_\mu(d,\delta)$ as
\[
\psi_\mu(d,\delta)=\sum g_{i\mu}\,d\delta x_i+
\sum\left[\begin{smallmatrix}ik\\ \mu\end{smallmatrix}\right]dx_i\delta x_k,
\]
which gives the cogredient vector
\srcnumdisplay{(142)}{p^\sigma(d,\delta)=\sum g^{\sigma\mu}\psi_\mu
=d\delta x_\sigma+
\sum\left\{\begin{smallmatrix}ik\\ \sigma\end{smallmatrix}\right\}dx_i\delta x_k.}
Setting $p^\sigma(d,d)=0$ \NFolio{21}{69}obviously gives the equations of the geodesics.

Knowing the cogredient vector $p^\sigma(d,\delta)$ leads directly to \emph{covariant differentiation} (cf. no. 19). If, for instance, $h(d,\delta)$ is a form in the two rows $dx$ and $\delta x$, then the expression
\srcnumdisplay{(143)}{h^{(1)}(dx,\delta x)=\delta h-
\sum\frac{\partial h}{\partial dx_\sigma}p^\sigma(d,\delta)-
\sum\frac{\partial h}{\partial \delta x_\sigma}p^\sigma(\delta,\delta),}
\noindent as a difference of invariants, is itself an invariant, and is formed so that the second differentials cancel. Thus $h^{(1)}(dx,\delta x)$ is a form in first differentials alone, the covariant derivative of $h$. The same holds if $h$ contains more rows $d^{(1)}x,\ldots,d^{(\lambda)}x$.\footnote{Lipschitz, J. f. Math. 72 (1870), p. 17.}

Riemann and Lipschitz use the same principle to form the \emph{curvature form}. From $\delta^2 f$ we pass to the ``normal form of the second variation''
\srcnumdisplay{(144)}{\Omega=\delta^2\sum g_{ik}dx_i dx_k
-2d\delta\sum g_{ik}dx_i\delta x_k
+d^2\sum g_{ik}\delta x_i\delta x_k,}
\noindent which, as a sum of invariants, is itself an invariant, and in which the third differentials have now been eliminated, generalizing Lagrange's central equation. We eliminate the second differentials, as in covariant differentiation, by forming the difference
\srcnumdisplay{(145)}{K=\Omega-2\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\},}
\noindent which can also be written as\footnote{Lipschitz, J. f. Math. 82 (1876), \S~1.}
\srcnumdisplay{(146)}{\begin{aligned}
\frac12 K={}&d\sum\psi_\sigma(d,\delta)\delta x_\sigma
-\delta\sum\psi_\sigma(d,d)\delta x_\sigma\\
&-\sum\{p^\sigma(d,\delta)\psi_\sigma(d,\delta)
-p^\sigma(\delta,\delta)\psi_\sigma(d,d)\}.
\end{aligned}}
Another way to state the rule for forming $K$ is that the second differentials in $\Omega$ are eliminated by setting $p(d,\delta)$ and $p(\delta,\delta)$---or the right-hand sides of (141)---equal to zero. This is Riemann's definition of the curvature form (cf. no. 21), but it must be said explicitly---as (146) shows particularly clearly---that this setting equal to zero \NFolio{21}{70}may be done only after differentiation; Lipschitz's formal construction avoids this difficulty. Similarly, the covariant derivative $h^{(1)}$ (143) could be defined by eliminating the second differentials in $\delta h$ by setting $p(d,\delta)\ldots$ equal to zero.

From the curvature form, by taking successive covariant derivatives, we get a form sequence $[\Phi_4,\Phi_5,\ldots\text{ in Christoffel's notation}]$; according to Christoffel and Ricci, once $f$ is added, its projective invariants exhaust all the differential invariants of the quadratic form, and its equivalence under linear transformations gives the equivalence of two quadratic differential forms without any further integrability condition (cf. no. 22). The reason behind this reduction theorem is the existence of Riemann's normal coordinates, which arise from the \emph{variational problem} (140) (cf. no. 20): they turn the geodesics through a point into straight lines and consequently transform linearly under any transformation of the $x$. Generating all the invariants and deciding equivalence thus come down to the corresponding questions for the individual homogeneous components in the expansion of $f$ in normal coordinates, and one shows that these components are linear combinations of $f,\Phi_4,\Phi_5,\ldots$. This is worked out in detail for quadratic forms by Vermeil\textsuperscript{92)}, drawing on a note by E. Noether\textsuperscript{93)}. According to that note, the theorems and methods still hold when we start from an arbitrary differential expression (cf. nos. 22 and 23); this shows how far the methods of the formal calculus of variations reach compared with those of pure elimination theory.\footnote{For this account and for further geometric interpretations, cf. F. Klein's seminar lectures listed under ``Literature''.}

Levi-Civita\textsuperscript{134)} interpreted setting $p(d,\delta)$ equal to zero geometrically as the ``parallel transport of a vector'' (cf. also Hessenberg\textsuperscript{133)}). This concept, which Weyl put in axiomatic form, is essentially restricted to quadratic forms, but admits a generalization of another kind. It is retained when the group is enlarged (multiplication of the $g_{ik}$ by an arbitrary function), provided we start from a linear form as well as the quadratic form. $p(d,\delta)$ is then uniquely determined, and we can construct invariant formations as above and define geodesic coordinates; but $p(d,d)=0$ now no longer comes from a variational problem\footnote{H. Weyl, Reine Infinitesimalgeometrie, Math. Ztschr. 2 (1918), pp. 384--411, and Raum, Zeit, Materie (3rd and 4th eds.).}. Questions about the reduction theorem and equivalence \NFolio{21}{71}have not yet been tackled in general here; R. Weitzenböck has given a reduction theorem only for invariants of the lowest order.\footnote{Wien. Ber. 129 (1920), pp. 683 and 697.}

Finally, consider the general ``invariant variational problems'', that is, those in which the (single or multiple) integral $J$ is invariant under some group in Lie's sense. Papers by Hamel\footnote{Math. Ann. 59 (1904), pp. 416--434; Ztschr. Math. Phys. 50 (1904), pp. 1--54.}, Herglotz\footnote{Ann. d. Phys. (4) 36 (1911), p. 511, especially \S~9.}, Lorentz\footnote{Verslag der Amsterd. Akad., April, Sept. 1916, Oct. 1916, May 1917.}, Fokker\footnote{Ibid., Jan. 1917.}, Weyl\footnote{Ann. d. Phys. (4) 54 (1917), p. 117, \S~2.}, and Klein\footnote{Gött. Nachr. 1917, pp. 469--482; ibid. 1918, pp. 171--189.} deal with special cases of interest in physics. E. Noether\footnote{Gött. Nachr. 1918, pp. 235--257.} shows in her general formulation that to the invariance of $J$ under a $G_\varrho$ (a finite group with $\varrho$ essential parameters) there correspond $\varrho$ linearly independent divergences; to invariance under an infinite group involving $\varrho$ arbitrary functions up to their $\sigma^{\text{th}}$ derivatives there correspond $\varrho$ dependencies among the Lagrange expressions and their derivatives up to the $\sigma^{\text{th}}$ order. The converse holds in both cases. Since the Lagrange expressions become (relative) invariants of the group, this gives a process for generating invariants as well.

\begin{center}
(Completed in March 1921.)
\end{center}
\endgroup

\PaperStart{22}{1923}{Kurt Hentzelt, On the theory of polynomial ideals and resultants, reworked by Emmy Noether}\Example{76}\Example{91}\NFolio{22}{53}
\setcounter{footnote}{0}
\relax
\begin{center}
Math. Ann. 88 (1923), pp.~53--79\\[0.9em]
{\Large\bfseries On the theory of polynomial ideals and resultants.}\\[1.0em]
By\\[0.45em]
Kurt Hentzelt \(\dagger\).\\[0.8em]
Reworked by Emmy Noether in Göttingen\footnotemark.\\[0.6em]
\rule{4em}{0.4pt}
\end{center}
\footnotetext{Kurt Hentzelt has been missing at Diksmuide since October 1914 and must be counted among the dead. The paper given here is a completely free reworking of the most essential part of his dissertation ``Zur Theorie der Formenmoduln und Resultanten'' [On the theory of form modules and resultants], for which he received his doctorate under E. Fischer in Erlangen in the summer of 1914. The dissertation, written entirely from ideas of his own, has no gaps in its argument; but lemma follows upon lemma, every concept is paraphrased by formulas with four and five indices, and there is almost no text, so that it is extremely hard to understand. He himself never got to the revision he had planned.\par I present the work in purely conceptual form. This greatly simplifies the proofs, whose basic ideas are Hentzelt's throughout, and, I hope, lets the beauty of the work be seen. --- The parts of the dissertation that concern the question of how, given a basis, the functions that occur can be formed in finitely many steps are to be reserved for a separate publication. (E. N.)}

What follows concerns the \emph{general problem of elimination theory, that of determining the common zeros of all the polynomials of an ideal of polynomials}; or, what is the same thing, the zeros of any finite set of polynomials that form a basis of the ideal. At the same time we will arrive at a conceptual interpretation of the multiplicities that occur. The coefficients of the polynomials may be taken from any field; the zeros then belong to the algebraically closed field derived from it. Moreover, without loss of generality, the ideal may be assumed to be transformed (\S~3). The main result is then the following:

\emph{To every ideal $\mideal$ of polynomials we can assign a resultant form}
\[
 R_{\mideal}=R^{(1)}(x_1\ldots x_n)\cdot\ldots\cdot
 R^{(i)}(x_i\ldots x_n)\cdot\ldots\cdot R^{(n)}(x_n)\zero{\mideal},
\]

\emph{that vanishes at all the zeros of $\mideal$ and only at those zeros. If $\nideal$ is a divisor of $\mideal$ and the resultant forms $R_{\nideal}$ and $R_{\mideal}$ agree, then the ideals $\nideal$ and $\mideal$ agree as well.}

The second part of the main theorem shows that \NFolio{22}{54}the resultant form gives the zeros with characteristic multiplicity. This second part is analogous to the fact that two ideals of an algebraic number field, one of which divides the other, agree if and only if their \emph{norms} agree; the underlying reason is the same in both theorems.

For we can view $\mideal$ as a module of linear forms $\mathfrak M_{i-1}$ by treating each polynomial as a linear form in the power products of $x_1\ldots x_{i-1}$ and adjoining $x_{i+1}\ldots x_n$ to the coefficient domain. The resultant factor $R^{(i)}$ is then the \emph{norm} of the corresponding fundamental module (\S~1) $\Gmod_{i-1}$ with respect to $\mathfrak M_{i-1}$, which at once gives an \emph{interpretation of the multiplicity---the product of the degree and the exponent of a factor of $R^{(i)}$---as the number of linearly independent residue classes}\footnote{The full significance of these last results appears when one brings in the decomposition of ideals into primary ideals; the multiplicity corresponding to a primary ideal is then defined as the number of linearly independent residue classes of the complement with respect to this ideal. This will be taken up elsewhere. (E. N.)}, a fact known until now only in the special case in which the resultant can be defined for indeterminate coefficients\footnote{Cf. Macaulay, The algebraic theory of modular systems, Cambridge Tracts 19 (Cambridge University Press, 1916); no. 67; also Lasker, Zur Theorie der Moduln und Ideale, Math. Ann. 60 (1905), pp. 20--116; p. 98. That the resultant and the resultant form agree in this case is shown in Hentzelt's still unpublished theorems mentioned under 1). (E. N.)}.

To derive these results, in \S\S~1 and 2 we give theorems on modules of linear forms with rational integers or polynomials in one indeterminate as coefficients. The isomorphism theorem of \S~4 connects them with the ideals of polynomials introduced in \S~3. \S~5 gives the second part of the main theorem mentioned above, and \S~7 the theorem on zeros, preceded in \S~6 by a general elimination theory. At the same time, by introducing new indeterminates, we prove here that the resolvent decomposes into linear forms in these indeterminates; this gives a sound proof of an assertion of Kronecker's for the elimination presented here.\footnote{As is well known, the attempted proof in König, Algebraische Größen (Leipzig 1903, Teubner), V, \S~4---for Kronecker's elimination theory---does not succeed. Macaulay, loc. cit., p. 23, shows that the second part of Hentzelt's main theorem does not hold for the multiplicities König introduced into Kronecker's elimination theory either; it is also shown there that Kronecker's elimination theory does not correspond to decomposition into primary ideals. (E. N.)}

\section*{\S~1. Modules of linear forms.}

In the first two sections, by integral quantities $a,b,c,\ldots$ \NFolio{22}{55}we mean rational integers or polynomials in one indeterminate with coefficients from an arbitrary, abstractly defined field $\mathsf{P}$; by linear forms $a(\xi),b(\xi),\ldots$ we mean forms in finitely many indeterminates $\xi_1\ldots\xi_k$ with integral quantities as coefficients.

A \emph{module $\Amod$ of linear forms} is defined by these conditions: along with $a(\xi)$ and $b(\xi)$, $\Amod$ contains their difference $a(\xi)-b(\xi)$; and along with $a(\xi)$, it contains $c\cdot a(\xi)$, where $c$ is an arbitrary integral quantity.

By the \emph{rank of $\Amod$} we mean, as usual, the maximum number of linearly independent linear forms in $\Amod$; by the \emph{$\lambda$th determinantal divisor $d_\lambda$ of} $\Amod$ we mean the greatest common divisor of all determinants of order $\lambda$ from $\Amod$ (that is, all determinants of order $\lambda$ that can be formed from the coefficient matrix of any $\lambda$ linear forms from $\Amod$). If $\varrho$ is the rank of $\Amod$, so that $d_1,\ldots,d_\varrho$ are the nonzero determinantal divisors, then the \emph{elementary divisors of} $\Amod$ are defined by $e_1=d_1$; $e_2=d_2/d_1$; \ldots; $e_\varrho=d_\varrho/d_{\varrho-1}$; $e_{\varrho+i}=0$. As is well known, $\Amod$ is a finitely generated module with a module basis of exactly $\varrho$ linear forms $a_1(\xi),\ldots,a_\varrho(\xi)$, in terms of which every linear form from $\Amod$ can be expressed linearly, with integral quantities as coefficients: $\Amod=(a_1(\xi),\ldots,a_\varrho(\xi))$. If $A$ is the coefficient matrix of these linear forms, the determinantal and elementary divisors of $\Amod$ therefore agree with those of $A$; it follows first that \emph{each elementary divisor $e_\lambda$ divides the next one, $e_{\lambda+1}$}. The matrix equation given by the theory of elementary divisors,
\[
 P A Q=\begin{pmatrix}
 e_1&&\\
 &\ddots&\\
 &&e_\varrho,
 \end{pmatrix}
\]
shows further---if new indeterminates $\eta_1\ldots\eta_k$ are introduced by the unimodular transformation $\xi=Q(\eta)$---that the following module equation holds:
\begin{equation}
 \Amod=(e_1\eta_1,e_2\eta_2,\ldots,e_\varrho\eta_\varrho).
\tag{1}
\end{equation}

The concept we will need most in what follows is that of the fundamental module\footnote{Cf. Steinitz, Rechteckige Systeme und Moduln in algebraischen Zahlkörpern II. Math. Ann. 72 (1912), pp. 297--345, no. 36. But Hentzelt, for his simpler case, seems in any event to have arrived at the concept in the form of formula (4) independently of Steinitz, with whom there are other points of contact as well. (E. N.)}, given by

\medskip
\noindent\textbf{Definition I.} \emph{A module $\Gmod$ is called a fundamental module if it has no proper divisor of the same rank}\footnote{Divisor is meant in the module sense: $\Amod$ is divisible by $\Bmod$, $\Amod\zero{\Bmod}$, if every element of $\Amod$ is contained in $\Bmod$; $\Bmod$ is called a proper divisor if it contains elements that do not belong to $\Amod$.}.

Thus $\Gmod$ \NFolio{22}{56}is a fundamental module if and only if the following holds: from
\begin{equation}
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0 \quad\text{there always follows:}\quad g(\xi)\zero{\Gmod}.
\tag{2}
\end{equation}

The connection between an arbitrary module and its fundamental module is given by

\medskip
\noindent\textbf{Theorem I.} \emph{Every module $\Amod$ is divisible by one and only one fundamental module $\Gmod$ of the same rank; $\Gmod$ is defined as the smallest divisor of $\Amod$ of the same rank and is represented by}
\begin{equation}
 \Gmod=(\eta_1,\ldots,\eta_\varrho);
\tag{3}
\end{equation}
\emph{$\Gmod$ is to be called the fundamental module of $\Amod$.}

The condition that $\Gmod$ be the smallest divisor of the same rank can be put this way: $\Gmod$ contains all and only the linear forms $g(\xi)$ that satisfy a relation
\begin{equation}
 b\cdot g(\xi)\zero{\Amod};\quad b\ne0.
\tag{4}
\end{equation}
This first shows that $\Gmod$ is a module, for along with
\[
 b_1g_1(\xi)\zero{\Amod};\quad b_1\ne0;
 \qquad
 b_2g_2(\xi)\zero{\Amod};\quad b_2\ne0
\]
we also have
\[
 b_1b_2\bigl(g_1(\xi)-g_2(\xi)\bigr)\zero{\Amod};\quad b_1b_2\ne0
\]
and, of course, $b_1\cdot c g_1(\xi)\zero{\Amod}$. But $\Gmod$ is also a fundamental module; for from
\[
 c\cdot g(\xi)\zero{\Gmod};\quad c\ne0
\]
we get, by (4):
\[
 b c g(\xi)\zero{\Amod};\quad bc\ne0,
\]
and so again by (4) we have $g(\xi)\zero{\Gmod}$.

Moreover, there is no fundamental module $\Gmod_1$ that differs from the smallest divisor $\Gmod$ of the same rank and satisfies the conditions. For $\Gmod_1$ would have to be divisible by $\Gmod$, but as a fundamental module it has no proper divisor of the same rank, and so is identical with $\Gmod$. Finally, the module represented by the right-hand side of (3) is a fundamental module, since any proper divisor must involve an additional indeterminate $\eta$ and so has higher rank; thus (3) gives the uniquely defined fundamental module of $\Amod$, and \emph{Theorem} I \emph{is proved in all its parts}.

Another concept essential for \NFolio{22}{57}what follows is Dedekind's concept of the quotient of two modules\footnote{Dedekind deals with modules of numbers for which a \emph{multiplication} is also defined, so Dedekind's quotient does not agree with the quotient defined here. (E. N.)}, given by

\medskip
\noindent\textbf{Definition II.} \emph{The quotient $\cc=\Amod/\Bmod$ of two modules of linear forms is defined as the set of all integral quantities $c$ that satisfy the condition}
\[
 c\cdot\Bmod\zero{\Amod}.
\]
\emph{$\cc$ is an ideal of integral quantities, hence a principal ideal. Similarly, the quotient $\mathfrak C=\Amod/\bb$ of a module $\Amod$ of linear forms by an ideal $\bb$ of integral quantities is defined as the set of all linear forms $c(\xi)$ that satisfy the condition}
\[
 c(\xi)\cdot\bb\zero{\Amod}.
\]
\emph{$\mathfrak C$ is again a module of linear forms, and, provided $\bb$ is not the zero ideal, one of the same rank as $\Amod$.}

We need only note that the definition plainly makes each quotient a module; and systems of integral quantities with the module property are ideals.

The concept of a quotient connects the fundamental module with the highest elementary divisor, as stated in

\medskip
\noindent\textbf{Theorem II.} \emph{The fundamental module and the highest elementary divisor of $\Amod$ have the following reciprocal relation:}
\begin{equation}
 (e_\varrho)=\Amod/\Gmod;\qquad \Gmod=\Amod/(e_\varrho),
\tag{5}
\end{equation}
\emph{where $(e_\varrho)$ denotes the principal ideal generated by $e_\varrho$.}

For each elementary divisor divides $e_\varrho$, so (1) and (3) give
\begin{equation}
 e_\varrho\Gmod\zero{\Amod}\quad \text{and consequently}\quad (e_\varrho)\cdot\Gmod\zero{\Amod};
\tag{6}
\end{equation}
hence $(e_\varrho)$ is divisible by the quotient $\Amod/\Gmod$. But the reverse holds as well; for from
\[
 b\Gmod\zero{\Amod}
 \quad\text{there follows}\quad b\eta_\varrho\zero{\Amod}
 \quad\text{and hence}\quad b\equiv 0(e_\varrho).
\]
This proves the first formula in (5)\footnote{If we set $\Amod_0=\Amod,\ldots,\Amod_\lambda=(\Amod,\eta_\varrho,\ldots,\eta_{\varrho-\lambda+1})$, so that $\Amod_\lambda$ in each case has highest elementary divisor $e_{\varrho-\lambda}$, the same reasoning gives
\[
 (e_\varrho)=\Amod_0/\Amod_1,\ldots,(e_{\varrho-\lambda})=\Amod_\lambda/\Amod_{\lambda+1},\ldots,(e_1)=\Amod_{\varrho-1}/\Amod_\varrho.
\]
More generally, set $\zeta_\lambda=b_{\lambda1}\eta_1+\cdots+b_{\lambda\lambda}\eta_\lambda$, let $(b_{\lambda\lambda},e_\lambda)=1$, and let
\[
 \Bmod_0=\Amod,\ldots,\Bmod_\lambda=(\Amod,\zeta_\varrho,\ldots,\zeta_{\varrho-\lambda+1}).
\]
Then $\Bmod_\lambda$ also has highest elementary divisor $e_{\varrho-\lambda}$, and so we get
\[
 (e_{\varrho-\lambda})=\Bmod_\lambda/\Bmod_{\lambda+1}.
\]}. Further, (6) shows that $\Gmod$ is divisible by \NFolio{22}{58}the quotient $\Amod/(e_\varrho)$; this quotient is a divisor of $\Amod$ of the same rank, so, by the definition of the fundamental module of $\Amod$, it is in turn divisible by $\Gmod$, and this proves the second formula in (5) as well.

Let $d$ be any determinant of order $\varrho$ from $\Amod$ that does not vanish identically. Then $d$ is divisible by the $\varrho$th determinantal divisor $d_\varrho$, and hence by $e_\varrho$; so we get $d\Gmod\zero{\Amod}$, and the argument above gives $\Gmod=\Amod/(d)$. What matters for what follows, though, is that this last representation of $\Gmod$ as a quotient can be proved without going back to the elementary divisors, and so holds more generally, as stated in

\medskip
\noindent\textbf{Theorem III.} \emph{If we take polynomials in several indeterminates as the integral quantities}\footnote{In fact, all the proof uses is that addition, subtraction, and multiplication of the integral quantities again give integral quantities, with the usual rules of calculation holding, so that they form a ring; and further, that in this ring a product vanishes only if a factor vanishes, so that the ring can be extended to a field by forming quotients (adjoining pairs of elements). No representation of the module by a basis is used, however, so (7) also holds, for example, with the domain of all algebraic integers as coefficients. (E. N.)}, \emph{the quotient representation still holds}:
\begin{equation}
 \Gmod=\Amod/(d),
\tag{7}
\end{equation}
\emph{where $d$ means any determinant of order $\varrho$ from $\Amod$ that does not vanish identically.}

First, it is clear that the concepts of rank, fundamental module, and module quotient---which now need not be a principal ideal---still apply under this extension, as does Theorem I, apart from its representation by a basis.

Let
\[
 a_1(\xi)=a_{11}\xi_1+\cdots+a_{1k}\xi_k;\ \ldots;\
 a_\varrho(\xi)=a_{\varrho1}\xi_1+\cdots+a_{\varrho k}\xi_k
\]
be $\varrho$ linearly independent linear forms from $\Amod$; in general they will not form a module basis. Label the indeterminates $\xi$ so that
\[
 d=|a_{ij}|\ne0;\qquad i,j=1,2,\ldots,\varrho.
\]
It follows that $\varrho$ linear forms of a special shape belong to $\Amod$:
\begin{equation}
 d\xi_\lambda+b_{\lambda,\varrho+1}\xi_{\varrho+1}+\cdots+b_{\lambda,k}\xi_k\zero{\Amod}
 \quad(\lambda=1,2,\ldots,\varrho).
\tag{8}
\end{equation}
But $\Amod$ cannot contain a linear form $c_{\varrho+1}\xi_{\varrho+1}+\cdots+c_k\xi_k$ depending only on $\xi_{\varrho+1}\ldots\xi_k$, for otherwise at least one determinant $d\cdot c_\sigma$ of order $(\varrho+1)$ would be nonzero.

Now as a divisor of $\Amod$ of the same rank, the quotient $\Amod/(d)$ is divisible by $\Gmod$; but the converse holds as well. For by definition, for every $g(\xi)\zero{\Gmod}$ we have:
\[
 c\cdot g(\xi)\zero{\Amod};\quad c\ne0
 \quad\text{and consequently}\quad d\cdot c\cdot g(\xi)\zero{\Amod}.
\]
But by (8) we have:
\[
 d\cdot g(\xi)\equiv g_{\varrho+1}\xi_{\varrho+1}+\cdots+g_k\xi_k\,(\Amod),
\]
so it follows that
\[
 c g_{\varrho+1}\xi_{\varrho+1}+\cdots+c g_k\xi_k\zero{\Amod}.
\]
\NFolio{22}{59}By what we just noted, $c\cdot g_{\varrho+1}=0,\ldots,c\cdot g_k=0$, and since $c\ne0$, we also have $g_{\varrho+1}=0,\ldots,g_k=0$, so that $d\cdot g(\xi)\zero{\Amod}$, which proves (7).

Note that $d\cdot g(\xi)\zero{\Amod}$ also follows directly from the fact that the two modules $(a_1(\xi),\ldots,a_\varrho(\xi))$ and $(g(\xi),a_1(\xi),\ldots,a_\varrho(\xi))$ have the same rank $\varrho$, so that---if we set $g(\xi)=c_1\xi_1+\cdots+c_k\xi_k$---the determinant of order $(\varrho+1)$
\[
\begin{vmatrix}
 a_1(\xi)&a_{11}&\cdots&a_{1\varrho}\\
 \vdots&\vdots&&\vdots\\
 a_\varrho(\xi)&a_{\varrho1}&\cdots&a_{\varrho\varrho}\\
 g(\xi)&c_1&\cdots&c_\varrho
\end{vmatrix}
\]
vanishes. But the proof given above recurs in \S~4, in connection with formula (30).

\section*{\S~2. Decomposition theorems for norms and modules.}

We are now back to modules of linear forms over rational integers or polynomials in one indeterminate with coefficients from $\mathsf{P}$.

\medskip
\noindent\textbf{Definition III.} \emph{If, as usual, we collect all the linear forms in $\xi$ that are congruent to one another \textup{modulo} $\Amod$ into a residue class, let the symbol $\Gmod\mid\Amod$ denote the system of residue classes of $\Gmod$ with respect to $\Amod$, that is, the system of all those residue classes modulo $\Amod$ that consist of elements of $\Gmod$. The norm of $\Gmod$ with respect to $\Amod$---written $\Norm(\Gmod\mid\Amod)$---is defined as the determinant of the transition substitution from $\Gmod$ to $\Amod$, that is, the determinant of the substitution that expresses any linearly independent module basis of $\Amod$ in terms of such a basis of the fundamental module $\Gmod$ of $\Amod$.}

From (1) and (3), and from the remark on Theorem II, we get, respectively:
\begin{equation}
 \Norm(\Gmod\mid\Amod)=e_1e_2\cdots e_\varrho=d_\varrho;
 \qquad
 \Gmod=\Amod/\bigl(\Norm(\Gmod\mid\Amod)\bigr).
\tag{9}
\end{equation}

It follows in the usual way from (1), (3), and (9) that $\Norm(\Gmod\mid\Amod)$, in the \NFolio{22}{60}case of rational integers, gives the number of residue classes of $\Gmod$ with respect to $\Amod$, while in the case of polynomials in one indeterminate---where the number of residue classes is in general infinite---the degree of $\Norm(\Gmod\mid\Amod)$ equals the \emph{number of linearly independent residue classes over $\mathsf{P}$}. If $\Bmod$ is a divisor of $\Amod$ of the same rank, then along with a representative of any such residue class $\Bmod$ contains all the elements of that class, so it comes from $\Amod$ by adjoining finitely many residue classes or their linear combinations. It follows at once:

\medskip
\noindent\textbf{Theorem IV.} \emph{If $\Bmod$ is a divisor of $\Amod$ of the same rank, so that their fundamental modules agree, and if, in addition, $\Norm(\Gmod\mid\Bmod)=\Norm(\Gmod\mid\Amod)$, then $\Bmod=\Amod$ as well.}

The connection between decomposing norms and decomposing modules is given by the following theorem:

\medskip
\noindent\textbf{Theorem V.} \emph{Suppose}
\begin{equation}
 \Norm(\Gmod\mid\Amod)=r\cdot s,\qquad (r,s)=1;
\tag{10}
\end{equation}
\emph{then there is one and only one module $\Rmod$, and likewise one and only one module $\Smod$, both divisors of $\Amod$ of the same rank, such that}
\[
 r=\Norm(\Gmod\mid\Rmod)\Sic{164},\qquad s=\Norm(\Gmod\mid\Smod).
\]
\emph{$\Rmod$ and $\Smod$ are defined as}
\[
 \Rmod=\Amod/(s);\qquad \Smod=\Amod/(r),
\]
\emph{and $\Amod$ is the least common multiple of $\Rmod$ and $\Smod$.}\footnote{The least common multiple $[\Rmod,\Smod]$ is meant in the sense of modules: the set of all linear forms divisible by both $\Rmod$ and $\Smod$. Similarly, the greatest common divisor $(\Rmod,\Smod)$ means, in the sense of modules, the set of all linear forms expressible as the sum of an element of $\Rmod$ and an element of $\Smod$.} \emph{If we set $r_\varrho=(r,e_\varrho)$ and $s_\varrho=(s,e_\varrho)$, the following reciprocal relations hold:}
\begin{equation}
 (s_\varrho)=\Amod/\Rmod\Sic{165};\quad \Rmod=\Amod/(s_\varrho);
 \qquad
 (r_\varrho)=\Amod/\Smod;\quad \Smod=\Amod/(r_\varrho).
\tag{11}
\end{equation}

For if we set, in general, $r_i=(r,e_i)$, $s_i=(s,e_i)$, then (9) and (10) give:
\[
 (r_i,s_i)=1;\qquad e_i=r_is_i;\qquad r=r_1\cdots r_\varrho;\qquad s=s_1\cdots s_\varrho,
\]
and each $r_i$ divides the next $r_{i+1}$, and each $s_i$ the next $s_{i+1}$. So if we set
\[
 \Rmod=(r_1\eta_1,\ldots,r_\varrho\eta_\varrho);\qquad
 \Smod=(s_1\eta_1,\ldots,s_\varrho\eta_\varrho),
\]
then $\Rmod$ and $\Smod$ are divisors of $\Amod$ of the same rank. Since $r_i$ and $s_i$ are coprime, $\Amod$ is the least common multiple of $\Rmod$ and $\Smod$, and we also have:
\[
 \Norm(\Gmod\mid\Rmod)=r_1\cdots r_\varrho=r;\qquad
 \Norm(\Gmod\mid\Smod)=s_1\cdots s_\varrho=s.
\]
\NFolio{22}{61}Further,
\[
 s_\varrho\Rmod\zero{\Amod};\qquad r_\varrho\Smod\zero{\Amod}.
\]
From $c\Rmod\zero{\Amod}$ it follows that $cr_\varrho\eta_\varrho\zero{\Amod}$ and thus $c\zero{(s_\varrho)}$; this proves $(s_\varrho)=\Amod/\Rmod$ and, similarly, $(r_\varrho)=\Amod/\Smod$. Further, from
\[
 b(\eta)=b_1\eta_1+\cdots+b_\varrho\eta_\varrho\zero{\Amod/(s_\varrho)}
\]
it follows, since every $r_i$ is coprime to $s_\varrho$, that $b_i\zero{(r_i)}$, and so $\Rmod=\Amod/(s_\varrho)$ and similarly $\Smod=\Amod/(r_\varrho)$. This proves the reciprocal relations (11), which reduce to (5) in the special case $r=1$.

We still have to show that $\Rmod$ and $\Smod$ are \emph{uniquely determined}. Let $\overline{\Rmod}$ and $\overline{\Smod}$ be modules satisfying the conditions of Theorem V, and let $\bar r_i$ and $\bar s_i$ be their elementary divisors. Since $\bar r_i$ and $\bar s_i$ divide $e_i$, it follows from
\[
 r=\bar r_1\cdots\bar r_\varrho,
 \qquad
 s=\bar s_1\cdots\bar s_\varrho,
 \qquad
 (\bar r_i,\bar s_i)=1
\]
that
\[
 e_i=\bar r_i\bar s_i,
 \qquad
 \bar r_i=(r,e_i)=r_i,
 \qquad
 \bar s_i=(s,e_i)=s_i
\]
as well. Thus $\overline{\Rmod}$ and $\overline{\Smod}$ agree with $\Rmod$ and $\Smod$ in their elementary divisors and fundamental module. Now if we introduce new indeterminates $\zeta$ by a unimodular substitution $\eta=Q(\zeta)$, we get:
\[
 \overline{\Rmod}=(r_1\zeta_1,\ldots,r_\varrho\zeta_\varrho);
\]

\[
 \Amod=\bigl(r_1s_1(q_{11}\zeta_1+\cdots+q_{1\varrho}\zeta_\varrho),\ldots,
 r_\varrho s_\varrho(q_{\varrho1}\zeta_1+\cdots+q_{\varrho\varrho}\zeta_\varrho)\bigr).
\]
From $\Amod\zero{\overline{\Rmod}}$ it then follows that
\[
 r_i s_i(q_{i1}\zeta_1+\cdots+q_{i\varrho}\zeta_\varrho)\zero{\overline{\Rmod}},
\]
so $r_is_iq_{ij}\zero{(r_j)}$. Since $(r,s)=1$, this gives $r_iq_{ij}\zero{(r_j)}$, or $\Rmod\zero{\overline{\Rmod}}$. But since $\Norm(\Gmod\mid\Rmod)=\Norm(\Gmod\mid\overline{\Rmod})$, Theorem IV gives $\Rmod=\overline{\Rmod}$, and similarly $\Smod=\overline{\Smod}$, which proves Theorem V \emph{in all its parts}.

\section*{\S~3. Ideals of polynomials.}

Let $\overline{\mideal}$ be an \emph{ideal of polynomials} in the $n$ indeterminates $y_1\ldots y_n$, with coefficients in an arbitrary, abstractly defined field $\mathsf{P}$; that is, along with $\Phi_1(y)$ and $\Phi_2(y)$, $\overline{\mideal}$ contains their difference $\Phi_1(y)-\Phi_2(y)$, and along with $\Phi(y)$, it contains $A(y)\cdot\Phi(y)$, where $A(y)$ is an arbitrary polynomial with coefficients in $\mathsf{P}$\footnote{The term ``ideal'', which follows from the concept itself, rather than ``module'' or ``module of forms'', formerly in general use, proves necessary here if only to distinguish these ideals from modules of linear forms. (E. N.)}.

Subject the $y$ to a transformation with indeterminates as coefficients,
\begin{equation}
 y=U(x);\quad \text{for instance}\quad
 \begin{cases}
 y_1=x_1,\\
 y_2=u_{21}x_1+x_2,\\
 \vdots\\
 y_n=u_{n1}x_1+\cdots+u_{n,n-1}x_{n-1}+x_n,
 \end{cases}
\tag{12}
\end{equation}
and \NFolio{22}{62}adjoin the indeterminates $u_{\mu\nu}$ to the coefficient domain of the polynomials, which thus becomes a field $\mathsf{P}(u)$. Under this adjunction let $\overline{\mideal}$ pass into $\overline{\mideal}_{(u)}$; so besides the polynomials $\Phi_\lambda(y)$ from $\overline{\mideal}$, $\overline{\mideal}_{(u)}$ also contains all linear combinations $\sum \alpha_\lambda(u)\Phi_\lambda(y)$ of any finite number of the $\Phi_\lambda$, where the $\alpha_\lambda(u)$ are rational functions of the $u_{\mu\nu}$ with coefficients from $\mathsf{P}$. The $\alpha_\lambda(u)$ may, after multiplication by a suitable polynomial in $u$, be taken without loss of generality to be power products in $u$. Thus
\begin{equation}
 \sum \alpha_\lambda(u)\Phi_\lambda(y)\zero{\overline{\mideal}_{(u)}}\Sic{168};
 \qquad
 \Phi_\lambda(y)\zero{\overline{\mideal}}\quad\text{and conversely}.
\tag{13}
\end{equation}
Under (12), $\overline{\mideal}_{(u)}$ passes into an ideal $\mideal$ of polynomials in $x_1\ldots x_n$, with coefficients from $\mathsf{P}(u)$:
\begin{equation}
 \overline{\mideal}_{(u)}=\mideal\quad \text{by means of}\quad y=U(x).
\tag{14}
\end{equation}
Combining relations (14) and (13) gives the following:
\begin{equation}
 \text{From } F(x)\zero{\mideal};\quad
 F(x)=\Phi(y)=\sum \alpha_\lambda(u)\Phi_\lambda(y)=\sum \alpha_\lambda(u)F_\lambda(x)
 \text{ follows } F_\lambda(x)\zero{\overline{\mideal}};
\tag{15}
\end{equation}
conversely, (14) and (15) give back (13).

\medskip
\noindent\textbf{Definition IV.} \emph{Ideals $\mideal$ of polynomials in $x_1\ldots x_n$ with coefficients from $\mathsf{P}(u)$ that satisfy relations (15), and thus arise from $\overline{\mideal}_{(u)}$ by means of $y=U(x)$, are called transformed ideals.}

Transformed ideals are distinguished by the existence of regular polynomials; \emph{a polynomial of degree $r$ is called regular with respect to $x_i$ if it contains the term $x_i^r$ with nonzero coefficient}; we see that the polynomials $F_\lambda(x)$ are regular with respect to $x_1$. What matters in what follows will be to view these transformed ideals as modules of linear forms in certain power products of the $x$. For this we need to define the concept of a fundamental ideal, which will later become the fundamental module. First, we give some notation that we will keep throughout:

\medskip
\noindent\textbf{Notation.} \emph{Throughout, $F^{(i)},f^{(i)},a^{(i)},\ldots$ denote polynomials in the $x$ that do not involve $x_1 \ldots x_{i-1}$.}

\medskip
\noindent\textbf{Definition V.} \emph{For each ideal $\mideal$, $n$ fundamental ideals $\gideal_0,\gideal_1,\ldots,\gideal_{n-1}$ are defined by the following rule: the fundamental ideal of the $(i-1)$th stage $\gideal_{i-1}$ contains all and only those polynomials $G(x)$ for which there is a polynomial $b^{(i)}$---in general varying with $G(x)$---such that}
\begin{equation}
 b^{(i)}G(x)\zero{\mideal};\qquad b^{(i)}\ne0.
\tag{16}
\end{equation}

That the $\gideal$ are indeed ideals follows by exactly the argument for the module property of $\Gmod$ after formula (4), of which (16) is the \NFolio{22}{63}analogue. $\gideal_i$ is \emph{divisible by} $\gideal_{i-1}$, since every polynomial $b^{(i+1)}$ is also a $b^{(i)}$.

For the fundamental ideals we have:

\medskip
\noindent\textbf{Theorem VI.} \emph{The fundamental ideals of transformed ideals are transformed ideals}\footnote{Theorem VI is not used until \S~7.}.

The proof rests on a well-known \emph{theorem of Dedekind and Mertens}\footnote{Dedekind: Über einen arithmetischen Satz von Gauß, Mitt. d. deutsch. math. Ges. zu Prag 1892. F. Mertens: Über einen algebraischen Satz, Ber. d. Ak. d. Wissensch. Wien 101 (1892), pp. 1560--1566. --- Kronecker's extension of Gauss's theorem to polynomials with indeterminate coefficients is an immediate consequence of this theorem.}: \emph{Let $a$ and $b$ be indeterminates, and set}
\[
 \sum a_{i_1\ldots i_s}z_1^{i_1}\cdots z_s^{i_s}\cdot
 \sum b_{j_1\ldots j_s}z_1^{j_1}\cdots z_s^{j_s}
 =
 \sum c(a,b)_{k_1\ldots k_s}z_1^{k_1}\ldots z_s^{k_s},
\]

\[
 \sum i\leqq \nu,
 \qquad
 \sum j\leqq \mu,
 \qquad
 \sum k\leqq \nu+\mu.
\]
\emph{Let $\Amod,\Bmod,\mathfrak C$ be the modules generated over the rational integers by the $a,b,c$, respectively. Then there is an exponent $q$ such that the following identity holds:}
\begin{equation}
 \Amod^q\Bmod=\Amod^{q-1}\mathfrak C.
\tag{17}
\end{equation}
Here $\Amod^q$ consists of the power products of degree $q$ in the $a$ and their linear combinations with integer coefficients.

To prove Theorem VI, set
\begin{equation}
\begin{cases}
 G(x)=\Gamma(y)=\sum \alpha_\lambda(u)\Gamma_\lambda(y)=\sum \alpha_\lambda(u)G_\lambda(x),\\
 b^{(i)}(x)=\varphi(y)=\sum \beta_\mu(u)\varphi_\mu(y),
\end{cases}
\tag{18}
\end{equation}
where the $\alpha_\lambda(u)$ and $\beta_\mu(u)$ are power products in the $u$. Then (16), (14), and (18) give
\begin{equation}
 \sum\beta_\mu(u)\varphi_\mu(y)\cdot
 \sum\alpha_\lambda(u)\Gamma_\lambda(y)\zero{\overline{\mideal}_{(u)}};
 \qquad
 \sum\beta_\mu(u)\varphi_\mu(y)\ne0.
\tag{19}
\end{equation}
On the left is the product of two polynomials in $u$, whose coefficients are the polynomials $\varphi_\mu(y)$ and $\Gamma_\lambda(y)$; by the right-hand side of (19) the coefficients of the product polynomial in $u$ are polynomials from $\overline{\mideal}$. So if we replace the $a,b,c$ in (17) by these polynomials in $y$, we get
\[
 \left\{\sum\beta_\mu(u)\varphi_\mu(y)\right\}^q\Sic{169}\cdot \Gamma_\lambda(y)\Sic{170}\zero{\overline{\mideal}_{(u)}},
\]
which by (18) is equivalent to
\begin{equation}
 b^{(i)}(x)^q\cdot G_\lambda(x)\zero{\mideal};
 \qquad
 G_\lambda(x)\zero{\gideal_{i-1}}.
\tag{20}
\end{equation}
Relations (16), (18), and (20) show that the \emph{fundamental ideals $\gideal_{i-1}$ are indeed transformed ideals}.

\section*{\S~4. Connection between ideals of polynomials and modules of linear forms.}

To view an ideal $\mideal$ \NFolio{22}{64}of polynomials, always assumed to be transformed, as a module $\Mmod_{i-1}$ $(i=1\ldots n)$ of linear forms, we take the individual polynomials $F(x)$ as linear forms in the power products $\xi_\lambda$ of $x_1\ldots x_{i-1}$:
\[
 F(x)=\sum a^{(i)}_\lambda\xi_\lambda,
\]
where by the notation of \S~3 the $a^{(i)}_\lambda$ are polynomials in $x_i\ldots x_n$. The definition of an ideal shows at once that $\Mmod_{i-1}$ is a module over these integral quantities $a^{(i)}, b^{(i)},\ldots$; and since the infinitely many power products $\xi$ of the $x_1\ldots x_{i-1}$ occur only \emph{linearly}, their linear independence lets them play the role of indeterminates for $\Mmod_{i-1}$. Each module $\Mmod_{i-1}$ contains infinitely many indeterminates $\xi$, but only finitely many indeterminates occur in each individual linear form. We will likewise view each fundamental ideal $\gideal_{i-1}$ as a module of linear forms $\Gmod_{i-1}$, where the indeterminates are again the power products of $x_1\ldots x_{i-1}$. For $i=1$ there is only \emph{one} indeterminate $\xi_0$, which corresponds to the unit.

What everything that follows rests on is that, despite these infinitely many indeterminates $\xi$, we can restrict ourselves to modules of linear forms in finitely many indeterminates, by the following theorem:

\medskip
\noindent\textbf{Theorem VII.} \emph{The system of residue classes $\Gmod_{i-1}\mid \Mmod_{i-1}$ is isomorphic to a system of residue classes $\Gmod^*_{i-1}\mid \Mmod^*_{i-1}$, where $\Mmod^*_{i-1}$ is a module in finitely many indeterminates and $\Gmod^*_{i-1}$ is its fundamental module. The module $\Mmod_{i-1}$ has---after adjoining $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$---only finitely many elementary divisors different from $1$, namely the elementary divisors of $\Mmod^*_{i-1}$ different from $1$.}

Here the elementary divisors of $\Mmod_{i-1}$ are to be defined as in note~\textsuperscript{8)}.\par The isomorphism in Theorem VII rests on

\medskip
\noindent\textbf{Definition V.} \emph{Two systems of residue classes are called isomorphic if they can be put in one-to-one correspondence in such a way that the difference of two classes is matched with the difference of the corresponding classes, and the product of a class by an integral quantity with the product of the corresponding class by that same integral quantity.}

The proof of Theorem VII is by \emph{mathematical induction}. For $i=1$, Theorem VII is obviously true; for $\Mmod_0$ is a module of linear forms in \emph{one} indeterminate $\xi_0$, \NFolio{22}{65}which corresponds to the power product of degree zero in the $x$, that is, to the unit; the integral quantities are all polynomials in $x_1\ldots x_n$. The fundamental ideal $\gideal_0$ is the unit ideal consisting of all polynomials in $x_1\ldots x_n$, so $\Gmod_0$ is the module $(\xi_0)$, the fundamental module of $\Mmod_0$, and here $\Gmod^*_0\mid\Mmod^*_0$ coincides with $\Gmod_0\mid\Mmod_0$. Finally, $\Mmod_0$, being of rank $1$, can have at most one elementary divisor different from $1$.

First we pass from $i=1$ to $i=2$, so that what we learn here about the structure of $\Gmod_1\mid\Mmod_1$ can guide the induction step in general. For this, we first show that a \emph{system of representatives of bounded degree in $x_1$} may be chosen for $\Gmod_0\mid\Mmod_0$; then, since $\gideal_1$ is divisible by $\gideal_0$, this will give the finitely many indeterminates of $\Gmod^*_1$.

By \S~3, $\mideal$, as a transformed ideal, has at least one polynomial regular in $x_1$, say $C^{(1)}(x)$ of degree $k$; thus $\Mmod_0$ contains the linear form $C^{(1)}\xi_0$. Because $C^{(1)}(x)$ is regular, every polynomial $H(x)$ can be represented as follows:
\begin{equation}
 H(x)\equiv b^{(2)}_0+b^{(2)}_1x_1+\cdots+b^{(2)}_{k-1}x_1^{k-1}\quad (C^{(1)}(x)).
\tag{21}
\end{equation}
So, since $C^{(1)}\xi_0$ belongs to $\Mmod_0$, we can indeed choose a system of representatives for $\Gmod_0\mid\Mmod_0$ that does not reach degree $k$ in $x_1$.

Now if in particular, for the polynomials $G(x)$ from $\gideal_1$ and $F(x)$ from $\mideal$, we set
\begin{equation}
 \left\{\begin{aligned}
 G(x)&\equiv g^{(2)}_0+g^{(2)}_1x_1+\cdots+g^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),\\
 F(x)&\equiv a^{(2)}_0+a^{(2)}_1x_1+\cdots+a^{(2)}_{k-1}x_1^{k-1} &&(C^{(1)}(x)),
 \end{aligned}\right.
\tag{22}
\end{equation}
and if $\Gmod^*_1$ denotes the system of all linear forms $g(\xi)=g^{(2)}_0\xi_0+\cdots+g^{(2)}_{k-1}\xi_{k-1}$, and $\Mmod^*_1$ correspondingly the system of linear forms $a(\xi)=a^{(2)}_0\xi_0+\cdots+a^{(2)}_{k-1}\xi_{k-1}$, then it follows from the ideal property of $\gideal_1$ and $\mideal$ that $\Gmod^*_1$ \emph{and} $\Mmod^*_1$ \emph{are modules of linear forms in} $\xi_0\ldots\xi_{k-1}$ over the integral quantities $b^{(2)}, c^{(2)}\ldots$. Likewise, the principal ideal generated by $C^{(1)}(x)$ gives a module over these integral quantities:
\[
 \mathfrak C_1=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\]
where we set $\zeta_\nu=x_1^\nu C^{(1)}(x)$. The $\zeta_\nu$ \emph{are linearly independent over these integral quantities $b^{(2)}, c^{(2)},\ldots$, both of one another and of the finitely many} $\xi$. Since $\mathfrak C_1$ is divisible by $\Mmod_1$ and hence by $\Gmod_1$, $\Gmod^*_1$ is also divisible by $\Gmod_1$, and $\Mmod^*_1$ by $\Mmod_1$. So taking (22) into account, we get:
\begin{equation}
 \Gmod_1=(\Gmod^*_1,\mathfrak C_1);\qquad
 \Mmod_1=(\Mmod^*_1,\mathfrak C_1).
\tag{23}
\end{equation}

From (23) \NFolio{22}{66}and the linear independence of the $\xi$ and $\zeta$, we get Theorem VII for $i=2$ as follows. Since $\mathfrak C_1$ is divisible by $\Mmod_1$, we first get $\Gmod_1\mid\Mmod_1=\Gmod^*_1\mid\Mmod_1$. To prove the isomorphism with $\Gmod^*_1\mid\Mmod^*_1$, let a system of representatives of $\Gmod^*_1\mid\Mmod^*_1$ be given by certain linear forms $g^*(\xi)$ from $\Gmod^*_1$. By the linear independence of the $\xi$ and $\zeta$, it now follows from $g^*(\xi)\equiv 0(\Mmod_1)$ that $g^*(\xi)\equiv 0(\Mmod^*_1)$ as well; thus the $g^*(\xi)$ are also incongruent modulo $\Mmod_1$ and form a system of representatives of $\Gmod^*_1\mid\Mmod_1$; and the \emph{correspondence from} $\Gmod^*_1\mid\Mmod_1$ \emph{to} $\Gmod^*_1\mid\Mmod^*_1$ given by this system of representatives \emph{is an isomorphism} by Definition V.

In exactly the same way we get:\par From $b^{(2)}g(\xi)\equiv0(\Mmod_1)$ with $b^{(2)}\ne0$ it follows that $b^{(2)}g(\xi)\equiv0(\Mmod^*_1)$, with $b^{(2)}\ne0$.\par\noindent Since the condition is satisfied by all $g(\xi)$ from $\Gmod^*_1$ and only by these---for by (23) $\Gmod^*_1$ consists of all polynomials of the fundamental ideal $\gideal_1$ that are at the same time linear forms in $\xi$---this characterizes $\Gmod^*_1$ as the fundamental module of $\Mmod^*_1$.

Finally, if we adjoin $x_3\ldots x_n$ to $\mathsf{P}(u)$, we get:
\begin{equation}
\left\{\begin{aligned}
 \Gmod^*_1&=(\eta_1\ldots\eta_\rho);&
 \Mmod^*_1&=(e_1\eta_1,\ldots,e_\rho\eta_\rho),\\
 \Gmod_1&=(\eta_\rho\ldots\eta_1,\zeta_0\ldots\zeta_\nu\ldots);&
 \Mmod_1&=(e_\rho\eta_\rho,\ldots,e_1\eta_1,\zeta_0\ldots\zeta_\nu\ldots),
\end{aligned}\right.
\tag{24}
\end{equation}
and thus:
\[
 (e_\rho)=\Mmod_1/\Gmod_1=\Mmod_1/(\Mmod_1,\eta_\rho),\qquad
 (e_{\rho-1})=(\Mmod_1,\eta_\rho)/\Gmod_1\quad\hbox{etc.}
\]
Taking note~\textsuperscript{8)} into account, this identifies $e_\rho,e_{\rho-1},\ldots,e_1,1,\ldots,1,\ldots$ as the elementary divisors of $\Mmod_1$.\par For $i=2$, then, \emph{Theorem} VII \emph{is proved in all its parts}.

Note that (22) and (23) use only the fact that $C^{(1)}(x)$ is regular in $x_1$. These formulas and the arguments based on them that lead to Theorem VII thus still hold when, in place of (12), we start from the special transformation
\begin{equation}
 y_1=x_1;\quad y_2=u_{21}x_1+z_2;\quad\ldots;\quad y_n=u_{n1}x_1+z_n,
\tag{25}
\end{equation}
which gives (12) again when composed with
\begin{equation}
\left\{\begin{array}{l}
 z=U_1(x)\quad\hbox{or}\\[2mm]
 z_2=x_2;\quad z_3=u_{32}x_2+x_3;\quad\ldots;\quad z_n=u_{n2}x_2+\cdots+u_{n,n-1}x_{n-1}+x_n.
\end{array}\right.
\tag{26}
\end{equation}
If $\overline{\mideal}_{(u)}$ passes into $\widetilde{\mideal}$ under (25), and $\widetilde{\gideal}_1,\widetilde{\Gmod}_1\ldots$ have the same meaning for $\widetilde{\mideal}$ as $\gideal_1,\Gmod_1\ldots$ have for $\mideal$, then we have
\begin{equation}
 \widetilde{\Gmod}_1=(\widetilde{\Gmod}^{*}_1,\widetilde{\mathfrak C}_1);\qquad
 \widetilde{\Mmod}_1=(\widetilde{\Mmod}^{*}_1,\widetilde{\mathfrak C}_1).
\tag{27}
\end{equation}

Thus what \emph{gives} (27) \emph{from} (23) \emph{is simply the inverse of} (26). For this obviously holds for $\mideal$ and $C^{(1)}(x)$, and so for $\widetilde{\mathfrak C}_1$ and $\widetilde\Mmod_1$ as well. But it holds also for $\gideal_1$, since
\[
 b^{(2)}(x)G(x)\equiv0(\mideal),\quad b^{(2)}\ne0\quad\hbox{and}\quad
 \qquad
 \widetilde b^{(2)}(z)\widetilde G(x,z)\equiv0(\widetilde\mideal),\quad \widetilde b^{(2)}\ne0
\]
are, under $z=U_1(x)$, \NFolio{22}{67}equivalent. Thus $\widetilde\gideal_1=\gideal_1$ under (26); hence also $\widetilde\Gmod_1=\Gmod_1$, and so, by the definition given in (22) for $\Gmod_1^*$ and $\Mmod_1^*$, the same holds for $\widetilde\Gmod_1^*$ and $\widetilde\Mmod_1^*$, and thus for the whole representation (27).

For the \emph{general induction step}, let us make the following \emph{assumptions}:
\begin{equation}
\left\{\begin{aligned}
 \Gmod_{i-1}&=(\Gmod_{i-1}^*,\mathfrak C_{i-1}),&
 \Mmod_{i-1}&=(\Mmod_{i-1}^*,\mathfrak C_{i-1}),\\
 \mathfrak C_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\nu,\ldots),
\end{aligned}\right.
\tag{28}
\end{equation}
where $\Gmod^*_{i-1}$ and $\Mmod^*_{i-1}$ are modules---over the integral quantities $b^{(i)},c^{(i)},\ldots$---of linear forms in finitely many indeterminates $\xi$, certain power products of $x_1,\ldots,x_{i-1}$, and where the $\zeta$ are linearly independent both of one another and of the $\xi$ over these integral quantities. A representation corresponding to (28), and the linear independence of the $\xi$ and $\zeta$, are also to hold if, instead of (12), we start from the special transformation
\begin{equation}
\begin{aligned}
 y_1&=x_1;\quad \ldots;\quad y_{i-1}=u_{i-1,1}x_1+\cdots+x_{i-1};\\
 y_i&=u_{i,1}x_1+\cdots+u_{i,i-1}x_{i-1}+z_i;\quad\ldots;\quad
 y_n=u_{n,1}x_1+\cdots+u_{n,i-1}x_{i-1}+z_n,
\end{aligned}
\tag{29}
\end{equation}
which can be composed to give (12) by means of
\[
 z=U_{i-1}(x)\quad\hbox{or}\quad
 z_i=x_i;\quad z_{i+1}=u_{i+1,i}x_i+x_{i+1};\quad\ldots;\quad
 z_n=u_{n,i}x_i+\cdots+u_{n,n-1}x_{n-1}+x_n;
\]
more precisely, this special representation is to come from (28) simply by inverting $z=U_{i-1}(x)$.''

From assumptions (28) and the linear independence of the $\xi$ and $\zeta$ we get the isomorphism of $\Gmod_{i-1}\mid\Mmod_{i-1}$ with $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ by matching them with the same system of representatives, by exactly the same reasoning as after (23); in the same way, it follows that $\Gmod^*_{i-1}$ is the fundamental module of $\Mmod^*_{i-1}$ and that $\Mmod_{i-1}$ has only finitely many elementary divisors different from 1, namely those elementary divisors of $\Mmod^*_{i-1}$ that are different from 1.

To \emph{carry out the induction step}, we first have to show again that a \emph{system of representatives of bounded degree in $x_i$} can be chosen for $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, and hence also for $\Gmod_{i-1}\mid\Mmod_{i-1}$. This follows from the quotient representation proved in (7), Theorem III:
\begin{equation}
 \Gmod^*_{i-1}=\Mmod^*_{i-1}/(C^{(i)}),
\tag{30}
\end{equation}
where $C^{(i)}$ is any determinant of order $\rho$ from $\Mmod^*_{i-1}$ that does not vanish identically, and $\rho$ is the rank of $\Mmod^*_{i-1}$. The part of the assumptions concerning the special transformation (29) shows that $C^{(i)}$ \emph{can always be taken to be regular with respect to $x_i$}. Indeed, \NFolio{22}{68}by those assumptions the module corresponding to $\Mmod^*_{i-1}$, namely $\widetilde\Mmod^*_{i-1}$, has the same rank; so if $\widetilde C^{(i)}$ is any determinant of order $\rho$ from $\widetilde\Mmod^*_{i-1}$ that does not vanish identically and that becomes a regular $C^{(i)}$ under $z=U_{i-1}(x)$, then by the assumption $C^{(i)}$ is a determinant of order $\rho$ from $\Mmod^*_{i-1}$.

The existence of $C^{(i)}$, as in (8), shows that, with a suitable numbering of the $\xi$, $\rho$ linear forms of the special shape
\[
 L_\lambda(\xi)=C^{(i)}\xi_\lambda+c^{(i)}_{\lambda,1}\xi_{\rho+1}+\cdots+c^{(i)}_{\lambda,s-\rho}\xi_s
 \qquad(\lambda=1\ldots\rho)
\]
belong to $\Mmod^*_{i-1}$. Now every linear form in $\xi$ can be brought to the form
\begin{equation}
 H(\xi)\equiv a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\tag{31}
\end{equation}
where $a^{(i)}_1\ldots a^{(i)}_\rho$ have bounded degree in $x_i$, not reaching the degree $k$ of $C^{(i)}$. This representation is \emph{unique}; for from
\[
 a^{(i)}_1\xi_1+\cdots+a^{(i)}_\rho\xi_\rho+b^{(i)}_1\xi_{\rho+1}+\cdots+b^{(i)}_{s-\rho}\xi_s\equiv0\quad (L_1(\xi),\ldots,L_\rho(\xi)),
\]
by comparing coefficients of $\xi_1\ldots\xi_\rho$ and taking the degrees in $x_i$ into account, we find that all the $a^{(i)}$ and $b^{(i)}$ vanish identically.

Now suppose in particular that
\[
 H(\xi)\equiv0(\Gmod^*_{i-1})\Sic{171};\qquad\hbox{hence}\qquad C^{(i)}H(\xi)\equiv0(\Mmod^*_{i-1})\quad\hbox{by (30).}
\]
As in the proof of Theorem III, it follows that
\[
 C^{(i)}H(\xi)\equiv\sum_{\tau=1}^{s-\rho}\{C^{(i)}b^{(i)}_\tau-\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\}\xi_{\rho+\tau}
 \equiv0(\Mmod^*_{i-1}).
\]
Hence, since the coefficients of $\xi_{\rho+1}\ldots\xi_s$ must vanish, as in Theorem III, we get
\[
 C^{(i)}b^{(i)}_\tau=\sum_\lambda a^{(i)}_\lambda c^{(i)}_{\lambda,\tau}\qquad(\tau=1\ldots s-\rho),
\]
from which it follows that the $b^{(i)}_\tau$ too have bounded degree, not reaching the maximum degree of the $c^{(i)}_{\lambda,\tau}$. The \emph{existence of a system of representatives of bounded degree in $x_i$} for $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, that is, for $\Gmod_{i-1}\mid\Mmod_{i-1}$, whose degree does not reach a certain fixed $r$, is thus \emph{proved}.

Now denote by $\vartheta_1\ldots\vartheta_t$ the finitely many power products
\[
 x_i^\alpha\xi_\lambda\quad(\alpha=0,1,\ldots,k-1;\ \lambda=1,2,\ldots,\rho),\qquad
 x_i^\beta\xi_{\rho+\tau}\quad(\beta=0,1,\ldots,r-1;\ \tau=1,2,\ldots,s-\rho),
\]
and arrange the countably infinitely many expressions
\[
 x_i^\gamma L_\lambda\quad(\gamma=0,1\ldots\text{ in inf.}\ldots;\ \lambda=1,2,\ldots,\rho),
 \qquad
 x_i^\gamma\zeta_\nu\quad(\gamma,
\nu=0,1\ldots
\text{ in inf.}\ldots)
\]
in a single infinite sequence $\omega_0,\omega_1,\ldots,\omega_\mu\ldots$. Then the $\vartheta$ \emph{and} $\omega$ \emph{are linearly independent, both within each family and between the two families}, \emph{over the integral quantities} $b^{(i+1)},c^{(i+1)},\ldots$. For from
\[
 \sum c^{(i+1)}_{\alpha\lambda} x_i^\alpha\xi_\lambda+
 \sum c^{(i+1)}_{\beta\tau} x_i^\beta\xi_{\rho+\tau}+
 \sum d^{(i+1)}_{\gamma\lambda} x_i^\gamma L_\lambda(\xi)+
 \sum e^{(i+1)}_{\gamma\nu}x_i^\gamma\zeta_\nu=0,
\]
with each sum running over \NFolio{22}{69}finitely many terms, it follows, by the assumed linear independence of the $\xi$ and $\zeta$ and of the $\zeta$ among themselves over the integral quantities $b^{(i)},\ldots$, that all the $e^{(i+1)}_{\gamma\nu}$ vanish. The uniqueness of the representation (31) then gives the vanishing of the $c^{(i+1)}_{\alpha\lambda}$ and the $c^{(i+1)}_{\beta\tau}$, and from this, finally, the linear independence of the $L_\lambda(\xi)$ gives the vanishing of the $d^{(i+1)}_{\gamma\lambda}$.

If we now view the module $(\mathfrak C_{i-1},L_1(\xi),\ldots,L_\rho(\xi))$ as a module $\mathfrak C_i$ over the integral quantities $b^{(i+1)}$, then $\mathfrak C_i$ is divisible by $\Mmod_i$, since $\mathfrak C_{i-1},L_1(\xi)\ldots L_\rho(\xi)$ are divisible by $\Mmod_{i-1}$, and we have
\[
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\]
Thus for every $H(x)\equiv0(\gideal_{i-1})$, by (28), (31), and what was proved above, we have
\[
 H(x)\equiv b^{(i+1)}_1\Sic{172}\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i)
\]
as a module equation over the integral quantities $b^{(i+1)},c^{(i+1)}$. Now $\gideal_i$ is divisible by $\gideal_{i-1}$, and $\mideal$ is divisible by $\gideal_i$; so if, in particular, for each $G(x)$ from $\Gmod_i$ and each $F(x)$ from $\Mmod_i$ we set
\[
 G(x)\equiv g^{(i+1)}_1\vartheta_1+\cdots+g^{(i+1)}_t\vartheta_t\quad(\mathfrak C_i),
 \qquad
 F(x)\equiv a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\Sic{173}\vartheta_t\quad(\mathfrak C_i),
\]
and if the module consisting of all $g(\vartheta)$ is denoted by $\Gmod_i^*$ and that consisting of all $a(\vartheta)$ by $\Mmod_i^*$, then exactly the arguments that led to (23) give
\begin{equation}
 \Gmod_i=(\Gmod_i^*,\mathfrak C_i);\qquad
 \Mmod_i=(\Mmod_i^*,\mathfrak C_i);\qquad
 \mathfrak C_i=(\omega_0,\omega_1,\ldots,\omega_\mu\ldots).
\tag{32}
\end{equation}
In deriving (32) we again used only that $C^{(i)}$ is regular in $x_i$, so the whole argument still holds if we start from the special transformation (29) with the index increased by one. And exactly the same reasoning as after (27) shows that this special representation comes from (32) simply by inverting $z=U_i(x)$.

This proves all the assumptions (28) and so on for the general induction step with the index increased by one, and since, as shown there, Theorem VII follows at once from these assumptions, \emph{Theorem} VII \emph{is thus proved in general}. At the same time this shows that the arbitrariness \NFolio{22}{70}in $\Gmod^*_{i-1},\Mmod^*_{i-1}$ due to the arbitrary choice of the $C^{(i)}$ is removed again by the isomorphism of the system of residue classes $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$.

If, in particular, the field $\mathsf{P}$ taken in \S~3 as the coefficient domain has characteristic zero---that is, if the prime field contained in $\mathsf{P}$ and derived from the unit is of the same type as the rational numbers---then the indeterminates $u_{\mu\nu}$ can be specialized to quantities $\bar u_{\mu\nu}$ in $\mathsf{P}$ so that, for $i=1\ldots n$, each $C^{(i)}$ remains regular in $x_i$. The arguments above show that \emph{Theorem} VII \emph{still holds under this specialization}\footnote{Instead of an arbitrary $\mathsf{P}$, Hentzelt takes only the field of all complex numbers and considers mainly this last case, whereas he starts with indeterminates only in the elimination theory proper. Hentzelt goes on to show, by essentially the same reasoning as here, that to form the resultant form it suffices in each $\Mmod_{i-1}$ to go up to any finite degree in the $x$ that exceeds a fixed bound. What is missing, however, is the isomorphism in Theorem VII between $\Gmod_{i-1}\mid\Mmod_{i-1}$ and $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$, which gives the reason for this independence from the degrees. (E. N.)}. The fundamental module and the elementary divisors, however, need not come from the general case by the specialization $u_{\mu\nu}=\bar u_{\mu\nu}$\footnote{For $\mideal=(x^2,ux+y)$ we get $\gideal_0=(1)$, $\gideal_1=(1)$. If we choose $C^{(1)}=x^2$, then $\Gmod_1^*=(1,x)$ and $\Mmod_1^*=(ux+y,xy)$, with $\Mmod_1^*$ having elementary divisors $y^2$ and $1$, and we can choose $C^{(2)}=y^2$. For $u=0$, $C^{(1)}$ and $C^{(2)}$ remain regular in $x$ and $y$, respectively; but $\widetilde{\Mmod}_1^*=(y,xy)$ has elementary divisors $y,y$. Thus $\widetilde{\Gmod}_1\mid\widetilde{\Mmod}_1$ is again isomorphic to the system of residue classes of a finitely generated module, but not to $\Gmod_1\mid\Mmod_1$. If, on the other hand, we had chosen $C^{(1)}=ux+y$ and specialized so that $C^{(1)}$ remained regular, the isomorphism would have been preserved too. (E. N.)}.

\section*{\S~5. Resultant form and elementary divisor form of an ideal of polynomials.}

Adjoin $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$, so that $\Gmod_{i-1}$ and $\Mmod_{i-1}$, and hence also $\Gmod^*_{i-1}$ and $\Mmod^*_{i-1}$, become modules of linear forms in which the integral quantities can be viewed as polynomials in \emph{one} indeterminate $x_i$. By Theorem VII, in this case the elementary divisors of $\Mmod_{i-1}$ different from $1$, and at most finitely many of the elementary divisors $1$ of $\Mmod_{i-1}$, agree with those of $\Mmod^*_{i-1}$. The product of these elementary divisors, the $\rho$th determinantal divisor of $\Mmod^*_{i-1}$, was equal to the determinant of the transition substitution from $\Gmod^*_{i-1}$ to $\Mmod^*_{i-1}$, hence equal to $N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})$ by Definition III. From (24), or from the analogous formula for general $i$ that follows from (28), we see that the product of these elementary divisors also equals the determinant of the transition substitution from $\Gmod_{i-1}$ to $\Mmod_{i-1}$ \NFolio{22}{71}, and so is denoted by $N(\Gmod_{i-1}\mid\Mmod_{i-1})\Sic{174}$. Thus
\[
 N(\Gmod_{i-1}\mid\Mmod_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1})=R^{(i)}(x),
\]
where the polynomial $R^{(i)}(x)$, that is, the greatest common divisor in the polynomial sense of all determinants of order $\rho$ from $\Mmod^*_{i-1}$, may be taken to be polynomial and primitive in $x_{i+1}\ldots x_n$, and consequently, as a divisor of $C^{(i)}$, is \emph{regular} in $x_i$. Likewise, the highest elementary divisor $E^{(i)}(x)$ of $\Mmod_{i-1}$, or of $\Mmod^*_{i-1}$, may be taken to be polynomial and primitive in $x_{i+1}\ldots x_n$ and hence regular in $x_i$. This leads to

\medskip
\noindent\textbf{Definition VI.} \emph{The polynomial $R^{(i)}(x)$ is called the resultant of the $i$th stage of $\mideal$, and $E^{(i)}(x)$ the elementary divisor of the $i$th stage. Thus the resultant of the $i$th stage is the norm of the fundamental ideal $\gideal_{i-1}$ with respect to $\mideal$, viewed as the norm of the module $\Gmod_{i-1}$ with respect to $\Mmod_{i-1}$ after adjoining $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$; with the same indeterminates adjoined, $(E^{(i)}(x))$ is likewise the quotient $\Mmod_{i-1}/\Gmod_{i-1}$. The products}
\[
 R_\mideal=R^{(1)}\cdot R^{(2)}\cdot\ldots\cdot R^{(n)};\qquad
 E_\mideal=E^{(1)}\cdot E^{(2)}\cdot\ldots\cdot E^{(n)}
\]
\emph{are called the resultant form and the elementary divisor form of $\mideal$, respectively.}

For the resultant and elementary divisor forms we have

\medskip
\noindent\textbf{Theorem VIII.} \emph{The resultant form is divisible by the elementary divisor form\Sic{175}; conversely, a power of $E_\mideal$ is divisible by $R_\mideal$. Both $E_\mideal$ and $R_\mideal$ are divisible by $\mideal$; more generally, $E^{(i)}\cdots E^{(n)}\gideal_{i-1}\equiv0(\mideal)$, and consequently $R^{(i)}\cdots R^{(n)}\gideal_{i-1}\equiv0(\mideal)$.}

For the norm is divisible by the highest elementary divisor, and conversely a power of that highest elementary divisor is divisible by the norm, so the corresponding divisibilities hold for $R^{(i)}(x)$ and $E^{(i)}(x)$ after adjoining $x_{i+1}\ldots x_n$. But since $R^{(i)}(x)$ and $E^{(i)}(x)$ are assumed to be primitive polynomials with respect to $x_{i+1}\ldots x_n$, these divisibilities hold with respect to all the indeterminates $x_i,x_{i+1},\ldots,x_n$, and thus, by the definition of these expressions, $R_\mideal$ is divisible by $E_\mideal$ and a power of $E_\mideal$ by $R_\mideal$ with respect to all the indeterminates $x$.

Further, by Theorems VII and II, the highest elementary divisor $E^{(i)}(x)$, after adjoining $x_{i+1}\ldots x_n$, is defined as the quotient $\Mmod_{i-1}/\Gmod_{i-1}$. Consequently, when we return to polynomials in all the indeterminates $x$, for each
\begin{equation}
 G(x)\equiv0(\gideal_{i-1})
 \quad\hbox{there is a}\quad b^{(i+1)}\ne0
 \quad\hbox{such that}\quad b^{(i+1)}E^{(i)}(x)G(x)\equiv0(\mideal).
\tag{33}
\end{equation}
Now in particular $\gideal_0$ is the unit ideal, so we get:
\[
 b^{(2)}E^{(1)}(x)\equiv0(\mideal);\quad b^{(2)}\ne0,
 \qquad\hbox{and thus}\qquad E^{(1)}(x)\equiv0(\gideal_1).
\]
In general, by (33), for
\[
 E^{(1)}(x)\cdots E^{(i-1)}(x)\equiv0(\gideal_{i-1})
\]
there is a $b^{(i+1)}\ne0$ such that $b^{(i+1)}E^{(1)}\cdots E^{(i)}\equiv0(\mideal)$; hence $E^{(1)}\cdots E^{(i)}\equiv0(\gideal_i)$. Since $\gideal_n=\mideal$, this gives:
\begin{equation}
 E_\mideal=E^{(1)}\cdots E^{(n)}\equiv0(\mideal)
 \quad\hbox{and consequently}\quad
 R_\mideal=R^{(1)}\cdots R^{(n)}\equiv0(\mideal).
\tag{34}
\end{equation}

If \NFolio{22}{72}we let $G(x)$ in (33) run through the finitely many polynomials of an ideal basis of $\gideal_{i-1}$ and let $c^{(i+1)}(x)$ denote the product of the corresponding $b^{(i+1)}(x)$, we get:
\[
 c^{(i+1)}E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal);
 \qquad c^{(i+1)}\ne0,
 \quad\hbox{and hence}\quad E^{(i)}(x)\gideal_{i-1}\equiv0(\gideal_i),
\]
and from this, by repeating the argument finitely many times as before:
\[
 E^{(n)}(x)\cdots E^{(i)}(x)\gideal_{i-1}\equiv0(\mideal),
\]
and consequently also:
\[
 R^{(n)}(x)\cdots R^{(i)}(x)\gideal_{i-1}\equiv0(\mideal).
\]
So \emph{Theorem} VIII \emph{is proved in all its parts}.

Theorem VIII rests essentially on properties of the elementary divisor form; but that the \emph{resultant form plays a characteristic role} for $\mideal$ is shown by

\medskip
\noindent\textbf{Theorem IX.} \emph{If $\nideal$ is a divisor of $\mideal$---divisor in the ideal sense---and the resultant forms $R_\nideal$ and $R_\mideal$ agree, then the ideals $\nideal$ and $\mideal$ agree.}

For let $\gideal_0\ldots\gideal_{n-1},\gideal_n=\mideal$ and $\hideal_0\ldots\hideal_{n-1},\hideal_n=\nideal$ denote the fundamental ideals of $\mideal$ and $\nideal$. First, $\gideal_0$ and $\hideal_0$ are both the unit ideal, so $\gideal_0=\hideal_0$. Now suppose $\gideal_{i-1}=\hideal_{i-1}$, so that $\Mmod_{i-1}$ and $\Nmod_{i-1}$ both have the same fundamental module $\Gmod_{i-1}$. Then on adjoining $x_{i+1}\ldots x_n$, we can put the hypothesis $R_\nideal=R_\mideal$ in the form:
\[
 N(\Gmod_{i-1}\mid\Nmod_{i-1})=N(\Gmod_{i-1}\mid\Mmod_{i-1})
 \quad\hbox{or}\quad
 N(\Gmod^*_{i-1}\mid\Nmod^*_{i-1})=N(\Gmod^*_{i-1}\mid\Mmod^*_{i-1}).
\]
Here, as in (32), we have set $\Nmod_{i-1}=(\Nmod^*_{i-1},\mathfrak C_{i-1})$, so that $\Nmod^*_{i-1}$ is also a module of linear forms in $\xi$, and $\Gmod^*_{i-1}$ is its fundamental module. Since $\Mmod_{i-1}$ is divisible by $\Nmod_{i-1}$, which implies that $\Mmod^*_{i-1}$ is divisible by $\Nmod^*_{i-1}$, it follows by Theorem IV that with these indeterminates adjoined the two modules $\Nmod^*_{i-1}$ and $\Mmod^*_{i-1}$ agree, and hence so do $\Nmod_{i-1}$ and $\Mmod_{i-1}$. But adjoining $x_{i+1}\ldots x_n$ means that we add to $\Mmod_{i-1}$, or to $\mideal$, all those polynomials $G(x)$ for which
\[
 b^{(i+1)}\Sic{178}(x)G(x)\equiv0(\mideal),\qquad b^{(i+1)}\ne0.
\]
In other words, on adjoining these indeterminates $\Mmod_{i-1}$, or $\mideal$, becomes $\gideal_i$, and correspondingly $\nideal$ becomes $\hideal_i$; so $\gideal_i=\hideal_i$, and hence $\gideal_n=\hideal_n$, which proves $\mideal=\nideal$.

\leavevmode \NFolio{22}{73}Finally, applying the same transfer principle to Theorem V gives the following as well:

\medskip
\noindent\textbf{Theorem X.} \emph{Let $R^{(i)}=S^{(i)}T^{(i)}$ be a decomposition of $R^{(i)}$ into polynomials $S^{(i)}$ and $T^{(i)}$ that are coprime---in the polynomial sense. Then there is one and only one ideal $\fraks$, and likewise one and only one ideal $\tideal$, both divisors of $\mideal$ with the same fundamental ideal $\gideal_{i-1}$ of the $(i-1)$th stage, such that $S^{(i)}$ equals $N(\Gmod_{i-1}\mid\Smod_{i-1})$ and $T^{(i)}$ equals $N(\Gmod_{i-1}\mid\mathfrak T_{i-1})$. $\fraks$ and $\tideal$ are defined as the sets of all polynomials $S(x)$ and $T(x)$, respectively, for which}
\[
 s^{(i+1)}(x)T^{(i)}(x)S(x)\equiv0(\mideal);\quad s^{(i+1)}\ne0,
\]

\[
 t^{(i+1)}(x)S^{(i)}(x)T(x)\equiv0(\mideal);\quad t^{(i+1)}\ne0
\]
\emph{hold, and $\gideal_i$ is the least common multiple of $\fraks$ and $\tideal$,}
\[
 \gideal_i=[\fraks,\tideal].
\]

We need only note that $s^{(i+1)},t^{(i+1)}$ can be fixed for $\fraks$ and $\tideal$, by taking the product of the $s^{(i+1)},t^{(i+1)}$ corresponding to the basis elements of $\fraks$ and $\tideal$, respectively, and that, as noted above, adjoining $x_{i+1}\ldots x_n$ turns $\mideal$ into $\gideal_i$. In particular, the decomposition of $R^{(i)}$ can be continued down to powers of irreducible polynomials---primary factors---which gives a corresponding representation of $\gideal_i$ as a least common multiple.

\section*{\S~6. Elimination theory proper.}

By Theorem VIII, or formula (34), the \emph{resultant form and elementary divisor form are divisible by} $\mideal$ \emph{and so vanish at all zeros of} $\mideal$; here by ``zeros of $\mideal$'' we mean systems of values---belonging to the algebraically closed field derived from $\mathsf{P}(u;x_{i+1}\ldots x_n)$\footnote{Steinitz showed in his Algebraische Theorie der Körper (J. f. M. 137 (1910), pp. 167--309) that every field can be extended to an algebraically closed field, and in an essentially unique way, thus giving the rational equivalent of the fundamental theorem of algebra. In fact, for each $i=1,\ldots,n$ we deal with a finite extension field of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. (E. N.)}---of $x_1\ldots x_i$ such that every polynomial of $\mideal$ vanishes at these systems of values, with $x_{i+1}\ldots x_n$ thought of as adjoined to the coefficient domain $(i=1,\ldots,n)$. As we will show, these adjoined $x_{i+1}\ldots x_n$ can also be replaced by quantities from $\mathsf{P}(u)$. Conversely, the \emph{object of elimination theory is to derive the zeros of} $\mideal$ \emph{from those of the resultant form}. This converse rests on the \emph{successive elimination} developed in this section; in the \NFolio{22}{74}next section we show that the form $D^{(i)}(x)$ that occurs in it is divisible by $E^{(i)}(x)$, and the desired converse follows from the divisibility of a power of $E^{(i)}(x)$ by $R^{(i)}(x)$.

The theory of successive elimination given here rests on

\medskip
\noindent\textbf{Theorem XI.} \emph{Let $\bideal$ be an ideal of polynomials in one indeterminate $t$ with coefficients in $\mathsf{P}$, hence a principal ideal; let $h(t)$ be a polynomial in $\bideal$ of degree $k$, and let $\Bmod$ be the module of linear forms in $1,t,\ldots,t^{k-1}$ to which $\bideal$ reduces modulo $h(t)$. Then $\Bmod$ has rank $k-p$, where $p$ denotes the degree of the basis polynomial $f(t)$ of $\bideal$.}

By hypothesis, $h(t)=h_1(t)\cdot f(t)$, where $h_1(t)$ is of degree $k-p$. The polynomials $f(t),tf(t),\ldots,t^{k-p-1}f(t)$ therefore represent linearly independent residue classes of $\bideal$ modulo $h(t)$; and each residue class of $\bideal$ modulo $h(t)$ can be expressed linearly in terms of these $k-p$ particular classes, with coefficients from $\mathsf{P}$. But $\bideal$ passes modulo $h(t)$ into a module of linear forms in $1,t,\ldots,t^{k-1}$, whose rank is thus exactly $k-p$.

Now let $\aideal=\aideal_1$ be a transformed ideal of polynomials, $A^{(1)}(x)$ a polynomial from $\aideal_1$ regular in $x_1$ and of degree $k_1$, and $\mathfrak A_1$ the module of linear forms in $1,x_1,\ldots,x_1^{k_1-1}$, with polynomials $a^{(2)}(x)$ as coefficients, into which $\aideal_1$ passes modulo $A^{(1)}(x)$. Further, let $\aideal_2$ denote \emph{the ideal in $x_2\ldots x_n$ derived from all determinants of order $k_1$ from $\mathfrak A_1$}. By Theorem XI, $\aideal_2$ \emph{is the zero ideal if and only if the polynomials of} $\aideal_1$ \emph{have a common divisor}---divisor in the polynomial sense---\emph{of degree $p_1>0$ in $x_1$}. If $\aideal_2$ is not the zero ideal, then, since $\aideal$ was assumed to be a transformed ideal, it contains a polynomial regular in $x_2$, $A^{(2)}(x)$, of degree $k_2$, as is seen directly by composing transformation (12) from the special transformations (25) and (26). Again, let $\mathfrak A_2$ denote the module of linear forms in $1,x_2,\ldots,x_2^{k_2-1}$ into which $\aideal_2$ passes modulo $A^{(2)}(x)$, and $\aideal_3$ the ideal derived from all determinants of order $k_2$ from $\mathfrak A_2$ in the indeterminates $x_3\ldots x_n$; this ideal must contain a polynomial regular in $x_3$, $A^{(3)}(x)$.

Continue in this way until we reach a zero ideal or until $\aideal_{n+1}$ is the unit ideal; for since $\aideal_{n+1}$ is free of the $x$, it can only be the zero ideal or the unit ideal. It turns out that \emph{the ideals $\aideal_1,\aideal_2,\ldots$ are uniquely determined by $\aideal$}, independently of the polynomials $A^{(\lambda)}(x)$ we start with. This is clear for $\aideal_1=\aideal$, so we may assume it for $\aideal_1,\ldots,\aideal_\lambda$. When $\aideal_\lambda$ passes modulo $A^{(\lambda)}(x)$ into the module of linear forms $\mathfrak A_\lambda$, we can also characterize $\mathfrak A_\lambda$ as the set of all polynomials from $\aideal_\lambda$ that do not reach degree $k_\lambda$ in $x_\lambda$; thus $\mathfrak A_\lambda$ depends only on the \emph{degree} $k_\lambda$ of $A^{(\lambda)}(x)$. Now let $\bar A^{(\lambda)}(x)$ be a polynomial of degree $\bar k_\lambda>k_\lambda$ \NFolio{22}{75}from $\aideal_\lambda$ that is regular in $x_\lambda$, let $\overline{\mathfrak A}_\lambda$ be the corresponding module of linear forms, and let $\bar\aideal_{\lambda+1}$ be the ideal derived from the determinants of order $\bar k_\lambda$ from $\overline{\mathfrak A}_\lambda$. Then the following module equation holds:
\[
 \overline{\mathfrak A}_\lambda=(\mathfrak A_\lambda,A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots,x_\lambda^{\bar k_\lambda-k_\lambda-1}\Sic{179}A^{(\lambda)}).
\]
Since, by the regularity of $A^{(\lambda)}(x)$ in $x_\lambda$, the polynomials $A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots$ can be introduced as new indeterminates of the linear forms, it follows that the determinants of order $k_\lambda$ from $\mathfrak A_\lambda$ agree with those of order $\bar k_\lambda$ from $\overline{\mathfrak A}_\lambda$; hence $\bar\aideal_{\lambda+1}=\aideal_{\lambda+1}$.\footnote{This is in principle the same argument on which the isomorphism of $\Gmod^*_{i-1}\mid\Mmod^*_{i-1}$ with $\Gmod_{i-1}\mid\Mmod_{i-1}$ rested.}

Moreover, $\aideal_{\lambda+1}$ is always \emph{divisible by} $\aideal_\lambda$. This is clear if $\aideal_{\lambda+1}$ is the zero ideal; otherwise $\mathfrak A_\lambda$ has rank $k_\lambda$. Thus $\aideal_{\lambda+1}$, which by definition consists of the determinants of order $k_\lambda$ from $\mathfrak A_\lambda$, is divisible by $\mathfrak A_\lambda$ and hence by $\aideal_\lambda$. Every $\aideal_{\lambda+1}$ is therefore divisible by $\aideal$; \emph{so if $\aideal_{n+1}$ is the unit ideal, then $\aideal$ is the unit ideal as well}.

Now suppose $\aideal$ \emph{is not the unit ideal}; $\aideal_1\ne0,\ldots,\aideal_i\ne0;\ \aideal_{i+1}=0$. Let $D^{(i)}(x)$ be the greatest common divisor---divisor in the polynomial sense---of all polynomials from $\aideal_i$, which exists by Theorem XI; as a divisor of $A^{(i)}(x)$, $D^{(i)}(x)$ is itself regular in $x_i$, of degree $p_i>0$. Adjoin $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$; then $D^{(i)}(x)$ splits into $p_i$ linear factors in an algebraic extension field of $\mathsf{P}(u;x_{i+1}\ldots x_n)$. Let $x_i-\bar x_i$ be one such linear factor, so that at $x_i=\bar x_i$ all polynomials from $\aideal_i$ vanish and hence, by Theorem XI, the polynomials from $\aideal_{i-1}$ acquire a greatest common divisor $D^{(i-1)}(x)$ under this specialization. As a divisor of $A^{(i-1)}(x)$, $D^{(i-1)}(x)$ is again itself regular in $x_{i-1}$, of degree $p_{i-1}>0$; in particular, it cannot vanish identically and splits into $p_{i-1}$ linear factors in an extension field of $\mathsf{P}(u,\bar x_i,x_{i+1},\ldots,x_n)$. If $x_{i-1}-\bar x_{i-1}$ is one such linear factor, there is a corresponding greatest common divisor of the polynomials from $\aideal_{i-2}$. Continuing in this way, we reach \emph{finitely many} common zeros of $\aideal$ lying in an algebraic extension field of $\mathsf{P}(u;x_{i+1}\ldots x_n)$. Conversely, since $\aideal_\lambda$ is divisible by $\aideal$, every zero of $\aideal$ is also one of $\aideal_\lambda$. Thus if, in particular, $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$ is a zero of $\aideal$, it follows that $\aideal_{i+1}=0$; and the polynomials from $\aideal_i$ acquire a greatest common divisor with the linear factor $x_i-\bar x_i$. To sum up:

\medskip
\noindent\textbf{Theorem XII.} \emph{Let $\aideal$ be different from the unit ideal, $\aideal_1\ne0\ldots;\ \aideal_i\ne0;\ \aideal_{i+1}=0$. Then, on adjoining $x_{i+1}\ldots x_n$ to $\mathsf{P}(u)$, there are \NFolio{22}{76}finitely many joint systems of values $\bar x_1\ldots\bar x_i$, lying in an algebraic extension field of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$, such that all polynomials from $\aideal$ vanish for $x_1=\bar x_1,\ldots,x_i=\bar x_i,x_{i+1}=x_{i+1},\ldots,x_n=x_n$. Conversely, if such a zero of $\aideal$ exists, then $\aideal_{i+1}=0$ and there is a common divisor $D^{(i)}(x)$ of all polynomials from $\aideal_i$ that has the linear factor $x_i-\bar x_i$.}

In particular, Theorem XII shows that every ideal $\aideal$ that \emph{has no zero} is the \emph{unit ideal}.

To carry out a decomposition that also shows explicitly which values go together, we introduce new indeterminates $v$, to be adjoined to $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. Set
\begin{equation}
 x_i=-v_1x_1-\cdots-v_{i-1}x_{i-1}+z_i,
\tag{35}
\end{equation}
so that composing (12) with (35) again gives a substitution of type (12), except that the $u_{i\kappa}$ are now replaced by $w_{i\kappa}=u_{i\kappa}-v_\kappa$, and more generally the $u_{i+\lambda,\kappa}$ by $w_{i+\lambda,\kappa}=u_{i+\lambda,\kappa}-u_{i+\lambda,i}v_\kappa$. Thus if substitution (35) takes the ideal $\aideal$, assumed to be transformed, into $\bideal$, then $\bideal$ comes from $\aideal$ simply by replacing the $u_{\mu\nu}$ by the $w_{\mu\nu}$ and adjoining the $v$; by the same process the ideals $\bideal_1,\bideal_2,\ldots$ defined by $\bideal$ come from $\aideal_1,\aideal_2,\ldots$. Conversely, $\aideal_\lambda$ comes from $\bideal_\lambda$ by setting $v=0$; so the ideals $\aideal_\lambda$ and $\bideal_\lambda$ are either both zero ideals or both different from the zero ideal.

Again let $\aideal_1\ne0;\ldots;\aideal_i\ne0;\aideal_{i+1}=0$; so also $\bideal_1\ne0;\ldots;\bideal_i\ne0;\bideal_{i+1}=0$. Let $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ be a joint system of zeros of $\aideal$. If we define $\bar z_i=\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}$, then by (35) $\bar x_1\ldots\bar x_{i-1},\bar z_i,x_{i+1}\ldots x_n$ is a zero of $\bideal$. If $H^{(i)}(z,x)$ denotes the greatest common divisor of all polynomials from $\bideal_i$---which may be taken to be polynomial and primitive in the $v$---then by the last part of Theorem XII, $H^{(i)}(z,x)$ has the factor $ z_i-\bar z_i=z_i-(\bar x_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}) $, and to every zero of $\aideal$ that appears on adjoining $x_{i+1},\ldots,x_n$ there corresponds such a factor. We have to show that this \emph{exhausts the decomposition of $H^{(i)}(z,x)$}; that is, that no factor $H^{(i)}_1$ can be split off from $H^{(i)}$ that does not split into linear factors in $z$ \emph{and} $v$. Suppose there is such a factor. Since it is assumed to be primitive in $v$, $H^{(i)}_1$ contains at least one linear factor $z_i-\bar{\bar z}_i$, where $\bar{\bar z}_i$ belongs to an algebraic extension field of $\mathsf{P}(u,v,x_{i+1}\ldots x_n)$. If $\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i,x_{i+1}\ldots x_n$ is the corresponding zero of $\aideal$, then it must coincide with one of the \emph{finitely many} zeros of $\aideal$ that appear on adjoining $x_{i+1}\ldots x_n$, and so must be independent of $v$. Thus $\bar{\bar z}_i$ necessarily involves the $v$ linearly, not algebraically or by a nonlinear rational function; contrary to the assumption, a further linear factor $z_i-(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1})\Sic{180}$ in $z$ \emph{and} $v$ can be split off from $H^{(i)}_1$. Thus the explicit decomposition is
\[
 H^{(i)}(z,x)=\prod \{z_i-(\bar x_{i\lambda}+v_1\bar x_{1\lambda}+\cdots+v_{i-1}\bar x_{i-1,\lambda})\}^{\alpha_\lambda}.
\]
Since \NFolio{22}{77}the degree of $H^{(i)}$ and the individual exponents $\alpha_\lambda$ must agree with the corresponding ones of $D^{(i)}(x)$---for $H^{(i)}$ comes from $D^{(i)}$ by the specialization $u_{\mu\nu}=w_{\mu\nu}$, and $D^{(i)}$ from $H^{(i)}$ by the specialization $v=0$---this decomposition further shows that, because the indeterminates $u_{\mu\nu}$ have been adjoined to $\mathsf{P}$, in the elimination starting from $\aideal$ too, to each zero $\bar x_i$ of $D^{(i)}$ there corresponds, at each stage, a \emph{linear} greatest common divisor from $\aideal_{i-1}\ldots\aideal_1$ or a power of one, so that in each case we get only \emph{one} joint system of zeros $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ of $\aideal$\footnote{Note that the successive elimination given here---unlike Kronecker's method---depends only on the given ideal $\aideal$, independently of any ideal basis, which in particular holds for the exponents $\alpha_\lambda$ as well. According to Hentzelt, to carry out the elimination completely we would have to continue the procedure on the quotient $\aideal_i/D^{(i)}$; we can leave this aside in view of the next section. (E. N.)}.

\section*{\S~7. Resultant form and elimination theory.}

To connect the resultant form with elimination theory, we apply the successive elimination of \S~6 specifically to the \emph{quotient} $\aideal=\mideal/\gideal_{i-1}$ \emph{of the ideal by its fundamental ideal of the $(i-1)$th stage}. We first have to show that this quotient is a transformed ideal. Now $\mideal$ is transformed, and consequently so is $\gideal_{i-1}$ by Theorem VI, \S~3. So from
\[
 H(x)\equiv0(\mideal/\gideal_{i-1});\qquad
 H(x)=\overline H(y)=\sum\alpha_\lambda(u)\overline H_\lambda(y)=\sum\alpha_\lambda(u)H_\lambda(x)
\]
we get
\[
 \overline H(y)\cdot\overline\gideal_{i-1(u)}\equiv0(\overline\mideal_{(u)}),
 \quad\hbox{hence also}\quad
 \overline H(y)\overline\gideal_{i-1}\equiv0(\overline\mideal_{(u)}),
\]
or
\[
 \overline H_\lambda(y)\overline\gideal_{i-1}\equiv0(\overline\mideal),
 \quad\hbox{hence}\quad H_\lambda(x)\gideal_{i-1}\equiv0(\mideal).
\]
This proves that $H_\lambda(x)$ is divisible by $\mideal/\gideal_{i-1}$ and thus that this ideal is transformed, so the elimination method of \S~6 applies.

Now (30), together with (28) in \S~4, shows that $C^{(i)}(x)$ is divisible by $\mideal/\gideal_{i-1}$, where $C^{(i)}(x)$ is any determinant of order $\rho$ from $\Mmod^*_{i-1}$ that does not vanish identically. Since $C^{(i)}$ for $i>1$ \NFolio{22}{78}has degree zero in $x_1$, the module $\mathfrak A_1$ corresponding to the ideal $\aideal=\aideal_1$ therefore contains the polynomials $C^{(i)},x_1C^{(i)},\ldots,x_1^{k_1-1}C^{(i)}$, and consequently $(C^{(i)})^{k_1}$ is divisible by $\aideal_2$; in the same way $(C^{(i)})^{k_1k_2}$ is divisible by $\aideal_3$, and finally $(C^{(i)})^{k_1k_2\cdots k_{i-1}}$ is divisible by $\aideal_i$. Thus $\aideal_1,\ldots,\aideal_i$ are \emph{different from the zero ideal}, which also holds for $i=1$. Now let $D^{(i)}(x)$ be the greatest common divisor of all polynomials from $\aideal_i$; thus it is of degree $p_i>0$ only if $\aideal_{i+1}$ is the zero ideal. From the definition of $D^{(i)}(x)$ and the divisibility of $\aideal_i$ by $\aideal$ we get
\[
 d^{(i+1)}D^{(i)}(x)\equiv0(\mideal/\gideal_{i-1});\qquad d^{(i+1)}\ne0.
\]
Thus $d^{(i+1)}D^{(i)}$ is a polynomial free of $x_1\ldots x_{i-1}$ from $\mideal/\gideal_{i-1}$. But $E^{(i)}(x)$, the highest elementary divisor of $\Mmod_{i-1}$ or $\Mmod^*_{i-1}$, was defined (Theorem II and \S~4) as the greatest common divisor---in the polynomial sense---of all polynomials from $\mideal/\gideal_{i-1}$ free of $x_1\ldots x_{i-1}$. So $d^{(i+1)}D^{(i)}$, and, by the regularity of $E^{(i)}(x)$ in $x_i$, also $D^{(i)}(x)$, is \emph{divisible by} $E^{(i)}(x)$.

The same argument can be carried through if (12) was composed with (35) from the outset, that is, if the indeterminates $u_{\mu\nu}$ were replaced by $w_{\mu\nu}$, giving the divisibility of $H^{(i)}(z,x)$ by the corresponding $\bar E^{(i)}(z,x)$. Since, just like $D^{(i)}(x)$ and $H^{(i)}(z,x)$, the polynomials $E^{(i)}(x)$ and $\bar E^{(i)}(z,x)$ and likewise $R^{(i)}(x)$ and $\bar R^{(i)}(z,x)$ come from one another by specialization, the multiplicities in the decomposition into linear factors must agree here as well. If we also take into account that a power of $E^{(i)}(x)$ is divisible by $R^{(i)}(x)$, we can sum up as follows:

\medskip
\noindent\textbf{Theorem XIII.} \emph{If we decompose $R^{(i)}(x)$ in an algebraic extension field of $\mathsf{P}(u,x_{i+1}\ldots x_n)$ into linear factors $x_i-\bar x_i$, then $\bar x_i$ can be completed in one and only one way to a joint system of values $\bar x_1\ldots\bar x_i,x_{i+1}\ldots x_n$ that is a zero of $\mideal/\gideal_{i-1}$ and hence of $\mideal$. The finitely many zeros of $\mideal$ that arise in this way from the linear factors of $R^{(i)}$---finitely many once $x_{i+1}\ldots x_n$ have been adjoined---are brought together by the explicit decomposition:}
\begin{equation}
 \bar R^{(i)}(z,x)=\prod\{z_i-(\bar x_{i\nu}+v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu})\}^{\lambda_\nu}.
\tag{36}
\end{equation}
\emph{Because $\bar R^{(i)}(z,x)$ is regular in $z_i$, this decomposition is preserved when the $x_{i+1}\ldots x_n$ adjoined to $\mathsf{P}(u)$ are replaced by any particular systems of values $\bar x_{i+1}\ldots\bar x_n$ in $\mathsf{P}(u)$ or in the algebraically closed field derived from it.}

At the same time this \emph{separates the zeros of} $\mideal$ \emph{according to the individual factors of the resultant form}; the number of indeterminates $x$ adjoined to $\mathsf{P}(u)$ is also called the \emph{dimension} of the corresponding algebraic set.

If in the decomposition of $\bar R^{(i)}(z,x)$, or the corresponding decomposition of $R^{(i)}(x)$, \NFolio{22}{79}we group together the factors conjugate over $\mathsf{P}(u,x_{i+1}\ldots x_n)$, which for general $\mathsf{P}$ can be wholly or partly identical, we get a decomposition of $R^{(i)}(x)$ into powers of polynomials irreducible over $\mathsf{P}(u,x_{i+1}\ldots x_n)$:
\[
 R^{(i)}(x)=S^{(i)}_1(x)^{\beta_1}\cdots S^{(i)}_\varkappa(x)^{\beta_\varkappa}.
\]
By Theorem X, this decomposition corresponds to a representation $\gideal_i=[\fraks_1\ldots\fraks_\varkappa]$ such that $S^{(i)}_\mu(x)^{\beta_\mu}$ is the norm of $\gideal_{i-1}$ with respect to the ideal $\fraks_\mu$, or the norm of the module $\Gmod_{i-1}$ with respect to the module corresponding to $\fraks_\mu$. This also makes clear the \emph{meaning of the exponents} $\beta_\mu$; in particular---if $\gamma_\mu$ denotes the degree of $S^{(i)}_\mu$---the multiplicity $\beta_\mu\gamma_\mu$ is, \emph{over} $\mathsf{P}(u,x_{i+1}\ldots x_n)$, \emph{the number of linearly independent residue classes of} $\gideal_{i-1}$ \emph{with respect to} $\fraks_\mu$.

Let us look briefly at the special case in which $\mathsf{P}$ has characteristic zero. If we specialize the $u_{\mu\nu}$ to quantities $\bar u_{\mu\nu}$ from $\mathsf{P}$ so that each of the $n$ determinants $C^{(i)}(x)$ $(i=1,2,\ldots,n)$ remains regular in $x_i$\footnote{Hentzelt specializes the $u_{\mu\nu}$ in this way from the outset, and as a result has to use much more complicated arguments to prove that $H^{(i)}(z,x)$, or $\bar R^{(i)}(z,x)$, splits into linear factors in $z$ \emph{and} $v$. The exponents that arise need not agree with those above. (E. N.)}, then $R^{(i)}$ also remains regular. Under this specialization $R^{(i)}$, and likewise $\bar R^{(i)}\Sic{182}(z,x)$, is a common divisor of all determinants of order $\rho$ from $\Mmod^*_{i-1}$, but not necessarily the greatest common divisor. But we can always specialize in such a way that this last property too is preserved. For, as the existence of the module basis shows, $\bar R^{(i)}(z,x)$ can also be characterized as the greatest common divisor of finitely many determinants of order $\rho$ from $\Mmod^*_{i-1}$. The decomposition of $\bar R^{(i)}(z,x)$ thus specialized follows simply by replacing the $u_{\mu\nu}$ by the $\bar u_{\mu\nu}$ in (36), so the whole elimination theory is preserved.

\begin{center}
(Received March 17, 1922.)
\end{center}
\PaperStart{23}{1923}{Algebraic and differential invariants}\Example{11}\NFolio{23}{177}

\providecommand{\mJ}{\mathfrak J}
\providecommand{\mS}{\mathfrak S}
\providecommand{\mo}{\mathfrak o}
\providecommand{\ma}{\mathfrak a}
\providecommand{\mb}{\mathfrak b}

\providecommand{\D}{\Delta}

\relax
\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 32 (1923), pp.~177--184
\end{center}

\begin{center}
{\Large\bfseries Algebraic and differential invariants.\par}
\vspace{0.45em}
Report on the lecture given in Leipzig on September 18, 1922.\par
\vspace{1.0em}
By \textsc{Emmy Noether} in Göttingen.
\end{center}

\begingroup
\NoetherNewcommand{\thefootnote}{\arabic{footnote})}
\setcounter{footnote}{0}
\NoetherNewcommand{\PXXIIIitem}[2]{\par\noindent\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{#1.}#2\par}

If I am to report on the development of algebraic and differential invariants, then in both fields I would like to keep to the critical period, which, as \textsc{Hilbert} once remarked, follows the naive and the formal one. Now this critical period is marked, for algebraic invariants, by the name of \textsc{Hilbert} himself, and for differential invariants by that of \textsc{Riemann}---or, in terms of the subject itself, for algebraic invariants by the arithmetic methods of algebra, which grew largely out of these questions and here could show their full force, and for differential invariants by the methods of the formal calculus of variations. So I would like to report on the arithmetic methods and their significance beyond this particular subject, while in the second part I can confine myself to how differential invariants fall under algebraic invariants, which is precisely what can be shown by building on the methods of the calculus of variations.

\textbf{1.} The \emph{general linear group} in $x_1,\ldots,x_n$ is, as we know, the basis of the \emph{algebraic invariants}:
\srcnumdisplay{(1)}{x_i=\sum s_{ik}x'_k
\qquad\text{or briefly:}\qquad x=S(x'),}
\noindent where the $s_{ik}$ are indeterminates, so that $\D=|s_{ik}|$ is nonzero. If now $f(a,x)$, $g(b,x),\ldots$ are forms in $x$, of degrees $\alpha,\beta,\ldots$, with indeterminates $a,b,\ldots$ as coefficients, then (1) gives the \emph{induced transformation} of the $a,b,\ldots$; for from
\[
\begin{aligned}
f(a,x)&=\sum a_{i_1\ldots i_n}x_1^{i_1}\cdots x_n^{i_n}
      =\sum a'_{j_1\ldots j_n}\Sic{183}{x'_1}^{j_1}\cdots {x'_n}^{j_n}
      =f(a',x'),\\
g(b,x)&=\sum b_{r_1\ldots r_n}x_1^{r_1}\cdots x_n^{r_n}
      =\sum b'_{s_1\ldots s_n}{x'_1}^{s_1}\cdots {x'_n}^{s_n}
      =g(b',x')
\end{aligned}
\]
it follows that the $a',b',\ldots$ are homogeneous linear functions of the $a,b,\ldots$, with coefficients of degrees $\alpha,\beta,\ldots$ in the $s_{ik}$:
\srcnumdisplay{(2)}{a'=A_\alpha(a);\qquad b'=B_\beta(b)\ldots .}
By an \emph{invariant} we now mean an invariant under transformations (1) and (2); that is, a polynomial in the indeterminates $a,b,\ldots,x,y,\ldots$---where \NFolio{23}{178}$y=S(y')$ as well---that is unchanged under the transformations up to a factor that is a power of the determinant of the substitution:
\srcnumdisplay{(3)}{I(a',b',\ldots,x',y',\ldots)
=\D^\varrho I(a,b,\ldots,x,y,\ldots).}
The coefficients of $I$ may be taken to be rational numbers or even rational integers, since every invariant with coefficients from an arbitrary number field $P$ can be expressed linearly, with coefficients from $P$, in terms of finitely many such special invariants. Nor is it a restriction to take $I$ to be homogeneous separately in each row, since here too every invariant can be written as a sum of finitely many such special invariants.

Note that conversely the requirement (3) in turn determines (1) and (2). As \textsc{Ostrowski} and \textsc{Schur} have recently shown\footnote{A. \textsc{Ostrowski} and I. \textsc{Schur}, Über eine fundamentale Eigenschaft der Invarianten einer binären Form, Math. Zeitschr. 15 (1922), and further work by \textsc{Ostrowski} following up on it, not yet published.}, the induced transformations can also be characterized as all the linear transformations acting separately in each row that---with certain specifiable exceptions---an arbitrary invariant $I$ free of the $x,y,\ldots$ permits.

The product of two invariants is again an invariant, but their sum is an invariant if and only if they have the same weight---the exponent $\varrho$ in (3). But if we restrict ourselves to transformations of determinant one, any sum is again an invariant, and sums of this kind exhaust the invariants under the restricted group. We thus get an integral domain, and indeed a \emph{homogeneous integral domain}; that is, one in which, if a polynomial belongs to the domain, each of its homogeneous components belongs to it separately---which here brings us back to the separately homogeneous invariants of (3).

Here is the fundamental problem around which invariant theory and arithmetic algebra as a whole have developed: \emph{Is this integral domain finitely generated, that is, does it have a finite integrity basis $I_1,\ldots,I_k$ such that each invariant can be expressed as a polynomial in $I_1,\ldots,I_k$, $I=G(I_1,\ldots,I_k)$?} \textsc{Hilbert}'s solution of the problem---\textsc{Gordan}'s proof for the binary case cannot be extended because of the unwieldy symbolic calculations, nor can the \textsc{Mertens-Hilbert} proof because it uses the decomposition of a binary form into linear forms---rests on reducing the question of an \NFolio{23}{179}integrity basis to that of an ideal basis. I would like to sketch the argument here, emphasizing the basic arithmetic ideas, and then take up three groups of related questions: how to construct the basis in finitely many steps, finiteness questions for subgroups, and finiteness questions when we take integer coefficients into account.

\textbf{2.} I recall the \emph{definition of an ideal} for (finite) algebraic number fields. A system $\ma$ of numbers of the field is called an ideal if \PXXIIIitem{1}{$\ma$ belongs to the domain $\mo$ of all integers of the field,} \PXXIIIitem{2}{if, along with $\alpha$ and $\beta$, $\ma$ also contains the difference $\alpha-\beta$,} \PXXIIIitem{3}{if, along with $\alpha$, $\ma$ also contains $\lambda\alpha$, where $\lambda$ is an arbitrary element of $\mo$.} And as we know, every ideal has an \emph{ideal basis}, so that $\ma=(\alpha_1,\ldots,\alpha_k)$; that is, there are finitely many elements $\alpha_1,\ldots,\alpha_k$ of $\ma$ from which $\ma$ can be derived by 2. and 3.; in other words, $\alpha=\lambda_1\alpha_1+\cdots+\lambda_k\alpha_k$ exhausts all the elements of $\ma$.\footnote{That $k$ can be brought down to two is not relevant for what follows.}

This definition of an ideal rests only on $\mo$ being an integral domain; so the concept of an ideal and that of an ideal basis remain word for word the same if $\mo$ is replaced by an arbitrary integral domain.

Now \textsc{Hilbert}'s finiteness proof breaks down into three theorems: \PXXIIIitem{1}{In the domain of all polynomials in $n$ indeterminates with coefficients from a domain of rationality, the ideal basis theorem holds for every ideal---and hence for any system $\mS$ as well.} \PXXIIIitem{2}{A homogeneous integral domain $\mJ$ of polynomials is finitely generated if and only if the ideal basis theorem holds in $\mJ$.} \PXXIIIitem{3}{For the domain of invariants $\mJ$, the ideal basis theorem holds in the sharper form that every ideal basis formed with respect to the domain of all polynomials is also an ideal basis in $\mJ$, so that, given}
\[
 I=A_1I_1+\cdots+A_kI_k
 \qquad\text{one always has}\qquad
 I=i_1I_1+\cdots+i_kI_k,
\]
where the $A$ are polynomials in the $a,b,\ldots,x,y,\ldots$, and the $i$ are invariants.

The proof of 1. rests in principle on the same arguments as in the algebraic number field; in both cases the existence of an ideal basis follows directly from a general theorem on modules of \NFolio{23}{180}linear forms.\footnote{Cf. my comparative report on the arithmetic theory of algebraic functions, Jahresber. 28 (1920), p. 187 and note 2), p. 188.} It follows directly from 1. that an ideal basis exists for every finitely generated integral domain of polynomials; for homogeneous domains, it is easy to see that the converse also holds. Only in 3. are special properties of invariants used; \textsc{Hilbert} derives 3. from a well-known theorem on the $\Omega$ process, while more recently E. \textsc{Fischer} has shown that---with other general theorems as his starting point---3. can already be inferred from the fact that the general linear group contains, along with each transformation, its contragredient or the complex conjugate of the latter.\footnote{E. \textsc{Fischer}, Über die Endlichkeit der Invarianten. Göttinger Nachrichten 1915, and the Leipzig lecture.}

\textbf{3.} The \emph{actual construction of the basis} rests on a further arithmetic reformulation of finiteness, drawing on the theory of \emph{function fields}. The following holds: \PXXIIIitem{4}{An integral domain $\mJ$ of polynomials is finitely generated if and only if $\mJ$ contains a finitely generated subdomain $\mJ'$ such that $\mJ$ is algebraically integral over $\mJ'$; any integrity basis of $\mJ'$ can then be extended to a basis of $\mJ$ by a fundamental system of these algebraically integral quantities.\footnote{\textsc{Hilbert} shows (Über die vollen Invariantensysteme, Math. Annalen 42 (1893), \S\S~1 and 2) that these facts follow if finiteness is assumed; the reverse implication, from algebraically integral dependence to finiteness, follows from the existence of the rational basis (E. Noether, Körper und Systeme rationaler Funktionen, Math. Annalen 76 (1915), \S~12).}} If, as in the case of invariants, we are dealing specifically with homogeneous domains $\mJ$ in which the ideal basis theorem holds in the sharper form 3., then we can take as an integrity basis of such a domain $\mJ'$ any finite collection of polynomials $I_1,\ldots,I_s$ whose vanishing implies the vanishing of all polynomials from $\mJ$; such a collection always exists. This fact again rests on a general theorem of ideal theory: \PXXIIIitem{5}{For every ideal $\ma$ of polynomials there is a rational integer $r$ such that, for every ideal $\mb$ that vanishes at all zeros of $\ma$, $\mb^r$ is divisible by $\ma$.}

For invariants, one can determine an \emph{upper bound on the degrees} of $I_1,\ldots,I_s$, and hence on their number $s$, that depends only on the degrees of the ground forms we start with. At this point again, special properties of invariants \NFolio{23}{181}are used; the theorem in question says that a system of ground forms specialized to numerical values has a nonzero invariant if and only if $\D=|s_{ik}|\Sic{185}$ is algebraically integral over the transformed coefficients.

From this upper bound K. \textsc{Hentzelt}\footnote{I will shortly publish the work from the papers he left.} has determined an \emph{upper bound on the degrees of the invariants of the integrity basis}, which again depends only on the degrees of the ground forms. He does this by giving an \emph{upper bound} for the \emph{exponent} $r$ in 5. that depends only on the number and the highest degree of the polynomials in an ideal basis of $\ma$, is independent of the coefficients of these polynomials, and can be computed in finitely many steps from the numbers given. In principle this settles the problem completely; the bound given is rather high, though: for a ternary quadratic form, for example, where the discriminant, an invariant of degree 3, already forms the basis of all invariants free of the $x$, \textsc{Hilbert}'s and \textsc{Hentzelt}'s bound runs well into the millions.

\textbf{4.} On the finiteness question for invariants of \emph{subgroups} of the general linear group, we have so far reached only partial results. Following the procedure used by \textsc{Study} for the orthogonal group, the method consists almost entirely in reducing invariants of subgroups to simultaneous invariants of the general linear group. \textsc{Weitzenböck} has done this for invariants under motions and affine invariants, and \textsc{Deruyts} for seminvariants and translation invariants\footnote{For references, cf. \textsc{Weitzenböck}'s encyclopedia article on invariant theory; III E 1.}; how far the method reaches is still undecided. The remark by \textsc{Fischer} mentioned at the end of 2. also settles the finiteness problem for a number of subgroups; in particular, it gives the simplest proof for the orthogonal group. But the example of seminvariants shows---as \textsc{Fischer} has recently pointed out\footnote{Leipzig lecture and Math. Zeitschrift.}---that for subgroups, despite finiteness, the sharper form 3. of the ideal basis theorem need not hold.

The finiteness question here, put in terms of field theory, leads to \textsc{Hilbert}'s question of \emph{relatively integral functions}, that is, whether those integral domains that consist of all polynomials belonging to a field of rational functions are always finitely generated. One fact in this direction---provable by elementary means---is that for the invariants of finite groups a distinguished integrity basis can be given \NFolio{23}{182}directly: the system of coefficients of the Galois resolvent.\footnote{E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann. 77 (1916).}

\textbf{5.} Whether the finiteness theorem for invariants can also be strengthened to require \emph{integer coefficients} has not yet been settled in general. To be sure, as \textsc{Hilbert} showed, the ideal basis theorem holds for the domain of all polynomials with integer coefficients as well; and the connection 2. between ideal basis and integrity basis also still holds\footnote{It follows from this connection, in particular, that the decomposition theorems of general ideal theory as I developed them in Math. Ann. 83 (1921) hold for all finitely generated integral domains.}; but the proof fails for the sharper form 3., which is not necessary. For \emph{binary invariants} \emph{finiteness over the integers} can be proved\footnote{E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen. Göttinger Nachrichten 1919.}; the proof, which strengthens the binary \textsc{Mertens-Hilbert} finiteness proof to integer coefficients, uses not just the ideal basis theorem over the integers but also the decomposition of binary forms into linear forms, and therefore does not carry over to more indeterminates. On a similar basis, on the other hand, \emph{finiteness over the integers} follows for the \emph{invariants of finite groups}, strengthening the proof mentioned above, although once again we get only an existence proof and no actual specification of the basis.\footnote{\S~4 of the paper cited under 11).} Here too, it will probably take further development of function field theory and general ideal theory to reach the goal.

\textbf{6.} I now turn to the \emph{differential invariants} and to the question raised at the beginning of how to reduce them to the theory of algebraic invariants.\par As we know, the underlying group is defined by $x_i=x_i(y)$ as follows:
\srcnumdisplay{(4)}{d x_i=\sum \frac{\partial x_i}{\partial y_k}d y_k;\qquad
 d\delta x_i=\sum \frac{\partial x_i}{\partial y_k}d\delta y_k+
\sum\frac{\partial^2 x_i}{\partial y_k\partial y_l}d y_k\,\delta y_l;\ \ldots .}
To pass to the transformations induced by (4), we can start from an arbitrary function $f(x,d x)=g(y,d y)$; requiring $\delta f,\delta^2f,\ldots$ to be invariant under (4) gives us the transformations of the derivatives of $f$ with respect to $x$ and $d x$. If, for example, we restrict ourselves to forms homogeneous in the $d x$:
\[
 f(x,d x)=\sum a_{i_1\ldots i_n}(x)d x_1^{i_1}\cdots d x_n^{i_n}
 =\sum a'_{j_1\ldots j_n}(y)d y_1^{j_1}\cdots d y_n^{j_n}
 =g(y,d y),
\]
then the $a'$ are linear in the $a$, the $\frac{\partial a'}{\partial y}$ are linear in the $a$ \NFolio{23}{183}and $\frac{\partial a}{\partial x}$, and so on:
\srcnumdisplay{(5)}{a'=A_0(a),\qquad
\frac{\partial a'}{\partial y}=A_1\!\left(a,\frac{\partial a}{\partial x}\right),\qquad
\frac{\partial^2 a'}{\partial y^2}=A_2\!\left(a,\frac{\partial a}{\partial x},\frac{\partial^2 a}{\partial x^2}\right)\Sic{186},\ldots;}
\noindent and the question is one of invariance under (4) and (5). All the quantities that occur, $ a,\ \frac{\partial a}{\partial x},\ldots,\ d x,\ \delta x,\ d\delta x\ldots:\ \frac{\partial x}{\partial y},\ \frac{\partial^2 x}{\partial y^2},\ldots $, are to be treated as indeterminates, so the determinant of each transformation is certainly nonzero. Only when we apply the completed formal theory to particular functions does the question arise of restricting ourselves to functions for which the transformations remain uniquely invertible in a certain domain and enough derivatives exist, just as in the algebraic case, when we specialize to numerical values, we must assume that the determinant $|s_{ik}|$ is nonzero.

Thus when we treat all the arguments that occur as indeterminates, we are dealing with a special linear group not directly accessible to the ordinary algebraic methods, in which the transformations of $d x$ and $a'=A_0(a)$ agree with (1) and the induced transformation (2). The question is whether, by \emph{introducing new arguments}, the transformations (4) and (5) can in general be \emph{reduced} to the general linear group (1) and its \emph{induced transformations} (2).

This is indeed the case; the higher differentials $d^2x,\ d\delta x\ldots$ are to be replaced by the Lagrange derivatives that arise from the variational problem for $f(x,d x)$, and by further combinations that arise from them by polarization (laws of transport in the sense of \textsc{Weyl} and \textsc{Schouten}), all of them cogredient to the $d x$, so their transformation is given by the general linear group (1). The $\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2},\ldots$ (or, more generally, the derivatives of $f$, assumed homogeneous, with respect to $x$ and $d x$), on the other hand, are to be replaced by the coefficients of certain forms obtained from the ``normal forms of the higher variations'' by eliminating the $d^2x,\ d\delta x\ldots$ as described above, and of their ``covariant derivatives''
\[
 [\Omega_i],\quad [\Omega_i^{(1)}],\quad [\Omega_i^{(2)}],\ldots\qquad (i=1,2,\ldots);
\]
and since the $[\Omega_i^{(k)}]$ are invariants under (4) and (5) that depend only on the $d x$ and $\delta x$, these coefficients satisfy the algebraically induced transformations (2).\footnote{E. Noether, Invarianten beliebiger Differentialausdrücke. Göttinger Nachrichten. 1918.} By this \emph{reduction theorem} \NFolio{23}{184}, the theory of differential invariants falls under algebraic invariant theory.

The sequence of the $[\Omega_i]$ ends with $[\Omega_\alpha]$ when $f(x,d x)$ is a homogeneous form of degree $\alpha$ in the $d x$. For quadratic forms, $[\Omega_2]$ is identical with \textsc{Riemann}'s curvature form, and the construction given here is exactly the one \textsc{Riemann} gave in his Latin prize essay and that \textsc{Lipschitz} developed independently, building on \textsc{Riemann}'s habilitation lecture.\footnote{Cf. also my account of \textsc{Riemann} and \textsc{Lipschitz} in no. 28 of the second part of the encyclopedia article by \textsc{Weitzenböck} cited under 7).} The proof of the reduction theorem, which \textsc{Christoffel} and \textsc{Ricci} gave by calculation for quadratic differential forms, rests on introducing ``\textsc{Riemann}'s normal coordinates'', which turn the extremals issuing from a point into straight lines; since any transformation of the $x$ thus corresponds to a linear transformation of the normal coordinates, it is these coordinates that bring about the passage to the general linear group.

The question arises whether there is also such a reduction theorem if, following \textsc{Weyl} and \textsc{Schouten}, we base the definition of the group not on a variational problem but only on a \emph{law of transport}; that is, if, in analogy with the Lagrange derivatives, we set up expressions $\psi_i(d\delta x,d x,\delta x)$ by means of which the higher differentials can be eliminated, with the added restriction---unnecessary in itself, but made by analogy with quadratic differential forms---that the $\psi_i$ be linear in the $d x$ (for arbitrary homogeneous $f(x,d x)$, the polarized Lagrange derivatives are only homogeneous of degree one in $d x$). Requiring the $\psi$ to be cogredient to the $d x$ induces the transformation of their coefficients and thus determines the group in analogy with (5). For invariants of the lowest orders, \textsc{Weitzenböck} has confirmed the reduction theorem by calculation in \textsc{Weyl}'s case; a general approach is still lacking.\footnote{Cf. on this point: \textsc{Weyl}, Raum, Zeit, Materie; \textsc{Schouten}, Math. Zeitschr. 13 (1922); \textsc{Weitzenböck}, Sitzungsber. d. Wiener Akademie, 1920 and 1921.}

\begin{center}
(Received October 26, 1922.)
\end{center}
\endgroup

\PaperStart{24}{1923}{Elimination theory and general ideal theory}\NFolio{24}{229}

\relax
\begin{center}
Math. Ann. 90 (1923), pp. 229--261\\[0.9em]
{\Large\bfseries Elimination theory and general ideal theory.}\\[1.0em]
By\\[0.45em]
Emmy Noether in Göttingen\\[0.6em]
\rule{4em}{0.4pt}
\end{center}

This paper is about fitting elimination theory---in the arithmetic form that I gave to Hentzelt's presentation\footnote{Hentzelt, Kurt: Zur Theorie der Polynomideale und Resultanten. Reworked by E. Noether. Math. Ann. 88 (1922), pp. 53--79; cited as H.-N.} and that can be described as an ideal theory in the polynomial domain---into general ideal theory\footnote{Noether, E.: Idealtheorie in Ringbereichen, Math. Ann. 83 (1921), pp. 24--66; cited as Idealtheorie.}, and at the same time giving a new foundation to the parts that concern zeros. The basic concepts of both theories are briefly collected in \S~1, along with those of field theory\footnote{Steinitz, E.: Algebraische Theorie der Körper, J. f. M. 137 (1910), pp. 167--309; cited as Steinitz.}, so that I can refer to them here.

Fitting the theory into its place and giving it a new foundation turn on four questions: the arithmetic formulation of the concept of dimension; the theory of zeros; the relation between the decomposition theorems for norms and elementary divisors and those of general ideal theory; the characterization of prime ideals and \protect\Example{81}primary ideals by the norm and the elementary divisor form.

The arithmetic formulation of the \emph{concept of dimension} (\S~4) uses chains of prime ideals, the arithmetic equivalent of the fact that there are curves on surfaces and points on curves. This arithmetic formulation, which is shown to agree exactly with the definition by parameters in elimination theory, can be carried over with a slight modification to arbitrary rings. There it gives, along with certain parts of the other questions that also carry over, a precise view of how ideals are built, as I will show elsewhere.

H.-N., as usual, take up the question of \emph{zeros} directly for the given ideal, by going back to successive \NFolio{24}{230}elimination, which still has something of the character of a verification. Now contrast this with the route always taken for polynomials in one variable: one writes the given polynomial as a product of powers of prime functions (primary functions) and constructs for each prime function separately a field of zeros isomorphic to the residue class field. The degree of the prime function gives the degree of this field; the degree of the primary function, however, whose zeros are the same as those of the prime function, gives the degree of the ring of residue classes modulo that primary function. Passing to the Galois extension field for each prime function gives the decomposition into linear factors; and with that, the question of zeros, decomposition into linear factors, and multiplicity is settled for the original polynomial. In just the same way (\S~3), the system of residue classes modulo a prime ideal is extended by forming quotients to the residue class field, and a field of zeros is constructed that is isomorphic to it. This field of zeros contains a subfield generated by adjoining indeterminates---say $x_{i+1},\ldots,x_n$; the degree of the norm gives the degree over this subfield. At the same time, passing to the Galois extension field gives the decomposition of the elementary divisor form, and thus of the norm, into linear factors. For the corresponding primary ideal, however, the zeros are the same; the decomposition comes with it, since the norm is a power of the elementary divisor form of the prime ideal (\S~2); the degree of the norm gives the degree of the ring of residue classes modulo the primary ideal over the subfield derived from the indeterminates.

The question of the zeros of an arbitrary ideal thus comes down to the \emph{relation between the decomposition theorems for norms and elementary divisors and those of general ideal theory} (\S~5). The fact that the zeros of the ideal are made up of the zeros of its individual associated prime ideals is matched by the decomposition of the norm into greatest primary factors, which are powers of the elementary divisor forms of the individual associated prime ideals\footnote{This parallel between elimination theory and general ideal theory does not hold in Kronecker's elimination theory; cf. H.-N., note 4).}; this gives the decomposition of the norm into linear factors in general. As for multiplicity, H.-N. interpret it through the fundamental ideals and their components: the degree of a greatest primary factor of the norm is the number of linearly independent residue classes---after adjoining $x_{i+1},\ldots,x_n$---of the fundamental ideal of the $(i-1)$th stage modulo a component of the fundamental ideal of the $i$th stage. Now the fundamental ideal of the $(i-1)$th stage is shown to be \NFolio{24}{231}identical with the isolated component of the decomposition uniquely defined by all prime ideals of dimension higher than $n-i$; a component of the fundamental ideal of the $i$th stage, on the other hand, is shown to be identical with the isolated component of the decomposition defined by the prime ideal corresponding to the factor of the norm and all prime ideals of higher dimension. And the degree of the corresponding factor of the norm---after adjoining $x_{i+1},\ldots,x_n$---is the degree of the subring of residue classes modulo this component that consists only of classes from the fundamental ideal of the $(i-1)$th stage.

The \emph{characterization of prime ideals and proper primary ideals} (\S~6) follows directly from considering the residue class fields. If the original coefficient domain is a perfect field, then the norms and elementary divisor forms of prime ideals are prime functions, those of proper primary ideals are proper primary functions, and conversely. With an imperfect field as coefficient domain, we can give only conditions that are either necessary or sufficient; as examples show, the norm of a prime ideal can be properly primary, and the elementary divisor form of a proper primary ideal can be a prime function. More precisely, in characteristic $p$ the norm of a prime ideal is the $p^g$th power ($g\geqq0$) of its elementary divisor form; whereas for proper primary ideals whose elementary divisor form is a prime function, the norm can be any power, as examples again show. Finally, we consider \emph{absolute prime ideals} (\S~7), that is, ideals that remain prime when the coefficient domain is extended to an algebraically closed field. For absolute prime ideals with coefficients in a (finite) algebraic number field, the characterization lets us carry over a theorem first stated by A. Ostrowski for absolute prime functions: the property of being a prime ideal is preserved modulo every prime ideal of the number field, with at most finitely many exceptions.

Let me also point out the analogy between this last question and ideal theory in algebraic number fields. The elementary divisor form of such an ideal is to be taken as the smallest rational integer divisible by the ideal (note~$^{10)}$), which for a prime ideal is thus always a prime number, while conversely an ideal is prime as soon as its norm is a prime number; the proofs also run in exact parallel. The examples given above thus show that over an imperfect field we have the analogue of prime ideals of higher degree and of ramification ideals, whereas over a perfect field there are only prime ideals of degree one and no ramification ideals.

\subsection*{\S~1. Basic concepts of elimination theory, general ideal theory, and field theory.}

1. \emph{The domain.} Let $\bar{\mathfrak{J}}$ denote \NFolio{24}{232}the integral domain of all polynomials in $y_1,\ldots,y_n$ with coefficients in an abstractly defined field $\mathsf{P}$. Apply to the $y$ a transformation with indeterminates $u_{\mu\nu}$ as coefficients\footnote{With \S~3 and what follows in mind, the transformation is somewhat more general than in H.-N., so that all the results there hold all the more.}:
\srcnumdisplay{(1)}{y_1=u_{11}x_1+\cdots+u_{1n}x_n;\ \ldots;\ y_n=u_{n1}x_1+\cdots+u_{nn}x_n,}
\noindent with inverse
\srcnumdisplay{(1')}{x_1=t_{11}y_1+\cdots+t_{n1}y_n;\ \ldots;\ x_n=t_{1n}y_1+\cdots+t_{nn}y_n,}
\noindent and adjoin the $u_{\mu\nu}$ or---what amounts to the same thing, since each set can be expressed rationally in terms of the other---the $t_{\mu\nu}$ to $\mathsf{P}$, giving the coefficient domain $\mathsf{P}(u)=\mathsf{P}(t)$; let $\mathfrak{J}$ denote the integral domain of all polynomials in $x_1,\ldots,x_n$ with coefficients in $\mathsf{P}(u)$. Elimination theory starts from the domains $\mathfrak{J}$ and $\bar{\mathfrak{J}}$; we consider ideals $\fraka,\frakb,\ldots$ in $\mathfrak{J}$ and $\bar{\fraka},\bar{\frakb},\ldots$ in $\bar{\mathfrak{J}}$. As usual, an ideal in an arbitrary ring is defined by the conditions that along with $\alpha$ and $\beta$ it contains $\alpha-\beta$, and along with $\alpha$ it contains $\lambda\alpha$, where $\lambda$ may be any ring element; let $\frako$ always denote the unit ideal consisting of all elements.

2. \emph{Transformed ideals.} An ideal $\frakm$ in $\mathfrak{J}$ is called transformed if it arises from an ideal $\barfrakm$ in $\bar{\mathfrak{J}}$ by (1) on adjoining the $u_{\mu\nu}$ or the $t_{\mu\nu}$. Thus, as $\bar f(y)$ or $\bar g(y)$ runs through all polynomials of $\barfrakm$, $\frakm$ consists of all the linear combinations
\[
 f(x)=\sum U_\lambda(u)\bar f_\lambda(y)=\sum U_\lambda(u)f_\lambda(x)
\]
or, equivalently,
\[
 g(x)=\sum T_\lambda(t)\bar g_\lambda(y)=\sum T_\lambda(t)g_\lambda(x);
\]
in particular, these include all $f_\lambda(x)=\bar f_\lambda(y)$, or, what amounts to the same thing, all $g_\lambda(x)=\bar g_\lambda(y)$. Since $f(x)$ or $g(x)$ is determined only up to a factor from $\mathsf{P}(u)=\mathsf{P}(t)$, we may take the $U_\lambda,T_\lambda$ without loss of generality to be power products of the $u$ or the $t$, respectively. The polynomials $f(x),g(x)$ again become polynomials of $\frakm$ if $U,T$ are replaced by any other power products, in particular by interchanging the columns of (1) or the rows of (1'); thus, along with any polynomial, $\frakm$ contains all those that arise from it by permuting the $x$, provided only that the corresponding permutations are made in the \NFolio{24}{233}coefficients depending on $u$ or $t$. Unless expressly stated otherwise, all ideals that occur below are to be taken as transformed. Composing (1) with $x_i=v_{i1}z_1+\cdots+v_{in}z_n$ turns untransformed ideals into transformed ideals in the polynomial domain of the $z$ with coefficients in $\mathsf{P}(u,v)$, while for transformed ideals this composition amounts only to replacing the $u_{\mu\nu}$ by bilinear combinations of the $u,v$.

3. \emph{Notation.} Throughout, let $f^{(i)},g^{(i)},\ldots,a^{(i)},b^{(i)},\ldots$ denote polynomials in $\mathfrak{J}$ that do not involve $x_1,\ldots,x_{i-1}$.

4. \emph{Fundamental ideals.} To each ideal $\frakm$ we assign $n$ fundamental ideals $\frakg_0,\frakg_1,\ldots,\frakg_{n-1}$ by the following rule: the fundamental ideal of the $(i-1)$th stage $\frakg_{i-1}$ contains all and only those polynomials $G(x)$ for which there is a polynomial---in general varying with $G(x)$---$b^{(i)}\ne 0$ such that $b^{(i)}G(x)\equiv0(\frakm)$. Since an ideal basis exists, there is also at least one $B^{(i)}$ that is fixed for all $G(x)$, so that {\let\veqno\leqno
\begin{equation}
 B^{(i)}\frakg_{i-1}\equiv0(\frakm),\qquad B^{(i)}\ne0 . \tag{2}
\end{equation}
} The fundamental ideals of transformed ideals are themselves transformed ideals (H.-N., Theorem VI). The fundamental ideal of the $i$th stage $\frakg_i$ can also be defined as the ideal that $\frakm$ becomes when $x_{i+1},\ldots,x_n$ are adjoined to $\mathsf{P}(u)$, if we restrict ourselves---as we then can without loss of generality---to polynomials with no denominators in $x_{i+1},\ldots,x_n$; $\frakg_0$ is always the unit ideal $\frako$.

5. \emph{Representation of ideals by modules, elementary divisors, and individual norms.} If we regard each polynomial $f(x)$ as a linear form in the power products $\xi$ of $x_1,\ldots,x_{i-1}$, with polynomials $a^{(i)}$ as coefficients, the ideal $\frakm$ becomes a module $\frakM_{i-1}$ of linear forms over the domain of the $a^{(i)}$; that is, $\frakM_{i-1}$ contains the difference of any two of its linear forms, and along with a linear form $l(\xi)$ it contains $a^{(i)}l(\xi)$ for arbitrary $a^{(i)}$. The fundamental module of such a module $\frakM$ is the set of all linear forms $g(\xi)$ for which $b^{(i)}g(\xi)\equiv0(\frakM)$ with $b^{(i)}\ne0$; thus in the module representation the fundamental ideal $\frakg_{i-1}$ becomes the fundamental module $\frakG_{i-1}$ of $\frakM_{i-1}$. Both $\frakM_{i-1}$ and $\frakG_{i-1}$ depend on infinitely many indeterminates $\xi$, though only finitely many of these occur in any one linear form. The characteristic property of $\frakM_{i-1}$ is that when $x_{i+1},\ldots,x_n$ are adjoined to $\mathsf{P}(u)$ it has only \emph{finitely many elementary divisors different from the unit}; that is, after this adjunction, $\frakG_{i-1}$ and $\frakM_{i-1}$ admit a representation by bases---with $\zeta$ denoting new indeterminates related to the $\xi$ by an invertible linear transformation polynomial in $x_i$, so that $\zeta_i=r_i(\xi),\ \xi_k=s_k(\zeta)$ \NFolio{24}{234}each involve only finitely many of these indeterminates---of the form {\csname tagsleft@true\endcsname
\begin{align}
\frakG_{i-1}&=(\zeta_0,\zeta_1,\ldots,\zeta_\sigma,\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots); \notag\\
\frakM_{i-1}&=(E^{(i)}\zeta_0,E_1^{(i)}\zeta_1,\ldots,E_\sigma^{(i)}\zeta_\sigma,
\zeta_{\sigma+1},\ldots,\zeta_{\sigma+\nu},\ldots), \tag*{\raisebox{9.5pt}[0pt][0pt]{(3)}}
\end{align}
} where each $E_\mu^{(i)}$ divides the preceding one (H.-N., (24) and (28)).

The \emph{highest elementary divisor} $E^{(i)}$ is also defined as the greatest common divisor---in the polynomial sense---of all the $B^{(i)}$ occurring in (2); it can be taken to be polynomial and primitive in $x_{i+1},\ldots,x_n$, and is then regular in $x_i$, that is, $E^{(i)}$ contains the term $x_i^\lambda$ with nonzero coefficient if it has degree $\lambda$ in the $x$.

The product $R^{(i)}$ of all elementary divisors occurring in (3) is called the norm of $\frakG_{i-1}$ modulo $\frakM_{i-1}$, or the \emph{individual norm} of the ideal $\frakm$; in symbols, bearing in mind that $\frakm$ becomes $\frakg_i$ when $x_{i+1},\ldots,x_n$ are adjoined:
\begin{equation*}
 R^{(i)}=E^{(i)}E_1^{(i)}\cdots E_\sigma^{(i)}
 =N(\frakG_{i-1}\mid\frakM_{i-1})=N(\frakg_{i-1}\mid\frakg_i).
\end{equation*}
As (3) shows, after adjoining $x_{i+1},\ldots,x_n$, $R^{(i)}$ is the determinant of the substitution taking $\frakG_{i-1}$ to $\frakM_{i-1}$, and the degree of $R^{(i)}$ gives the number of linearly independent residue classes over $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ of $\frakG_{i-1}$ modulo $\frakM_{i-1}$, and thus of $\frakg_{i-1}$ modulo $\frakg_i$; $R^{(i)}$ can be taken to be polynomial and primitive in $x_{i+1},\ldots,x_n$, and is then regular in $x_i$. We can compute $R^{(i)}$ as the greatest common divisor---in the polynomial sense---of all determinants of order $\varrho$ of any module $\frakM^*_{i-1}$ of rank $\varrho$ for which the system of residue classes $\frakG^*_{i-1}\mid\frakM^*_{i-1}$ is isomorphic to $\frakG_{i-1}\mid\frakM_{i-1}$, where $\frakG^*_{i-1}$ denotes the fundamental module of $\frakM^*_{i-1}$; such a module always exists (H.-N., Theorem VII and \S~5).

6. \emph{Elementary divisor form and norm (resultant form) of ideals.} The product $E_\frakm=E^{(1)}E^{(2)}\cdots E^{(n)}$ of all highest elementary divisors is called the \emph{elementary divisor form}, and the product $R_\frakm=R^{(1)}R^{(2)}\cdots R^{(n)}$ of all individual norms is called the \emph{norm} (resultant form)\footnote{H.-N. use only the term resultant form; the term norm reflects the arithmetic properties.} of $\frakm$. The elementary divisor form and the norm are divisible by the ideal; the norm is divisible by the elementary divisor form, and some power of the latter is divisible by the norm. More generally, we also have: {\csname tagsleft@true\endcsname
\begin{align}
 E^{(i)}\frakg_{i-1}&\equiv0(\frakg_i),
& E^{(n)}\cdots E^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{and consequently}\notag\\
 R^{(i)}\frakg_{i-1}&\equiv0(\frakg_i),
& R^{(n)}\cdots R^{(i)}\frakg_{i-1}&\equiv0(\frakm),\quad\text{(H.-N., Theorem VIII)}. \tag*{\raisebox{8.5pt}[0pt][0pt]{(4)}}
\end{align}
} Further, if $\frakm$ is divisible by $\frakn$ and the norms $R_\frakm$ and $R_\frakn$ agree, then \emph{the ideals $\frakm$ and $\frakn$ agree as well} (H.-N., Theorem IX). If we bear in mind that for a divisor of $\frakm$ agreement of $R^{(1)},R^{(2)},\ldots$ implies agreement of the fundamental ideals $\frakg_1,\frakg_2,\ldots$, and that \NFolio{24}{235}we always have $\frakg_0=\frako$, we get just as before: if $\frakn$ is a \emph{proper divisor} of $\frakm$, then the first individual norm of $\frakn$ that differs from the corresponding one for $\frakm$ is a \emph{proper divisor}\footnote{Later factors of $R_\frakn$, on the other hand, can be multiples of the corresponding factors of $R_\frakm$; for example, this always happens if $\frakm$ is prime and $\frakn$ is not the unit ideal.}. \emph{If $\frakm$ contains a polynomial $G^{(i)}\ne0$}, then by definition $\frakg_0,\frakg_1,\ldots,\frakg_{i-1}$ are all the \emph{unit ideal}; and so, by the property stated in 5 that individual norms give the number of linearly independent residue classes, $R^{(1)},\ldots,R^{(i-1)}$ are all equal to the \emph{unit}; consequently $E^{(1)},\ldots,E^{(i-1)}$ are equal to the \emph{unit} as well.

7. \emph{Decomposition of the individual norms and elementary divisors; components of the fundamental ideals.} By a prime function we mean a polynomial irreducible over $\mathsf{P}(u)$, and by a primary function a power of a prime function; a proper primary function is one that is not also a prime function, so that the power is higher than the first. A decomposition of a polynomial into greatest primary factors is one in which each factor is a primary function but the product of any two factors is no longer primary\footnote{The definitions of prime function and primary function could also be framed in exact analogy with 11, simply by replacing the word ideal by polynomial. The greatest primary factors are the analogue of the greatest primary components of the decomposition in 12.}. The decomposition of the individual norm $R^{(i)}=N(\frakg_{i-1}\mid\frakg_i)$ into greatest primary factors $Q_\lambda^{(i)}$ corresponds to a representation of $\frakg_i$ as a least common multiple $ \frakg_i=[\frakr_1,\frakr_2,\ldots,\frakr_\alpha] $, such that $Q_\lambda^{(i)}=N(\frakg_{i-1}\mid\frakr_\lambda)$; here $\frakr_\lambda$ has $\frakg_{i-1}$ as its fundamental ideal of the $(i-1)$th stage and coincides with its fundamental ideal of the $i$th stage; the $\frakr_\lambda$ are called the \emph{components of the fundamental ideals}. The highest elementary divisor of $\frakr_\lambda$ is the greatest common divisor---in the polynomial sense---of $Q_\lambda^{(i)}$ and $E^{(i)}$, and thus a greatest primary factor of $E^{(i)}$. The $\frakr_\lambda$ are uniquely determined by the behavior just described for their fundamental ideals and by the requirement that either the individual norm or the highest elementary divisor be a greatest primary factor of $R^{(i)}$ or $E^{(i)}$, respectively (H.-N., Theorem X).

8. \emph{Concept of dimension.} We assign the ideal $\frakm$ highest dimension $n-i$ if $R^{(i)}$ is the first individual norm different from the unit---or, what is equivalent by 6, if $\frakg_i$ is the first fundamental ideal different from the unit ideal; the unit ideal $\frako$ is assigned dimension $-1$. If only \emph{one} individual norm $R^{(i)}$ different from the unit \NFolio{24}{236}occurs, so that $\frakg_i=\frakg_{i+1}=\cdots=\frakm$, the highest dimension is also called the dimension of $\frakm$. If $\frakm$ contains a polynomial $G^{(i)}\ne0$, its highest dimension is at most $n-i$, as the remark at the end of 6 shows. If $\frakm$ has highest dimension $n-i$ and $\frakn$ is a divisor of $\frakm$, the highest dimension of $\frakn$ is thus at most $n-i$.

9. \emph{Norm (resultant form) and zeros.} By zeros of an ideal $\frakm$ we mean all systems of values of $x_1,\ldots,x_i$ ($i=1,2,\ldots,n$) in a suitable algebraic extension field of $\mathsf{P}(u;x_{i+1},\ldots,x_n)\Sic{188}$ at which---with $x_{i+1},\ldots,x_n$ adjoined to the coefficient domain---all polynomials of $\frakm$ vanish. After this adjunction, each factor $R^{(i)}$ of the norm (resultant form) has as many corresponding zeros of $\frakm$ as the degree of $R^{(i)}$ indicates; and $R^{(i)}$, written in bilinear combinations $w_{\mu\nu}$ of the $u_{\mu\nu}$ and further indeterminates $v$, admits the explicit decomposition:
\begin{equation}
 R^{(i)}=\prod\{z-(v_1\bar{x}_{1\nu}+\cdots+v_{i-1}\bar{x}_{i-1,\nu}+v_i\bar{x}_{i,\nu})\Sic{189}\}^{\lambda_\nu}, \notag,
\end{equation}
where $\bar{x}_{1\nu},\ldots,\bar{x}_{i\nu}$ denotes a system of zeros that belong together (H.-N., Theorem XIII; a new foundation will be given in \S~3). Thus among the zeros of an ideal of highest dimension $n-i$ there are some that depend on $(n-i)$ parameters, but none that depend on more parameters; this shows that the concept of dimension given in 8 agrees with the usual formulation.

10. \emph{The ring of general ideal theory.} The domain we start from is a commutative ring in which the \emph{theorem of the finite chain} holds: every chain of ideals $\fraka,\fraka_1,\ldots,\fraka_\nu,\ldots$ in which each $\fraka_\lambda$ is a proper divisor---in the ideal sense---of the one immediately preceding it breaks off after finitely many steps. This requirement is equivalent to the requirement that every ideal have an ideal basis (Idealtheorie, Theorem I), so it holds in particular for the polynomial domain. In 11, 12, and 13 below we work in this general ring.

11. \emph{Prime ideals and primary ideals.} An ideal $\frakp$ is called a prime ideal if divisibility of a product by $\frakp$ implies divisibility of at least one factor; $\frakq$ is called a primary ideal---or primary---if divisibility of a product by $\frakq$ implies divisibility of one factor or of a power of each factor. In symbols:
\[
 \mathfrak{a}\not\equiv0(\frakp),\quad \mathfrak{b}\not\equiv0(\frakp)\quad\hbox{implies}\quad \mathfrak{a}\mathfrak{b}\not\equiv0(\frakp);
\]

\[
 \mathfrak{a}\not\equiv0(\frakq),\quad \mathfrak{b}^\varkappa\not\equiv0(\frakq)\ \hbox{for every power }\varkappa\quad\hbox{implies}\quad \mathfrak{a}\mathfrak{b}\not\equiv0(\frakq).
\]
For every primary ideal $\frakq$ there is exactly one associated prime ideal $\frakp$ that divides $\frakq$ and a power of which is divisible by $\frakq$: $\frakq\equiv0(\frakp)$; $\frakp^\rho\equiv0(\frakq)$; here $\frakp$ consists of all ring elements some power of which is divisible by $\frakq$. As the definition shows, every prime ideal is also primary; by proper primary ideals we mean those that are not also prime, so that $\rho>1$.

12. \emph{The decomposition theorem.} \NFolio{24}{237}A representation $\fraka=[\frakq_1,\ldots,\frakq_\alpha]$ of an ideal as a least common multiple is called shortest if no $\frakq$ divides the least common multiple of the others---its complement; it is called a representation by greatest primary components if every $\frakq$ is primary but the least common multiple of any two $\frakq$ is not primary. Every ideal admits a shortest representation by \emph{finitely many greatest primary components}; in any two different such representations \emph{the number of components} and the \emph{associated prime ideals}, which are all \emph{distinct} from one another, \emph{agree}. The prime ideals thus uniquely determined are called the prime ideals, or the associated prime ideals, of the ideal (Idealtheorie, Theorem IX).

13. \emph{Isolated components of the decomposition.} An ideal $\frakr=[\frakq_{i_1},\ldots,\frakq_{i_\tau}]$ is called an isolated component of the decomposition of $\fraka$ if the $\frakq_{i_\lambda}$ occur in at least one shortest representation of $\fraka$ by greatest primary components and satisfy the condition that none of their associated prime ideals divides any of the remaining prime ideals of $\fraka$. The \emph{isolated components} of the decomposition \emph{are uniquely determined by their prime ideals}; in particular, the isolated greatest primary components are uniquely determined (Idealtheorie, Theorem XIII).

14. \emph{Characteristic, perfect and imperfect fields, extensions of the first kind.} A field $\Omega$ is said to have characteristic zero if the prime field contained in $\Omega$ and derived from the identity element is of the type of the field of rational numbers; it has characteristic $p$ if this prime field is of the type of the system of residue classes modulo a prime number $p$. A field $\Omega$ is called perfect if every prime function with coefficients in $\Omega$ splits into distinct linear factors in a suitable extension field, and imperfect otherwise. Every field of characteristic zero is perfect; a field of characteristic $p$, however, is perfect if and only if it contains, along with each element, its $p$th root. A prime function over an imperfect field is a polynomial of degree $r$ in $x^{p^f}$, and in a suitable extension field it splits into $p^f$th powers of $r$ distinct linear factors; $f$ is called the exponent. A prime function is said to be of the first kind if it splits into \NFolio{24}{238}distinct linear factors in a suitable extension field, so that the exponent $f$ is zero; an extension is said to be of the first kind if every element is of the first kind, that is, is a zero of a prime function of the first kind. Every extension formed by adjoining an element of the first kind is of the first kind; over perfect fields there are only extensions of the first kind (Steinitz, \S~11 and \S~13).

15. \emph{Reduced degree and exponent of a finite extension.} If $\mathfrak{L}$ is a finite extension of an imperfect field $\Omega$, then $\mathfrak{L}$ contains a subfield $\mathfrak{L}_0$ of degree $r$ that is of the first kind over $\Omega$ and consists of all and only those elements of $\mathfrak{L}$ that are of the first kind. The $p^f$th power of every element of $\mathfrak{L}$ belongs to $\mathfrak{L}_0$, and there are elements of $\mathfrak{L}$ of degree exactly $rp^f$. We call $r$ the reduced degree and $f$ the exponent of the finite extension (Steinitz, \S~14, 1 and \S~14, 5).

\subsection*{\S~2. Elementary divisor form and norm of the prime ideals and primary ideals. Divisors of the prime ideals.}

From now on we work throughout in the polynomial domain defined in \S~1, 1. First we must show that for prime ideals and primary ideals, too, we can restrict ourselves to transformed ideals, by

\emph{Lemma I.} \emph{The transformed ideal $\frakp$ of a prime ideal $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ is prime, and the transformed ideal $\frakq$ of a primary ideal $\bar{\frakq}$ in $\bar{\mathfrak{J}}$ is primary. \textup{In other words,} the property of being a prime ideal or a primary ideal is preserved when the $u_{\mu\nu}$ are adjoined to $\mathsf{P}$.}

Suppose, then, that $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$, where $\fraka$ and $\frakb$ need not be transformed ideals; say $a(x)\not\equiv0(\frakp)$, $b(x)\not\equiv0(\frakp)$, where $a(x)$ and $b(x)$ are polynomials from $\fraka$ and $\frakb$. Inverting (1) as in (1') gives---with $T$ taken without loss of generality to denote power products of the $t_{\mu\nu}\Sic{190}$---\[
 a(x)=\sum T_j \bar a_j(y);\qquad b(x)=\sum T_j \bar b_j(y),
\]
and at least one $\bar a_j(y)$ and one $\bar b_j(y)$ must fail to be divisible by $\bar{\frakp}$. Let $\bar a_r(y)\not\equiv0(\bar{\frakp})$ and $\bar b_s(y)\not\equiv0(\bar{\frakp})$ be the highest such terms in the two expressions under any lexicographic ordering of the $T$; then $\bar a_r(y)\bar b_s(y)\not\equiv0(\bar{\frakp})$, so $a(x)b(x)\not\equiv0(\frakp)$ and hence $\fraka\frakb\not\equiv0(\frakp)$, which shows that $\frakp$ is prime. The proof plainly rests on the fact that the system of residue classes modulo a prime ideal forms a ring without zero divisors, a property preserved when indeterminates are adjoined.

Similarly, suppose $\fraka\not\equiv0(\frakq)$ and $\frakb^\varkappa\not\equiv0(\frakq)$ for \NFolio{24}{239}every power $\varkappa$. Then the existence of an ideal basis again implies that there must be an $a(x)$ from $\fraka$ and a $b(x)$ from $\frakb$ such that $a(x)\not\equiv0(\frakq)$ and $b(x)^\varkappa\not\equiv0(\frakq)$ for every power $\varkappa$; for otherwise a power of $\frakb$ would be divisible by $\frakq$.

Set $a(x)b(x)=c(x)$, and let $\fraka^*,\frakb^*,\frakc^*$ denote the ideals derived from the coefficients $\bar a_j(y),\bar b_j(y),\bar c_j(y)$ of $a(x),b(x),c(x)$, respectively. Then $\frakb^{*\varkappa}\not\equiv0(\bar{\frakq})$ for every power $\varkappa$, since otherwise $b(x)^\varkappa$ would be divisible by $\frakq$; and since $\fraka^*\not\equiv0(\bar{\frakq})$, we must also have $\fraka^*\frakb^{*\lambda}\not\equiv0(\bar{\frakq})$ for every power $\lambda$. But by the Dedekind–Mertens theorem\footnote{Cf. H.-N., p. 63 and note 13).} there is an exponent $h$ such that $\fraka^*\frakb^{*h}=\frakb^{*h-1}\frakc^*$; hence we must have $\frakc^*\not\equiv0(\bar{\frakq})$. This gives $c(x)\not\equiv0(\frakq)$ and so $\fraka\frakb\not\equiv0(\frakq)$, which proves that $\frakq$ is primary.

We can also restrict ourselves to transformed ideals when representing an ideal as a least common multiple, by

\emph{Lemma II.} \emph{A representation $\barfrakm=[\bar{\frakc}_1,\ldots,\bar{\frakc}_\alpha]$ in $\bar{\mathfrak{J}}$ gives a representation $\frakm=[\frakc_1,\ldots,\frakc_\alpha]$ in $\mathfrak{J}$, where the $\frakc_\lambda$ denote the transforms of the $\bar{\frakc}_\lambda$. In particular, in every shortest representation by greatest primary components \textup{(\S~1, 12.)}, these components can be taken to be transformed.}

Indeed, $\frakm$ is divisible by $[\frakc_1,\ldots,\frakc_\alpha]$, since every polynomial $f(x)$ of $\frakm$---if necessary after multiplication by a suitable power of $u_{\mu\nu}$---has the form $\sum U_i\bar f_i(y)$, where each $\bar f_i(y)$, as a polynomial of $\barfrakm$, is by hypothesis divisible by all the $\bar{\frakc}_\lambda$. Conversely, if $f(x)$ is divisible by every $\frakc_\lambda$, it has the form above and is therefore divisible by $\frakm$. Thus if we start from a decomposition into greatest primary components in $\bar{\mathfrak{J}}$, we get a decomposition $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ in $\mathfrak{J}$; here the $\frakq$ are primary by Lemma I, as transforms of primary ideals, and they are greatest primary components, since distinct associated prime ideals $\bar{\frakp}$ in $\bar{\mathfrak{J}}$ correspond to distinct $\frakp$ in $\mathfrak{J}$.

We now come to a first characterization of prime ideals and primary ideals by their elementary divisor form and norm, without yet separating prime from primary completely. The following holds in exact analogy with ideal theory in algebraic number fields\footnote{The highest elementary divisor of an ideal in an algebraic number field is to be taken as the smallest rational integer divisible by the ideal: in particular, the prime number divisible by a prime ideal, or the power of a prime number divisible by a primary ideal (a power of a prime ideal). For every ideal $\fraka^*$ is also a module $\mathfrak{A}^*$ of linear forms in the elements $\omega_1,\ldots,\omega_n$ of a field basis, and $(\omega_1,\ldots,\omega_n)$ is the fundamental module of $\mathfrak{A}^*$; the smallest rational integer divisible by $\fraka^*$ is thus the highest elementary divisor of this module $\mathfrak{A}^*$; the norm of $\fraka^*$, on the other hand, is the product of all the elementary divisors of $\mathfrak{A}^*$.}:

\leavevmode \NFolio{24}{240}\emph{Theorem I.} \emph{The elementary divisor form of a prime ideal is a prime function, and the norm is a power of this prime function. For primary ideals the elementary divisor form and norm are primary functions, namely powers of the same prime function, which is itself the elementary divisor form of the associated prime ideal. For prime ideals and primary ideals, highest dimension coincides with dimension without qualification; this dimension is the same for a primary ideal and its associated prime ideal.}

Theorem I obviously holds for the unit ideal, whose elementary divisor form and norm are both the unit. Now let the prime ideal $\frakp$ have highest dimension $(n-i)$; by (4) in \S~1, 6, we have
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakp),\quad\hbox{but}\quad
 E^{(n)}\cdots E^{(i+1)}\not\equiv0(\frakp),
\]
since otherwise $\frakp$ would have highest dimension at most $n-i-1$ by \S~1, 8. Hence $\frakg_i\equiv0(\frakp)$, so $\frakp$ coincides with its fundamental ideal of the $i$th stage and consequently also with $\frakg_{i+1},\frakg_{i+2},\ldots$. Thus $R^{(i+1)}=N(\frakg_i\mid\frakg_{i+1})$, $R^{(i+2)},\ldots$ are the unit, and so are $E^{(i+1)},E^{(i+2)},\ldots$, as divisors of $R^{(i+1)},R^{(i+2)},\ldots$; the elementary divisor form is therefore $E^{(i)}$, which must be a prime function $P^{(i)}$. For by \S~1, 5, and since $\frakg_{i-1}$ is the unit ideal, $E^{(i)}$ is defined as the greatest common divisor---in the polynomial sense---of all $B^{(i)}$ divisible by $\frakp$; hence $E^{(i)}=C_1^{(i)}C_2^{(i)}\equiv0(\frakp)$ would imply that $E^{(i)}$ divides one of its factors $C_1^{(i)}$ or $C_2^{(i)}$. But since some power of $E^{(i)}$ is divisible by $R^{(i)}$, $R^{(i)}$ is a power---possibly the first---of this prime function $P^{(i)}$; at the same time, $R^{(i)}$ is the norm of $\frakp$. Finally, since only one individual norm $R^{(i)}$ different from the unit occurs, the highest dimension of $\frakp$ coincides with its dimension without qualification.

Similarly, let the primary ideal $\frakq$ have highest dimension $n-i$; then, as above, we have
\[
 E^{(n)}\cdots E^{(i+1)}\frakg_i\equiv0(\frakq),\quad
 (E^{(n)}\cdots E^{(i+1)})^\varkappa\not\equiv0(\frakq)
\]
for every power $\varkappa$; hence, as above, $\frakq=\frakg_i$, its elementary divisor form is $E^{(i)}$, its norm is $R^{(i)}$, and its highest dimension is its dimension without qualification. This dimension agrees with that of the associated prime ideal. For from $\frakp^\rho\equiv0(\frakq)$ and $\frakq\equiv0(\frakp)$ it follows that \NFolio{24}{241}the dimension $(n-i)$ of $\frakp$ is at most that of $\frakq$, and that of $\frakq$ is at most that of $\frakp^\rho$; from $(P^{(i)})^\rho\equiv0(\frakp^\rho)$, where $P^{(i)}$ denotes the elementary divisor form of $\frakp$, we see that this last highest dimension is at most $n-i$. Thus $n-i$ is the dimension of both $\frakp$ and $\frakq$. Moreover, from $(P^{(i)})^\rho\equiv0(\frakq)$ it follows that $E^{(i)}$---as the greatest common divisor of all $B^{(i)}$ in $\frakq$---is a power of $P^{(i)}$, possibly the first, and hence that the same holds for $R^{(i)}$. This proves all parts of Theorem I.

A characterization of prime ideals by means of dimension is given by

\emph{Theorem II.} \emph{A prime ideal has no proper divisor of the same highest dimension; conversely, every ideal with this property is prime.}

The proof rests on

\emph{Lemma III.} \emph{If a prime ideal $\frakp$ of polynomials with coefficients in a field $\Omega$ has only finitely many residue classes linearly independent over $\Omega$, then $\frakp$ has no proper divisor other than the unit ideal; \textup{in other words,} the system of residue classes modulo $\frakp$ forms a field.}

The hypothesis says that there is a finite number $k$ such that any $(k+1)$ residue classes satisfy a linear relation with coefficients in $\Omega$---more precisely, in the residue class field $(\Omega)$ represented by all the elements of $\Omega$---but there is at least one system of $k$ residue classes linearly independent over $(\Omega)$; it follows at once that every residue class can be expressed linearly in terms of any system of $k$ linearly independent classes. Now let $\fraka$ be a proper divisor of $\frakp$, and let $a(z)\not\equiv0(\frakp)$ be a polynomial of $\fraka$; then $c_1f_1(z)+\cdots+c_kf_k(z)\not\equiv0(\frakp)$ also implies $ c_1a(z)f_1(z)+\cdots+c_ka(z)f_k(z)\not\equiv0(\frakp) $; but this means that, like the residue classes of $f_1,\ldots,f_k$, those of $af_1,\ldots,af_k$ form a system of $k$ linearly independent classes, in terms of which the identity class, in particular, can therefore be expressed linearly. Thus $\fraka$ is the unit ideal; in other words, the system of residue classes forms a field, since for every $a(z)\not\equiv0(\frakp)$ there is an $f(z)$ such that $1\equiv a(z)f(z)(\frakp)$.

For the first part of Theorem II we need only note that any prime ideal of dimension $(n-i)$---more generally, any ideal of highest dimension $(n-i)$---has only finitely many residue classes linearly independent over $\mathsf{P}(u;x_{i+1},\ldots,x_n)$, namely (\S~1, 5.) as many as the degree of $R^{(i)}$ indicates, since $\frakg_{i-1}$ is the unit ideal here. Thus every proper divisor $\fraka$ of $\frakp$ becomes the unit ideal when $x_{i+1},\ldots,x_n$ are adjoined to $\mathsf{P}(u)$; in other words, the fundamental ideal of the $i$th stage for $\fraka$ is the unit ideal. But that means that the highest dimension of $\fraka$ is at most $n-i-1$. For the assertion to hold also for \NFolio{24}{242}an untransformed ideal $\fraka$ as divisor, we need only pass to a new transformed domain as in \S~1, 2.

Conversely, suppose that $\frakp$ has no proper divisor of the same highest dimension $n-i$, and let $\fraka\not\equiv0(\frakp)$, $\frakb\not\equiv0(\frakp)$, where $\fraka$ and $\frakb$ are again assumed to be transformed ideals. Then by hypothesis, since $(\fraka,\frakp)$ and $(\frakb,\frakp)$, as greatest common divisors---in the ideal sense---are proper divisors of $\frakp$, we have:
\[
 G^{(i+1)}\equiv0(\fraka,\frakp),\qquad
 H^{(i+1)}\equiv0(\frakb,\frakp),\qquad
 G^{(i+1)}\neq0;\qquad
 H^{(i+1)}\neq0.
\]
But this gives
\[
 G^{(i+1)}H^{(i+1)}\equiv0(\fraka\frakb,\frakp),\qquad
 G^{(i+1)}H^{(i+1)}\neq0,
\]
and therefore we must have $\fraka\frakb\not\equiv0(\frakp)$, since otherwise $\frakp$ would have highest dimension less than $n-i$. Since $\fraka,\frakb$ are transformed ideals, it follows that $\bar{\frakp}$ is prime and hence, by Lemma I, so is $\frakp$. This proves Theorem II.

\subsection*{\S~3. Zeros of the prime ideals and primary ideals.}

The bridge to a direct foundation for the theory of zeros (\S~1, 9.), first for prime ideals, is the following extension of Lemma III, which holds for prime ideals in arbitrary rings:

\emph{Lemma IV.} \emph{The system of residue classes modulo any prime ideal other than the unit ideal can be extended by forming quotients to a field, the residue class field of the prime ideal.}

The system of residue classes modulo an arbitrary ideal forms a ring, since sums, differences, and products again belong to the system, and the associative, commutative, and distributive laws are preserved in passing to residue classes. In the particular case of prime ideals this ring has no zero divisors, for the definition of prime ideals (\S~1, 11.) says that the product of nonvanishing residue classes likewise does not vanish. If the prime ideal is not the unit ideal, this ring contains at least one element other than the zero element and so can be extended by forming quotients---adjoining pairs of elements---to a field\footnote{Steinitz, \S~3. It is enough to assume that there is \emph{one} nonzero element in the original integral domain: forming quotients then ensures that there is an identity element, and thus that the original domain is a subdomain of the field; Steinitz assumes that the integral domain has an identity element.}; the residue class field is thus defined.

Throughout what follows we use the following

\emph{Notation:} We shall in general denote a residue class by putting any element of the class in parentheses, $(x)\ldots$, $(a(x))\ldots$; fields of residue classes will likewise be denoted by parentheses. In particular, let $(\mathsf{P})$, $(\mathsf{P}(u))$, $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ denote \NFolio{24}{243}the residue class fields consisting of all and only the residue classes that can be represented by elements of $\mathsf{P}$, $\mathsf{P}(u)$, $\mathsf{P}(u,x_{i+1},\ldots,x_n)\Sic{192}$.

We will also need the following: a field $\mathfrak{K}$ is said to have \emph{algebraic rank (transcendence degree)} $k$ over a ground field $\Omega$ if $\mathfrak{K}$ contains at least one system of $k$ quantities algebraically independent over $\Omega$---transcendental quantities---but any $k+1$ quantities from $\mathfrak{K}$ are algebraically dependent over $\Omega$. If $\mathfrak{K}$ can be represented as an algebraic extension field of a subfield $\Omega(z_1,\ldots,z_s)$, where the $z$ are algebraically independent---transcendental---over $\Omega$, then $s$ must equal $k$;\footnote{For a proof of this familiar fact valid in arbitrary characteristic, cf. Steinitz, \S~22, 9. Adjoining the $u$ cannot increase the algebraic rank, since we are dealing with rational combinations of the original elements with coefficients in $\Omega(u)$; nor can it decrease the rank, since every relation between elements of $\mathfrak{K}$ with coefficients in $\Omega(u)$ splits into finitely many relations with coefficients in $\Omega$.} likewise, the algebraic rank of $\mathfrak{K}(u)$ over $\Omega(u)$ is $k$ if $u$ denotes indeterminates not contained in $\mathfrak{K}$.

We now construct the field of zeros in full analogy with the usual procedure for prime functions in one indeterminate\footnote{Steinitz, \S~6.}, as follows:

\emph{Theorem III.} \emph{With the residue class field $(\mathfrak{K})$ of a prime ideal $\frakp$ of dimension $n-i$ we can associate an isomorphic field of zeros $\mathfrak{K}$ of $\frakp$, which has algebraic rank $n-i$---depends on $n-i$ parameters---and in particular can be viewed as a finite extension field of $\mathsf{P}(u,x_{i+1},\ldots,x_n)\Sic{193}$. The isomorphism between $(\mathfrak{K})$ and $\mathfrak{K}$ includes those between $(\mathsf{P})$ and $\mathsf{P}$ and between $(\mathsf{P}(u))$ and $\mathsf{P}(u)$ and, if we take the $x_{i+1},\ldots,x_n$ as parameters, also the one between $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ and $\mathsf{P}(u,x_{i+1},\ldots,x_n)$. Conversely, every field of zeros of algebraic rank $n-i$---depending on $n-i$ parameters---is isomorphic to the residue class field $(\mathfrak{K})$.}

Theorem III gives as a \emph{corollary} the familiar theorem: \emph{If an ideal $\fraka$ vanishes at all zeros of a prime ideal $\frakp$, then $\fraka$ is divisible by $\frakp$.}

For the proof, first note that the residue class field $(\mathfrak{K})$ has algebraic rank $n-i$ over $(\mathsf{P}(u))$. For the \NFolio{24}{244}classes $(x_{i+1}),\ldots,(x_n)$ are algebraically independent over $(\mathsf{P}(u))$, since $\frakp$, being of dimension $n-i$, contains no polynomial free of $x_1,\ldots,x_i$; every further class, however, is dependent on these. Indeed, since the elementary divisor form $P^{(i)}$ belongs to $\frakp$, it follows from \S~1, 2 that for $\lambda=1,2,\ldots,i$ there are also polynomials in the ideal depending in each case on $x_\lambda,x_{i+1},\ldots,x_n$. Thus $(\mathfrak{K})$ is a finite extension field of $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; its degree over this subfield is, by \S~1, 5---bearing in mind that $\frakg_{i-1}$ is the unit ideal and that, by Theorem I, $\frakg_i$ is $\frakp$---the degree of the norm.

To pass to an isomorphic field of zeros, note further that $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ correspond isomorphically when each element of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ is assigned the residue class it represents. First, under this assignment the integral domains of polynomials in $x_{i+1},\ldots,x_n$ and in $(x_{i+1}),\ldots,(x_n)$ correspond isomorphically: there is no polynomial in $\frakp$ free of $x_1,\ldots,x_i$, so distinct polynomials in $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ also correspond to distinct classes; but forming quotients from isomorphic integral domains gives isomorphic fields. The isomorphism between $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ includes those between $\mathsf{P}$ and $(\mathsf{P})$ and between $\mathsf{P}(u)$ and $(\mathsf{P}(u))$. To extend this isomorphism to one between $(\mathfrak{K})$ and a field of zeros $\mathfrak{K}$, let the classes $(x_1),\ldots,(x_i)$ correspond isomorphically to certain new elements $\bar{x}_1,\ldots,\bar{x}_i$; that is, to each polynomial $(a(x))$ let there correspond a polynomial $a(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$, with sums corresponding to sums and products to products. By forming quotients---we can restrict ourselves to denominators from the subfield $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ or $\mathsf{P}(u,x_{i+1},\ldots,x_n)$, as appropriate---we then get a field $\mathfrak{K}$ corresponding to the residue class field $(\mathfrak{K})$. It is a finite extension of $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ of degree equal to that of the norm, and can be called a field of zeros, for the correspondence says that $f(\bar{x}_1,\ldots,\bar{x}_i,x_{i+1},\ldots,x_n)$ vanishes whenever $f(x)\equiv0(\frakp)$. In the whole argument we could replace $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ by any other subfield of $(\mathfrak{K})$ formed by adjoining $n-i$ algebraically independent quantities.

Conversely, it is easy to see that every field of zeros $\mathfrak{K}$ of algebraic rank $n-i$ is isomorphic to the residue class field. Since $\mathfrak{K}$ can be derived rationally, with coefficients in $\mathsf{P}(u)$, from the quantities $\bar{x}_1,\ldots,\bar{x}_n$, there must be $n-i$ algebraically independent elements among these quantities, and hence elements transcendental over $\mathsf{P}(u)$. In particular, this must hold for $\bar{x}_{i+1},\ldots,\bar{x}_n$, since $P^{(i)}\equiv0(\frakp)$ implies, as above, that $\mathfrak{K}$ is an algebraic extension field of $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$. Since by hypothesis $f(\bar{x})$ vanishes for every polynomial $f(x)$ of $\frakp$, each class in the polynomial domain of the $(x)$ contained in $(\mathfrak{K})$ corresponds to exactly one element of $\mathfrak{K}$, which is a \NFolio{24}{245}polynomial in the $\bar{x}$; sums correspond to sums and products to products. But distinct classes also correspond to distinct elements of $\mathfrak{K}$; otherwise a nonzero class, and hence after suitable multiplication a class represented by a polynomial and belonging to $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, would correspond to zero in $\mathfrak{K}$, and the quantities $\bar{x}_{i+1},\ldots,\bar{x}_n$ would be algebraically dependent, contrary to the hypothesis. This correspondence exhausts all the polynomials in the $\bar{x}$ contained in $\mathfrak{K}$; but forming quotients---again, we can restrict ourselves to denominators from $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ or $\mathsf{P}(u,\bar{x}_{i+1},\ldots,\bar{x}_n)$, as appropriate---gives isomorphic fields from these isomorphic integral domains.

Now let the ideal $\fraka$ vanish at all zeros of $\frakp$, hence in particular at all those depending on $n-i$ parameters. If $a(x)$ is any polynomial of $\fraka$, then $a(\bar{x})$ vanishes; by the isomorphism between $\mathfrak{K}$ and $(\mathfrak{K})$, $(a(x))$ is thus the zero class, so $a(x)$, and with it $\fraka$, is divisible by $\frakp$. This proves Theorem III and its corollary.

To pass from Theorem III to the decomposition given in \S~1, 9, first for prime ideals, and to say more precisely what the exponents are, we need to look further at the elementary divisor form, as in

\emph{Lemma V.} \emph{In characteristic $p$, if the elementary divisor form $E^{(i)}$ of a prime or primary ideal---more generally, of an ideal $\fraka$ whose highest dimension coincides with its dimension without qualification---has exponent $f$ with respect to $x_i$ and so is a polynomial in $x_i^{p^f}$, then it also has exponent $f$ with respect to $x_{i+1},\ldots,x_n$ and to the indeterminates $u_{\mu\nu}$ or $t_{\mu\nu}$ that occur in $E^{(i)}$. In particular, if the coefficient domain is a perfect field, the elementary divisor form $P^{(i)}$ of a prime ideal always has exponent zero with respect to $x_i$, and thus is a prime function of the first kind.}

Note that $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ is imperfect whenever $\mathsf{P}$ is a perfect field of characteristic $p$, so it does not follow directly from \S~1, 14 that $P^{(i)}$ is of the first kind. Now let $E^{(i)}$ have exponent $f$ with respect to $x_i$, but let it contain another indeterminate $x_{i+\lambda}$ with exponent $f'<f$. Then by interchanging the $u_{\mu\nu}$ or the $t_{\mu\nu}$, as in \S~1, 2, we get a nonzero polynomial $G^{(i)}$ divisible by the ideal that is a polynomial in $x_i^{p^{f'}}$ and is by definition divisible by $E^{(i)}$. But $G^{(i)}$ has the same degree as $E^{(i)}$, so the two must agree up to a factor from $\mathsf{P}(u)$, and thus $f'$ must equal $f$. Hence $E^{(i)}$---which we may take to be polynomial and primitive in the $t_{\mu\nu}$---has the form
\[
  E^{(i)}=\sum c_\lambda(t)\,x_i^{\lambda_i p^f}\cdots x_n^{\lambda_n p^f}
       =\sum c_\lambda(t)\,g_\lambda(y^{p^f},t^{p^f})
       =\sum T_\mu(t)\,\bar h_\mu(y^{p^f}),
\]
where \NFolio{24}{246}the $T_\mu$ denote power products of the $t$ and the $\bar h$ are divisible by $\bar{\fraka}$. We therefore get another polynomial belonging to $\fraka$ if in the $T_\mu$ we replace each exponent of each $t$ by the greatest multiple of $p^f$ not exceeding it; but, as we can read off from this expression, this amounts to replacing in $c_\lambda(t)$ each exponent of the $t$ by the greatest multiple of $p^f$ not exceeding it. This substitution takes $E^{(i)}$ to a polynomial in the $t,x_i,\ldots,x_n$ that by definition is divisible by $E^{(i)}$, and, by the assumed primitivity, divisible also in the $t$; it must therefore be identical with $E^{(i)}$, since the degree in no argument has increased. In particular, if $\mathsf{P}$ is a perfect field, then $E^{(i)}$, being a polynomial in $x^{p^f},t^{p^f}$, is a $p^f$th power; if we are dealing with a prime ideal, then $f$ must be zero, so the elementary divisor form $P^{(i)}$ is a prime function of the first kind.

The decomposition is now given by

\emph{Theorem IV.} \emph{The elementary divisor form $P^{(i)}$ of a prime ideal admits the following explicit decomposition in the Galois extension field derived from the field of zeros:}
\[
 P^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^\delta
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^\delta,
\]
\emph{where $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ denotes in each case a system of zeros that belong together, independent of $t_{1i},\ldots,t_{ni}$, in the original indeterminates $y$, distinct $\nu$ correspond to distinct linear factors, and the exponent $\delta$ has value one if $\mathsf{P}$ is a perfect field and value $p^f$ ($f\geqq0$) if it is imperfect. This also determines, on adjoining new indeterminates $v$, the decomposition of the elementary divisor form written with bilinear combinations of the $u$ and $v$ in place of the $u_{\mu\nu}$:}
\[
 P^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^\delta,
\]
\emph{where $\delta$ has the same meaning as above. The decomposition of the norm of a prime ideal or of a primary ideal with $\frakp$ as its associated prime ideal likewise comes with it, since the norm is a power of $P^{(i)}$.}

Theorem IV gives the further \emph{corollary}: \emph{If two prime ideals agree in their elementary divisor form $P^{(i)}$, they are identical.}

The \NFolio{24}{247}proof of Theorem IV will come down to showing that the elementary divisor form $P^{(i)}$ is identical with the fundamental equation of the extension field $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ over $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$. First, to see how the indeterminates $u_{\mu\nu}$ or $t_{\mu\nu}$ enter, pass to the residue class field $(\bar{\mathfrak{K}})$ of $\bar{\frakp}$. By what was said in defining algebraic rank, it must have algebraic rank $n-i$ over $(\bar{\mathsf{P}})$, where $(\bar{\mathsf{P}})$ denotes the subfield represented by elements of $\mathsf{P}$. For $(\mathfrak{K})$ is formed by adjoining the indeterminates $u$ or $t$ to a subfield isomorphic to $(\bar{\mathfrak{K}})$, itself formed by taking quotients of all and only those classes that can be represented by polynomials in $\bar{\mathfrak{J}}$, with $(\bar{\mathsf{P}})$ and $(\mathsf{P})$ corresponding to one another. Thus the algebraic rank of $(\mathfrak{K})$ over $(\mathsf{P}(u))$ is the algebraic rank of this subfield over $(\mathsf{P})$, and so, by the isomorphism, it is the algebraic rank of $(\bar{\mathfrak{K}})$ over $(\bar{\mathsf{P}})$. Since $(\bar{\mathfrak{K}})$ can be derived rationally, with coefficients in $(\bar{\mathsf{P}})$, from the classes $(y_1),\ldots,(y_n)$, there must be $(n-i)$ algebraically independent classes among them, and $(\bar{\mathfrak{K}})$ is a finite algebraic extension field of the subfield formed by adjoining these $(n-i)$ classes to $(\bar{\mathsf{P}})$\footnote{This remark shows that Theorem III and its corollary could have been stated and proved directly for the field of zeros $\bar{\mathfrak{K}}$ of $\bar{\frakp}$. But only by passing to the transformed ideal do we make the same parameters occur in the zeros of the greatest primary components of equal dimension in an arbitrary ideal; and only then do we get the connection with the norm and elementary divisor form of an arbitrary ideal.}.

If we adjoin only the indeterminates $t_{\sigma\tau}$ occurring in $x_{i+1},\ldots,x_n$, we again get a residue class field containing the classes $(y_1),\ldots,(y_n)$ and $(x_{i+1}),\ldots,(x_n)$ and forming a finite algebraic extension field of $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$---these fields are isomorphic to subfields of $(\mathfrak{K})$, not identical with them; for with different indeterminates the residue classes, although represented by the same elements, are not identical, since they do not contain the same elements. Thus in the dependence of the classes $(y)$ on $(\mathsf{P}(t_{\sigma\tau},x_{i+1},\ldots,x_n))$ only the indeterminates $t_{\sigma\tau}$ enter. Now adjoin $t_{1i},\ldots,t_{ni}$ to form the class $(x_i)=(t_{1i}y_1+\cdots+t_{ni}y_n)$, and let $(x_{i\nu})=(t_{1i}y_{1\nu}+\cdots+t_{ni}y_{n\nu})$ be the $r$ distinct conjugate values lying in the Galois extension field over $(\mathsf{P}(t_{\sigma\tau},t_{1i},\ldots,t_{ni},x_{i+1},\ldots,x_n))$. Then---depending on whether the extensions are of the first kind or not---the product of the factors $t-(x_{i\nu})$ or of their $p^f$th powers is a prime function $(G)$ over $(\mathsf{P}(t,x_{i+1},\ldots,x_n))$; for since there are elements of degree $r\cdot p^f$ (\S~1, 15.), $(x_i)$ must be \NFolio{24}{248}such an element, since every element arises by specializing the $t_{1i},\ldots,t_{ni}$; but $(x_i)$ is a zero of $(G)$. If we pass to the isomorphic field of zeros of $\frakp$ and to the Galois extension field derived from it, then $G$ admits a decomposition there into linear factors $t-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu}$ or their $p^f$th powers. But since $(G)$ vanishes at $t=(x_i)$, $G(x_i)$ is divisible by $\frakp$ and hence by $P^{(i)}$. As a prime function over $\mathsf{P}(u,x_{i+1},\ldots,x_n)$ and primitive in $x_{i+1},\ldots,x_n$, it is identical with $P^{(i)}$. This proves the first decomposition in Theorem IV.

For the second decomposition, note that adjoining indeterminates preserves whether or not an extension is of the first kind. If we now adjoin $v_1,\ldots,v_i$ and all the $t_{\mu\nu}$ and form the class $(z)=(v_1x_1+\cdots+v_ix_i)$ and the conjugate classes $(z_\nu)=(v_1x_{1\nu}+\cdots+v_ix_{i\nu})$, then the product of all the $t-(z_\nu)$ or of their $p^f$th powers is again a prime function $(H)$, which vanishes at $t=(z)$. Thus $H$ can, as above, be represented as a product of linear factors and is identical with the elementary divisor form of the prime ideal derived from $\frakp$ by composing transformation (1) with $z=v_1x_1+\cdots+v_ix_i$; but because the specializations work in both directions, that elementary divisor form arises from $P^{(i)}$ by replacing the $u_{\mu\nu}$ by certain bilinear combinations of the $u$ and $v$\footnote{Cf. H.-N., \S~7.}. With these decompositions we also have the decomposition of the norm, a power of $P^{(i)}$\footnote{For extensions of the first kind, and so in particular over perfect fields, this is the first power; over imperfect fields, however, it is the $p^g$th power, as will be shown in \S~6, Theorems XIII and XIV.}, and likewise that of the norm and elementary divisor form of a primary ideal with $\frakp$ as its associated prime ideal.

Finally, if two prime ideals agree in their elementary divisor form $P^{(i)}$, then by the decomposition above they agree in their zeros; thus each is divisible by the other and they are identical.

\subsection*{\S~4. Arithmetical formulation of the concept of dimension.}

A first formulation of the concept of dimension that does not depend on introducing transformed ideals is given by

\emph{Theorem V.} \emph{The dimension of a prime ideal is given by the algebraic rank of its residue class field. The highest dimension of an ideal is the highest of the dimensions of its associated prime ideals.}

The \NFolio{24}{249}first part of Theorem V was proved in the first remark to Theorem IV, where it was shown that the algebraic rank of the residue class field $(\bar{\mathfrak{K}})$ of $\bar{\frakp}$ is the same as that of the residue class field $(\mathfrak{K})$ of $\frakp$, and hence equals the dimension of $\frakp$, in agreement with \S~1, 8. To prove the second part, let $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ be a shortest representation by greatest primary components. First, no $\frakq$, being a divisor of $\frakm$, can have higher dimension than $\frakm$. But the product of all the $\frakq$ is divisible by $\frakm$, and so is the product of the elementary divisor forms of the individual $\frakq$; so if $(n-i)$ is the highest of the dimensions of the $\frakq$, then $\frakm$ contains a polynomial $G^{(i)}\ne0$ and thus cannot have dimension higher than $n-i$ either. By Theorem I, however, the dimensions of the $\frakq$ are the same as those of their associated prime ideals. If we define the dimension of a prime ideal by the algebraic rank of its residue class field, without introducing transformed ideals, then the second part of Theorem V gives the definition of the highest dimension of an arbitrary ideal.

On the other hand, to express dimension in terms of chains of prime ideals, which again does not depend on introducing transformed ideals, we must supplement Theorem II by proving:

\emph{Theorem VI.} \emph{Every prime ideal other than the unit ideal has---possibly after adjoining indeterminates---at least one prime ideal divisor whose dimension is lower by exactly one.}

Indeed, if $\frakp$ has dimension $(n-i)>0$ and $v$ denotes a new indeterminate, then $ \frakc=(\frakp,x_i-v) $ is an ideal of the kind we are looking for. This follows from an isomorphic correspondence: $\frakc=(\frakp^*,x_i-v)$, where $\frakp^*$ arises from $\frakp$ by replacing $x_i$ by the indeterminate $v$ and adjoining $v$ to the coefficient domain; the residue classes likewise arise by replacing the class $(x_i)$ by $(v)$. Now $\frakp$ passes into itself when $x_i$ is adjoined to $\mathsf{P}(u)$; for from $ h(x_i)f(x)\equiv0(\frakp)$, $h(x_i)\ne0 $ it follows necessarily that $f(x)\equiv0(\frakp)$: if $\frakp$ contained a polynomial depending only on $x_i$, it would also contain one depending only on $x_n$, and so, contrary to the hypothesis, it would have dimension at most zero. In the correspondence $v\sim x_i$, then, the zero class modulo $\frakc$ necessarily corresponds to the zero class modulo $\frakp$, and of course the converse also holds. This gives an isomorphic correspondence between the systems of residue classes modulo $\frakp$ and $\frakc$; the latter therefore has no zero divisors, so $\frakc$ is prime. Under this isomorphic correspondence the algebraic dependence between $(x_i)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ corresponds to a relation between $(x_{i+1}),\ldots,(x_n)$ over $(\mathsf{P}(u,v))$, while for $\lambda=1,\ldots,i-1$ \NFolio{24}{250}the dependencies between $(x_\lambda)$ and $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ remain dependencies and therefore do not lower the algebraic rank any further; the algebraic rank has decreased by exactly one. If $\frakp$ had dimension zero, then $\frakc$ is the unit ideal; the result above thus still holds. In the original domain $\bar{\mathfrak{J}}$, then, $ \bar{\fraka}=(\bar{\frakp},v+v_1y_1+\cdots+v_ny_n) $, where $v_\lambda$ is substituted for $-t_{\lambda i}$, is an ideal of the kind sought. In particular, if $\mathsf{P}$ has infinitely many elements, then $v,v_1,\ldots,v_n$ can always be specialized to elements of $\mathsf{P}$ so that the norm and elementary divisor form, and hence the dimension, of $\bar{\fraka}\Sic{194}$ are the same as those of the specialized ideal $\frakb$\footnote{Cf. H.-N., last paragraph of \S~7.}, although the elementary divisor form need not remain a prime function. By Theorem V, however, $\frakb$ has at least one associated prime ideal of the desired dimension; thus on returning to $\bar{\mathfrak{J}}$, Theorem VI holds here without adjoining any indeterminates.

Theorems II and VI give the desired formulation at once:

\emph{Theorem VII.} \emph{A prime ideal $\frakp$ has dimension $n-i$ if---possibly after adjoining indeterminates---there is at least one chain of $1+(n-i)+1$ prime ideals}
\[
 \frakp_0=\frakp;\quad \frakp_1,\ldots,\frakp_{n-i};\quad \frakp_{n-i+1},
\]
\emph{each a proper divisor of the one immediately preceding it, but no chain of this kind with more terms exists. This definition also holds in the original domain, and without introducing any indeterminates if $\mathsf{P}$ contains infinitely many elements}\footnote{In the case of an algebraic number field, this chain definition of dimension gives dimension zero for the ordinary prime ideals, dimension $-1$ for the unit ideal, and dimension $1$ for the zero ideal; in fact, the latter, too, satisfies the definition of prime ideals---in the field, a product of nonzero quantities is always nonzero. Theorem II continues to hold in an algebraic number field with this definition of dimension.}.

First, it is clear that the last term of the chain must be the unit ideal---which satisfies the definition of a prime ideal---since otherwise the chain could be extended by adding $\frako$; for $\frako$ itself, Theorem VII gives dimension $-1$, in agreement with \S~1, 8. Now let $\frakp$ be different from $\frako$ and of dimension $n-i$. The chain can have at most $1+(n-i)+1$ terms, since by Theorem II no two prime ideals of the same dimension can occur. But by Theorem VI---possibly after adjoining new indeterminates---there is at least one chain with this many terms, in which the dimension \NFolio{24}{251}drops by exactly one at each term of the chain. If we take Theorem VII as the definition of dimension---a definition that can obviously be stated in exactly the same way in the original domain and for which, by Theorem VI, there is no need to introduce indeterminates when $\mathsf{P}$ has infinitely many elements---then the definition of the highest dimension of an arbitrary ideal is again given by the second part of Theorem V.

\subsection*{\S~5. The place of the fundamental ideals and their components in general ideal theory. Zeros of the ideals.}

We now want to characterize the fundamental ideals and their components (\S~1, 7.) by isolated components of the decomposition (\S~1, 13.) in the sense of general ideal theory. This characterization will show how the decomposition theorems for norms run parallel to those of general ideal theory, and will let us state for arbitrary ideals the theory of zeros given in \S~3 for prime and primary ideals. For the fundamental ideals we have

\emph{Theorem VIII.} \emph{The fundamental ideals of the $i$th stage, $\frakg_i$, are the isolated components of the decomposition uniquely determined by the full set of associated prime ideals of dimensions $n-1,n-2,\ldots,n-i$. If all associated prime ideals have the same dimension, then the ideal has that dimension too; that is, only one factor $R^{(i)}$ of the norm occurs. In general, the norm has as many factors $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)},\ldots$ different from the unit as there are distinct dimensions among the associated prime ideals.}

Before giving the proof, we state

\emph{Lemma VI.} \emph{If an ideal is represented as a least common multiple, $\frakm=[\fraka_1,\ldots,\fraka_\alpha]$, then its fundamental ideal $\frakg_i$ is the least common multiple of the fundamental ideals $\frakh_i$ of the $i$th stage for the $\fraka$.}

For from
\[
 b^{(i+1)}f\equiv0(\frakm),\qquad b^{(i+1)}\ne0
\quad
\text{we get}
\quad
 b^{(i+1)}f\equiv0(\fraka_\lambda),\qquad b^{(i+1)}\ne0.
\]
Thus $\frakg_i$ is divisible by $[\frakh_{i1},\ldots,\frakh_{i\alpha}]$. Conversely, from
\[
 c_\lambda^{(i+1)}f\equiv0(\fraka_\lambda),\qquad c_\lambda^{(i+1)}\Sic{195}\ne0
\]
we also get:
\[
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}f\equiv0(\frakm),\qquad
 c_1^{(i+1)}\cdots c_\alpha^{(i+1)}\ne0,
\]
and hence the reverse divisibility, which proves the lemma.

Now arrange the associated prime ideals of $\frakm$ by dimension (of course, some dimensions may be missing, $j_\lambda=0$):
\[
 \frakp_{1,1},\ldots,\frakp_{1,j_1};\quad
 \frakp_{2,1},\ldots,\frakp_{2,j_2};\quad\ldots;\quad
 \frakp_{n,1},\ldots,\frakp_{n,j_n},
\]
where \NFolio{24}{252}in general $\frakp_{\lambda,\kappa}$ denotes a prime ideal of dimension $n-\lambda$; let $\frakq_{\lambda,\kappa}$ be the corresponding primary ideal occurring in a fixed given decomposition of $\frakm$. Then by definition the fundamental ideal of the $i$th stage is the unit ideal for all $\frakq_{\lambda,\kappa}$ for which $\lambda>i$; for $\lambda\leqq i$, however, by Theorem I this fundamental ideal equals $\frakq_{\lambda,\kappa}$. Thus by Lemma VI we have: {\let\veqno\leqno
\begin{equation}
 \tag{5}
 \frakg_i=[\frakq_{1,1},\ldots,\frakq_{1,j_1};\ldots;\frakq_{i,1},\ldots,\frakq_{i,j_i}],
\end{equation}
} and this representation shows that $\frakg_i$ is an isolated component of the decomposition, since none of the prime ideals belonging to $\frakg_i$ can divide any of the remaining prime ideals, all of which have lower dimension.

If, in particular, the only associated prime ideals that occur are of dimension $n-i$, then by (5) $\frakg_0,\ldots,\frakg_{i-1}$ are the unit ideal and $\frakg_i=\frakg_{i+1}=\cdots=\frakm$; thus $R_\frakm=R^{(i)}$. But if prime ideals of different dimensions occur, say $j_i,j_{i+\sigma},j_{i+\tau},\ldots$ are nonzero, then (5) gives:
\[
 \frakg_0\ne\frakg_i\ne\frakg_{i+\sigma}\ne\frakg_{i+\tau}\ne\cdots,
\]
but
\[
 \frakg_0=\frakg_1=\cdots=\frakg_{i-1}=\frako,
 \qquad
 \frakg_i=\frakg_{i+1}=\cdots=\frakg_{i+\sigma-1},\ldots;
\]
thus the factors $R^{(i)},R^{(i+\sigma)},R^{(i+\tau)}$, and only these, are different from the unit\footnote{Theorem VIII, together with Lemma II, again shows that the fundamental ideals are transformed ideals, since they are least common multiples of transformed ideals. Since Theorem VIII rests only on theorems from H.-N. that do not use this fact, we get a new proof, one that also brings out the underlying reason. H.-N. use the theorem only in the theory of zeros, which has been developed anew here.}.

Theorem VIII lets us sharpen Theorem I to

\emph{Theorem IX.} \emph{An ideal is primary if and only if its elementary divisor form---and consequently its norm---is a primary function.}

We showed in Theorem I that the condition holds for primary ideals. Conversely, suppose that the elementary divisor form of $\frakm$ is given by $Q^{(i)}=(P^{(i)})^\rho$, where $P^{(i)}$ denotes a prime function. Then by Theorem VIII all prime ideals of $\frakm$ have the same dimension $n-i$. From $\frakm=[\frakq_1,\ldots,\frakq_\alpha]$ we get:
\[
 Q^{(i)}\equiv0(\frakq_\lambda);\quad\hbox{hence}\quad
 (P^{(i)})^\rho\equiv0(\frakp_\lambda)\quad\hbox{and therefore}\quad
 P^{(i)}\equiv0(\frakp_\lambda).
\]
Now since all the $\frakp_\lambda$ have dimension $n-i$ and $P^{(i)}$ is a prime function, $P^{(i)}$ is the elementary divisor form of every $\frakp_\lambda$. Thus by the corollary to Theorem IV all the $\frakp_\lambda$ agree; so, since we are dealing with greatest primary components, only one $\frakp$ can occur. Hence $\frakm$ is primary, and for $\rho=1$ the special case of being prime is not \NFolio{24}{253}ruled out. Theorems VIII and IX show where the components of the fundamental ideals fit in, as follows:

\emph{Theorem X.} \emph{The component $\frakr_\lambda$ of the fundamental ideal $\frakg_i$ corresponding to the greatest primary factor $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ of $R^{(i)}$ is the isolated component of the decomposition uniquely determined by the associated prime ideals of dimensions $n-1,\ldots,n-i+1$ and by the prime ideal of dimension $n-i$ whose elementary divisor form is $P_\lambda^{(i)}$. The associated prime ideals and the greatest primary factors of the norm correspond one-to-one.}

By \S~1, 7, the $\frakr_\lambda$ coincide with their fundamental ideals of the $i$th stage and have $\frakg_{i-1}$ as their fundamental ideal of the $(i-1)$th stage; thus by Theorem VIII or (5) they admit a shortest representation: $ \frakr_\lambda=[\frakg_{i-1},\frakq_{\lambda,1},\ldots,\frakq_{\lambda,t_\lambda}] $, where all the $\frakq$ have dimension $n-i$ and have distinct associated prime ideals. By the definition of $Q_\lambda^{(i)}$, and bearing in mind that $\frakr_\lambda$ coincides with its fundamental ideal of the $i$th stage, we have:
\[\begin{aligned}&
 Q_\lambda^{(i)}\frakg_{i-1}\equiv0(\frakq_{\lambda\kappa}),
 \quad(\kappa=1,\ldots,t_\lambda)
\quad
\text{and consequently}\\
&
 (Q_\lambda^{(i)})^{\sigma_\lambda}\equiv0(\frakq_{\lambda\kappa});
 \quad\hbox{hence}\quad
 (P_\lambda^{(i)})^{\rho_\lambda\sigma_\lambda}\equiv0(\frakp_{\lambda\kappa})\\
 &\hbox{and therefore}\quad P_\lambda^{(i)}\equiv0(\frakp_{\lambda\kappa}),
\end{aligned}
\]
from which it follows, as in the proof of Theorem IX, that only \emph{one} $\frakq_\lambda$ and its associated $\frakp_\lambda$ of dimension $n-i$ can occur in the representation of $\frakr_\lambda$, and that the elementary divisor form of $\frakp_\lambda$ is $P_\lambda^{(i)}$. We must show that $\frakp_\lambda$ is an associated prime ideal of $\frakm$ and that $\frakq_\lambda$ actually occurs in at least one representation of $\frakm$ by greatest primary components. This will also identify $\frakr_\lambda$ as an isolated component of the decomposition, since no prime ideal can divide another of the same or lower dimension, and specifically as the component determined by $\frakp_\lambda$ and all associated prime ideals of higher dimension. For this it is enough to show that $\frakq_\lambda$ occurs in a shortest representation of $\frakg_i$, since by Theorem VIII such a representation can always be completed to a shortest representation of $\frakm$; so we need only show that the representation $ \frakg_i=[\frakr_1,\ldots,\frakr_\alpha]=[\frakg_{i-1},\frakq_1,\ldots,\frakq_\alpha] $ is shortest. If, say, $\frakq_\lambda$ divided its complement, so that $\frakg_{i-1}\frakq_1\cdots\frakq_{\lambda-1}\frakq_{\lambda+1}\cdots\frakq_\alpha$ were divisible by $\frakq_\lambda$, then since $\frakg_{i-1}\not\equiv0(\frakq_\lambda)$ it would follow that a power of $\frakq_\mu$ for some $\mu\ne\lambda$ was divisible by $\frakq_\lambda$. Thus, since the associated prime ideals $\frakp_\mu$ and $\frakp_\lambda$ both have the same dimension, they would agree by Theorem II; but that is impossible, since their elementary divisor forms $P_\mu^{(i)}$ \NFolio{24}{254}and $P_\lambda^{(i)}$ are distinct by definition. The representation of $\frakg_i$, to which by Theorem VIII \emph{all} the associated prime ideals of dimension $n-i$ correspond, shows further that every such prime ideal really does have a corresponding greatest primary factor of the norm; the one-to-one correspondence is thus proved.

Theorem X carries Theorem IV over directly to the following:

\emph{Theorem XI.} \emph{The individual greatest primary factors $Q_\lambda^{(i)}=(P_\lambda^{(i)})^{\rho_\lambda}$ of the norm admit a product representation:}
\[
 Q_\lambda^{(i)}=\prod (x_i-t_{1i}\bar y_{1\nu}-\cdots-t_{ni}\bar y_{n\nu})^{\delta_\lambda\rho_\lambda}
 =\prod (t_{1i}(y_1-\bar y_{1\nu})+\cdots+t_{ni}(y_n-\bar y_{n\nu}))^{\delta_\lambda\rho_\lambda},
\]
\emph{where $\bar y_{1\nu},\ldots,\bar y_{n\nu}$ denotes in each case a system of zeros that belong together, independent of $t_{1i},\ldots,t_{ni}$, for the associated prime ideal $\frakp_\lambda$ in the original indeterminates $y$, and $\delta_\lambda$ has value one or $p^{f_\lambda}$; this gives the complete decomposition of the norm into linear factors. The degree of $Q_\lambda^{(i)}$ gives the degree of the subring represented by residue classes from $\frakg_{i-1}$ in the ring of residue classes modulo the isolated component $\frakr_\lambda$, over the residue class subfield $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ obtained by forming quotients; for primary ideals, then, we are dealing with the ring of all residue classes. If we adjoin new indeterminates $v$, we also get the decomposition:}
\[
 Q_\lambda^{(i)}(u,v)=\prod (z-v_1\bar x_{1\nu}-\cdots-v_i\bar x_{i\nu})^{\delta_\lambda\rho_\lambda}.
\]

Since Theorem X identifies $P_\lambda^{(i)}$ as the elementary divisor form of $\frakp_\lambda$, all we actually have to do is insert the decomposition from Theorem IV; and the remark on the degree simply restates what was said in \S\S~1, 5, and 7\footnote{Likewise, the formulation of multiplicity mentioned in note 2) of H.-N. follows at once from Theorem X. For the system of residue classes $\frakg_{i-1}\mid\frakr_\lambda$---after adjoining $x_{i+1},\ldots,x_n$---is isomorphic to $\frakt_\lambda\mid\frakr_\lambda$, where we put $\frakt_\lambda=[\frakg_{i-1},\frakr_1,\ldots,\frakr_{\lambda-1},\frakr_{\lambda+1},\ldots,\frakr_\alpha]$, as we see at once by going back to modules of linear forms (H.-N., Theorem V), since the $Q_\mu^{(i)}$ are coprime; $\frakt_\lambda\mid\frakr_\lambda$ is isomorphic to $\frakt_\lambda\mid\frakq_\lambda$. Here $\frakt_\lambda$ arises from the complement of $\frakq_\lambda$ by adjoining $x_{i+1},\ldots,x_n$.}.

\subsection*{\S~6. Characterization of the prime ideals and proper primary ideals by elementary divisor form and norm.}

Theorem IX characterized primary ideals by their elementary divisor form and norm, but only in the sense that prime was treated as a special case of \NFolio{24}{255}primary. We must now separate prime ideals from proper primary ideals; the reasoning will parallel that of \S~3. It is easy to give conditions that are either necessary or sufficient, as follows:

\emph{Theorem XII.} \emph{A necessary condition for an ideal to be prime is that its elementary divisor form be a prime function; a sufficient condition is that its norm be a prime function. \textup{In other words,} the elementary divisor form of a prime ideal is always a prime function, and the norm of a proper primary ideal is always a proper primary function.}

Theorem I already showed that the elementary divisor form of a prime ideal is a prime function. Now suppose the norm $R_\frakq$ is a prime function. We must show under this assumption that every proper divisor $\fraka$ of $\frakq$ has lower highest dimension, which by Theorem II identifies $\frakq$ as prime. Indeed, by \S~1, 6, the first factor of the norm $R_\fraka$ that differs from the corresponding one of $R_\frakq$ is a proper divisor; since $R_\frakq=P^{(i)}$, the factor $R^{(i)}$ of $R_\fraka$ must therefore be a proper divisor of $P^{(i)}$ and hence be the unit. Thus $\fraka$ has lower highest dimension.

A second simple proof rests on the lemma that also underlies the next theorem:

\emph{Lemma VII.} \emph{The system of residue classes represented by polynomials $H^{(i)}$ modulo the elementary divisor form $E^{(i)}$ of a primary ideal---or, more generally, of an ideal whose associated prime ideals all have dimension $n-i$---is isomorphic to a subsystem of the residue classes modulo this ideal. The degree of the elementary divisor form gives the degree of this system of residue classes over the quotient field $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$.}

Indeed, we can set up a correspondence by matching the classes represented by the same polynomials $H^{(i)}$; sums correspond to sums and products to products. The correspondence is also one-to-one, however, because by definition all polynomials $H^{(i)}$ belonging to the zero class modulo the ideal are divisible by $E^{(i)}$; so the zero class corresponds to the zero class modulo $E^{(i)}$, and of course the converse also holds.

Now let the norm of an ideal be a prime function $P^{(i)}$, and hence identical with its elementary divisor form. Thus the degrees of the systems of residue classes modulo the elementary divisor form $P^{(i)}$ and modulo $\frakq$ agree over $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$; so the subsystem isomorphic to the system of residue classes modulo $P^{(i)}$ exhausts the residue classes modulo $\frakq$. Since this system can have no zero divisors, $\frakq$ is prime.

In general Theorem XII cannot \NFolio{24}{256}be sharpened to give necessary and sufficient conditions, as the examples below will show. But this is possible if the coefficient domain $\mathsf{P}$ is a perfect field (\S~1, 14.), by

\emph{Theorem XIII.} \emph{If the coefficient domain $\mathsf{P}$ is a perfect field, then the norm and elementary divisor form of a prime ideal are prime functions and hence identical, and the norm and elementary divisor form of a proper primary ideal are proper primary functions. The condition that the elementary divisor form be a prime function is thus necessary and sufficient for an ideal to be prime over a perfect field; the norm can take the place of the elementary divisor form in this condition.}

In view of Theorem XII, to prove Theorem XIII it is enough to show that over a perfect field an ideal is prime as soon as its elementary divisor form is a prime function, and that its norm is then this prime function. Now Lemma V in \S~3 showed that over a perfect field, if the elementary divisor form is a prime function at all, it is one \emph{of the first kind}. So if $(\mR)$ denotes the field formed by adjoining $(x_i)$ to $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, namely the residue class field $(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ modulo $P^{(i)}$, then $(x_i)$ is a zero of the prime function of the first kind $(P^{(i)})$, and consequently, as one can see, for example, from Lagrange's formula, $(y_1),\ldots,(y_n)$ are contained in $(\mR)$. The subsystem of residue classes modulo the ideal $\frakq$ in question that is isomorphic to $(\mR)$ by Lemma VII---only denominators from $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ are involved---therefore contains the residue classes $(y_1),\ldots,(y_n)$ and so exhausts the system of residue classes modulo $\frakq$; but since it is isomorphic to $(\mR)$ it can have no zero divisors, and $\frakq$ is prime. The degree of this residue class field $(\mathfrak{K})$ of $\frakq$ over $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$ is the degree of the norm of $\frakq$; on the other hand, by the isomorphism to $(\mR)$ it is the degree of the elementary divisor form $P^{(i)}$. So the norm and the elementary divisor form must agree.

With an imperfect field Theorem XII can still be sharpened as follows:

\emph{Theorem XIV.} \emph{If the coefficient domain $\mathsf{P}$ is an imperfect field of characteristic $p$, then the norm of a prime ideal is the $p^g$th power of its elementary divisor form; here $0\leqq g\leqq(i-1)f$, where $f$ denotes the exponent of the elementary divisor form and $n-i$ the dimension of the prime ideal.}

Theorem XIV amounts to the assertion that the residue class field $(\mathfrak{K})$ of $\frakp$ has degree $p^g$ ($g\geqq0$) over the subfield isomorphic to $(\mR)$, namely $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$. But this follows directly from Steinitz's theorems given in \S~1, 15, more precisely from

\emph{Lemma VIII.} \emph{Let $\mathfrak L$ be a finite extension of reduced degree $r$ and exponent $f$ over the imperfect field $\Omega$, let $\mathfrak L_0$ be the field of the first kind contained in $\mathfrak L$, and let $\mathfrak M$ be an intermediate field between $\mathfrak L_0$ and $\mathfrak L$. Then the degree of every element of $\mathfrak L$ over $\mathfrak M$ is a power of $p$, where $p$ denotes the characteristic of $\Omega$.}

For the $p^{f'}$th power ($f'\leqq f$) of every element $z$ of $\mathfrak L$ belongs to $\mathfrak L_0$; thus $z$ is a zero of a prime function $G(t)=(t-z)^{p^{f'}}$ with coefficients in $\mathfrak L_0$. Let $H(t)=(t-z)^\delta$ be the prime function over $\mathfrak M$ with \NFolio{24}{257}zero $z$; then $H(t)$ also has coefficients in $\mathfrak L_0(z)$, and thus the coefficients of $H(t)$ belong to the intersection of $\mathfrak M$ and $\mathfrak L_0(z)$, which is an intermediate field between $\mathfrak L_0$ and $\mathfrak L_0(z)$. Thus the degree of $z$ over $\mathfrak M$ equals its degree over this intermediate field and so, as a divisor of $p^{f'}$, is a power of $p$.

To prove Theorem XIV, we need only note that the field $(\mR')=(\mathsf{P}(u,x_i,x_{i+1},\ldots,x_n))$ must have degree $r\cdot p^f$ over $(\mathsf{P}(u,x_{i+1},\ldots,x_n))$, if $r$ denotes the reduced degree and $f$ the exponent of $(\mathfrak{K})$; consequently the field of the first kind $(\mathfrak{K}_0)$ contained in $(\mathfrak{K})$ must be a subfield of $(\mR')$. For since there are elements of degree $r\cdot p^f$ in $(\mathfrak{K})$ (\S~1, 15.), $(x_i)$ must be of this degree, as all elements of $(\mathfrak{K})$ arise by specializing the $t_{\mu\nu}$ in $(x_i)$; thus the exponent of $(\mathfrak{K})$ agrees with the exponent of the elementary divisor form, and $(x_i)^{p^f}$ has degree $r$ and is an element of $(\mathfrak{K}_0)$, so it is a primitive element of $(\mathfrak{K}_0)$. But since $(\mathfrak{K})$ is formed by adjoining finitely many elements---say $(x_1),\ldots,(x_{i-1})$---to $(\mR')$, finitely many applications of Lemma VIII give both the desired proof and the bound for $g$.\footnote{Cf. the parallel arguments in A. Ostrowski, Zur arithmetischen Theorie der algebraischen Größen, Gött. Nachr. 1919, pp. 279--298; in particular p. 288, where the corresponding theorem is stated without proof.}

It remains to give the examples showing that in general Theorem XII cannot be sharpened beyond Theorem XIV. We have a prime ideal whose norm is the square of its elementary divisor form ($g>0$), and proper primary ideals whose elementary divisor forms are prime functions; the latter example also shows that there is no analogue of Theorem XIV here, but that the norm can be any power of the elementary divisor form.

Let the coefficient domain $\mathsf{P}$ be formed by adjoining two indeterminates $\lambda,\mu$ to the field of residue classes modulo $2$, so that it is an imperfect field of characteristic two. Consider the ideal $ \bar{\frakp}=(y_1^2+\lambda,\,y_2^2+\mu) $, which must be a prime ideal, since the system of residue classes $(\bar{\mathfrak{K}})$ and the field $\mathsf{P}(\sqrt\lambda,\sqrt\mu)$ \NFolio{24}{258}are isomorphic. $(\bar{\mathfrak{K}})$ has degree four over $(\bar{\mathsf{P}})$, reduced degree $r=1$, and exponent $f=1\Sic{196}$; the elementary divisor form $P^{(2)}$ therefore has degree two, and the norm has degree four and so is the square of $P^{(2)}$, as can also be checked easily from the module representation (3), \S~1, 5. We get $ P^{(2)}=(u_{11}u_{22}+u_{12}u_{21})^2x_2^2+(u_{11}^2\mu+u_{21}^2\lambda) $ or, after suitable multiplication, $ x_2^2+(t_{12}^2\lambda+t_{22}^2\mu) $.

Now let $\mathsf{P}$ be formed by adjoining the one indeterminate $\lambda$ to the field of residue classes modulo $2$, and start with the ideal $ \bar{\frakq}=(y_1^2+\lambda,\,y_2^2+\lambda)=(y_1^2+\lambda,(y_1+y_2)^2) $. Specializing $\mu=\lambda$ in the form given above gives the elementary divisor form $ P^{(2)}=x_2^2+\lambda(t_{12}^2+t_{22}^2) $, a prime function, since $t_{12}=(0)$, $t_{22}=(1)$ give the prime function $x_2^2+\lambda$. Yet $\bar{\frakq}$ is properly primary, since it contains $(y_1+y_2)^2$ but not $(y_1+y_2)$. The norm must be the square, that is, the $p$th power, of $P^{(2)}$, since the number of linearly independent residue classes modulo $\bar{\frakq}$ over $\mathsf{P}$ is four.

The following example shows that this last analogue of Theorem XIV does not always hold. Let $\mathsf{P}$ be formed by adjoining the indeterminate $\lambda$ to the residue class field modulo $3$, and start with $ \bar{\frakq}=(y_1^3+\lambda,(y_1-y_2)^2) $, so that, as above, we are dealing with a proper primary ideal. Taking into account that $y_2^3+\lambda$ is also divisible by $\bar{\frakq}$, we get the elementary divisor form $ P^{(2)}=x_2^3+\lambda(t_{12}+t_{22})^3 $, which is therefore a prime function. The norm, however, is the square of $P^{(2)}$, since there are six linearly independent residue classes modulo $\bar{\frakq}$. We do not, then, get the $p^g$th power of the elementary divisor form here.

The first example shows that when the coefficient domain is an imperfect field, prime ideals of degree greater than one can occur, just as in algebraic number fields; it is $p^g$ that is to be called the degree of the prime ideal. The other examples are to be understood as analogues of ramification ideals: a prime number can be divisible by a higher power of a prime ideal, that is, by a primary ideal. For as shown in note~$^{10)}$, the elementary divisor form corresponds to the least rational integer divisible by an ideal in an algebraic number field.

\subsection*{\S~7. Absolute prime ideals.}

A prime ideal with coefficients in $\mathsf{P}$ is called an \emph{absolute prime ideal} if it remains a prime ideal in the algebraically closed field $\mathsf{A}$ to which $\mathsf{P}$ can be extended\footnote{An algebraically closed field, as we know, is one in which every polynomial in \emph{one} indeterminate splits into linear factors. For the existence and essential uniqueness of the algebraically closed field associated with an arbitrary field, see Steinitz.}. Similarly, a prime function ${P}$ with coefficients in $\mathsf{P}$ is called an \emph{absolute prime function---an absolutely irreducible polynomial}---if ${P}$ \NFolio{24}{259}remains a prime function in $\mathsf{A}$. Absolute prime ideals are characterized by the following theorem.

\emph{Theorem XV.} \emph{A necessary and sufficient condition for an absolute prime ideal is that its elementary divisor form---which may be assumed to be polynomial and primitive in the $u$---be an absolute prime function as a polynomial in the $x$ and $u$. The elementary divisor form is identical with the norm, so the condition can also be stated for the norm.}

To prove this, first note that in general the norm and the elementary divisor form are preserved under algebraic extension of the coefficient domain. For the individual factors $R^{(i)}$ and $E^{(i)}$, respectively, are defined as greatest common divisors in the polynomial sense, a property preserved under algebraic extension of the coefficient domain. Thus $P^{(i)}$ remains the elementary divisor form of $\frakp$ when we pass from $\mathsf{P}$ to $\mathsf{A}$, that is, when we pass to a perfect field as coefficient domain; for every algebraically closed field is perfect, as the definition shows at once. By Theorem XIII, then, a necessary and sufficient condition for $\frakp$ to be an absolute prime ideal is that $P^{(i)}\Sic{197}$ be a prime function over $\mathsf{A}(u)$, hence an absolute prime function as a polynomial in the $x$ and $u$ if $P^{(i)}$ is assumed to be polynomial and primitive in the $u$. At the same time, by Theorem XIII, $P^{(i)}$ is also identical with the norm of $\frakp$ once $\mathsf{A}$ is taken as coefficient domain. By what we have just noted, the same holds when we take $\mathsf{P}$ as coefficient domain, which proves Theorem XV.

Now for \emph{absolute prime functions} ${P}$ with coefficients in a (finite) algebraic number field $\mathfrak K$, we have the theorem\footnote{A. Ostrowski: loc. cit. (note~$^{21)}$); lemma on p. 296. --- A simpler proof in E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), pp. 26--33, no. 7.} that ${P}$ \emph{remains a prime function, more precisely an absolute prime function, modulo every prime ideal of} $\mathfrak K$, \emph{with at most finitely many prime ideals of} $\mathfrak K$ \emph{excepted}. To carry this theorem over to absolute prime ideals, we use the following theorem.

\emph{Theorem XVI.} \emph{If, instead of a field, we take as coefficient domain the ring $\mathfrak o^*$ of all algebraic integers in a (finite) algebraic number field $\mathfrak K$, then the norm and elementary divisor form of a polynomial ideal remain its norm and elementary divisor form modulo every prime ideal of $\mathfrak K$, with at most finitely many prime ideals of $\mathfrak K$ excepted.}

For the proof we must modify the polynomial domain used in \S~1, 1. Let $\bar{\mathfrak{J}}$ \NFolio{24}{260}consist of all polynomials in $y_1,\ldots,y_n$ with coefficients in $\mathfrak o^*$, that is, algebraic integers in $\mathfrak K$; let the coefficient domain of $\mathfrak{J}$ be $\mathfrak o^*[u]$, that is, all polynomials in $u$ with coefficients in $\mathfrak o^*$. If $\bar{\frakm}$ is an ideal in $\bar{\mathfrak{J}}$, then (1) takes it into a transformed ideal $\frakm$ in $\mathfrak{J}$. We have to show that in forming the norm only finitely many polynomials from $\mathfrak o^*[u]$ occur in denominators; Theorem XVI will follow directly from this.

First note that, in forming the individual norm, the module representation (3) in \S~1, 5. comes down to reducing powers of $x_{i-1}$ modulo a polynomial $C^{(i-1)}=U_{i-1}(u)x_{i-1}^{k}+\hbox{lower terms}$ regular in $x_{i-1}$\footnote{Cf. H.-N. \S~4.}. All the coefficients of $C^{(i-1)}$, and in particular $U_{i-1}$, may be taken to be quantities in $\mathfrak o^*[u]$. Since we are reducing $x_1,\ldots,x_{i-1}$ successively, the module representation, which is polynomial in the $x$, also has coefficients in $\mathfrak o^*[u]$ except for power products $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$ in the denominator. But the coefficients of the product $U_1U_2\cdots U_n$, taken as a polynomial in the $u$, define an ideal $\mathfrak r^*$ of $\mathfrak K$ that can therefore be divisible by only finitely many prime ideals of $\mathfrak K$. If we take $\frakp^*$ to be different from these finitely many prime ideals and use the residue class field modulo $\frakp^*$ as coefficient domain, the original module representation is preserved: each number in $\mathfrak o^*$ is simply replaced by its residue class modulo $\frakp^*$.

Furthermore, since the norm and elementary divisor form are determined only up to factors from $\mathfrak o^*[u]$, we may take them to be divisible by $\frakm$ even over $\mathfrak o^*[u]$. With this choice, let, for example, $R^{(i)}=V_i(u)x_i^{l}+\hbox{lower terms}$. Then in expressing the divisibility of all determinants of order $\rho$ of the module $\mathfrak M_{i-1}^*$ of rank $\rho$ determined by $C^{(i-1)}$, only powers of $V_i$, besides the $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}$, occur in the denominator. So if we also choose $\frakp^*$ different from the finitely many prime ideals of $\mathfrak K$ that divide the ideal of $\mathfrak K$ determined by $V_1V_2\cdots V_n$, then $R^{(i)}$ remains a common divisor of these determinants when we take the residue class field modulo $\frakp^*$ as coefficient domain, and the rank of $\mathfrak M_{i-1}^*$ is preserved, since $C^{(i)}$ was a determinant of order $\rho$ from $\mathfrak M_{i-1}^*$. Finally, we still have to choose $\frakp^*$ so that each $R^{(i)}$ remains a greatest common divisor. Let $D^{(i)}$ run through all determinants of order $\rho$ from $\mathfrak M_{i-1}^*$. By hypothesis we get $U_1^{\lambda_1}\cdots U_{i-1}^{\lambda_{i-1}}V_i^{\sigma}D^{(i)}=R^{(i)}T^{(i)}$, where \NFolio{24}{261}the $T^{(i)}$ thus have no common divisor containing $x$ in the polynomial sense. Consequently the ideal generated by all the $T^{(i)}$ contains a polynomial $G^{(i+1)}=W_i(u)x_{i+1}^{m}+\hbox{lower terms},\ W_i\ne0$. That we may take $G^{(i+1)}$ to be regular in $x_{i+1}$ follows by composing transformation (1) with a transformation of $x_{i+1},\ldots,x_n$ with fresh indeterminates as coefficients. So if we also choose $\frakp^*$ different from the finitely many prime ideals that divide the ideal of $\mathfrak K$ determined by $W_1W_2\cdots W_n$, then $R_\frakm$ really does remain the norm when we take the residue class field modulo $\frakp^*$ as coefficient domain. In just the same way, $\frakp^*$ may be further restricted so that $E_\frakm$ also remains the elementary divisor form. This proves Theorem XVI.

From Theorems XV and XVI, using the theorem on absolute prime functions as well, we get the following \emph{generalization of the theorem on absolute prime functions}:

\emph{Theorem XVII.} \emph{If $\frakp$ is an absolute prime ideal with integers from a (finite) algebraic number field $\mathfrak K$ as coefficients, then $\frakp$ remains a prime ideal, more precisely an absolute prime ideal, modulo every prime ideal of $\mathfrak K$, with at most finitely many prime ideals of $\mathfrak K$ excepted.}

For the proof, choose the norm $R_\frakp$ of $\frakp$ as in Theorem XVI so that it is divisible by $\frakp$ even over $\mathfrak o^*[u]$. We then have $R_\frakp=T(u)P^{(i)}(x)$, where $P^{(i)}(x)$ may be assumed polynomial and primitive in the $u$. By Theorem XV, $P^{(i)}$, viewed as a polynomial in $u$ and $x$ with coefficients in $\mathfrak K$, is therefore an absolute prime function. By the theorem on absolute prime functions, $P^{(i)}$ retains this property modulo every prime ideal of $\mathfrak K$, with at most finitely many prime ideals of $\mathfrak K$ excepted. So if we choose $\frakp^*$ different from these finitely many prime ideals and, by Theorem XVI, different from finitely many further prime ideals of $\mathfrak K$, then $P^{(i)}$---with its coefficients from $\mathfrak o^*$ replaced by the corresponding residue classes modulo $\frakp^*$---is the norm of $\frakp$ when we take the residue class field modulo $\frakp^*$ as coefficient domain $\mathsf{P}$, and this norm is an absolute prime function. Hence with $\mathsf{P}$ as coefficient domain, $\frakp$ remains an absolute prime ideal by Theorem XV. This proves Theorem XVII.

\begin{center}
Göttingen, May 8, 1923.\\[1em]
(Received March 9, 1923.)
\end{center}

\PaperStart{25}{1924}{Elimination theory and ideal theory}\NFolio{25}{116}
\section*{Elimination theory and ideal theory.}

\begin{center}
Jahresber. d. Deutschen Mathematiker-Vereinigung 33 (1924), pp.~116--120
\end{center}

\setcounter{footnote}{0}

\begin{center}
Lecture delivered in Marburg on September 25, 1923.\srcfn{1)}{Detailed presentation and literature references are in Math. Ann. 90 and in a forthcoming paper.}\\[0.5em]
By \textsc{Emmy Noether} in Göttingen.
\end{center}

I would like to show here how elimination theory can be built up in exact parallel with the theory of zeros of polynomials in one variable. This construction rests on combining the elimination theory given by Hentzelt with the methods of field theory as Steinitz developed them, and of ideal theory as I developed them myself.

I will first sketch the question for polynomials in one variable. Let us fix once and for all a field $P$ as coefficient domain; it is over this field that we understand prime functions and the other concepts. We may take $P$ to be defined abstractly in Steinitz's sense, but of course in a special case it can be the field of rational numbers or the field of all complex numbers---as was generally assumed in elimination theory in the past. For polynomials in one variable the theory of zeros then falls into four steps:

1. \emph{The decomposition theorem}, which lets us reduce the question to one about prime functions---polynomials irreducible over $P$. For it follows from
\[
 a(x)=p_1(x)^{\varrho_1}\cdots p_r(x)^{\varrho_r}=q_1(x)\cdots q_r(x)
\]---where the $p(x)$ are distinct prime functions and the $q(x)$ therefore represent ``greatest primary functions''---that $a(x)$ vanishes at all and only the zeros of the prime functions $p(x)$.

2. \emph{The construction of the field of zeros for a prime function $p(x)$.} Following Steinitz, we can always construct such a field of zeros $\mathfrak K=P(\alpha)$---where $\alpha$ denotes a zero of $p(x)$---as an extension field of $P$ isomorphic to the residue class field $(\mathfrak K)$ of $p(x)$. \NFolio{25}{117}Conversely, every field of zeros lying in an extension field of $P$ is isomorphic to the residue class field $(\mathfrak K)$; the field of zeros and the residue class field are thus abstractly identical.

3. \emph{The splitting of $p(x)$ into linear factors in the Galois extension field determined by $p(x)$.} By repeating the construction given in 2., we reach the essentially unique Galois extension field $P(\alpha_1,\ldots,\alpha_m)$, just large enough for $p(x)$ to split into linear factors.

4. \emph{What multiplicity means for the original polynomial $a(x)$.} After 1., 2., and 3., the question of the zeros of an arbitrary polynomial $a(x)$ and its corresponding splitting into linear factors are settled. We can take the multiplicity to be the degree of each primary function $q(x)$---that is, the number of linearly independent residue classes modulo $q(x)$ over $P$---for when the coefficient domain $P$ is algebraically closed and the $p(x)$ become linear, this number is exactly the multiplicity of the zeros.

I now turn to general elimination theory, taking as our basis the domain $\mathfrak{J}$ of all polynomials in $x_1,\ldots,x_n$ with coefficients in $P$. Elimination theory can then be defined as the \emph{theory of the zeros of an ideal} in this polynomial domain. By an ideal $\mathfrak a$ I mean, as usual, a system of polynomials that, along with $f$ and $g$, also contains $f-g$, and along with $f$ also contains $Af$, where $A$ is an arbitrary polynomial in $\mathfrak{J}$. By a zero of $\mathfrak a$ I mean any system of values $\alpha_1,\ldots,\alpha_n$ in an extension field of $P$ such that $f(\alpha)$ vanishes for every polynomial $f$ in the ideal. If $f_1,\ldots,f_t$ is an ideal basis of $\mathfrak a$, which always exists---so that $f=A_1f_1+\cdots+A_tf_t$ holds for every $f$ in $\mathfrak a$---then the zeros of $\mathfrak a$ are obviously identical with the zeros of $f_1,\ldots,f_t$. Conversely, every finite system of polynomials can be taken as a basis of the ideal it generates, so the definition of zeros given above for elimination theory is identical with the usual one, but avoids the difficulty of singling out a basis arbitrarily. For polynomials in one variable, where we are dealing only with principal ideals, this difficulty does not arise, since the generating polynomial is unique up to a unit---a quantity in $P$ as a factor. But the ideal point of view will give a more exact understanding there too.

In parallel with the case of one variable, elimination theory now falls into four steps:

I. \emph{The decomposition theorem}---\NFolio{25}{118}the representation of an ideal by greatest primary components---which lets us reduce the question to one about prime ideals. An ideal is called a prime ideal if it divides a product only when it divides at least one factor, and a \protect\Example{80}primary ideal if it divides a product only when it divides at least one factor or a power of each factor. With each primary ideal $\mathfrak q$ there is one and only one associated prime ideal $\mathfrak p$ that divides $\mathfrak q$ and has a power divisible by $\mathfrak q$. We have the representation as a least common multiple:
\[
 \mathfrak a=[\mathfrak q_1,\cdots,\mathfrak q_r];\qquad
 \mathfrak p_1^{\sigma_1}\cdots \mathfrak p_r^{\sigma_r}\equiv 0\,(\mathfrak a).
\]
Here the $\mathfrak q$ are greatest primary components; that is, each $\mathfrak q$ is primary, but the least common multiple of any two $\mathfrak q$ is not primary. We may also assume without loss of generality that no $\mathfrak q$ divides the least common multiple of the others, so that no $\mathfrak q$ can simply be left out; the $\mathfrak p$ are the prime ideals associated with the $\mathfrak q$. Now it is not the $\mathfrak q$ but---and here is the analogy with the case of one variable---their associated prime ideals $\mathfrak p$ that are uniquely determined by $\mathfrak a$. Since each $\mathfrak p$ divides $\mathfrak a$, and conversely a product of powers of the $\mathfrak p$ is divisible by $\mathfrak a$, the zeros of the ideal are exactly those of its associated prime ideals.

II. \emph{The construction of the field of zeros for a prime ideal $\mathfrak p$.} The residue classes modulo a prime ideal form, by definition, a ring without zero divisors that contains at least one element other than the zero element, provided $\mathfrak p$ is different from the unit ideal. By forming quotients we can therefore extend this ring to the residue class field $(\mathfrak K)$ of $\mathfrak p$. We can always construct an extension field $\mathfrak K$ of $P$ isomorphic to $(\mathfrak K)$ that is a field of zeros of $\mathfrak p$; that is, $\mathfrak K=P(\alpha_1,\ldots,\alpha_n)$, where $\alpha_1,\ldots,\alpha_n$ is a zero of $\mathfrak p$. Here $\mathfrak K$ has transcendence degree $k(0\leqq k<n)$ over $P$; it therefore contains $k$ elements algebraically independent over $P$, while any $(k+1)$ elements are algebraically dependent over $P$. Conversely, every field of zeros of transcendence degree $k$ lying in an extension field of $P$ is isomorphic to the residue class field $(\mathfrak K)$; fields of zeros of transcendence degree $k$ and the residue class field are thus abstractly identical.

III. \emph{Splitting the norm of $\mathfrak p$ into linear factors in the Galois extension field determined by $\mathfrak p$.} If we take the variables $x_1,\ldots,x_n$ to be obtained from original variables $y_1,\ldots,y_n$ by a linear transformation with indeterminates as coefficients, we can view the field of zeros $\mathfrak K$ of transcendence degree $k$ as a finite algebraic extension field of $P(x_{i+1},\ldots,x_n)$ $(k=n-i)$. \NFolio{25}{119}We can thus pass to the Galois extension field $\overline{\mathfrak K}$ of $P(x_{i+1},\ldots,x_n)$, in which the prime function $P^{(i)}(x_i,x_{i+1},\ldots,x_n)$ with zero $\alpha_i$ splits into linear factors. When we go back to the original variables $y$, this prime function $P^{(i)}$ plays the role of the fundamental equation. For $\alpha_i$ is the fundamental form $u_1\beta_1+\cdots+u_n\beta_n$, where $\beta$ denotes a system of zeros in the $y$ that depends algebraically on the parameters $x_{i+1},\ldots,x_n$; splitting into linear factors thus gives the product over all the zeros. But the prime function $P^{(i)}$, or a power of it, can also be seen as the norm $N(\mathfrak p)$ of $\mathfrak p$: we take $\mathfrak p$ as a module of linear forms in the power products of $x_1,\ldots,x_{i-1}$, use $P(x_{i+1},\ldots,x_n)$ in place of $P$ as coefficient domain, and define the norm as the product of all the elementary divisors---only finitely many of which differ from the unit. With a perfect field $P$ as coefficient domain, $N(\mathfrak p)$ is always equal to $P^{(i)}$; with an imperfect field, the norm can be a power of $P^{(i)}$.

IV. \emph{The norm of the original ideal and what multiplicity means.} If we similarly take the ideal $\mathfrak a$ successively as a module of linear forms in the power products of $x_1,\ldots,x_{i-1}$ $(i=1,2,\ldots n)$, we can show that with $P(x_{i+1},\ldots,x_n)$ as coefficient domain, this module has in each case only finitely many elementary divisors different from the unit, a finiteness condition that follows from the existence of the ideal basis. The product of these finitely many elementary divisors at each stage gives the individual norms; the norm $N(\mathfrak a)$ is defined as the product of all the individual norms. The greatest primary factors $Q^{(i)}(x_i,x_{i+1},\ldots,x_n)$ of $N(\mathfrak a)$ correspond one-to-one to the associated prime ideals $\mathfrak p$ of $\mathfrak a$, in such a way that $Q^{(i)}$ is a power of $P^{(i)}$, where $P^{(i)}$ (or possibly a power of $P^{(i)}$) is the norm $N(\mathfrak p)$ of $\mathfrak p$. We thus get a decomposition
\[
 N(\mathfrak a)=N(\mathfrak p_1)^{\varrho_1}\cdots N(\mathfrak p_r)^{\varrho_r}=Q_1\cdots Q_r
\]---where, if necessary, $N(\mathfrak p)$ is to be replaced by the highest elementary divisor $E(\mathfrak p)=P^{(i)}$---and with I, II, and III we have now split the norm into linear factors for all the zeros of $\mathfrak a$. We can take the multiplicity of the zeros corresponding to each prime ideal $\mathfrak p$ of $\mathfrak a$ to be the degree of $Q^{(i)}$, which can be understood as the number of linearly independent residue classes over $P(x_{i+1},\ldots,x_n)$. More precisely, these are residue classes of certain isolated components of the decomposition, uniquely determined by $\mathfrak p$ and the prime ideals of higher dimension: the residue classes of the fundamental ideal of the $(i-1)$th stage modulo the component of the fundamental ideal of the $i$th \NFolio{25}{120}stage determined by $\mathfrak p$. The latter component has $\mathfrak p$ and all the prime ideals of higher dimension as associated prime ideals, the former only the prime ideals of higher dimension.

The \emph{case of one variable fits in} completely if we pass to the principal ideal here too. The decomposition given in 1. then splits into two separate ones, depending on whether we take $a(x)$ as the generating polynomial or as the norm: the representation of the principal ideal as the least common multiple of greatest primary components, as in I, which here comes down to a representation as a product of powers of prime ideals; or the decomposition of the norm as a product of powers of the norms of the individual prime ideals, as in IV. What we actually construct in 2. is the field of zeros of the prime ideal defined by $p(x)$, while in 3. it is the norm that is split into linear factors. The definition of multiplicity in 4. falls under the one given in IV, since the fundamental ideal of the zeroth stage is the unit ideal and in one variable the fundamental ideal of the first stage is already the ideal itself.

This construction \emph{fits into the usual elimination theory} because the norm of the ideal serves as a resultant. On this view, the old problem of elimination theory thus becomes part of the ideal theory of the polynomial domain, namely the part that treats not only the decomposition theorems for ideals but also the decomposition of their norms and the connection between the two decompositions.

\begin{center}
(Received October 19, 1923.)
\end{center}

\PaperStart{26}{1924}{Abstract construction of ideal theory in an algebraic number field}\leavevmode \NFolio{26}{102}\section*{Abstract construction of ideal theory in an algebraic number field.}

\begin{center}
J. Ber. d. DMV 33 (1924), p.~102
\end{center}

4. E. Noether, Göttingen: \emph{Abstract construction of ideal theory in an algebraic number field.}

The abstract properties that are fully equivalent to ideal theory in an algebraic number field were given; they thus characterize all rings that have such an ideal theory. These are the rings with an \protect\Example{15}identity element and without zero divisors in which the \protect\Example{14}double chain condition holds---every \protect\Example{100}divisor chain of ideals breaks off after finitely many steps, as does every \protect\Example{109}multiple chain modulo every nonzero ideal---and which are integrally closed in their quotient field. If we drop this last assumption, we get theorems on ideal theory in a finite order, some of which are already in Dedekind (3rd ed.) without proof.

A detailed account will appear in Mathematische Annalen.

\PaperStart{27}{1925}{Hilbert numbers in ideal theory}\NFolio{27}{101}
\section*{Hilbert numbers in ideal theory.}

\begin{center}
J. Ber. d. DMV 34 (1925), p.~101
\end{center}

--- E. Noether: Hilbert numbers in ideal theory. By Hilbert numbers we mean in general numbers that have to do with counting residue classes of ideals. Hilbert himself, in his ``\protect\Example{7}characteristic function'', gave a function that, for each ideal of the polynomial domain, gives the exact number of linearly independent residue classes from a certain bound onward. For the lower degrees Macaulay supplemented this function with a generating function that Ostrowski was able to evaluate explicitly. But Macaulay also gave numbers of another kind, which turned out to matter most for general ideal theory because they can be defined abstractly. In keeping with the general decomposition theorems, it suffices to give the definition for primary ideals $\mq$. What is counted is the number of linearly independent residue classes over the residue class field of the associated prime ideal $\mpideal$. These numbers split into subsystems given in each case by the number of irreducible components of $\mq,\mq/\mpideal,\mq/\mpideal^2,\ldots$. The number for the $i$th subsystem is also characterized by the number of terms in a composition series running from $\mq/\mpideal^i$ to $\mq/\mpideal^{i-1}$. The whole composition series and its Hilbert numbers take the place of the representation of primary ideals as powers of prime ideals, which no longer holds in general---for instance, in finite orders of an algebraic number field.

\PaperStart{28}{1925}{Group characters and ideal theory}\Example{38}\NFolio{28}{144}
\section*{Group characters and ideal theory.}

\begin{center}
J. Ber. d. DMV 34 (1925), p.~144
\end{center}

3. E. Noether, Göttingen: \emph{Group characters and ideal theory.}

Frobenius's theory of group characters---that is, of the representation of finite groups---is viewed as the ideal theory of a completely reducible ring, the group ring. The isomorphism theorems for the additive decomposition of a completely reducible ring are therefore developed in general. The representation as a direct sum of directly indecomposable, simple ideals is unique up to isomorphism, and the indecomposable one-sided ideals belonging to the same two-sided ideal are isomorphic to one another. Thus, if we group isomorphic ideals into a class, there are as many distinct classes of indecomposable ideals as there are ideals indecomposable as two-sided ideals.

When we specialize to completely reducible systems of hypercomplex quantities---in particular, to the group ring---classes of indecomposable ideals and irreducible representation classes correspond one-to-one. Ideals indecomposable as two-sided ideals correspond in turn to characters; and the number of additively indecomposable components of a two-sided ideal equals the rank of the indecomposable ideals. This gives Frobenius's theory its place.

A detailed account is to appear in Math. Ann.

\PaperStart{29}{1926}{The finiteness theorem for the invariants of finite linear groups of characteristic p}\leavevmode \NFolio{29}{28}\section*{The finiteness theorem for the invariants of finite linear groups of characteristic $p$.}

\begin{center}
Nachr. v. d. Ges. d. Wiss. zu Göttingen 1926, pp. 28--35
\end{center}

\setcounter{footnote}{0}

\begin{center}
By Emmy Noether in Göttingen.\\[0.5em]
Presented by R. Courant at the meeting of July 30, 1926.
\end{center}

I show here that the familiar finiteness theorem for the invariants of finite groups of linear substitutions\PairedNote{en-p29-p28-n1}{1)}{For an elementary proof of finiteness, cf. E. Noether, Der Endlichkeitssatz der Invarianten endlicher Gruppen. Math. Ann., 77 (1916), pp. 89--92.} still holds when, instead of an ordinary number field, we take an arbitrary field as coefficient domain---in particular, a field of characteristic $p$\PairedNote{en-p29-p28-n2}{2)}{For the concepts of field theory, cf. E. Steinitz, Algebraische Theorie der Körper. J. f. M., 137 (1910), pp. 167--309. Characteristic in \S~4, root field in \S~12, quotient field in \S~3.}. But the known finiteness proofs fail as soon as the order of the group is divisible by $p$. We must draw on deeper arithmetic facts, namely the following, known until now only in characteristic zero:

\emph{Finiteness criterion}\PairedNote{en-p29-p28-n3}{3)}{Cf. E. Noether, Algebraische und Differentialinvarianten. Jahresber. d. d. Math.-Ver., 32 (1923), pp. 177--184, no. 3, Theorem 4, and the literature cited there. The last sentence of the criterion there incorrectly says ``module basis over $\mathfrak R$'' (fundamental system of integral quantities) instead of ``over a certain subring of $\mathfrak R$''.}: An integral domain $\mathfrak J$ of polynomials---more generally, of rational functions---with coefficients in a field is finitely generated if and only if $\mathfrak J$ contains a finitely generated subring $\mathfrak R$ such that $\mathfrak J$ is integrally dependent on $\mathfrak R$. A module basis of $\mathfrak J$ over a certain subring of $\mathfrak R$ then completes any integrity basis of $\mathfrak R$ to an integrity basis of $\mathfrak J$.

This criterion---of interest in its own right---rests on the existence of a rational basis and on the fact that the \protect\Example{101}divisor chain condition is preserved \NFolio{29}{29}on passing to the integral quantities of a finite extension. In the preceding note by Artin and v. d. Waerden, this second theorem is proved for arbitrary characteristic, but only under a certain finiteness assumption on the original domain, which is satisfied in the case of finite groups (the root ring is a finite extension). For the existence of a rational basis, I give a proof that works with an arbitrary field as coefficient domain; I can thus prove the finiteness criterion under the restriction just stated.

That the invariants of finite groups satisfy the finiteness criterion follows from the principle of symmetric functions. But whereas in characteristic zero the coefficients of the Galois resolvent already give the integrity basis, in general they generate only the finitely generated subring required by the finiteness criterion. From the existence of this finitely generated subring the same reasoning gives the finiteness of ``relative'' invariants and of ``modular'' invariants.

The invariants considered here include as special cases the ``projective invariants mod $p$'' studied by Dickson and his school\PairedNote{en-p29-p29-n1}{1)}{Cf. Dickson, On Invariants and the theory of Numbers. The Madison Colloquium 1913. For more recent literature, see the volumes of the Transactions of the American Mathematical Society published since then.}. Here the finiteness theorem was known for modular invariants, but not for general ``formal'' invariants.

\subsection*{\S~1. The finiteness criterion.}

1. \emph{Theorem on the existence of a rational basis. First formulation:} Every system $S$ of rational functions of $n$ indeterminates, with coefficients in a field $\mathsf{P}$, has a \emph{finite rational basis}; that is, there are finitely many functions of the system in terms of which every function of the system can be expressed rationally, with coefficients in \(\mathsf{P}\).

\emph{Second formulation:} Let $\mathfrak K$ be an \protect\Example{112}intermediate field between $\mathsf{P}$ and $\mathsf{P}(x_1,\ldots,x_n)$---where $x_1,\ldots,x_n$ are indeterminates---and have \protect\Example{103}transcendence degree $t\leqq n$; let $y_1,\ldots,y_t$ be an irreducible system\PairedNote{en-p29-p29-n2}{2)}{In Steinitz's terminology, a system is called irreducible if it consists of algebraically independent functions. A system is said to have transcendence degree $t$ if it contains at least one irreducible system of $t$ elements but none with more elements. For the simple theorems on irreducible systems used below, cf. Steinitz, \S~22.} in $\mathfrak K$. Then $\mathfrak K$ is a \emph{finite} algebraic extension of $\mathsf{P}(y_1,\ldots,y_t)$.

The two formulations are indeed equivalent. It is enough to prove the existence of a rational basis for all intermediate fields. For the field generated by a system $S$ \NFolio{29}{30}is such an intermediate field $\mathfrak K$, and a rational basis for it gives a rational basis for $S$ directly, since every element of $\mathfrak K$ is a rational expression in finitely many functions from $S$. But it follows from the second formulation that any irreducible system $y_1,\ldots,y_t$ in $\mathfrak K$, together with the finitely many functions that characterize $\mathfrak K$ as a finite extension of $\mathsf{P}(y_1,\ldots,y_t)$, gives such a rational basis. Conversely, if we are given a rational basis for $\mathfrak K$ by the first formulation, then by the definition of transcendence degree every basis element must be algebraically dependent over $\mathsf{P}(y_1,\ldots,y_t)$; this characterizes $\mathfrak K$ as a finite algebraic extension of $\mathsf{P}(y_1,\ldots,y_t)$.

We will prove the theorem in its \emph{second formulation}. First suppose $\mathfrak K$ has the same transcendence degree $n$ as $\mathsf{P}(x_1,\ldots,x_n)$; let $y_1,\ldots,y_n$ be an irreducible system in $\mathfrak K$, and hence in $\mathsf{P}(x_1,\ldots,x_n)$. Since $y_1,\ldots,y_n$ have transcendence degree $n$, each $x_i$ is algebraic over $\mathsf{P}(y_1,\ldots,y_n)$; so $\mathsf{P}(x_1,\ldots,x_n)$, and therefore its intermediate field $\mathfrak K$, is a finite algebraic extension of $\mathsf{P}(y_1,\ldots,y_n)$.

Now let $t<n$, and choose the numbering of the $x$ so that $y_1,\ldots,y_t,x_{t+1},\ldots,x_n$ form an irreducible system in $\mathsf{P}(x_1,\ldots,x_n)$. Thus $x_{t+1},\ldots,x_n$ are irreducible over $\mathsf{P}(y_1,\ldots,y_t)$ and hence, by the transitive law of algebraic dependence, are also irreducible over $\mathfrak K$ and over every intermediate field $\mathfrak M$ between $\mathsf{P}(y_1,\ldots,y_t)$ and $\mathfrak K$. This means that $\overline{\mathfrak K}=\mathfrak K(x_{t+1},\ldots,x_n)$ and $\overline{\mathfrak M}=\mathfrak M(x_{t+1},\ldots,x_n)$ are purely transcendental extensions of $\mathfrak K$ and $\mathfrak M$, respectively. So every element of $\overline{\mathfrak K}$ not belonging to $\mathfrak K$ is transcendental over $\mathfrak K$, and likewise every element of $\overline{\mathfrak M}$ not belonging to $\mathfrak M$ is transcendental over $\mathfrak M$. Likewise, let $\overline{\mathsf{P}}$ be the purely transcendental extension $\mathsf{P}(x_{t+1},\ldots,x_n)$; then $y_1,\ldots,y_t$ are irreducible over $\overline{\mathsf{P}}$.

We can now reduce the proof to the case already settled by taking $\overline{\mathsf{P}}$ as the coefficient domain. For from $\mathsf{P}<\mathfrak K< \mathsf{P}(x_1,\ldots,x_t;\,x_{t+1},\ldots,x_n)$\PairedNote{en-p29-p30-n1}{1)}{$\mathsf{P}<\mathfrak K$ means: $\mathsf{P}$ is contained in $\mathfrak K$ and is thus a subfield of $\mathfrak K$.} it follows that $\overline{\mathsf{P}}<\overline{\mathfrak K}<\overline{\mathsf{P}}(x_1,\ldots,x_t)$, with $\overline{\mathfrak K}$ of the same transcendence degree $t$ over $\overline{\mathsf{P}}$ as $\overline{\mathsf{P}}(x_1,\ldots,x_t)$. So over $\overline{\mathsf{P}}$ as coefficient domain, $\overline{\mathfrak K}$ has a finite rational basis, say $y_1,\ldots,y_t; z_1,\ldots,z_s$. The $z$ may be chosen from $\mathfrak K$, since $\overline{\mathfrak K}$ is the compositum of $\mathfrak K$ and $\overline{\mathsf{P}}$. We have to show that $\mathfrak K$ equals $\mathfrak M=\mathsf{P}(y_1,\ldots,y_t;z_1,\ldots,z_s)$. Now $\mathfrak M$ is an intermediate field between $\mathsf{P}(y_1,\ldots,y_t)$ and $\mathfrak K$, so every element of $\mathfrak K$ is algebraic \NFolio{29}{31}over $\mathfrak M$. On the other hand, $\overline{\mathfrak M}$ equals $\overline{\mathfrak K}$, so $\mathfrak K$ is contained in $\overline{\mathfrak M}$. Thus $\mathfrak K$ is an intermediate field between $\mathfrak M$ and $\overline{\mathfrak M}$, and since every element of $\overline{\mathfrak M}$ not belonging to $\mathfrak M$ is transcendental over $\mathfrak M$, $\mathfrak K$ must be identical with $\mathfrak M$.

\emph{Corollary:} If $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$ and $\mathfrak L$ is algebraic over $\mathfrak K$, then $\mathfrak L$ is a \emph{finite algebraic extension of \(\mathfrak K\)}. For every element of a rational basis of $\mathfrak L$ is then algebraic over $\mathfrak K$; thus $\mathfrak L$ is characterized as a finite extension of $\mathfrak K$.

2. \emph{Proof of the finiteness criterion.} The condition is obviously necessary. For if $\mathfrak J$ is a finitely generated \protect\Example{49}integral domain, we can take $\mathfrak J$ itself as the finitely generated subring $\mathfrak R$ in the criterion.

The condition is sufficient under the \emph{assumption that the root field \(\mathsf{P}^{1/p}\) is a finite extension of the coefficient field}\PairedNote{en-p29-p31-n1}{1)}{\hyperlink{en-p29-p28-n2}{See p. 28, footnote 2.}} when that field has characteristic $p$; in characteristic zero no restriction is needed. To prove this, we must show that $\mathfrak J$ has a finite module basis over a subring of $\mathfrak R$.

Let $\mathfrak K$ be the quotient field\hyperlink{en-p29-p31-n1}{\srcfnmark{1)}} of $\mathfrak R$ and $\mathfrak L$ the quotient field of $\mathfrak J$. These quotient fields exist because the rings have no zero divisors; and $\mathsf{P}<\mathfrak K<\mathfrak L<\mathsf{P}(x_1,\ldots,x_n)$. Thus by the corollary in 1., $\mathfrak L$ is a \emph{finite} algebraic extension field of $\mathfrak K$. By hypothesis, moreover, every element of $\mathfrak J$ is integral over $\mathfrak R$, so $\mathfrak J$ is a subring of the ring $\mathfrak S$ of all elements of $\mathfrak L$ integral over $\mathfrak R$. But nothing is assumed about the integral closedness of $\mathfrak R$ in $\mathfrak K$, so we cannot directly use the fact that the divisor chain condition is preserved under finite extension. We must first pass to a subring $\mathfrak T$ of $\mathfrak R$ that is likewise finitely generated and for which this integral closedness holds.

Assume for the moment that the coefficient domain $\mathsf{P}$ has infinitely many elements. We can then choose an irreducible system $g_1(x),\ldots,g_t(x)$ from $\mathfrak R$ so that $\mathfrak R$, and hence $\mathfrak J$, is integrally dependent on $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$. For let $f_1(x),\ldots,f_k(x)$ be the integrity basis of $\mathfrak R$ that exists by hypothesis. If \NFolio{29}{32}it does not form an irreducible system, then, renumbering the indices if necessary, let $F(f_k;f_1,\ldots,f_{k-1})=0$ be a relation that $f_k$ satisfies. If we replace $f_1,\ldots,f_{k-1}$ by
\[
 f_1+t_1f_k,\ldots,f_{k-1}+t_{k-1}f_k,
\]
then $f_k$, and hence also $f_1,\ldots,f_{k-1}$, are integrally dependent on these new functions when the $t_i$ are chosen as indeterminates. Since $\mathsf{P}$ has infinitely many elements, we can specialize the $t_i$ to elements of $\mathsf{P}$ so that this integral dependence is preserved. Thus, after finitely many steps, using the transitive law of integral dependence, we reach the ring we wanted, $\mathfrak T=\mathsf{P}[g_1(x),\ldots,g_t(x)]$\PairedNote{en-p29-p32-n1}{1)}{Cf. Hilbert, Über die vollen Invariantensysteme, \S~1. Math. Ann., 42 (1893), pp. 313--373.}. Then $\mathfrak L$ is a finite extension field of the quotient field $\mathsf{P}(g_1(x),\ldots,g_t(x))$ of $\mathfrak T$, and the ring $\mathfrak S$ of all elements of $\mathfrak L$ integral over $\mathfrak R$ is identical with the ring of all elements of $\mathfrak L$ integral over $\mathfrak T$.

In $\mathfrak T$ the divisor chain condition holds for the system of all ideals, and $\mathfrak T$ is integrally closed in its quotient field, both because $\mathfrak T$ is isomorphic to the polynomial domain in $t$ indeterminates. The assumption that $\mathsf{P}^{1/p}$ is finite over $\mathsf{P}$ further implies that $\mathfrak T^{1/p}$ is finite over $\mathfrak T$\PairedNote{en-p29-p32-n2}{2)}{Cf. the note by Artin-v. d. Waerden cited in the introduction.}. Thus the divisor chain condition holds in $\mathfrak S$ for the system of all $\mathfrak T$-modules---in particular, since $\mathfrak J$ is a subring of $\mathfrak S$ containing $\mathfrak T$, it has a finite $\mathfrak T$-module basis\hyperlink{en-p29-p32-n2}{\srcfnmark{2)}}. Moreover, a finite $\mathfrak T$-module basis for $\mathfrak J$ exists without any restriction on the coefficient domain $\mathsf{P}$ if $\mathfrak L$ is an extension of the first kind over $\mathsf{P}(g_1(x),\ldots,g_t(x))$, so in particular it always exists when $\mathsf{P}$ has characteristic zero\PairedNote{en-p29-p32-n3}{3)}{Cf., for example, E. Noether, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern, \S~3. Math. Ann., 96 (1926), pp. 26--61.}.

Let $h_1(x),\ldots,h_s(x)$ be a $\mathfrak T$-module basis of $\mathfrak J$. Then the representation $f(x)=A_1(g)h_1(x)+\cdots+A_s(g)h_s(x)$ for arbitrary $f(x)$ in $\mathfrak J$---where the $A$, as elements of $\mathfrak T$, are polynomials in the $g$---shows that $g_1(x),\ldots,g_t(x),h_1(x),\ldots,h_s(x)$ form the desired integrity basis.

If the field $\mathsf{P}$ has only finitely many elements, the field $\mathsf{P}(u)$ formed by adjoining an indeterminate $u$---that is, an element transcendental over $\mathfrak J$---nevertheless has infinitely many elements. So the ring $\mathfrak J(u)$ has a \protect\Example{48}finite integrity basis with $\mathsf{P}(u)$ as coefficient domain; and since $\mathfrak J(u)$ is the join of the rings $\mathfrak J$ and $\mathsf{P}(u)$, this basis can be chosen from $\mathfrak J$---\NFolio{29}{33}by splitting according to the powers of $u$---though the basis elements $g_i$ of $\mathfrak T$ will now no longer form an irreducible system. Thus every polynomial $f(x)$ in $\mathfrak J$ has a representation $C(u)f(x)=G(u,g_i,h_i)$, where $C(u)$ is a nonzero polynomial in $\mathsf{P}[u]$ and $G$ is polynomial in $u,g_i,h_i$. Comparing the coefficients of a suitable power of $u$ shows that the $g_i(x)$ and $h_i(x)$ give an integrity basis of $\mathfrak J$. This proves the \emph{finiteness criterion in general}.

\subsection*{\S~2. Finiteness of the invariants.}

1. By a \emph{finite linear group of characteristic \(p\)} we mean a group $\mathfrak H$ of $h$ linear substitutions $A_1,\ldots,A_h$ (with nonzero determinant) with coefficients in a field $\mathsf{P}$ of characteristic $p$. Here $A_k$ denotes the linear substitution
\[
 x_1^{(k)}=a_{11}^{(k)}x_1+\cdots+a_{1n}^{(k)}x_n,\ldots,\quad
 x_n^{(k)}=a_{n1}^{(k)}x_1+\cdots+a_{nn}^{(k)}x_n,
\]
or, for short, $(x^{(k)})=A_k(x)$. Thus the group $\mathfrak H$ takes the row $(x)$ with elements $x_1,\ldots,x_n$ to the rows $(x^{(k)})$ with elements $x_1^{(k)},\ldots,x_n^{(k)}$. Since $A_1,\ldots,A_h$ must include the identity, the rows $(x^{(k)})$ also include the row $(x)$.

By a \emph{polynomial (absolute) invariant of the group} we mean a polynomial in $x_1,\ldots,x_n$---with coefficients in $\mathsf{P}$\PairedNote{en-p29-p33-n1}{1)}{This is no restriction on generality, in that every invariant with coefficients in a field of characteristic $p$---which must have a common extension field with $\mathsf{P}$ if the invariants are to be defined---is a linear combination of finitely many invariants with coefficients in $\mathsf{P}$. In the general case we need only express the coefficients in terms of ones that are linearly independent over $\mathsf{P}$; the invariance condition then holds identically in these independent quantities.}---that remains identically unchanged when $A_1,\ldots,A_h$ are applied. These invariants therefore include all symmetric functions---with coefficients in $\mathsf{P}$---of the rows $(x^{(k)})$. Conversely, for each such invariant we have
\[
 f(x)=f(x^{(1)})=\cdots=f(x^{(h)})
 \quad\text{or}\quad
 h\cdot f(x)=f(x^{(1)})+\cdots+f(x^{(h)}).
\]
It follows that when the order $h$ of the group is not divisible by the characteristic---in particular, in characteristic zero---the symmetric functions of the rows $(x^{(k)})$, \NFolio{29}{34}with coefficients in $\mathsf{P}$, in fact exhaust all the invariants. Since these symmetric functions have a finite integrity basis, this proves finiteness in this case. At the same time, the integrity basis is given by the system $G_{\alpha\alpha_1\ldots\alpha_n}(x)$ of coefficients of the Galois resolvent\PairedNote{en-p29-p34-n1}{1)}{\hyperlink{en-p29-p28-n1}{See p. 28, footnote 1.}}:
\[
\begin{aligned}
\Phi(z,u)&=\prod\bigl(z-u_1x_1^{(k)}-\cdots-u_nx_n^{(k)}\bigr)\\
&=z^h+\sum G_{\alpha\alpha_1\ldots\alpha_n}(x)
 z^{\alpha}u_1^{\alpha_1}\ldots u_n^{\alpha_n}
 \quad(\alpha\ne h;\ \alpha+\alpha_1+\cdots+\alpha_n=h).
\end{aligned}
\]

2. When $h$ is divisible by $p$, not every invariant of the group need be a symmetric function of the rows $(x^{(k)})$, since we can no longer infer $f(x)$ from $h\cdot f(x)$. But the ring $\mathfrak R$ generated by the finitely many invariants $G_{\alpha\alpha_1\ldots\alpha_n}(x)$---the coefficients of the Galois resolvent---is a finitely generated subring of the system $\mathfrak J$ of all invariants, and we have to show that $\mathfrak J$ satisfies the hypotheses of the finiteness criterion over $\mathfrak R$.

To begin with, without loss of generality\PairedNote{en-p29-p34-n2}{2)}{\hyperlink{en-p29-p33-n1}{See p. 33, footnote.}} we can take as coefficient domain the subfield $\overline{\mathsf{P}}$ of $\mathsf{P}$ generated by all the substitution coefficients $a_{\mu\nu}^{(k)}$. This field, generated by finitely many elements, is thus formed by adjoining finitely many algebraic or transcendental elements to the prime field; and since the prime field is perfect, it follows that $\overline{\mathsf{P}}^{1/p}$ is finite over $\overline{\mathsf{P}}$\PairedNote{en-p29-p34-n3}{3)}{\hyperlink{en-p29-p32-n2}{See p. 32, footnote 2.}}.

We still have to show that $\mathfrak J$ is integrally dependent on $\mathfrak R$. By 1., the $h$ rows $x^{(k)}$ include the original row $x_1,\ldots,x_n$, so the Galois resolvent $\Phi(z,u)$ vanishes for $z=u_1x_1+\cdots+u_nx_n$ identically in $u$. Specializing in turn all the $u$ to zero except $u_i$, which is set equal to the identity element, gives a relation
\[
 x_i^h+\sum x_i^\alpha G_{\alpha00\ldots\alpha_i\ldots00}(x)=0
 \quad (\alpha\ne h;\ \alpha+\alpha_i=h)
\]
showing that each $x_i$ is integral over $\mathfrak R$. But then the same holds for any polynomial in $x$; in particular, $\mathfrak J$ is integrally dependent on $\mathfrak R$. The hypotheses of the finiteness criterion are thus met, and the \emph{finiteness of the invariants is proved}.

3. Note that the same reasoning gives the \emph{finiteness of relative and modular invariants}. A polynomial $f(x)$ is called a \emph{relative invariant} \NFolio{29}{35}of the group if all the $f(x^{(k)})$ differ from $f(x)$ only by a nonzero factor from $\overline{\mathsf{P}}$. The system of absolute invariants---and in particular the ring $\mathfrak R$ generated by the $G_{\alpha\alpha_1\ldots\alpha_n}(x)$---is thus a finitely generated subring of the ring generated by all the relative invariants. As before, the hypotheses of the finiteness criterion are met over $\mathfrak R$.

A polynomial $f(x)$ is called a \emph{modular invariant} of the group if $f(x)$ equals $f(x^{(k)})$ for every particular system of values $x_1=\alpha_1,\ldots,x_n=\alpha_n$ from $\overline{\mathsf{P}}$. Every absolute invariant is also a modular invariant; but if $\overline{\mathsf{P}}$ has only finitely many elements, the converse need not hold. Here too, the hypotheses of the finiteness criterion are met over the subring $\mathfrak R$ generated by the $G_{\alpha\alpha_1\ldots\alpha_n}(x)$.

\PaperStart{30}{1927}{Abstract construction of ideal theory in algebraic number fields and function fields}\NFolio{30}{26}
\section*{Abstract construction of ideal theory in algebraic number fields and function fields.}
\noindent\emph{Math. Ann. 96 (1927), pp.~26--61.}

\setcounter{footnote}{0}

\begin{center}
By\\[0.5em]
Emmy Noether in Göttingen.
\end{center}

Here we give an abstract characterization of all rings whose ideal theory is the same as the ideal theory of all integral quantities of an algebraic \protect\Example{111}number field---whose ideals, that is, can be represented uniquely as products of powers of prime ideals. The best-known examples also include the ring of all integral quantities of an algebraic \protect\Example{28}function field in one indeterminate---or, more generally, in several indeterminates, provided we follow Kronecker in restricting ourselves to ideals of highest dimension, that is, in passing to a certain \protect\Example{83}ring of quotients, the functional domain.

For the commutative ring under consideration, the axioms fully equivalent to this ideal theory are the following\footnote{For the definitions of the basic concepts of ideal theory, cf., for example, E. Noether, Idealtheorie in Ringbereichen, Math. Ann. \textbf{83} (1921), pp. 24--66 (cited as Idealtheorie). The most essential concepts are also set out briefly in this paper, especially in \S\S~1, 4, and 5. For completeness, some things have been included that are not needed for the immediate purposes of this paper.}:

\begin{description} \item[\textmd{I. Divisor chain condition:}] Every chain of ideals in which each ideal is a proper divisor of the preceding one breaks off after finitely many steps---in other words, for every divisor chain of ideals there is an index from which onward all the ideals are equal. \item[\textmd{II. Multiple chain condition modulo every nonzero ideal:}] Every chain of ideals---all divisors of a fixed nonzero ideal---in which each ideal is a proper multiple of the preceding one breaks off after finitely many steps. \item[\textmd{III.}] Existence of a multiplicative identity element. \item[\textmd{IV.}] A ring without zero divisors. \item[\textmd{V. Integral closedness in the \protect\Example{82}quotient field:}] Every element of the quotient field that is \protect\Example{31}integral over the ring belongs to the ring. \end{description}

From \NFolio{30}{27}these axioms I develop, step by step, an increasingly restricted ideal theory until I reach the one we are after; and conversely, I show that in this ideal theory all the axioms really do hold.

As I showed (Idealtheorie \S~4), the divisor chain condition I implies that an ideal can be represented as the least common multiple of finitely many primary ideals with distinct associated prime ideals. I briefly repeat this proof here (\S~6), because the concept of the ideal quotient makes it simpler, and because I want to correct an oversight; at one point the original proof uses the existence of a multiplicative identity element, which was not assumed\footnote{P. Urysohn pointed this oversight out to me; but my way of mending the proof was somewhat more roundabout than the one given here, which is E. Artin's. He had already filled the gap for himself and had also thought of the simplification with the ideal quotient independently of me. --- I take a further simplification, which avoids introducing the ``reduced representation'', from a related question in W. Krull: Algebraische Theorie der Ringe III, Math. Ann. \textbf{92} (1924), pp. 181--213, Theorem I.}.

The assumption of the multiple chain condition implies (\S~7) that in the residue class ring modulo every nonzero ideal, a prime ideal can have no proper divisor except the unit ideal, which contains all the elements. The primary components of these ideals are thus uniquely determined, except for those associated with the unit ideal. In a somewhat less sharp form, this result is already in Masazo Sono\footnote{On the Reduction of Ideals. Memoirs of the College of Science, Kyoto University, Series A, 7 (1924), pp. 191--204.}; as I show briefly at the end (\S~10), his assumption that the residue class ring has a composition series is equivalent to the ``double chain condition'' in that ring. By the double chain condition I mean that the divisor and multiple chain conditions hold without restriction to nonzero ideals.

If Axiom III---the existence of an identity element---also holds, the unit ideal does not occur as an associated prime ideal. The primary components are therefore uniquely determined; they are pairwise coprime, and their least common multiple equals their product. Axioms I, II, III hold for all finite orders of an algebraic number field. Here Dedekind (Dirichlet-Dedekind, Zahlentheorie, 3rd ed., 11th Suppl., \S~172) already stated, without a fully worked-out proof, the unique representation of an ideal as a product of pairwise coprime ideals of a single kind (primary components).

Assumption IV---the absence of zero divisors---implies that the different powers of an ideal other than the zero ideal and the unit ideal are all distinct, and that the quotient field exists.\par If, finally, Axiom V of integral closedness in the quotient field holds as well, \NFolio{30}{28}the primary ideals are---by IV, uniquely determined---powers of prime ideals, and we have the usual decomposition theorem (\S~8). This last proof rests on a consequence of integral closedness that Dedekind (3rd ed., \S~172) had already drawn in the case of number fields: a genuinely fractional element can be expressed as a quotient of integral quantities in such a way that even the square of the numerator is not divisible by the denominator. In later accounts this consequence is replaced---again as a consequence of integral closedness---by the much less transparent generalized form of Gauss's theorem, or by corresponding module theorems that say somewhat more. All of these theorems require basis elements in order to apply, whereas here we work with the ideals themselves.

In the converse (\S~9), the axioms other than Axiom V follow almost at once. This last axiom follows by showing that a genuinely fractional element can always be represented so that no power of the numerator is divisible by the denominator, which goes still further than the consequence originally drawn from V. But this can be shown only after drawing the usual conclusions from the representation of ideals: representation by \protect\Example{41}principal ideals modulo a fixed ideal and the theory of fractional ideals, that is, of ideal quotients in the field. Dedekind already knew, too, that integral closedness follows from representation by powers of prime ideals, as a remark of his shows (3rd ed., \S~172, p. 522, bottom).

Axioms I to V imply that the four decompositions, which in general are distinct, into least pairwise coprime ideals, mutually prime ideals, greatest primary components, and irreducible ideals coincide. Conversely, this coincidence and Axioms I--IV imply integral closedness. For rings with zero divisors, the fact that the other axioms hold---with V understood as integral closedness in the ring of quotients---does not necessarily make the decompositions coincide, as the example of the residue class ring modulo certain ideals of a finite order shows (\S~9).

In \S~1 I sketch the theory of quantities integral over a ring, as far as Dedekind's consequence of integral closedness. In \S~2 I show how the chain conditions carry over from the ring to modules of linear forms, with that ring as \NFolio{30}{29}coefficient and multiplier domain\footnote{This formulation of the module theorems is Prüfer's (Neue Begründung der algebraischen Zahlentheorie, \S~2, Math. Ann. \textbf{94} (1924), pp. 198--243) and is more transparent than the usual way of carrying over the basis theorems.}. From this I draw the conclusion (\S~3) that on passing to the integral quantities of an algebraic extension field (of the first kind), Axioms I to IV are preserved in every order, while V holds as well for the order consisting of all integral quantities. This fact---of course familiar for algebraic number fields---lets us fit the function fields mentioned at the outset into the theory. In particular, simply showing that the functional domain derived from polynomials in several indeterminates with integer coefficients satisfies the axioms brings Kronecker's ideal theory fully under the general theory\footnote{The difference, then, first shows up in the discriminant theorems, because the residue class ring of the functional domain modulo a prime number is an imperfect field, so that extensions of the second kind can occur.}.

The ideal theory developed next does not presuppose \S\S~2 and 3, which serve only to fit these cases into the theory. \S\S~4 and 5 give the foundations independent of Axioms I to V; this brings out more sharply than in the original treatment which parts of the theory are independent of finiteness assumptions.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~1.\par}
\vspace{0.35em}
{\bfseries\large Theory of integral quantities.\par}
\end{center}\nopagebreak[4]

Let a commutative ring\footnote{As we know, a ring is defined once an equality relation is given on a set, along with two operations, addition and multiplication, satisfying the usual laws: addition is associative, commutative, and uniquely reversible; multiplication is associative---and commutative if the ring is commutative---and distributive over addition.\par If the definition of equality we start with is not set-theoretic identity, then---so that every subsystem retains the same definition of equality---any such subsystem (subring, module, ideal) must contain, along with any element, all elements equal to it. Likewise, in every extension we must assume that the new definition of equality includes the old one.\par All concepts such as ``finitely many elements'', ``single-valued assignment'', \dots{} are meant in the sense of the definition of equality; for example, to say that there is ``one and only one element'' means that there is only one element up to equality. We can, incidentally, always pass from equality to set-theoretic identity by collecting equal elements into a class and introducing these classes as new elements.\par The remarks on the definition of equality given here are due to R. Hölzer.} $\mT$ be given, \emph{without zero divisors} and with a \emph{multiplicative identity element $e$} (Axioms III and IV); in $\mT$ single out a fixed \emph{subring} $\mR$ \NFolio{30}{30}containing the identity element. Throughout, the terms module, order, and integral refer to this fixed ring $\mR$, which for brevity will be left out of the notation later\footnote{The theory of integral quantities still holds if zero divisors are allowed and the divisor chain condition is assumed in $\mR$ instead; by \S~2, that also lets us prove the lemma. Since this version of the theory of integral quantities will not be used later, it will be mentioned only in footnotes. All the definitions in question still hold when there are zero divisors; most, as is well known and easy to see, need even weaker assumptions. What does not carry over is Dedekind's formulation: ``A number is integral if it has an envelope.'' For when there are zero divisors the quotient of two finitely generated modules need not remain finitely generated; that is why an order, too, is defined here directly and not as a module quotient.}. (Elements of $\mR$ are denoted by Latin letters, and those of $\mT$ in general by Greek letters.)

1. As usual, a system $\mM$ of elements of $\mT$ is called an \emph{$\mR$-module}---or simply a \emph{module}---if along with two elements $\alpha$ and $\beta$ it contains their difference, and along with $\alpha$ also $r\alpha$, where $r$ is an arbitrary element of $\mR$. $\mM$ is said to be divisible by $\mN$, $ \mM\equiv 0(\mN) $, and $\mM$ is called a multiple and $\mN$ a divisor, if every element of $\mM$ is also contained in $\mN$. $\mR$-modules all of whose elements belong to $\mR$ are called \emph{ideals} in $\mR$.

Obviously the intersection---the least common multiple $[\ldots\mM_i\ldots]$---of arbitrarily many modules in $\mT$ is again a module; so is $\mT$. Thus the \emph{module generated} by an arbitrary system $\Sigma$ of elements of $\mT$ exists uniquely as the intersection of all modules containing $\Sigma$. The sum---the greatest common divisor $(\ldots\mM_i\ldots)$---of an arbitrary system of modules is the module generated by their union. The product $\mM\mN$ of two modules is defined as the module generated by the elements $\mu\nu$, where $\mu$ ranges over all elements of $\mM$ and $\nu$ over all elements of $\mN$. The product therefore satisfies the associative and commutative laws, since these hold for the ring elements. The distributive law in $\mT$ further gives the distributive law $ (\ldots\mM_i\ldots)\mA=(\ldots\mM_i\mA\ldots) $ for modules, since by this very law in $\mT$ both sides are the module generated by all the elements $\mu_i\alpha$.

Since $\mR$ is itself a module, the condition that $\mR$ is the multiplier domain can be expressed by $\mR\mM\equiv0(\mM)$. Since $\mR$ contains the identity element by assumption, we also have $\mM\equiv0(\mR\mM)$ and hence $\mM=\mR\mM$.

A module $\mM$ is called \emph{finitely generated} if there is at least one system $\Sigma$ consisting of \emph{finitely} many elements that generates $\mM$; the elements $\mu_1,\ldots,\mu_r$ of $\Sigma$ are called a module basis of $ \mM=(\mu_1,\ldots,\mu_r) $. \NFolio{30}{31}The sum and product of two---and thus of finitely many---finitely generated modules are again finitely generated, since they are generated by the union and by the products of the basis elements, respectively. The latter follows from the expression $r_1\mu_1+\ldots+r_k\mu_k$ for all elements $\mu$ of $\mM$ in terms of the basis\footnote{If $\mR$ has no identity element, the expression in terms of the basis takes the form $r_1\mu_1+\ldots+r_k\mu_k+n_1\mu_1+\ldots+n_k\mu_k$, where the integers $n$ are not ring elements but symbols for repeated addition or subtraction.} and from the commutative law of multiplication in $\mT$, both of which are used here for the first time.

2. An extension ring of $\mR$ lying in $\mT$---and thus containing all elements of $\mR$---is called an \emph{$\mR$-order}, or simply an \emph{order}. The intersection of arbitrarily many orders in $\mT$ is again an order, and $\mT$ is an order too. Thus the order generated by any system $\Sigma$ of elements of $\mT$ exists uniquely. Sums and products of orders can be defined analogously to sums and products of modules; in particular, $\mO^2=\mO$ for every order.

Every order is also an $\mR$-module; an order is called finite if it is a finitely generated module. Since the sum and product are formed by taking the module sum and product, respectively, it follows from 1. that the sum and product of finite orders are again finite orders. The \emph{transitive law} also holds: if $\mA$ is a finite $\mR$-order and $\mB$ a finite $\mA$-order, then $\mB$ is also a finite $\mR$-order. For $\mB$ is also an $\mR$-order, hence an $\mR$-module. But if $\alpha_1,\ldots,\alpha_r$ form a module basis of $\mA$ over $\mR$, and $\beta_1,\ldots,\beta_s$ one of $\mB$ over $\mA$, then the products $\alpha_i\beta_k$ plainly form a module basis of $\mB$ over $\mR$.

3. An element $\alpha$ of $\mT$ is called \emph{integral over} $\mR$, or simply \emph{integral}, if the \emph{order $\mR_\alpha$ generated by $\alpha$ is finite}---in other words, if the divisor chain of modules $ \mA_\mu=(\alpha^0,\alpha,\ldots,\alpha^{\mu-1}) $ breaks off after finitely many steps, $\mA_n=\mA_{n+1}=\ldots=\mA_{n+\nu}=\ldots$. The definition also admits the \emph{second version}, which will be used in 4.: An element $\alpha$ of $\mT$ is called \emph{integral} if there is at least one nonzero principal module $\mC$---that is, $\mC$ is generated by \emph{one} element $\gamma\ne0$---such that the product of the order $\mR_\alpha$ with $\mC$ is a finitely generated module; in other words, such that the chain of modules $\mC\mA_\mu$ breaks off after finitely many steps\footnote{If zero divisors are allowed in $\mR$, we must require the existence of a regular principal module; that is, we must assume that $\gamma$ is not a zero divisor, that it is a regular element, which for rings without zero divisors comes down to $\gamma\ne0$.}.

Finally, the definition is also identical with the \emph{usual version}: An element $\alpha$ of $\mT$ is called integral if it satisfies at least one equation $ \alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0 $, where the $r$ are elements of $\mR$.

The different definitions are indeed identical. For since $\mR_\alpha$ is the module generated by all powers of $\alpha$, a module basis can always be chosen from these powers when \NFolio{30}{32}$\mR_\alpha$ is finite. If such a basis is given, say $e=\alpha^0,\alpha,\ldots,\alpha^{n-1}$, the chain of the $\mA_\mu$ breaks off at $\mA_n$, and conversely $\mA_n=\mA_{n+\nu}\ldots$ gives this basis. But the chain of the $\mA_\mu$ breaking off is also equivalent to the equation $ \alpha^n+r_1\alpha^{n-1}\Sic{201}+\ldots+r_n=0 $ holding. If $\mR_\alpha$ is finite, then $\mC\mR_\alpha$ is finitely generated too, so the chain of the $\mC\mA_\mu$ breaks off. Conversely, from the finite generation of $\mC\mR_\alpha$, and so from the fact that the chain of the $\mC\mA_\mu$ breaks off, it follows that the chain of the $\mA_\mu$ breaks off as well and hence that $\mR_\alpha$ is finite. For since $\mC$ is assumed to be a nonzero principal module, $\mC\mA_n=\mC\mA_{n+\nu}$ always implies $\mA_n=\mA_{n+\nu}$.

That the integral quantities form a ring and that integral dependence is transitive both follow from the following lemma.

\medskip
\noindent\emph{Lemma.} \emph{If $\mS$ is a finite order in $\mT$ and $\alpha$ is an arbitrary element of $\mS$, then the order $\mR_\alpha$ generated by $\alpha$ is finite---in other words, all elements of a finite order are integral.}

The proof follows the usual lines. If $\sigma_1,\ldots,\sigma_n$ is a module basis of $\mS$, then $\alpha\sigma_i$ also belongs to $\mS$, since it is a ring. So we have $ \alpha\sigma_i=r_{i1}\sigma_1+\ldots+r_{in}\sigma_n $ and hence $ \left|r_{ik}-\alpha e_{ik}\right|=0 $, with $e_{ik}=0$ for $i\ne k$; $e_{ii}=e$, which shows that $\alpha$ is integral. To conclude that the determinant vanishes, we use the assumption that $\mT$, and hence $\mS$, has no zero divisors\footnote{If the divisor chain condition is assumed in $\mR$ but zero divisors are allowed, the lemma follows directly from the module theorem in \S~2, by which the chain condition carries over to modules in $\mS$. This proof, too, is due in the number-field case to Dedekind (4th ed., \S~173, III) and is the first application of chain conditions in the literature. In the consequences given in 4., Dedekind still uses instead the more special fact that the number of residue classes modulo an ideal in an algebraic number field is finite.}.

\emph{The system $\mS$ of all integral quantities in $\mT$ forms an order.} $\mS$ contains $\mR$, for the elements of $\mR$ are integral, since $\mR$ is a finitely generated $\mR$-module with the identity element as basis. But $\mS$ is also a ring: the order $\mR_{\alpha,\beta}$ generated by any two integral quantities $\alpha,\beta$ is the product $\mR_\alpha\cdot\mR_\beta$ and so is finite. By the lemma, $\alpha\pm\beta$ and $\alpha\beta$ are thus integral as elements of a finite order.

\medskip
\noindent\emph{Transitive law of integral dependence:} If $\mS$ is an order consisting of integral quantities, then every \emph{element of $\mT$ integral over $\mS$} is also \emph{integral over} $\mR$. By definition $\alpha$ satisfies an equation $ \alpha^m+\sigma_1\alpha^{m-1}+\ldots+\sigma_m=0 $ and is therefore also integral over the order $\overline{\mS}=\mR_{\sigma_1,\ldots,\sigma_m}$ generated by $\sigma_1,\ldots,\sigma_m$, which is finite as the \NFolio{30}{33}product $\mR_{\sigma_1}\cdot\mR_{\sigma_2}\cdot\ldots\cdot\mR_{\sigma_m}$. By the transitive law given in 2., the finite $\overline{\mS}$-order $\overline{\mS}_\alpha$ generated by $\alpha$ is thus also a finite $\mR$-order, and by the lemma $\alpha$ is integral as an element of a finite order.

4. The ring $\mR$ is called \emph{integrally closed in $\mT$} if every element of $\mT$ integral over $\mR$ belongs to $\mR$. Thus by the second version of the definition of integral quantities in 3., an element $\alpha$ of $\mT$ belongs to $\mR$ if and only if there is at least one nonzero principal module $\mC$ such that $\mC\cdot\mR_\alpha$ is a finitely generated module\footnote{If zero divisors are allowed in $\mR$, $\mC$ must again be assumed to be a regular principal module; likewise the element $c$ in Corollary I must be assumed to be regular.}.

Dedekind (3rd ed., \S~172) drew two important consequences from the concept of an integrally closed ring that let us put this concept to work in ideal theory:

\medskip
\noindent\emph{Dedekind's Corollary I.} \emph{Let $\mR$ be integrally closed in $\mT$, and suppose in addition that the divisor chain condition for ideals (Axiom \textup{I}) holds in $\mR$. If $\beta$ is a nonintegral element of $\mT$ and $c\ne0$ is an element of $\mR$, there is an exponent $\sigma\geqq0$ such that in the sequence of elements $ c,\;c\beta,\ldots,c\beta^r,\ldots $ the elements $c,\ldots,c\beta^\sigma$ are integral and all the rest are nonintegral.}

If all the elements $c\beta^r$ were integral, they would belong to $\mR$, since $\mR$ is integrally closed. But then the chain of modules $\mC\mB_1,\mC\mB_2,\ldots,\mC\mB_r,\ldots$---where $\mC$ denotes the module generated by $c$ and $\mB_r$ the module generated by $\beta^0,\ldots,\beta^{r-1}$---would become a chain of ideals $\mc_1,\ldots,\mc_r,\ldots,$ with $\mc_r=(c,c\beta,\ldots,c\beta^{r-1})$, which by hypothesis breaks off after finitely many steps. But then $\mR_\beta$ would be finite and $\beta$ integral, contrary to the assumption, so some of the elements $c\beta^r$ are nonintegral. Moreover, once an element is nonintegral, all the following elements are nonintegral as well; for if $c\beta^\tau$ is integral and thus in $\mR$, then $c\beta^\varrho$, for $\varrho<\tau$, satisfies the equation $ (c\beta^\varrho)^\tau-c^{\,\tau-\varrho}(c\beta^\tau)^\varrho=0 $ and so is integral too. If, then, $c\beta^{\sigma+1}$ is the first nonintegral element, then---since $c$ is integral---$\sigma\geqq0$ and we have the required exponent.

If we specialize the extension ring $\mT$ to the quotient field of $\mR$---that is, to the field formed by adjoining all pairs of elements\footnote{In Steinitz's familiar formulation, J. f. M. \textbf{137}. If zero divisors are allowed in $\mR$, the ring of quotients must take the place of the quotient field; it is formed by adjoining all quotient pairs for which the denominator is a regular element of $\mR$. Here \emph{Dedekind's Corollary II no longer holds}; for $n$ will not in general be a regular element.}---we get the following corollary.

\medskip
\noindent\emph{Dedekind's Corollary II.} \emph{Let $\mR$ be integrally closed in its quotient field $\mK$, and let the divisor chain condition for ideals hold in $\mR$. If $\beta$ is a nonintegral element of $\mK$, then $\beta$ can be represented as a quotient of elements of $\mR$, $ \beta=m/n $, in such a way that $m^2/n$ is also nonintegral.}

Write $\beta=b/c$ \NFolio{30}{34}with $c\ne0$. In the sequence $c,c\beta=b,c\beta^2\ldots$ the first two elements are certainly integral, so $\sigma\geqq1$, where $\sigma$ denotes the exponent in Corollary I. If we put $m=c\beta^\sigma$, $n=c\beta^{\sigma-1}$---these are integral quantities in the sequence since $\sigma\geqq1$---then $m/n=\beta$ and $m^2/n=c\beta^{\sigma+1}$ is nonintegral.

The \emph{transitive law of integral closedness} takes this form: If $\mR$ is any ring in $\mT$ and $\mS$ denotes the system of all quantities in $\mT$ integral over $\mR$, then $\mS$ also consists of all quantities in $\mT$ integral over $\mS$. --- For every quantity integral over $\mS$ is also integral over $\mR$, by the transitive law in 3., and thus belongs to $\mS$. 

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~2.\par}
\vspace{0.35em}
{\bfseries\large Chain conditions in finitely generated module domains.\par}
\end{center}\nopagebreak[4]

The module theorem that carries over the chain conditions is used here only for modules in an extension ring. But since the proof is the same for a general module domain, we will work with one.

A system $\mathsf{M}$ of elements $\alpha,\beta\ldots$ is called a \emph{module domain over a ring $\mR$} if two operations are given in $\mathsf{M}$ that lead uniquely to elements of $\mathsf{M}$: addition of the elements and multiplication of the elements by elements of $\mR$; if $\mathsf{M}$ forms an abelian group under addition, while the associative law holds for multiplication and the distributive law holds in both forms.\footnote{Cf. Idealtheorie, \S~9.}

Clearly, all the module definitions given in \S~1, 1. that do not refer to multiplication still apply to a module domain. In particular, $\mathsf{M}$ is called a \emph{finitely generated module domain} if there are finitely many elements $\xi_1,\ldots,\xi_k$ in $\mathsf{M}$ such that $\mathsf{M}$ is the module generated by $\xi_1,\ldots,\xi_k$, hence the system of all linear forms $r_1\xi_1+\ldots+r_k\xi_k$ if $\mR$ has an identity element, while otherwise additional terms $n_\lambda\xi_\lambda$ occur (cf. note~$^{8)}$).

\medskip
\noindent\emph{Module theorem.} \emph{If $\mathsf{M}$ is a finitely generated module domain over a commutative ring $\mR$ with an identity element, and the divisor or multiple chain condition holds for ideals in $\mR$, then the divisor or multiple chain condition, respectively, holds for modules in $\mathsf{M}$.}

The proof rests on assigning to each module in $\mathsf{M}$ \NFolio{30}{35}a uniquely determined system of finitely many ideals in $\mR$ in such a way that whenever a module is a proper divisor or proper multiple of another, at least one of the corresponding ideals is a proper divisor or proper multiple, respectively.

An element of $\mathsf{M}$ is said to be \emph{of length $i$} if it can be represented in at least one way as a linear form in $\xi_1,\ldots,\xi_i$, but cannot be represented as a linear form in $\xi_1,\ldots,\xi_{i-1}$. Now assign to an arbitrary module $\mA$ in $\mathsf{M}$ a system of $k$ ideals $\mathfrak a_1,\ldots,\mathfrak a_k$ in $\mR$: let $\mA_i$ be the module of all elements of $\mA$ of length $\leqq i$, and let $\mathfrak a_i$ denote the system of all coefficients of $\xi_i$ in $\mA_i$. It follows first that if $\mB$ is a \emph{proper divisor} of $\mA$, and $\mathfrak b_1,\ldots,\mathfrak b_k$ are the ideals assigned to $\mB$, then at least one of the $\mathfrak b$ is a \emph{proper divisor} of the corresponding $\mathfrak a$. For $\mA\equiv0(\mB)$ implies $\mA_\lambda\equiv0(\mB_\lambda)$ and hence $\mathfrak a_\lambda\equiv0(\mathfrak b_\lambda)$ for $\lambda=1,2,\ldots,k$. By hypothesis $\mB$ must contain elements not in $\mA$, and thus some of smallest length $i$. Then $\mathfrak b_i$ is a proper divisor of $\mathfrak a_i$; for $b_i\equiv0(\mathfrak b_i)$, $\not\equiv0(\mathfrak a_i)$, if $ \beta=b_1\xi_1+\ldots+b_i\xi_i $ is such an element of smallest length in $\mB$. For $b_i\equiv0(\mathfrak a_i)$ would imply that there is an element $ \alpha=a_1\xi_1+\ldots+b_i\xi_i\equiv0(\mA) $, and hence an element $\beta-\alpha\equiv0(\mB)$, $\not\equiv0(\mA)$ of smaller length than $\beta$.

Now let $ \mA_1,\mA_2,\ldots,\mA_r,\ldots $ be a divisor or multiple chain, and suppose the divisor or multiple chain condition, respectively, holds in $\mR$. If $\mathfrak a_{r1},\ldots,\mathfrak a_{rk}$ denote the ideals assigned to $\mA_r$, the sequences $ \mathfrak a_{1\lambda},\mathfrak a_{2\lambda},\ldots,\mathfrak a_{r\lambda},\ldots $ form divisor or multiple chains for $\lambda=1,\ldots,k$. Thus by hypothesis there is an index $\mu$ such that the ideal $\mathfrak a_{\mu\lambda}$ equals all the ideals that follow it, for every $\lambda$. What we proved above then shows that the module $\mA_\mu$ equals all the modules that follow it, so the \emph{chain conditions carry over}.

This immediately gives the

\medskip
\noindent\emph{Corollary of the module theorem.} \emph{If the multiple chain condition holds in $\mR$ modulo every nonzero ideal, then the multiple chain condition holds in $\mathsf{M}$ modulo every module $\mC$ whose assigned ideals $\mathfrak c_1,\ldots,\mathfrak c_k$ are all nonzero.} \par For under these assumptions the multiple chains $\mathfrak a_{1\lambda},\ldots,\mathfrak a_{r\lambda},\ldots$ break off after finitely many steps.

\medskip
\noindent\emph{Additional remark.} If $\mR$ is a ring without an identity element, the divisor chain condition and the multiple chain condition modulo nonzero ideals still carry over. In place of $\mA$, consider the system $\overline{\mA}$ of all elements of the form $ a_1\xi_1+\ldots+a_k\xi_k+n_1\xi_{k+1}+\ldots+n_k\xi_{2k} $; this system goes back to $\mA$ \NFolio{30}{36}when $\xi_{k+\lambda}$ is replaced by $\xi_\lambda$. We can assign to this $\overline{\mA}$, in the same way as above, $2k$ ideals $\mathfrak a_1,\ldots,\mathfrak a_k,\mathfrak n_1,\ldots,\mathfrak n_k$, with the $\mathfrak a_\lambda$ denoting ideals in $\mR$ and the $\mathfrak n_\lambda$ ideals of integers. Since the divisor chain condition and the multiple chain condition modulo every nonzero ideal hold for the $\mathfrak n_\lambda$, the proof for the divisor chain condition still holds for $\overline{\mA}$ and thus for $\mA$. For the multiple chain condition, on the other hand, we must require that the $2k$ ideals assigned to $\mC$, or rather to $\overline{\mC}$, are all nonzero.

\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mF}{\mathfrak{F}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\me}{\mathfrak{e}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mm}{\mathfrak{m}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\mq}{\mathfrak{q}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mv}{\mathfrak{v}}
\providecommand{\mpideal}{\mathfrak{p}}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~3.\par}
\vspace{0.35em}
{\bfseries\large Passage to finite extension fields.\par}
\end{center}\nopagebreak[4]

To fit number fields and function fields into the theory, we must show how Axioms I to V stated in the introduction carry over on passing to finite extension fields.

1. \emph{Suppose all of Axioms \textup{I} to \textup{V} hold in $\mR$ except for Axiom \textup{II}---the multiple chain condition. Let $\mK$ be the quotient field of $\mR$, and $\mL$ a finite extension field of the first kind over $\mK$\footnote{In Steinitz's terminology an algebraic extension field is called ``of the first kind'' if every element is a zero of a prime function that splits into linear factors that are all distinct in a suitable extension field.}. Then the same axioms hold in the system $\mS$ of all quantities in $\mL$ integral over $\mR$, and in every order in $\mS$ all these axioms still hold except for integral closedness.}

By \S~1, 3., $\mS$ forms a ring satisfying Axioms III and IV---the existence of an identity element and the absence of zero divisors. As shown at the end of \S~1, 4., $\mS$ is \protect\Example{30}integrally closed in $\mL$; moreover, $\mL$ is the quotient field of $\mS$, since every element of $\mL$, when multiplied by a suitable element of $\mR$, becomes an element of $\mS$. Axiom V therefore holds.

The proof of I follows familiar lines. As an extension of the first kind, $\mL$ is formed by adjoining to $\mK$ a single element $\alpha$, which by what we have just shown may be taken to be integral over $\mR$. Along with $\alpha$, the conjugate quantities $\alpha',\alpha'',\ldots$ in the Galois extension field of $\mL$ over $\mK$ are integral; hence so are the product of their differences and the square $D$ of this product of differences. Since $\alpha,\alpha',\ldots$ are all distinct, $D$ is a nonzero quantity in $\mK$ and thus, by the integral closedness of $\mR$ in $\mK$, a quantity in $\mR$. The usual argument, using the integral closedness of $\mR$, shows that $\mS$ is contained in the finitely generated module domain $\mathsf{M}$ over $\mR$ generated by the elements $\xi_i=\alpha^i/D$; in the expression of an element of $\mS$ in terms of the $\xi_i$, one need only pass to the conjugate elements and solve the system of linear equations for the coefficients of the expression. By the module theorem in \S~2, the divisor chain condition holds for all $\mR$-modules in $\mathsf{M}$, and thus in particular for \NFolio{30}{37}all ideals in $\mS$. The divisor chain condition likewise holds for ideals of an arbitrary order in $\mS$, since these too are $\mR$-modules in $\mathsf{M}$; Axioms III and IV hold for every order as well.

2. \emph{If all of Axioms \textup{I} to \textup{V} hold in $\mR$, the same is true of $\mS$. In every order in $\mS$ all the axioms still hold except for integral closedness.}

In view of 1., we need only show that Axiom II holds. By the corollary to the module theorem in \S~2, it suffices to show the following: if a nonzero ideal of $\mS$ is viewed as an $\mR$-module $\mC$ in $\mathsf{M}$, the ideals $\mc_i$ in $\mR$ assigned to $\mC$ are all nonzero. Now $\mC$ has the same finite linear rank over $\mK$ as $\mathsf{M}$; for along with any element $\gamma$ it also contains $\gamma\alpha^i$. Thus for each $\xi_i$ there is an element $c_i\ne0$ in $\mR$ such that $c_i\xi_i$ belongs to $\mC$. By the uniqueness of the expression in terms of the $\xi_i$---the index is to run only over values less than the degree of the field---$c_i$ belongs to $\mc_i$, which is therefore nonzero. This argument still holds for all orders of the same rank as $\mathsf{M}$. For an order of lower rank, we pass to its quotient field, which, as an intermediate field between $\mK$ and $\mL$, is also of the first kind and whose degree over $\mK$ agrees with the linear rank of the order; the argument thus still holds for this field. Finally, note that an order in $\mS$ other than $\mS$ is never integrally closed: every order also contains $\mR$ and hence, if integrally closed, must contain $\mS$ as well.

To fit number fields and function fields into the theory, then, it is enough to show that Axioms I to V hold for the base domains---rational integers, polynomials in one indeterminate, and the functional domain of polynomials in several indeterminates.

3. \emph{For the ring $\mR$ of rational integers or of polynomials in one indeterminate with coefficients in a field, Axioms \textup{I} to \textup{V} hold.} Here I and II follow either from the fact that modulo any nonzero integer or any such nonzero polynomial in one indeterminate there are only finitely many residue classes or finitely many linearly independent residue classes, respectively, or from the fact that every ideal is principal. For this implies that ideals decompose uniquely as products of powers of prime ideals, so that a nonzero \NFolio{30}{38}ideal has only finitely many divisors. Axioms III and IV obviously hold, the latter as a consequence of the definition of equality. Integral closedness V follows because, since elements of $\mR$ factor uniquely up to units---divisors of one---into indecomposable elements, every element of the quotient field not in $\mR$ can be expressed as a quotient of two coprime elements of $\mR$, so that no power of the numerator is divisible by the denominator. Such an element can therefore satisfy no equation characterizing it as integral over $\mR$.

4. \emph{Now let $\mR$ denote the ring of all polynomials in several indeterminates with coefficients in a field or with rational integer coefficients.} Then Axioms III, IV, V hold as in 3.; for here too the elements factor uniquely up to units into indecomposable elements. That the divisor chain condition I holds is an immediate consequence of Hilbert's theorem on the existence of an ideal basis, while the multiple chain condition II does not hold here.

But by passing to the \emph{functional domain}, which amounts to restricting ourselves to ideals of highest dimension, we can get Axiom II to hold as well; we can then show that I holds as in 3., without appealing to Hilbert's theorem. To do this, adjoin an indeterminate $u$ to $\mR$, and thus consider the \emph{ring $\mR^*$ of all polynomials in $u$ with coefficients from} $\mR$, with equality defined as equality of coefficients. As usual, call a polynomial in $\mR^*$ primitive (over $\mR$) if the greatest common divisor of its coefficients---a divisor in the sense of a polynomial in $\mR$, not an ideal divisor---is a unit in $\mR$. Then every polynomial in $\mR^*$ is the product of an element of $\mR$ and a primitive polynomial in $\mR^*$, and the product of primitive polynomials in $\mR^*$ is again primitive.

\emph{The elements of the quotient field of $\mR^*$ whose denominators are primitive polynomials in $\mR^*$ thus form a ring, the functional domain $\mF$ of $\mR$.} In this functional domain $\mF$, the units are all and only those elements whose numerators and denominators are primitive polynomials in $\mR^*$; thus every element of $\mF$ can be expressed uniquely as the product of an element of $\mR$ and a unit in $\mF$. The decomposition theorem for elements of $\mR$ thus carries over to elements of $\mF$; so for $\mF$, not only Axioms III and IV but also V hold, as in 3.

In $\mF$, moreover, every ideal is a \emph{principal ideal}. For if an ideal contains any element of $\mF$, it also contains the element of $\mR$ that comes from multiplying it by a unit; and if it contains any two elements of $\mR$, it also contains their greatest common divisor. For if the ideal contains $f(x)=t(x)\overline f(x)$ and $g(x)=t(x)\overline g(x)$, it also contains \NFolio{30}{39}$t(x)(\overline f(x)+u\overline g(x))$, hence also $t(x)$, if $\overline f$ and $\overline g$ are coprime and their linear combination is thus a unit. So start with an arbitrary element $f(x)$ of the ideal. If the ideal contains an element $g(x)$ not divisible by it, then the greatest common divisor $t(x)$ also belongs to the ideal and is a proper divisor of $f(x)$; after finitely many repetitions we arrive at a basis element of the ideal, which thus proves to be a principal ideal. The ideals in $\mF$ can therefore be decomposed uniquely into products of powers of prime ideals, in correspondence with the decomposition of the elements of $\mR$; and from this, as in 3., it follows that Axioms I and II hold. The only extension fields of the quotient field of $\mF$ that come into question here are those that can be generated by adjoining an element of $\mS$\footnote{The system of quantities in these extension fields that are integral over $\mF$ can also be found by passing from $\mS$ to a functional domain just as we passed from $\mR$ to $\mF$. Cf., for example, J. König, Algebraische Größen, Leipzig 1903, pp. 468/69.}. Taking 1. and 2. into account, we have thus \emph{shown that Axioms \textup{I} through \textup{V} hold for number fields and function fields}.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~4.\par}
\vspace{0.35em}
{\bfseries\large Isomorphism theorems. Direct sums.\par}
\end{center}\nopagebreak[4]

In what follows we assume only that we have a ring or a module, and no further axiom.

1. If $\mathsf{M}$ and $\overline{\mathsf{M}}$ are module domains over $\mR$ (\S~2), then $\mathsf{M}$ is said to be \emph{homomorphic} (more precisely, \emph{module-homomorphic}) to $\overline{\mathsf{M}}$, $\mathsf{M}\sim\overline{\mathsf{M}}$, if to each element of $\mathsf{M}$ there corresponds one and only one element of $\overline{\mathsf{M}}$, in such a way as to exhaust $\overline{\mathsf{M}}$\footnote{All this is meant in the sense of the definition of equality in force in $\overline{\mathsf{M}}$; cf. note~$^{6)}$.}; and if the correspondence respects differences and multiplication by the same element of $\mR$; that is, if $\beta\sim\overline\beta$ and $\gamma\sim\overline\gamma$ always imply $(\beta-\gamma)\sim(\overline\beta-\overline\gamma)$ and $r\beta\sim r\overline\beta$.

Thus an $\mR$-module $\mB$ in $\mathsf{M}$ corresponds homomorphically to an $\mR$-module $\overline{\mB}$ in $\overline{\mathsf{M}}$; and the \emph{entire set} $\mC^*$ of elements of $\mathsf{M}$ that correspond to elements of an $\mR$-module $\overline{\mC}$ in $\overline{\mathsf{M}}$ forms an $\mR$-module in $\mathsf{M}$ uniquely determined by $\overline{\mC}$, the module $\mC^*$ assigned to $\overline{\mC}$, with $\mC^*\sim\overline{\mC}$. In particular, if $\mA$ is the module assigned to the zero element in $\overline{\mathsf{M}}$, then $\mC^*$ is a divisor of $\mA$ and splits into classes of elements of $\mathsf{M}$ congruent modulo $\mA$, so that these classes correspond one-to-one to the elements of $\overline{\mC}\Sic{202}$. If we pass from $\mB$ in $\mathsf{M}$ to $\overline{\mB}$ in $\overline{\mathsf{M}}$ and from there back to $\mB^*$, then $\mB^*=(\mB,\mA)$; that is, it is the greatest \NFolio{30}{40}common divisor of $\mB$ and $\mA$. Thus $\mB^*=\mB$ if $\mB$ is a divisor of $\mA$.

If the correspondence between the elements of $\mathsf{M}$ and $\overline{\mathsf{M}}$ is one-to-one in both directions, the domains are called \emph{isomorphic} (more precisely, \emph{module-isomorphic}), $\mathsf{M}\simeq\overline{\mathsf{M}}$.

If $\mA$ is an arbitrary $\mR$-module in $\mathsf{M}$, we get a module domain $\overline{\mathsf{M}}$ homomorphic to $\mathsf{M}$---the \emph{residue class module} $\mathsf{M}\mid\mA$---by taking congruence modulo $\mA$ as the new equality relation. To each element of $\mathsf{M}$ there correspond all and only the elements of $\overline{\mathsf{M}}$ that are equal to it. To pass in $\overline{\mathsf{M}}$ from the definition of equality to identity is to gather elements that are equal to one another in $\overline{\mathsf{M}}$ into a single class---a \emph{residue class}---and treat these residue classes as the new elements of $\overline{\mathsf{M}}$\footnote{Cf. note~$^{6)}$.}.

\emph{Passing to a residue class module generates every homomorphism}; for if $\mathsf{M}\sim\overline{\overline{\mathsf{M}}}$, and if $\mA$ is the module associated with the zero element of $\overline{\overline{\mathsf{M}}}$, then, as shown above, $\overline{\overline{\mathsf{M}}}$ is \emph{isomorphic to the residue class module} $\mathsf{M}\mid\mA$.

2. \emph{First isomorphism theorem.} \emph{If $\overline{\mathsf{M}}$ denotes the residue class module $\mathsf{M}\mid\mA$, and $\mC$ is a divisor of $\mA$, then the following isomorphism holds: $\overline{\mathsf{M}}\mid\overline{\mC}\simeq \mathsf{M}\mid\mC$.} For congruence modulo $\mA$ is also congruence modulo $\mC$; elements equal modulo $\mA$ therefore remain equal modulo $\mC$, and so we can form the residue class module $\mathsf{M}\mid\mC$---that is, equality modulo $\mC$---by first identifying the elements that are equal modulo $\mA$, thus passing to $\overline{\mathsf{M}}$, and then grouping together those among them that are equal modulo $\mC$, which in $\overline{\mathsf{M}}$ amounts to identifying elements modulo $\overline{\mC}$, that is, to forming $\overline{\mathsf{M}}\mid\overline{\mC}$.

\emph{Second isomorphism theorem.} \emph{If $\mB$ and $\mA$ are modules in $\mathsf{M}$, then the following isomorphism holds: $(\mB,\mA)\mid\mA\simeq \mB\mid[\mB,\mA]$.} For by 1., $\mB$ is homomorphic to $\overline{\mB}$ when we set $(\mB,\mA)\mid\mA$ equal to $\overline{\mB}$; and since all and only the elements of $[\mB,\mA]$ then correspond to the zero element in $\overline{\mB}$, the isomorphism above follows again by 1.

3. If $\mR$ and $\overline{\mR}$ are (commutative) rings, then $\mR$ is said to be \emph{homomorphic} to $\overline{\mR}$ (more precisely, \emph{ring-homomorphic}), $\mR\sim\overline{\mR}$, if to each element of $\mR$ there corresponds one and only one element of $\overline{\mR}$, in such a way as to exhaust $\overline{\mR}$; and if the correspondence respects differences and products. If the correspondence between the elements is one-to-one in both directions, the rings are called \emph{isomorphic} (more precisely, \emph{ring-isomorphic}), $\mR\simeq\overline{\mR}$.

All the arguments in 1. and 2. still hold if we replace modules by ideals in $\mR$\footnote{For noncommutative rings we must use two-sided ideals.}, and the notions of module homomorphism and module isomorphism by those of ring homomorphism and ring isomorphism. In particular, if $\mc$ \NFolio{30}{41}is a divisor of $\ma$, we get the \emph{residue class ring} $\mc\mid\ma$ by introducing congruence modulo $\ma$ as the new equality relation, bearing in mind that products of residue classes are now defined as well.

$\mc$ is homomorphic to $\mc\mid\ma$; every homomorphism is generated in this way, and the isomorphism theorems hold as in 2.:

\emph{First isomorphism theorem.} If $\overline{\mR}$ denotes the residue class ring $\mR\mid\ma$, and if $\mc$ is a divisor of $\ma$, then $\overline{\mR}\mid\overline{\mc}\simeq\mR\mid\mc$ as rings.

\emph{Second isomorphism theorem.} If $\mb$ and $\ma$ are ideals in $\mR$, then we have the ring isomorphism: $(\mb,\ma)\mid\ma\simeq\mb\mid[\mb,\ma]$\footnote{These isomorphism theorems, familiar from group theory, first appear for modules in a somewhat more special form in Dedekind's work (cf. 3rd ed., p. 484). The version given above for ideals is found in Masazo Sono: On Congruences. I., II., III., IV. Memoirs of the College of Science, Kyoto Imperial University, 2 (1917), 3 (1918, 1919). Cf. 2, p. 215. In each case only the second isomorphism theorem is stated explicitly.}.

4. We now collect the rules for calculating with \emph{coprime ideals}\footnote{In the form, that is, that goes back to Dedekind (4th ed., \S~178, III to VIII). Calculating with the identity element, as is done throughout in more recent accounts, is much more cumbersome.}, from which the theorems on direct sums will follow in 5. In the commutative ring $\mR$, we assume the \emph{existence of an identity element $e$} for multiplication. Thus $\ma=\mo\ma$ for every ideal in $\mR$, where $\mo$ denotes the unit ideal. Two ideals $\ma,\mb$ are called coprime if their greatest common divisor $(\ma,\mb)$ is $\mo$.

4$\alpha$. \emph{If $(\ma,\mb)=\mo$, then $(\ma,\mb\mc)=(\ma,\mc)$.} For $(\ma,\mc)=(\ma,\mb)\cdot(\ma,\mc)=(\ma^2,\ma\mb,\ma\mc,\mb\mc)$ is divisible by $(\ma,\mb\mc)$, and conversely. It follows that:

4$\beta$. \emph{From $\mc\mb\equiv0(\ma)$ and $(\ma,\mb)=\mo$ it follows that $\mc\equiv0(\ma)$.} For $\mc\mb\equiv0(\ma)$ is equivalent to $(\ma,\mb\mc)=\ma$; so since $(\ma,\mb)=\mo$, we also have $(\ma,\mc)=\ma$, or $\mc\equiv0(\ma)$. It follows further:

4$\gamma$. \emph{If each of the ideals $\ma_1,\ldots,\ma_r$ is coprime to each of the ideals $\mb_1,\ldots,\mb_s$, then the product of the $\ma_i$ is coprime to the product of the $\mb_i$.} For from $(\ma,\mb)=\mo$ and $(\ma,\mc)=\mo$ we get $(\ma,\mb\mc)=\mo$, and finitely many repetitions give the assertion.

From 4$\alpha$ and 4$\gamma$ we get:

4$\delta$. \emph{If the ideals $\mb_1,\ldots,\mb_r$ are pairwise coprime, that is, if $(\mb_i,\mb_k)=\mo$ for $i\ne k$, then their least common multiple is their product.} Let $(\ma,\mb)=\mo$, $\mv=[\ma,\mb]$; then $\mv=\mo\mv=(\ma\mv,\mb\mv)\equiv0(\ma\mb)\Sic{203}$; \NFolio{30}{42}since $\ma\mb\equiv0(\mv)$, we get $\mv=\ma\mb$, and finitely many repetitions, using 4$\gamma$, give the assertion.

4$\varepsilon$. \emph{If the ideals $\mb_1,\ldots,\mb_r$ are pairwise coprime and we set $\ma_i=[\mb_1, \ldots,\mb_{i-1},\mb_{i+1},\ldots,\mb_r]=\mb_1\ldots\mb_{i-1}\mb_{i+1}\ldots\mb_r$, then $(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\mb_i$ and hence $(\ma_1, \ldots,\ma_r)=\mo$.} For by the distributive law, $(\ma_1,\ma_2)=\mb_3\ldots\mb_r(\mb_2,\mb_1)=\mb_3\ldots\mb_r$; and so $(\ma_1,\ma_2,\ma_3)=\mb_4\ldots\mb_r(\mb_3,\mb_1\mb_2)=\mb_4\ldots\mb_r$, from which the assertion follows by repeating the argument finitely many times, with a suitable numbering.

$\ma_i$ is called the complement of $\mb_i$ in the representation $\mm=[\mb_1,\ldots,\mb_r]$.

5. In the commutative ring $\mR$, we again assume there is an identity element for multiplication. The ring $\mR$ is called the \emph{direct sum} of the ideals $\ma_1,\ldots,\ma_r$---written $\mR=\ma_1+\ma_2+\ldots+\ma_r$---if each element $c$ of $\mR$ can be expressed in one and only one way in the form $c=a_1+a_2+\ldots+a_r$, with each $a_i$ an element of $\ma_i$.

\emph{If the zero ideal is the least common multiple of the pairwise coprime ideals $\mb_1,\ldots,\mb_r$, and $\ma_i$ is the complement of $\mb_i$, then $\mR$ is the direct sum of the ideals $\ma_1,\ldots,\ma_r$.} For since $\mo=(\ma_1,\ldots,\ma_r)$, each element of $\mR$ has at least one expression as a sum of elements from the $\ma_i$; since $[\ma_i,\mb_i]=(0)$, this expression is unique, for $0=a_1+a_2+\ldots+a_r=a_i+b_i$ implies $a_i=0$. By the second isomorphism theorem, the $\ma_i$ are \emph{isomorphic to the residue class ring $\mR\mid\mb_i$}. The ``orthogonality relations'' $\ma_i\ma_k=(0)$ for $i\ne k$ and $\ma_i^2=\ma_i$ hold, the latter because $\ma_i=\mo\ma_i$.

\emph{Conversely, if $\mR$ can be represented as a direct sum---$\mR=\ma_1+\ma_2+\ldots+\ma_r$---and we set $\mb_i=(\ma_1,\ldots,\ma_{i-1},\ma_{i+1},\ldots,\ma_r)=\ma_1+\ldots+\ma_{i-1}+\ma_{i+1}+\ldots+\ma_r$, then the $\mb_i$ are pairwise coprime and their least common multiple is the zero ideal.} For $\mo=(\ma_i,\mb_i)$ implies $\mo=(\mb_k,\mb_i)$ for $k\ne i$, since $\mb_k$ is a divisor of $\ma_i$. Now let $c$ be divisible by all the $\mb_i$. Then $ c=a_2^{(1)}+\ldots+a_r^{(1)}=a_1^{(2)}+a_3^{(2)}+\ldots+a_r^{(2)}=\ldots=a_1^{(r)}+\ldots+a_{r-1}^{(r)} $, with $a_i^{(\lambda)}\equiv0(\ma_i)$ in each case. By uniqueness of the expression, since in each case one component is zero, we have $0=a_1^{(\lambda)},\ldots,0=a_r^{(\lambda)}$ for every $\lambda$ and hence $c=0$.\footnote{The theorems in 5. are special cases of a general theorem on the relation between direct sum and direct intersection. Cf. H. Prüfer, Theorie der Abelschen Gruppen I, Math. Zeitschr. \textbf{20} (1924), pp. 165--187, \S~6. The arguments given there still hold when the notion of group is taken so generally that modules and ideals fall under it as special cases.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~5.\par}
\vspace{0.35em}
{\bfseries\large Prime ideals and primary ideals.\par}
\end{center}\nopagebreak[4]

Let $\mR$ again be a commutative ring, for \NFolio{30}{43}which we assume no further axiom---not even the existence of an identity element. We will collect the basic facts about prime and primary ideals\footnote{In Idealtheorie, \S~4, Axiom I, the divisor chain condition, is assumed, so it does not stand out clearly which properties of prime and primary ideals are independent of this axiom.}.

1. An ideal $\mpideal$ of $\mR$ is called a \emph{weak prime ideal} if the residue class ring $\mR\mid\mpideal$ is a ring without zero divisors; that is, if $a\not\equiv0(\mpideal)$ and $b\not\equiv0(\mpideal)$ always imply $ab\not\equiv0(\mpideal)$. An ideal $\mpideal^*$ of $\mR$ is called a \emph{strong prime ideal} if the residue class ring $\mR\mid\mpideal^*$ is a ring without zero divisor \emph{ideals}; that is, if $\ma\not\equiv0(\mpideal^*)$ and $\mb\not\equiv0(\mpideal^*)$ always imply $\ma\mb\not\equiv0(\mpideal^*)$. \emph{Every strong prime ideal is also a weak prime ideal}, as we see by taking $\ma,\mb$ to be principal ideals. Conversely, \emph{every weak prime ideal is also a strong prime ideal}; so we can speak simply of \emph{prime ideals}. For let $\mpideal$ be a weak prime ideal; let $\ma\not\equiv0(\mpideal)$ and $\mb\not\equiv0(\mpideal)$; and let $a$ and $b$ be elements of $\ma$ and $\mb$ such that $a\not\equiv0(\mpideal)$ and $b\not\equiv0(\mpideal)$. Then $ab\not\equiv0(\mpideal)$ and thus $\ma\mb\not\equiv0(\mpideal)$; so $\mpideal$ is also a strong prime ideal.

2. An ideal $\mq$ in $\mR$ is called a \emph{weak primary ideal} if in the residue class ring $\mR\mid\mq$ a power of each zero divisor vanishes; that is, if $a\not\equiv0(\mq)$ and $b^\varkappa\not\equiv0(\mq)$ for every $\varkappa$ always imply $ab\not\equiv0(\mq)$. The system $\mpideal$ of all elements of $\mR$ that become zero divisors in $\mR\mid\mq$ forms an ideal, indeed a prime ideal, which is a divisor of $\mq$, the \emph{associated prime ideal}. For along with $a$, $ra$ becomes a zero divisor, and along with $a$ and $b$, so does $a-b$; the latter because divisibility of $a^\varkappa$ and $b^\lambda$ by $\mq$ always implies that of $(a-b)^{\varkappa+\lambda}$. Further, if $a$ is not a zero divisor, then by definition no power of $a$ is a zero divisor either; so from $a\not\equiv0(\mpideal)$ and $b\not\equiv0(\mpideal)$ we get $a^\varkappa b^\varkappa=(ab)^\varkappa\not\equiv0(\mq)$ and hence $ab\not\equiv0(\mpideal)$.

An ideal $\mq^*$ of $\mR$ is called a \emph{strong primary ideal} if in the residue class ring $\mR\mid\mq^*$ a power of every zero divisor \emph{ideal} vanishes; that is, if $\ma\not\equiv0(\mq^*)$ and $\mb^\varkappa\not\equiv0(\mq^*)$ for every $\varkappa$ always imply $\ma\mb\not\equiv0(\mq^*)$. As with weak primary ideals, we can show that the greatest common divisor of all ideals in $\mR$ that become zero divisor ideals in $\mR\mid\mq^*$ is a prime ideal and a divisor of $\mq^*$, the \emph{associated prime ideal}. Conversely, all primary ideals with the same associated prime ideal $\mpideal$ are said to ``belong to $\mpideal$''.

\emph{Every strong primary ideal is also a weak primary ideal}, \NFolio{30}{44}as we see by taking $\ma,\mb$ to be principal ideals. \emph{But the converse does not hold in general}\footnote{The following example, communicated to me by R. Hölzer, shows this. Let $\mR$ be the polynomial domain in countably many indeterminates $x_i$ with coefficients in a field; let $\mq=(x_1^2,x_2^3,\ldots,x_\nu^{\nu+1},\ldots,x_i x_k\,[i\ne k]\ldots)$. The zero divisors in the residue class ring are all and only the polynomials divisible by $\mpideal=(x_1,x_2,\ldots,x_\nu,\ldots)$, and some power of each of these zero divisors is divisible by $\mq$; so $\mq$ is a \emph{weak primary ideal} with $\mpideal$ as its associated prime ideal. But $\mq$ is \emph{not a strong primary ideal}; for if we set $\ma=(x_1,x_3,x_5,\ldots,x_{2\nu+1},\ldots)$ and $\mb=(x_2,x_4,\ldots,x_{2\nu},\ldots)$, then $\ma\mb\equiv0(\mq)$, but no power of $\ma$ or $\mb$ is divisible by $\mq$.}. \emph{If, however, the divisor chain condition, Axiom \textup{I}, is assumed in $\mR$, every weak primary ideal is also a strong primary ideal;} we can thus speak simply of \emph{primary ideals}. So let $\mq$ be a weak primary ideal; let $\ma\not\equiv0(\mq)$ and $\mb^\varkappa\not\equiv0(\mq)$ for every $\varkappa$. Then \emph{there are elements} $a$ of $\ma$ and $b$ of $\mb$ such that $a\not\equiv0(\mq)$ and $b^\varkappa\not\equiv0(\mq)$ for every $\varkappa$; hence $ab\not\equiv0(\mq)$ and thus $\ma\mb\not\equiv0(\mq)$. For if for each $b$ in $\mb$ there is an exponent $\lambda$ such that $b^\lambda\equiv0(\mq)$, then $\mb^{\lambda_1+\ldots+\lambda_r}\equiv0(\mq)$, where $\lambda_1,\ldots,\lambda_r$ are the exponents for the finitely many basis elements\footnote{To infer from Axiom I that there is a finite ideal basis, we must start from a fixed well-ordering of $\mR$ (cf. \S~6).}. This last argument shows something else: there is a (least) exponent $\varrho$ such that $\mpideal^\varrho\equiv0(\mq)$, where $\mpideal$ denotes the associated prime ideal; $\varrho$ is called the \emph{exponent of $\mq$}.

3. In what follows we again do \emph{not assume} the divisor chain condition. The least common multiple $[\ma_1,\ldots,\ma_r]$ of finitely many ideals is called a \emph{shortest representation} if no $\ma_i$ divides the least common multiple of the others, that is, if no $\ma_i$ can be omitted.

\emph{The least common multiple of finitely many weak or strong primary ideals belonging to the same prime ideal $\mpideal$ is again a weak primary ideal with $\mpideal$ as its associated prime ideal. A shortest representation by finitely many weak or strong primary ideals belonging to distinct prime ideals does not give a weak or strong primary ideal, respectively.} Let $\mathfrak{k}=[\mq_1,\ldots,\mq_r]$ and let $\mpideal$ be the associated prime ideal of the weak primary ideals $\mq_i$; then $\mpideal$ also consists of all elements some power of which is divisible by $\mathfrak{k}$. Thus from $a\not\equiv0(\mathfrak{k})$ and $b^\varkappa\not\equiv0(\mathfrak{k})$ for every $\varkappa$, it follows that $b\not\equiv0(\mpideal)$ and that $a\not\equiv0(\mq_i)$ for at least one index $i$; so $ab\not\equiv0(\mq_i)$ and hence $ab\not\equiv0(\mathfrak{k})$. If we replace elements by ideals throughout, we can no longer conclude that $\mb\not\equiv0(\mpideal)$.

Suppose now that $\mm=[\mq_1, \ldots,\mq_r]$ with $\mpideal_i\ne\mpideal_k$ for $i\ne k$ is a shortest representation by weak primary ideals, and let $r\geqq2$. Then there is at least one associated prime ideal, say $\mpideal_1$, that divides none of the others; for every strict multiple chain of the $\mpideal$ must break off after at most $r$ steps. Thus there are elements $a_i$ of $\mpideal_i$ such that $a_i^{\varrho_i}\equiv0(\mq_i)$ \NFolio{30}{45}and $a_2\not\equiv0(\mpideal_1);\ \ldots\ a_r\not\equiv0(\mpideal_1)$. If, further, $q_1\not\equiv0(\mm)$ is an element of $\mq_1$, then $q_1 a_2^{\varrho_2}\ldots a_r^{\varrho_r}\equiv0(\mm)$, but no power of $(a_2^{\varrho_2}\ldots a_r^{\varrho_r})$ is divisible by $\mm$, since otherwise it would be divisible by $\mpideal_1$; thus $\mm$ is not a weak primary ideal. If we replace elements by ideals throughout, that is, replace $q_1$ by $\mq_1$ and $a_i$ by $\ma_i[\not\equiv0(\mpideal_1)\Sic{205}$, but $\ma_i^{\varrho_i}\Sic{206}\equiv0(\mq_i)]$, we get the proof for strong primary ideals\footnote{I owe this modification of my original proof, which lets us dispense with the divisor chain condition, to B. L. van der Waerden.}.

4. \emph{Module and ideal quotient.} Let $\mT$ be an extension ring of $\mR$, and let $\mA,\mB,\mC,\ldots,$ be $\mR$-modules in $\mT$. The \emph{quotient} $\mC=\mA:\mB$ is defined as a module satisfying two conditions: $\mC\mB\equiv0(\mA)$, and $\mD\mB\equiv0(\mA)$ implies $\mD\equiv0(\mC)$---thus $\mC$ is the ``least'' module for which $\mC\mB\equiv0(\mA)$ holds. This determines the quotient uniquely as the greatest common divisor of all modules $\mD$ for which $\mD\mB\equiv0(\mA)$ holds; such $\mD$ exist, since the zero module is certainly one.

It follows from the definition that if $\mB$ is a multiple of $\overline{\mB}$, then $\mA:\overline{\mB}$ is a multiple of $\mA:\mB$. If $\mA$ is a multiple of $\overline{\mA}$, then $\mA:\mB$ is a multiple of $\overline{\mA}:\mB$. We have $ \mA:\mB\mC=(\mA:\mB):\mC=(\mA:\mC):\mB $. If the extension ring $\mT$ is $\mR$ itself, the module quotient becomes the \emph{ideal quotient} $\ma:\mb$, so the rules above apply to it as well. Since $\ma\mb\equiv0(\ma)$, we also get $\ma\equiv0(\ma:\mb)$ in this case.

5. \emph{If $\ma:\mb=\ma$, then $\mb$ is said to be prime to $\ma$.} Thus an ideal $\mb$ is prime to $\ma$ if and only if $\md\mb\equiv0(\ma)$ always implies $\md\equiv0(\ma)$. From the rules in 4. it follows: \emph{If $\mb$ and $\mc$ are prime to $\ma$, then their product and their least common multiple are also prime to $\ma$.} If $\mb$ is prime to $\ma$ and $\ma$ is prime to $\mb$, then $\ma$ and $\mb$ are called mutually prime. From \S~4, 4$\beta$, it follows that if $\ma$ and $\mb$ are coprime, they are also mutually prime.

\setcounter{footnote}{25}
\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~6.\par}
\vspace{0.35em}
{\bfseries\large Ideal theory under the assumption of the divisor chain condition.\par}
\end{center}\nopagebreak[4]

Let $\mR$ be a (commutative) ring in which \emph{Axiom I, the divisor chain condition, holds}; from now on we also fix a \emph{well-ordering of all the elements} of $\mR$. This also gives us a \emph{well-ordering of all the ideals} of $\mR$. For the two assumptions show at once that every ideal of $\mR$ has an ideal basis consisting of finitely many elements. Thus if we pass from the well-ordering of the elements of $\mR$ to a quasi-lexicographic ordering \NFolio{30}{46}of all finite subsets of $\mR$\footnote{Here is what this means: label the elements $a_1,\ldots,a_n$ of a finite subset $\mathfrak A_n$ so that the order of the indices agrees with the given well-ordering in $\mR$. Every subset $\mathfrak A_n$ is to precede any subset with $m>n$ elements. If $\mathfrak A_n$ and $\mathfrak B_n$ are subsets with the same number of elements, let $\mathfrak A_n$ precede $\mathfrak B_n$ if the first element $a_i$ that differs from the corresponding $b_i$ precedes $b_i$ in the well-ordering of $\mR$. Thus every system of finite subsets has a first element $\mathfrak A_n$.\par Given a well-ordering of $\mR$, we therefore need no further axiom of choice; in particular, if $\mR$ is countable---as in the case of an algebraic number field, for example---no axiom of choice is used at all.\par The role of the axiom of choice in ideal theory is mentioned, without further discussion, in Idealtheorie, note~$^{9)}$.}, and assign to each ideal, as its distinguished basis, the first of its possible bases in the well-ordering of the finite subsets, then the ideals are well-ordered along with the finite subsets.

\emph{Theorem I.} \emph{Every ideal of $\mR$ can---assuming the divisor chain condition---be represented as the least common multiple of finitely many irreducible ideals, that is, ideals that cannot be represented as the least common multiple of two proper divisors.}

To prove this, we must show that if Theorem I fails for an ideal $\mm$, then $\mm$ has a proper divisor for which Theorem I also fails; from this we can construct a divisor chain that does not break off after finitely many steps, contrary to the assumed divisor chain condition. Indeed, $\mm$ must be reducible, since otherwise $\mm=[\mm]$ would give the required representation. If $\mm=[\ma,\mb]$, Theorem I cannot hold for both $\ma$ and $\mb$, since otherwise a corresponding representation of $\mm$ would follow. So there are proper divisors of $\mm$ for which Theorem I fails; let $\ma_1$ be the first in the well-ordering of the ideals. Starting from $\ma_1$ we construct a proper divisor $\ma_2$ in the same way, and in general, starting from $\ma_i$, a proper divisor $\ma_{i+1}$; this gives us a well-defined divisor chain that does not break off after finitely many steps, contrary to the assumption\footnote{Theorem I obviously applies just as well to module domains if we assume the divisor chain condition for the system of all modules. For Theorem I is purely set-theoretic---it is also the only theorem whose proof uses the well-ordering of the ideals. What is at issue, independently of any operations, are the following set-theoretic notions:\par Given a set \(\mathfrak M\), single out a subset \(\Sigma\) of its power set---that is, a system of subsets. Assume \(\Sigma\) is well-ordered; call its elements \(\Sigma\)-sets. Assume that the \emph{chain condition} holds in \(\Sigma\): Every chain of \(\Sigma\)-sets, \(\mathfrak A_1,\mathfrak A_2,\ldots,\mathfrak A_\nu\ldots\), in which \(\mathfrak A_\nu\) is a proper superset of \(\mathfrak A_{\nu-1}\), breaks off after finitely many steps. Call a \(\Sigma\)-set \(\mathfrak A\) \emph{reducible} if it is the intersection of two \(\Sigma\)-sets that are both proper supersets of \(\mathfrak A\), and irreducible otherwise. Then the arguments above give: \emph{Every \(\Sigma\)-set can be represented as the intersection of finitely many irreducible \(\Sigma\)-sets.}}.

Because \NFolio{30}{47}we have assumed the divisor chain condition, we can, by \S~5, 2., speak simply of primary ideals. The connection between being primary and being irreducible is given by

\emph{Theorem II.} \emph{If the divisor chain condition is assumed, every irreducible ideal is primary; in other words, every nonprimary ideal is reducible.}

Since the divisor chain condition is preserved by homomorphism when we pass to the residue class ring $\mR\mid\mm$, since the representation of $\mm$ as a least common multiple corresponds to the representation of the zero ideal, and since by the first isomorphism theorem (\S~4, 3.) the primary divisors of $\mm$ correspond to primary ideals in $\mR\mid\mm$ and conversely, we can restrict ourselves to decomposing the zero ideal in the residue class ring. As this ring is of the same generality, we can assume from the outset that the ideal to be decomposed is the zero ideal of $\mR$.

Suppose, then, that the zero ideal of $\mR$ is not primary, so that there is at least one pair of ideals $\ma,\mb$---and we may even assume $\mb$ to be a principal ideal---such that $\ma\Sic{209}\ne(0)$, $\mb^\varkappa\ne(0)$ for every $\varkappa$, but $\ma\mb=(0)$. Form the divisor chain of ideal quotients, which by assumption breaks off after finitely many steps: $\ma,\ \ma:\mb,\ldots,\ma:\mb^\nu,\ldots;$ let, say, $\mt=\ma:\mb^{m-1}=\ma:\mb^m\ldots$ be equal to all the subsequent ideals in the chain; then $\mt=\mt:\mb$, or $\mb$ is prime to $\mt$. Further, as a divisor of $\ma$, $\mt$ is not the zero ideal, nor is $\mb^\varkappa$ for any exponent $\varkappa$. So to prove Theorem II it is enough to establish the representation $ (0)=[\mt,\mb^{m+1}] $.\par By definition we have
\[
        \mb^{m-1}\mt\equiv0\pmod{\ma},\qquad\text{hence}\qquad \mb^m\mt=(0);
\]
so all we need to show is that
\[
        \mc=[\mt,\mb^{m+1}]\equiv0\pmod{\mb^m\mt}.
\]
This follows from the assumptions that $\mb$ is a principal ideal and is prime to $\mt$. Every element $c$ of $\mc$, being divisible by $\mb^{m+1}$, can be expressed in the following form, with $n$ denoting an integer:
\[
        c=k b^{m+1}+n b^{m+1}=r b^m,
\]
where $r$ is again an element of $\mR$. From $c\equiv0(\mt)$ it follows that $r b^m\equiv0(\mt)$ and hence that $r\equiv0(\mt)$, since $\mt:\mb=\mt$. So $c\equiv0(\mt\mb^m)$, and Theorem II is proved.

\emph{Theorem III.} \emph{If the divisor chain condition is assumed, every ideal has a shortest representation as the least common multiple of finitely many primary components belonging to distinct prime ideals, hence of greatest primary components\footnote{Here the associated prime ideals and the isolated components are uniquely determined. Cf. Idealtheorie, or W. Krull, Ein neuer Beweis für die Hauptsätze der allgemeinen Idealtheorie. Math. Ann. \textbf{90} (1923), pp. 55--64. In \S~7 a direct proof of uniqueness will be given for the simple special case that arises there. The primary ideals shown there to be unique are isolated components.}.}

To arrive \NFolio{30}{48}at such a representation, we need only take the representation by irreducible ideals that exists by Theorem I---those ideals are primary by Theorem II---and replace it with a shortest one, as we can always do. If we combine the primary ideals belonging to the same prime ideals, the desired representation follows by \S~5, 3. We can call the primary components greatest because the least common multiple of any two or more of them is no longer primary.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~7.\par}
\vspace{0.35em}
{\bfseries\large Ideal theory under the assumption of the double chain condition.\par}
\end{center}\nopagebreak[4]

The simplifications over the theory developed so far rest on the lemmas to be given in 1. and 2.

1. \emph{If the multiple chain condition holds in a commutative ring without zero divisors, the ring is also a field.} We must show that for $a\ne0$ the equation $ax=b$ always has a solution in the ring; it cannot have more than one solution, since the ring is assumed to have no zero divisors.

Let $\ma$ be the principal ideal generated by $a$; by assumption, the sequence of powers breaks off after finitely many steps; suppose, say, that $\ma^m$ equals all the subsequent powers. If $\mb$ denotes the principal ideal generated by $b$, then
\[
\ma^m\mb=\ma^{m+1}\mb
\quad\text{with}\quad \ma^{m+1}\mb=(a^{m+1}b).
\]
In particular, this gives an expression for the element $a^m b$, with $n$ denoting an integer:
\[
        a^m b=k a^{m+1}b+n a^{m+1}b=a^{m+1}c,
\]
where $c$ is again an element of $\mR$. Since, by assumption, there are no zero divisors, it follows that $b=ac$, which proves that the ring is a field.

2. From 1. we get at once the\par \emph{Lemma:} \emph{If the multiple chain condition holds in a commutative ring, then a prime ideal has no proper divisor other than $\mo$.}

The \emph{addendum} also follows. \emph{If only Axiom \textup{II} holds---the multiple chain condition modulo every nonzero ideal---then no nonzero prime ideal has a proper divisor other than $\mo$.}

For \NFolio{30}{49}the residue class ring modulo a prime ideal $\mpideal$ is by definition a ring without zero divisors; and since the multiple chain condition also holds here by homomorphism, it is a field by 1. Because the divisors of $\mpideal$ correspond one-to-one to the ideals in the residue class ring, $\mpideal$ has no proper divisor other than $\mo$\footnote{Neither $\mR$ nor, therefore, $\mo$---the unit ideal consisting of all elements of $\mR$---need have an identity element, even though by 1. there is an identity class in the residue class ring. The simplest example of this kind---and it is an example of the weaker case in the addendum---is the system of all even integers.}.

\emph{Theorem IV.} \emph{If the double chain condition holds in a commutative ring, then in any shortest representation of an ideal the primary components that do not belong to the unit ideal $\mo$ are uniquely determined.}

\emph{Addendum.} \emph{If Axioms \textup{I} and \textup{II} are assumed, Theorem \textup{IV} holds for every nonzero ideal.}

Let $ \mm=[\mq,\mq_1,\ldots,\mq_r]=[\mbar\mq,\mbar\mq_1,\ldots,\mbar\mq_{\mbar r}] $ be shortest representations of $\mm$ by greatest primary components, and let $\mo,\mpideal_1,\ldots,\mpideal_r$ and $\mo,\mbar\mpideal_1,\ldots,\mbar\mpideal_{\mbar r}\Sic{211}$, respectively, be the associated prime ideals. Here $\mq$ or $\mbar\mq$ is to be omitted if no primary ideal belonging to $\mo$ occurs. Since $ \mo^\varrho\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r}\equiv0(\mm) $, each $\mbar\mpideal_i$ must divide one of the $\mpideal_i$ and hence, by the lemma, coincide with it. Since each $\mpideal_k$ must likewise coincide with one of the $\mbar\mpideal_k$, the prime ideals distinct from $\mo$ thus agree, $\mpideal_\lambda=\mbar\mpideal_\lambda$. We also have $\mq\mq_1\ldots\mq_r\equiv0(\mbar\mq_\lambda)$, from which $\mq_\lambda\equiv0(\mbar\mq_\lambda)$ follows, since the remaining components are not divisible by $\mpideal_\lambda$ and are therefore prime to $\mbar\mq_\lambda$. Since it likewise follows that $\mbar\mq_\lambda\equiv0(\mq_\lambda)$, this proves uniqueness for the primary components that do not belong to $\mo$. Finally, if $\mq$ does occur, then $\mbar\mq$ must occur as well, since the representation is shortest. This also proves the uniqueness of the associated prime ideals. The proof of uniqueness further shows that any representation with no primary component belonging to $\mo$ is at the same time a shortest one.

3. If we add the existence of an identity element to the assumption of the double chain condition, Theorem IV sharpens to

\emph{Theorem V.} \emph{If the double chain condition holds in a commutative ring with an identity element, then every ideal can be represented uniquely as a product of finitely many pairwise coprime primary ideals.}

\emph{Addendum.} \emph{If Axioms \textup{I}, \textup{II}, \textup{III} are assumed, Theorem \textup{V} holds for every nonzero ideal.}

Since there is an identity element, $\mo^2=\mo$, so every primary ideal belonging to $\mo$ is equal to $\mo$ and thus cannot occur in a shortest representation \NFolio{30}{50}of an ideal distinct from $\mo$; by Theorem IV, then, the primary components are uniquely determined. At the same time, any representation becomes a shortest one when $\mo$ is dropped. Further, by the lemma in 2., two distinct prime ideals are always coprime; so by the rules in \S~4, 4., the same holds for the primary components, and the least common multiple becomes the product.

The assumptions also give the following

\emph{Lemma.} \emph{In a commutative ring with an identity element and the double chain condition, the prime ideals prime to an ideal $\mm$ are, apart from the unit ideal, exactly those that do not divide $\mm$. The notions of being prime to and of being coprime coincide.}

\emph{Addendum.} \emph{If Axioms \textup{I}, \textup{II}, \textup{III} are assumed, $\mm$ must be taken to be nonzero.}

If $\mpideal$ does not divide $\mm$, it is distinct from all the prime ideals belonging to $\mm$, and so by the lemma in 2. it is divisible by none of these prime ideals---all distinct from $\mo$; thus $\mpideal$ is prime to each primary component and hence to $\mm$. At the same time $\mpideal$ is coprime to each primary component and hence to $\mm$.

If $\mpideal\ne\mo$ divides $\mm$, then it must coincide with one of the associated prime ideals. If it belongs, say, to the component $\mq=\mq_1$, then $\mq:\mpideal$ is a proper divisor of $\mq$---since $\mpideal^{\varrho-1}\equiv0(\mq:\mpideal)$; $\not\equiv0(\mq)$. At the same time $\mq:\mpideal$, being a divisor of $\mpideal^{\varrho-1}$, can be divisible by only one prime ideal $\ne\mo$ and is therefore primary. By uniqueness of decomposition, the product $(\mq:\mpideal)\cdot\mq_2\ldots\mq_r$, which is divisible by $\mm:\mpideal$, is therefore also a proper divisor of $\mm$; so $\mpideal$ is not prime to $\mm$.

Thus an ideal $\mt\ne\mo$ is prime to $\mm$ if and only if none of the prime ideals belonging to $\mt$ divides $\mm$; but in this case $\mt$ is also coprime to $\mm$. Conversely, two coprime ideals are always mutually prime (\S~5, 5.), so the two notions coincide under the assumptions above.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~8.\par}
\vspace{0.35em}
{\bfseries\large Ideal theory under integral closedness in the quotient field.\par}
\end{center}\nopagebreak[4]

We will now sharpen the ideal theory developed so far to its usual form by adding the last two axioms.

1. \emph{Lemma.} \emph{If $\mR$ is a commutative ring without zero divisors, with an identity element, and the divisor chain condition is assumed in $\mR$ (Axioms \textup{\NFolio{30}{51}I, III, IV}), then $\ma=\ma\mb$ and $\ma\ne(0)$ always imply $\mb=\mo$. Thus $ \mc^\varrho\ne\mc^{\varrho+1} $ for all ideals other than the zero and unit ideals}\footnote{Under the same assumptions, on the other hand, we \emph{cannot} infer from $\ma\mb=\ma\mc$ that $\mb=\mc$, as the following example shows. Let $\mR$ be the polynomial domain in $x,y$ with coefficients in a field: $\ma=(x,y)$; $\mb=(x^2,xy,y^2)$; $\mc=(x^2,y^2)$. Indeed, $\ma\mb=\ma\mc=\ma^3$; but $\mb\ne\mc$.}. \par The proof goes as in the lemma in \S~1, 3., since we can view $\ma\mb$ as a finitely generated module over $\mb$. If $\alpha_1,\ldots,\alpha_n$ is an ideal basis of $\ma$, which exists by I, then from $\ma=\ma\mb$ we get the system of equations $ \alpha_i=b_{i1}\alpha_1+\ldots+b_{in}\alpha_n$ with $b_{ik}\equiv0(\mb)$ for $i=1,\ldots,n$.

Since $\mR$ is assumed to have no zero divisors, it follows that $|b_{ik}-e_{ik}|=0$, with $e_{ik}=0$ for $i\ne k$ and $e_{ii}=e$. But from the equation $ e^n+b_1e^{n-1}+\ldots+b_n=0 $ with $b_i\equiv0(\mb)$ it follows that $e\equiv0(\mb)$ and hence $\mb=\mo$.

2. All that remains is to show that if we add \emph{integral closedness in the quotient field} (Axiom V) to Axioms I through IV, every nonzero \emph{primary ideal is a power of its associated prime ideal}. The \emph{uniqueness} of the resulting representation $ \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r} $ for all nonzero ideals has already been proved by Theorem V and the lemma in 1.; at the same time it has been shown that these prime ideals have no proper divisor other than the unit ideal. For exponent two, the proof will use Dedekind's Corollary II (\S~1, 4.); the general proof is by complete induction.

\emph{Lemma.} \emph{If Axioms \textup{I} through \textup{V} are assumed, there are no primary ideals of exponent two other than $\mq=\mpideal^2$.}

To prove this, we must show that from $ \mpideal^2\equiv0(\mq); \ \mq\equiv0(\mpideal); \ \text{but }\mq\not\equiv0(\mpideal^2) $ it necessarily follows that $\mq$ equals $\mpideal$. So suppose
\[
        c\equiv0(\mq);
        \qquad\text{hence } c\equiv0(\mpideal);
        \qquad\text{but } c\not\equiv0(\mpideal^2).
\]
Then by the lemma in \S~7, 3, $\mo c:\mpideal$ is a proper divisor of $\mo c$; so there is an element $b$ such that
\[
        b\mpideal\equiv0(\mo c)\equiv0(\mq);
        \qquad \text{but }b\not\equiv0(\mo c).
\]
Thus $\gamma=b/c$ is not integral, that is, it belongs to the quotient field but not to $\mR$.

We have to show $b\not\equiv0(\mpideal)$, from which---since $\mq$ is primary with associated prime ideal $\mpideal$---it follows that $\mpideal\equiv0(\mq)$.

By Dedekind's Corollary II, there are elements $m,n$ of $\mR$ such that $ \gamma=b/c=m/n $ and $m^2/n$ is not integral either; that is,
\[
        bn=mc,
        \qquad m\not\equiv0(\mo n),
        \qquad m^2\not\equiv0(\mo n).
\]
Multiplying $b\mpideal$ by $m$ gives:
\[
        mb\mpideal\equiv0(\mo mc);
        \qquad\text{hence}\qquad \equiv0(\mo nb)
        \qquad\text{and therefore}\qquad m\mpideal\equiv0(\mo n).
\]
\NFolio{30}{52}The last step holds because this is a ring without zero divisors. From this it follows that
\[
        m\not\equiv0(\mpideal)\quad\text{since}\quad m^2\not\equiv0(\mo n)\quad\text{and}\quad n\equiv0(\mpideal),
\]
the latter by the lemma in \S~7, 3, since $\mo n:\mpideal$ is a proper divisor of $\mo n$ because $m\not\equiv0(\mo n)$. But the four relations
\[
        m\not\equiv0(\mpideal);
        \quad n\equiv0(\mpideal);
        \quad c\equiv0(\mpideal);
        \quad {}\not\equiv0(\mpideal^2);
        \quad bn=mc
\]
give $b\not\equiv0(\mpideal)$. For since $\mpideal^2$ is primary, we first get $mc\not\equiv0(\mpideal^2)$, and then $b\not\equiv0(\mpideal)$ follows because $bn=mc$. This proves the lemma.

3. \emph{Lemma.} \emph{If Axioms \textup{I} through \textup{V} are assumed, there are no primary ideals of exponent $\varrho$ other than $\mq=\mpideal^\varrho$.}

The lemma follows from the lemma in 2. without using the axioms\footnote{The proof of Lemma 3., assuming Lemma 2. holds, can be found in Masazo Sono, On Congruences II, \S\S~9 and 10. Cf. note~$^{19)}$.}. To prove it, we first have to show:

\emph{If} $c\equiv0(\mpideal);\ \not\equiv0(\mpideal^2)$, \emph{then we have} $\mpideal^\sigma=(\mo c^\sigma,\mpideal^{\sigma+1})$ \emph{for every} $\sigma$.

By the lemma in 2., we have $\mpideal=(\mo c,\mpideal^2)$. So if we assume $ \mpideal^{\sigma-1}=(\mo c^{\sigma-1},\mpideal^\sigma) $, then multiplication by $\mpideal$ gives, by the distributive law:
\[
        \mpideal^\sigma=(\mpideal c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^2c^{\sigma-1},\mpideal^{\sigma+1})
        =(\mo c^\sigma,\mpideal^{\sigma+1}).
\]
The lemma we are to prove can be put in the following second form:

\emph{If} $\mq\equiv0(\mpideal^\sigma); \ \not\equiv0(\mpideal^{\sigma+1})$ \emph{and if} $\mpideal^{\sigma+\lambda}\equiv0(\mq)$ \emph{with} $\lambda\geqq1$, \emph{then} $\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$ \emph{as well}.

For since $\mq\equiv0(\mpideal)$; $\not\equiv0(\mpideal^{\varrho+1})$, there is such an exponent $\sigma\geqq1$ for every primary ideal; here $\mq\not\equiv0(\mpideal^{\varrho+1})$ follows from $\mpideal^\varrho\equiv0(\mq)$ and $\mpideal^\varrho\ne\mpideal^{\varrho+1}$ by the lemma in 1. But applying the second version finitely many times gives $\mpideal^\sigma\equiv0(\mq)$, and hence $\mq=\mpideal^\sigma$.

From the hypothesis of the second version, taking the representation of $\mpideal^\sigma$ into account, we get, for every element $q$ of $\mq$:
\[
        q\equiv bc^\sigma\pmod{\mpideal^{\sigma+1}},
        \qquad b\not\equiv0\pmod{\mpideal},
        \quad\text{or}\quad bc^\sigma\equiv0\pmod{(\mq,\mpideal^{\sigma+1})}.
\]
Since $(\mq,\mpideal^{\sigma+1})$ is primary, this implies
\[
        c^\sigma\equiv0\pmod{(\mq,\mpideal^{\sigma+1})},
        \quad\text{or}\quad
        c^{\sigma+\lambda-1}\equiv0\pmod{(\mq,\mpideal^{\sigma+\lambda})},
\]
and hence $\mpideal^{\sigma+\lambda-1}\equiv0(\mq)$.

4. In summary, we get:

\emph{Theorem VI.} \emph{If Axioms \textup{I} through \textup{V} hold in a commutative ring, then each ideal other than the zero and unit ideals can be represented uniquely as a product of powers of finitely many prime ideals distinct from the zero and unit ideals; these prime ideals have no proper divisor other than the unit ideal.}

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries\large \S~9.\par}
\vspace{0.35em}
{\bfseries\large The axioms as consequences of the assumed decomposition.\par}
\end{center}\nopagebreak[4]

If, conversely, we are to infer these axioms from the existence of the usual ideal decomposition---\NFolio{30}{53}which follows from Axioms I through V by Theorem VI---then we must assume the decomposition in the following form:

\emph{Assumption.} \emph{In the commutative ring $\mR$ every ideal not generated by the zero or identity element can be represented uniquely as a product of powers of prime ideals. These prime ideals are simple ideals not generated by the identity element---that is, they have no proper divisor other than $\mo$; conversely, all simple ideals are prime ideals. Uniqueness holds in the sharp form that $ \ma^\varrho\ne\ma^{\varrho+1} $ for every ideal not generated by the zero or identity element.}

The existence of an identity element is not assumed here; if there is no identity element, the condition ``not generated by the identity element'' imposes no restriction.

1. \emph{Proof of Axiom III (existence of an identity element).} Suppose Axiom III does not hold. We must show that $\mo^2$ is a simple ideal without being prime, contrary to the assumption. By the uniqueness assumption, $\mo\ne\mo^2$; thus $\mo\not\equiv0(\mo^2)$ but $\mo^2\equiv0(\mo^2)$, so $\mo^2$ is not a prime ideal. But $\mo^2$ is simple, for $\mo^2$ cannot be divisible by any prime ideal distinct from $\mo$, so by the assumed product representation it has no divisors other than $\mo$ and $\mo^2$.

2. \emph{Proof of Axiom IV (ring without zero divisors).} If $a$ is a zero divisor, so that $ab=0$ but $a\ne0$ and $b\ne0$, then multiplying the representations of the principal ideals generated by $a$ and $b$ gives $ (0)=\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k} $, where the $\mpideal$ are distinct from the zero and unit ideals---the latter because there is an identity element. Take the representation to be shortest in the sense that omitting any factor gives a proper divisor of zero---a condition that need not hold of itself, since no assumption has been made about the unique \NFolio{30}{54}representation of the zero ideal. If only one prime ideal occurs in this representation, then $ (0)=\mpideal^\varrho=\mpideal^{\varrho+1} $, contrary to the sharp uniqueness requirement. If more than one prime ideal occurs, on the other hand, we have
\[
\mpideal_1^{\varrho_1+1}
 =(\mpideal_1^{\varrho_1+1},\mpideal_1^{\varrho_1}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1}(\mpideal_1,\mpideal_2^{\varrho_2}\ldots\mpideal_k^{\varrho_k})
 =\mpideal_1^{\varrho_1};
\]
for since there is an identity element, $\mpideal_1$ is coprime to all the other prime ideals, so here too we get a contradiction to the sharp uniqueness requirement.

3. \emph{Proof of Axioms I and II (chain conditions).} For every nonzero ideal the assumptions give: \emph{Divisibility implies a product representation}; that is, from $\mm\equiv0(\ma)$ and $\ma\ne\mo$ it follows that $\mm=\ma\mb$ with $\mb\not\equiv0(\mm)$. Let
\[
        \mm\equiv0(\ma);
        \qquad
        \mm=\mpideal_1^{\varrho_1}\ldots\mpideal_r^{\varrho_r},
        \qquad
        \ma=\mbar{\mpideal}_1^{\sigma_1}\ldots\mbar{\mpideal}_{\bar r}^{\sigma_{\bar r}};
\]
then each $\mbar\mpideal$ must coincide with one of the $\mpideal$, and $\sigma_i\leqq\varrho_i$, so we get the assertion with $\mb=\mpideal_1^{\varrho_1-\sigma_1}\ldots\mpideal_r^{\varrho_r-\sigma_r}$, where of course some of the $\sigma_i$ may be zero. Thus there are only the finitely many divisors of $\mm$ corresponding to the combinations $0\leqq\sigma_i\leqq\varrho_i$; so the double chain condition holds in the residue class ring modulo $\mm$. This proves Axioms I and II: the divisor chain condition also holds in $\mR$ itself, since every proper divisor of the zero ideal is nonzero.

\emph{The proof of Axiom} V \emph{of integral closedness in the quotient field} requires the usual consequences of ideal decomposition, which we must therefore derive first.

4. \emph{The residue class ring modulo any nonzero ideal is a principal ideal ring.} We may assume the ideal is not the unit ideal, since in that case the residue class ring consists only of the zero element and surely satisfies the condition.

Suppose first that the ideal is primary, $\mq=\mpideal^\varrho$, and that $c\equiv0(\mpideal)$; $\not\equiv0(\mpideal^2)$. Then by 3., $\mo c=\mpideal\ma$ with $(\ma,\mpideal)=\mo$. We thus get $ \mpideal^\sigma=(\mo c^\sigma,\mpideal^\varrho)$ for every $\sigma\leqq\varrho$; so in the residue class ring modulo a primary ideal every ideal is principal. Now in general let
\[
        \mm=\mq_1\cdot\mq_2\ldots\mq_r
        \qquad\text{with }\mq_i=\mpideal_i^{\varrho_i};
\qquad\text{let}\quad\mR\mid\mm=\mbar\ma_1+\ldots+\mbar\ma_r
\]
be the corresponding representation of the residue class ring as a direct sum (\S~4, 5.). Then $\mbar\ma_i$ is isomorphic to $\mR\mid\mq_i$, so every ideal in $\mbar\ma_i$ is principal. If $\mbar\mc$ is an arbitrary ideal of the residue class ring, then $\mbar\ma_i\mbar\mc$ is a principal ideal $\mbar\ma_i\mbar c_i$. We get:
\[
        \mbar\mc=\mbar\mo\,\mbar\mc
        =\mbar\ma_1\mbar\mc+\ldots+\mbar\ma_r\mbar\mc
        =\mbar\ma_1\mbar c_1+\ldots+\mbar\ma_r\mbar c_r
        =\mbar\ma_1\mbar c+\ldots+\mbar\ma_r\mbar c
        =\mbar\mo\,\mbar c,
\]
\NFolio{30}{55}where $\mbar c=\mbar c_1+\ldots+\mbar c_r$ has been set. For since $\mbar\ma_i\mbar\ma_k=(0)$ and $\mbar c_i\equiv0(\mbar\ma_i)$, the principal ideals $\mbar\ma_i\mbar c_i$ and $\mbar\ma_i\mbar c$ in $\mbar\ma_i$ agree.

As we know, the theorem on the principal ideal ring can also be put in the following form:

\emph{If $\mc$ is an arbitrary ideal, then it can be turned into a principal ideal by multiplying it by an ideal coprime to a given ideal $\mb$.}

For if we set $\mm=\mb\mc$, then $\mc$ becomes a principal ideal modulo $\mm$, that is, $ \mc=(\mo c,\mm)=(\mc\ma,\mc\mb)=\mc(\ma,\mb)$; thus $\mo c=\mc\ma$ and $(\ma,\mb)=\mo$.

5. \emph{Theory of fractional ideals.} By a \emph{fractional ideal} we mean any finitely generated $\mR$-module in the quotient field $\mK$.

\emph{Theorem.} \emph{The nonzero finitely generated $\mR$-modules in $\mK$ form an Abelian group under multiplication.}

The product of two finitely generated $\mR$-modules is again a finitely generated $\mR$-module; multiplication is associative and commutative; since $\mA=\mo\mA$, the unit ideal is the identity element of the system. So it remains only to show that the equation $\mathfrak A\mX=\mo$ always has a solution in the system of finitely generated $\mR$-modules.

\emph{Preliminary remark.} If the equation $\mathfrak A\mT=\mathfrak B$ has one and only one solution, then $\mT$ is equal to the module quotient $\mathfrak B:\mathfrak A$ (\S~5, 4.). For we have
\[
        \mT\equiv0(\mathfrak B:\mathfrak A),
        \qquad
        \mathfrak B=\mathfrak A\mT\equiv0(\mathfrak A(\mathfrak B:\mathfrak A))\equiv0(\mathfrak B)
        \quad\text{or}\quad
        \mathfrak A\cdot(\mathfrak B:\mathfrak A)=\mathfrak B.
\]
Now suppose first that $\mathfrak A$ is a \emph{principal module}, $\mathfrak A=(\alpha)$; then $\mX=(e/\alpha)$ is a solution of $\mathfrak A\mX=\mo$, and $\mX$ is again a finitely generated $\mR$-module. It follows that \emph{every finitely generated $\mR$-module is the module quotient of two ideals in $\mR$}, which justifies the name fractional ideal. For let $\tau_1,\ldots,\tau_r$ be a module basis of $\mT$, let $\tau_i=t_i/a$, and let $\mt$ be the ideal generated in $\mR$ by the $t_i$. Then $\mo a\cdot\mT=\mt$, from which the preliminary remark gives $\mT=(\mt:\mo a)$, with the quotient taken in $\mK$.

We can now give the solution of $\mathfrak A\mX=\mo$ in general. Set $\mathfrak A=\ma\Sic{213}:\mo c$, and choose $\mb$ so that $\ma\mb$ equals a principal ideal $\mo a$. Then $ \mathfrak A c=\ma$ and hence $ \mathfrak A\mb c=\mo a$ or $ \mathfrak A\cdot(\mb c:\mo a)=\mo$; here $\mX$, as the quotient of an ideal by a principal ideal, is again a finitely generated $\mR$-module. Having thus \emph{proved the group property}, we can also conclude that the \emph{module quotient $\ma:\mb$ of any two ideals}, as the solution of the equation $\mb\mX=\ma$, is a \emph{finitely generated $\mR$-module}.

6. The group property gives the further consequences:

\leavevmode \NFolio{30}{56}6$\alpha$. \emph{We can cancel}, that is, from $\mathfrak T=\mathfrak A\mathfrak M:\mathfrak B\mathfrak M$ it follows that $\mathfrak T=\mathfrak A:\mathfrak B$, and conversely. For $\mathfrak T\mathfrak B\mathfrak M=\mathfrak A\mathfrak M\Sic{214}$ implies $\mathfrak T\mathfrak B=\mathfrak A\Sic{215}$, and conversely.

6$\beta$. Every \emph{fractional ideal} (finitely generated $\mR$-module) \emph{has a representation}: $\mathfrak C=\ma:\mb$, \emph{where} $\ma$ \emph{and} $\mb$ \emph{are coprime}; this condition determines $\ma$ and $\mb$ \emph{uniquely}. The existence of the representation follows from 5. and 6$\alpha$; but from $\mathfrak C=\ma:\mb=\mbar\ma:\mbar\mb$ we get $\ma\mbar\mb=\mb\mbar\ma$ and hence uniqueness, if each of the pairs $\ma,\mb$ and $\mbar\ma,\mbar\mb$ is assumed to consist of coprime ideals.

6$\gamma$. Every \emph{principal module generated by a nonintegral} (that is, belonging to $\mK$ and not to $\mR$) \emph{element}, $\mo\eta$, \emph{can be represented as a quotient of principal ideals in such a way that no power of the numerator is divisible by the denominator}. Let $\mo\eta=\mb:\mc$ be the reduced representation, so that $(\mb,\mc)=\mo$; let (by 4.) $\mo b=\mb\ma$ and $(\ma,\mc)=\mo$. Then $ \mo\eta=\ma\mb:\ma\mc=\mo b:\ma\mc $, and since $\ma\mc=\mo b:\mo\eta$, $\ma\mc$ is also a principal ideal, so $ \mo\eta=\mo b:\mo c $. But no power of $\ma\mb$ is divisible by $\mc$, since $(\ma,\mc)\Sic{216}=\mo$ and $(\mb,\mc)=\mo$.

7. \emph{Proof of Axiom} V \emph{of integral closedness in the quotient field}. From 6$\gamma$ it follows that every \emph{nonintegral element of $\mK$ has a representation as a quotient}, $ \eta=a/c $, such that in $\mR$ \emph{no power of the numerator is divisible by the denominator}. For $\mo\eta=\mo b:\mo c$ implies that $\eta$ differs from the quotient $b/c$ only by a unit factor in $\mR$. Such an element $\eta$ thus cannot satisfy any equation characterizing it as integral over $\mR$; for $ \eta^n+r_1\eta^{n-1}+\ldots+r_n=0 $ implies $a^n\equiv0(\mo c)$ in $\mR$.

8. Corollary: \emph{If Axioms \textup{I} through \textup{IV} hold in a commutative ring $\mR$, and every primary ideal is irreducible, then Axiom \textup{V} of integral closedness in the quotient field also holds.} By Axioms I through III every power $\mpideal^\varrho$ of a prime ideal is also a primary ideal; in particular, this holds for $\mpideal^2$; so by assumption $\mpideal^2$ is irreducible. From this we must prove the representation $ \mpideal=(\mo c,\mpideal^2) $; for the lemma in \S~8, 3., then shows that every primary ideal is a power of a prime ideal, and by 7. this, together with the other assumptions, implies integral closedness.

The divisor chain condition gives $ \mpideal=(\mo c_1,\ldots,\mo c_k,\mpideal^2) $, where only the residue classes modulo $\mpideal$ need be considered as multipliers of the $c$, and we may assume that the $c$ are linearly independent over the residue class field modulo $\mpideal$. If $k>1$, however, this linear independence gives a representation $ \mpideal^2=[\mq_1,\mq_2]$, where we set $\mq_1=(\mo c_1,\mpideal^2)$ and $\mq_2=(\mo c_2,\ldots,\mo c_k,\mpideal^2)$; thus $\mq_1$ and $\mq_2$ are proper divisors of $\mpideal^2$, and $\mpideal^2$ is reducible, contrary to the assumption. This proves $\mpideal=(\mo c,\mpideal^2)$, together with the consequence that follows from it.

Conversely, it is immediately clear that Axioms I through V make every primary ideal \NFolio{30}{57}irreducible, since a power $\mpideal^\varrho$ of a prime ideal cannot be represented as the least common multiple of proper divisors of the form $\mpideal^\sigma$ and $\mpideal^\tau$.

9. \emph{If zero divisors are allowed in the ring, then it does not follow from Axioms \textup{I} through \textup{III} and integral closedness in the ring of quotients that every primary ideal is irreducible}\footnote{Cf. note~$^{12)}$.}. For let $\mT$ be a ring in which all Axioms I through V\Sic{217} except integral closedness hold. There are such rings: for example, the finite orders, other than the system of all quantities integral over $\mR$, in a finite extension field of the quotient field of $\mR$, when Axioms I through V hold in $\mR$ (\S~3, 2.). By Corollary 8 there are \emph{reducible} primary ideals $\mq$ in $\mT$; let $\mpideal^\sigma$ be a proper multiple of $\mq$, and let $\mbar\mR$ be the residue class ring $\mT|\mpideal^\sigma$, in which the ideal $\mbar\mq$ corresponding to $\mq$ is thus a nonzero \emph{reducible} primary ideal. In $\mbar\mR$, Axioms I through III hold, but integral closedness in the ring of quotients holds as well. For since in $\mT$ every element not divisible by $\mpideal$ is coprime to $\mpideal^\sigma$, all regular elements in $\mbar\mR$ are units; thus $\mbar\mR$ is identical with its ring of quotients. \par\Needspace{5.8\baselineskip}\begin{center} {\bfseries\large \S~10.\par} \vspace{0.35em} {\bfseries\large The double chain condition and composition series.\par} \end{center}\nopagebreak[4]\nopagebreak[4]

We will now show that for arbitrary module domains (\S~2) assumed to be well-ordered, the \emph{assumption that the double chain condition holds}---every divisor chain and every multiple chain of modules breaks off after finitely many steps---is the same as the \emph{assumption that a composition series exists}\footnote{The modules of the domain are Abelian groups under addition, and the groups in question are \emph{generalized} Abelian groups, since the domain of multipliers consists of the elements of $\mR$. Because the groups are Abelian, the notion of a composition series coincides with that of a chief series. The theorems of this section still hold if by ``modules'' we mean all the normal subgroups of an arbitrary noncommutative group, which may also be generalized. The terminology here, which differs a little from the earlier terminology, is meant to recall group theory.}. Taking the module domain to be a commutative ring then gives the corresponding facts for the system of all ideals of the ring; in 2., module isomorphism must be replaced throughout by ring isomorphism.

A module domain $\mG$ is called \emph{simple} if its only $\mR$-modules \NFolio{30}{58}are $\mG$ itself and the zero module $\mE$. A module $\mA$ is called \emph{simple in} $\mG$ if $\mG|\mA$ is simple (maximal normal subgroup).

A \emph{multiple chain} $ \mG,\mA_1,\ldots,\mA_r,\mE $ \emph{is called a composition series of $\mG$ of length $r$} if all the modules in the chain are distinct, and every \emph{module is simple in its predecessor}, that is, if the residue class modules (the quotient groups) $\mA_{i-1}|\mA_i$ are simple module domains, as are $\mG|\mA_1$ and $\mA_r$. By forming the residue class module $\mG|\mA$, we can reduce the case where a composition series of $\mG$ down to $\mA\ne\mE$ exists to the case of a composition series without qualification.

1. \emph{If the double chain condition is assumed in $\mG$, then a composition series exists in $\mG$}---here we assume $\mG\ne\mE$. The assumed well-ordering of $\mG$ and the divisor chain condition give a well-ordering of the system of all modules, by quasi-lexicographic ordering as in \S~6. With this well-ordering, the divisor chain condition gives at least one \emph{module simple in $\mG$}. For if $\mE_1$ is the first proper divisor of $\mE$ in the well-ordering, and in general $\mE_i$ the first proper divisor of $\mE_{i-1}$, then the well-defined chain $ \mE,\mE_1,\ldots,\mE_i,\ldots $ breaks off after finitely many steps and so must lead to a module $\mA_1$ simple in $\mG$. If $\mA_1\ne\mE$, then by the same procedure there is a module $\mA_2$ simple in $\mA_1$; in general, if $\mA_{i-1}\ne\mE$, then there is a module $\mA_i$ simple in $\mA_{i-1}$. In this way we arrive at a well-defined multiple chain $ \mG,\mA_1,\ldots,\mA_i,\ldots $, which by the assumed multiple chain condition breaks off after finitely many steps, thus giving a \emph{composition series of $\mG$}.

2. \emph{If we assume there is a composition series in $\mG$, then the double chain condition holds in $\mG$.} The proof is by complete induction, and we need not assume a well-ordering of $\mG$. In the course of the induction step we also get a proof of the Jordan-Hölder theorem under the sole assumption that a composition series exists\footnote{Cf. Masazo Sono (note~$^{19)}$), On Congruences I, \S\S~11--13, for the case of rings. He also treats the analogue of the composition series in noncommutative groups, namely series $ \mR,\mA_1,\ldots,\mA_r,\mE $, where each $\mA_i$ is an ideal and simple in $\mA_{i-1}$, but need not be an ideal in $\mR$. In fact, all the arguments above still hold for noncommutative groups if by a multiple chain we mean a chain $ \mG,\mA_1,\ldots,\mA_i,\ldots $ in which each $\mA_i$ is normal in $\mA_{i-1}$, and define divisor chains accordingly. Cf. also Dedekind, Über die von drei Moduln erzeugte Dualgruppe (Math. Ann. \textbf{53} (1900), pp. 371--403). Here, for much more general domains (module groups) too, the Jordan-Hölder theorem is proved under just the existence assumption (\S~6, XVI). A somewhat weaker correspondence takes the place of the second isomorphism theorem here, and accordingly the statement of the theorem is also somewhat weaker; but the proof is in principle identical to the one given above.}.

Suppose first that $\mG$ is simple, so that $r=0$, and there is just the one composition series $\mG,\mE$. The following conditions are satisfied here:

$\alpha$) A composition series can be drawn through any module simple in $\mG$.\par $\beta$) The Jordan-Hölder \NFolio{30}{59}theorem: Every composition series has the same length, and the system of quotient groups (residue class modules) agrees up to order, that is, corresponding quotient groups are isomorphic.\par $\gamma$) A composition series can be drawn through any module distinct from $\mG$.\par $\delta$) The multiple chain condition holds.\par $\varepsilon$) The divisor chain condition holds.

Thus we may assume that conditions $\alpha)$ to $\varepsilon)$ hold for any module domain that has a composition series of length $\bar r<r+1$. We are to show that they hold under the \emph{assumption that in $\mG$ there is a composition series} $ \mG,\mA,\mA_1,\ldots,\mA_r,\mE $ \emph{of length $r+1$}.

2$\alpha$. If there is no module simple in $\mG$ other than $\mA$, there is nothing to prove. So let $\mB$ be a module $\ne\mA$ that is simple in $\mG$; we have to show that in $\mG$ there is a \emph{composition series through $\mB$}. Since $\mA$ and $\mB$ are both simple in $\mG$ and distinct, we must have $(\mA,\mB)=\mG$; if we also set $\mM=[\mA,\mB]$, the second isomorphism theorem (\S~4, 2.) gives:
\[
        \mG|\mB\simeq\mA|\mM
        \qquad\text{and}\qquad
        \mG|\mA\simeq\mB|\mM.
\]
Thus $\mM$ is simple in $\mA$ and $\mB$. Since $\mA$ has a composition series of length $r<r+1$, by the hypotheses $\alpha)$ and $\beta)$ there is a composition series of length $r$ in $\mA$ through $\mM$, say $ \mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE$; so $ \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE $ is a composition series of $\mG$ through $\mB$.

2$\beta$. To \emph{prove the Jordan-Hölder theorem}, let
\[
 (1)\quad \mG,\mA,\mA_1,\ldots,\mA_r,\mE
 \qquad\text{and}\qquad
 (2)\quad \mG,\mB,\mB_1,\ldots,\mB_s,\mE,
 \quad s\geqq r
\]
be two composition series of $\mG$. If $\mA$ is equal to $\mB$, then the assumption for $r<r+1$ takes care of everything. Otherwise, comparison with the series constructed in 2$\alpha$,
\[
 (3)\quad \mG,\mA,\mM,\mM_1,\ldots,\mM_{r-1},\mE
 \qquad\text{and}\qquad
 (4)\quad \mG,\mB,\mM,\mM_1,\ldots,\mM_{r-1},\mE,
\]
shows the following: Under the assumption made for $r<r+1$, \NFolio{30}{60}the systems of quotient groups in (1) and (3) agree; the same holds for (2) and (4), since the composition series running through $\mB$ in (4) has length $r$; thus $s$ equals $r$. Further, by the isomorphism given in 2$\alpha$, (3) and (4) agree, so (1) and (2) agree and the \emph{Jordan-Hölder theorem is proved}.

2$\gamma$. \emph{Preliminary remark.} \emph{Let $\mA,\mB,\mH$ be modules in $\mG$, and let $\mB$ be simple in $\mA$; then the modules} $(\mB,\mH)$ and $(\mA,\mH)$ \emph{either agree, or} $(\mB,\mH)$ \emph{is simple in} $(\mA,\mH)$. By the second isomorphism theorem (\S~4, 2.), we have:
\[\begin{gathered}
        (\mA,\mB,\mH)|(\mB,\mH)\simeq
        \mA|[\mA,(\mB,\mH)]
\quad\text{or --- since }\mB\equiv0(\mA)\text{ ---}\\
        (\mA,\mH)|(\mB,\mH)\simeq \mA|\mC
        \quad\text{for}\quad
        \mC=[\mA,(\mB,\mH)].
\end{gathered}\]
Now $\mC\equiv0(\mA)$; on the other hand $\mB\equiv0(\mC)$, since $\mB\equiv0(\mA)$ and $\mB\equiv0((\mB,\mH))$. So $\mC$ lies between $\mA$ and $\mB$ and by hypothesis is therefore identical with either $\mA$ or $\mB$, which proves the preliminary remark.

Now let $\mG,\mA,\mA_1,\ldots,\mA_r,\mE$ again be a composition series of $\mG$, and let $\mH$ be an arbitrary module in $\mG$ distinct from $\mG$. To show that \emph{a composition series runs through $\mH$}, form the series of modules $ \mG,(\mA,\mH),(\mA_1,\mH)\ldots(\mA_r,\mH),\mH $. By the preliminary remark, the distinct modules among them, $\mG,\mC,\mC_1,\ldots,\mC_s,\mH$, form a composition series from $\mG$ down to $\mH$; so $\mC$---which in the special case 2$\alpha$ coincides with $\mH$---is a module simple in $\mG$. Thus by 2$\alpha$ there is a composition series in $\mC$ of length $r<r+1$, and consequently by assumption a composition series can be drawn through $\mH$ in $\mC$; adjoining $\mG$ then gives \emph{a composition series in $\mG$ through $\mH$}. Repeated use of this argument also shows that, in particular, we can take such a series to be an extension of the one we constructed from $\mG$ down to $\mH$.

2$\delta$. \emph{Proof of the multiple chain condition.} Assume again that there is a composition series of length $r+1$ in $\mG$, and let $\mG,\mB,\mB_1,\ldots,\mB_\nu,\ldots$ be a multiple chain; assume that each module is a proper multiple of its predecessor. It is no restriction to let the chain begin with $\mG$, since we can always add $\mG$ as the first term. By 2$\gamma$ there is a composition series through $\mB$ in $\mG$, so $\mB$ has a composition series of shorter length. Thus by assumption the chain $\mB,\mB_1,\ldots,\mB_\nu,\ldots$ breaks off after finitely many steps; the same therefore holds for the chain extended by adding $\mG$.

2$\varepsilon$. \emph{Proof of the divisor chain condition.} \NFolio{30}{61}Assume again that there is a composition series of length $r+1$ in $\mG$, and let $\mE,\mC,\mC_1,\ldots,\mC_\nu,\ldots$ be a divisor chain; assume that each module is a proper divisor of its predecessor. Again, it is no restriction to let the chain begin with $\mE$. By 2$\gamma$ there is a composition series through $\mC$ in $\mG$, so there is a composition series of shorter length in $\mG|\mC$. Thus by assumption, in $\mG|\mC$ the divisor chain $\mC|\mC,\mC_1|\mC,\ldots,\mC_\nu|\mC,\ldots$ breaks off after finitely many steps. By the one-to-one correspondence---from the first isomorphism theorem (\S~4, 2.)---the same holds for the original chain beginning with $\mC$, and so for the chain extended by adding $\mE$.

\emph{The equivalence of the assumptions---a composition series or the double chain condition---is thus proved.}

\begin{center}
(Received August 13, 1925.)
\end{center}

\setcounter{footnote}{0}
\PaperStart{31}{1927}{The discriminant theorem for the orders of an algebraic number field or function field}\NFolio{31}{82}
\section*{The discriminant theorem for the orders of an algebraic number field or function field.}
\begin{center}
Journal f. d. reine u. angew. Math. 157 (1927), pp. 82--104

By \emph{Emmy Noether} in Göttingen.\\[0.4em]
\rule{9em}{0.4pt}
\end{center}

As is well known, Dedekind's discriminant theorem says that a prime number divides the field discriminant if and only if it is divisible by at least the square of a prime ideal.

I show below that for every finite \protect\Example{72}order of a (finite) algebraic number field---that is, for every such ring of integers containing the ring of rational integers---the theorem still holds in the following form: \emph{A prime number $p$ divides the \protect\Example{12}discriminant of an order if and only if in the order's own ideal decomposition}\srcfn{1)}{On this, cf. E. Noether, Abstrakter Aufbau der Idealtheorie in algebraischen Zahl- und Funktionenkörpern. Math. Ann. 96, (1926), pp. 26--61. For all definitions see this paper, cited as ``Idealtheorie''. In what follows, ``order'' always means ``finite order'', and ``ring'' a commutative ring.} \emph{of the principal ideal $(p)$ into greatest primary components at least one proper primary ideal occurs, that is, one that is not a prime ideal.}

Since there are no primary ideals in the \protect\Example{42}principal order---the system of all integers of the field---other than powers of prime ideals, Dedekind's theorem follows as a special case.

Passing to the \protect\Example{90}residue class ring of the order modulo $(p)$ reduces the proof of the theorem to the decomposition theory of rings of finite rank over a field contained in the ring, that is, rings that form a commutative system of hypercomplex quantities with a principal unit and coefficients from that very field. Here the coefficient field is specifically the \protect\Example{89}residue class field of the rational integers modulo $p$, and the decomposition of $(p)$ corresponds to the decomposition of the zero ideal in the residue class ring.

So if we call such a ring of finite rank \emph{completely reducible} when its \protect\Example{69}zero ideal can be represented as the least common multiple of (finitely many) prime ideals, the question is what criteria there are for complete reducibility. A first criterion is that with a \emph{\protect\Example{110}perfect} field as coefficient domain, the ring is completely reducible if and only if the extension ring with an algebraically closed coefficient domain is completely reducible. For this extension ring, however, we can see quite \NFolio{31}{83}simply that a nonvanishing discriminant is a necessary and sufficient criterion for complete reducibility\srcfn{1)}{In a special case Hilbert reasons similarly: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1896.}; and since modulo each prime number the discriminant of the order becomes the discriminant of the residue class ring, this proves the discriminant theorem\srcfn{2)}{Related investigations, also in the noncommutative case, but restricted to the \emph{principal order} (maximal domain) and assuming rational integer coefficients, can be found in the paper just published by A. Speiser: Allgemeine Zahlentheorie. Naturf. Gesellschaft Zürich, 71, (1926), pp. 8--48. Cf. also the American literature cited there.}.

If we consider function fields instead of number fields---the order must now contain the ground domain of all polynomials, or, for algebraic functions in more than one indeterminate or for algebraic functions with integer coefficients, the ground domain of all integral functionals with rational integer coefficients---an \emph{imperfect} coefficient domain can also occur in the residue class ring; for example, in the case of the integral functional domain, when the residue class ring is taken modulo a prime number. With an imperfect field as coefficient domain we must distinguish prime ideals of the first and second kind---according as the residue class field modulo the prime ideal is an extension field of the first or second kind\srcfn{3)}{In Steinitz's familiar formulation, J. f. M. 137. Cf. the note to \S~2, 4. of this paper.}---and correspondingly distinguish between complete reducibility of the first and second kind. The criteria above all concern complete reducibility of the first kind, the only kind that occurs over a perfect field; thus in its most general form the \emph{discriminant theorem} says that \emph{a prime element of the ground domain divides the discriminant of an order if and only if in the ideal decomposition of $(p)$ at least one properly primary component or one prime ideal of the second kind occurs.}

Kronecker was the first to notice this fact in examples for the principal order, after the Festschrift had still, in error, given the form valid for the principal order of a number field, though without working out the proof. For the principal order, Ostrowski\srcfn{4)}{A. Ostrowski: Zur arithmetischen Theorie der algebraischen Größen. Nachr. Gött. Ges. d. Wissensch. 1919.} gave a proof of the discriminant theorem above and further ramification theorems that build on it; his paper also gives a detailed account of the literature. Finally, a direct consequence is the \emph{discriminant theorem for all orders of relative fields}, by passing to the ring of quotients with respect to each prime ideal of the ground domain. The idea of making this passage---familiar in the special case---was stressed in principle by W. Krull\srcfn{5)}{Cf. his Danzig lecture: Jhrbr. d. D. Math. Ver. 34, p. \emph{121}.}; H. Grell\srcfn{6)}{\hypertarget{en-p31-p83-n6}{}Beziehungen zwischen den Idealen verschiedener Ringe (to appear in the Math. Annalen).} gives a systematic theory of the ring of quotients as part of more general investigations.

The uniform treatment given here of all orders---and of perfect \NFolio{31}{84}and imperfect coefficient domains---rests not only on a knowledge of ideal theory but also on taking as our starting point the theory of rings of finite rank and thus the general notion of finite extension, rather than that of an extension generated by a primitive element. The module basis of an order---with the relations among its elements---thus takes the place of the powers of a primitive element of the field and the defining equation\srcfn{1)}{This view is close to the one Dedekind takes on the higher complex numbers: Zur Theorie der aus $n$ Haupteinheiten gebildeten komplexen Größen. Gött. Nachr. 1885.}, or of the powers of the fundamental form and the fundamental equation.

Modulo every prime element of the ground domain, such a module basis becomes a basis of the residue class ring. This need not be true of a basis formed from powers of a primitive element even for the principal order, nor need it be true of the basis formed from powers of the fundamental form once we are dealing with algebraic functions with integer coefficients in several indeterminates\srcfn{2)}{Cf. Ostrowski, loc. cit., ``Irregularity of the first kind.''}. In other words, the residue class ring of the polynomial domain in one indeterminate---with coefficients in the ground domain---modulo an arbitrary defining equation, or even modulo the fundamental equation, need not be isomorphic modulo $p$ to the residue class ring of the principal order modulo $(p)$---and it is when this isomorphism fails that the main difficulties in the usual accounts arise. Since this auxiliary polynomial domain does not occur here, those difficulties simply do not arise; at the same time, the additive decomposition theory of the residue class ring can be seen as equivalent to the multiplicative decomposition of the equation, since here too decomposition into coprime factors corresponds to an additive decomposition in the polynomial residue class ring.

Note that the discriminant theorem can be only the first theorem in a general ramification theory of orders, just as in the principal order it is accompanied by the finer theory of the ramification ideal, which there lets us determine exponents more precisely. This determination of exponents---which rests on expressing the primary factors of the equations as powers---can be read as determining the length of a composition series (from $\mathfrak p$ down to $\mathfrak q=\mathfrak p^\varrho$) and will presumably appear in this form in the general ramification theory.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~1. Extension rings of fields.}\end{center}\nopagebreak[4]

1. First, some \emph{remarks on arbitrary rings}. If $\mT$ is a ring and $S$ is a system of elements of $\mT$, then by the ``ring generated by $S$ in $\mT$'' we mean the intersection of all rings in $\mT$ that contain $S$. The same definition applies to the ``ideal generated by $S$ in $\mT$'', or to the ``$\mathsf{P}$-module generated by $S$ in $\mT$'' if $\mathsf{P}$ is a subring of $\mT$\srcfn{3)}{On this, cf. Idealtheorie \S~1.}.

If $\mR$ \NFolio{31}{85}is a subring of $\mT$ and $S$ is a system of elements of $\mT$, then the ring \emph{generated by $\mR$ and $S$ in $\mT$} is called the \emph{ring formed by ring adjunction of $S$ to $\mR$}, $\mR[S]$. This ring consists of all polynomials in the elements of $S$ with coefficients in $\mR$, with the relations of equality and those governing the operations determined by the corresponding relations in $\mT$. Since these relations are already fixed, in a special case it will be enough to form only a subsystem of all the polynomials---say, only the linear forms in $S$ with coefficients in $\mR$. Such a special case occurs, for example (cf. 2.), when $\mR$ is a ring with an identity element and $S$ is a field with the same identity element; all linear combinations $\sum c_i\gamma_i$, with $c_i$ in $S$ and $\gamma_i$ in $\mR$, form the ring $\mR[S]$.

But even when all we are given is the ring $\mR$ and, besides it, a system $S$ of elements not contained in $\mR$ with relations of equality or even relations under the operations among themselves, we can construct the \emph{extension ring $\mR[S]$ formed by adjoining $S$ to $\mR$} by showing that there is always a ring containing $\mR$ and $S$: namely, the ring formed formally from all polynomials in $S$ with coefficients in $\mR$, with the usual rules for the operations. In defining equality we can still allow complete freedom apart from the rules for the operations, subject only to incorporating the definitions of equality in force in $\mR$ and $S$. Thus the only polynomials we must equate are those that---by virtue of equality in $\mR$ and $S$ and of the operations---can be formed in the same way from equal elements of $\mR$ and $S$. The ring $\mT$ constructed in this way, containing $\mR$ and $S$, then coincides with the ring generated in $\mT$ by $\mR$ and $S$\srcfn{1)}{Cf. Steinitz's construction of the quotient field.}.

2. \emph{Extension rings of fields.} From now on \emph{we assume rings $\mathfrak R$ with an identity element} that contain a \emph{field} $\mathsf{P}$ \emph{as a subring}, so they are rings over fields. The identity element $e$ of $\mathfrak R$ is then also the identity element of $\mathsf{P}$; and the ring is a $\mathsf{P}$-module.

If $\overline{\mathsf{P}}$ is an extension field of $\mathsf{P}$, we define the \emph{extension ring} $\overline{\mathfrak R}=\mathfrak R[\overline{\mathsf{P}}]$ \emph{formed by ring adjunction of} $\overline{\mathsf{P}}$ \emph{to} $\mathfrak R$ as follows:

\emph{Assume} that the set-theoretic \emph{intersection} $[\mathfrak R,\overline{\mathsf{P}}]$ \emph{of} $\mathfrak R$ \emph{and} $\overline{\mathsf{P}}$ \emph{is} $\mathsf{P}$ \emph{and, further, that there are no operations linking elements of} $\mathfrak R$ \emph{and} $\overline{\mathsf{P}}$ \emph{that do not belong to} $\mathsf{P}$. We can always meet this assumption by replacing $\overline{\mathsf{P}}$ with an equivalent extension field of $\mathsf{P}$, or $\mathfrak R$ with an equivalent extension ring\srcfn{2)}{In Steinitz's terminology, two extension fields of $\mathsf{P}$ are called ``equivalent'' if there is an isomorphism between them that matches each element of $\mathsf{P}$ with itself; equivalent extension rings of $\mathsf{P}$ are defined correspondingly. By introducing new symbols we can always produce equivalent extensions; this freedom to use equivalent extensions is essential for what follows.}.

The \emph{elements of} $\overline{\mathfrak R}$ are defined to be all the formally constructed linear combinations $ \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma} $, where $\bar c_{i_\lambda}$ \NFolio{31}{86}ranges over all elements of $\overline{\mathsf{P}}$, and $\gamma_{i_\lambda}$ over all elements of $\mathfrak R$\srcfn{1)}{As a rule, elements of $\mathfrak R$ or $\overline{\mathfrak R}$ will be denoted by Greek letters, and elements of $\mathsf{P}$ or $\overline{\mathsf{P}}$ by Latin letters.}. The definition is to be unambiguous: if the $\gamma$ are replaced by elements equal to them in $\mathfrak R$, and the $\bar c$ by elements equal to them in $\overline{\mathsf{P}}$, the element in $\overline{\mathfrak R}$ is also to be declared equal to the original one.

The \emph{sum} is defined unambiguously---that is, if a summand is replaced by an equal one under the definition of equality we are about to give, the result is to be the same---by $ \sum \bar c_i\gamma_i+\sum \bar d_i\gamma_i =\sum(\bar c_i+\bar d_i)\gamma_i $. (Some of the $\bar c$ and $\bar d$ may be zero, so that formally the same $\gamma_i$ occur.)

The \emph{product} is defined unambiguously in the same sense by $ \sum \bar c_i\gamma_i\cdot \sum \bar d_k\gamma_k =\sum \bar c_i\bar d_k\gamma_i\gamma_k $.\par As for the \emph{definition of equality}, if $\gamma_{i_1},\ldots,\gamma_{i_\sigma}$ are \emph{linearly independent} over $\mathsf{P}$, then two elements $ \bar c_{i_1}\gamma_{i_1}+\cdots+\bar c_{i_\sigma}\gamma_{i_\sigma} $ and $ \bar d_{i_1}\gamma_{i_1}+\cdots+\bar d_{i_\sigma}\gamma_{i_\sigma} $ are to be equal only when (and always when) $\bar c_{i_\lambda}$ equals $\bar d_{i_\lambda}$ in $\overline{\mathsf{P}}$. In other words, elements of $\mathfrak R$ linearly independent over $\mathsf{P}$ are declared linearly independent over $\overline{\mathsf{P}}$.

The definitions of sum and product now give the definition of equality for all elements of $\overline{\mathfrak R}$, since they let us express these elements in terms of linearly independent elements of $\mathfrak R$. For from a relation $ \mu=c_1\gamma_1+\cdots+c_s\gamma_s$ in $\mathfrak R $ we get, by multiplying by $\bar b=\bar b e$ according to the definition of product, $ \bar b\mu=\bar b e\cdot(c_1\gamma_1+\cdots+c_s\gamma_s) =\bar b c_1\gamma_1+\cdots+\bar b c_s\gamma_s $, and then, by the definition of sum, we can express all elements in terms of linearly independent elements of $\mathfrak R$.

Thus, once all the elements are expressed in terms of linearly independent elements of $\mathfrak R$, equality comes down to equality of coefficients in $\overline{\mathsf{P}}$, and so the definition agrees, for elements belonging both to $\mathfrak R$ and to $\overline{\mathfrak R}$ or both to $\overline{\mathsf{P}}$ and to $\overline{\mathfrak R}$, with the one in force there. For the remaining elements of $\overline{\mathfrak R}$, equality as it holds in $\mathfrak R$ and $\overline{\mathsf{P}}$ says nothing beyond requiring their definition to be unambiguous (because of the intersection assumption and the further stipulation)\srcfn{2)}{Without this assumption there would be at least one element $\bar c$ of $\overline{\mathsf{P}}$ not belonging to $\mathsf{P}$ for which $\bar c=\bar c e=\gamma$ holds. Then---by the definition of equality in $\mathfrak R$---$e$ and $\gamma$ would indeed be linearly independent over $\mathsf{P}$ but dependent over $\overline{\mathsf{P}}$. Because of the relations between elements of $\overline{\mathsf{P}}$ and $\mathfrak R$, the definition of equality above would thus be impossible; think, for example, of the drop in degree of a finite extension field when the ground field is replaced by an intermediate field.\par The extension above, by contrast, is characterized by the possibility that new \protect\Example{70}zero divisors appear. For example, the residue class ring of the polynomial domain with rational coefficients $\mathsf{P}$ modulo $x^2+1$ is a ring without zero divisors---isomorphic to the field $\mathsf{P}(\sqrt{-1})$---whereas on passing to the polynomial domain with coefficients in $\mathsf{P}(\sqrt{-1})$, zero divisors appear, since $(x+i)(x-i)=(x^2+1)$ but neither factor is divisible by $x^2+1$.\par The same holds, for example, for every finite number field; this is the view first put forward by Dedekind for higher complex numbers. Cf. \S~6, 4., at the end.}. Likewise, the requirement that sum and product be unambiguous \NFolio{31}{87}entails no further relations, since we may assume that equal elements have equal coefficients and thus give formally the same expressions for sums and products.

It is now immediate to check that all the axioms for the ring operations are satisfied; thus \emph{ring adjunction always gives an extension ring} $\mathfrak R[\overline{\mathsf{P}}]$.

3. \emph{Ideals in $\mathfrak R$ and $\overline{\mathfrak R}$.} If $\mathfrak a$ is an ideal in $\mathfrak R$, then the module product $\overline{\mathfrak R}\mathfrak a$ is an ideal $\overline{\mathfrak a}$ in $\overline{\mathfrak R}$, the \emph{extended ideal} of $\mathfrak a$. At the same time, $\overline{\mathfrak a}$ is the ideal generated by $\mathfrak a$ in $\overline{\mathfrak R}$; it consists of all linear combinations $\sum \bar c_i \alpha_i$, each sum taken over finitely many elements, where the $\alpha_i$ range over all elements of $\mathfrak a$ and the $\bar c_i$ over all elements of $\overline{\mathsf{P}}$.

If $\overline{\mathfrak b}$ is an ideal in $\overline{\mathfrak R}$, then the intersection $[\overline{\mathfrak b},\mathfrak R]$ is an ideal $\mathfrak b$ in $\mathfrak R$, the \emph{contracted ideal} of $\overline{\mathfrak b}$\srcfn{1)}{In H. Grell's terminology (in the work cited in \hyperlink{en-p31-p83-n6}{note~\textsuperscript{6)}, p. 83}).}. \emph{Every ideal} $\mathfrak a$ \emph{in} $\mathfrak R$ \emph{is a contracted ideal}, namely that of its own extended ideal $\overline{\mathfrak a}$. For every element $\alpha$ of $[\mathfrak R,\overline{\mathfrak a}]$ is of the form $\sum \bar c_i \alpha_i$, where we may assume that the $\alpha_i$ are linearly independent over $\mathsf{P}$ or $\overline{\mathsf{P}}$. Thus the elements $\alpha,\alpha_i$ are linearly dependent in $\overline{\mathfrak R}$ and hence, by the definition of equality, in $\mathfrak R$ as well; so $\alpha$ belongs \emph{to} $\mathfrak a$. Since the converse also holds, $\mathfrak a$ equals $[\mathfrak R,\overline{\mathfrak a}]$.

\emph{If} $\overline{\mathfrak p}$ \emph{is a prime ideal in} $\overline{\mathfrak R}$, \emph{then} $\mathfrak p=[\mathfrak R,\overline{\mathfrak p}]$ \emph{is a prime ideal in} $\mathfrak R$. For by the second isomorphism theorem\srcfn{2)}{Idealtheorie, \S~4, 3. The theorem is stated there only for ideals of the same ring; but the same argument shows that it holds in the form above for arbitrary ideals $\overline{\mathfrak a}$ in $\overline{\mathfrak R}$. For the ring homomorphism $\overline{\mathfrak R}\sim\overline{\mathfrak R}\,|\,\overline{\mathfrak a}$ induces on the subring $\mathfrak R$ of $\overline{\mathfrak R}$ the ring homomorphism $\mathfrak R\sim(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}$. Under this homomorphism, all and only the elements of $[\mathfrak R,\overline{\mathfrak a}]$ correspond to the zero element, and so we get the ring isomorphism: $(\mathfrak R,\overline{\mathfrak a})\,|\,\overline{\mathfrak a}\simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak a}]$. The classes on the right and on the left can be represented by the same elements of $\mathfrak R$; for at each step of the proof, elements are assigned the classes they represent.}, the residue class ring $\mathfrak R\,|\,\mathfrak p$ is isomorphic to a subring of $\overline{\mathfrak R}\,|\,\overline{\mathfrak p}$, and is thus a ring without zero divisors. Specifically, we have the ring isomorphism $ (\mathfrak R,\overline{\mathfrak p})\,|\,\overline{\mathfrak p} \simeq \mathfrak R\,|\,[\mathfrak R,\overline{\mathfrak p}] $, where $(\mathfrak R,\overline{\mathfrak p})$ denotes the sum---the greatest common divisor---of the modules $\mathfrak R$ and $\overline{\mathfrak p}$.

\par\Needspace{5.8\baselineskip}\begin{center}\textbf{\S~2. Rings of finite rank. Representation as a direct sum.}\end{center}\nopagebreak[4]

1. \emph{Rings of finite rank.} If $\mathfrak A$ is a finitely generated $\mathsf{P}$-module, then $\mathfrak A$ has finite rank, say $k$, over $\mathsf{P}$; that is, there are $k$ and no more elements linearly independent over $\mathsf{P}$ in $\mathfrak A$, and consequently every system of $k$ elements linearly independent over $\mathsf{P}$ in $\mathfrak A$ forms a module basis of $\mathfrak A$. Thus if a $\mathsf{P}$-module $\mathfrak B$ of finite rank is divisible by another, $\mathfrak A$, of the \emph{same} finite rank, $\mathfrak B\equiv0\,(\mathfrak A)$, then they are identical.

\emph{From now on assume that} $\mathfrak R$ \emph{has finite rank} $n$ \emph{over} $\mathsf{P}$. Then every $\mathsf{P}$-module in $\mathfrak R$ has finite rank; thus in every strict divisor or multiple chain of $\mathsf{P}$-modules in $\mathfrak R$, the rank of each module must be greater, \NFolio{31}{88}or smaller, respectively, than the rank of its immediate predecessor; the chains break off after finitely many steps. In particular, \emph{the ``double chain condition'' thus holds for the system of all ideals of} $\mathfrak R$.

It follows\srcfn{1)}{Idealtheorie, \S~7, 2.} that a prime ideal $\mathfrak p$ of $\mathfrak R$ has no proper divisor other than the unit ideal, so that the \emph{residue class ring} $\mathfrak R\,|\,\mathfrak p$ \emph{modulo a prime ideal distinct from the unit ideal is a field}. If $\mathfrak q$ is a primary ideal belonging to $\mathfrak p$, so that $\mathfrak q\equiv0\,(\mathfrak p)$ and $\mathfrak p^{\varrho}\equiv0\,(\mathfrak q)$, then the \emph{residue class ring} $\mathfrak R\,|\,\mathfrak q$ \emph{is a primary ring}---that is, a ring in which some power (here already the $\varrho$th, in any case) of every zero divisor vanishes, and \emph{the only elements of} $\mathfrak R\,|\,\mathfrak q$ \emph{are zero divisors and units}. The latter follows at once since every ideal not divisible by $\mathfrak p$ is coprime to $\mathfrak p$, hence also to $\mathfrak q$.

The double chain condition and the existence of the identity element also imply\srcfn{2)}{Idealtheorie, \S~7, 3. Theorem V.} that \emph{every ideal} $\mathfrak a$ \emph{of} $\mathfrak R$ \emph{can be represented uniquely as a product of finitely many pairwise coprime primary ideals}. Because the ideals are coprime, this product equals their least common multiple and corresponds to a representation of the residue class ring $\mathfrak R\,|\,\mathfrak a$ as a direct sum of primary rings---\srcfn{3)}{Idealtheorie, \S~4, 5. The additions in this account can be found scattered throughout the literature.} that is, $\mathfrak R\,|\,\mathfrak a$ is the greatest common divisor of these rings, and the expression of each element in $\mathfrak R\,|\,\mathfrak a$ as a sum is unique.

2. \emph{Representation of rings of finite rank as a direct sum of primary rings.} Let the representation of the zero ideal of $\mathfrak R$ be given by
\[
   (0)=\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r
       =[\mathfrak q_1,\mathfrak q_2,\ldots,\mathfrak q_r],
\]
and let the corresponding representation as a direct sum be:
\[
   \mathfrak R=\mathfrak R_1+\mathfrak R_2+\cdots+\mathfrak R_r,
   \qquad
   \mathfrak R_i\mathfrak R_k=(0)\ (i\ne k),
   \qquad
   \mathfrak R_i^2=\mathfrak R_i,
   \qquad
   \mathfrak R\mathfrak R_i=\mathfrak R_i .
\]
Here $\mathfrak R_i$ is an ideal in $\mathfrak R$, with
\[
   \mathfrak R_i
   =\mathfrak q_1\cdots\mathfrak q_{i-1}\mathfrak q_{i+1}\cdots\mathfrak q_r
   =[\mathfrak q_1,\ldots,\mathfrak q_{i-1},\mathfrak q_{i+1},\ldots,\mathfrak q_r],
\]

\[
   \mathfrak q_i=\mathfrak R_1+\cdots+\mathfrak R_{i-1}+\mathfrak R_{i+1}+\cdots+\mathfrak R_r\Sic{219},
\]
and $\mathfrak R_i$ \emph{is isomorphic to the residue class ring} $\mathfrak R\,|\,\mathfrak q_i$; specifically, each element $\gamma_i$ of $\mathfrak R_i$ corresponds to the class it represents in $\mathfrak R\,|\,\mathfrak q_i$\srcfn{4)}{Idealtheorie, \S~4, 5.}. If $\mathfrak a$ is an arbitrary ideal of $\mathfrak R$, then by the distributive law:
\[
   \mathfrak a=\mathfrak R\mathfrak a
   =\mathfrak R_1\mathfrak a+\cdots+\mathfrak R_r\mathfrak a
   =\mathfrak a_1+\cdots+\mathfrak a_r.
\]
Since $\mathfrak a_i=\mathfrak R_i\mathfrak a_i=\mathfrak R\mathfrak a_i$, the \emph{components} $\mathfrak a_i$ are ideals both in $\mathfrak R_i$ and in $\mathfrak R$. As ideals, the $\mathfrak a_i$, like the $\mathfrak R_i$ themselves, are finitely generated $\mathsf{P}$-modules; because the sum is \emph{direct}, their ranks add to the ranks of $\mathfrak a$ and $\mathfrak R$, respectively.

If \NFolio{31}{89}the representation of the identity element as a sum is given by
\[
   e=\varepsilon_1+\cdots+\varepsilon_r,
   \qquad
   \varepsilon_i\varepsilon_k=0\ (i\ne k),
   \qquad
   \varepsilon_i^2=\varepsilon_i,
   \qquad
   \varepsilon_i\equiv e\,(\mathfrak q_i),
\]
then the representation of any element $\gamma$ of $\mathfrak R$ is determined uniquely by
\[
   \gamma=\gamma e=\gamma\varepsilon_1+\cdots+\gamma\varepsilon_r
   =\gamma_1+\cdots+\gamma_r,
\]
so that the \emph{component} $\gamma_i=\gamma_i\varepsilon_i$ is an element of $\mathfrak R_i$; at the same time it follows that $\mathfrak R_i=\mathfrak R\varepsilon_i$. The ``orthogonality relations'' give:
\[
   \gamma\delta=(\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)\Sic{220}
      (\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r)
   =\gamma_1\delta_1\varepsilon_1+\cdots+\gamma_r\delta_r\varepsilon_r.
\]
Thus $\gamma_i\delta_i$ is the $i$th component of the product, and likewise $\gamma_i+\delta_i$ the $i$th component of the sum. These facts also follow from the homomorphism from $\mathfrak R$ to $\mathfrak R_i$.

The ring $\mathfrak R_i$ \emph{contains a subfield isomorphic to} $\mathsf{P}$, \emph{namely} $\mathsf{P}_i=\mathsf{P}\varepsilon_i$, and has \emph{finite rank over} $\mathsf{P}_i$; this rank is \emph{equal to the rank} of $\mathfrak R_i$ \emph{as a} $\mathsf{P}$\emph{-module}. For every element $c$ of $\mathsf{P}$ satisfies $c\varepsilon_i\equiv ce\equiv c\,(\mathfrak q_i)$; thus $c\varepsilon_i\ne 0$ as soon as $c\ne0$, and the homomorphism between $\mathsf{P}$ and $\mathsf{P}_i$ is an isomorphism. Further, every linear dependence over $\mathsf{P}$ of elements of $\mathfrak R_i$ becomes one over $\mathsf{P}_i$ on multiplication by $\varepsilon_i$, and conversely---since $\mathsf{P}_i=\mathsf{P}\varepsilon_i$---every relation over $\mathsf{P}_i$ is at the same time a relation over $\mathsf{P}$, so the ranks over $\mathsf{P}$ and $\mathsf{P}_i$ agree.

3. \emph{Representation of extension rings as direct sums.} If $ \mathfrak R=\mathfrak R_1+\cdots+\mathfrak R_r $, then \emph{for} $\overline{\mathfrak R}$ \emph{we have a representation}: $ \overline{\mathfrak R}=\overline{\mathfrak R}_1+\cdots+\overline{\mathfrak R}_r $, where $\overline{\mathfrak R}_i$ denotes the extended ideal of $\mathfrak R_i$ in $\overline{\mathfrak R}$, and at the same time the \emph{ring generated by} $\mathfrak R_i$ \emph{in} $\overline{\mathfrak R}$. For from $(0)=\mathfrak q_1\cdots\mathfrak q_r$, multiplying by $\overline{\mathfrak R}$ gives the product representation $(\overline{0})=\overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_r$, where the $\overline{\mathfrak q}_i$ are thus again pairwise coprime. So we get a representation of $\overline{\mathfrak R}$ as a direct sum; and since the $i$th component of this representation is given by $ \overline{\mathfrak q}_1\cdots\overline{\mathfrak q}_{i-1}\, \overline{\mathfrak q}_{i+1}\cdots\overline{\mathfrak q}_r $, it is the extended ideal of $\mathfrak R_i$. But by \S~1, 3. this extended ideal is identical with the extension ring $\mathfrak R_i[\overline{\mathsf{P}}_i]$ formed from $\mathfrak R_i$ over $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\varepsilon_i$; so \emph{for extensions it is enough to extend the individual components}. In general, $\overline{\mathfrak R}_i$ will no longer be a primary ring.

4. \emph{Prime ideals of the first and second kind.} By 1., the residue class ring $\mathfrak R\,|\,\mathfrak p$ modulo any prime ideal distinct from the unit ideal is a field; it has a subfield isomorphic to $\mathsf{P}$, $ (\mathsf{P})=(\mathsf{P},\mathfrak p)\,|\,\mathfrak p\simeq \mathsf{P}\,|\,[\mathsf{P},\mathfrak p]\simeq \mathsf{P}$, since $\mathfrak p$ cannot contain a nonzero element of $\mathsf{P}$; thus $(\mathsf{P})$ consists of all and only the classes that can be represented by elements of $\mathsf{P}$\srcfn{1)}{Cf. the note to \S~1, 3. on the second isomorphism theorem.}. The rank of $\mathfrak R\,|\,\mathfrak p$ over $(\mathsf{P})$ is finite, so it is a finite algebraic extension field. According as this extension is of the first or second kind\srcfn{2)}{In Steinitz's familiar terminology: an algebraic extension is said to be of the first kind if each element is a zero of a prime function that splits into distinct linear factors in a suitable extension field, and of the second kind otherwise.}, $\mathfrak p$ is called a prime ideal of the first or second kind.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries \S~3. Completely reducible rings.\par}
\end{center}\nopagebreak[4]

1. The ring $\mR$ is called \emph{completely reducible} if all the primary components in the product representation of its zero ideal (\S~2, 2) are \emph{prime ideals}; or---\NFolio{31}{90}equivalently, by \S~2, 1. and 2.---if $\mR$ can be represented as a \emph{direct sum of finitely many fields}. A completely reducible ring is called \emph{completely reducible of the first kind} if \emph{all} its prime ideals are of the \emph{first kind} (\S~2, 4.); otherwise it is \emph{completely reducible of the second kind}.

If $\mathsf{P}$ is a perfect field, then there is only complete reducibility of the first kind; in particular, this is always the case for an algebraically closed field. In what follows let $\overline{\mathsf{P}}$ denote specifically the algebraically closed field obtained from $\mathsf{P}$; and let $\bR$ be $\mR[\overline{\mathsf{P}}]$.

2. \emph{Theorem. The ring $\mR$ is completely reducible of the first kind if and only if the extension ring $\bR=\mR[\overline{\mathsf{P}}]$, with $\overline{\mathsf{P}}$ algebraically closed, is completely reducible (of the first kind).}

The proof proceeds in three steps:

2 a. \emph{If $\bR$ is completely reducible---or, more generally, if any extension ring is---then $\mR$ is completely reducible (of the first or second kind).}\par For by hypothesis the zero ideal of $\bR$ can be represented as the least common multiple of prime ideals: $ (\overline{0})=[\bp_1,\ldots,\bp_s] $. Taking intersections gives a representation of the zero ideal in $\mR$: $ (0)=[[\mR,\bp_1],\ldots,[\mR,\bp_s]] $; but the ideals $[\mR,\bp_i]\Sic{221}$ are prime ideals by \S~1, 3.

2 b. \emph{If $\mR$ is completely reducible of the first kind, then $\bR$ is completely reducible (of the first kind); more generally, every intermediate ring between $\mR$ and $\bR$ is completely reducible of the first kind.}

Since by \S~2, 3 the representation of $\mR$ as a direct sum has a corresponding representation of $\bR$, in which each component $\bR_i$ is an extension ring $\mR_i[\overline{\mathsf{P}}_i]$---where $\overline{\mathsf{P}}_i$ is an extension field isomorphic to $\overline{\mathsf{P}}$ of the subfield $\mathsf{P}_i$ of the component $\mR_i$, that subfield being isomorphic to $\mathsf{P}$---we need consider only the \emph{individual} component $\mR_i$. We can therefore assume without loss of generality that $\mR$ is a \emph{field}, and indeed a \emph{finite extension field of the first kind over its subfield} $\mathsf{P}$. So $\mR$ is generated by adjoining \emph{a single} primitive element (of the first kind) to $\mathsf{P}$; in other words, $\mR$ is \emph{isomorphic to the residue class ring} $\mathsf{P}[x]\,|\,f(x)$, where $f(x)$ denotes \emph{a prime function of the first kind} in the polynomial domain $\mathsf{P}[x]$ in one indeterminate $x$. If $\Omega$ is an extension field of $\mathsf{P}$, then $\Omega[x]\,|\,f(x)$ is isomorphic to $\mR[\Omega]$; for when we pass from $\mathsf{P}[x]$ to $\Omega[x]$, the rank of the residue class ring stays the same---it is the degree of $f(x)$---so this is exactly the construction of the extension ring given in \S~1, 2. In $\Omega[x]$, $f(x)$ splits into pairwise coprime prime functions of the first kind, each of which generates a prime ideal in $\Omega[x]$; but this means that $\Omega[x]\,|\,f(x)$, and hence \emph{by the isomorphism} also $\mR[\Omega]$, is \emph{completely reducible of the first kind}. Since this holds for every extension field $\Omega$, and in particular for the algebraically closed $\overline{\mathsf{P}}$, this proves 2 b.

2 c. \emph{If $\mR$ is completely reducible of the second kind, then $\bR$ is not completely reducible.}

As in 2 b., it is enough to assume that $\mR$ is a \emph{field}, and indeed a \emph{finite extension field of the second kind} of $\mathsf{P}$. We have to show that in \NFolio{31}{91}the representation of $\bR$ as a direct sum of primary rings, at least \emph{one properly primary component} occurs. For this it suffices to find a nonzero element of $\bR$ with a power that vanishes. For if $\bar\beta\ne0$, at least \emph{one} component satisfies $\bar\beta_\lambda\ne0$; if $\bar\beta^\sigma=0$, then $\bar\beta_\lambda^\sigma=0$ (\S~2, 2., homomorphism from $\bR$ to $\bR_\lambda$); and so $\bR_\lambda$ is not a field.

Let $\gamma$ be an element of the second kind in $\mR$, of exponent $f\geqq 1$; let $ F(\gamma)=\gamma^{kp^f}+c_1\gamma^{(k-1)p^f}+\cdots+c_k=0 $ be the equation of lowest degree that $\gamma$ satisfies over $\mathsf{P}$, where $p$ denotes the \protect\Example{6}characteristic of $\mathsf{P}$; so the elements $ e,\gamma,\gamma^2,\ldots,\gamma^{kp^f-1} $ of $\mR$ are linearly independent over $\mathsf{P}$ and hence, by the definition of equality, remain linearly independent in $\bR$ over $\overline{\mathsf{P}}$. If we now set $ G(\gamma)=\gamma^{kp^{f-1}}+\sqrt[p]{c_1}\,\gamma^{(k-1)p^{f-1}}+\cdots+\sqrt[p]{c_k} $, then $G(\gamma)$ is a \emph{nonzero} element of $\bR$; for since $p>1$ and $f\geqq1$, $kp^{f-1}$ is always less than $kp^f$; so there can be no dependence among the powers of $\gamma$ that occur in $G(\gamma)$. But $(G(\gamma))^p$ equals $F(\gamma)$ and so vanishes; this proves 2 c.

From 2 a. and 2 c. it follows that the complete reducibility (of the first kind) of $\bR$ implies the complete reducibility of the first kind of $\mR$; 2 b. gives the converse; and so the \emph{theorem} in 2 is \emph{proved}.

3. \emph{Corollary. If $\mR$ is completely reducible of the first kind, then $\bR$ is a direct sum of rings of rank one, that is, of fields isomorphic to $\overline{\mathsf{P}}$. Such a decomposition into rings of rank one already exists in a ring $\mR[\Omega]$, where $\Omega$ is a finite extension field of $\mathsf{P}$.}

For by 2 b., $\bR$ is a direct sum of \emph{fields} which, as finite extensions of subfields isomorphic to $\overline{\mathsf{P}}$ (\S~2, 2.)---since $\overline{\mathsf{P}}$ is algebraically closed---coincide with those subfields. Thus we have
\[
        \bR=\overline{\mathsf{P}}\bar\varepsilon_1+\cdots+\overline{\mathsf{P}}\bar\varepsilon_n,
        \qquad e=\bar \varepsilon_1+\cdots+\bar \varepsilon_n;
\]
the components $\bar\varepsilon_\lambda$ of $e$ at the same time form a (linearly independent) module basis of $\bR$.

If we express the $\bar\varepsilon_\lambda$ as in \S~1, 2, as linear combinations of the $\gamma$ in $\mR$ with coefficients in $\overline{\mathsf{P}}$, then the full set of coefficients determines a \emph{finite} extension field $\Omega$ of $\mathsf{P}$; so the $\bar\varepsilon_\lambda$ belong to $\mR[\Omega]$, and \NFolio{31}{92}since they form a module basis we have: $ \mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n $. Thus we already have a decomposition into rings of rank one in $\mR[\Omega]$, and in every intermediate ring between $\mR[\Omega]$ and $\bR$ the indecomposable components arise as extension rings of $\Omega\bar\varepsilon_\lambda$\srcfn{1)}{We can characterize the smallest such extension field $\Omega$ as the compositum of the Galois extensions determined by the components $\mR_i=\mR\varepsilon_i$ of $\mR$. Choose $f_i(x)$ as in 2 b., so that in each case $\mathsf{P}[x]\,|\,f_i(x)$ is isomorphic to the component $\mR_i$; let $\Omega^{(i)}$ be the Galois extension field in $\overline{\mathsf{P}}$ just large enough to split $f_i(x)$ into linear factors; and let $\Omega$ be the compositum of all the $\Omega^{(i)}$. The splitting of $f_i(x)$ into linear factors corresponds to a representation of $\Omega^{(i)}[x]\,|\,f_i(x)$ as a direct sum of fields of rank one; and $\Omega^{(i)}$ is the smallest extension field in which this is possible. So by the isomorphism the same holds for $\mR_i[\Omega^{(i)}\varepsilon_i]$, and hence for $\mR[\Omega]$.}.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries \S~4. Matrix representation,\par}
{\bfseries traces and discriminants for rings of finite rank.\par}
\end{center}\nopagebreak[4]

In this section and the next, the hypotheses on the underlying ring will be a little more general than before, so as to include orders in number fields and function fields as well. The point is to give a general and uniform formulation of things that are essentially known.

\emph{Hypothesis:} Let $\mR$ be an extension ring of a ring $\Sigma$ without zero divisors; let the identity element of $\mR$ already lie in $\Sigma$. Every $\Sigma$-module in $\mR$---in particular $\mR$ itself---is to have at least one finite module basis consisting of elements linearly independent over $\Sigma$. --- If $\alpha_1,\ldots,\alpha_s$ is a linearly independent module basis, then $\beta_1,\ldots,\beta_s$ is also a linearly independent module basis of the same $\Sigma$-module if and only if the determinant of the change of basis is a unit in $\Sigma$.

The hypothesis is obviously satisfied for the rings of finite rank considered so far, where $\Sigma$ is the field $\mathsf{P}$. It is also satisfied for orders in number fields and function fields, where $\Sigma$ is the ring of rational integers or the functional domain\srcfn{2)}{Cf. Idealtheorie, \S~3.}.

1. \emph{Matrix rings homomorphic to $\mR$.} Let $\alpha_1,\ldots,\alpha_s$ be a (linearly independent) $\Sigma$-module basis of the ideal $\ma$, and let $\gamma$ be an arbitrary element of $\mR$. Then $\gamma\alpha_i$ also belongs to $\ma$, so we have equations with coefficients in $\Sigma$\srcfn{3)}{Elements of $\Sigma$ are denoted by Latin letters.}:
\[
\gamma\alpha_i=c_{1i}\alpha_1+\cdots+c_{si}\alpha_s,
\qquad (i=1,\ldots,s),
\]
or in matrix form, with $(\tau_1,\ldots,\tau_s)$ denoting in each case the one-row matrix made up of these elements:
\[
(\gamma\alpha_1,\ldots,\gamma\alpha_s)
=(\alpha_1,\ldots,\alpha_s)
\begin{pmatrix}
 c_{11}&\cdots&c_{1s}\\
 \vdots&&\vdots\\
 c_{s1}&\cdots&c_{ss}
\end{pmatrix}
=(\alpha_1,\ldots,\alpha_s)C.
\]

\emph{As $\gamma$ runs through all elements of $\mR$, the matrices $C$ assigned by means of the basis $\alpha_i$ form a homomorphic ring $R_\alpha$; $R_\alpha$ is isomorphic to the residue class ring $\mR\,|\,((0):\ma)$, where $(0):\ma$ denotes the ideal quotient of the zero ideal by $\ma$.} \NFolio{31}{93}For the difference $\beta-\gamma$ is obviously assigned $B-C$; the same holds for the product. For we have:
\[
(\beta\gamma\alpha_1,\ldots,\beta\gamma\alpha_s)
=(\beta\alpha_1,\ldots,\beta\alpha_s)C
=(\alpha_1,\ldots,\alpha_s)BC\srcfnmark{1)}.
\]
\srcfntext{1)}{\hypertarget{en-p31-p93-n1}{}The notation has been arranged so that it still works for noncommutative rings $\mR$ in which $\Sigma$ is assumed to commute with every element.} In particular, the elements $c$ of $\Sigma$ are assigned the diagonal matrices $cE$, where $E$ denotes the matrix corresponding to the identity element $e$, $(\begin{smallmatrix}e&&\\&\ddots&\\&&e\end{smallmatrix})$. Moreover, since all and only those elements $\gamma$ for which $\gamma\ma$ is the zero ideal are assigned the zero matrix, we get the stated isomorphism.

\emph{A basis $\bar\alpha$ of $\ma$ gives a matrix ring isomorphic to $R_\alpha$ and, more precisely, equivalent to it, $R_{\bar\alpha}=P^{-1}R_\alpha P$.} Let $\bar\alpha_1,\ldots,\bar\alpha_s$ be another (linearly independent) $\Sigma$-module basis, so $ (\bar\alpha_1,\ldots,\bar\alpha_s)=(\alpha_1,\ldots,\alpha_s)P $, where the determinant of the matrix $P$ is a unit in $\Sigma$. Thus:
\[
(\gamma\bar\alpha_1,\ldots,\gamma\bar\alpha_s)
=(\alpha_1,\ldots,\alpha_s)CP
=(\bar \alpha_1,\ldots,\bar \alpha_s)P^{-1}CP\text{\textsuperscript{\hyperlink{en-p31-p93-n1}{1)}}},
\]
that is, $R_{\bar\alpha}=P^{-1}R_\alpha P$.

2. \emph{Ideal classes and representation classes.} Two ideals $\ma$ and $\mb$ of $\mR$ belong to \emph{the same ideal class} if---\emph{viewed as} $\mR$\emph{-modules}---they are \emph{isomorphic}; that is, if their elements can be put in one-to-one correspondence so that differences and multiplication by the same element of $\mR$ correspond, so that $\alpha\simeq\beta$ always implies $\gamma\alpha\simeq\gamma\beta$ for arbitrary $\gamma$ in $\mR$.

Two rings $R_\alpha$ and $R_{\bar\alpha}$ produced by matrix representation as in 1 belong to \emph{the same representation class} if they are \emph{equivalent}, that is, if there is a (unimodular) matrix $P$ such that $R_{\bar\alpha}=P^{-1}R_\alpha P$\srcfn{2)}{The question, settled in special cases, of whether \emph{every} homomorphic matrix ring can be produced from an ideal of $\mR$ as in 1---possibly allowing linearly dependent bases---is not taken up here. By definition the representation classes consist only of matrix rings produced from ideals of $\mR$ as in 1.}.

\emph{Ideal classes and representation classes correspond one-to-one.} In 1 we showed that different module bases of one and the same ideal produce rings $R_\alpha$, $R_{\bar\alpha}$ that belong to the same representation class; but different ideals $\ma$, $\mb$ in the same ideal class also produce rings in the same representation class. For let $\beta_1,\ldots,\beta_s$ be the basis of $\mb$ that corresponds under the isomorphism to the basis $\alpha_1,\ldots,\alpha_s$ of $\ma$; then $\gamma\alpha_i$ and $\gamma\beta_i$ correspond, and so do $c_{1i}\alpha_1+\cdots+c_{si}\alpha_s$ and $c_{1i}\beta_1+\cdots+c_{si}\beta_s$; so the rings $R_\alpha$ and $R_\beta$ are identical.

Conversely, if $R_\alpha$ and $R_{\bar\beta}$ belong to the same representation class, so that $R_{\bar\beta}=P^{-1}R_\alpha P$---where the $\alpha_i$ form a basis of $\ma$ and the $\bar\beta_i$ a basis of $\mb$---then $ (\beta_1,\ldots,\beta_s)=(\bar\beta_1,\ldots,\bar\beta_s)P^{-1} $ also gives a basis of $\mb$, and $R_\beta=PR_{\bar\beta}P^{-1}=R_\alpha$. If, then, we assign to each element $\alpha=c_1\alpha_1+\cdots+c_s\alpha_s$ of $\ma$ the element $\beta=c_1\beta_1+\cdots+c_s\beta_s$ of $\mb$, the correspondence is one-to-one, and sums and differences correspond. But it follows further from $R_\alpha=R_\beta$ that $\gamma\alpha_i$ \NFolio{31}{94}and $\gamma\beta_i$ correspond, since they can be expressed by the same linear forms in the $\alpha_i$ and in the $\beta_i$, respectively; so in general $\gamma\alpha$ and $\gamma\beta$ correspond; the ideals $\ma$ and $\mb$ belong to the same ideal class. The class of the unit ideal is called the \emph{principal class}; thus every basis of $\mR$ gives the principal class as its representation class.

3. \emph{Trace of an element with respect to a class.} Let $C$ be the matrix assigned in $R_\alpha$ to the element $\gamma$ of $\mR$; passing from $R_\alpha$ to $R_{\bar\alpha}$ shows that the determinant $|C|$, and more generally $|tE-C|$, where $t$ denotes an indeterminate, is an invariant of the representation class. By 2 it is thus at the same time an invariant of the ideal class, or a \emph{class invariant}, as we will call it for short. So the individual coefficients of the powers of $t$ in $|tE-C|$ are class invariants; in particular, the coefficient of $(-t^{s-1})$ will be called the \emph{trace of $\gamma$ with respect to the class}; in symbols: $S_{(\ma)}(\gamma)=c_{11}+c_{22}+\cdots+c_{ss}$. The coefficient free of $t$, $\pm|C|$, is called the \emph{norm} of $\gamma$ with respect to the class.

\emph{The traces $S_{(\ma)}(\gamma)$ with respect to a fixed class $(\ma)$ form a $\Sigma$-module, and $\mR$---viewed as a $\Sigma$-module---maps homomorphically onto it.} For the ring homomorphism from $\mR$ to $R_\alpha$ proved in 1 gives: $(\beta-\gamma)\sim(B-C)$ and $c\beta\sim cEB=cB$. It follows for the traces that $S_{(\ma)}(\beta-\gamma)=S_{(\ma)}(\beta)-S_{(\ma)}(\gamma)$ and $S_{(\ma)}(c\beta)=cS_{(\ma)}(\beta)$, so the traces form a module and the map is a homomorphism.

\emph{Remark: If $\mR$ is a ring without zero divisors, the trace of an element is defined independently of the class; so we can speak simply of the trace; the same holds for the norm.} For in a ring without zero divisors every ideal (other than the zero ideal) has the rank of the ring; thus every basis of an ideal is also a basis of the unit ideal in the quotient field. So all traces and norms are at the same time produced by the unit ideal in the quotient field and are therefore independent of the class in $\mR$.

4. \emph{Discriminant of an ideal with respect to a class.} It is not the discriminant itself but only the principal ideal it generates in $\Sigma$ that will turn out to be an invariant of the ideal and the class.

For let $\varrho_1,\ldots,\varrho_r$ and $\bar\varrho_1,\ldots,\bar\varrho_r$ be two (linearly independent) $\Sigma$-module bases of an ideal $\mathfrak r$ of $\mR$. The \emph{determinants} $|S_{(\ma)}(\varrho_i\varrho_k)|$ and $|S_{(\ma)}(\bar\varrho_i\bar\varrho_k)|$ \emph{differ only by the square of a unit of} $\Sigma$ \emph{as a factor}. For this holds for the two determinants $|(\varrho_i\varrho_k)|$ and $|(\bar\varrho_i\bar\varrho_k)|$, which differ by the square of the determinant of the change of basis from $\varrho$ to $\bar\varrho$. Since the map of modules proved in 3 is a homomorphism, the same linear relations hold between $S_{(\ma)}(\varrho_i\varrho_k)$ and $S_{(\ma)}(\bar\varrho_i\bar\varrho_k)$ as between $\varrho_i\varrho_k$ and $\bar\varrho_i\bar\varrho_k$; so under the cogredient transformation the determinant picks up the same factor.

We call any determinant $|S_{(\ma)}(\varrho_i\varrho_k)|$ a \emph{discriminant of $\mathfrak r$ with respect to the class $(\ma)$}, determined up to the square of a unit; and the principal ideal it generates in $\Sigma$ the \emph{discriminant ideal}.

\emph{Remark: If $\mR$ is a ring without zero divisors, the discriminant of an ideal is independent of the class chosen.}

For by 3 this independence holds for every entry of the determinant.

\par\Needspace{5.8\baselineskip}\begin{center}
{\bfseries \S~5. Direct sums of the classes.\par}
\end{center}\nopagebreak[4]

1. \emph{Direct sum of the ideal class or representation class.} If the ideal $\ma$ is a direct sum, $\ma=\mb+\mc$, then the isomorphism shows that \NFolio{31}{95}every ideal $\bar\ma$ in the class is a direct sum, $\bar\ma=\bar\mb+\bar\mc$. Here $\bar\mb$ is isomorphic to $\mb$ and $\bar\mc$ to $\mc$, with the ideals viewed as $\mR$-modules; so we can speak of the \emph{direct sum of the ideal class} and of the \emph{component classes}.

If a ring $R_\alpha$ in a representation class is a direct sum of subrings that are also ideals of $R_\alpha$, the isomorphism shows that the same holds for every ring $R_{\bar\alpha}$ in the representation class, and that the components are equivalent rings. So we can speak of the \emph{direct sum of the representation class} and of the \emph{component classes}.

\emph{The direct sum of the ideal class corresponds to the direct sum of the representation class; in this sense we will speak of the direct sum of the class}\srcfn{1)}{We will again not go into the question of how far all direct sums of representation classes can be produced by direct sums of ideal classes.}. Let $\beta_1,\ldots,\beta_l$ be a basis of $\mb$ and $\gamma_1,\ldots,\gamma_m$ a basis of $\mc$; since the sum is direct, the $\beta$ and $\gamma$ together form a (linearly independent) basis $\alpha$ of $\ma$. If $R_\alpha$ is the matrix ring produced by means of this basis, the matrix assigned to an arbitrary element $\delta$ of $\mR$ in $R_\alpha$ has the form $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$. So if we define $R^{(\beta)}$ as the system of all matrices $(\begin{smallmatrix}D^{(\beta)}&0\\0&0\end{smallmatrix})$ and define $R^{(\gamma)}$ in the same way, we have to show that $R^{(\beta)}$ and $R^{(\gamma)}$ form subrings of $R_\alpha$, and that $R_\alpha$ is the \emph{direct sum of these}; at the same time, $R^{(\beta)}$ and $R^{(\gamma)}$ will be \emph{isomorphic} to the rings $R_\beta$ and $R_\gamma\Sic{223}$ produced from $\mb$ and $\mc$, respectively.

For under the homomorphism $R^{(\beta)}$ corresponds to all the elements $\delta$ of $\mR$ for which $\delta\mc$ vanishes, that is, to the elements of the ideal quotient $(0):\mc$; so by the homomorphism $R^{(\beta)}$ is an ideal of $R_\alpha$, and the same holds for $R^{(\gamma)}$. The ring $R_\alpha$ is the sum of these ideals, and the sum is direct since the product $R^{(\beta)}R^{(\gamma)}$ of the two rings vanishes. Finally, assigning the matrix $D^{(\beta)}$ to the matrix containing $D^{(\beta)}$ and zeros\Sic{224} in $R^{(\beta)}$ gives an isomorphism between $R^{(\beta)}$ and $R_\beta\Sic{225}$; in this sense the component classes $(\mb)$ and $(\mc)$ of the ideal class of $\ma$ correspond to the component classes of $R_\alpha$.

2. \emph{How trace and discriminant behave under direct sums of classes.} If $\ma=\mb+\mc$ and we use the matrix $(\begin{smallmatrix}D^{(\beta)}&0\\0&D^{(\gamma)}\end{smallmatrix})$ to find the trace $S_{(\ma)}(\delta)$, then, taking 1 into account, we can read off:

\emph{The trace of an element taken with respect to a class is the sum of the traces taken with respect to the component classes.}

Since the product $\mb\mc$ vanishes, we also read off:

\leavevmode \emph{\NFolio{31}{96}If $\beta$ belongs to $\mb$, then $S_{(\ma)}(\beta)=S_{(\mb)}(\beta)$; the trace of $\beta$ taken with respect to the class $(\ma)$ is equal to the trace taken with respect to the class $(\mb)$.}

Together with \S~4, 4, this gives:

\emph{The discriminant ideal of the component ideal $\mb$, taken with respect to the class $(\ma)$, is equal to the discriminant ideal of $\mb$ taken with respect to the component class $(\mb)$.}

Finally:

\emph{The discriminant ideal of $\ma$, taken with respect to the class $(\ma)$, is equal to the product of the discriminant ideals of the components, taken with respect to the component classes.} For if we use the basis of $\beta,\gamma$ corresponding to the direct sum both to form the discriminant and to form the trace, then a basis of the discriminant ideal of $\ma$ taken with respect to $(\ma)$ is given by
\[
\left|
\begin{array}{cc}
S_{(\ma)}(\beta_i\beta_k)&0\\
0&S_{(\ma)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
=
\left|
\begin{array}{cc}
S_{(\mb)}(\beta_i\beta_k)&0\\
0&S_{(\mc)}(\gamma_\mu\gamma_\nu)
\end{array}
\right|
\quad
\left(
\begin{matrix}
 i,k=1,\ldots,l\\
\mu,\nu=1,\ldots,m
\end{matrix}
\right).
\]

3. \emph{Passing to extension rings.} Let $\overline{\Sigma}$ be an extension ring without zero divisors of $\Sigma$ such that the intersection of $\mR$ and $\overline{\Sigma}$ is $\Sigma$; let the extension ring $\bR=\mR[\overline{\Sigma}]$ formed by adjoining $\overline{\Sigma}$ be defined as a ring of the same rank, as in \S~1, 2.

\emph{If $\ma$ and $\mathfrak r$ are ideals of $\mR$ and $\bar\ma$ and $\bar{\mathfrak r}$ are their extended ideals in $\bR$, then the discriminant ideal of $\bar{\mathfrak r}$ taken with respect to $(\bar\ma)$ is also the extended ideal in $\overline{\Sigma}$ of the discriminant ideal of $\mathfrak r$ taken with respect to $(\ma)$.} For since every basis of $\ma$ or $\mathfrak r$ is also a $\overline{\Sigma}$-module basis of $\bar\ma$ or $\bar{\mathfrak r}$, we can use a basis of $\ma$ and one of $\mathfrak r$ to form the discriminant of $\bar{\mathfrak r}$ with respect to $(\bar\ma)$. In particular, the discriminant ideal of $\bR$ with respect to the principal class $(\bR)$ is thus the extended ideal of that of $\mR$ with respect to the principal class $(\mR)$; we will call the ideal so defined in $\Sigma$, or in $\overline{\Sigma}$, simply the \emph{discriminant ideal of the ring}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~6. Discriminant criterion for complete reducibility of the first kind.}
\end{center}\nopagebreak[4]

From now on let $\mR$ \emph{again be an extension ring of a field} $\mathsf{P}$, and let $\overline{\mathsf{P}}$ be an \emph{extension field} of $\mathsf{P}$. The necessary and sufficient condition for complete reducibility of the first kind will turn out to be that the discriminant does not vanish. By \S~5, 3 we can find the discriminant ideal of $\mR$ by means of the extension ring $\bR=\mR[\overline{\mathsf{P}}]$; and by \S~5, 2 we need consider only the primary rings that make up $\bR$ additively. So we will first consider discriminant ideals of primary rings.

1. \emph{Special $\mathsf{P}$-module bases.} If $\ma$ and $\mt$ are ideals of $\mR$ and $\ma$ is \emph{divisible by} $\mt$, then \emph{every basis} $\alpha_1,\ldots,\alpha_s$ \emph{of} $\ma$ can be \emph{completed}, by adding elements $\tau_{s+1},\ldots,\tau_t$, \emph{to a} (linearly independent) \emph{module basis of} $\mt$\srcfn{1)}{The matrix representation of an arbitrary element $\gamma$ given by this basis then has the form $(\begin{smallmatrix}C_{\alpha}&0\\ C_1&C_2\end{smallmatrix})$, and conversely, from such a matrix representation given by $\mt$ it follows that there is a multiple $\ma$ of $\mt$. Since in the completely reducible case the indecomposable components have no ideal other than the zero ideal and the unit ideal, no such representation can occur in the representation class of these component ideals. If we also take into account the connection given in \S~5, 1 between direct sums of classes, we \emph{arrive at the definition of complete reducibility usual in the literature}.}. This follows at once from the assumption of finite rank over the field $\mathsf{P}$.

Now assume that $\mR$ is a \emph{primary ring}; let $\mpideal$ be the prime ideal associated with the zero ideal, and $\varrho$ the exponent; so $\mpideal^{\varrho}=(0)$; $\mpideal^{\varrho-1}\ne(0)$. Then we get a special $\mathsf{P}$-module basis \NFolio{31}{97}of $\mR$ by successively completing a basis of $\mpideal^{\varrho-1}$ to a basis of $\mpideal^{\varrho-2}$, and in general one of $\mpideal^{\lambda}$ to a basis of $\mpideal^{\lambda-1}$, counting $\mR$ as $\mpideal^0$. With such a basis we can show:

If $\mR$ \emph{is a primary ring, the trace taken with respect to the principal class} (\S~4, 2.) \emph{of every element divisible by the associated prime ideal} $\mpideal$ \emph{vanishes}. For let $\pi_{0,1},\ldots,\pi_{0,i_0};\ \pi_{1,1},\ldots,\pi_{1,i_1};\ \ldots;\ \pi_{\varrho-1,1},\ldots,\pi_{\varrho-1,i_{\varrho-1}}$ be such a special $\mathsf{P}$-module basis with $\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda}),\ \not\equiv0\;(\mpideal^{\lambda+1})$. From $\pi\equiv0\;(\mpideal)$ it follows that $\pi\pi_{\lambda,j}\equiv0\;(\mpideal^{\lambda+1})$; so the matrix assigned to $\pi$ by this basis has nothing but zeros on the diagonal; the trace of $\pi$ vanishes.

2. \emph{Discriminant ideals of primary rings with an algebraically closed subring $\mathsf{P}$.} If the zero ideal of $\mR$ \emph{is a prime ideal} and $\mathsf{P}$ is algebraically closed, then $\mR$ has rank one and so is identical with $\mathsf{P}$ (\S~3, 3.); we can take the identity element $e$ as a module basis. But then we have: $S_{(\mR)}(e^2)=S_{(\mR)}(e)=e$; the \emph{discriminant ideal is the unit ideal}.

We can also show that the \emph{discriminant ideal of a properly primary ring} with an algebraically closed subring $\mathsf{P}$ \emph{is the zero ideal}. If we take the special module basis given in 1 for $\mR$---or merely complete any basis of $\mpideal$ to a basis of $\mR$---then $i_0$ is one, since the residue class ring $\mR\,|\,\mpideal$ is a ring of rank one; for $\pi_{0,1}$ we can take, for example, the identity element $e$. But then all basis products other than $e^2$ are divisible by $\mpideal$, and their trace taken with respect to the principal class vanishes. So the discriminant vanishes as well: it is a determinant with at least two rows---$\mR$ was assumed to be properly primary, so it must have at least one basis element other than $e$---in which all entries other than $S_{(\mR)}(e^2)$ vanish.

3. \emph{Theorem. A ring $\mR$ of finite rank over a subfield $\mathsf{P}$ is completely reducible of the first kind if and only if its discriminant ideal is the unit ideal in $\mathsf{P}$---in other words, if the discriminant, determined up to the square of a unit, is nonzero.}

By the theorem of \S~3, 2, complete reducibility of the first kind means that the extension ring $\bR=\mR[\overline{\mathsf{P}}]$ is completely reducible, that is, that its indecomposable components are fields isomorphic to $\overline{\mathsf{P}}$. By \S~5, 3 the discriminant ideals of $\mR$ and $\bR$ are both the zero ideal or both the \NFolio{31}{98}unit ideal, and by \S~5, 2 the discriminant ideal of $\bR$ is the product of the discriminant ideals of the components taken with respect to those components. But these individual discriminant ideals come from the ones considered in 2---where the components occur as rings in their own right and not as ideals of $\bR$---by replacing in each case the field $\overline{\mathsf{P}}_i=\overline{\mathsf{P}}\bar\varepsilon_i$, isomorphic to $\overline{\mathsf{P}}$, by $\overline{\mathsf{P}}$ itself. It follows that if $\bR$ is completely reducible, the discriminant ideal of $\bR$, as a product of unit ideals, is itself the unit ideal, whereas if $\bR$ is not completely reducible, the discriminant ideal of at least one component is the zero ideal, so the discriminant ideal of $\bR$ is the zero ideal too. This proves the theorem.

4. \emph{Expression of trace, norm, and discriminant in terms of conjugate elements in the case of complete reducibility of the first kind.} In the case of complete reducibility of the first kind, let $\mR[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n$ be a representation as in \S~3, 3 as a direct sum of rings of rank one---that is, of fields isomorphic to $\Omega$---and let $\Omega$ be the smallest extension field in which such a representation is possible. The $n$ components of $\mR$ are then given by $K_i\bar\varepsilon_i$, where each $K_i$ is a subfield of $\Omega$ and $\mR$ maps homomorphically onto $K_i$; we want to express the trace, norm, and discriminant (with respect to the principal class) in terms of \emph{elements of} $K_i$.

If we take $\bar\varepsilon_1,\ldots,\bar\varepsilon_n$ as a module basis, then each element $\gamma=c_1\bar\varepsilon_1+\cdots+c_n\bar\varepsilon_n$ is assigned the matrix $\left(\begin{smallmatrix}c_1&&0\\&\ddots&\\0&&c_n\end{smallmatrix}\right)$, and $c_\lambda$ is an element of $K_\lambda$ when $\gamma$ is an element of $\mR$. Thus we get $S(\gamma)=c_1+\cdots+c_n,\ N(\gamma)=c_1\cdots c_n$, where, with respect to the principal class, $S(\gamma)$ denotes the trace and $N(\gamma)$ the norm.

Further, if $\alpha_1,\ldots,\alpha_n$ is a module basis of $\mR$ made up of elements of $\mR$, we are to express the discriminant $|S(\alpha_i\alpha_k)|$ in terms of elements of all the $K_\lambda$. Let $\alpha_i=a_i^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}\bar\varepsilon_n$, so that $\alpha_i\alpha_k=a_i^{(1)}a_k^{(1)}\bar\varepsilon_1+\cdots+a_i^{(n)}a_k^{(n)}\bar\varepsilon_n$ and $S(\alpha_i\alpha_k)=a_i^{(1)}a_k^{(1)}+\cdots+a_i^{(n)}a_k^{(n)}$. Then:
\[
\left|S(\alpha_i\alpha_k)\right|
=
\left|\sum_{\lambda}a_i^{(\lambda)}a_k^{(\lambda)}\right|
=
\left|
\begin{matrix}
 a_1^{(1)}&\cdots&a_n^{(1)}\\
 \vdots&&\vdots\\
 a_1^{(n)}&\cdots&a_n^{(n)}
\end{matrix}
\right|^2\Sic{226}.
\]

If in particular $\mR$ \emph{is itself a field}, and so an extension field of the first kind of the subfield $\mathsf{P}$, then the homomorphism from $\mR$ to $K_i$ becomes an \emph{isomorphism} in which the elements of $\mathsf{P}$ correspond to themselves---for the component of $\mathsf{P}$ is given by $\mathsf{P}\bar\varepsilon_i\Sic{227}$. So the $K_i$---since they all lie in the common containing field $\Omega$---are conjugate fields over $\mathsf{P}$; and the $n$ isomorphisms are all distinct from one another, as the determinant expression above for the nonzero discriminant $|S(\alpha_i\alpha_k)|$ shows.

\leavevmode \emph{\NFolio{31}{99}So if $\mR$ is a field, the representation as a direct sum in $K_1,\ldots,K_n$ gives the $n$ conjugate extension fields, lying in the Galois extension field and isomorphic to $\mR$, of the $n$th degree over $\mathsf{P}$. The expression of \protect\Example{95}trace, \protect\Example{68}norm, and discriminant becomes the familiar expression in terms of conjugate elements.} Let us point out once more that $\mR$ is assumed only to be a field equivalent to the $K_i$, not a field lying in the Galois extension field $\Omega$\srcfn{1)}{Cf. the last note to \S~1, 2.}.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~7. The discriminant theorem for the orders of an algebraic number}\\
\textbf{or function field.}
\end{center}\nopagebreak[4]

1. The number fields and function fields we are considering---where algebraic functions of more than one indeterminate and algebraic functions with integer coefficients involve extending the functional domain---all fall under the following type of field, with its integral elements specified\srcfn{2)}{Idealtheorie, \S~3, 3 and 4.}:

Let $\mH$ be a \emph{principal ideal ring without zero divisors} and \emph{with identity element} (the ring of rational integers, the polynomial domain in one indeterminate with coefficients in a field, the functional domain), and let $\mathfrak{K}$ be its \emph{quotient field}; let $\mL$ be a \emph{finite extension of the first kind} of $\mathfrak{K}$, and let $\mS$ be the \emph{ring of all quantities integral over $\mH$} in $\mL$\srcfn{3)}{For the definition of quantities integral over a ring, cf. Idealtheorie, \S~1, 3.}. \emph{Every subring of $\mS$ that contains $\mH$ is called an order; $\mS$ itself is called the principal order.}

Every $\mH$-module in $\mS$, in particular every ideal of an order and the order itself, has a \emph{linearly independent module basis} over $\mH$\srcfn{4)}{Idealtheorie, \S~3, 1.}. If $\mL$ is of degree $n$ over $\mathfrak{K}$, it is enough to restrict ourselves to orders of rank $n$ over $\mH$, since every order of lower rank generates, by taking quotients, an intermediate field between $\mathfrak{K}$ and $\mL$ of degree equal to that rank, for which all the hypotheses still hold.

Thus every \emph{order} $\mT$ is a ring for which the \emph{more general hypotheses} of \S~4 and \S~5 \emph{hold}, and in fact a ring without zero divisors; so the \emph{discriminant} $D_\mT$ \emph{of the order} is \emph{uniquely defined} up to the square of a unit of $\mH$ as a factor. This discriminant is at the same time identical, up to a unit of $\mathfrak{K}$ as a factor, with the discriminant of the field $\mL$ viewed as a $\mathfrak{K}$-module, and so it is \emph{nonzero}, since $\mL$ was assumed to be an extension of the first kind (\S~6, 3.). The discriminant can also be expressed as in \S~6, 4, by the square of the determinant of the conjugates of the basis elements.

The ideal theory of $\mT$ is given by the theorem\srcfn{5)}{Idealtheorie, \S~7, 3.}: \emph{In $\mT$ every ideal other than the zero ideal can be represented uniquely as a product of finitely many pairwise coprime primary ideals whose associated prime ideals have no proper divisor other than the unit ideal.}

2. \emph{Passing from the order to rings of finite rank over a field.} Let $p$ be a prime element of $\mH$, so that the principal ideal it generates in $\mH$ is a prime ideal other than the zero ideal and the \NFolio{31}{100}unit ideal, namely $\mH p$ in $\mH$; likewise let $\mT p$ denote the principal ideal generated by $p$ in $\mT$\srcfn{1)}{From now on this notation for principal ideals will be used so as to indicate at the same time the ring in which they are being considered.}. \emph{The residue class ring $\mR=\mT\,|\,\mT p$ is a ring of rank $n$ over a subfield $\mathsf{P}$ isomorphic to the field $\mH\,|\,\mH p$; $\mT$ maps homomorphically onto $\mT\,|\,\mT p$.} The homomorphism $\mT\sim\mT\,|\,\mT p$ holds generally for every residue class ring; that $\mR$ contains a subfield isomorphic to $\mH\,|\,\mH p$, namely $\mathsf{P}$, follows from the second isomorphism theorem\srcfn{2)}{Cf. the last note to \S~1.}; for the subring $(\mH,\mT p)\,|\,\mT p$ is isomorphic to $\mH\,|\,[\mH,\mT p]=\mH\,|\,\mH p$. Finally, $\mR$ also has rank $n$ over $\mathsf{P}$. For take, say, a linearly independent module basis $\alpha_1,\ldots,\alpha_n$ of $\mT$ over $\mH$, and let $(\alpha_1),\ldots,(\alpha_n)$ be the residue classes determined by the elements $\alpha_i$ modulo $\mT p$. Then every linear dependence over $\mathsf{P}$ among the $(\alpha_i)$ arises under the homomorphism from a congruence: $c_1\alpha_1+\cdots+c_n\alpha_n\equiv0\;(\mT p)$, and hence from a relation: $c_1\alpha_1+\cdots+c_n\alpha_n=p\gamma$, where $\gamma$ is an element of $\mT$. But since $\gamma$ can be expressed in the basis of the $\alpha_i$, and this expression is unique, every $c_i$ must be divisible by $p$, so that the element $(c_i)$ of $\mathsf{P}$ vanishes. This proves that the $(\alpha_i)$ are linearly independent over $\mathsf{P}$.

\emph{Under the homomorphism the discriminant $D_\mT$ of $\mT$ passes into the discriminant of $\mR$, and the ideal decomposition of $\mT p$ into the decomposition of the zero ideal of $\mR$.} For by the linear independence of the $(\alpha_i)$ just proved, we can use this basis to form the discriminant of $\mR$ as $|S((\alpha_i)(\alpha_k))|$; so under the homomorphism it comes from the discriminant $|S(\alpha_i\alpha_k)|$ of $\mT$ formed using the basis of the $\alpha_i$. Here the trace is defined using the matrix representation, not the expression in terms of conjugate elements, which holds for $\mT$ but need not hold for $\mR$; so the trace, and with it the discriminant, is formed from ring elements by ring operations.

If $\mT p=\mq_1\cdots\mq_r=[\mq_1,\ldots,\mq_r]$ is the representation of $\mT p$ in $\mT$, then under the homomorphism it passes into $(0)=[(\mq_1),\ldots,(\mq_r)]$ in $\mR$. By the first isomorphism theorem\srcfn{3)}{Cf. Idealtheorie, \S~4, 3 and \S~6 (after Theorem II).}, $\mR\,|\,(\mq_i)$ is isomorphic to $\mT\,|\,\mq_i$; so $\mq_i$ and $(\mq_i)$ are either both proper primary ideals or both prime ideals; the $(\mq_i)$ are pairwise coprime by the homomorphism.

3. \emph{Discriminant theorem.} \emph{A prime element $p$ of $\mH$ divides the discriminant $D_\mT$ of an order $\mT$ if and only if at least one proper primary component or at least one prime ideal of the second kind occurs in the decomposition of the principal ideal $\mT p$ into pairwise coprime primary components in $\mT$}\srcfn{4)}{Here is an example of prime ideals of the second kind: Let $\mH$ be the functional domain derived from all polynomials in $x$ with rational integer coefficients, let $\mathfrak{K}$ be the quotient field, and let $\mL$ be the extension field obtained by adjoining $\sqrt{x}$. Consider the order $\mT$ with module basis $1,\sqrt{x}$ over $\mH$ (as the substitution $x=y^2$ shows, this is the principal order). The discriminant comes to $\left|\begin{smallmatrix}1&\sqrt{x}\\1&-\sqrt{x}\end{smallmatrix}\right|^2=2^2x$; the principal ideal $\mT2$ remains a prime ideal in $\mT$, but of the second kind. For the order $\mT$ is---by virtue of the module basis $1,\sqrt{x}$---isomorphic to the residue class ring $\mH[t]\,|\,t^2-x$, where $t$ denotes a new indeterminate; but then $\mT\,|\,\mT2=\mR$ is isomorphic to $\mathsf{P}[t]\,|\,t^2-x$, where $\mathsf{P}$ denotes the field of all rational functions of $x$ and of the indeterminates $u$ occurring in the functional domain, with coefficients modulo 2. Since $t^2-x$ is a prime function in $\mathsf{P}[t]$, and in fact a prime function of the second kind, $\mR$ is a field, and indeed an extension field of the second kind of $\mathsf{P}$; thus $\mT2$ is a prime ideal of the second kind; on the other hand, $\mT x=(\mT\sqrt{x})^2$ is properly primary.\par That $\mR$ is generated by adjoining \emph{one} element to $\mathsf{P}$ is not true in general; we need only replace the one indeterminate $x$ by $x$ and $y$ to see that in the order derived from $1,\sqrt{x},\sqrt{y},\sqrt{xy}$---which is again the principal order---the principal ideal $\mT2$ is a prime ideal of the second kind for which $\mR$ requires two elements to be adjoined to $\mathsf{P}$ to generate it (for these examples cf. Ostrowski, loc. cit.).}.

\leavevmode \emph{\NFolio{31}{101}So if the residue class field $\mH\,|\,\mH p$ is a perfect field, every prime element $p$ that divides $D_\mT$ (and only such a prime element) has at least one proper primary component. If $\mH\,|\,\mH p$ is perfect and we take the principal order $\mS$ for $\mT$, then $p$ divides the discriminant if and only if it is divisible at least by the square of a prime ideal of $\mS$.}

For because the ideal decomposition of the principal ideal $\mT p$ in $\mT$ corresponds to that of the zero ideal in $\mR=\mT\,|\,\mT p$ (cf. 2), the occurrence of a proper primary component or of a prime ideal of the second kind for $\mT p$ means that $\mR$ is \emph{not} completely reducible of the first kind. But by the theorem of \S~6, 3 this is the case if and only if the discriminant of $\mR$ vanishes, which by the homomorphism in 2 says that $D_\mT$ is divisible by $p$.

\par\Needspace{5.8\baselineskip}\begin{center}
\textbf{\S~8. The discriminant theorem for the orders of relative fields.}
\end{center}\nopagebreak[4]

If instead of the principal ideal ring $\mH$ we take \emph{the principal order of a number field or function field as our starting ring}---or, more generally, a \emph{multiplication ring}\srcfn{1)}{I take the short name ``multiplication ring'' from the note by W. Krull: Über Multiplikationsringe. Heidelberger Berichte, 1925, 5th memoir, no. 3. Krull does, however, call the rings without zero divisors that occur here ``regular multiplication rings''.}, that is, a ring in which the ideal theory of the principal order holds---then in place of the discriminant $D_\mT$ we have the \emph{discriminant ideal} of $\mT$ over $\mH$\srcfn{2)}{In the literature, in the case of ``relative number fields'', only the discriminant ideal of the principal order occurs, the ``relative discriminant''. Cf. Hilbert, Zahlbericht, \S~14 and Hecke, Theorie der algebraischen Zahlen, \S~38.}; the discriminant theorem carries over in full by the following arguments.

1. Let $\mH$ be a \emph{multiplication ring}, that is, a ring without zero divisors and with identity element in which every ideal other than the zero ideal and the unit ideal can be represented uniquely as a product of powers of prime ideals, and in which these prime ideals have no proper divisor other than the unit ideal\srcfn{3)}{For the axioms of multiplication rings cf. Idealtheorie, for example the introduction.}. Let $\mathfrak{K},\mL,\mS,\mT$ further be defined as in \S~7, 1; then the ideal theory given in \S~7, 1 holds in $\mT$\srcfn{4)}{Idealtheorie, \S~3, 2 and \S~7, 3.}.

In particular, if a \emph{multiplication ring} $\mH$ has only \emph{one} \emph{prime ideal} other than the zero ideal and the unit ideal, then $\mH$ is a \emph{principal ideal ring}. \NFolio{31}{102}For let $\mpideal$ be this prime ideal; and let $p\equiv0\;(\mpideal)$, $\not\equiv0\;(\mpideal^2)$. By hypothesis every ideal other than the zero ideal and the unit ideal is a power of $\mpideal$, so in particular this holds for the principal ideal $\mH p$. So since $p\not\equiv0\;(\mpideal^2)$, $\mH p$ must equal $\mpideal$, and hence every power of $\mpideal$ is also a principal ideal; the zero ideal and the unit ideal are principal ideals as well.

2. \emph{Trace and discriminant ideal.} The trace of every element $\gamma$ of $\mT$ is \emph{defined as the trace of $\gamma$ in $\mL$}, where $\mL$ \emph{is viewed as a} $\mathfrak{K}$\emph{-module}; we can therefore choose any system of $n$ elements of $\mL$ linearly independent over $\mathfrak{K}$ as a basis to produce a matrix representation defining the trace. If $\alpha_1,\ldots,\alpha_n$ is such a system, then---since $\mL$ was assumed to be an extension of the first kind---$|S(\alpha_i\alpha_k)|$ is a nonzero element of $\mathfrak{K}$, namely the square of the determinant of the conjugates of the basis elements (\S~6, 4.). Since $\mH$ is integrally closed in $\mathfrak{K}$\srcfn{1)}{Idealtheorie, \S~9, 7.}, it follows that $|S(\alpha_i\alpha_k)|$ is an element of $\mH$ whenever all the $\alpha$ belong to $\mS$.

\emph{Discriminant ideal:} Let $\tau_1,\ldots,\tau_n$ run through all systems of $n$ elements of $\mT$; for each system form the determinant $|S(\tau_i\tau_k)|$, which is thus an element of $\mH$, and is nonzero whenever the $\tau$ are linearly independent. The \emph{ideal generated in} $\mH$ \emph{by all these determinants} is called the \emph{discriminant ideal of the order} $\mT$ \emph{over} $\mH$; so it is not the zero ideal.

If further $\beta_1,\ldots,\beta_m$ with $m\geqq n$ is an (always available)\srcfn{2)}{Idealtheorie, \S~9 and \S~3, 1.} $\mH$-module basis of $\mT$, then the finitely many determinants corresponding to sets of $n$ of the elements $\beta$ give an ideal basis of the discriminant ideal. This follows from the homomorphism of modules from $\mT$ to the system of traces of elements of $\mT$ (\S~4, 3.). For the determinants $|(\tau_i\tau_k)|$ formed from the products $\tau_i\tau_k$ can be expressed linearly, with coefficients in $\mH$, in terms of the finitely many determinants $|(\beta_i\beta_k)|$ corresponding to sets of $n$ elements $\beta$; so the same holds for the $|S(\tau_i\tau_k)|$ in terms of the $|S(\beta_i\beta_k)|$. In particular, if the order has a linearly independent module basis $\alpha_1,\ldots,\alpha_n$, then the determinant $|S(\alpha_i\alpha_k)|$ can be taken as a basis of the discriminant ideal; the definition agrees with the one in \S~7, 1.

3. \emph{Passing to the ring of quotients}\srcfn{3)}{For proofs of all the theorems stated in this subsection, cf. H. Grell (the paper cited in the \hyperlink{en-p31-p83-n6}{note~\textsuperscript{6)}, p. 83}).}. If $\ma$ is an arbitrary ideal of $\mT$, the ring of quotients $\mT_\ma$ is defined to be the set of all elements of the quotient field $\mL$ of $\mT$ that have in the denominator an element of $\mT$ prime to $\ma$\srcfn{4)}{Since the prime ideals of $\mT$ have no proper divisor other than the unit ideal, here prime to and coprime---in the ideal sense---mean the same thing.}. The ring $\mT_\ma$ has no prime ideals other than the zero and unit ideals except for the extended ideals of the prime ideals associated with $\ma$. There is a one-to-one correspondence, with isomorphic residue class rings, between all the ideals of $\mT_\ma$---other than the zero ideal and the \NFolio{31}{103}unit ideal---and those ideals of $\mT$ whose associated prime ideals are among those associated with $\ma$; in addition, the zero and unit ideals correspond one-to-one.

The same arguments apply to the multiplication ring $\mH$. In particular, if $\mpideal$ is a prime ideal, then $\mH_\mpideal$ has only \emph{one} prime ideal other than the zero ideal and the unit ideal; because the residue class rings are isomorphic, $\mH_\mpideal$ is a multiplication ring just as $\mH$ is, and so by 1 it is a \emph{principal ideal ring}; a basis for the prime ideal arising from $\mpideal$ is a prime element $p$ of $\mH_\mpideal$. The extended ideal of an arbitrary ideal $\mc$ of $\mH$ is generated by the primary component of $\mc$ associated with $\mpideal$, so it is $(p)^\varrho$ or the unit ideal according as $\mpideal$ divides $\mc$---to the $\varrho$th power---or does not divide it. This gives one more consequence: If the extensions of two ideals $\mb$ and $\mc$ of $\mH$ agree in \emph{all rings of quotients} $\mH_\mpideal$, then $\mb$ and $\mc$ are \emph{identical}; for they are divisible by the same prime ideals $\mpideal$ and to the same power.

4. \emph{The discriminant ideal on passing to the ring of quotients.} Let $\mpideal$ be a prime ideal of $\mH$ and let $\mP=\mT\mpideal$ denote its extended ideal in $\mT$. \emph{The ring of quotients $\mT_\mP$ has a module basis consisting of elements linearly independent over the principal ideal ring $\mH_\mpideal$}; at the same time, $\mT_\mP$ is a finite $\mH_\mpideal$-order in the extension field $\mL$ of the quotient field $\mathfrak{K}$ of $\mH_\mpideal$\srcfn{1)}{For the proof cf. H. Grell.}. So in $\mT_\mP$ over $\mH_\mpideal$ the \emph{discriminant theorem} (\S~7, 3.) \emph{holds}.

Here the discriminant $D_{\mT_\mP}$ is a basis of the extended ideal, taken in $\mH_\mpideal$, of the discriminant ideal of $\mT$ over $\mH$. For take, as we can always do, elements $\alpha_1,\ldots,\alpha_n$ of $\mT$ as an $\mH_\mpideal$-module basis of $\mT_\mP$; then $|S(\alpha_i \alpha_k)|$ belongs to the discriminant ideal, and by 2.\Sic{228} every determinant $|S(\tau_i\tau_k)|$ is divisible in $\mH_\mpideal$ by $|S(\alpha_i\alpha_k)|$\srcfn{2)}{From this---if $\mH$ is the principal order of an algebraic number field---we get agreement with the relative discriminant defined by Hilbert (which, as is well known, agrees with the one defined by Hecke). For if $\omega_1,\ldots,\omega_m$ denotes an $\mH$-module basis of the principal order of the relative field---Hilbert chooses, in particular, a module basis over the ring of rational integers---then, following Hilbert, form all the determinants from sets of $n$ basis elements and their conjugates; the ``relative discriminant'' is the ideal generated in $\mH$ by the product of any two (equal or different) of these determinants.\par Thus the relative discriminant passes in $\mH_\mpideal$ to the square of the determinant formed from the basis $\alpha_1,\ldots,\alpha_n$ and its conjugate elements, that is, to $|S(\alpha_i\alpha_k)|$. So the extensions of the relative discriminant and the discriminant ideal (of the relative principal order) agree in all rings of quotients $\mH_\mpideal$; by the end of 3 the two ideals are identical.}.

5. \emph{General discriminant theorem.} \emph{A prime ideal $\mpideal$ of a multiplication ring $\mH$ divides the discriminant ideal of an order over $\mH$ if and only if at least one proper primary component or at least one prime ideal of the second kind occurs in the ideal decomposition of $\mT\mpideal$ into pairwise coprime primary components in $\mT$.}

From 3 and 4 it follows that a prime ideal $\mpideal$ of $\mH$ divides the discriminant ideal of $\mT$ if and only if $p$ of $\mH_\mpideal$ divides the discriminant $D_{\mT_\mP}$. But that is just the condition that the \NFolio{31}{104}residue class ring $\mT_\mP\,|\,\mT_\mP p$ is not completely reducible of the first kind; since by 3 this residue class ring is isomorphic to $\mT\,|\,\mT\mpideal$, this proves the general discriminant theorem.

Specializing to relative discriminants of number fields gives: \emph{A prime ideal $\mpideal$ of the principal order of a number field divides the relative discriminant of an extension field if and only if $\mpideal$ becomes divisible in the principal order of the extension field by the square of a prime ideal.}

Göttingen, March 30, 1926.

\begin{center}
\rule{9em}{0.4pt}
\end{center}

\setcounter{footnote}{0}
\setcounter{footnote}{0}
\PaperStart{33}{1930}{Hypercomplex quantities and representation theory from an arithmetic point of view}\NFolio{33}{71}
\medskip
\emph{Atti, Bologna 1928, II (1930), pp. 71--73.}

\begingroup
\makeatletter\NoetherNewcommand{\@makefnmark}{\hbox{\normalfont\ (\textsuperscript{\@thefnmark})}}\long\def\@makefntext#1{\parindent 1em\noindent\RecordNote\hspace*{1em}{\normalfont(\textsuperscript{\@thefnmark})}\ #1}\makeatother

\begin{center}
\textsc{Emmy Noether} (Göttingen, Germany)\\[-0.1em]
\rule{3em}{0.4pt}\\[0.8em]
\textsc{Hypercomplex Quantities and Representation Theory}\\
\textsc{from an Arithmetic Point of View}\footnote{A detailed account will appear in the \emph{Mathematische Zeitschrift}; a continuation there will also discuss non-commutative Galois theory. For ``splitting fields,'' see also R. Brauer and E. Noether, \emph{Ber. Berl. Ak.} 1927, and, for general structure theorems, G. Köthe's lecture in these \emph{Atti}.}
\end{center}

I would like to show you how \protect\Example{8}representation theory---and so in particular the representation of groups---can be seen as a theory of classes of modules and ideals; and how these in turn fall under a generalized concept of a group, that of groups with operators\footnote{Groups with operators go back to W. \textsc{Krull} (Math. Zeitschr. 23) and O. \textsc{Schmidt} (Math. Zeitschr. 29). The treatment given here of the problem of reducing a given representation also goes back---with the restriction to commutative division rings of representation---to W. \textsc{Krull} (Theorie und Anwendung der verallgemeinerten Abelschen Gruppen, Heidelberger Ber. 1926).}.

By a \emph{representation of a group}---over a given division ring $P$---we mean, as is well known, the following: To the elements $a,b,....$ of the group $\mathfrak{G}$ we assign matrices $A,B,....$ with coefficients in $P$ so that the product $ab$ corresponds to the product $AB$; the system of matrices is a homomorphic image of the group. This representation at the same time gives a representation of the ``\protect\Example{39}group ring'', which consists of all ``group numbers'', that is, all linear combinations $a\alpha+b\beta+....+c\gamma$, where $a,b,....,c$ run through all combinations of finitely many group elements and $\alpha,\beta,....,\gamma$ through the corresponding combinations of finitely many elements of $P$ (with the $a,b,....,c$ viewed as linearly independent, and multiplication defined by multiplication in the group and the rules of calculation). The representation of the group ring is at the same time homomorphic for addition; so the representation of groups falls under the general problem of the \emph{representation of rings}, where a homomorphism for both addition and multiplication is required.

There are two essential problems here: the first is the \emph{reduction} of a \emph{given} representation and the question of the uniqueness of the irreducible constituents that occur in it; the second asks for \emph{all} possible representations---perhaps only the irreducible ones---of a given ring over a given \protect\Example{63}division ring, not necessarily commutative.

The \emph{first problem} is by far the simpler one, as we can see already from the fact that no special assumptions at all are needed about the ring to be represented or about the division ring of representation---in general noncommutative; the fact that the representation is by matrices of a fixed degree gives all the finiteness conditions we need. The problem can be dealt with completely using the theory of groups with operators, which I will therefore go into briefly:

A \NFolio{33}{72}group $\mathfrak{H}$ is called a \emph{group with a domain of operators} if we are also given a system of symbols $\varTheta,H,....$---the operators---such that the operations $\varTheta(a),H(a),....$ are uniquely defined for every $a$ in $\mathfrak{H}$ and yield an element of $\mathfrak{H}$, and such that the distributive law holds: $\varTheta(ab)=\varTheta(a)\varTheta(b)$. Two groups with the same domain of operators are called operator-isomorphic if they are isomorphic in the usual sense and if, in addition, whenever $a$ and $\bar a$ correspond, so do $\varTheta(a)$ and $\varTheta(\bar a)$, $H(a)$ and $H(\bar a)....$ If we then admit only subgroups that themselves admit the domain of operators (so that a group is called simple if it has no admissible proper normal subgroup other than the identity), the Jordan--Hölder theorem on \protect\Example{57}composition series still holds in the following form: If a group with a domain of operators has a composition series at all, then the system of factor groups is uniquely determined, in the sense of operator isomorphism, up to rearrangement. And under the same hypothesis the theorem on decomposition into directly \protect\Example{106}indecomposable factors, unique in the sense of operator isomorphism, also holds.

The \emph{connection with the representation problem} comes from the fact that ideals and modules in particular are \protect\Example{37}groups with operators: viewed as abelian groups under addition, they have multiplication by the ring elements as their operators. And every representation is produced by a representation module, that is, by a module over both the ring and the division ring of representation. More precisely, each module class, that is, each class of mutually operator-isomorphic representation modules, produces the same representation. So the question of the uniqueness of the reduction of a representation is answered by the composition series theorem and the theorem on direct products. Applied to the representation module, the composition series gives a reduction of the following form for every matrix:
\[
\begin{pmatrix}
B_1&0&0\\
&B_2&0\\
A_{ik}&....&B_r,
\end{pmatrix}
\]
where the diagonal matrices corresponding to the factor groups produce an ``\protect\Example{53}irreducible'' representation, that is, one that no longer allows such a reduction itself.

But since \NFolio{33}{73}the classes of these factor groups are uniquely determined, the same holds for the representations on the diagonal (unique in the sense of equivalence of representations). In the same way the theorem on direct products gives the uniqueness of the ``splitting'' into ``indecomposable'' constituents:
\[
\begin{pmatrix}
C_1&&&\\
&C_2&&\\
&&....&\\
&&&C_s
\end{pmatrix},
\]
and each $C_i$ can then still be reduced uniquely by the composition series theorem.

I would like to sketch the \emph{second problem} for representations of \protect\Example{44}hypercomplex systems, or more generally of rings satisfying the ``double chain condition''. The result is that every irreducible (simple) module class is an ideal class, so that composition series of (one-sided) ideals already give all irreducible representations through their factor groups. More precisely, composition series in the residue class ring modulo the radical suffice; this residue class ring is a ``completely reducible'' ring. The problem thus comes down to studying the structure of completely reducible rings; and this shows why representations over the automorphism division rings are the right starting point for the problem. Here is what this means: All simple (right) ideals of a two-sided simple component of such a ring belong to the same class, and so have the same automorphism ring, which, because the ideals are simple, is a division ring and at the same time the automorphism ring of the simple left ideals. The simple ring itself is isomorphic to the system of all matrices over the automorphism division ring; and from this representation come all representations over a subfield, in particular over the coefficient domain of the hypercomplex system, by replacing the elements of the automorphism division ring themselves by the matrices assigned to them. So the concept of the automorphism division ring, which comes from general group theory, gives a new interpretation here to Wedderburn's structure theorem, known for hypercomplex systems, and at the same time shows it to be the source of the representation theory of hypercomplex systems. This raises the new questions of the Galois theory of noncommutative division rings, which are closely connected with the question of ``splitting fields''. At the same time this opens the way to structure theorems for general rings that are not completely reducible, by means of the automorphism rings of the indecomposable ideals. Group theory, extended to groups with operators in their full generality, proves itself an organizing principle here too.

\endgroup

\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}

\setcounter{footnote}{0}

\setcounter{footnote}{13}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\OO}{\Omega}
\providecommand{\Th}{\Theta}
\providecommand{\iso}{\simeq}
\providecommand{\normlhd}{\triangleleft}
\providecommand{\mh}{\mathfrak{h}}
\providecommand{\ml}{\mathfrak{l}}
\providecommand{\mr}{\mathfrak{r}}
\providecommand{\ann}{\operatorname{Ann}}
\providecommand{\tuple}[1]{(#1)}
\providecommand{\mG}{\mathfrak{G}}
\providecommand{\mA}{\mathfrak{A}}
\providecommand{\mB}{\mathfrak{B}}
\providecommand{\mC}{\mathfrak{C}}
\providecommand{\mD}{\mathfrak{D}}
\providecommand{\mE}{\mathfrak{E}}
\providecommand{\mH}{\mathfrak{H}}
\providecommand{\mK}{\mathfrak{K}}
\providecommand{\mM}{\mathfrak{M}}
\providecommand{\mN}{\mathfrak{N}}
\providecommand{\mR}{\mathfrak{R}}
\providecommand{\mS}{\mathfrak{S}}
\providecommand{\mT}{\mathfrak{T}}
\providecommand{\mU}{\mathfrak{U}}
\providecommand{\mO}{\mathfrak{O}}
\providecommand{\mo}{\mathfrak{o}}
\providecommand{\ma}{\mathfrak{a}}
\providecommand{\mb}{\mathfrak{b}}
\providecommand{\mc}{\mathfrak{c}}
\providecommand{\md}{\mathfrak{d}}
\providecommand{\mf}{\mathfrak{f}}
\providecommand{\mh}{\mathfrak{h}}
\providecommand{\ml}{\mathfrak{l}}
\providecommand{\mn}{\mathfrak{n}}
\providecommand{\mr}{\mathfrak{r}}
\providecommand{\mt}{\mathfrak{t}}
\providecommand{\mx}{\mathfrak{x}}
\providecommand{\mz}{\mathfrak{z}}
\providecommand{\mZ}{\mathfrak{Z}}
\providecommand{\mL}{\mathfrak{L}}
\providecommand{\iso}{\simeq}
\providecommand{\ann}{\operatorname{Ann}}
\providecommand{\tuple}[1]{(#1)}
\providecommand{\mat}[1]{\begin{pmatrix}#1\end{pmatrix}}

\PaperStart{35}{1929}{On maximal domains of functions with integer coefficients}\NFolio{35}{65}
\setcounter{footnote}{0}
\section*{On maximal domains of functions with integer coefficients.}

\begin{center}
By Emmy Noether (Göttingen).\par
\emph{Rec. Soc. Math. Moscou 36 (1929), pp. 65--72}
\end{center}

These investigations are closely related to Hilbert's problem of relatively integral functions \hyperlink{en-p35-note-1}{\textsuperscript{1)}}; they go back to a question once raised by E. Hecke, who was able to settle a special case---which he needed as a lemma---directly by calculation \hyperlink{en-p35-note-2}{\textsuperscript{2)}}.

The question is this: By a \textit{maximal domain} of functions with integer coefficients in $x_1,\ldots,x_n$---polynomials, power series, or quotients of these---inside a given domain $\mathfrak{Z}$ I mean one that cannot be enlarged any further by admitting integer denominators, so that whenever $a \cdot g(x)$ belongs to it---with $g(x)$ in $\mathfrak{Z}$---it follows that $g(x)$ belongs to it, where $a$ is understood to be a nonzero rational integer. Each integral domain $\mathfrak{I}$ in $\mathfrak{Z}$ uniquely \textit{generates} a \textit{maximal} domain $\mathfrak{M}(\mathfrak{I})$ consisting of all functions $g(x)$ of $\mathfrak{Z}$ for which there is at least one $a \neq 0$ such that $a \cdot g(x)$ belongs to $\mathfrak{I}$.

The \textit{question is what can be said about the denominators $a$ of this maximal domain $\mathfrak{M}(\mathfrak{I})$ when the original integral domain $\mathfrak{I}$ was finitely generated}---that is, when it consisted of all polynomials with integer coefficients in finitely many functions $f_1(x),\ldots,f_r(x)$ of $\mathfrak{I}$. Here we are to take for $\mathfrak{Z}$ \textit{all} polynomials or power series with integer coefficients in $x_1,\ldots,x_n$, or such quotients as contain no denominators other than those occurring in the $f(x)$ and their powers.

I show---with the additional assumption, in the case of power series or their quotients, that the dependences among the $f(x)$ are only \textit{algebraic}---that \textit{the $a$ can always be chosen so that only finitely many distinct prime numbers divide them}, though in general these primes can occur to any power. This last point is clear at once: if $a\cdot g(x)$ belongs to $\mathfrak{I}$ but $a^{\varrho-1}g(x)^{\varrho}$ does not for any exponent $\varrho$, then all powers $a^{\varrho}$ occur (for example $\mathfrak{I}=[2x]$; $x^{\varrho}=(2x)^{\varrho}/2^{\varrho}$). The question of boundedness can only be put this way: Can we give a generating \protect\Example{22}system of $\mathfrak{M}(\mathfrak{I})$, in general infinite, such that the exponents of the prime numbers in the corresponding denominators stay bounded? This question---since there are only finitely many prime numbers---is, by well-known arguments \hyperlink{en-p35-note-3}{\textsuperscript{3)}}, identical with the question of the finiteness of $\mathfrak{M}(\mathfrak{I})$, and thus with Hilbert's problem of relatively integral functions in its integer-coefficient form---a question I cannot decide by the methods used here \hyperlink{en-p35-note-4}{\textsuperscript{4)}}.

To show that only \textit{finitely} many distinct prime numbers $p$ divide the denominators $a$, we use the fact that to each such $p$ there corresponds at least one relation modulo $p$ among the generators of $\mathfrak{I}$, the $f(x)$, a relation that does not hold identically in $x$ with integer coefficients. In other words: If $\mathfrak{o}$ denotes the polynomial domain with integer coefficients in the indeterminates $u_1,\ldots,u_r$, then $\mathfrak{I}$ is a homomorphic image of $\mathfrak{o}$ by the assignment $u_i \to f_i(x)$; this homomorphism is given by a \NFolio{35}{66}prime ideal $\mathfrak{a}$ of $\mathfrak{o}$ (that is, $\mathfrak{I}$ is isomorphic to the residue class ring $\mathfrak{o}/\mathfrak{a}$). In the same way $\mathfrak{I}_p$ is a homomorphic image of $\mathfrak{o}_p$---the subscript denotes passage to the residue classes modulo $p$, which is possible except for the finitely many prime numbers occurring in the denominators of $\mathfrak{I}$. This homomorphism is again given by a prime ideal $\mathfrak{c}_p$ of $\mathfrak{o}_p$ containing $\mathfrak{a}_p$. Then $p$ occurs in a denominator of $\mathfrak{M}(\mathfrak{I})$ if and only if $\mathfrak{c}_p$ is a proper overideal (a proper divisor in the ideal sense) of $\mathfrak{a}_p$. This can happen only if either the transcendence degree of $\mathfrak{I}_p$ drops from that of $\mathfrak{I}$ or $\mathfrak{a}_p$ ceases to be a prime ideal \hyperlink{en-p35-note-5}{\textsuperscript{5)}}. That this happens for only \textit{finitely} many $p$ follows because even modulo $p$ an algebraic dependence forces the functional determinant to vanish (\S~1), and because $\mathfrak{a}$ turns out to be an absolute prime ideal and so loses its property of being prime modulo only finitely many $p$ \hyperlink{en-p35-note-6}{\textsuperscript{6)}}.

Let me also note that all the arguments still hold with slight changes if in place of the rational integers we use the integers of a (finite) algebraic number field and its prime ideals (\S~4).

\bigskip\smallskip
\noindent\S~\textbf{1.}\quad \textbf{Functional determinants over coefficient domains of characteristic $p$.}\par\smallskip\noindent\textbf{1.} Let $f_1(x_1,\ldots,x_n),\ldots,f_t(x_1,\ldots,x_n)$ be rational functions or, more generally, formally defined power series or quotients of them, with coefficients in a field $\mathrm{P}$ of characteristic $p$. Let the derivatives $\partial f_i/\partial x_k$ likewise be formally defined, with all the usual rules of calculation retained. Let $\varOmega$ be an algebraically closed extension field of $\mathrm{P}$. Then, just as in characteristic zero:

\textit{If there is an algebraic dependence among the $f(x)$ with coefficients in $\varOmega$, then the rank of the functional matrix $(\partial f_i/\partial x_k)$ $\begin{pmatrix}i=1,\ldots,t\\ k=1,\ldots,n\end{pmatrix}$ is less than $t$} \hyperlink{en-p35-note-7}{\textsuperscript{7)}}.

In the polynomial domain $\varOmega[u_1,\ldots,u_t]$, let $\mathfrak{m}$ denote the prime ideal of all polynomials $G(u)$ for which $G(f) = 0$ identically in $x$. By hypothesis $\mathfrak{m}$ is not the zero ideal; let $G(u) \neq 0$ (and hence $\neq \mathrm{const.}$) be a polynomial of \textit{lowest} degree in $\mathfrak{m}$, from which it follows in particular that $G(u)$ is indecomposable. Then as usual we get:
\[
\begin{gathered}
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_1
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_1=0,\\
\mbox{. . . . . . . . . . . . . . . . . . . . . . . . . .}\\
(\partial G/\partial u_1)_f\,\partial f_1/\partial x_n
 +\cdots+
(\partial G/\partial u_t)_f\,\partial f_t/\partial x_n=0,
\end{gathered}
\]
from which it follows that either the rank of the functional matrix is less than $t$ or all the $\left(\partial G/\partial u_i\right)_{f}$ vanish. But since $G(u)$ was assumed to be a polynomial of lowest degree, it follows that all the $\partial G/\partial u_i$ vanish. So we have: $G(u)=H(u_1^p,\ldots,u_t^p)$; and since the coefficient domain $\varOmega$ was assumed to be algebraically closed and hence a perfect field, we get further: $G(u)=H(u_i^p)=(T(u))^p$; contrary to the choice of $G(u)$. --- The proof holds of course in characteristic zero as well, with the last inference dropped.

\medskip\noindent\textbf{2.} \emph{Corollary.} \textit{Let $F_1(x_1,\ldots,x_n),\ldots,F_t(x_1,\ldots,x_n)$ be functions with integer coefficients} (polynomials, power series, or quotients of them) \textit{whose functional matrix has rank exactly $t$. Let the prime number $p$ be chosen so that it divides none of the denominators of the $F_i(x)$ and does not divide all the determinants of order $t$ of the functional matrix. Then $F_1(x),\ldots,F_t(x)$ remain algebraically independent modulo $p$ as well.}

For let $\mathrm{P}$ denote the residue class field \NFolio{35}{67}modulo $p$, and let $f_1(x),\ldots,f_t(x)$ be the functions over $\mathrm{P}$ that come from $F_1(x),\ldots,F_t(x)$ when we replace the integer coefficients by their residue classes modulo $p$. The $f_i(x)$ are defined, since $p$ did not divide the denominator of the $F_i(x)$; their functional matrix $(\partial f_i/\partial x_k)$ also comes from $(\partial F_i/\partial x_k)$ by replacing the integer coefficients by their residue classes modulo $p$---no denominators other than those in the $F_i(x)$ occur in $(\partial F_i/\partial x_k)$. By the choice of $p$, $(\partial f_i/\partial x_k)$ keeps its rank $t$; the $f_i(x)$ are algebraically independent over $\varOmega$, and all the more so over $\mathrm{P}$.

\bigskip
\S~\textbf{2.}\quad
\textbf{Formulation of the theorem.}

\smallskip
\noindent\textbf{1.} As in the introduction, let $\mathfrak{I}$ denote an integral domain (a ring without zero divisors) of functions with integer coefficients in $x_1,\ldots,x_n$---polynomials or power series with rational integer coefficients, or quotients of them. The power series can be formally defined or can converge in some domain; we use only the fact that the functions in question form an integral domain.

Let $\mathfrak{Q}$ denote the quotient field of $\mathfrak{I}$, and let $\mathfrak{Z}$ be an integral domain between $\mathfrak{I}$ and $\mathfrak{Q}$. As in the introduction, call $\mathfrak{M}$ \textit{maximal} in $\mathfrak{Z}$ if whenever $a \cdot g(x)$ belongs to it---$a$ an integer $\neq 0$, $g(x)$ in $\mathfrak{Z}$---so does $g(x)$. For $\mathfrak{I}$ there is a unique maximal domain $\mathfrak{M}(\mathfrak{I})$ generated by $\mathfrak{I}$ in $\mathfrak{Z}$, namely the intersection of all maximal domains in $\mathfrak{Z}$ containing $\mathfrak{I}$---for $\mathfrak{Z}$ itself is one of them, and the intersection of arbitrarily many such domains is also maximal and contains $\mathfrak{I}$. $\mathfrak{M}(\mathfrak{I})$ consists of all functions $g(x)$ in $\mathfrak{Z}$ for which there is at least one $a \neq 0$ such that $a \cdot g(x)$ lies in $\mathfrak{I}$. For these $g(x)$ form a maximal domain $\mathfrak{N}$ in $\mathfrak{Z}$ containing $\mathfrak{I}$: if $b \cdot h(x)$ lies in $\mathfrak{N}$ with $b \neq 0$ and $h(x)$ in $\mathfrak{Z}$, then $ab \cdot h(x)$ lies in $\mathfrak{I}$ and $ab \neq 0$, so $h(x)$ lies in $\mathfrak{N}$. But every maximal domain $\mathfrak{M}$ in $\mathfrak{Z}$ containing $\mathfrak{I}$ contains $\mathfrak{N}$; for if $a \cdot g(x)$ lies in $\mathfrak{I}$, then $a \cdot g(x)$ lies in $\mathfrak{M}$ since $\mathfrak{I}$ lies in $\mathfrak{M}$, so $g(x)$ lies in $\mathfrak{M}$.

\medskip\noindent\textbf{2.} Now assume $\mathfrak{I}$ is a \textit{finitely generated integral domain} with identity element, with $f_1(x),\ldots,f_r(x)$ as an integrity basis; that is, $\mathfrak{I}$ consists of all polynomials in the $f_i(x)$ with integer coefficients. Further, let $\mathfrak{Z}$ consist of \textit{all polynomials or power series with integer coefficients} in $\mathfrak{Q}$, or of such quotients as \textit{have no denominators other than those occurring in the finitely many $f_i(x)$}; these of course to any power. Further, \textit{assume} that in at least one $f_i(x)$---in general in all of them---\textit{the $x$ actually occur}, since otherwise $\mathfrak{I}$ and $\mathfrak{Z}$ simply consist of all polynomials with integer coefficients in a fraction $1/c$, and there is nothing to prove.

If we are dealing with polynomials or rational functions, then the quotient field $\mathfrak{Q}$ has transcendence degree $t$, with $1 \leqq t \leqq r$, over the field $\mathbf{K}$ of rational numbers; and if, say, $f_1(x),\ldots,f_t(x)$ form an irreducible system (note \hyperlink{en-p35-note-5}{\textsuperscript{5)}} ), then $\mathfrak{Q}$ is a finite algebraic extension of the purely transcendental $\mathbf{K}(f_1(x),\ldots,f_t(x))$. At the same time the \textit{functional matrix} of $f_1(x),\ldots,f_r(x)$, and likewise that of $f_1(x),\ldots,f_t(x)$, has \textit{rank exactly $t$} \hyperlink{en-p35-note-8}{\textsuperscript{8)}}.

For $\mathfrak{Q}$ to retain this structure in the case of power series or their quotients, we have to \NFolio{35}{68}make an \textit{additional hypothesis}: If $t$ is the rank of the functional matrix of the $f_i(x)$ and, say, also the rank of the functional matrix of $f_1(x),\ldots,f_t(x)$---so that by \S~1, 1 these form an irreducible system---then $\mathfrak{Q}$ is again to be a finite algebraic extension of the purely transcendental $\mathbf{K}(f_1(x),\ldots,f_t(x))$; that is, $f_{t+1}(x),\ldots,f_r(x)$ are to be \textit{algebraic} over $\mathbf{K}(f_1(x),\ldots,f_t(x))$ \hyperlink{en-p35-note-9}{\textsuperscript{9)}}. Again $t \geqq 1$, since---characteristic zero!---not all the $\partial f_i/\partial x_k$ vanish.

At the same time this gives the condition for every system of $t$ functions from the integrity basis whose functional matrix has rank exactly $t$; for these form an irreducible system, on which the others therefore depend algebraically.

\medskip\noindent\textbf{3.} Let $\mathfrak{o}$ now denote the polynomial domain with integer coefficients in the indeterminates $u_1,\ldots,u_r$. Then $\mathfrak{I}$ is a homomorphic image of the ring $\mathfrak{o}$, as the assignment $u_i \to f_i(x)$ immediately shows. Thus $\mathfrak{I}$ is isomorphic as a ring to $\mathfrak{o}/\mathfrak{a}$, where $\mathfrak{a}$ is a prime ideal, since $\mathfrak{I}$ is a ring without zero divisors; $\mathfrak{a}$ consists of all polynomials $G(u)$ for which $G(f)$ vanishes identically in $x$.

As already mentioned in the introduction, we are concerned with the

\medskip\noindent\emph{Theorem}: \textit{Under the additional hypothesis in 2, let $\mathfrak{o}_p$, $\mathfrak{a}_p$, $\mathfrak{I}_p$ denote the domains that come from $\mathfrak{o}$, $\mathfrak{a}$, $\mathfrak{I}$ when the integer coefficients are replaced by their residue classes modulo $p$. Then here too, with at most finitely many prime numbers excepted---including those occurring in the denominators of the $f_i(x)$, so that $\mathfrak{I}_p$ is defined---the homomorphism from $\mathfrak{o}_p$ to $\mathfrak{I}_p$ is given by $\mathfrak{a}_p$, so that $\mathfrak{I}_p$ is isomorphic as a ring to $\mathfrak{o}_p/\mathfrak{a}_p$ and hence to $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$.}

That only finitely many prime numbers occur in the denominators $a$ of $\mathfrak{M}(\mathfrak{I})$ follows from the theorem by the

\medskip\noindent\emph{Corollary}: \textit{If $p$ is chosen so that $\mathfrak{I}_p$ is isomorphic to $\mathfrak{o}_p/\mathfrak{a}_p$, then whenever $p \cdot g(x)$ lies in $\mathfrak{I}$ and $g(x)$ lies in $\mathfrak{Z}$, $g(x)$ lies in $\mathfrak{I}$ as well. In other words, $\mathfrak{I}$ is maximal in $\mathfrak{Z}$ with respect to all prime numbers other than the finitely many exceptional ones.}

$\mathfrak{o}_p/\mathfrak{a}_p$ is isomorphic to $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$. For by definition $\mathfrak{o}_p$ is the residue class ring $\mathfrak{o}/p\mathfrak{o}$, and correspondingly $\mathfrak{a}_p$ is $(\mathfrak{a}, p\mathfrak{o})/p\mathfrak{o}$. Thus---by the first isomorphism theorem---$\mathfrak{o}_p/\mathfrak{a}_p$, and hence by hypothesis $\mathfrak{I}_p$ as well, is isomorphic to $\mathfrak{o}/(\mathfrak{a}, p\mathfrak{o})$. This means:\par From $H(f_i(x))\equiv0\ (p)$ in $\mathfrak{Z}$ it follows that $H(u)\equiv0\ (\mathfrak{a}, p\mathfrak{o})$ in $\mathfrak{o}$.

We can put this another way:\par From $H(f_i(x)) = pg(x)$ [$H(f_i(x))$ in $\mathfrak{I}$; $g(x)$ in $\mathfrak{Z}$] it follows that $H(u_i)-pF(u_i)\equiv0\ (\mathfrak{a})$, and hence also that $H(f_i(x)) = pF(f_i(x))$, giving $g(x) = F(f_i(x))$; thus $g(x)$ is in $\mathfrak{I}$.

Repeating this finitely many times gives: \textit{If $a$ is divisible by none of the exceptional prime numbers, then whenever $a \cdot g(x)$ lies in $\mathfrak{I}$ and $g(x)$ lies in $\mathfrak{Z}$, it follows that $g(x)$ lies in $\mathfrak{I}$, which proves the corollary.}

\bigskip
\S~\textbf{3.}\quad
\textbf{Proof of the theorem.}

\smallskip
\noindent\textbf{1.} \emph{Lemma}: \textit{The prime ideal $\mathfrak{a}$ that gives the homomorphism between $\mathfrak{I}$ and $\mathfrak{o}$} (\S~2, 3.) \textit{is an absolute prime ideal.}

Let $\mathfrak{o}^*$ denote the polynomial domain in $u_1,\ldots,u_r$ with arbitrary algebraic numbers---even nonintegral ones---as coefficients, and let $\mathfrak{a}^*$ be the ideal generated in $\mathfrak{o}^*$ by $\mathfrak{a}$; so it consists of all linear combinations $a_1 G_1(u) + \cdots + a_s G_s(u)$, where the $a_i$ are arbitrary algebraic numbers and the $G_i(u)$ are polynomials in $\mathfrak{a}$. We have to \textit{prove} that $\mathfrak{a}^*$\Sic{234} \textit{is a prime ideal}. This will be proved if we show that $\mathfrak{a}^*$\Sic{235} gives the homomorphism from $\mathfrak{o}^*$ to $\mathfrak{I}^*$---by $\mathfrak{I}^*$ we mean the integral domain \NFolio{35}{69}consisting of all polynomials in the $f_i(x)$ with arbitrary algebraic numbers as coefficients---that is, that $H(u)$ belongs to $\mathfrak{a}^*$ (with $H(u)$ in $\mathfrak{o}^*$) if $H(f_i(x))$ vanishes.

Let $\omega_1,\ldots,\omega_s$ be a linearly independent basis of the finite number field generated by the finitely many coefficients of $H(u)$. Then we get:
\[
a\cdot H(u)=\omega_1H_1(u)+\cdots+\omega_sH_s(u),
\]
where $H_1(u),\ldots,H_s(u)$ lie in $\mathfrak{o}$ and $a \neq 0$ is a rational integer. So from $H(f) = 0$ we get $\omega_1 H_1(f) + \cdots + \omega_s H_s(f) = 0$, and hence $H_1(f) = 0,\ldots, H_s(f) = 0$. Thus $H_1(u),\ldots,H_s(u)$ belong to $\mathfrak{a}$ and so $H(u)$ belongs to $\mathfrak{a}^*$.

\medskip\noindent\textbf{2.} We can now give the \textit{proof} of the theorem in the following form:

\textit{If $p$ is chosen so that} \begin{itemize} \item[I.] $\mathfrak{I}_p$ \textit{is defined}, \item[II.] $\mathfrak{a}_p$ \textit{remains a prime ideal} (\textit{an absolute one, in fact}), \item[III.] \textit{the transcendence degree of $\mathfrak{I}_p$ has not dropped below that of $\mathfrak{I}$}, \end{itemize} \textit{then the homomorphism from $\mathfrak{o}_p$ to $\mathfrak{I}_p$ is given by $\mathfrak{a}_p$. These conditions are satisfied for every prime number, with at most finitely many exceptional prime numbers.}

It follows at once from what precedes that there are only \textit{finitely} many exceptional prime numbers for conditions I, II, and III. I is clear: the only exceptional prime numbers are the finitely many that divide the denominators of the $f_i(x)$; II follows since by the lemma $\mathfrak{a}$ is an absolute prime ideal and so keeps this property modulo all prime numbers except at most finitely many (cf. note \hyperlink{en-p35-note-6}{\textsuperscript{6)}} ). Finally, III was shown in the corollary of \S~1, 2, since by \S~2, 2 the functional matrix of $f_1(x),\ldots,f_t(x)$ has rank exactly $t$.

Now choose $p$ distinct from these exceptional prime numbers. The homomorphism from $\mathfrak{o}_p$ to $\mathfrak{I}_p$ is given by an ideal $\mathfrak{c}_p$ that is prime---since $\mathfrak{I}_p$ too is a ring without zero divisors---and whose transcendence degree is that of $\mathfrak{I}_p$, and so is at least $t$. For since $\mathfrak{I}_p$ is isomorphic to $\mathfrak{o}_p/\mathfrak{c}_p$, the residue class field of $\mathfrak{c}_p$ is isomorphic to the quotient field of $\mathfrak{I}_p$.

Since $\mathfrak{a}_p$ is also a prime ideal and a multiple (a subideal) of $\mathfrak{c}_p$, $\mathfrak{a}_p$ and $\mathfrak{c}_p$ agree if and only if their transcendence degrees agree \hyperlink{en-p35-note-10}{\textsuperscript{10)}}. The transcendence degree of $\mathfrak{a}_p$, as a multiple of $\mathfrak{c}_p$, is also at least $t$; indeed, the classes modulo $\mathfrak{a}_p$ of $u_1,\ldots,u_t$ form an irreducible system. We have to show that this transcendence degree is exactly $t$, which will prove everything.

This is where, in the case of power series or their quotients, we use the \textit{additional hypothesis} on the structure of the quotient field $\mathfrak{Q}$ of $\mathfrak{I}$ (\S~2, 2.). In either case the prime ideal $\mathfrak{a}$ thus had transcendence degree $t$; and we had numbered the indeterminates so that the classes modulo $\mathfrak{a}$ of $u_1,\ldots,u_t$ formed an irreducible system on which the classes of $u_{t+1},\ldots,u_r$ depended algebraically. So $\mathfrak{a}$ contained the polynomials---with integer coefficients and primitive---\[
G_1(u_{t+1};u_1,\ldots,u_t),\ldots,G_{r-t}(u_r;u_1,\ldots,u_t),\tag{1}
\]
which pass into the polynomials---nonzero because of primitivity---\[
G^*_1(u_{t+1};u_1,\ldots,u_t),\ldots,G^*_{r-t}(u_r;u_1,\ldots,u_t)\tag{2}
\]
of $\mathfrak{a}_p$. But in each $G^*_\lambda$, \NFolio{35}{70}$u_{t+\lambda}$ must actually occur, since otherwise---contrary to the choice of $p$---there would be an algebraic dependence among the classes modulo $\mathfrak{a}_p$ of $u_1,\ldots,u_t$. So we have \textit{shown that $\mathfrak{a}_p$ has transcendence degree $t$}; it is therefore identical with $\mathfrak{c}_p$ and \textit{gives the homomorphism}, which proves everything.

\bigskip
\S~\textbf{4.}\quad
\textbf{Extension to algebraic integer coefficients.}

\smallskip As already noted at the end of the introduction, all the arguments still hold with slight changes if instead of rational integers we take integers of a (finite) algebraic number field $\mathbf{K}$, and instead of prime numbers $p$ we take prime ideals $\mathfrak{p}$ of this number field. Here \S~1 stands in full, as do the arguments leading to the formulation of the theorem in \S~2; the proof (\S~3, 2.) and the corollary in \S~2, 3 need a few additions.

\medskip\noindent\textbf{1.} In \S~3, 2 we must add to the exceptional prime ideals the finitely many that divide the polynomials $G_1(u),\ldots,G_{r-t}(u)$ (\S~3, 2., (1))\Sic{236}, since these can no longer be assumed primitive. This ensures that the polynomials $G^*_1(u),\ldots,G^*_{r-t}(u)$ (\S~3, 2., (2)) do not vanish; this strengthens condition III. Condition II still holds, since the theorem on absolute irreducibility does not change; and of course I still holds as well.

\medskip\noindent\textbf{2.} As the \textit{final result}, the \textit{corollary} from \S~2, 3 is to be stated as follows, in keeping with its final form there:

\textit{If the integer $\alpha$ of $\mathbf{K}$ is divisible by none of the finitely many exceptional prime ideals, then whenever $\alpha \cdot g(x)$ lies in $\mathfrak{I}$ and $g(x)$ lies in $\mathfrak{Z}$, it follows that $g(x)$ lies in $\mathfrak{I}$. If $\lambda_1,\ldots,\lambda_s$ are chosen as integers of $\mathbf{K}$ so that each is divisible by one exceptional prime ideal, but not by its square or by any of the others, then as denominators $\alpha$ it suffices to take power products of these $\lambda$.}

Let $(\alpha) = \mathfrak{p}_1^{\varrho_1} \ldots \mathfrak{p}_g^{\varrho_g}$ be the prime ideal decomposition of $\alpha$, and let $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ be \textit{different} from the exceptional prime ideals, so that $\mathfrak{I}_p$ is isomorphic to $\mathfrak{o}_p/\mathfrak{a}_p$ for each of the $\mathfrak{p}_i$. Pass from the ring of all integers of $\mathbf{K}$ to the ring of quotients $\mathfrak{R}$ defined by $(\alpha)$ by admitting in the denominator all and only the integers prime to $(\alpha)$, that is, divisible by none of the prime ideals $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$. In $\mathfrak{R}$ the prime ideals $\mathfrak{p}_1,\ldots,\mathfrak{p}_g$ remain prime ideals but become principal ideals; all the others become the unit ideal; the decomposition of $(\alpha)$ stays the same \hyperlink{en-p35-note-11}{\textsuperscript{11)}}. So on passing to $\mathfrak{R}$ as coefficient domain, the corollary and its proof hold in exactly the form of \S~2, 3. But this means: If $\alpha \cdot g(x)$ lies in $\mathfrak{I}$, then $g(x) = F(f_i(x))$, where the polynomial $F(u)$ has coefficients in $\mathfrak{R}$. If $\delta$ is a common denominator of these coefficients---so $\delta$ is prime to $\alpha$---then we can also put it this way: If $\alpha \cdot g(x)$ lies in $\mathfrak{I}$, then $\delta \cdot g(x)$ lies in $\mathfrak{I}$ for a $\delta$ prime to $\alpha$. So $(\delta, \alpha)$ is the unit ideal, and thus we get: If $\alpha \cdot g(x)$ lies in $\mathfrak{I}$, then $g(x)$ lies in $\mathfrak{I}$. This proves the first assertion of the corollary above.

To \NFolio{35}{71}prove the second assertion, let $\mathfrak{R}^*$ be the ring of quotients in $\mathbf{K}$ defined by the finitely many exceptional prime ideals, and let $\lambda_1,\ldots,\lambda_s$ be basis elements of these prime ideals in $\mathfrak{R}^*$, which we may take to be integers. In $\mathfrak{R}^*$, $\alpha$ is a power product of the $\lambda$ up to a unit of $\mathfrak{R}^*$. Returning to integers thus gives $\gamma\alpha = \beta \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s}\Sic{237}$, where $\gamma$ and $\beta$ are divisible by none of the exceptional prime ideals. So if $\alpha \cdot g(x)$ lies in $\mathfrak{I}$, then $\beta \cdot \lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$ lies in $\mathfrak{I}$, and hence by the first assertion of the corollary so does $\lambda_1^{\sigma_1} \ldots \lambda_s^{\sigma_s} g(x)$.

\begin{center}
\rule{4cm}{0.4pt}\\[0.6em]
\textsf{\textbf{Notes.}}
\end{center}

{\small

\hypertarget{en-p35-note-1}{\textsuperscript{1)}}D. Hilbert, Mathematische Probleme (Gött. Nachr. 1900, pp. 253--297), Problem 14.

\hypertarget{en-p35-note-2}{\textsuperscript{2)}}E. Hecke, Über die Konstruktion relativ-Abelscher Zahlkörper durch Modulfunktionen von zwei Variabeln (Math. Ann. 74 (1913), pp. 465--510), \S~2. In Hecke's case the finitely generated integral domain $\mathfrak{I}$ has as generators three quotients of power series in two variables, with an algebraic relation among them.

\hypertarget{en-p35-note-3}{\textsuperscript{3)}}Cf. Hilbert, loc. cit., or the fuller account in E. Noether, Die Endlichkeit des Systems der ganzzahligen Invarianten binärer Formen (Gött. Nachr. 1919, pp. 138--156), \S~1, IV.

\hypertarget{en-p35-note-4}{\textsuperscript{4)}}This shows, then, for example, in the case of the integral (projective) invariants of a system of ground forms, that they can be expressed in terms of a complete system of invariants in the usual sense, with only \emph{finitely} many distinct prime numbers in the denominator---a result that does not follow from the usual method of the $\varOmega$ process; but it says nothing about finiteness over the integers itself, which so far is known only in the case of binary ground forms. (Cf. the note cited in \hyperlink{en-p35-note-3}{\textsuperscript{3)}}.)

\hypertarget{en-p35-note-5}{\textsuperscript{5)}}As is well known, the ``transcendence degree'' of a system is the---invariant---number of algebraically independent functions on which the system depends algebraically; a system consisting of algebraically independent functions is called irreducible. The transcendence degree (dimension) of a prime ideal means that of its residue class field. A prime ideal has no proper prime divisor of the same transcendence degree (cf., for example, B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), pp. 183--208).

\hypertarget{en-p35-note-6}{\textsuperscript{6)}}E. Noether, Eliminationstheorie und allgemeine Idealtheorie, Math. Ann. 90 (1923), pp. 229--261, \S~7. The theorem follows by elimination theory \hyperlink{en-p35-note-star}{*)} from the simpler theorem that an absolutely irreducible polynomial loses this property modulo only finitely many prime numbers (A. Ostrowski, Zur arithmetischen Theorie der algebraischen Grössen, Gött. Nachr. 1919, pp. 279--298, there p. 296. A simpler proof in E. Noether, Ein algebraisches Kriterium für absolute Irreduzibilität, Math. Ann. 85 (1922), pp. 26--33, no. 7.) If $\mathfrak{I}$ has an integrity basis containing exactly \emph{one} function more than its transcendence degree---as, for example, in the case considered by Hecke (note \hyperlink{en-p35-note-2}{\textsuperscript{2)}})---so that $\mathfrak{a}$ is a principal ideal, it is enough to use this simpler theorem, without elimination theory. Throughout, prime ideals of a (finite) algebraic number field can take the place of prime numbers. The theorem clearly holds even if $\mathfrak{a}$ is the zero ideal.

\hypertarget{en-p35-note-7}{\textsuperscript{7)}}In the original version I had assumed the coefficient domain $\mathrm{P}$ to be a perfect field; I owe the extension to arbitrary fields, including imperfect ones---by passing from $\mathrm{P}$ to $\varOmega$---to B. L. v. d. Waerden. That the converse does not hold in characteristic $p$, even if $\mathrm{P}$ is perfect, is shown by the example $f=x^p$, $df/dx=0$.

\medskip
\hrule width 2.7cm
\smallskip
\noindent\hypertarget{en-p35-note-star}{\textsuperscript{*)}}And, since $\mathfrak{a}$ has coefficients of characteristic zero, it does so independently of Lemma V of that paper. The proof of this lemma does not hold up (under the substitution given there, everything could vanish identically); a correct proof first appears in B. L. v. d. Waerden: Eine Verallgemeinerung des Bézoutschen Theorems, Math. Ann. 99 (1928), pp. 497--541. Cf. note \textsuperscript{37)} there.

Another correction, easy to see, is needed on p. 257 of the paper (Theorem XIV is likewise not used in \S~7). It says there that all elements of $(\mathfrak{R})$ arise by specializing---to elements of $(\mathfrak{R}')$---the $t_{\mu,\nu}$ in $(x_i)$; in fact they arise by specializing a more general linear form $ \sum s_{\lambda_1\ldots\lambda_n}(y_1)^{\lambda_1}\ldots(y_n)^{\lambda_n}$, whose exponent, however, is the same as that of $(x_i)$.

\leavevmode \NFolio{35}{72}\hypertarget{en-p35-note-8}{\textsuperscript{8)}} For a purely algebraic proof of this functional determinant theorem---we are in characteristic zero---cf. B. L. v. d. Waerden, Algebraische Theorie der Differentiation, Nieuw Archief v. Wiskunde (2) 15 (1926), pp. 111--120.

\hypertarget{en-p35-note-9}{\textsuperscript{9)}} This additional hypothesis is satisfied when, as in the case considered by Hecke (note \hyperlink{en-p35-note-2}{\textsuperscript{2)}}), we are dealing with analytic functions and $f_1(x),\ldots,f_t(x)$ are \textit{analytically independent}, but $f_{t+1}(x),\ldots,f_r(x)$ depend on them algebraically. But the hypothesis is deliberately put in formal terms---the rank of a functional matrix---so that it also makes clear sense for formally defined power series. This keeps all the arguments purely formal and algebraic, and theorems about analytic functions are needed only to show that the hypothesis holds in the special case.

\hypertarget{en-p35-note-10}{\textsuperscript{10)}}Cf., for example, B. L. v. d. Waerden, Zur Nullstellentheorie der Polynomideale, Math. Ann. 96 (1926), pp. 183--208, \S~3.

\hypertarget{en-p35-note-11}{\textsuperscript{11)}}Cf., for example, H. Grell, Zur Theorie der Ordnungen in algebraischen Zahl- und Funktionenkörpern, Math. Ann. 97 (1927), pp. 524--558, \S~2, 1.

}

\SummaryStart
\begin{center}\rule{4cm}{0.4pt}\end{center}
\begingroup
\begin{center}
{\Large\bfseries On maximal domains of functions with integer coefficients.}\par
\vspace{0.7em}
{\bfseries Emmy Noether (Göttingen).}\par
\vspace{0.5em}
\emph{(Abstract.)}
\end{center}

Every integral domain (ring without zero divisors) $\mathfrak I$ determines a certain maximal domain $\mathfrak M(\mathfrak I)$ of the same type, consisting of all functions $g(x)$ for which there exists at least one $a\ne0$ such that $a\cdot g(x)$ is contained in $\mathfrak I$.

This paper investigates the ``denominators'' $a$ of this maximal domain $\mathfrak M(\mathfrak I)$ under the assumption that $\mathfrak I$ is finitely generated. It proves that these $a$ can always be chosen so that only finitely many prime numbers divide them, all of them taken together. When the $g(x)$ are power series or quotients of power series, it is assumed that the only relations between the functions $f_1(x),\ldots,f_r(x)$ that define $\mathfrak I$ are algebraic ones.

The proof is based on reducing the problem to certain questions in the general theory of ideals. The reduction works by reading the occurrence of the factor $p$ in the denominator $a$ as a relation modulo $p$ between the functions $f_i$.

\begin{flushright}
(Rec. Math. XXXVI:1; 1929).
\end{flushright}
\endgroup

\setcounter{footnote}{0}

\PaperStart{36}{1930}{Ideal differentiation and the different}\NFolio{36}{17}
\section*{Ideal differentiation and the different.}

\begin{center}
\emph{J. Ber. d. DMV 39 (1930), p. 17}
\end{center}

2. E. Noether, Göttingen: \emph{Ideal differentiation and the different.}

It is shown how the \protect\Example{9}different of an algebraic number field can be seen as the \emph{derivative} of a defining \emph{ideal}. That this definition agrees with the usual one follows from structure theorems of interest in their own right, which in an analogous sense generalize Lagrange's interpolation formula.

A detailed account is to appear in Math. Ann.

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. The reference below the terms links to a \Go{sources}{work in English} that illustrates the usage or explains the corresponding concept. Inflections follow the passages cited.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[7]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{5pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{ngerman}{\Go{de-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent Paper~#4\enspace\textcolor{Hairline}{/}\enspace\Go{ref-#5}{[#5] #6}, #7\strut\par\endgroup
\vskip 5pt\Rule\end{minipage}\par\penalty0}

\vfill
\TermRow{1}{absolut irreduzibel}{absolutely irreducible}{20}{18}{Kaltofen}{Abstract and \S\,1, pp.~1–3 of author's copy}
\vfill
\TermRow{2}{absolut vollständiges System}{absolutely complete system}{2}{1}{Glenn}{\S\,5.1.1, p.~109}
\vfill
\TermRow{3}{algebraisch unabhängigen}{algebraically independent}{6}{6}{Milne}{Lemma 9.11, p.~116}
\vfill
\TermRow{4}{algebraischen Funktionen}{algebraic functions}{14}{10}{Stichtenoth}{Definition 1.1.1 and Example 1.1.3, p.~1}
\vfill
\TermRow{5}{binärer Formen}{binary forms}{15}{1}{Glenn}{\S\,2.1, p.~29}
\vfill
\TermRow{6}{Charakteristik}{characteristic}{31}{6}{Milne}{Ch. 1, pp.~8–10 (characteristic exponent)}
\vfill
\TermRow{7}{charakteristischen Funktion}{characteristic function}{27}{19}{Maclagan}{\S\,7, Definition 7.2 (Hilbert function for a graded algebra)}
\vfill
\TermRow{8}{Darstellungstheorie}{representation theory}{33}{13}{Etingof et al.}{\S\,1.3, pp.~7–8}
\vfill
\TermRow{9}{Differente}{different}{36}{11}{Conrad}{\S\,1, p.~1 and \S\,4}
\vfill
\TermRow{10}{Differentialausdrücke}{differential expressions}{12}{5}{Noether, trans. Tavel}{abstract and \S\,1, equation (3)}
\vfill
\TermRow{11}{Differentialinvarianten}{differential invariants}{23}{8}{Olver}{\S\,1, p.~1}
\vfill
\TermRow{12}{Diskriminante}{discriminant}{31}{11}{Conrad}{\S\,1, p.~1}
\vfill
\TermRow{13}{Divergenzrelationen}{divergence relations}{13}{5}{Noether, trans. Tavel}{\S\,2, equations (12)–(13)}
\vfill
\TermRow{14}{Doppelkettensatz}{double chain condition}{26}{15}{Stacks Project}{\S\,10.53, Lemma 10.53.6 (both chain conditions, Noether imposes the descending condition in nonzero quotients)}
\clearpage\TermHeading
\vfill
\TermRow{15}{Einheitselement}{identity element}{26}{7}{Milne}{Ch. 1, basic definitions, p.~14}
\vfill
\TermRow{16}{Einheitsideal}{unit ideal}{19}{20}{Bosch}{\S\,1.1, p.~11, Definition 3}
\vfill
\TermRow{17}{Elementarteiler}{elementary divisors}{19}{4}{Noether, trans. Berlyne}{\S\,12, p.~49}
\vfill
\TermRow{18}{Eliminationstheorie}{elimination theory}{18}{9}{Verschelde}{Lecture 2, Resultants}
\vfill
\TermRow{19}{Endlichkeitssatz}{finiteness theorem}{7}{3}{Noether, trans. McLarty}{p.~1, opening and conclusion of \S\,1}
\vfill
\TermRow{20}{Entwicklung nach Polaren}{expansion in polars}{16}{1}{Glenn}{\S\,9.2.1, pp.~183–184 (polarization)}
\vfill
\TermRow{21}{Erhaltungssätze}{conservation laws}{13}{5}{Noether, trans. Tavel}{\S\,6, energy relationships}
\vfill
\TermRow{22}{Erzeugendensystem}{system of generators}{35}{7}{Milne}{Ch. 1, pp.~14–15 (algebra generators)}
\vfill
\TermRow{23}{Faltungsprozeß}{process of convolution}{2}{22}{Grace and Young}{§\,42, pp.~40–41 (convolution, “German Faltung”)}
\vfill
\TermRow{24}{Form}{form}{1}{1}{Glenn}{\S\,2.1, p.~29 (homogeneous polynomial)}
\vfill
\TermRow{25}{Formale Variationsrechnung}{formal calculus of variations}{21}{5}{Noether, trans. Tavel}{abstract}
\vfill
\TermRow{26}{Formenreihe}{form sequence}{2}{2}{Glenn}{\S\,9, p.~224 (modular form-sequence, explicitly credited to Noether)}
\vfill
\TermRow{27}{Formensystem}{system of forms}{2}{1}{Glenn}{\S\,5.1.1, pp.~108–109 (complete or fundamental system)}
\vfill
\TermRow{28}{Funktionenkörpers}{function field}{30}{10}{Stichtenoth}{Definition 1.1.1, p.~1}
\vfill
\TermRow{29}{Galoisschen Resolvente}{Galois resolvent}{7}{3}{Noether, trans. McLarty}{p.~1, \S\,1}
\vfill
\TermRow{30}{ganz abgeschlossen}{integrally closed}{30}{7}{Milne}{Definition 2.8, p.~28}
\clearpage\TermHeading
\vfill
\TermRow{31}{ganz in bezug auf}{integral over}{30}{7}{Milne}{Definition 2.5, p.~28 (integrality)}
\vfill
\TermRow{32}{ganze rationale Darstellung}{polynomial representation}{8}{3}{Noether, trans. McLarty}{p.~1, \S\,1 (integral rational presentation)}
\vfill
\TermRow{33}{ganze rationale Funktionen}{polynomials}{6}{3}{Noether, trans. McLarty}{p.~1, definition preceding eq. (1)}
\vfill
\TermRow{34}{ganzen algebraischen Zahlen}{algebraic integers}{9}{7}{Milne}{Definition 2.5, p.~28}
\vfill
\TermRow{35}{ganzen rationalen (absoluten) Invariante}{polynomial (absolute) invariant}{7}{3}{Noether, trans. McLarty}{p.~1, definition preceding eq. (1)}
\vfill
\TermRow{36}{Grad}{degree}{2}{1}{Glenn}{\S\,2.2.1 (Glenn's order in variables corresponds to Noether's degree here)}
\vfill
\TermRow{37}{Gruppen mit Operatoren}{groups with operators}{33}{14}{Birkhoff}{Applications to algebra, \S\,4 (groups with operators)}
\vfill
\TermRow{38}{Gruppencharaktere}{group characters}{28}{13}{Etingof et al.}{\S\,3.5, Theorem 3.8 (finite group characters)}
\vfill
\TermRow{39}{Gruppenrings}{group ring}{33}{13}{Etingof et al.}{\S\,1.2, example 5 (group algebra)}
\vfill
\TermRow{40}{größten gemeinsamen Teiler}{greatest common divisor}{19}{4}{Noether, trans. Berlyne}{\S\,1, p.~7 (sum of ideals)}
\vfill
\TermRow{41}{Hauptideal}{principal ideal}{30}{20}{Bosch}{\S\,1.1, p.~11 (principal ideals)}
\vfill
\TermRow{42}{Hauptordnung}{principal order}{31}{12}{Rothkegel}{\S\,1, p.~155 (maximal order, ring of integers)}
\vfill
\TermRow{43}{Hilbertschen Irreduzibilitätssatz}{Hilbert's irreducibility theorem}{11}{17}{Serre}{Theorem 3.4.1, p.~25}
\vfill
\TermRow{44}{hyperkomplexen Systemen}{hypercomplex systems}{33}{14}{Birkhoff}{Applications to algebra, \S\,3, exercise 4 (hypercomplex algebra)}
\vfill
\TermRow{45}{Idealbasis}{ideal basis}{19}{4}{Noether, trans. Berlyne}{\S\,1, p.~8}
\vfill
\TermRow{46}{infinitesimale Transformation}{infinitesimal transformation}{13}{5}{Noether, trans. Tavel}{\S\,3, following eq. (17)}
\clearpage\TermHeading
\vfill
\TermRow{47}{Integritätsbasis}{integrity basis}{5}{16}{Desmorat et al.}{Definition 4.1 (polynomial generators in the invariant case)}
\vfill
\TermRow{48}{endliche Integritätsbasis}{finite integrity basis}{29}{16}{Desmorat et al.}{Definition 4.1 (finite generating set)}
\vfill
\TermRow{49}{Integritätsbereich}{integral domain}{29}{21}{Jacobson}{\S\,2.2, Types of Rings}
\vfill
\TermRow{50}{endliche Integritätsbereiche}{finitely generated integral domains}{6}{21}{Jacobson}{\S\,2.2, Types of Rings (see the qualification in the notation guide)}
\vfill
\TermRow{51}{Invarianten}{invariants}{2}{1}{Glenn}{\S\,9.2.4, p.~190}
\vfill
\TermRow{52}{Invariantenkörper}{invariant field}{11}{6}{Milne}{Ch. 3, definition preceding Theorem 3.4 (fixed field)}
\vfill
\TermRow{53}{irreduzible}{irreducible}{33}{13}{Etingof et al.}{Definition 1.12, p.~8}
\vfill
\TermRow{54}{irreduzibles Ideal}{irreducible ideal}{19}{4}{Noether, trans. Berlyne}{\S\,9, p.~38 (the noncommutative discussion)}
\vfill
\TermRow{55}{isomorphe Abbildung}{isomorphic mapping}{10}{20}{Bosch}{\S\,1.1, Definition 2 (isomorphism of rings)}
\vfill
\TermRow{56}{kleinste gemeinsame Vielfache}{least common multiple}{19}{4}{Noether, trans. Berlyne}{\S\,2, opening, p.~9 (intersection of ideals)}
\vfill
\TermRow{57}{Kompositionsreihe}{composition series}{33}{14}{Birkhoff}{Applications to algebra, \S\,4 (groups with operators and Jordan–Hölder theorem)}
\vfill
\TermRow{58}{kontinuierliche Gruppe}{continuous group}{13}{5}{Noether, trans. Tavel}{\S\,1, definition of finite and infinite continuous groups}
\vfill
\TermRow{59}{kontragredient}{contragredient}{3}{1}{Glenn}{\S\,9.1.2, p.~178}
\vfill
\TermRow{60}{Kontravarianten}{contravariants}{2}{1}{Glenn}{\S\,9.2.4, p.~190}
\vfill
\TermRow{61}{Kovarianten}{covariants}{2}{1}{Glenn}{\S\,9.2.4, p.~190}
\vfill
\TermRow{62}{Körper}{field}{6}{6}{Milne}{Definition 1.1, p.~8 (commutative field)}
\clearpage\TermHeading
\vfill
\TermRow{63}{Körper}{division ring}{33}{21}{Jacobson}{\S\,2.2, Types of Rings (in the possibly noncommutative sense)}
\vfill
\TermRow{64}{Lagrangeschen Ausdrücke}{Lagrange expressions}{13}{5}{Noether, trans. Tavel}{\S\,1, between eqs. (2) and (3)}
\vfill
\TermRow{65}{Modul}{modulus}{2}{1}{Glenn}{\S\,5.1.1, pp.~108–109}
\vfill
\TermRow{66}{Modul}{module}{19}{4}{Noether, trans. Berlyne}{\S\,9 (modules relative to a ring)}
\vfill
\TermRow{67}{Modulbasis}{module bases}{7}{4}{Noether, trans. Berlyne}{\S\,1, definition of ideal basis and footnote 8 (ideals called modules)}
\vfill
\TermRow{68}{Norm}{norm}{31}{7}{Milne}{Ch. 2, p.~31, Proposition 2.19}
\vfill
\TermRow{69}{Nullideal}{zero ideal}{31}{20}{Bosch}{\S\,1.1, p.~11, Definition 3}
\vfill
\TermRow{70}{Nullteiler}{zero divisors}{31}{21}{Jacobson}{\S\,2.2, Types of Rings}
\vfill
\TermRow{71}{Ordnung}{order}{2}{1}{Glenn}{\S\,2.2.1 (Glenn's degree in coefficients corresponds to Noether's order here)}
\vfill
\TermRow{72}{Ordnung}{order}{31}{12}{Rothkegel}{\S\,1, p.~155}
\vfill
\TermRow{73}{Ordnung der Gruppe}{order of the group}{7}{3}{Noether, trans. McLarty}{\S\,2, p.~2}
\vfill
\TermRow{74}{Polaren}{polars}{2}{1}{Glenn}{\S\,9.2.1, pp.~183–184}
\vfill
\TermRow{75}{Polarisation}{polarization}{2}{1}{Glenn}{\S\,9.2.1, pp.~183–184}
\vfill
\TermRow{76}{Polynomideale}{polynomial ideals}{22}{4}{Noether, trans. Berlyne}{\S\,10, polynomial rings}
\vfill
\TermRow{77}{Primideale}{prime ideals}{19}{4}{Noether, trans. Berlyne}{\S\,4, Definition III, p.~16}
\vfill
\TermRow{78}{Primäre Ideale}{primary ideals}{19}{4}{Noether, trans. Berlyne}{\S\,4, Definition III, p.~16}
\clearpage\TermHeading
\vfill
\TermRow{79}{primären Komponenten}{primary components}{19}{4}{Noether, trans. Berlyne}{Introduction, p.~3}
\vfill
\TermRow{80}{Primärideal}{primary ideal}{25}{4}{Noether, trans. Berlyne}{\S\,4, Definition III}
\vfill
\TermRow{81}{Primärideale}{primary ideals}{24}{4}{Noether, trans. Berlyne}{\S\,4, Definition III}
\vfill
\TermRow{82}{Quotientenkörper}{quotient field}{30}{7}{Milne}{Definition 2.8, p.~28 (field of fractions)}
\vfill
\TermRow{83}{Quotientenring}{ring of quotients}{30}{20}{Bosch}{\S\,1.2, p.~21, Example (2) (total quotient ring)}
\vfill
\TermRow{84}{Rationalbasis}{rational basis}{5}{6}{Milne}{Theorem 9.19, p.~117 (field generation, one-variable case)}
\vfill
\TermRow{85}{rationalen Funktionenkörpern}{rational function fields}{6}{10}{Stichtenoth}{Example 1.1.3, p.~1 (one variable)}
\vfill
\TermRow{86}{Reduzent}{reducent}{2}{2}{Glenn}{\S\S\,8–9, pp.~222–225 (reducible modulus and form-sequence; Noether defines the word in paper 2, \S\,3, and \emph{reducent} is taken over from her German)}
\vfill
\TermRow{87}{reduzible Formenreihe}{reducible form sequence}{2}{2}{Glenn}{\S\S\,8–9, pp.~222–225 (reducible modulus and form-sequences)}
\vfill
\TermRow{88}{relativ vollständiges System}{relatively complete system}{2}{1}{Glenn}{\S\,5.1.1, pp.~108–109}
\vfill
\TermRow{89}{Restklassenkörper}{residue class field}{31}{7}{Milne}{Ch. 7, p.~127 (residue field)}
\vfill
\TermRow{90}{Restklassenring}{residue class ring}{31}{7}{Milne}{Ch. 1, p.~14 (quotient ring)}
\vfill
\TermRow{91}{Resultanten}{resultants}{22}{9}{Verschelde}{Lecture 2, Resultants}
\vfill
\TermRow{92}{Riemannschen Fläche}{Riemann surface}{14}{6}{Milne}{Example 9.15(b), p.~117}
\vfill
\TermRow{93}{Satz von der endlichen Kette}{theorem on the finite chain}{19}{4}{Noether, trans. Berlyne}{\S\,1, Theorem I, p.~8 (ascending chain condition)}
\vfill
\TermRow{94}{simultane System zweier quadratischen Formen}{simultaneous system of two quadratic forms}{2}{1}{Glenn}{\S\,9.2.4, pp.~188–190}
\vfill
\TermRow{95}{Spur}{trace}{31}{7}{Milne}{Ch. 2, p.~31, Proposition 2.19}
\clearpage\TermHeading
\vfill
\TermRow{96}{symbolischen Faltungsprozeß}{symbolic process of convolution}{4}{22}{Grace and Young}{§\,42, pp.~40–41 (convolution)}
\vfill
\TermRow{97}{symbolischen Methode}{symbolic method}{3}{1}{Glenn}{\S\,4.3.1, pp.~82–83 (symbolical products)}
\vfill
\TermRow{98}{symmetrischen Funktionen}{symmetric functions}{7}{3}{Noether, trans. McLarty}{p.~1, \S\,1}
\vfill
\TermRow{99}{Teiler}{divisor}{19}{4}{Noether, trans. Berlyne}{\S\,1, p.~7}
\vfill
\TermRow{100}{Teilerkette}{divisor chain}{26}{4}{Noether, trans. Berlyne}{\S\,1, Theorem I (ascending chain condition)}
\vfill
\TermRow{101}{Teilerkettensatz}{divisor chain condition}{29}{4}{Noether, trans. Berlyne}{\S\,1, Theorem I, p.~8 (ascending chain condition)}
\vfill
\TermRow{102}{ternären biquadratischen Form}{ternary quartic form}{2}{1}{Glenn}{\S\S\,2.2.1, 9.2.1 (ternary homogeneous form of variable degree four)}
\vfill
\TermRow{103}{Transzendenzgrad}{transcendence degree}{29}{6}{Milne}{Ch. 9, preceding Example 9.15 and Proposition 9.16, pp.~116–117}
\vfill
\TermRow{104}{Überschiebung}{transvection}{2}{1}{Glenn}{\S\,9.2.1, pp.~183–184}
\vfill
\TermRow{105}{Unbestimmten}{indeterminates}{6}{6}{Milne}{\S\,1.5, p.~10}
\vfill
\TermRow{106}{unzerlegbare}{indecomposable}{33}{13}{Etingof et al.}{Definition 1.15, p.~8}
\vfill
\TermRow{107}{Variationsprobleme}{variational problems}{13}{5}{Noether, trans. Tavel}{abstract (problems in variation)}
\vfill
\TermRow{108}{Variationsrechnung}{calculus of variations}{13}{5}{Noether, trans. Tavel}{abstract}
\vfill
\TermRow{109}{Vielfachenkette}{multiple chain}{26}{15}{Stacks Project}{\S\,10.53, Definition 10.53.1 (descending chain condition)}
\vfill
\TermRow{110}{vollkommenem}{perfect}{31}{6}{Milne}{Proposition 2.24, p.~33}
\vfill
\TermRow{111}{Zahlkörpers}{number field}{30}{7}{Milne}{p.~2 (definition of algebraic number field)}
\vfill
\TermRow{112}{Zwischenkörper}{intermediate field}{29}{6}{Milne}{Ch. 9, Theorem 9.19, p.~117}
\vfill\clearpage
\Drop{symbols}{0}{Notation in the papers}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation in the papers}
\noindent The symbols below have the meanings given in the individual papers. Click a printed page number to open the corresponding passage. The two columns of links refer to the same printing.
\newcommand{\UseSymbol}[4]{\par\addvspace{10pt}\noindent\begin{minipage}{\linewidth}
\raggedright\noindent{\color{Ink}\large #3}\hfill{\sffamily\small Paper #1\quad\Go{de-f-#1-#2}{Original #2}\quad\Go{en-f-#1-#2}{English #2}}\par\smallskip
#4\par\vskip 8pt\Rule\end{minipage}\par}
\UseSymbol{2}{23}{\textit{Ordnung} and \textit{Grad}}{In the note on Maisano, \emph{order} counts degree in the coefficients, \emph{degree} counts degree in the variables. Other accounts reverse these names. Compare \Go{ref-1}{Glenn, §2.2.1}.}
\UseSymbol{2}{25}{\( f=a_x^4 \)}{The symbolic fourth power represents the ternary quartic. In the list of symbols, \(a,b,c\) are letters of the symbolic calculus. The bracket \((abc)\) represents a determinant. The two \Go{de-table-1}{original} and \Go{en-table-1}{translated} tables sort the forms by their degrees in \(x\) and \(u\).}
\UseSymbol{6}{183}{\textit{Integritätsbasis}}{In Definition VI an \Go{g-47}{integrity basis} is a finite family of polynomials in terms of which every polynomial of the domain is a polynomial with coefficients in \(\Omega\). Compare \Go{ref-16}{Desmorat et al., Definition 4.1} for the invariant case. An \emph{integral basis} of a module in paper~15 has a different role.}
\UseSymbol{9}{103}{\(\mathfrak G\)}{Here the Fraktur letter denotes a domain of numbers. The conditions I–IV at the opening specify closure, representation by quotients, and which rational or algebraic numbers the domain contains.}
\UseSymbol{13}{237}{\(\psi_i,\ \delta u_i,\ \mathrm{Div}\,A\)}{The \(\psi_i\) are the Lagrange expressions and the \(\delta u_i\) the variations. The divergence sums \(\partial A_i/\partial x_i\) over the independent variables. In (3), on \Go{de-f-13-238}{p.~238} (\Go{en-f-13-238}{English}), it occurs with a plus sign on the side containing \(\delta f\).}
\UseSymbol{19}{30}{\( f\equiv0(\mathfrak M),\quad\mathfrak N\equiv0(\mathfrak M)\)}{The first congruence says that \(f\) belongs to the ideal \(\mathfrak M\). In the second, \(\mathfrak M\) divides \(\mathfrak N\). In modern inclusion notation this means \(\mathfrak N\subseteq\mathfrak M\). Their order matters.}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Ideals, orders and representations}
\UseSymbol{19}{30}{\( \mathfrak D=(\mathfrak A,\mathfrak B) \)}{In the same divisibility convention the greatest common divisor consists of sums \(a+b\) with \(a\in\mathfrak A\) and \(b\in\mathfrak B\). This is the ideal now usually written \(\mathfrak A+\mathfrak B\).}
\UseSymbol{30}{30}{\( \mathfrak R,\ e \)}{The fixed subring \(\mathfrak R\) contains the multiplicative identity \(e\). In §1, modules, orders and integrality are understood relative to this ring. Here \emph{order} has its number-theoretic sense.}
\UseSymbol{31}{92}{\( \gamma\alpha_i=\sum_j c_{ji}\alpha_j \)}{The \(i\)th column of \(C\) gives the coefficients of the product with the \(i\)th basis element. Noether arranges the basis as a row. A change of basis by \(P\) gives \(P^{-1}CP\) on \Go{de-f-31-93}{p.~93} (\Go{en-f-31-93}{English}).}
\UseSymbol{33}{71}{\(\mathfrak G,\ P,\ a\mapsto A\)}{Here \(\mathfrak G\) denotes a group, \(P\) the field of coefficients. The representation sends \(ab\) to \(AB\). On \Go{de-f-33-72}{p.~72} (\Go{en-f-33-72}{English}) the letter read here as \(\mathfrak H\) denotes a group with operators.}

\UseSymbol{35}{65}{\(\mathfrak I,\ \mathfrak M(\mathfrak I)\)}{A function \(g(x)\) belongs to the maximal domain if \(a\cdot g(x)\) belongs to \(\mathfrak I\) for some nonzero integer \(a\). The problem concerns these denominators. As in \Go{de-f-6-183}{paper~6} (\Go{en-f-6-183}{English}), the German word \emph{endlich}, applied here to the integral domain, means generated by finitely many functions. The English says \emph{finitely generated}.}
\Subhead{Three uses of the word \emph{basis}}
\noindent A \Go{g-84}{rational basis} permits rational expressions. An \Go{g-47}{integrity basis} permits polynomial expressions. For a \Go{g-67}{module basis}, the expressions are linear, with coefficients in the indicated ring. In each case the paper specifies the coefficient domain and the requirements on the generators.

\clearpage
\Drop{misprints}{0}{Misprints of the print}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the print}
\newcommand{\MisCols}[5]{\noindent\parbox[t]{.052\linewidth}{\raggedright\small\sffamily\leavevmode\strut\textcolor{Ochre}{#1}}\hfill\parbox[t]{.055\linewidth}{\raggedright\small\sffamily\strut#2}\hfill\parbox[t]{.272\linewidth}{\raggedright\small\strut#3\strut}\hfill\parbox[t]{.272\linewidth}{\raggedright\small\strut#4\strut}\hfill\parbox[t]{.305\linewidth}{\raggedright\footnotesize\strut#5\strut}\par}
\newcommand{\MisItem}[7]{\MisCols{\raisebox{12pt}[0pt][0pt]{\hypertarget{sic-#1}{}}#1}{#2}{\Go{de-sic-#1}{#4}}{\Go{#3}{#5}}{#6}\vskip 3pt\goodbreak}
\newcommand{\MisPaper}[2]{\par\addvspace{11pt}\needspace{5\baselineskip}\noindent{\sffamily\small\bfseries\color{Ochre}PAPER #1}\enspace{\small #2}\par\nobreak\vskip 2pt\Rule\nobreak\vskip 5pt}
\noindent A small circle\,\Ring\ in the texts leads to this list. The German keeps the reading of the print, and the English gives the reading that is meant. Select an expression to go back to the original (print) or to the English (meant). Where only the spelling of a German word is wrong, the English has no circle, and the link opens the page. A wrong, missing or doubled comma or full stop is put right without a mark, as are single letters in the wrong type face.\par\medskip
{\sffamily\bfseries\footnotesize\color{Ink}\MisCols{}{Page}{Print}{Meant}{Reason}}\vskip 3pt\Rule

\MisPaper{2}{On the construction of the system of forms of the ternary quartic form}
\MisItem{1}{31}{en-sic-1}{\(u_x\cdot\sum_\varrho\cdot\sum_{r=1}^{\lambda}c_{r\varrho}\cdots\)}{\(u_x\cdot\sum_\varrho\cdot\sum_{r=1}^{\lambda}r\cdot c_{r\varrho}\cdots\)}{This is the term linear in \(u_x\) of the \(r\)th power of \((stu)v_x-(stv)u_x\), and the binomial theorem gives it the factor \(r\).}{}
\MisItem{2}{34}{en-f-2-34}{Funktionalindetermanten}{Funktionaldeterminanten}{}{}
\MisItem{3}{38}{en-sic-3}{\((abc)a_x^3b_y^3c^3\)}{\((abc)a_x^3b_y^3c_z^3\)}{The first equation of the system has \(6(abc)a_x^3b_y^3c_z^3\).}{}
\MisItem{4}{38}{en-sic-4}{\(+\frac16i\cdot(xyz)^3\)}{\(+\frac12i\cdot(xyz)^3\)}{Only with \(\frac12\) do equations 1) to 4) give the term \(-\frac1{12}i\cdot(xyz)^3\) of formula (IV.) below; the identity 4) itself, calculated for a quartic form with arbitrary coefficients, has \(\frac12\).}{}
\MisItem{5}{51}{en-sic-5}{\([a_\vartheta^2]_\nu^3\)}{\([a_\vartheta^2]_{\nu^3}\)}{The polar is taken with \(\nu^3\), as in \([a_\vartheta]_{\nu^3}\) in the line above; no third power of the bracket is meant.}{}
\MisItem{6}{53}{en-sic-6}{des Reduzenten \(a\ \)}{des Reduzenten \(a_\eta^3\)}{The indices have dropped out, the print has a gap; in § 9 the same calculation uses \(a_\nu^3\).}{}
\MisItem{7}{55}{en-sic-7}{\(-\frac1{20}(\theta su)\)}{\(-\frac1{20}(\theta su)^4\)}{The comparison with the next line, which has \(-\frac3{10}(\theta su)^4\), gives the term \(\frac1{12}(\theta su)^4\) of the result.}{}
\MisItem{8}{56}{en-sic-8}{\(-\frac12a_\eta^2b_\eta-\frac1{12}g\)}{\(-\frac12a_\eta^2b_\eta^2-\frac1{12}g\)}{An exponent has dropped out; the two formulas for \(\theta_\nu^2(\vartheta\nu x)^2\) in § 9 give \(a_\eta^2b_\eta^2\) here.}{}
\MisItem{9}{58}{en-sic-9}{\(\theta_n^2H_\vartheta^2\)}{\(\theta_\eta^2H_\vartheta^2\)}{The form computed under 10) is \(\theta_\eta^2H_\vartheta^2\), named in the heading and again in the second computation.}{}
\MisItem{10}{63}{en-sic-10}{\(Hj(j\eta x)^2\)}{\(H_j(j\eta x)^2\)}{The form is a convolution of \(H\) with \(j\), so \(j\) is an index of \(H\).}{}
\MisItem{11}{66}{en-sic-11}{\(a_\sigma^2(a\theta\sigma x)^2\)}{\(a_\sigma^2(\widehat{a\theta}\sigma x)^2\)}{The arc over the two symbols is missing.}{}
\MisItem{12}{68}{en-sic-12}{\(L_\vartheta(\theta,H\cdot L,u^4)\)}{\(L_\vartheta(\theta,H\cdot L,u)^4\)}{The exponent belongs to the whole bracket, as in \((\theta,H\cdot L,u)^4\) in the line above.}{}
\MisItem{13}{68}{en-sic-13}{\(H_3\)}{\(H^3\)}{The irreducible form that follows is \((KH^3u)^6\).}{}
\MisItem{14}{76}{en-sic-14}{\(((\vartheta\nu x^2),s,u)\)}{\(((\vartheta\nu x)^2,s,u)\)}{The exponent belongs to the whole factor \((\vartheta\nu x)\), as in the entry beside it, \(((\vartheta\nu x)^2,s,u)^2\).}{}
\MisItem{15}{76}{en-sic-15}{\(\theta\ s_\nu\)}{\(\theta_\nu s_\nu\)}{An index has dropped out, the print has a gap; Table II has it.}{}
\MisItem{16}{77}{en-sic-16}{\((\vartheta\nu x)^2,s,u)^4\)}{\(((\vartheta\nu x)^2,s,u)^4\)}{The opening bracket of the transvection of \((\vartheta\nu x)^2\) with \(s\) is missing.}{}
\MisItem{17}{77}{en-sic-17}{\(\theta_\nu s\ (\theta su)^2\)}{\(\theta_\nu s_\nu(\theta su)^2\)}{An index has dropped out, the print has a gap.}{}
\MisItem{18}{77}{en-sic-18}{\(H(su)^2\)}{\((Hsu)^2\)}{}{}
\MisItem{19}{78}{en-sic-19}{\(\theta\ (\vartheta\nu x)s_\nu\)}{\(\theta_\nu(\vartheta\nu x)s_\nu\)}{An index has dropped out, the print has a gap; p. 77 has the form sequence \(\theta_\nu(\vartheta\nu x)s_\nu\).}{}
\MisItem{20}{78}{en-sic-20}{\(g\vartheta(\theta gu)\), four times}{\(g_\vartheta(\theta gu)\)}{\(\vartheta\) is an index of \(g\) in all four formulas; the print has it on the line.}{}
\MisItem{21}{78}{en-sic-21}{\((j\nu x)^3,s,u)\)}{\(((j\nu x)^3,s,u)\)}{The opening bracket is missing; the entries above it are \(((j\nu x)^2,s,u)\) and \(((j\nu x)^2,s,u)^2\).}{}
\MisItem{22}{78}{en-sic-22}{\((aHu)^2,s,u)^2\)}{\(((aHu)^2,s,u)^2\)}{The opening bracket is missing; the entry before it is \(((aHu),s,u)^3\).}{}
\MisItem{23}{80}{en-sic-23}{\((\widehat{\vartheta'}\nu su)\)}{\((\widehat{\vartheta'\nu}su)\)}{A bracket of this kind has three terms, so \(\vartheta'\) and \(\nu\) stand together under one arc, as \(\vartheta\) and \(\nu\) do in the factor before it.}{}
\MisItem{24}{82}{en-sic-24}{\(a_\nu(asu)^3\cdot b_\nu^2\)}{\(a_\nu(asu)^3\cdot b_{\nu_1}^2\)}{The product treated here is \(a_\nu\cdot b_{\nu_1}^2\), with two different symbols \(\nu\) and \(\nu_1\); the last line of (31.) has \(b_{\nu_1}^2\) too.}{}
\MisItem{25}{90}{en-sic-25}{\((KHu)\)}{\((KHu)^2\)}{\((KHu)\) itself decomposes; the irreducible form in the list of § 12 is \((KHu)^2\).}{}
\MisItem{26}{90}{en-sic-26}{\(((\theta Hu),s,u)^2\)}{\(((\theta Hu)^2,s,u)^2\)}{\(((\theta Hu),s,u)^2\) already stands in row 9; the list of irreducible forms has \(((\theta Hu)^2,s,u)^2\) beside \(((\theta Hu),s,u)^3\).}{}
\MisItem{27}{90}{en-sic-27}{\(((aH^2u)^3\cdot H\;,s,u)^3\)}{\(((aH^2u)^3\cdot H_j,s,u)^3\)}{The list of irreducible forms has \(((aH^2u)^3\cdot H_j,s,u)^3\); in the table the place of the index is empty.}{}
\MisPaper{4}{On the invariant theory of forms in $n$ variables}
\MisItem{28}{128}{en-sic-28}{\(\alpha^{(i+1)}\cdots\alpha^nx\)}{\(\alpha^{(i+1)}\cdots\alpha^{(n)}x\)}{The last of the rows \(\alpha^{(1)},\dots,\alpha^{(n)}\) is meant, as on the right-hand side.}{}
\MisItem{29}{129}{en-sic-29}{\((a^{(2)}\cdots a^{(\varrho)}q_{n-\varrho-1})\)}{\((a^{(2)}\cdots a^{(\varrho)}q_{n-\varrho+1})\)}{\(a^{(2)},\dots,a^{(\varrho)}\) are \(\varrho-1\) rows, so \(n-\varrho+1\) more are needed to fill the determinant, as in (16.)}{}
\MisItem{30}{129}{en-f-4-129}{Reiheh}{Reihen}{}{}
\MisItem{31}{129}{en-sic-31}{\(a^{(i-1)}a^{(i+1)}a^{(\varrho)}q_{n-\varrho+1}\)}{\(a^{(i-1)}a^{(i+1)}\cdots a^{(\varrho)}q_{n-\varrho+1}\)}{All the rows except \(a^{(i)}\) stand here, as in (16.); the dots between \(a^{(i+1)}\) and \(a^{(\varrho)}\) are missing.}{}
\MisItem{32}{130}{en-sic-32}{\(\varrho_1+\varrho_2+\cdots\varrho_k\)}{\(\varrho_1+\varrho_2+\cdots+\varrho_k\)}{\(\varrho\) is the sum of the \(k\) numbers; the last plus sign is missing.}{}
\MisItem{33}{130}{en-sic-33}{\(b^{(i-1)}b^{(i+1)}b^{(\varrho_2)}\)}{\(b^{(i-1)}b^{(i+1)}\cdots b^{(\varrho_2)}\)}{The corresponding lines for the \(a\) and the \(k\) have the dots.}{}
\MisItem{34}{130}{en-sic-34}{\((-1)^{(\varrho_1+\cdots\varrho_{k-1})\varrho_k}\)}{\((-1)^{(\varrho_1+\cdots+\varrho_{k-1})\varrho_k}\)}{The exponent contains the sum of the \(k-1\) numbers \(\varrho_1,\dots,\varrho_{k-1}\).}{}
\MisItem{35}{136}{en-sic-35}{\((B^\sigma\,|\,p_\sigma)^{n-\varrho}\)}{\((B^\sigma\,|\,p'_\sigma)^{n-\varrho}\)}{The form that is developed is \((A^\sigma\,|\,p_\sigma)^m(B^\sigma\,|\,p'_\sigma)^n\).}{}
\MisItem{36}{137}{en-sic-36}{\(A_{n-\sigma}p_{\sigma-\lambda}\)}{\(A_{n-\sigma}p_{\sigma-\lambda-\alpha}\)}{Under the sum over \(\alpha\) the grades of \(q\) and \(p\) both go down by \(\alpha\), as in (37.)}{}
\MisItem{37}{140}{en-sic-37}{\(\lambda=1,2,\ldots\sigma,n-\tau\)}{\(\lambda=1,2,\ldots\tau,n-\sigma\)}{The rows \(q_{n-\sigma-\lambda}\) and \(p_{\tau-\lambda}\) require \(\lambda\leqq n-\sigma\) and \(\lambda\leqq\tau\), as in (41.) and (46.)}{}
\MisItem{38}{141}{en-sic-38}{\(\left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{q_{n-\tau}}p_{\tau-\lambda}\right)=0\)}{\(\left(q_{n-\sigma-\lambda}\frac{\partial}{\partial p_\sigma}\middle|\frac{\partial}{\partial q_{n-\tau}}p_{\tau-\lambda}\right)\varphi=0\)}{(46.) says that the process (45.), which has \(\frac{\partial}{\partial q_{n-\tau}}\), gives zero when it is applied to the normal form \(\varphi\).}{}
\MisItem{39}{149}{en-sic-39}{\((sT^\lambda\,|\,S^\lambda x)\)}{\((sT^\lambda\,|\,S_\lambda x)\)}{The member before it in the same chain is \((R^{\lambda+1}\,|\,S_\lambda x)\).}{}
\MisPaper{6}{Fields and systems of rational functions}
\MisItem{40}{163}{en-f-6-163}{ans}{aus}{}{}
\MisItem{41}{164}{en-f-6-164}{d. Größen aus \(\Omega\)}{d. h. Größen aus \(\Omega\)}{}{}
\MisItem{42}{174}{en-sic-42}{\(H(\xi)\ne0\)}{\(H^*(\xi)\ne0\)}{The function is \(H^*\), as in the equation before it and in (7).}{}
\MisItem{43}{174}{en-sic-43}{\(H(\xi)\ne0\)}{\(H^*(\xi)\ne0\)}{This is the system (7), which has \(H^*(\xi)\ne0\).}{}
\MisItem{44}{175}{en-f-6-175}{mau}{man}{}{}
\MisItem{45}{178}{en-f-6-178}{jedes Integritätsbereich}{jedes Integritätsbereichs}{}{}
\MisItem{46}{179}{en-sic-46}{\(\alpha+\alpha_1+\cdots+\alpha_o=i\)}{\(\alpha+\alpha_1+\cdots+\alpha_\varrho=i\)}{The exponents are \(\alpha,\alpha_1,\dots,\alpha_\varrho\), as in the display before it.}{}
\MisItem{47}{181}{en-sic-47}{\(\mathfrak K_{n\varrho}\)}{\(\mathfrak K_{n\sigma}\)}{The field with which the sentence begins, and to which its conclusion refers, is \(\mathfrak K_{n\sigma}\).}{}
\MisItem{48}{186}{en-sic-48}{\(A_\tau(G_i(x))\)}{\(A_\tau(G_i^*(x))\)}{\(\lambda_i=G_i^*(x)\) is substituted.}{}
\MisItem{49}{187}{en-f-6-187}{Existensbeweis}{Existenzbeweis}{}{}
\MisItem{50}{188}{en-sic-50}{\((x_1x_2)^{i_1}(x_1x_2)^{i_2}\)}{\((x_1x_2)^{i_1}(x_1x_2^2)^{i_2}\)}{The third function of the system is \(x_1x_2^2\), and the second condition below counts \(2i_2\).}{}
\MisItem{51}{190}{en-sic-51}{\(G_{nn}\)}{\(\mathfrak G_{nn}\)}{The domain is \(\mathfrak G_{nn}\), named just before; \(G\) is the permutation group.}{}
\MisPaper{7}{The finiteness theorem for the invariants of finite groups}
\MisItem{52}{89}{en-sic-52}{\(\cdots=f(x^{(k)})=\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)})\)}{\(\cdots=f(x^{(h)})=\frac1h\cdot\sum_{k=1}^{h}f(x^{(k)})\)}{The chain runs through all \(h\) transformed rows, and \(k\) is the letter of summation. (Probable.)}{}
\MisPaper{8}{On the polynomial representation of the invariants of a system of arbitrarily many ground forms}
\MisItem{53}{94}{en-f-8-94}{volle Systeme von}{volle System von}{}{}
\MisItem{54}{100}{en-f-8-100}{audrückt}{ausdrückt}{}{}
\MisItem{55}{100}{en-sic-55}{\(k\Bigl(\frac{\partial}{\partial x},\ldots\Bigr)\Delta\Bigl(\frac{\partial}{\partial x},\ldots\Bigr)=h\Bigl(\frac{\partial}{\partial x},\ldots\Bigr)h(x,y,z)\)}{\(k\Bigl(\frac{\partial}{\partial x},\ldots\Bigr)\Delta\Bigl(\frac{\partial}{\partial x},\ldots\Bigr)\allowbreak h(x,y,z)=h\Bigl(\frac{\partial}{\partial x},\ldots\Bigr)h(x,y,z)\)}{\(h(x,y,z)\) is missing on the left; the differentiations act on it on both sides.}{}
\MisItem{56}{102}{en-f-8-102}{Kombiuationen}{Kombinationen}{}{}
\MisPaper{9}{The most general domains of integral transcendental numbers}
\MisItem{57}{108}{en-f-9-108}{durchlaufe}{durchlaufen}{}{}
\MisItem{58}{110}{en-sic-58}{enthält, nur \(a\) eine beliebige}{enthält, wo \(a\) eine beliebige}{The clause explains the letter \(a\) in \(a\cdot(z-\alpha)\).}{}
\MisItem{59}{113}{en-f-9-113}{algebraisch-ganse}{algebraisch-ganze}{}{}
\MisItem{60}{120}{en-sic-60}{\(f_{\lambda_i}(\eta,\zeta_i)=0\)}{\(f_{\lambda_i}^{(i)}(\eta,\zeta_i)=0\)}{The upper index has dropped out; the coefficient is that of the equation before.}{}
\MisItem{61}{126}{en-sic-61}{\(G_\sigma\)}{\(\mathfrak G_\sigma\)}{The domain is written \(\mathfrak G_\sigma\) in the next sentence, and its companion here is \(\mathfrak G_1\).}{}
\MisPaper{10}{The functional equations of the isomorphic mapping}
\MisItem{62}{544}{en-sic-62}{wegen \((X-x)\) gehen}{wegen \((X-x)=0\) gehen}{The relation \((X-x)=0\) stands a few lines before. (Probable.)}{}
\MisPaper{11}{Equations with a prescribed group}
\MisItem{63}{221}{en-f-11-221}{Grnppe}{Gruppe}{}{}
\MisItem{64}{223}{en-f-11-223}{Funkticnen}{Funktionen}{}{}
\MisItem{65}{224}{en-f-11-224}{Bedingungeu}{Bedingungen}{}{}
\MisItem{66}{225}{en-f-11-225}{Funtionen}{Funktionen}{}{}
\MisItem{67}{226}{en-sic-67}{Parameterdarstellung (2)}{Parameterdarstellung (9)}{The representation by parameters that has just been shown to give all these equations is (9); (2) is an equation with numerical coefficients.}{}
\MisItem{68}{226}{en-f-11-226}{ans}{aus}{}{}
\MisPaper{12}{Invariants of arbitrary differential expressions}
\MisItem{69}{37}{en-f-12-37}{System}{Systemen}{}{}
\MisItem{70}{37}{en-sic-70}{\(\partial x_{i_1}\ldots\partial x_{t_\varrho}\)}{\(\partial x_{i_1}\ldots\partial x_{i_\varrho}\)}{The \(\varrho\) indices are \(i_1,\dots,i_\varrho\).}{}
\MisItem{71}{41}{en-sic-71}{\(\varkappa\varphi_\varrho^{(i)}\)}{\(\varkappa^\varrho\varphi_\varrho^{(i)}\)}{\(\varphi_\varrho^{(i)}\) is homogeneous of order \(\varrho\), as the sentence before the formula says.}{}
\MisItem{72}{42}{en-sic-72}{\(F_1(u,du)+\cdots F_\varrho(u,du)+\cdots\)}{\(F_1(u,du)+\cdots+F_\varrho(u,du)+\cdots\)}{A plus sign is missing.}{}
\MisItem{73}{42}{en-sic-73}{\(\frac{\partial F_\varrho}{\partial\delta u^\varrho}\), so also twice after it}{\(\frac{\partial^\varrho F_\varrho}{\partial\delta u^\varrho}\)}{These are derivatives of the order \(\varrho\); the next formula writes \(\partial^{\varrho+\sigma}\) in the numerator. (Probable.)}{}
\MisItem{74}{43}{en-sic-74}{Invariante der \(F(\delta u,du)\)}{Invariante der \(F_\varrho(\delta u,du)\)}{The plural “der” asks for the single forms \(F_\varrho\) of the expansion, as in the sentences that follow. (Probable.)}{}
\MisItem{75}{43}{en-f-12-43}{höhere Differentiale}{höheren Differentiale}{}{}
\MisItem{76}{44}{en-f-12-44}{Reduktionsssatz}{Reduktionssatz}{}{}
\MisItem{77}{44}{en-sic-77}{\(]\varOmega_2]\)}{\([\varOmega_2]\)}{The form is \([\varOmega_2]\), as in the lines before; the first bracket is turned.}{}
\MisPaper{13}{Invariant variational problems}
\MisItem{78}{236}{en-f-13-236}{differentieerbar}{differenzierbar}{}{}
\MisItem{79}{237}{en-f-13-237}{durchfuhrbar}{durchführbar}{}{}
\MisItem{80}{243}{en-sic-80}{\(\sum\psi_i\,\delta u_i\)}{\(\sum\psi_i\,\bar\delta u_i\)}{(14) transforms the sum \(\sum\psi_i\,\bar\delta u_i\) of the lines before it and is then combined with (12).}{}
\MisItem{81}{243}{en-sic-81}{\((-1^\sigma)\)}{\((-1)^\sigma\)}{Integrating by parts \(\sigma\) times gives the factor \((-1)^\sigma\), as in the identity above and in (15).}{}
\MisItem{82}{243}{en-sic-82}{immer \(\varrho\) willkürliche Transformationen auf}{immer \(\varrho\) willkürliche Funktionen auf}{\(\varrho\) counts the arbitrary functions in the infinitesimal transformations.}{}
\MisItem{83}{244}{en-sic-83}{\(\frac{dx}{dt}=\varDelta x_i\)}{\(\frac{dx_i}{dt}=\varDelta x_i\)}{There is one equation for every \(x_i\), as for every \(u_i\) beside it.}{}
\MisItem{84}{244}{en-sic-84}{\(x_i=y\)}{\(x_i=y_i\)}{The initial value of \(x_i\) is \(y_i\), as \(v_i\) is that of \(u_i\).}{}
\MisItem{85}{244}{en-sic-85}{\(a_1\ldots a_\partial\)}{\(a_1\ldots a_\varrho\)}{There are \(\varrho\) parameters.}{}
\MisItem{86}{245}{en-f-13-245}{Relationeu}{Relationen}{}{}
\MisItem{87}{245}{en-f-13-245}{Ausdrück}{Ausdrücke}{}{}
\MisItem{88}{245}{en-f-13-245}{ein Divergenz}{eine Divergenz}{}{}
\MisItem{89}{245}{en-sic-89}{\(\sum T_i\,\delta u_i^{(\lambda)}\)}{\(\sum T_i\,\bar\delta u_i^{(\lambda)}\)}{The equation comes from (13), which has \(\bar\delta u_i^{(\lambda)}\), by putting \(\psi_i=T_i\).}{}
\MisItem{90}{246}{en-sic-90}{von \(\varrho\) und nur willkürlichen Funktionen}{von \(\varrho\) und nur \(\varrho\) willkürlichen Funktionen}{The group \(\mathfrak G_{\infty\varrho}\) depends on exactly \(\varrho\) arbitrary functions; the second \(\varrho\) is missing.}{}
\MisItem{91}{247}{en-f-13-247}{System linear partieller Differentialgleichungen}{System linearer partieller Differentialgleichungen}{(Probable.)}{}
\MisItem{92}{247}{en-sic-92}{\(u_i=v\)}{\(u_i=v_i\)}{The initial value of \(u_i\) is \(v_i\), as in (17).}{}
\MisItem{93}{248}{en-f-13-248}{noch infinitesimale Transformation}{noch infinitesimale Transformationen}{}{}
\MisItem{94}{249}{en-sic-94}{\(\frac{\partial g^{\mu\nu}\mathfrak K_{\mu\tau}}{\partial w^\sigma}\)}{\(\frac{\partial g^{\mu\sigma}\mathfrak K_{\mu\tau}}{\partial w^\sigma}\)}{The sum is a divergence over \(\sigma\), and the next formula has \(g^{\mu\sigma}\mathfrak K_{\mu\tau}p^\tau\) under \(\mathrm{Div}\).}{}
\MisItem{95}{249}{en-sic-95}{\(\left(\sum(2g^{\mu\sigma}\mathfrak K_{\mu\tau}p^\tau-\cdots p^{\mu\nu}\right)\)}{\(\left(\sum 2g^{\mu\sigma}\mathfrak K_{\mu\tau}p^\tau-\cdots p^{\mu\nu}\right)\)}{A bracket is opened behind the sign of summation and never closed; the formula before it, from which this one is taken, does not have it. (Probable.)}{}
\MisItem{96}{250}{en-f-13-250}{Tansformationen}{Transformationen}{}{}
\MisItem{97}{250}{en-sic-97}{\(\delta f\left(y,v,\frac{\partial v}{\partial x},\cdots\right)dy\)}{\(\delta f\left(y,v,\frac{\partial v}{\partial y},\cdots\right)dy\)}{In the second integral \(y\) and \(v\) have taken the place of \(x\) and \(u\), so the derivatives are \(\frac{\partial v}{\partial y}\).}{}
\MisItem{98}{253}{en-sic-98}{\(B^{\lambda)}(y,v,\ldots)\)}{\(B^{(\lambda)}(y,v,\ldots)\)}{The quantities are \(B^{(\lambda)}\), as in the rest of the sentence.}{}
\MisItem{99}{253}{en-f-13-253}{den infinitesimalen Transformation}{den infinitesimalen Transformationen}{}{}
\MisItem{100}{253}{en-sic-100}{\(\sum\psi_i\,du_i\)}{\(\sum\psi_i\,\delta u_i\)}{The note deals with the invariance of \(\int(\sum\psi_i\,\delta u_i)\,dx\), as its first sentence says.}{}
\MisItem{101}{254}{en-sic-101}{\(B^{(\;)}\)}{\(B^{(\lambda)}\)}{The quantities are the \(B^{(\lambda)}\) of the sentence before; the place of the \(\lambda\) is empty.}{}
\MisItem{102}{254}{en-sic-102}{\(\mathfrak G\) wird Untergruppe}{\(\mathfrak G_\sigma\) wird Untergruppe}{The group just named is \(\mathfrak G_\sigma\), and the next sentence calls it a subgroup of the infinite group.}{}
\MisItem{103}{256}{en-sic-103}{\(\frac{\partial f}{\partial u_i''}\)}{\(\frac{\partial f}{\partial u_i'}\)}{\(f\) contains only first derivatives; \(p''(x)\) comes in through \(\bar\delta u_i'\), so its coefficient is \(\sum\frac{\partial f}{\partial u_i'}\).}{}
\MisItem{104}{256}{en-f-13-256}{Ableitungeu}{Ableitungen}{}{}
\MisItem{105}{256}{en-sic-105}{\(f=(n_1'-u_2')\)}{\(f=(u_1'-u_2')\)}{The two functions are \(u_1\) and \(u_2\), and the denominator in \(\varPhi\) has \(u_1'-u_2'\).}{}
\MisItem{106}{256}{en-f-13-256}{charakterisches}{charakteristisches}{}{}
\MisPaper{14}{The arithmetic theory of algebraic functions of one variable in its relation to the other theories and to the theory of number fields}
\MisItem{107}{186}{en-f-14-186}{Aus dieser Eigenschaft allein \dots{} beruhen}{Auf dieser Eigenschaft allein \dots{} beruhen}{}{}
\MisItem{108}{187}{en-sic-108}{\(\mathfrak J\) ein endlicher Modul}{\(M\) ein endlicher Modul}{The theorem is about the module \(M\); \(\mathfrak J\) is the domain of its coefficients.}{}
\MisItem{109}{187}{en-f-14-187}{Invariantensyteme}{Invariantensysteme}{}{}
\MisItem{110}{187}{en-f-14-187}{nach Voraussetzungen von der Form}{nach Voraussetzung von der Form}{}{}
\MisItem{111}{190}{en-f-14-190}{algebraischen Funktion}{algebraischen Funktionen}{}{}
\MisItem{112}{190}{en-f-14-190}{Durchnitt}{Durchschnitt}{}{}
\MisItem{113}{192}{en-f-14-192}{geben}{gehen}{}{}
\MisItem{114}{193}{en-sic-114}{\(g(\eta,\tau_1)=0;\ g_2(\eta\tau_1\tau_2)=0\)}{\(g_1(\eta,\tau_1)=0;\ g_2(\eta,\tau_1,\tau_2)=0\)}{An index and two commas have dropped out.}{}
\MisItem{115}{193}{en-f-14-193}{Eällen}{Fällen}{}{}
\MisItem{116}{193}{en-f-14-193}{adjuugierten}{adjungierten}{}{}
\MisItem{117}{194}{en-f-14-194}{Funkionen}{Funktionen}{}{}
\MisItem{118}{198}{en-f-14-198}{in Betracht kommen- Punktgruppen}{in Betracht kommenden Punktgruppen}{}{}
\MisItem{119}{199}{en-sic-119}{\(\mathfrak b\mathfrak r=\eta\cdot(\alpha)\)}{\(\mathfrak b\mathfrak r=\eta^{-1}\cdot(\alpha)\)}{From \(\mathfrak a=\eta\mathfrak b\) and \(\mathfrak a\mathfrak r=(\alpha)\) follows \(\mathfrak b\mathfrak r=\eta^{-1}(\alpha)\).}{}
\MisItem{120}{199}{en-sic-120}{\(\eta\cdot(\alpha)\)}{\(\eta^{-1}\cdot(\alpha)\)}{This is the ideal \(\mathfrak b\mathfrak r=\eta^{-1}(\alpha)\) again, whose elements are integral.}{}
\MisItem{121}{199}{en-f-14-199}{daraus hinaus, daß}{darauf hinaus, daß}{}{}
\MisItem{122}{199}{en-f-14-199}{Haupideale}{Hauptideale}{}{}
\MisItem{123}{200}{en-f-14-200}{invarient}{invariant}{}{}
\MisPaper{15}{The finiteness of the system of integral invariants of binary forms}
\MisItem{124}{139}{en-f-15-139}{genommmen}{genommen}{}{}
\MisItem{125}{139}{en-f-15-139}{Fumktion}{Funktion}{}{}
\MisItem{126}{142}{en-sic-126}{\(a'_0x'^n_n\)}{\(a'_0x'^n\)}{The term corresponds to \(a_0x^n\); \(x'\) has no index.}{}
\MisItem{127}{142}{en-sic-127}{\(\cdots\sigma_n(\alpha,\beta)y^n\)}{\(\cdots+\sigma_n(\alpha,\beta)y^n\)}{The last term is added, as in (2).}{}
\MisItem{128}{142}{en-sic-128}{\(\cdots\sigma'_ny'^n\)}{\(\cdots+\sigma'_ny'^n\)}{The last term is added, as in (2).}{}
\MisItem{129}{143}{en-sic-129}{\(H(\alpha',\beta)\)}{\(H(\alpha',\beta')\)}{Both \(\alpha\) and \(\beta\) are transformed, as in \(I(\sigma(\alpha',\beta'))\) beside it.}{}
\MisItem{130}{143}{en-sic-130}{Basis aller \(I(\alpha)\)}{Basis aller \(I(a)\)}{\(I_1(a),\ldots,I_k(a)\) are functions of the coefficients \(a\).}{}
\MisItem{131}{148}{en-sic-131}{\(F(ik)=p\cdot H(\alpha,\beta)\)}{\(F((ik))=p\cdot H(\alpha,\beta)\)}{The determinants \((ik)\) are put in the place of the \(\xi_{ik}\), as in \(F((ik))\) in the same sentence.}{}
\MisItem{132}{148}{en-sic-132}{\(\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{13}}\)}{\(\xi_{13}^{\tau_{13}}\xi_{23}^{\tau_{23}}\)}{The exponents \(\tau_{12},\tau_{13},\tau_{23}\) computed above belong to \(\xi_{12},\xi_{13},\xi_{23}\).}{}
\MisItem{133}{149}{en-sic-133}{\(K(ik)\equiv0\)}{\(K((ik))\equiv0\)}{The determinants \((ik)\) are put in the place of the \(\xi_{ik}\), as in \(F_0((ik))\) in (8).}{}
\MisItem{134}{152}{en-sic-134}{\(\varkappa_1,\varkappa_\varrho,\ldots,\varkappa_{r+\sigma}\)}{\(\varkappa_1,\varkappa_2,\ldots,\varkappa_{\varrho+\sigma}\)}{The indices are the \(\varrho+\sigma\) numbers \(\varkappa_1\leqq\varkappa_2\cdots\leqq\varkappa_{\varrho+\sigma}\) introduced above.}{}
\MisItem{135}{155}{en-f-15-155}{Invariauten}{Invarianten}{}{}
\MisPaper{16}{On the series expansion in the theory of forms}
\MisItem{136}{25}{en-f-16-25}{net}{met}{}{}
\MisItem{137}{28}{en-sic-137}{\(\lambda_1x+\lambda_3y\)}{\(\lambda_1x+\lambda_2y\)}{The expression put in for \(z\) is \(\lambda_1x+\lambda_2y\), as in the formula for \(SF\) before it; there is no \(\lambda_3\).}{}
\MisItem{138}{29}{en-sic-138}{\(\lambda_1x+\lambda_3y\)}{\(\lambda_1x+\lambda_2y\)}{The formula is [6] applied to \(F_i\), and the first bracket has only \(\lambda_1\) and \(\lambda_2\).}{}
\MisItem{139}{29}{en-sic-139}{\(\cdots\beta_\varrho\Omega^{k_1}\)}{\(\cdots+\beta_\varrho\Omega^{k_1}\)}{The general term is added to the first two; it has no plus sign before it.}{}
\MisItem{140}{29}{en-sic-140}{\(\cdots\Delta^p\Phi_p\)}{\(\cdots+\Delta^p\Phi_p\)}{The last term of the development is added like the others.}{}
\MisPaper{19}{Ideal theory in rings}
\MisItem{141}{30}{en-f-19-30}{Anwen-wendungen}{Anwendungen}{}{}
\MisItem{142}{32}{en-sic-142}{durch seinen echten Teiler}{durch keinen echten Teiler}{The chain breaks off with \(\mathfrak{B}_i^{(n)}\), so that no proper divisor can take its place.}{}
\MisItem{143}{37}{en-f-19-37}{enstehen}{entstehen}{}{}
\MisItem{144}{37}{en-sic-144}{\([\mathfrak{N}_i^*,\mathfrak{L}]\)}{\([\mathfrak{N}_i^*,\mathfrak{L}_i]\)}{This is the representation \(\mathfrak{M}=[\mathfrak{N}_i^*,\mathfrak{L}_i]\) from which the proof started.}{}
\MisItem{145}{37}{en-f-19-37}{zu weniger als … Ideale}{zu weniger als … Idealen}{}{}
\MisItem{146}{42}{en-sic-146}{\(\mathfrak{B}^k\not\equiv(\mathfrak{N}_i)\)}{\(\mathfrak{B}^k\not\equiv0(\mathfrak{N}_i)\)}{The 0 of the congruence is missing; the lines before it have \(\mathfrak{B}^k\not\equiv0(\mathfrak{Q})\) and \(\mathfrak{B}\not\equiv0(\mathfrak{P})\).}{}
\MisItem{147}{43}{en-sic-147}{\(\mathfrak Q=[x^2,xy,y^\lambda]\)}{\(\mathfrak Q=(x^2,xy,y^\lambda)\)}{Square brackets are the sign of the least common multiple; meant is the ideal generated by the three power products.}{}
\MisItem{148}{43}{en-sic-148}{\(\mathfrak{N}\not\equiv(\mathfrak{P})\)}{\(\mathfrak{N}\not\equiv0(\mathfrak{P})\)}{The 0 of the congruence is missing; \(\mathfrak{L}\not\equiv0(\mathfrak{P})\) follows directly.}{}
\MisItem{149}{43}{en-f-19-43}{bei einem festem}{bei einem festen}{}{}
\MisItem{150}{44}{en-f-19-44}{Zusamenfassend}{Zusammenfassend}{}{}
\MisItem{151}{44}{en-sic-151}{nach Hilfssatz IV}{nach Hilfssatz II}{The relation used here stands in the proof of Lemma II. (Probable.)}{}
\MisItem{152}{48}{en-sic-152}{\([\mathfrak Q_{i_1}\cdots\mathfrak Q_{i\lambda_i}]\)}{\([\mathfrak Q_{i1}\cdots\mathfrak Q_{i\lambda_i}]\)}{Two indices side by side, as in the last term \(\mathfrak Q_{i\lambda_i}\).}{}
\MisItem{153}{52}{en-sic-153}{nicht in \(G\) enthaltenen Gruppen}{nicht in \(G\) enthaltenen Idealen}{\(G\) is a group of ideals, and it is the ideals left over that are divided into groups in the same way.}{}
\MisItem{154}{61}{en-sic-154}{\([\mathfrak{D}_4,\mathfrak{T}_5]\)}{\([\mathfrak{D}_4,\mathfrak{D}_5]\)}{The next line gives \(\mathfrak{D}_4\) and \(\mathfrak{D}_5\).}{}
\MisItem{155}{62}{en-sic-155}{\((2p_1)^{\varrho_1},\ldots\)}{\((2p_1^{\varrho_1}),\ldots\)}{The primary ideals of this ring are the \(\mathfrak{Q}_\varrho=(2p^\varrho)\), as said just before, while \((2p_1)^{\varrho_1}\) is divisible by \(2^{\varrho_1}\); the same holds for the last term.}{}
\MisItem{156}{62}{en-sic-156}{\((2p_a)^{\varrho_a}\)}{\((2p_\alpha)^{\varrho_\alpha}\)}{The index counts the odd primes, while \(a\) is the number that is being factored.}{}
\MisItem{157}{63}{en-f-19-63}{Zerleguug}{Zerlegung}{}{}
\MisItem{158}{65}{en-f-19-65}{ensprechen}{entsprechen}{}{}
\MisItem{159}{66}{en-sic-159}{\(s_1\leqq s_2\leqq s_\lambda\leqq r_\nu\)}{\(s_1\leqq s_2\leqq\cdots\leqq s_\lambda\leqq r_\nu\)}{The exponents of \(\mathfrak{C}\) are \(s_1,\ldots,s_\lambda\), and all of them have to equal \(r_\nu\).}{}
\MisItem{160}{66}{en-f-19-66}{irrreduzible}{irreduzible}{}{}
\MisPaper{20}{An algebraic criterion for absolute irreducibility}
\MisItem{161}{30}{en-f-20-30}{Permutation der Reihe \(a,b\)}{Permutation der Reihen \(a,b\)}{}{}
\MisItem{162}{30}{en-sic-162}{(12), for the second time}{a number of its own}{The number was given before to \(T(\tau,u)=0\); this is what “vermöge (12)” means further on.}{}
\MisItem{163}{32}{en-f-20-32}{einen algebraischen Erweiterungskörper}{einem algebraischen Erweiterungskörper}{}{}
\MisPaper{22}{Kurt Hentzelt, On the theory of polynomial ideals and resultants, reworked by Emmy Noether}
\MisItem{164}{60}{en-sic-164}{\(N(\mathfrak{G}\ \mathfrak{R})\)}{\(N(\mathfrak{G}\mid\mathfrak{R})\)}{The bar of the norm is missing; \(s=N(\mathfrak{G}\mid\mathfrak{S})\) stands beside it.}{}
\MisItem{165}{60}{en-sic-165}{\((s_\varrho)=\mathfrak A/(\mathfrak R)\)}{\((s_\varrho)=\mathfrak A/\mathfrak R\)}{\(\mathfrak R\) is a module; the matching formula \((r_\varrho)=\mathfrak A/\mathfrak S\) has no brackets.}{}
\MisItem{166}{61}{en-f-22-61}{zur \(s_\varrho\)}{zu \(s_\varrho\)}{}{}
\MisItem{167}{61}{en-f-22-61}{Speziallfall}{Spezialfall}{}{}
\MisItem{168}{62}{en-sic-168}{\(\equiv0(\mathfrak{m}_{(u)})\)}{\(\equiv0(\overline{\mathfrak{m}}_{(u)})\)}{The ideal of polynomials in \(y\) is \(\overline{\mathfrak{m}}_{(u)}\), as in (14).}{}
\MisItem{169}{63}{en-sic-169}{\(\sum\beta_\mu(u)\varphi_\lambda(y)\)}{\(\sum\beta_\mu(u)\varphi_\mu(y)\)}{The sum runs over \(\mu\), as in (18) and (19).}{}
\MisItem{170}{63}{en-sic-170}{\(\Gamma_\lambda(u)\)}{\(\Gamma_\lambda(y)\)}{The \(\Gamma_\lambda\) are polynomials in \(y\), as in (18) and (19).}{}
\MisItem{171}{68}{en-sic-171}{\(H(\xi)\equiv0(G^*_{i-1})\)}{\(H(\xi)\equiv0(\mathfrak{G}^*_{i-1})\)}{The module \(\mathfrak{G}^*_{i-1}\) of (30) is meant; \(G\) stands for polynomials.}{}
\MisItem{172}{69}{en-sic-172}{\(b^{(i+1)}\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\)}{\(b^{(i+1)}_1\vartheta_1+\cdots+b^{(i+1)}_t\vartheta_t\)}{The last coefficient has its index, \(b^{(i+1)}_t\).}{}
\MisItem{173}{69}{en-sic-173}{\(a^{(i+1)}\vartheta_1+\cdots+a^{(i+1)}\vartheta_t\)}{\(a^{(i+1)}_1\vartheta_1+\cdots+a^{(i+1)}_t\vartheta_t\)}{The coefficients differ from one another, as \(g^{(i+1)}_1,\ldots,g^{(i+1)}_t\) do in the formula beside it.}{}
\MisItem{174}{71}{en-sic-174}{\(N(\mathfrak{G}_{i-1}\cdot\mathfrak{M}_{i-1})\)}{\(N(\mathfrak{G}_{i-1}\mid\mathfrak{M}_{i-1})\)}{The norm is written with a bar in Definition III and in the formula that follows.}{}
\MisItem{175}{71}{en-sic-175}{Elementarform}{Elementarteilerform}{The theorem is about the two forms just defined, \(R_{\mathfrak{m}}\) and \(E_{\mathfrak{m}}\), and the second is called Elementarteilerform.}{}
\MisItem{176}{71}{en-f-22-71}{umgekekrt}{umgekehrt}{}{}
\MisItem{177}{72}{en-f-22-72}{Linearfotmenmodul}{Linearformenmodul}{}{}
\MisItem{178}{72}{en-sic-178}{\(b^{(i+2)}(x)G(x)\)}{\(b^{(i+1)}(x)G(x)\)}{The condition beside it is \(b^{(i+1)}\ne0\), and it is \(x_{i+1},\ldots,x_n\) that are adjoined.}{}
\MisItem{179}{75}{en-sic-179}{\(x^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}\)}{\(x_\lambda^{\bar k_\lambda-k_\lambda-1}A^{(\lambda)}\)}{The row is \(A^{(\lambda)},x_\lambda A^{(\lambda)},\ldots\), the powers of \(x_\lambda\).}{}
\MisItem{180}{76}{en-sic-180}{\(\bar{\bar x}_i+v_1\bar x_1+\cdots+v_{i-1}\bar x_{i-1}\)}{\(\bar{\bar x}_i+v_1\bar{\bar x}_1+\cdots+v_{i-1}\bar{\bar x}_{i-1}\)}{The zero that belongs to \(\bar{\bar z}_i\) is \(\bar{\bar x}_1\ldots\bar{\bar x}_{i-1},\bar{\bar x}_i\).}{}
\MisItem{181}{79}{en-f-22-79}{ensprechenden}{entsprechenden}{}{}
\MisItem{182}{79}{en-sic-182}{\(R^{(i)}\) und ebenso \(R^{(i)}(z,x)\)}{\(R^{(i)}\) und ebenso \(\bar R^{(i)}(z,x)\)}{The polynomial in \(z\) and \(x\) is \(\bar R^{(i)}(z,x)\), as in (36) and in the sentences that follow.}{}
\MisPaper{23}{Algebraic and differential invariants}
\MisItem{183}{177}{en-sic-183}{\(a'_{j_1\ldots i_n}\)}{\(a'_{j_1\ldots j_n}\)}{The exponents of \(x'_1,\ldots,x'_n\) are \(j_1,\ldots,j_n\).}{}
\MisItem{184}{177}{en-f-23-177}{von den Geraden}{von den Graden}{}{}
\MisItem{185}{181}{en-sic-185}{\(\Delta=|s_{ik}\)}{\(\Delta=|s_{ik}|\)}{The closing bar of the determinant is missing.}{}
\MisItem{186}{183}{en-sic-186}{\(\frac{\partial 2a'}{\partial y^2}=A_2(a,\frac{\partial a}{\partial x},\frac{\partial 2a}{\partial x^2})\)}{\(\frac{\partial^2a'}{\partial y^2}=A_2(a,\frac{\partial a}{\partial x},\frac{\partial^2a}{\partial x^2})\)}{These are the second derivatives, with \(\partial y^2\) and \(\partial x^2\) in the denominators.}{}
\MisPaper{24}{Elimination theory and general ideal theory}
\MisItem{187}{236}{en-f-24-236}{ein Teiler \(\mathfrak{m}\)}{ein Teiler von \(\mathfrak{m}\)}{}{}
\MisItem{188}{236}{en-sic-188}{\(\mathsf{P}(u;x_{i-1},\ldots,x_n)\)}{\(\mathsf{P}(u;x_{i+1},\ldots,x_n)\)}{It is \(x_{i+1},\ldots,x_n\) that are adjoined, as the same sentence says; the values sought are those of \(x_1,\ldots,x_i\).}{}
\MisItem{189}{236}{en-sic-189}{\(v_1\bar x_{1\nu}+\cdots-v_{i-1}\bar x_{i-1,\nu}-v_i\bar x_{i,\nu}\)}{\(v_1\bar x_{1\nu}+\cdots+v_{i-1}\bar x_{i-1,\nu}+v_i\bar x_{i,\nu}\)}{The bracket is the value of one linear form with the coefficients \(v\) at the zero, and its first term is followed by a plus sign; Paper 22 has plus signs throughout in (36).}{}
\MisItem{190}{238}{en-sic-190}{\(T_{\mu\nu}\)}{\(t_{\mu\nu}\)}{\(T\) denotes the power products themselves; they are formed from the coefficients \(t_{\mu\nu}\) of (1').}{}
\MisItem{191}{241}{en-f-24-241}{vor der Dimension}{von der Dimension}{}{}
\MisItem{192}{243}{en-sic-192}{\(\mathsf{P}(u,x_{i+i},\ldots,x_n)\)}{\(\mathsf{P}(u,x_{i+1},\ldots,x_n)\)}{The last of the residue class fields just named is \((\mathsf{P}(u,x_{i+1},\ldots,x_n))\).}{}
\MisItem{193}{243}{en-sic-193}{\(\mathsf{P}(u,x_{i-1},\ldots,x_n)\)}{\(\mathsf{P}(u,x_{i+1},\ldots,x_n)\)}{The \(n-i\) parameters are \(x_{i+1},\ldots,x_n\), as the next sentence says.}{}
\MisItem{194}{250}{en-sic-194}{Dimension von \(\mathfrak{a}\)}{Dimension von \(\bar{\mathfrak{a}}\)}{The ideal that is specialized is \(\bar{\mathfrak{a}}=(\bar{\mathfrak{p}},v+v_1y_1+\cdots+v_ny_n)\).}{}
\MisItem{195}{251}{en-sic-195}{\(c^{(i+1)}\ne0\)}{\(c_\lambda^{(i+1)}\ne0\)}{It is the factor \(c_\lambda^{(i+1)}\) of the congruence beside it.}{}
\MisItem{196}{258}{en-sic-196}{vom Exponenten \(f=2\)}{vom Exponenten \(f=1\)}{The exponent \(f\) belongs to a function of \(x_i^{p^f}\), and here \(p^f=2\).}{}
\MisItem{197}{259}{en-sic-197}{\(P^{i)}\)}{\(P^{(i)}\)}{The opening bracket is missing; \(P^{(i)}\) is the elementary divisor form of \(\mathfrak{p}\).}{}
\MisItem{198}{261}{en-f-24-261}{endlicn}{endlich}{}{}
\MisPaper{29}{The finiteness theorem for the invariants of finite linear groups of characteristic $p$}
\MisItem{199}{35}{en-f-29-35}{des Umgekehrte}{das Umgekehrte}{}{}
\MisPaper{30}{Abstract construction of ideal theory in algebraic number fields and function fields}
\MisItem{200}{31}{en-f-30-31}{abgeleitetete}{abgeleitete}{}{}
\MisItem{201}{32}{en-sic-201}{\(\alpha^n+r_1\alpha^{n+1}+\ldots+r_n=0\)}{\(\alpha^n+r_1\alpha^{n-1}+\ldots+r_n=0\)}{It is the equation of integrality from the definition; it expresses \(\alpha^n\) by \(\alpha^0,\ldots,\alpha^{n-1}\).}{}
\MisItem{202}{39}{en-sic-202}{Elementen aus \(\mathfrak{C}\)}{Elementen aus \(\overline{\mathfrak{C}}\)}{The classes modulo \(\mathfrak{A}\) into which \(\mathfrak{C}^*\) falls are the elements of the module \(\overline{\mathfrak{C}}\) to which it is assigned.}{}
\MisItem{203}{42}{en-sic-203}{\((\mathfrak{av},\mathfrak{bv})\equiv0(\mathfrak a,\mathfrak b)\)}{\((\mathfrak{av},\mathfrak{bv})\equiv0(\mathfrak{ab})\)}{Both ideals are divisible by the product \(\mathfrak{ab}\), while \((\mathfrak a,\mathfrak b)\) is the unit ideal here.}{}
\MisItem{204}{43}{en-f-30-43}{Idale}{Ideale}{}{}
\MisItem{205}{45}{en-sic-205}{\(\mathfrak{a}_i\not\equiv(\mathfrak{p}_1)\)}{\(\mathfrak{a}_i\not\equiv0(\mathfrak{p}_1)\)}{The 0 of the congruence is missing; \(\equiv0(\mathfrak{q}_i)\) follows in the same bracket.}{}
\MisItem{206}{45}{en-sic-206}{\(\mathfrak{a}_i^{\varrho}\equiv0(\mathfrak{q}_i)\)}{\(\mathfrak{a}_i^{\varrho_i}\equiv0(\mathfrak{q}_i)\)}{The exponent depends on \(i\), as in the product \(a_2^{\varrho_2}\ldots a_r^{\varrho_r}\) of the elements.}{}
\MisItem{207}{45}{en-f-30-45}{nnd}{und}{}{}
\MisItem{208}{46}{en-f-30-46}{reduzibel sei}{reduzibel sein}{}{}
\MisItem{209}{47}{en-sic-209}{\(a\ne(0)\)}{\(\mathfrak{a}\ne(0)\)}{The conditions are for the pair of ideals \(\mathfrak{a},\mathfrak{b}\); \(a\) would be an element.}{}
\MisItem{210}{48}{en-f-30-48}{Primärkompouenten}{Primärkomponenten}{}{}
\MisItem{211}{49}{en-sic-211}{\(\bar{\mathfrak{p}}_1,\ldots,\bar{\mathfrak{p}}_r\)}{\(\bar{\mathfrak{p}}_1,\ldots,\bar{\mathfrak{p}}_{\bar r}\)}{They belong to \(\bar{\mathfrak{q}}_1,\ldots,\bar{\mathfrak{q}}_{\bar r}\); that \(\bar r=r\) is only to be shown.}{}
\MisItem{212}{51}{en-f-30-51}{Duch}{Durch}{}{}
\MisItem{213}{55}{en-sic-213}{\(\mathfrak{A}=a:\mathfrak{o}c\)}{\(\mathfrak{A}=\mathfrak{a}:\mathfrak{o}c\)}{The ideal \(\mathfrak{a}\) is meant, for \(\mathfrak{A}c=\mathfrak{a}\) follows; \(a\) is the element with \(\mathfrak{a}\mathfrak{b}=\mathfrak{o}a\).}{}
\MisItem{214}{56}{en-sic-214}{\(\mathfrak{T}\mathfrak{B}\mathfrak{M}=\mathfrak{T}\mathfrak{A}\mathfrak{M}\)}{\(\mathfrak{T}\mathfrak{B}\mathfrak{M}=\mathfrak{A}\mathfrak{M}\)}{This is what \(\mathfrak{T}=\mathfrak{A}\mathfrak{M}:\mathfrak{B}\mathfrak{M}\) says; with \(\mathfrak{T}\) on both sides it would follow that \(\mathfrak{A}=\mathfrak{B}\).}{}
\MisItem{215}{56}{en-sic-215}{\(\mathfrak{T}\mathfrak{B}=\mathfrak{T}\mathfrak{A}\)}{\(\mathfrak{T}\mathfrak{B}=\mathfrak{A}\)}{This is what \(\mathfrak{T}=\mathfrak{A}:\mathfrak{B}\) says, the equation to be proved.}{}
\MisItem{216}{56}{en-sic-216}{\((\mathfrak{a}\,\mathfrak{c})=\mathfrak{o}\)}{\((\mathfrak{a},\mathfrak{c})=\mathfrak{o}\)}{The greatest common divisor is meant, not the product: \(\mathfrak{a}\) was chosen with \((\mathfrak{a},\mathfrak{c})=\mathfrak{o}\).}{}
\MisItem{217}{57}{en-sic-217}{alle Axiome I bis IV außer der ganzen Abgeschlossenheit}{alle Axiome I bis V außer der ganzen Abgeschlossenheit}{Integral closedness is Axiom V.}{}
\MisItem{218}{60}{en-f-30-60}{dnrch}{durch}{}{}
\MisPaper{31}{The discriminant theorem for the orders of an algebraic number field or function field}
\MisItem{219}{88}{en-sic-219}{\(\mathfrak{R}_{i+1}+\cdots\mathfrak{R}_r\)}{\(\mathfrak{R}_{i+1}+\cdots+\mathfrak{R}_r\)}{\(\mathfrak{q}_i\) is the sum of all the \(\mathfrak{R}_k\) except \(\mathfrak{R}_i\).}{}
\MisItem{220}{89}{en-sic-220}{\((\gamma_1\varepsilon_1+\cdots\gamma_r\varepsilon_r)\)}{\((\gamma_1\varepsilon_1+\cdots+\gamma_r\varepsilon_r)\)}{The second factor has the sign, \(\delta_1\varepsilon_1+\cdots+\delta_r\varepsilon_r\).}{}
\MisItem{221}{90}{en-sic-221}{\([\mathfrak{R},\bar{\mathfrak{p}}_s]\)}{\([\mathfrak{R},\bar{\mathfrak{p}}_i]\)}{All the ideals \([\mathfrak{R},\bar{\mathfrak{p}}_1],\ldots,[\mathfrak{R},\bar{\mathfrak{p}}_s]\) are meant; \(s\) is their number.}{}
\MisItem{222}{91}{en-f-31-91}{niedrigstens Grades}{niedrigsten Grades}{}{}
\MisItem{223}{95}{en-sic-223}{\(\mathfrak{R}_\beta\) und \(\mathfrak{R}_\gamma\)}{\(R_\beta\) und \(R_\gamma\)}{The ring of matrices belonging to a basis \(\alpha\) is called \(R_\alpha\) in § 4, 1; \(\mathfrak{R}\) is the ring from which one starts.}{}
\MisItem{224}{95}{en-sic-224}{der \(D^{(\beta)}\) und Nullen enthaltenen Matrix}{der \(D^{(\beta)}\) und Nullen enthaltenden Matrix}{The matrix contains \(D^{(\beta)}\) and zeros, it is not contained in them.}{}
\MisItem{225}{95}{en-sic-225}{Isomorphismus zwischen \(R^{(\beta)}\) und \(\mathfrak{R}_\beta\)}{Isomorphismus zwischen \(R^{(\beta)}\) und \(R_\beta\)}{\(D^{(\beta)}\) runs through the ring of matrices \(R_\beta\) that \(\mathfrak{b}\) generates.}{}
\MisItem{226}{98}{en-sic-226}{\(\left|\begin{matrix}a_1^{(1)}&\cdots&a_n^{(1)}\\ \vdots&&\vdots\\ a_n^{(1)}&\cdots&a_n^{(n)}\end{matrix}\right|^2\)}{\(\left|\begin{matrix}a_1^{(1)}&\cdots&a_n^{(1)}\\ \vdots&&\vdots\\ a_1^{(n)}&\cdots&a_n^{(n)}\end{matrix}\right|^2\)}{\(a_n^{(1)}\) already stands at the end of the first row; with it there, the last row begins with \(a_1^{(n)}\). (Probable.)}{}
\MisItem{227}{98}{en-sic-227}{\(\mathsf{P}\varepsilon_i\)}{\(\mathsf{P}\bar\varepsilon_i\)}{The components of \(\mathfrak{R}\) are the \(K_i\bar\varepsilon_i\), with the units of \(\mathfrak{R}[\Omega]=\Omega\bar\varepsilon_1+\cdots+\Omega\bar\varepsilon_n\).}{}
\MisItem{228}{103}{en-sic-228}{nach 1.}{nach 2.}{No. 2 shows that the determinants \(|S(\tau_i\tau_k)|\) depend linearly on those of a module basis; no. 1 is about multiplication rings.}{}
\MisItem{229}{103}{en-f-31-103}{dann und nur}{dann und nur dann}{}{}
\MisPaper{33}{Hypercomplex quantities and representation theory from an arithmetic point of view}
\MisItem{230}{71}{en-f-33-71}{behanntlich}{bekanntlich}{}{}
\MisItem{231}{71}{en-f-33-71}{imbezug}{inbezug}{}{}
\MisItem{232}{71}{en-f-33-71}{der mögliche Darstellungen}{der möglichen Darstellungen}{}{}
\MisItem{233}{72}{en-f-33-72}{heisen}{heissen}{}{}
\MisPaper{35}{On maximal domains of functions with integer coefficients}
\MisItem{234}{68}{en-sic-234}{\(a^*\) Primideal}{\(\mathfrak{a}^*\) Primideal}{The ideal \(\mathfrak{a}^*\) that \(\mathfrak{a}\) generates in \(\mathfrak{o}^*\) is meant; the \(a_i\) are numbers.}{}
\MisItem{235}{68}{en-sic-235}{durch \(a^*\)}{durch \(\mathfrak{a}^*\)}{The homomorphism from \(\mathfrak{o}^*\) to \(\mathfrak{I}^*\) is given by the ideal \(\mathfrak{a}^*\).}{}
\MisItem{236}{70}{en-sic-236}{aufgehen, § 3, 2., (1)), da}{aufgehen (§ 3, 2., (1)), da}{The bracket is closed after (1) but not opened; the next sentence has “(§ 3, 2., (2))”}{}
\MisItem{237}{71}{en-sic-237}{\(\lambda_1^{\sigma_1}\ldots\lambda^{\sigma_s}\)}{\(\lambda_1^{\sigma_1}\ldots\lambda_s^{\sigma_s}\)}{The basis elements are \(\lambda_1,\ldots,\lambda_s\), and the next sentence has the product with \(\lambda_s^{\sigma_s}\).}{}
\clearpage
\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it. Linked editions and translations supply terminology and points of comparison.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize Entries\enspace #3\strut}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Oliver E. Glenn, A Treatise on the Theory of Invariants, Ginn and Co., 1915, Project Gutenberg eBook 9933 (2015 retypesetting, section and page locators refer to that version).\enspace\href{https://www.gutenberg.org/ebooks/9933}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2},\enspace \Go{g-5}{5},\enspace \Go{g-20}{20},\enspace \Go{g-24}{24},\enspace \Go{g-27}{27},\enspace \Go{g-36}{36},\enspace \Go{g-51}{51},\enspace \Go{g-59}{59},\enspace \Go{g-60}{60},\enspace \Go{g-61}{61},\enspace \Go{g-65}{65},\enspace \Go{g-71}{71},\enspace \Go{g-74}{74},\enspace \Go{g-75}{75},\enspace \Go{g-88}{88},\enspace \Go{g-94}{94},\enspace \Go{g-97}{97},\enspace \Go{g-102}{102},\enspace \Go{g-104}{104}}
\GRef{2}{Oliver E. Glenn, A Memoir on the Invariants of Biternary Quantics, American Journal of Mathematics 50 (1928), 209–230.}{\Go{g-26}{26},\enspace \Go{g-86}{86},\enspace \Go{g-87}{87}}
\GRef{3}{Emmy Noether, The Finiteness Theorem for Invariants of a Finite Group, English translation by Colin McLarty of the 1916 paper, arXiv:1503.07849v1, 2015.\enspace\href{https://arxiv.org/abs/1503.07849v1}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19},\enspace \Go{g-29}{29},\enspace \Go{g-32}{32},\enspace \Go{g-33}{33},\enspace \Go{g-35}{35},\enspace \Go{g-73}{73},\enspace \Go{g-98}{98}}
\GRef{4}{Emmy Noether, Ideal Theory in Rings (Idealtheorie in Ringbereichen), English translation by Daniel Berlyne of the 1921 paper, arXiv:1401.2577v1, 2014.\enspace\href{https://arxiv.org/abs/1401.2577v1}{\sffamily\footnotesize [Online]}}{\Go{g-17}{17},\enspace \Go{g-40}{40},\enspace \Go{g-45}{45},\enspace \Go{g-54}{54},\enspace \Go{g-56}{56},\enspace \Go{g-66}{66},\enspace \Go{g-67}{67},\enspace \Go{g-76}{76},\enspace \Go{g-77}{77},\enspace \Go{g-78}{78},\enspace \Go{g-79}{79},\enspace \Go{g-80}{80},\enspace \Go{g-81}{81},\enspace \Go{g-93}{93},\enspace \Go{g-99}{99},\enspace \Go{g-100}{100},\enspace \Go{g-101}{101}}
\GRef{5}{Emmy Noether, Invariant Variation Problems, translated by M. A. Tavel, Transport Theory and Statistical Physics 1 (1971), 183–207, arXiv:physics/0503066v3, 2018.\enspace\href{https://arxiv.org/abs/physics/0503066v3}{\sffamily\footnotesize [Online]}}{\Go{g-10}{10},\enspace \Go{g-13}{13},\enspace \Go{g-21}{21},\enspace \Go{g-25}{25},\enspace \Go{g-46}{46},\enspace \Go{g-58}{58},\enspace \Go{g-64}{64},\enspace \Go{g-107}{107},\enspace \Go{g-108}{108}}
\GRef{6}{James S. Milne, Fields and Galois Theory, version 5.10, September 2022.\enspace\href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3},\enspace \Go{g-6}{6},\enspace \Go{g-52}{52},\enspace \Go{g-62}{62},\enspace \Go{g-84}{84},\enspace \Go{g-92}{92},\enspace \Go{g-103}{103},\enspace \Go{g-105}{105},\enspace \Go{g-110}{110},\enspace \Go{g-112}{112}}
\GRef{7}{James S. Milne, Algebraic Number Theory, version 3.08, July 2020.\enspace\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15},\enspace \Go{g-22}{22},\enspace \Go{g-30}{30},\enspace \Go{g-31}{31},\enspace \Go{g-34}{34},\enspace \Go{g-68}{68},\enspace \Go{g-82}{82},\enspace \Go{g-89}{89},\enspace \Go{g-90}{90},\enspace \Go{g-95}{95},\enspace \Go{g-111}{111}}
\GRef{8}{Peter J. Olver, Differential Invariant Algebras, manuscript dated November 16, 2018.\enspace\href{https://www-users.cse.umn.edu/~olver/mf_/dia.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-11}{11}}
\GRef{9}{Jan Verschelde, Analytic Symbolic Computation, Lecture 2, Elimination Methods, University of Illinois Chicago.\enspace\href{https://homepages.math.uic.edu/~jan/mcs563/mcs563notes/lec02.html}{\sffamily\footnotesize [Online]}}{\Go{g-18}{18},\enspace \Go{g-91}{91}}
\GRef{10}{Henning Stichtenoth, Algebraic Function Fields and Codes, 2nd edition, Graduate Texts in Mathematics 254, Springer, 2009.}{\Go{g-4}{4},\enspace \Go{g-28}{28},\enspace \Go{g-85}{85}}
\GRef{11}{Keith Conrad, The Different Ideal, expository notes.\enspace\href{https://kconrad.math.uconn.edu/blurbs/gradnumthy/different.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-9}{9},\enspace \Go{g-12}{12}}
\GRef{12}{Beata Rothkegel, Maximality of Orders in Number Fields, Banach Center Publications 121 (2020), 155–160.\enspace\href{https://doi.org/10.4064/bc121-14}{\sffamily\footnotesize [DOI]}}{\Go{g-42}{42},\enspace \Go{g-72}{72}}
\GRef{13}{Pavel Etingof, Oleg Golberg, Sebastian Hensel, Tiankai Liu, Alex Schwendner, Dmitry Vaintrob and Elena Yudovina, Introduction to Representation Theory, arXiv:0901.0827v5.\enspace\href{https://arxiv.org/abs/0901.0827v5}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8},\enspace \Go{g-38}{38},\enspace \Go{g-39}{39},\enspace \Go{g-53}{53},\enspace \Go{g-106}{106}}
\GRef{14}{Garrett Birkhoff, Lattice Theory, revised edition, American Mathematical Society Colloquium Publications 25, 1948.}{\Go{g-37}{37},\enspace \Go{g-44}{44},\enspace \Go{g-57}{57}}
\GRef{15}{The Stacks Project Authors, The Stacks Project, Section 10.53, Artinian Rings, tag 00J4.\enspace\href{https://stacks.math.columbia.edu/tag/00J4}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14},\enspace \Go{g-109}{109}}
\GRef{16}{Boris Desmorat, Marc Olive, Nicolas Auffray, Rodrigue Desmorat and Boris Kolev, Computation of Minimal Covariants Bases for 2D Coupled Constitutive Laws, arXiv:2007.01576v2, 2023.\enspace\href{https://arxiv.org/abs/2007.01576v2}{\sffamily\footnotesize [Online]}}{\Go{g-47}{47},\enspace \Go{g-48}{48}}
\GRef{17}{Jean-Pierre Serre, Topics in Galois Theory, notes by Henri Darmon, 1991 Harvard-course manuscript.\enspace\href{https://www.math.mcgill.ca/~darmon/pub/Articles/Serre/c.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-43}{43}}
\GRef{18}{Erich Kaltofen, Fast Parallel Absolute Irreducibility Testing, Journal of Symbolic Computation 1 (1985), 57–67.}{\Go{g-1}{1}}
\GRef{19}{Diane Maclagan, Algebraic Geometry, lecture notes by Florian Bouyer, 2011.\enspace\href{https://warwick.ac.uk/fac/sci/maths/people/staff/fbouyer/algebraic_geometry_lecture_notes.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}}
\GRef{20}{Siegfried Bosch, Algebraic Geometry and Commutative Algebra, 2nd edition, Universitext, Springer, 2022.\enspace\href{https://doi.org/10.1007/978-1-4471-7523-0}{\sffamily\footnotesize [DOI]}}{\Go{g-16}{16},\enspace \Go{g-41}{41},\enspace \Go{g-55}{55},\enspace \Go{g-69}{69},\enspace \Go{g-83}{83}}
\GRef{21}{Nathan Jacobson, Basic Algebra I, 2nd edition, W. H. Freeman, 1985.}{\Go{g-49}{49},\enspace \Go{g-50}{50},\enspace \Go{g-63}{63},\enspace \Go{g-70}{70}}
\GRef{22}{John Hilton Grace and Alfred Young, The Algebra of Invariants, Cambridge University Press, 1903.\enspace\href{https://doi.org/10.1017/CBO9780511708534}{\sffamily\footnotesize [DOI]}}{\Go{g-23}{23},\enspace \Go{g-96}{96}}
\clearpage
\Drop{edition}{0}{Texts, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Texts, sources and credits}
\noindent This selection follows the numbering of Emmy Noether's \emph{Gesammelte Abhandlungen}. It contains papers 1–16, 18–31, 33, 35 and 36. Papers 1 and 3 are the shorter announcements preceding papers 2 and 4. In each pair the titles coincide.

Paper~34 is omitted as a precaution. Noether describes B.\,L. van der Waerden's account of her 1927--28 lectures as a free adaptation that they prepared for print together (\emph{Mathematische Zeitschrift}~30 (1929), p.~641, note~1). His contribution to the wording may still be protected by copyright in the European Union.

\Subhead{Reading the two texts}
The \Go{list-1}{contents} give the page of each paper in both parts. The language switch at the head of a page opens the other version of the indicated paper. The numbers in the outer margin refer to the original printing. Each opens a corresponding passage in the other language. A number identifies material on that printed page, whose beginning need not coincide with a line break here. References in the historical text retain their own pagination.

The two tables following paper~2 are divided into panels. The key from Table~I is repeated throughout. The links above the panels select rows by degree in \(u\). Open \Go{de-table-1}{Table~I} or \Go{de-table-2}{Table~II} in German, or \Go{en-table-1}{Table~I} or \Go{en-table-2}{Table~II} in English. Links in the historical contents of \Go{de-14}{paper~14} and \Go{de-19}{paper~19} lead to the corresponding sections, as do the links in the \Go{en-14}{first} and \Go{en-19}{second} translated lists.

\Subhead{The printed texts}
The German texts are AI transcriptions of the original publications. The source for each paper is identified at its head. The German keeps the misprints of the print. A small circle marks each of them and leads to the \Go{misprints}{list of misprints}, and the English has the reading that is meant. The line breaks follow the layout of this reader. The \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/sources/noether}{German edition} and the \href{https://github.com/KokunoYumeto/emmy-noether-en}{English edition} on GitHub contain her other papers as well. In papers 4 and~21 the print has names in italics, and the German keeps them. The English texts are AI translations. Where Noether names the title of a work in the running text, the title stays in its language and an English version follows in square brackets, which are ours; her own papers in this selection have their English titles there. The bracketed qualification on the zero function in paper~6, p.~174, is editorial. Note markers follow local usage and can repeat. In paper~9, p.~103, the supplied number [434] identifies the first page of E.~Zermelo's article in \emph{Mathematische Annalen}~75 (1914), 434–442.

Paper~21 is Noether's contribution to R.~Weitzenböck's \emph{Differentialinvarianten}. Paper~22 is Kurt Hentzelt's work, reworked by Noether after his death. Paper~33 was presented at the Bologna congress of 1928. The date given here is the imprint date of \href{https://www.mathunion.org/fileadmin/ICM/Proceedings/ICM1928.2/ICM1928.2.ocr.pdf}{volume II of the proceedings}. The Russian summary printed with paper~35 appears at the end of that paper. Its English translation follows the translated paper.

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI GPT-5.4 Pro and GPT-5.6 Sol (ultra) made the German transcription. Anthropic Claude Opus 5.5 (max) compared it with the scans, page by page, and recorded the misprints of the print. OpenAI GPT-6.2 Sol (max) translated the running text into English, with an account of how Noether speaks and a glossary taken from English works on the subject. The headings, the tables and the shortest pieces between formulas have the English of GPT-5.6 Sol, edited by GPT-6 Astra (ultra), which also supplied readings in papers 4, 6, 15 and 31.\par\smallskip
\noindent Anthropic Claude Opus 5.6 (high) read the English beside the German, paragraph by paragraph, and examined each recorded misprint in its context. Claude Opus 5.6 (max) wrote the instruction for the translator, restored in both languages the words that the print stresses, after measuring its letters in the scans, reworded a number of short pieces and the lists of contents of papers 14 and 19, decided the readings and set the text. GPT-6.2 Sol (ultra) compiled the glossary, and OpenAI Codex with GPT-6.3 Astra (max) prepared the navigation, the notation guide and the design. Google Gemini 4 Neon (extra high) and Claude Opus 5.5 (high) checked passages, scans and the layout of a proof copy.\par\smallskip
\noindent Emmy Noether died in 1935. Her papers are in the public domain in the European Union, and those of this selection, published from 1907 to 1930, are in the public domain in the United States as well. The historical texts retain their original attribution. Any rights we hold in the AI transcription, the English translation and the editorial material are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The cited works retain their own terms.\par\endgroup

\end{document}